\documentclass[a4paper]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,mathtools,graphicx,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings,positioning}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\microtypesetup{expansion=false}
\usepackage{needspace}
\usepackage{tabularx,array}
\usepackage[hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{longtable}
\usepackage{doi}
\usepackage{float}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Remarks on Smale's mean value conjecture and a proof of its dual},pdfauthor={}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{conj}[thm]{Conjecture}
\newtheorem{prob}[thm]{Problem}
\newtheorem{eg}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}

\DeclareMathOperator{\arctanh}{artanh}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\av}{avg}
\DeclareMathOperator{\diag}{diag}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\code}[2]{\href{https://github.com/zhangteng2000/dual-smale-verification/blob/61409255b5f6fa54bc17a3ace5fb8fc478cb42c7/src/#1.py}{#2}}
\newcommand{\datafile}[2]{\href{https://github.com/zhangteng2000/dual-smale-verification/blob/61409255b5f6fa54bc17a3ace5fb8fc478cb42c7/data/#1.json}{#2}}
\newcommand{\repository}{\href{https://github.com/zhangteng2000/dual-smale-verification/tree/61409255b5f6fa54bc17a3ace5fb8fc478cb42c7}{verification archive}}

\newcommand{\sect}[1]{Section~\ref{#1}}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\newsavebox{\estimatebox}
\newenvironment{estimates}{\par\medskip\noindent\begin{lrbox}{\estimatebox}\small$\displaystyle}
 {$\end{lrbox}\makebox[\linewidth][c]{\ifdim\wd\estimatebox>\linewidth
 \resizebox{\linewidth}{!}{\usebox{\estimatebox}}\else\usebox{\estimatebox}\fi}\par\medskip}

\allowdisplaybreaks[2]
\title[Smale's mean value conjecture and its dual]
{Remarks on Smale's mean value conjecture and a proof of its dual}
\author[T.~Zhang]{Teng Zhang}
\email{teng.zhang@stu.xjtu.edu.cn}
\date{December 11, 2026}
\begin{document}
\begin{abstract}
We revisit Smale's mean value conjecture, show that the
constant $4$ in his mean value theorem is sharp even for
polynomials with real coefficients, and pose several related
open problems. We then prove the dual Smale mean value
conjecture and characterize all cases of equality.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Smale's mean value conjecture}

In 1981, Smale \cite{Sma81} studied the computational
complexity of finding a zero of a complex polynomial by means of
a modified Newton method. Let $p$ be a complex polynomial of
degree $n\geq 2$. The iteration considered by Smale is given by
\begin{equation}\label{eq:newton}
	z_{k+1}=z_k-h\frac{p(z_k)}{p'(z_k)},
	\qquad 0<h\leq 1.
\end{equation}
The classical Newton method corresponds to $h=1$.
To estimate the number of iterations required to approximate
a zero of $p$, one needs to understand how rapidly the residual
$|p(z_k)|$ decreases at each step. Substituting
\eqref{eq:newton} into the Taylor expansion of $p$ about $z_k$
gives
\begin{equation}\label{eq:newton-taylor}
	p(z_{k+1})=(1-h)p(z_k)
	+\sum_{j=2}^{n}\frac{p^{(j)}(z_k)}{j!}
	\left(-h\frac{p(z_k)}{p'(z_k)}\right)^j.
\end{equation}
The linear approximation to $p$ at $z_k$ predicts a reduction
of the residual by a factor of $1-h$. The accuracy of this
prediction depends on the contribution of the higher-order
terms in \eqref{eq:newton-taylor}. A key observation of Smale
\cite[Part~II, Theorems~1A and~2]{Sma81} was that the contribution
of the higher-order terms can be estimated in terms of the
distance
$
\min_{p'(\zeta)=0}|p(z_k)-p(\zeta)|
$
from $p(z_k)$ to the nearest critical value of $p$.

In the course of his investigation, Smale was led to a problem
concerning the relation between the critical points and critical
values of complex polynomials. Given a point $a\in\mathbb C$
with $p'(a)\ne 0$, how large can the difference quotient
\[
\frac{p(\zeta)-p(a)}{\zeta-a}
=\int_0^1 p'\bigl(a+t(\zeta-a)\bigr)\,dt
\]
be in modulus relative to $|p'(a)|$ if one is free to choose
$\zeta$ among the critical points of $p$?

The problem admits a convenient normalization. Indeed, the
polynomial
\[
q(z)=\frac{p(a+z)-p(a)}{p'(a)}
\]
satisfies $q(0)=0$ and $q'(0)=1$. Moreover, $\zeta$ is a
critical point of $p$ if and only if $\zeta-a$ is a critical
point of $q$, and
\[
\frac{q(\zeta-a)}{\zeta-a}
=\frac{p(\zeta)-p(a)}{(\zeta-a)p'(a)}.
\]
We may therefore assume throughout that $p(0)=0$ and $p'(0)=1$.

By applying the Koebe $1/4$ theorem
(see~\cite[p.~18, Theorem~I.4.1]{GM05}) to the branch of
$p^{-1}$ fixing the origin, Smale \cite{Sma81}
established the following result.

\begin{thm}[\cite{Sma81}]\label{thm:smale}
	Let $p$ be a complex polynomial of degree $n\geq 2$ satisfying
	$p(0)=0$ and $p'(0)=1$. Then
	\begin{equation}\label{eq:smale}
		\min_{p'(\zeta)=0}
		\left|\frac{p(\zeta)}{\zeta}\right|< 4.
	\end{equation}
\end{thm}
\begin{rem}
	Smale \cite{Sma81} stated \eqref{eq:smale} with a
	non-strict inequality. To see why the inequality is strict,
	let $r=\min_{p'(\zeta)=0}|p(\zeta)|$. We may assume that $r>0$,
	since the case $r=0$ is trivial. As the disk $|w|<r$ contains
	no critical values of $p$, the local inverse $g$ of $p$ fixing
	the origin extends to a univalent function on the entire disk.
	Differentiating the identity $p(g(w))=w$ gives
	$p'(g(w))g'(w)=1$. In particular, $g'(0)=1$ and the image
	of $g$ contains no critical point of $p$.
	
	Since $|p(z)|\to\infty$ as $|z|\to\infty$, the image of $g$
	is bounded, whereas equality in the Koebe $1/4$ theorem is
	attained only by rotations of the Koebe function after
	normalization. It follows that the image of $g$ contains
	the closed disk $|z|\leq r/4$. Consequently,
	$\min_{p'(\zeta)=0}|\zeta|>r/4$, and hence
	\[
	\min_{p'(\zeta)=0}
	\left|\frac{p(\zeta)}{\zeta}\right|
	\leq \frac{r}{\min_{p'(\zeta)=0}|\zeta|}<4.
	\]
\end{rem}
Smale \cite[Problem~1E]{Sma81} went on to ask whether the
constant $4$ in \eqref{eq:smale} could be reduced to $1$,
or even to $(n-1)/n$ for polynomials of degree $n$.
In 1998, he~\cite[Addendum~1]{Sma98} revisited the question of whether $1$ suffices
and included it as the first of three supplementary problems
in the second version of his influential article
\emph{Mathematical problems for the next century}. The stronger, degree-dependent
version of the problem became known as \emph{Smale's mean
	value conjecture}.

\begin{conj}[\cite{Sma81}]\label{conj:smale}
	Let $p$ be a complex polynomial of degree $n\geq 2$ satisfying
	$p(0)=0$ and $p'(0)=1$. Then
	\begin{equation}\label{eq:smale-conjecture}
		\min_{p'(\zeta)=0}
		\left|\frac{p(\zeta)}{\zeta}\right|
		\leq \frac{n-1}{n},
	\end{equation}
	with equality if and only if
	$p(z)=z+cz^n$
	for some $c\in\mathbb C\setminus\{0\}$.
\end{conj}

For each $n\geq 2$, we define
\[
K(n):=\sup_p\min_{p'(\zeta)=0}
\left|\frac{p(\zeta)}{\zeta}\right|,
\]
where the supremum is taken over all complex polynomials $p$
of degree $n$ satisfying $p(0)=0$ and $p'(0)=1$.
The compactness argument in the proof of Theorem~\ref{thm:smale}
and the family of polynomials
$p(z)=z+cz^n$, $c\in\mathbb C\setminus\{0\}$, give
\begin{equation}\label{eq:smale-bounds}
	\frac{n-1}{n}\leq K(n)< 4.
\end{equation}
Since $K(n)$ is nondecreasing in $n$ \cite{Cra06}
and bounded above by \eqref{eq:smale-bounds}, the limit
\begin{equation}\label{eq:smale-constant}
	K:=\lim_{n\to\infty}K(n)=\sup_{n\geq 2}K(n)
\end{equation}
exists and satisfies $1\leq K\leq 4$.
Conjecture~\ref{conj:smale} asserts that
$K(n)=(n-1)/n$ for every $n\geq 2$, while its weaker
form is equivalent to the assertion that $K=1$.

Over the past 40 years, much of the work on
Conjecture~\ref{conj:smale} has focused on proving the
conjecture for polynomials of low degree and for various
special classes of polynomials, as well as on improving
the upper bound in \eqref{eq:smale-bounds} for general $n$.
Table~\ref{tab:smale-bounds} summarizes the main results
obtained along these lines. Despite subsequent improvements, it remained
open whether the constant $4$ could be replaced by a
smaller constant independent of $n$.
\begingroup
\fontsize{8}{9.5}\selectfont
\setlength{\tabcolsep}{0.45em}
\setlength{\LTcapwidth}{0.92\linewidth}
\renewcommand{\arraystretch}{1.28}
\newcommand{\SmaleFrac}{\rule[-0.92em]{0pt}{2.45em}\dfrac{n-1}{n}}
\newcommand{\SmaleTall}{\rule[-1.04em]{0pt}{2.73em}}

\begin{longtable}[c]{|
		>{\centering\arraybackslash$}m{12.5em}<{$}|
		>{\raggedright\arraybackslash}m{\dimexpr
			0.72\LTcapwidth-12.5em-6\tabcolsep-4\arrayrulewidth\relax}|
		>{\centering\arraybackslash}m{0.28\LTcapwidth}|}
	
	\hline
	\text{Upper bound} & Hypotheses & Reference \\
	\hline
	\endfirsthead
	
	\hline
	\text{Upper bound} & Hypotheses & Reference \\
	\hline
	\endhead
	
	\hline
	\multicolumn{3}{r}{
		\textit{\tablename~\thetable\ continued on the next page}}\\
	\endfoot
	
	\hline
	\caption{Known upper bounds in Conjecture~\ref{conj:smale}.}
	\label{tab:smale-bounds}\\
	\endlastfoot
	
	1/2
	& $n=2$
	& Trivial \\
	2/3
	& $n=3$
	& Schmeisser \cite{Sch02} \\
	3/4
	& $n=4$
	& Sikorav (reported in~\cite{Tis89}) \\
	4/5
	& $n=5$
	& Crane (reported in~\cite{FS06}) \\
	\hline
	1.9
	& $n=6$
	& Schmeisser \cite{Sch02} \\
	2.0191
	& $n=7$
	& Goel \cite{Goe26e} \\
	2.0550
	& $n=8$
	& Goel \cite{Goe26e} \\
	\hline
	\SmaleFrac
	& All zeros of $p$ are real
	& Tischler \cite{Tis89} \\
	\SmaleFrac
	& All nonzero zeros have equal modulus
	& Tischler \cite{Tis89} \\
	\SmaleFrac
	& All critical points have equal modulus
	& Dubinin \cite{Dub06} \\
	\SmaleFrac
	& All critical values have equal modulus
	& Dubinin \cite{Dub06} \\
	\SmaleFrac
	& $\displaystyle
	\prod_{j=1}^{n-1}|\zeta_j|
	\leq|\zeta_1|^{n-1}$\enspace\footnote{%
		The critical points $\zeta_1,\ldots,\zeta_{n-1}$ of $p$
		are counted with multiplicity and numbered so that
		$|p(\zeta_1)|\leq\cdots\leq|p(\zeta_{n-1})|$.}
	& Jiang--Wang \cite{JW26} \\
	\hline
	1/2
	& All critical points lie in a sector of angle
	$\pi/3$ with vertex at the origin
	& Hinkkanen--Kayumov \cite{HK10b} \\
	2/3
	& All critical points lie on two rays from the origin
	& Hinkkanen--Kayumov \cite{HK10a} \\
	2/3
	& All critical points are collinear
	& Hinkkanen--Kayumov \cite{HK10a,HK10b} \\
	1
	& The critical orbits of $q$ are all finite or all
	escape to infinity\footnote{%
		Here $q(z)=p(z)/S(p)$, where
		$S(p)=\min_{p'(\zeta)=0}|p(\zeta)/\zeta|>0$.}
	& Fan et al. \cite{FLW27} \\
	2
	& $\pm\zeta$ are critical points of least modulus
	& Ng \cite{Ng03} \\*
	2
	& $p$ is an odd polynomial\footnote{%
		A polynomial $p$ is odd if $p(-z)=-p(z)$ for every
		$z\in\mathbb C$. Then $p'$ is even, so the critical
		points of least modulus occur in pairs $\pm\zeta$.}
	& Ng \cite{Ng03} \\
	\hline
	4
	& $n\geq 2$
	& Smale \cite{Sma81} \\
	\SmaleTall\dfrac{2^n-n-1}{n(n-1)}
	& $n\geq 2$
	& Schmeisser \cite{Sch02} \\
	4^{(n-2)/(n-1)}
	& $n\geq 2$
	& Beardon et al. \cite{BMN02} \\
	\SmaleTall\dfrac{4(n-1)}{n+1}
	& $n\geq 2$
	& Conte et al. \cite{CFL07} \\
	\SmaleTall\dfrac{4\bigl(1+(n-2)4^{-1/(n-1)}\bigr)}{n+1}
	& $n\geq 2$
	& Fujikawa--Sugawa \cite{FS06} \\
	\SmaleTall\dfrac{n-1}{n}\,4^{(n-2)/(n-1)}
	& $n\geq 2$
	& Dubinin \cite{Dub06,Dub24} \\
	\SmaleTall 4-\dfrac{2.263}{\sqrt n}
	& $n\geq 8$
	& Crane \cite{Cra07} \\
	\SmaleTall 4-\dfrac{4}{\log n}
	& $n\geq 8$
	& Goel \cite{Goe26e} \\
	
\end{longtable}
\endgroup

A surprising development came in 2026, when GPT-6 Astra
generated a formal proof of the following theorem in Lean~4.
The proof was made publicly available by Adamczewski
\cite{Ada26}.

\begin{thm}[\cite{Ada26}]\label{thm:smale-counterexample}
	There exists a complex polynomial $p$ of degree $n\geq 2$
	satisfying $p(0)=0$ and $p'(0)=1$ such that
	\begin{equation}\label{eq:smale-counterexample}
		\min_{p'(\zeta)=0}
		\left|\frac{p(\zeta)}{\zeta}\right|>1.
	\end{equation}
	Consequently, Conjecture~\ref{conj:smale} is false even
	when $(n-1)/n$ is replaced by $1$.
\end{thm}
Explicit counterexamples to Conjecture~\ref{conj:smale}
satisfying \eqref{eq:smale-counterexample} have since been
constructed in degrees
$n=29\,984$ \cite{AC26},
$29\,440$ \cite{Nie26},
$11\,659$ \cite{Cha26a},
$7\,299$ \cite{Bes26e},
$2\,799$ \cite{Bes26f},
$2\,419$ \cite{Bes26d},
$1\,231$ \cite{Cha26b}, and
$1\,109$ \cite{Bes26g}.
Since $K(n)$ is nondecreasing in $n$,
it follows that $K(n)>1$ for every $n\geq 1\,109$.

Theorem~\ref{thm:smale-counterexample} shows that $K>1$.
By reformulating Smale's mean value problem in terms of
univalent functions and finite Blaschke products,
Jatar and Ng \cite{JN26b} obtained the stronger lower bound
\begin{equation}\label{eq:smale-jatar-ng}
	K\geq\sqrt{\frac{8081}{6656}}>1.1018.
\end{equation}
In particular, $K(n)>1.1018$ for all sufficiently large $n$.
Goel \cite{Goe26d} improved the lower bound in
\eqref{eq:smale-jatar-ng} to $1.1559$.

Building on the reduction of Jatar and Ng \cite{JN26b},
Goel~\cite{Goe26a} established the optimality of the constant
$4$ in Theorem~\ref{thm:smale}.

\begin{thm}[\cite{Goe26a}]
	\label{thm:smale-optimal}
	The constant $4$ in Theorem~\ref{thm:smale} is sharp.
	More precisely, $K=4$.
\end{thm}

Since $K(n)<4$ for every $n\geq 2$, the sharp constant
$4$ is never attained by any polynomial. It is therefore
natural to ask how rapidly $K(n)$ approaches $4$ as
$n\to\infty$. In subsequent work, Goel
\cite{Goe26e,Goe26f} proved that there exist positive
absolute constants $c$ and $C$ such that
\begin{equation}\label{eq:smale-rate}
	\frac{c}{\sqrt{\log n}}
	\leq 4-K(n)
	\leq C\sqrt{\frac{\log\log\log n}{\log n}}
\end{equation}
for all sufficiently large $n$. Thus, the asymptotic
order of $4-K(n)$ is known up to a factor of
$\sqrt{\log\log\log n}$.

We now turn to the arithmetic nature of $K(n)$ for fixed
$n$. Recall that $K(n)=(n-1)/n$ for $2\leq n\leq 5$. In particular, the
known exact values of $K(n)$ are all rational. Although
the formula $K(n)=(n-1)/n$ fails for sufficiently large
$n$, one may still ask whether $K(n)$ is always rational.
As a first step in this direction, we establish the
following result.

\begin{thm}\label{thm:smale-algebraic}
	For every integer $n\geq 2$, the constant $K(n)$ is a real
	algebraic number. Moreover, $4$ is the only accumulation
	point of the set $\{K(n):n\geq 2\}$.
\end{thm}

\begin{proof}
	Fix an integer $n\geq 2$. By the definition of $K(n)$,
	a real number $t\geq 0$ satisfies $t<K(n)$ if and only if
	there exists a complex polynomial
	\[
	p(z)=z+\sum_{j=2}^{n}a_jz^j,\qquad a_n\neq 0,
	\]
	such that
	\begin{equation}\label{eq:smale-algebraic}
		|p(\zeta)|^2>t^2|\zeta|^2
		\qquad\text{for every }\zeta\in\mathbb C
		\text{ with }p'(\zeta)=0.
	\end{equation}
	Write $a_j=x_j+iy_j$ for $2\leq j\leq n$ and
	$\zeta=u+iv$. Both the real and imaginary parts of
	$p(\zeta)$ and $p'(\zeta)$ in \eqref{eq:smale-algebraic} are polynomials with integer
	coefficients in the real variables
	\[
	x_2,y_2,\ldots,x_n,y_n,u,v.
	\]
	Moreover, the condition $a_n\neq 0$ is equivalent to
	$x_n^2+y_n^2>0$. Hence the assertion that $t\in[0,K(n))$
	can be expressed by a first-order formula in the language
	of ordered fields with integer coefficients, in which
	$t$ is the only free variable.
	
	By the Tarski--Seidenberg theorem
	(see~\cite[p.~69, Theorem~2.77]{BPR06}), the interval
	$[0,K(n))$ can therefore be described by a finite Boolean
	combination of polynomial equalities and inequalities
	in $t$ with integer coefficients.
	
	At least one of the nonzero polynomials in this
	description must vanish at $K(n)$. Otherwise, all of
	them would have constant sign in some neighborhood of
	$K(n)$, contradicting the fact that $K(n)$ is a boundary
	point of $[0,K(n))$. Consequently, $K(n)$ is a real
	algebraic number.
	
	Finally, Theorem~\ref{thm:smale-optimal} gives
	$K(n)\to 4$ as $n\to\infty$, while \eqref{eq:smale-bounds} yields
	$K(n)<4$ for every $n\geq 2$.
	Thus every neighborhood of $4$ contains infinitely many
	distinct values of $K(n)$, whereas every closed interval
	not containing $4$ contains only finitely many such
	values. This completes the proof.
\end{proof}

Although the limit of $K(n)$ is now known, several
fundamental questions about the sequence remain open.
We pose the following four questions in decreasing
order of apparent difficulty.

\begin{prob}\label{prob:smale}
	\leavevmode
	\begin{enumerate}
		\item Determine the exact value of $K(n)$ for every
		$n\geq 6$.
		
		\item Determine the optimal asymptotic order of
		$4-K(n)$ as $n\to\infty$. In particular, can the
		factor $\sqrt{\log\log\log n}$ in the upper bound
		in \eqref{eq:smale-rate} be removed?
		
		\item Determine the smallest degrees for which
		Conjecture~\ref{conj:smale} and its weaker form
		with constant $1$ fail, respectively. Equivalently,
		determine
		\[
		\min\left\{n\geq 2:K(n)>\frac{n-1}{n}\right\}
		\quad\text{and}\quad
		\min\left\{n\geq 2:K(n)>1\right\}.
		\]
		
		\item Is $K(n)$ rational for every $n\geq 6$?
		More generally, is the algebraic degree
		$[\mathbb Q(K(n)):\mathbb Q]$ bounded independently
		of $n$?
	\end{enumerate}
\end{prob}

\subsection{Dual Smale's mean value conjecture}

So far, we have been concerned with the best possible
upper bound for the minimum in \eqref{eq:smale}.
To see how the dual problem arises, let us first consider
the corresponding lower bound.

\begin{rem}\label{rem:smale-lower-bound}
	Recall that $K(n)=\sup_p\min_{p'(\zeta)=0}|p(\zeta)/\zeta|$.
	If we replace the supremum by an infimum and define
	\[
	\underline{K}(n):=\inf_p\min_{p'(\zeta)=0}
	\left|\frac{p(\zeta)}{\zeta}\right|,
	\]
	where $p$ ranges over all complex polynomials of degree
	$n$ satisfying $p(0)=0$ and $p'(0)=1$, then we claim that
	\[
	\underline{K}(n)=
	\begin{cases}
		\dfrac12, & n=2,\\[6pt]
		0, & n\geq 3.
	\end{cases}
	\]
	Indeed, the case $n=2$ is immediate. For $n\geq 3$,
	consider the polynomial $p(z)=z(1-z)^{n-1}$.
	Since $1$ is a multiple zero of $p$, we have
	$p(1)=p'(1)=0$, and hence
	$\min_{p'(\zeta)=0}|p(\zeta)/\zeta|=0$.
\end{rem}

In view of Remark~\ref{rem:smale-lower-bound}, to obtain
a nontrivial lower bound, it is natural to replace the
minimum over the critical points by a maximum and consider
the extremal quantity
\[
L(n):=\inf_p\max_{p'(\zeta)=0}
\left|\frac{p(\zeta)}{\zeta}\right|.
\]
The problem of determining $L(n)$ was first considered
independently by Ng~\cite{Ng07} and by Dubinin and
Sugawa~\cite{DS09} in 2007. They conjectured that
$L(n)=1/n$ for every $n\geq 2$. This conjecture is
now known as the \emph{dual Smale mean value conjecture}.

\begin{conj}[{\cite{Ng07,DS09}}]\label{conj:dual-smale}
	Let $p$ be a complex polynomial of degree $n\geq 2$
	satisfying $p(0)=0$ and $p'(0)=1$. Then
	\begin{equation}\label{eq:dual-smale-conjecture}
		\max_{p'(\zeta)=0}
		\left|\frac{p(\zeta)}{\zeta}\right|
		\geq \frac{1}{n}.
	\end{equation}
	Equality holds in \eqref{eq:dual-smale-conjecture} if and
	only if $p(z)=(1-(1-cz)^n)/(nc)$ for some
	$c\in\mathbb C\setminus\{0\}$.
\end{conj}

\begin{rem}
	The term \emph{dual} reflects the nature of the two extremal
	problems. Conjecture~\ref{conj:smale} is a \emph{maximin}
	problem, whereas Conjecture~\ref{conj:dual-smale} is a
	\emph{minimax} problem. More precisely,
	\[
	K(n)=\sup_p\min_{p'(\zeta)=0}
	\left|\frac{p(\zeta)}{\zeta}\right|,
	\qquad
	L(n)=\inf_p\max_{p'(\zeta)=0}
	\left|\frac{p(\zeta)}{\zeta}\right|.
	\]
	Alternatively, the two conjectures
	can be viewed as complementary problems concerning the
	existence of sharp upper and lower bounds, respectively.
	More precisely, Conjecture~\ref{conj:smale} asserts that
	there exists a critical point $\zeta_1$ at which the
	\emph{upper bound}
	\[
	\left|\frac{p(\zeta_1)}{\zeta_1}\right|
	\leq\frac{n-1}{n}
	\]
	holds, while Conjecture~\ref{conj:dual-smale} asserts
	that there exists a critical point $\zeta_2$ at which
	the \emph{lower bound}
	\[
	\left|\frac{p(\zeta_2)}{\zeta_2}\right|
	\geq\frac{1}{n}
	\]
	holds. The two conjectures do not require $\zeta_1$
	and $\zeta_2$ to coincide.
\end{rem}

The first cases of \eqref{eq:dual-smale-conjecture}
were implicit in Tischler's work~\cite{Tis89}, nearly
two decades before the dual mean value problem was
formulated.

\begin{rem}
	As Dubinin and Sugawa~\cite{DS09} observed, for
	$2\leq n\leq 4$, the upper bound in \eqref{eq:smale-conjecture}
	and the lower bound in \eqref{eq:dual-smale-conjecture} follow from a stronger
	inequality due to Tischler~\cite{Tis89}. Indeed,
	there exists a critical point $\zeta$ of $p$ such that
	\begin{equation}\label{eq:tischler-disk}
		\left|\frac{p(\zeta)}{\zeta}-\frac12\right|
		\leq \frac12-\frac1n.
	\end{equation}
	By the triangle inequality and its reverse,
	\eqref{eq:tischler-disk} implies that
	\[
	\frac1n\leq
	\left|\frac{p(\zeta)}{\zeta}\right|
	\leq\frac{n-1}{n}.
	\]
	Thus, the upper bound in Conjecture~\ref{conj:smale}
	and the lower bound in Conjecture~\ref{conj:dual-smale}
	hold at the same critical point.
	However, Tyson~\cite{Tys05} constructed, for every
	$n\geq 5$, a polynomial of degree $n$ for which no
	critical point satisfies \eqref{eq:tischler-disk}.
\end{rem}

The main advances toward a proof of
Conjecture~\ref{conj:dual-smale} are summarized in
Table~\ref{tab:dual-smale-bounds}.

\begingroup
\fontsize{8}{9.5}\selectfont
\setlength{\tabcolsep}{0.45em}
\setlength{\LTcapwidth}{0.92\linewidth}
\renewcommand{\arraystretch}{1.28}
\newcommand{\DualTall}{\rule[-1.04em]{0pt}{2.73em}}
\newcommand{\DualInt}{\rule[-1.28em]{0pt}{3.35em}}

\begin{longtable}[c]{|
		>{\centering\arraybackslash$}m{9.5em}<{$}|
		>{\raggedright\arraybackslash}m{\dimexpr
			0.69\LTcapwidth-9.5em-6\tabcolsep-4\arrayrulewidth\relax}|
		>{\centering\arraybackslash}m{0.31\LTcapwidth}|}
	\hline
	\text{Lower bound} & Hypotheses & Reference \\
	\hline
	\endfirsthead
	
	\hline
	\text{Lower bound} & Hypotheses & Reference \\
	\hline
	\endhead
	
	\hline
	\multicolumn{3}{r}{%
		\textit{\tablename~\thetable\ continued on the next page}}\\
	\endfoot
	
	\hline
	\caption{Known results on
		Conjecture~\ref{conj:dual-smale}.}
	\label{tab:dual-smale-bounds}\\
	\endlastfoot
	
	1/2
	& $n=2$
	& Trivial \\
	1/3
	& $n=3$
	& Tischler \cite{Tis89} \\
	1/4
	& $n=4$
	& Sikorav (reported in~\cite{Tis89}) \\
	1/5
	& $n=5$
	& Hinkkanen et al. \cite{HKK19} \\
	1/6
	& $n=6$
	& Hinkkanen et al. \cite{HKK19} \\
	1/7
	& $n=7$
	& Hinkkanen et al. \cite{HKK25} \\
	1/8
	& $n=8$
	& Be\v{s}evi\'c \cite{Bes26a,Bes26h} \\
	1/9
	& $n=9$
	& Be\v{s}evi\'c \cite{Bes26b} \\
	1/10
	& $n=10$
	& Be\v{s}evi\'c \cite{Bes26c} \\
	1/n
	& All sufficiently large $n$\footnote{%
		Goel's proof relies on a compactness argument and
		does not provide an explicit threshold beyond which
		Conjecture~\ref{conj:dual-smale} holds.}
	& Goel \cite{Goe26b} \\
	\hline
	
	1/n
	& $p(\zeta)/\zeta$ is the same at every critical
	point $\zeta$
	& Tischler \cite{Tis89} \\
	
	\DualTall\dfrac{n-1}{n}
	& Each of $n-1$ equally spaced rays from the origin
	contains a nonzero zero of $p$
	& Dubinin \cite{Dub06} \\
	
	1/n
	& All critical points lie on a single ray
	from the origin
	& Kayumov--Khammatova \cite{KK26a} \\
	
	1/n
	& All critical points are real
	& Kayumov--Khammatova \cite{KK26b} \\
	
	1/n
	& $p$ is an odd polynomial
	& Tang \cite{Tan25} \\
	
	n^{-2/k}
	& $p$ is $k$-symmetric\footnote{%
		A polynomial $p$ is $k$-symmetric if
		$p(z)=zq(z^k)$ for some polynomial $q$.
		Here $k\geq 2$ is an integer and
		$m=\deg q=(n-1)/k$.}
	& Tang \cite{Tan25} \\*
	
	\DualInt\displaystyle\int_0^1(1-t^k)^3\,dt
	& $p$ is $k$-symmetric and $n=3k+1$
	& Khammatova \cite{Kha26} \\*
	
	\DualInt\displaystyle\int_0^1(1-t^k)^m\,dt
	& $p$ is $k$-symmetric and $\zeta^k\in\mathbb R$
	for every critical point $\zeta$
	& Kayumov--Khammatova \cite{KK26b} \\
	
	1/n
	& All critical points have equal modulus
	& Be\v{s}evi\'c and Goel
	(reported in~\cite{Goe26c}) \\
	
	1/n
	& $n\geq 8$ and all critical points lie in the
	annulus $r\leq |z|\leq 1.01r$ for some $r>0$
	& Goel \cite{Goe26c} \\
	
	\DualTall >\dfrac{1}{2n}
	& Every zero of $p'$ has multiplicity at least $4$
	& Goel \cite{Goe26c} \\
	\hline
	
	>0
	& $n\geq 2$
	& Ng \cite{Ng07} \\
	
	\DualTall\dfrac{1}{n4^n}
	& $n\geq 2$
	& Dubinin--Sugawa \cite{DS09} \\
	
	>4^{-n}
	& $n\geq 2$
	& Ng--Zhang \cite{NZ16} \\
	
	\DualTall\dfrac{1}{n}\tan\dfrac{\pi}{4n}
	& $n\geq 2$
	& Dubinin \cite{Dub19} \\
	
	\DualTall\dfrac{1}{n^2}
	& $n\geq 2$
	& Dubinin \cite{Dub10,Dub19} \\
	
	\DualTall\dfrac{3.54}{(n+1)^2}
	& $n\geq 2$
	& Jatar--Ng \cite{JN26a} \\
	
	\DualTall >\dfrac{2}{5n}
	& $n\geq 2$
	& Goel \cite{Goe26b} \\
	
	\DualTall >\dfrac{11}{20n}
	& $n\geq 10^{75}$
	& Goel \cite{Goe26c} \\
	
	\DualTall >\dfrac{2\sqrt{2}}{5n}
	& $n\geq 10^{300\,000}$
	& Goel \cite{Goe26c} \\
	
\end{longtable}
\endgroup

\begin{rem}
	Recall that $L(n)=\inf_p\max_{p'(\zeta)=0}|p(\zeta)/\zeta|$.
	If we replace the infimum by a supremum and define
	\[
	\overline{L}(n):=\sup_p\max_{p'(\zeta)=0}
	\left|\frac{p(\zeta)}{\zeta}\right|,
	\]
	where $p$ ranges over all complex polynomials of degree
	$n$ satisfying $p(0)=0$ and $p'(0)=1$, then we claim that
	\[
	\overline{L}(n)=
	\begin{cases}
		\dfrac12, & n=2,\\[6pt]
		+\infty, & n\geq 3.
	\end{cases}
	\]
	Indeed, the case $n=2$ is immediate. For $n\geq 3$
	and $t>0$, consider the polynomial
	\[
	p_t(z)=z+tz^{n-1}-\frac{1+(n-1)t}{n}z^n.
	\]
	Clearly, $p_t(0)=0$, $p_t'(0)=1$, and $p_t'(1)=0$.
	Consequently,
	\[
	\max_{p_t'(\zeta)=0}
	\left|\frac{p_t(\zeta)}{\zeta}\right|
	\geq |p_t(1)|
	=\frac{n-1+t}{n}\longrightarrow+\infty
	\qquad\text{as }t\to\infty.
	\]
\end{rem}

\subsection{Notation}\label{sec:notation}

Let $p$ be a polynomial of degree $n\ge2$ with $p(0)=0$ and
$p'(0)=1$. We count critical points with multiplicity.
All terminating decimals in the proofs denote exact rational numbers.

\begin{itemize}
	\setlength{\itemsep}{4pt}
	
	\item We order the zeros of $p'$ so that
	$0<|\zeta_1|\le\cdots\le|\zeta_{n-1}|$ and put
	\[
	\omega_i:=\frac{\zeta_1}{\zeta_i}\qquad(1\le i\le n-1).
	\]
	In particular, $\omega_1=1$ and
	$1\ge|\omega_2|\ge\cdots\ge|\omega_{n-1}|$ for $n\ge3$.
	
	\item Let $a:=\dfrac1{n-1}\sum_{j=1}^{n-1}\dfrac1{\zeta_j}$.
	If $a\ne0$, the reciprocals $1/(a\zeta_j)$ have mean one.
	We write
	\[
	v:=\frac1{n-1}\sum_{j=1}^{n-1}
	\left|\frac1{a\zeta_j}-1\right|^2,\quad
	v_x:=\frac1{n-1}\sum_{j=1}^{n-1}
	\left(\Rea\frac1{a\zeta_j}-1\right)^2,\quad
	B:=\max_{1\le j\le n-1}
	\left(\Rea\frac1{a\zeta_j}-1\right).
	\]
\end{itemize}

Let $f$ be the local inverse of $p$ with $f(0)=0$.
The Taylor series of $f$ at $0$ has finite radius of convergence.
Indeed, an entire extension would satisfy $p(f(w))=w$ on $\C$,
so $f(w)=O(|w|^{1/n})$ as $|w|\to\infty$. Cauchy's estimate
(see~\cite[p.~213, Theorem~10.26]{Rud87}) would then give
$f'(0)=0$, contrary to $f'(0)=1$.
If $\lambda$ is a singularity on the circle of convergence, the
substitution
\[
p(z)\longmapsto\frac{p(\lambda z)}{\lambda},\qquad
f(w)\longmapsto\frac{f(\lambda w)}{\lambda}
\]
preserves $p'(0)=1$, the quotients $p(\zeta_i)/\zeta_i$ and the
ratios $\omega_i$. We may thus assume that $f$ is holomorphic
in $\D=\{w:|w|<1\}$ and singular at $1$.

\begin{itemize}
	\setlength{\itemsep}{4pt}
	
	\item Put $\zeta_*:=\lim_{t\uparrow1}f(t)$.
	Since $p$ is proper, the curve $f([0,1))$ is bounded.
	Its cluster set at $1$ is connected and lies in the finite set
	$p^{-1}(1)$, so the limit exists. If $p'(\zeta_*)\ne0$, the
	local inverse at $\zeta_*$ would extend $f$ across $1$.
	Thus $p(\zeta_*)=1$ and $p'(\zeta_*)=0$. We use $*$ to mark
	one occurrence of $\zeta_*$ in the list of critical points.
	
	\item Write $q_i:=|p(\zeta_i)|$. In particular, $q_*=1$.
	
	\item Let $\Omega$ be the component of $\{z:|p(z)-1|<1\}$
	containing $f((0,1))$. For $\zeta_i\in\Omega$, let $x_i$ be the
	inward normal derivative at $0$ of the Green function of $\Omega$
	with pole $\zeta_i$ and singular part $-\log|z-\zeta_i|$.
	Set $x_i=0$ if $\zeta_i\notin\Omega$.
	
	\item Put $\displaystyle E:=\sum_{i=1}^{n-1}
	\left(1-\frac{x_i|\zeta_i|^2}{n}\right)$.
	
	\item For a conformal map $\varphi:\D\to\Omega$ with $\varphi(1)=0$,
	write $\beta_i:=\varphi^{-1}(\zeta_i)$ whenever $\zeta_i\in\Omega$.
	We use the pseudohyperbolic distance
	$\rho(z,w):=\left|(z-w)/(1-\bar w z)\right|$ on $\D$.
	
\end{itemize}

\subsection{Overview of the proof}\label{intro:overview}

It suffices to show that the inequalities
\begin{equation}\label{bad}
	n|p(\zeta_i)|\le|\zeta_i|\qquad(1\le i\le n-1)
\end{equation}
force all the critical points of $p$ to coincide.
For $3\le n\le8$ we need at most two critical secants.
For $9\le n\le17$ we use the inverse branch $f$ to restrict the
possible configurations of the critical points before comparing
the integrals of $p'$. For $n\ge18$ we show that \eqref{bad}
forces every critical value to equal $p(\zeta_*)=1$.

We first express each critical secant in terms of the ratios
$\omega_j/\omega_i$.

\begin{lem}\label{intro:secant}
	For $1\le i\le n-1$,
	\begin{equation}\label{secants}
		\frac{p(\zeta_i)}{\zeta_i}
		=\int_0^1(1-t)
		\prod_{\substack{1\le j\le n-1\\j\ne i}}
		\left(1-t\frac{\omega_j}{\omega_i}\right)\dd t .
	\end{equation}
\end{lem}

\begin{proof}
	Since $p'(0)=1$ and $p(0)=0$,
	\[
	\frac{p(\zeta_i)}{\zeta_i}
	=\int_0^1 p'(t\zeta_i)\dd t
	=\int_0^1\prod_{j=1}^{n-1}
	\left(1-t\frac{\zeta_i}{\zeta_j}\right)\dd t .
	\]
	The factor with $j=i$ is $1-t$. For $j\ne i$ we have
	$\zeta_i/\zeta_j=\omega_j/\omega_i$, which gives \eqref{secants}.
\end{proof}

For $i=1$ the integral in \eqref{secants} is a symmetric
multi-affine polynomial in $\omega_2,\ldots,\omega_{n-1}$,
all of which lie in the closed unit disk.
In \sect{sec:end} we apply the Grace--Walsh--Szeg\H{o}
coincidence theorem~\cite[Theorem~1.1]{BB09} and determine when the modulus of the
integral can be as small as $1/n$.

\begin{lem}\label{intro:small}
	Let $3\le n\le7$. If $n|p(\zeta_1)|\le|\zeta_1|$, then
	$\omega_2=\cdots=\omega_{n-1}=1$, except possibly when
	\begin{equation}\label{intro:seven}
		n=7,\qquad
		\omega_2=\cdots=\omega_6=e^{i\pi/3}
		\quad\text{or}\quad
		\omega_2=\cdots=\omega_6=e^{-i\pi/3}.
	\end{equation}
\end{lem}

For $n=8$, replacing all six ratios by a single point of the
disk no longer gives the lower bound $1/8$. We keep two ratios
separate. Part~(i) of the next lemma identifies a pair with a
sufficiently large angle between them. Part~(ii) gives the
required lower bound after a change of critical point.
We prove both parts in \sect{sec:eight}.

\begin{lem}\label{orientation}
	Let $n=8$.
	\begin{itemize}
		\item[(i)] Suppose $8|p(\zeta_1)|\le|\zeta_1|$ and at least two
		critical points are distinct. After conjugation if necessary,
		$0<\arg\omega_i<\pi$ for $2\le i\le7$. Moreover,
		\begin{equation}\label{intro:angle}
			|\omega_3|>\frac89,\qquad
			\cos(\theta/2)<0.906,\qquad
			\theta=\max_{2\le i\le7}\arg\omega_i .
		\end{equation}
		
		\item[(ii)] Let $u_1,u_2$ be nonzero complex numbers with
		$|u_1|,|u_2|\le9/8$ and $\Ima u_1\le0\le\Ima u_2$.
		If the smaller angle $\theta$ between $u_1$ and $u_2$ satisfies
		$\cos(\theta/2)\le0.906$, then for $|u_3|,\ldots,|u_6|\le1$,
		\begin{equation}\label{intro:pair}
			\left|\int_0^1(1-t)
			\prod_{j=1}^{6}(1-tu_j)\dd t\right|>\frac18 .
		\end{equation}
	\end{itemize}
\end{lem}

For $n\ge9$ we need an upper bound for each $x_i$ and a
lower bound for the sum of the $x_i$ with the largest term
counted twice. The upper bound follows from an area identity
in \sect{sec:area}. We prove the lower bound in
\sect{sec:inverse} by showing that its failure would allow $f$
to extend across $1$.

\begin{prop}[Bounds for the Poisson kernels]\label{intro:poisson}
	For every $n\ge2$, without assuming \eqref{bad}, we have
	\begin{equation}\label{hand:base}
		x_i|\zeta_i|^2\le n\quad(1\le i\le n-1),\qquad
		\sum_{i=1}^{n-1}x_i+\max_{1\le i\le n-1}x_i\ge1 .
	\end{equation}
\end{prop}

\begin{eg}\label{eg:extremal}
	Let $p(z)=1-(1-z/n)^n$. Then
	\[
	f(w)=n\bigl(1-(1-w)^{1/n}\bigr),
	\qquad \Omega=\{z:|z-n|<n\}.
	\]
	All $n-1$ critical points coincide at $n$. Since the Green
	function of $\Omega$ with pole at $n$ is $\log(n/|z-n|)$,
	we have $x_i=1/n$ for every $i$. Consequently,
	\[
	E=0,\qquad
	\sum_{i=1}^{n-1}x_i=\frac{n-1}{n},\qquad
	\sum_{i=1}^{n-1}x_i+\max_{1\le i\le n-1}x_i=1.
	\]
	Thus the maximum term in \eqref{hand:base} cannot be omitted,
	even for the extremal polynomial.
\end{eg}

For $9\le n\le11$, we use \eqref{hand:base} to restrict the
reciprocals of the critical points. We give the common argument
in \sect{sec:three}. The proofs for $n=9$, $n=10$ and $n=11$
occupy \sect{deg9.1}, Sections~\ref{deg10.1}--\ref{deg10.9}
and Sections~\ref{deg11.1}--\ref{sec:elevenlast},
respectively.

\begin{lem}\label{intro:ranges}
	Suppose $9\le n\le11$, \eqref{bad} holds and at least two
	critical points are distinct. Then $a\ne0$ and the
	restriction in the row corresponding to $n$ holds.
	\begin{equation}\label{intro:windows}
		\begin{array}{c|c|c}
			n & \text{Necessary condition} & b\\ \hline
			9  & 1/4<v<0.70       & 1/2\\
			10 & 0.14<B<1/4       & 2/5\\
			11 & 0.025<v_x<0.055  & 9/20
		\end{array}
	\end{equation}
\end{lem}

The last column of \eqref{intro:windows} specifies where to split
the integral
\begin{equation}\label{intro:split}
	p(\zeta_i)
	=\int_0^{b/a}p'(z)\dd z
	+\int_{b/a}^{\zeta_i}p'(z)\dd z .
\end{equation}
The first integral is independent of $i$. On the second segment
the factor $1-z/\zeta_i$ vanishes at the endpoint.
We use the vanishing factor to prove the integral comparison
for $n=9$ in \sect{d9s9}, for $n=10$ in
Sections~\ref{d10s15}--\ref{d10s16}, and for $n=11$ in
\sect{d11s36}.

\begin{lem}\label{intro:comparison}
	Under the hypotheses of Lemma~\ref{intro:ranges}, choose $b$
	according to \eqref{intro:windows}. For some $1\le i\le n-1$,
	\begin{equation}\label{intro:gap}
		\left|\int_0^{b/a}p'(z)\dd z\right|
		>
		\frac{|\zeta_i|}{n}+
		\left|\int_{b/a}^{\zeta_i}p'(z)\dd z\right| .
	\end{equation}
\end{lem}

\begin{eg}\label{eg:two-segments}
	To illustrate \eqref{intro:split} before normalizing the inverse,
	take $n=9$ and $p'(z)=(1-z)^7(1+z/2)$.
	The critical points are $1$ with multiplicity seven and $-2$
	with multiplicity one. Hence $a=13/16$ and $v=63/169$.
	The first row of \eqref{intro:windows} gives $b/a=8/13$.
	At $\zeta_1=1$ the factor $(1-z)^7$ makes the second integral
	in \eqref{intro:split} particularly small. Indeed,
	\[
	p(1)=\frac{19}{144},\qquad
	0<\int_{8/13}^1 p'(z)\dd z
	\le\frac32\int_{8/13}^1(1-z)^7\dd z
	=\frac3{16}\left(\frac5{13}\right)^8<0.0001 .
	\]
	Both integrals in \eqref{intro:split} are positive, so their
	difference is greater than $19/144-0.0002>1/9$.
\end{eg}

For $12\le n\le17$ we again integrate along two segments,
now choosing the splitting point to rule out small variance.
We give the proof in \sect{sec:var}.

\begin{lem}\label{variance}
	Suppose $12\le n\le17$, \eqref{bad} holds and at least two
	critical points are distinct. Then
	\begin{equation}\label{intro:spread}
		2\left|\sum_{i=1}^{n-1}\omega_i\right|^2
		<(n-1)\sum_{i=1}^{n-1}|\omega_i|^2 .
	\end{equation}
\end{lem}

Subtracting the mean of the $\omega_i$ reduces their sum of
squared moduli by $\left|\sum_{i=1}^{n-1}\omega_i\right|^2/(n-1)$.
By \eqref{intro:spread}, the reduction is less than half the
original sum.
In Sections~\ref{sec:strong}--\ref{sec:cover} we use
\eqref{intro:spread} and bounds on the ordered moduli $|\omega_i|$
to cover the possible values of $\sum_{i=2}^{n-1}\omega_i$
by closed squares. When necessary, we subdivide the regions for
$\omega_2$ and $\omega_3$ as well. The only computer-assisted
parts of the proof are Lemma~\ref{variance} and the covering
argument for the next proposition.

\begin{prop}[Finite covering for $12\le n\le17$]\label{intro:cover}
	Let $12\le n\le17$. If \eqref{intro:spread} holds, then the
	integral in \eqref{secants} has modulus greater than $1/n$
	for at least one $i$.
\end{prop}

For $n\ge18$ we follow the inverse branch from $0$ to its
singularity at $1$, as in Goel's work~\cite{Goe26b,Goe26c}.
The starting point is a refinement of the Schwarz--Pick
inequality that takes account of the critical points.
The proof uses Jensen's formula for the derivative.

\begin{lem}\label{productder}
	Let $Y:\D\to\D$ be holomorphic, and let $\beta_1,\ldots,\beta_j$
	be critical points of $Y$, each listed at most as often as its
	multiplicity. If $1\le j\le n-1$, then
	\begin{equation}\label{intro:derivative}
		\frac{(1-|z|^2)|Y'(z)|}{1-|Y(z)|^2}
		\le n\prod_{i=1}^{j}\rho(z,\beta_i),\qquad z\in\D .
	\end{equation}
\end{lem}

\begin{proof}
	Fix $z\in\D$. If $Y'(z)=0$, there is nothing to prove.
	Otherwise, use disk automorphisms to move $z$ and $Y(z)$
	to the origin in the source and target, respectively.
	The resulting map $H(w)=\sum_{k=1}^{\infty}c_kw^k$ satisfies
	\[
	|H'(0)|=\frac{(1-|z|^2)|Y'(z)|}{1-|Y(z)|^2},
	\qquad \sum_{k=1}^{\infty}|c_k|^2\le1,
	\]
	where the second inequality follows by applying Parseval's
	identity (see~\cite[p.~211, Theorem~10.22]{Rud87}) on concentric
	circles and letting their radii tend to one. Put $r=e^{-1/n}$. Since $t r^{t-1}$ attains
	its maximum on $(0,\infty)$ at $t=n$, we have
	\[
	\frac1{2\pi}\int_0^{2\pi}|H'(re^{it})|^2\dd t
	=\sum_{k=1}^{\infty}k^2r^{2k-2}|c_k|^2
	\le n^2r^{2n-2}.
	\]
	The critical points of $H$ corresponding to $\beta_i$ have
	moduli $\rho(z,\beta_i)$. Jensen's formula for $H'$
	(see~\cite[p.~307, Theorem~15.18]{Rud87}) gives
	\[
	|H'(0)|\prod_{i=1}^{j}\frac{r}{\rho(z,\beta_i)}
	\le \exp\left(\frac1{2\pi}\int_0^{2\pi}
	\log|H'(re^{it})|\dd t\right)
	\le nr^{n-1}.
	\]
	Indeed, each omitted zero inside $|w|<r$ removes a factor
	greater than one, and each listed zero on or outside the
	circle contributes a factor at most one. The upper bound
	follows from the root mean square estimate for $H'$.
	Since $j\le n-1$ and $r<1$, we obtain
	\[
	|H'(0)|\le nr^{n-1-j}\prod_{i=1}^{j}\rho(z,\beta_i)
	\le n\prod_{i=1}^{j}\rho(z,\beta_i).
	\]
\end{proof}

By \eqref{hand:base}, every summand in $E$ is nonnegative.
A critical point outside $\Omega$ contributes one to $E$.
Thus $E<1$ places all the critical points in $\Omega$ and
allows us to apply \eqref{intro:derivative} to $Y=1-p\circ\varphi$
with $j=n-1$.

To compare $p(\zeta_i)$ with $p(\zeta_*)=1$, we integrate along
the hyperbolic geodesic from $\beta_i$ to $\beta_*$.
For $\beta_i\ne\beta_*$ the factors $\rho(z,\beta_i)$ and
$\rho(z,\beta_*)$ in \eqref{intro:derivative} vanish at opposite
endpoints.
The arithmetic--geometric mean inequality bounds the product of
the remaining $n-3$ factors by their mean square raised to the
power $(n-3)/2$. For $n\ge9$ the exponent is at least three.
In \sect{proof:cubic} we use the area identity to control the
mean square in terms of $E$ and obtain the following bound.

\begin{prop}[A cubic estimate for the critical values]\label{bridge}
	If $n\ge9$ and $E\le2/5$, then, without assuming \eqref{bad},
	\begin{equation}\label{deficit}
		\max_{1\le i\le n-1}|1-p(\zeta_i)|
		\le\frac{3E^3}{n}.
	\end{equation}
\end{prop}

The significance of $2/5$ is that $6(2/5)^2=24/25<1$.
Under \eqref{bad} we will show that $E\le2n|1-p(\zeta_1)|$.
Once $E\le2/5$, inequality \eqref{deficit} then gives
$E\le6E^3\le(24/25)E$, forcing $E=0$.

It remains to bring $E$ below the threshold $2/5$.
By \eqref{bad} and \eqref{hand:base},
\begin{equation}\label{weight}
	0\le nx_iq_i^2\le\frac{x_i|\zeta_i|^2}{n}\le1 .
\end{equation}
Summing \eqref{weight} gives
\begin{equation}\label{intro:mean}
	0\le E\le n-1-n\sum_{i=1}^{n-1}x_iq_i^2 .
\end{equation}
In \eqref{hand:base} the sum $\sum_{i=1}^{n-1}x_i$ contains no
information about the sizes of the critical values.
To recover the weights $q_i^2$, we cut the disk $|w-1|<1$
along $|w|=s$, where $0<s<1$, and work on the side containing $1$.
Only indices with $q_i>s$ can contribute there. Integrating in
$s$ gives
\begin{equation}\label{intro:layers}
	\int_0^1\sum_{\substack{1\le i\le n-1\\q_i>s}}x_i\dd(s^2)
	=\sum_{i=1}^{n-1}x_i\min\{q_i^2,1\}
	\le\sum_{i=1}^{n-1}x_iq_i^2 .
\end{equation}
In Sections~\ref{hand:inverse}--\ref{sec:strip} we estimate
$\sum_{1\le i\le n-1,\, q_i>s}x_i$ for each $s$. In \sect{sec:mean} we use
\eqref{intro:layers} to pass from the sum to the integral.

\begin{lem}\label{intro:cut}
	Let $n\ge18$ and suppose that \eqref{bad} holds. Then
	\begin{equation}\label{intro:tail}
		\sum_{i=1}^{n-1}x_iq_i^2
		>0.635+\frac{0.16}{n}
		-3\int_0^1\max_{\substack{1\le i\le n-1\\q_i>s}}x_i\dd(s^2).
	\end{equation}
\end{lem}

The role of \eqref{intro:tail} is to start an iteration.
Indeed, to deduce $E\le2/5$ directly from \eqref{intro:mean},
we would need $\sum_{i=1}^{n-1}x_iq_i^2\ge1-7/(5n)$.
Even the term $0.635+0.16/n$ in \eqref{intro:tail} falls short
of $1-7/(5n)$ for $n\ge18$.

In \sect{sec:center} we choose $\varphi$ so that
$\sum_{\zeta_i\in\Omega}x_iq_i^2\beta_i=0$ and prove
\begin{equation}\label{intro:center}
	\frac{\sum_{\zeta_i\in\Omega}x_iq_i^2|\beta_i|^2}
	{\sum_{i=1}^{n-1}x_iq_i^2}
	\le -\log\left(
	\frac{n}{n-1}\sum_{i=1}^{n-1}x_iq_i^2
	\right).
\end{equation}
A lower bound in \eqref{intro:tail} therefore gives an upper
bound for the weighted mean in \eqref{intro:center}.
We then use \eqref{intro:derivative} to bound the variation of
$p\circ\varphi$ near $0$. If $p(\zeta_i)$ lies far from
$p(\varphi(0))$, then $\beta_i$ must lie far from $0$.
The area identity bounds $x_i$ for such an index. Repeating
the comparison improves the lower bound for
$\sum_{i=1}^{n-1}x_iq_i^2$.

We develop the argument in
Sections~\ref{common:cut}--\ref{hand:sec:sum}.
For $n=18$ and $n=19$ we obtain the required bound on $E$ in
\sect{manual:eighteen} and \sect{manual:nineteen}, respectively.
For $n\ge20$ we prove the disk estimates in
Sections~\ref{sec:steps}--\ref{manual:lower} and
\ref{proof:concentration}.

\begin{prop}[Concentration for $n\ge18$]\label{intro:concentration}
	Assume \eqref{bad}.
	\begin{itemize}
		\item[(i)] If $n=18$ or $n=19$, then $E<2/5$.
		
		\item[(ii)] If $n\ge20$, then all the critical points lie in
		$\Omega$, and one can choose $\varphi$ so that
		\begin{equation}\label{intro:disk}
			\max_{1\le i\le n-1}|\beta_i|<0.60,\qquad
			\prod_{i=1}^{n-1}\rho(z,\beta_i)
			\le\left(
			\frac{|z|^2+0.06}{1+0.06|z|^2}
			\right)^{0.47(n-1)}
			\quad(z\in\D).
		\end{equation}
	\end{itemize}
\end{prop}

Figure~\ref{fig:dual-proof} summarizes the proof of
Conjecture~\ref{conj:dual-smale}. Suppose that $p'$ has at least
two distinct zeros. For $3\le n\le17$ we find a critical point
at which \eqref{bad} fails. For $n\ge18$ we show that
\eqref{bad} would force $p-1$ to have more than $n$ zeros,
counted with multiplicity.

\begin{figure}[htbp]
\centering
\begingroup
\definecolor{mapInk}{HTML}{20354A}
\definecolor{mapBlue}{HTML}{386888}
\definecolor{mapGreen}{HTML}{147368}
\definecolor{mapRust}{HTML}{A14E30}
\begin{tikzpicture}[
  font=\small, text=mapInk, line join=round,
  box/.style={align=center,rounded corners=2pt,line width=0.55pt,
    inner xsep=1.5mm,inner ysep=1.2mm,outer sep=0.3pt,
    minimum height=1.34cm},
  frameboxA/.style={box,draw=mapRust!78,fill=mapRust!4,
    minimum width=15.58cm,minimum height=1.22cm},
  leftbox/.style={box,draw=mapBlue!78,fill=mapBlue!4,minimum width=6.68cm},
  rightbox/.style={box,draw=mapGreen!80,fill=mapGreen!4,minimum width=7.50cm},
  branch/.style={rightbox,minimum width=3.60cm},
  lineA/.style={draw=mapInk!78,line width=0.55pt},
  arrowA/.style={lineA,-{Latex[length=1.65mm,width=1.35mm]}}]
  \node[frameboxA] (start) at (7.80,0)
    {\textbf{Suppose that $p'$ has at least two distinct zeros and that \eqref{bad} holds.}\\[2pt]
     $n|p(\zeta_i)|\le|\zeta_i|\qquad(1\le i\le n-1)$};
  \node[leftbox,minimum width=7.50cm] (small) at (3.75,-1.92)
    {\textbf{Cases I--IV}\quad $3\le n\le17$\\[2pt]
     Express $p(\zeta_i)/\zeta_i$ as an integral (Lemma~\ref{intro:secant}).};
  \node[rightbox] (large) at (11.85,-1.92)
    {\textbf{Case V}\quad $n\ge18$\quad (Proposition~\ref{intro:poisson})\\[2pt]
     $0\le E\le 2n|1-p(\zeta_1)|$};
  \draw[lineA] (start.south) -- (7.80,-0.94) coordinate (fork);
  \foreach \dest in {small,large}
    \draw[arrowA] (fork) -| (\dest.north);

  \node[leftbox] (one) at (3.75,-3.84)
    {\textbf{Case I}\quad $3\le n\le7$\quad (Lemma~\ref{intro:small})\\[2pt]
     Test $\zeta_1$. Only $n=7$ may require $\zeta_2$.};
  \node[leftbox] (two) at (3.75,-5.76)
    {\textbf{Case II}\quad $n=8$\quad (Lemma~\ref{orientation})\\[2pt]
     Apply \eqref{intro:pair} at a second critical point.};
  \node[leftbox] (three) at (3.75,-7.68)
    {\textbf{Case III}\quad $9\le n\le11$\\[1pt]
     Split at $b/a$ as in Lemma~\ref{intro:ranges}.\\
     Compare the two integrals by Lemma~\ref{intro:comparison}.};
  \node[leftbox] (four) at (3.75,-9.60)
    {\textbf{Case IV}\quad $12\le n\le17$\\[2pt]
     Use \eqref{intro:spread} from Lemma~\ref{variance}, then apply\\
     the finite covering in Proposition~\ref{intro:cover}.};
  \draw[lineA] (small.south) -- (3.75,-2.88) -- (0,-2.88)
    -- (0,0 |- four.west);
  \foreach \part in {one,two,three,four}{
    \draw[arrowA] (0,0 |- \part.west) -- (\part.west);
    \draw[lineA] (\part.east) -- (7.50,0 |- \part.east);
  }
  \draw[lineA] (7.50,0 |- one.east) -- (7.50,-10.56) -- (3.75,-10.56)
    coordinate (leftend);

  \node[rightbox] (mass) at (11.85,-3.84)
    {\textbf{Concentration} (Proposition~\ref{intro:concentration})\\[2pt]
     Start with the weighted bound in Lemma~\ref{intro:cut}.};
  \node[branch] (low) at (9.90,-5.76)
    {\textbf{$n=18$ or $19$}\\
     Proposition~\ref{intro:concentration}(i)\\
     $E<2/5$};
  \node[branch] (high) at (13.80,-5.76)
    {\textbf{$n\ge20$}\\
     \eqref{intro:derivative} and \eqref{intro:disk}\\
     $E<0.13$};
  \node[rightbox] (cubic) at (11.85,-7.68)
    {\textbf{Cubic estimate} (Proposition~\ref{bridge})\\[2pt]
     $0\le E\le6E^3\le\frac{24}{25}E\quad\Longrightarrow\quad E=0$};
  \node[rightbox] (zeros) at (11.85,-9.60)
    {\textbf{Count zeros with multiplicity}\\[2pt]
     By \eqref{deficit}, $p(\zeta_i)=1$ for every $i$. Hence $p-1$ has\\
     at least $(n-1)+2=n+1$ zeros.};
  \draw[arrowA] (large) -- (mass);
  \draw[lineA] (mass.south) -- (11.85,-4.80) coordinate (split);
  \coordinate (join) at (11.85,-6.72);
  \foreach \part in {low,high}{
    \draw[arrowA] (split) -| (\part.north);
    \draw[lineA] (\part.south) |- (join);
  }
  \draw[arrowA] (join) -- (cubic.north);
  \draw[arrowA] (cubic) -- (zeros);
  \node[frameboxA] (endA) at (7.80,-11.52)
    {\textbf{Contradiction}\\[2pt]
     Cases I--IV give $n|p(\zeta_i)|>|\zeta_i|$ for some $i$.
     \qquad Case V contradicts $\deg(p-1)=n$.};
  \draw[arrowA] (leftend) -- (leftend |- endA.north);
  \draw[arrowA] (zeros.south) -- (zeros.south |- endA.north);
\end{tikzpicture}
\endgroup
\par\medskip
\caption{Proof of Conjecture~\ref{conj:dual-smale} when $p'$ has at least
two distinct zeros. The four cases on the left are independent.
On the right both ranges lead to $E<2/5$, the threshold for
the cubic estimate.}
\label{fig:dual-proof}
\end{figure}

\begin{proof}[Proof of Conjecture~\ref{conj:dual-smale}]
	Assume \eqref{bad} and suppose, for a contradiction, that $p'$
	has at least two distinct zeros. In particular, $n\ge3$.
	
	\medskip
	\noindent\textbf{Case I: $3\le n\le7$. }
	If $\omega_2=\cdots=\omega_{n-1}=1$, then every critical point
	equals $\zeta_1$. Lemma~\ref{intro:small} therefore leaves only
	the exceptional case \eqref{intro:seven}. After conjugation we
	may assume $\omega_2=\cdots=\omega_6=e^{i\pi/3}$.
	At $\zeta_1$, formula \eqref{secants} gives
	\[
	\frac{p(\zeta_1)}{\zeta_1}
	=\int_0^1(1-t)(1-te^{i\pi/3})^5\dd t
	=\frac{e^{-i\pi/3}}7 .
	\]
	Thus equality holds in \eqref{bad} at $\zeta_1$.
	At $\zeta_2$, however, \eqref{secants} gives
	\[
	\left|\frac{p(\zeta_2)}{\zeta_2}\right|
	=\left|\int_0^1(1-t)^5(1-te^{-i\pi/3})\dd t\right|
	=\left|\frac16-\frac{e^{-i\pi/3}}{42}\right|
	=\frac{\sqrt{43}}{42}>\frac17 ,
	\]
	contrary to \eqref{bad}.
	
	\medskip
	\noindent\textbf{Case II: $n=8$. }
	By Lemma~\ref{orientation}(i), we may assume that
	$0<\arg\omega_i<\pi$ for $2\le i\le7$.
	Choose $j$ with $\arg\omega_j=\theta$ as in \eqref{intro:angle}.
	We evaluate \eqref{secants} at $\zeta_k$, where
	\[
	k=\begin{cases}
		2,&j\ne2,\\
		3,&j=2.
	\end{cases}
	\]
	The choice of $k$ ensures that every index outside $\{1,j,k\}$
	is greater than $k$. Hence four of the six ratios in
	\eqref{secants} have modulus at most one. For the other two put
	\[
	u_1=\frac1{\omega_k},\qquad
	u_2=\frac{\omega_j}{\omega_k}.
	\]
	By \eqref{intro:angle},
	\[
	|u_1|,|u_2|\le\frac1{|\omega_k|}
	\le\frac1{|\omega_3|}<\frac98 .
	\]
	Moreover, $\arg u_1=-\arg\omega_k<0$ and
	$\arg u_2=\theta-\arg\omega_k\ge0$. The smaller angle between
	$u_1$ and $u_2$ is therefore $\theta$, as illustrated in
	Figure~\ref{fig:ovangles}. By \eqref{intro:angle} and
	\eqref{intro:pair}, the integral in \eqref{secants} at $\zeta_k$
	has modulus greater than $1/8$, contradicting \eqref{bad}.
	
	\begin{figure}[htbp]
		\centering
		\begingroup
		\definecolor{inkA}{HTML}{183551}
		\definecolor{blueA}{HTML}{175E92}
		\definecolor{tealA}{HTML}{007970}
		\definecolor{warmA}{HTML}{AE481F}
		
		\begin{tikzpicture}[
			font=\small,
			>=Latex,
			axis/.style={
				->,inkA!55,line width=0.45pt
			},
			ray/.style={
				line width=1.1pt,line cap=round
			},
			disc/.style={
				draw=inkA!45,fill=inkA!3,line width=0.5pt
			}]
			
			\begin{scope}[scale=1.68]
				\draw[disc] (0,0) circle (1);
				
				\fill[blueA!10]
				(0,0)--(0:0.52)
				arc(0:85:0.52)--cycle;
				
				\draw[axis] (-1.18,0)--(1.33,0)
				node[below,inkA] {$\R$};
				\draw[axis] (0,-1.11)--(0,1.22);
				
				\draw[blueA!85,->,line width=0.65pt]
				(0:0.52) arc(0:85:0.52);
				
				\draw[blueA,ray] (0,0)--(1,0);
				\draw[tealA,ray] (0,0)--(85:0.92);
				\draw[warmA,ray] (0,0)--(30:0.96);
				
				\fill[inkA] (0,0) circle(1.1pt)
				node[below left] {$0$};
				
				\fill[blueA] (1,0) circle(1.55pt)
				node[below left] {$1$};
				
				\fill[tealA] (85:0.92) circle(1.55pt);
				\node[tealA,above right,inner sep=1pt]
				at (85:1.04) {$\omega_j$};
				
				\fill[warmA] (30:0.96) circle(1.55pt);
				\node[warmA,above right,inner sep=1pt]
				at (30:1.055) {$\omega_k$};
				
				\node[blueA] at (61:0.33) {$\theta$};
				
				\node[inkA,fill=white,inner sep=1.4pt]
				at (-126:1) {$|z|=1$};
			\end{scope}
			
			\draw[inkA,-{Latex[length=2mm]},line width=0.65pt]
			(2.65,0)--(4.95,0)
			node[midway,above=4pt] {$z\mapsto z/\omega_k$};
			
			\begin{scope}[shift={(7.6,0)},scale=1.68]
				\draw[disc] (0,0) circle (1.125);
				\draw[inkA!52,densely dashed] (0,0) circle (1);
				
				\fill[blueA!10]
				(0,0)--(-30:0.55)
				arc(-30:55:0.55)--cycle;
				
				\draw[axis] (-1.25,0)--(1.36,0)
				node[below,inkA] {$\R$};
				\draw[axis] (0,-1.20)--(0,1.25);
				
				\draw[blueA,->,line width=0.65pt]
				(-30:0.55) arc(-30:55:0.55);
				
				\draw[blueA,ray] (0,0)--(-30:1.04167);
				\draw[tealA,ray] (0,0)--(55:0.95833);
				\draw[warmA,ray,densely dotted] (0,0)--(1,0);
				
				\fill[inkA] (0,0) circle(1.1pt)
				node[below left] {$0$};
				
				\fill[blueA] (-30:1.04167) circle(1.55pt);
				\node[blueA,below right,inner sep=1pt]
				at (-30:1.16) {$1/\omega_k$};
				
				\fill[tealA] (55:0.95833) circle(1.55pt);
				\node[tealA,above right,inner sep=1pt]
				at (55:1.145) {$\omega_j/\omega_k$};
				
				\fill[warmA] (1,0) circle(1.55pt)
				node[above left] {$1$};
				
				\node[blueA] at (24:0.33) {$\theta$};
				
				\node[inkA,fill=white,inner sep=1.4pt]
				at (-131:1.125) {$|z|=9/8$};
			\end{scope}
			
		\end{tikzpicture}
		\endgroup
		
		\caption{Changing the critical point for $n=8$. The rays
			through $1$ and $\omega_j$ enclose the ray through $\omega_k$.
			Division by $\omega_k$ sends that ray to the positive real axis.
			The dashed circle on the right is the unit circle.}
		\label{fig:ovangles}
	\end{figure}
	
	\medskip
	\noindent\textbf{Case III: $9\le n\le11$. }
	Lemma~\ref{intro:ranges} gives $a\ne0$ and the restriction
	on $v$, $B$ or $v_x$ in \eqref{intro:windows}.
	Choose $b$ from the row for $n$ and $i$ as in
	Lemma~\ref{intro:comparison}. Applying the reverse triangle
	inequality to \eqref{intro:split} and then using \eqref{intro:gap},
	we obtain
	\[
	|p(\zeta_i)|
	\ge\left|\int_0^{b/a}p'(z)\dd z\right|
	-\left|\int_{b/a}^{\zeta_i}p'(z)\dd z\right|
	>\frac{|\zeta_i|}{n},
	\]
	contrary to \eqref{bad}.
	
	\medskip
	\noindent\textbf{Case IV: $12\le n\le17$. }
	Lemma~\ref{variance} gives \eqref{intro:spread}.
	By Proposition~\ref{intro:cover}, the integral in \eqref{secants}
	has modulus greater than $1/n$ for some $i$.
	Consequently $n|p(\zeta_i)|>|\zeta_i|$, contrary to \eqref{bad}.
	
	\medskip
	\noindent\textbf{Case V: $n\ge18$. }
	We first use Proposition~\ref{intro:poisson} to bound $E$
	in terms of a single critical value.
	Choose $k$ so that $x_k=\max_{1\le i\le n-1}x_i$.
	The first inequality in \eqref{hand:base} gives
	$1\ge x_k|\zeta_k|^2/n$. Since $|\zeta_i|\ge|\zeta_1|$
	for all $i$, the second inequality in \eqref{hand:base} gives
	\begin{align*}
		n-E
		&=1+\sum_{i=1}^{n-1}\frac{x_i|\zeta_i|^2}{n}\\
		&\ge\frac{x_k|\zeta_k|^2}{n}
		+\sum_{i=1}^{n-1}\frac{x_i|\zeta_i|^2}{n}\\
		&\ge\frac{|\zeta_1|^2}{n}
		\left(x_k+\sum_{i=1}^{n-1}x_i\right)
		\ge\frac{|\zeta_1|^2}{n}.
	\end{align*}
	In particular, $|\zeta_1|\le n$. By \eqref{bad},
	$|p(\zeta_1)|\le|\zeta_1|/n\le1$. Hence
	\begin{equation}\label{intro:linear}
		0\le E\le n\left(1-\frac{|\zeta_1|^2}{n^2}\right)
		\le n\bigl(1-|p(\zeta_1)|^2\bigr)
		\le 2n|1-p(\zeta_1)|,
	\end{equation}
	where the last inequality follows from
	$1-|w|^2\le2(1-|w|)\le2|1-w|$ for $|w|\le1$.
	
	We now prove $E<2/5$. Proposition~\ref{intro:concentration}(i)
	settles $n=18$ and $n=19$. For $n\ge20$, choose $\varphi$
	as in Proposition~\ref{intro:concentration}(ii) and put
	$Y=1-p\circ\varphi$. Then $Y$ maps $\D$ into $\D$,
	$Y(\beta_*)=0$ and $Y(\beta_1)=1-p(\zeta_1)$.
	Since $\varphi$ is conformal, the critical points of $Y$
	are $\beta_1,\ldots,\beta_{n-1}$, with multiplicities preserved.
	Combining \eqref{intro:derivative} and \eqref{intro:disk}
	and using $1-|Y(z)|^2\le1$, we obtain, for $|z|=s$,
	\begin{equation}\label{intro:radial}
		|Y'(z)|\le\frac{n}{1-s^2}
		\left(\frac{s^2+0.06}{1+0.06s^2}\right)^{0.47(n-1)} .
	\end{equation}

	We integrate \eqref{intro:radial} along the two segments
	from $\beta_*$ to $0$ and from $0$ to $\beta_1$, as shown in
	Figure~\ref{fig:ovradii}. Both segments have length less than
	$0.60$ by \eqref{intro:disk}. Since the fraction in
	\eqref{intro:radial} increases with $s$, we have
	\begin{equation}\label{intro:splitbounds}
		\frac{s^2+0.06}{1+0.06s^2}<
		\begin{cases}
			0.31,&0\le s\le0.50,\\
			0.42,&0.50<s\le0.60.
		\end{cases}
	\end{equation}
	For $n=20$, replacing the fraction by $0.42$ throughout
	would give an upper bound for $E$ of
	\[
	4\cdot20^2\arctanh(0.60)\,0.42^{0.47\cdot19}>\frac25 .
	\]
	We therefore split the integral at $s=0.50$ and use
	\eqref{intro:splitbounds} together with
	\[
	\int_0^{0.50}\frac{\dd s}{1-s^2}<0.55,\qquad
	\int_{0.50}^{0.60}\frac{\dd s}{1-s^2}<0.15 .
	\]
	Adding the contributions of the two segments in
	\eqref{intro:radial} and applying \eqref{intro:linear}, we obtain
	\begin{equation}\label{intro:radialsum}
		E \le2n|Y(\beta_1)-Y(\beta_*)|
		\le4n^2\left(0.55\cdot0.31^{0.47(n-1)}
		+0.15\cdot0.42^{0.47(n-1)}\right).
	\end{equation}
	For $n=20$ the exponent is $893/100$. Raising both sides
	to the hundredth power verifies
	\[
	0.31^{893/100}<0.000029,\qquad
	0.42^{893/100}<0.000433.
	\]
	Thus the right-hand side of \eqref{intro:radialsum} is less
	than $1600(0.55\cdot0.000029+0.15\cdot0.000433)=0.12944<0.13$.
	For $c\in\{0.31,0.42\}$ and $n\ge20$,
	\[
	\frac{(n+1)^2c^{0.47n}}{n^2c^{0.47(n-1)}}
	\le\left(\frac{21}{20}\right)^2 0.42^{0.47}<1 .
	\]
	Thus \eqref{intro:radialsum} gives $E<2/5$ for all $n\ge20$.
	
	\begin{figure}[htbp]
		\centering
		\begingroup
		\definecolor{inkA}{HTML}{183551}
		\definecolor{blueA}{HTML}{175E92}
		\definecolor{tealA}{HTML}{007970}
		\definecolor{warmA}{HTML}{AE481F}
		
		\begin{tikzpicture}[
			font=\small,
			>=Latex,
			axis/.style={
				->,inkA!65,line width=0.48pt
			},
			point/.style={
				circle,fill=inkA,inner sep=1.4pt
			}]
			
			\begin{scope}[scale=2.75]
				\filldraw[fill=warmA!11,draw=warmA!75]
				(0,0) circle(0.60);
				
				\filldraw[fill=blueA!7,draw=blueA!65]
				(0,0) circle(0.50);
				
				\draw[blueA,line width=1.45pt]
				(138:0.5)--(0,0)--(23:0.5);
				
				\draw[warmA,line width=1.45pt]
				(138:0.575)--(138:0.5)
				(23:0.5)--(23:0.56);
				
				\draw[blueA,->,line width=1.0pt]
				(138:0.41)--(138:0.21);
				
				\draw[blueA,->,line width=1.0pt]
				(23:0.16)--(23:0.37);
				
				\node[point,label=below:$0$] at (0,0) {};
				\node[point,label=above left:$\beta_*$]
				at (138:0.575) {};
				\node[point,label=above right:$\beta_1$]
				at (23:0.56) {};
				
				\draw[blueA!80]
				(-135:0.50)--(-0.54,-0.54)--(-0.66,-0.54)
				node[left,blueA] {$0.50$};
				
				\draw[warmA!85]
				(-56:0.60)--(0.44,-0.64)--(0.53,-0.64)
				node[right,warmA] {$0.60$};
			\end{scope}
			
			\begin{scope}[shift={(3.72,-1.35)},x=8.8cm,y=6.9cm]
				\fill[blueA!7]
				(0,0) rectangle (0.50,0.31);
				
				\fill[warmA!11]
				(0.50,0) rectangle (0.60,0.42);
				
				\draw[axis] (-0.012,0)--(0.658,0)
				node[right,inkA] {$s$};
				\draw[axis] (0,-0.01)--(0,0.485);
				
				\draw[blueA,densely dashed]
				(0.50,0)--(0.50,0.31);
				
				\draw[warmA,densely dashed]
				(0,0.42)--(0.50,0.42)
				(0.60,0.42)--(0.60,0);
				
				\draw[blueA,line width=0.9pt]
				(0,0.31)--(0.50,0.31);
				
				\draw[warmA,line width=0.9pt]
				(0.50,0.31)--(0.50,0.42)--(0.60,0.42);
				
				\draw[tealA,line width=1.17pt,
				domain=0:0.6,samples=60]
				plot (\x,{(\x*\x+0.06)/(1+0.06*\x*\x)});
				
				\node[tealA] at (0.226,0.208)
				{$\dfrac{s^2+0.06}{1+0.06s^2}$};
				
				\node[below left,inkA] at (0,0) {$0$};
				\node[left,blueA] at (0,0.31) {$0.31$};
				\node[left,warmA] at (0,0.42) {$0.42$};
				\node[below,blueA] at (0.50,0) {$0.50$};
				\node[below,warmA] at (0.60,0) {$0.60$};
			\end{scope}
			
		\end{tikzpicture}
		\endgroup
		
		\caption{Estimating $|Y(\beta_1)-Y(\beta_*)|$ via the origin.
			The colors on the two segments correspond to the bounds
			$0.31$ and $0.42$ in \eqref{intro:splitbounds}.}
		\label{fig:ovradii}
	\end{figure}
	
	We have now proved $E<2/5$ for every $n\ge18$.
	We can therefore apply Proposition~\ref{bridge}.
	Combining \eqref{deficit} at $\zeta_1$ with \eqref{intro:linear}
	gives
	\[
	0\le E\le2n|1-p(\zeta_1)|\le6E^3
	\le6\left(\frac25\right)^2E=\frac{24}{25}E .
	\]
	It follows that $E=0$. By \eqref{deficit}, $p(\zeta_i)=1$
	for every $i$. If $\zeta$ is a zero of $p'$ of multiplicity
	$d$, then $\zeta$ is a zero of $p-1$ of multiplicity $d+1$.
	Thus two or more distinct zeros of $p'$ would give at least
	$(n-1)+2=n+1$ zeros of $p-1$, counted with multiplicity.
	Since $\deg(p-1)=n$, we have a contradiction.
	
	\medskip
	\noindent\textbf{Equality. }
	Cases~I--V show that the maximum in
	\eqref{eq:dual-smale-conjecture} is strictly greater than $1/n$
	whenever $p'$ has at least two distinct zeros.
	It remains to consider polynomials with a single distinct
	critical point, including all polynomials with $n=2$.
	Since $p'(0)=1$, we can write the critical point as $1/c$
	with $c\ne0$. Factoring $p'$ and integrating from $0$ gives
	\begin{equation}\label{intro:extremal}
		p'(z)=(1-cz)^{n-1},\qquad
		p(z)=\frac{1-(1-cz)^n}{nc}.
	\end{equation}
	Conversely, for every $c\ne0$, the polynomial in
	\eqref{intro:extremal} satisfies $p(1/c)/(1/c)=1/n$ at its
	unique critical point. Hence equality in
	\eqref{eq:dual-smale-conjecture} holds precisely for the
	polynomials in \eqref{intro:extremal}.
\end{proof}
\subsection{Organization of the paper}

In \sect{sec:four} we give a proof of Smale's mean value
theorem and show that the constant $4$ is sharp even for
polynomials with real coefficients.

The rest of the paper is devoted to the dual Smale mean
value conjecture. Sections~\ref{sec:end} and~\ref{sec:eight}
deal with $3\le n\le7$ and $n=8$, respectively.
In Sections~\ref{sec:area} and~\ref{sec:inverse} we establish
the two bounds for the Poisson kernels in
Proposition~\ref{intro:poisson}, which play a central role
in the proof for $n\ge9$.

Section~\ref{sec:three} develops the estimates common to
$9\le n\le11$. We then treat $n=9$ in \sect{deg9.1},
$n=10$ in Sections~\ref{deg10.1}--\ref{deg10.9}, and
$n=11$ in Sections~\ref{deg11.1}--\ref{sec:elevenlast}.

We next turn to $n\ge18$.
Sections~\ref{common:cut}--\ref{sec:power} introduce strip
coordinates and develop the centering argument.
In Sections~\ref{hand:inverse}--\ref{sec:mean} we prove
Lemma~\ref{intro:cut}. Sections~\ref{hand:sec:center}--%
\ref{manual:eighteen} are devoted to the proof of
Proposition~\ref{intro:concentration}.
In \sect{sec:close} we establish the cubic estimate in
Proposition~\ref{bridge}, completing the analytic argument.

Finally, we return to $12\le n\le17$, the only cases in
which we use computer assistance.
Section~\ref{sec:var} establishes the variance bound in
Lemma~\ref{variance}. In Sections~\ref{sec:strong}--%
\ref{sec:sum} we derive bounds on the critical radii and
the distribution of the critical values.
Sections~\ref{sec:sym}--\ref{sec:cover} complete the proof
of Proposition~\ref{intro:cover} and describe the finite
verification in detail.

\subsection{Acknowledgments and AI tools disclosure}

This work was supported by the China Scholarship Council.

ChatGPT 6.1  was used for English-language editing and proofreading, and as an
exploratory tool for discussing possible approaches to selected parts of
the argument.  The mathematical arguments and proofs in the original manuscript were
independently developed, checked, and written by the author.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Proofs of Theorems~\ref{thm:smale} and~\ref{thm:smale-optimal}}
\label{sec:four}

Both proofs make use of the rational functions
\[
u(z)=\frac{1-z}{1+z},
\qquad
\kappa(z)=1-u(z)^2=\frac{4z}{(1+z)^2}.
\]
Throughout this section, a holomorphic function $f$ is said to
be normalized if $f(0)=0$ and $f'(0)=1$.

\begin{proof}[Proof of Theorem~\ref{thm:smale}]
	Choose a critical point $\zeta$ of $p$ such that
	\[
	|p(\zeta)|=\min_{p'(\eta)=0}|p(\eta)|.
	\]
	We may assume that $p(\zeta)\ne0$, since otherwise
	\eqref{eq:smale} is immediate. Consider the rational function
	\[
	R(z)=\frac{p(\zeta\kappa(z))}{p(\zeta)}.
	\]
	The only critical values of $\kappa$ are $1$ and $\infty$.
	Consequently, every finite critical value of $R$ is either
	$1$ or $p(\eta)/p(\zeta)$ for some critical point $\eta$ of $p$.
	By the choice of $\zeta$, the open unit disk contains no
	critical value of $R$.
	
	For every $w\in\D$, the fiber $R^{-1}(w)$ consists of
	$\deg R$ distinct points on the Riemann sphere. The local
	inverse branches at those points exhaust the inverse image of
	a sufficiently small disk about $w$. Thus $R$ is a covering
	over $\D$. Since $\D$ is simply connected, each component of
	$R^{-1}(\D)$ maps conformally onto $\D$.
	In particular, the inverse branches of $R$ taking $0$ to $0$
	and $\infty$, respectively, are defined on $\D$ and have
	disjoint images.
	
	Let $h$ denote the inverse branch fixing the origin. Since
	$\kappa(1/z)=\kappa(z)$, we have $R(1/z)=R(z)$, and hence
	the inverse branch taking $0$ to $\infty$ is $1/h$. Moreover,
	differentiating $R(h(w))=w$ at $w=0$ gives
	\begin{equation}\label{four:inverse}
		h'(0)=\frac{1}{R'(0)}
		=\frac{p(\zeta)}{4\zeta}.
	\end{equation}
	Thus it suffices to prove that $|h'(0)|<1$.
	
	The strict inequality follows from an area comparison.
	Since $-1$ is a pole of $R$, there is a disk centered at
	$-1$ on which $|R|>1$. In particular, both $h(\D)$ and
	$(1/h)(\D)$ omit this disk. Denote its area by $\delta>0$.
	
	For a function $F$ with Laurent expansion
	$F(w)=\sum_{j=-\infty}^{\infty}b_jw^j$ in an annulus
	containing the circle $|w|=r$, termwise integration gives
	\begin{equation}\label{four:area}
		\frac{1}{2\ii}
		\int_{|w|=r}\overline{F(w)}F'(w)\dd w
		=\pi\sum_{j=-\infty}^{\infty}j|b_j|^2r^{2j}.
	\end{equation}
	For a positively oriented Jordan curve, Green's formula gives
	$\frac1{2\ii}\int\bar z\dd z=\operatorname{area}(\text{interior})$,
	since $\Rea(\bar z\dd z)=\frac12\dd|z|^2$ and
	$\Ima(\bar z\dd z)=x\dd y-y\dd x$ for $z=x+\ii y$.
	For $F=h$ the curve in \eqref{four:area} has positive
	orientation. In particular,
	\[
	\operatorname{area}(h(r\D))
	\ge\pi|h'(0)|^2r^2.
	\]
	For $F=1/h$, the image of the circle $|w|=r$ is traversed
	clockwise around the bounded complement of $(1/h)(r\D)$.
	The left-hand side of \eqref{four:area} is therefore the
	negative of the area of that complement. Since $h$ is univalent
	and $h(0)=0$, the principal part of $1/h$ at the origin is
	$1/(h'(0)w)$. Applying \eqref{four:area} to $1/h$ yields
	\[
	\operatorname{area}\bigl(\C\setminus(1/h)(r\D)\bigr)
	\le\frac{\pi}{|h'(0)|^2r^2}.
	\]
	Now $h(r\D)$ and the omitted disk of area $\delta$ are
	disjoint subsets of $\C\setminus(1/h)(r\D)$. Hence
	\[
	\begin{aligned}
		\pi|h'(0)|^2r^2+\delta
		&\le\operatorname{area}(h(r\D))+\delta\\
		&\le\operatorname{area}
		\bigl(\C\setminus(1/h)(r\D)\bigr)\\
		&\le\frac{\pi}{|h'(0)|^2r^2}.
	\end{aligned}
	\]
	Letting $r\uparrow1$, we obtain
	\[
	\pi|h'(0)|^2+\delta
	\le\frac{\pi}{|h'(0)|^2}.
	\]
	Since $\delta>0$, we have $|h'(0)|<1$. By
	\eqref{four:inverse},
	\[
	\left|\frac{p(\zeta)}{\zeta}\right|
	=4|h'(0)|<4,
	\]
	which proves \eqref{eq:smale}.
	
	We conclude by showing that $K(n)<4$ for each fixed $n\ge2$,
	as asserted in \eqref{eq:smale-bounds}. The strict inequality
	in \eqref{eq:smale} alone does not exclude the possibility
	that the supremum is $4$.
	
	Let $(p_k)$ be a maximizing sequence for $K(n)$. Since the
	substitution $p_k(z)\mapsto p_k(tz)/t$, with $t>0$, preserves
	all critical quotients, we may assume that
	\[
	\min_{p_k'(\zeta)=0}|\zeta|=1.
	\]
	Write
	\[
	p_k'(z)=\prod_{j=1}^{n-1}(1-\alpha_{k,j}z),
	\qquad
	\max_{1\le j\le n-1}|\alpha_{k,j}|=1.
	\]
	Passing to a subsequence, we may assume that
	$\alpha_{k,j}\to\alpha_j$ for every $1\le j\le n-1$.
	It follows that $p_k$ converges locally uniformly to the
	normalized polynomial $p$ determined by
	\[
	p'(z)=\prod_{j=1}^{n-1}(1-\alpha_jz).
	\]
	Since $\max_{1\le j\le n-1}|\alpha_j|=1$, the limit polynomial
	$p$ is nonlinear, although its degree may be smaller than $n$.
	
	By \eqref{eq:smale}, there is an index $j$ with $\alpha_j\ne0$
	such that $\zeta=1/\alpha_j$ satisfies
	\[
	\left|\frac{p(\zeta)}{\zeta}\right|<4.
	\]
	For $\zeta_k=1/\alpha_{k,j}$, we have $p_k'(\zeta_k)=0$
	and $\zeta_k\to\zeta$. Consequently,
	\[
	\begin{aligned}
		K(n)
		&=\lim_{k\to\infty}\min_{p_k'(\eta)=0}
		\left|\frac{p_k(\eta)}{\eta}\right|\\
		&\le\lim_{k\to\infty}
		\left|\frac{p_k(\zeta_k)}{\zeta_k}\right|
		=\left|\frac{p(\zeta)}{\zeta}\right|<4.
	\end{aligned}
	\]
\end{proof}

For completeness, the monotonicity used in \eqref{eq:smale-constant}
also follows by adjoining one critical point. Given a normalized
$p$ with leading term $a_nz^n$, let
\[
 q_\varepsilon(z)=\int_0^z(1-\varepsilon t)p'(t)\dd t,
 \qquad \varepsilon>0.
\]
At every critical point of $p$ the quotient for $q_\varepsilon$
tends to the quotient for $p$. At the additional critical point,
\[
 \varepsilon q_\varepsilon(1/\varepsilon)
 =\int_0^1(1-t)p'(t/\varepsilon)\dd t
 =\frac{a_n}{n+1}\varepsilon^{1-n}+O(\varepsilon^{2-n}).
\]
Its modulus tends to infinity. Taking the limit of the minimum
over the critical points and then the supremum over $p$ gives
$K(n+1)\ge K(n)$.

\begin{proof}[Proof of Theorem~\ref{thm:smale-optimal}]
	Fix $0<c<4$. In view of \eqref{eq:smale-constant}, it suffices
	to construct a normalized nonlinear polynomial $p$ with real
	coefficients such that
	\begin{equation}\label{four:target}
		|p(\zeta)|>c|\zeta|
		\qquad\text{whenever }p'(\zeta)=0.
	\end{equation}
	
	Following the reduction of Jatar and Ng~\cite{JN26b} used by
	Goel~\cite{Goe26a}, we first construct a normalized holomorphic
	function satisfying the desired inequality on a suitable
	compact set. We then pass to a polynomial by approximation.
	The main difficulty in the approximation is to control the
	additional critical points that may arise outside the compact
	set.
	
	More precisely, we seek a closed Jordan domain $K_0$ containing
	the origin in its interior and a normalized function $f$
	holomorphic on a neighborhood of $K_0$ such that
	\begin{equation}\label{four:compact}
		\begin{aligned}
			\min_{z\in\partial K_0}|f(z)|
			&>c\max_{z\in K_0}|z|,\\
			|f(z)|&>c|z|
			\qquad(z\in K_0,\ f'(z)=0).
		\end{aligned}
	\end{equation}
	We also require $K_0$ to be invariant under conjugation and
	$f(\bar z)=\overline{f(z)}$ so that the approximating
	polynomials can be chosen with real coefficients.
	
	\medskip
	\noindent\textbf{Step 1: Construction of a univalent map $W$.}
	The first ingredient is a univalent function $W$ on $\D$
	with $W(0)=0$ and $W'(0)$ arbitrarily close to $4$.
	In addition, we want $W$ to have the same boundary value $1$
	at all the roots of $z^m=-1$, where $m$ is a sufficiently
	large even integer.
	
	Let $m\ge2$ be even. In the right half-plane, define $H$ by
	\begin{equation}\label{four:H}
		H(w)^{m^2}
		=w^{m^2-m}
		\prod_{\beta^m=-1}
		\frac{w-u(\beta)}{1-u(\beta)},
		\qquad H(1)=1.
	\end{equation}
	Since $m$ is even, none of the roots $\beta$ equals $-1$.
	The numbers $u(\beta)$ are purely imaginary and occur in
	conjugate pairs. In particular, the right-hand side of
	\eqref{four:H} has no zeros in the right half-plane.
	
	Taking principal logarithms of $w$ and $w-u(\beta)$, we obtain
	\[
	\Ima\log H(w)
	=\left(1-\frac1m\right)\arg w
	+\frac1{m^2}\sum_{\beta^m=-1}\arg(w-u(\beta)).
	\]
	Since all the arguments belong to $(-\pi/2,\pi/2)$ and
	the coefficients sum to one, we have
	\[
	|\Ima\log H(w)|<\frac{\pi}{2}.
	\]
	Moreover, logarithmic differentiation of \eqref{four:H} gives
	\[
	\frac{H'(w)}{H(w)}
	=\left(1-\frac1m\right)\frac1w
	+\frac1{m^2}\sum_{\beta^m=-1}\frac1{w-u(\beta)}.
	\]
	Every term on the right-hand side has positive real part.
	Hence, for any two distinct points $w_1,w_2$ in the right
	half-plane,
	\[
	\Rea\frac{\log H(w_2)-\log H(w_1)}{w_2-w_1}
	=\int_0^1\Rea\frac{H'}{H}
	\bigl((1-t)w_1+tw_2\bigr)\dd t>0.
	\]
	Thus $\log H$ is univalent. Since the exponential function
	is injective on the strip $|\Ima w|<\pi/2$, the function $H$
	is univalent and maps the right half-plane into itself.
	
	We now define
	\[
	W(z)=1-\left(
	\frac{(m+1)H(u(z))}{m+H(u(z))}
	\right)^2.
	\]
	The fractional linear map $w\mapsto(m+1)w/(m+w)$ maps the
	right half-plane into itself, and squaring is injective there.
	It follows that $W$ is univalent on $\D$. Since $u(0)=1$
	and $H(1)=1$, we have $W(0)=0$. Furthermore,
	\eqref{four:H} gives
	\begin{equation}\label{four:limits}
		\lim_{\substack{z\to\beta\\z\in\D}}W(z)=1
		\qquad(\beta^m=-1).
	\end{equation}
	
	For $\Rea w>0$, we have $|w|<|m+w|$, and hence
	$\|W\|_\infty\le1+(m+1)^2$. To compute $W'(0)$, observe that
	\[
	\sum_{\beta^m=-1}\frac1{1-u(\beta)}
	=\frac12\sum_{\beta^m=-1}(1+\beta^{-1})
	=\frac m2.
	\]
	Evaluating the logarithmic derivative of $H$ at $1$ yields
	\[
	H'(1)=1-\frac1m+\frac1{2m}
	=1-\frac1{2m}.
	\]
	Consequently,
	\begin{equation}\label{four:W}
		\|W\|_\infty\le1+(m+1)^2,
		\qquad
		W'(0)=\frac{4mH'(1)}{m+1}
		=\frac{4m-2}{m+1}.
	\end{equation}
	In particular, $W'(0)\to4$ as $m\to\infty$.

	\medskip
	\noindent\textbf{Step 2: The critical points and critical values
		of $f$.}
	We next construct a normalized holomorphic function $f$ on
	$W(\D)$ whose critical points are close to $1$ and whose
	critical values have moduli close to or greater than $4$.
	
	Define
	\[
	S(z)=\frac{(4m^4)^{1/m}z}{(1+z^m)^{2/m}},
	\qquad S'(0)=(4m^4)^{1/m},
	\]
	where the branch of $(1+z^m)^{2/m}$ is chosen to equal $1$
	at the origin. For a positive integer $N$, define $f$ by
	\begin{equation}\label{four:f}
		f(W(z))=\frac{W'(0)}{S'(0)}
		\int_0^{S(z)}
		\left(1+\frac{t^m}{N}\right)^N\dd t,
		\qquad z\in\D.
	\end{equation}
	Since $W$ is univalent, \eqref{four:f} defines a holomorphic
	function on $W(\D)$. The factor $W'(0)/S'(0)$ ensures that
	$f'(0)=1$. Moreover, $f(0)=0$, and the functions $W$, $S$
	and $f$ commute with conjugation.
	
	A direct calculation gives
	\begin{equation}\label{four:S}
		S(z)^m=m^4\kappa(z^m),
		\qquad
		S'(z)=\frac{S'(0)(1-z^m)}
		{(1+z^m)^{1+2/m}}.
	\end{equation}
	In particular, $S'$ has no zeros in $\D$. Differentiating
	\eqref{four:f}, we obtain
	\[
	f'(W(z))W'(z)
	=\frac{W'(0)}{S'(0)}
	\left(1+\frac{S(z)^m}{N}\right)^N S'(z).
	\]
	Since neither $W'$ nor $S'$ vanishes in $\D$, it follows that
	\begin{equation}\label{four:location}
		f'(W(z))=0
		\quad\Longleftrightarrow\quad
		S(z)^m=-N.
	\end{equation}
	By \eqref{four:S}, every solution of $S(z)^m=-N$ satisfies
	\[
	|1+z^m|^2=\frac{4m^4|z|^m}{N}
	\le\frac{4m^4}{N}.
	\]
	Thus, for fixed $m$, the distance from any such solution to
	the set $\{\beta:\beta^m=-1\}$ tends uniformly to zero as
	$N\to\infty$. Combining \eqref{four:limits} and
	\eqref{four:location}, we conclude that
	\begin{equation}\label{four:critical-location}
		\max_{\substack{z\in\D\\S(z)^m=-N}}
		|W(z)-1|\longrightarrow0
		\qquad(N\to\infty).
	\end{equation}
	
	We now estimate the critical values of $f$. Suppose that
	$S(z)^m=-N$. Then $S(z)=N^{1/m}e^{\ii\theta}$ for some
	$\theta$ satisfying $e^{\ii m\theta}=-1$. Integrating along
	the segment from $0$ to $S(z)$ in \eqref{four:f} gives
	\[
	f(W(z))
	=e^{\ii\theta}\frac{W'(0)}{S'(0)}
	\int_0^{N^{1/m}}
	\left(1-\frac{t^m}{N}\right)^N\dd t.
	\]
	By Bernoulli's inequality,
	\[
	\left(1-\frac{t^m}{N}\right)^N
	\ge1-t^m,\qquad 0\le t\le1.
	\]
	Consequently,
	\begin{equation}\label{four:critical}
		\begin{aligned}
			|f(W(z))|
			&\ge\frac{W'(0)}{S'(0)}
			\int_0^1(1-t^m)\dd t\\
			&=\frac{W'(0)}{S'(0)}\frac{m}{m+1}.
		\end{aligned}
	\end{equation}
	The lower bound in \eqref{four:critical} is independent of
	$N$. Furthermore, since $S'(0)=(4m^4)^{1/m}\to1$,
	\eqref{four:W} implies that
	\begin{equation}\label{four:critical-limit}
		\lim_{m\to\infty}
		\frac{W'(0)}{S'(0)}\frac{m}{m+1}=4.
	\end{equation}

	\medskip
	\noindent\textbf{Step 3: Boundary estimates and the choice of
		$m$, $N$ and $r$.}
	It remains to ensure that the boundary values of $f$ are
	sufficiently large to satisfy the first inequality in
	\eqref{four:compact}.
	
	For $z=e^{\ii\theta}$ with $z^m\ne-1$, \eqref{four:S} gives
	\[
	S(z)^m
	=\frac{4m^4e^{\ii m\theta}}{(1+e^{\ii m\theta})^2}
	=\frac{m^4}{\cos^2(m\theta/2)}
	\ge m^4.
	\]
	Expanding the integrand in \eqref{four:f}, we obtain
	\[
	\int_0^{S(z)}
	\left(1+\frac{t^m}{N}\right)^N\dd t
	=S(z)\sum_{j=0}^N
	\binom Nj\frac{S(z)^{mj}}{N^j(mj+1)}.
	\]
	Since $S(z)^m$ is positive on the unit circle away from
	the roots of $z^m=-1$, every term in the sum is nonnegative.
	Keeping only the terms corresponding to $j=0,1$, we find that
	\[
	\begin{aligned}
		\frac{W'(0)}{S'(0)}
		\left|\int_0^{S(z)}
		\left(1+\frac{t^m}{N}\right)^N\dd t\right|
		&\ge\frac{W'(0)}{S'(0)}|S(z)|
		\left(1+\frac{S(z)^m}{m+1}\right)\\
		&\ge4^{-1/m}W'(0)
		\left(1+\frac{m^4}{m+1}\right).
	\end{aligned}
	\]
	Here we used $|S(z)|\ge m^{4/m}$ and
	$S'(0)=(4m^4)^{1/m}$.
	
	At each root of $z^m=-1$, the modulus of $S(z)$ tends to
	infinity. Since the integral in \eqref{four:f} is a nonconstant
	polynomial in $S(z)$, its modulus also tends to infinity.
	By compactness of the unit circle, we conclude that
	\begin{equation}\label{four:boundary}
		\liminf_{|z|\to1}|f(W(z))|
		\ge4^{-1/m}W'(0)
		\left(1+\frac{m^4}{m+1}\right).
	\end{equation}
	
	We are now ready to choose the parameters. First choose
	an even integer $m$ sufficiently large that
	\begin{equation}\label{four:choice-m}
		\begin{aligned}
			\frac{W'(0)}{S'(0)}\frac{m}{m+1}
			&>c,\\
			4^{-1/m}W'(0)
			\left(1+\frac{m^4}{m+1}\right)
			&>c\bigl(1+(m+1)^2\bigr).
		\end{aligned}
	\end{equation}
	The first inequality is possible by
	\eqref{four:critical-limit}. For the second inequality,
	the left-hand side is asymptotic to $4m^3$, whereas the
	right-hand side is asymptotic to $cm^2$.
	
	With $m$ fixed, \eqref{four:critical-location} and the first
	inequality in \eqref{four:choice-m} allow us to choose $N$
	sufficiently large that
	\[
	c|W(z)|
	<\frac{W'(0)}{S'(0)}\frac{m}{m+1}
	\qquad\text{whenever }S(z)^m=-N.
	\]
	It follows from \eqref{four:location} and \eqref{four:critical}
	that
	\begin{equation}\label{four:interior}
		|f(w)|>c|w|
		\qquad(w\in W(\D),\ f'(w)=0).
	\end{equation}
	
	Finally, combining \eqref{four:W}, \eqref{four:boundary}
	and the second inequality in \eqref{four:choice-m}, we obtain
	\[
	\liminf_{|z|\to1}|f(W(z))|>c\|W\|_\infty.
	\]
	Choose $0<r<1$ sufficiently close to $1$ that
	\[
	\min_{|z|=r}|f(W(z))|>c\|W\|_\infty,
	\]
	and put
	\[
	K_0=W(\overline{r\D}).
	\]
	Since $W$ is univalent, $K_0$ is a closed Jordan domain
	containing the origin in its interior. Moreover,
	\[
	\min_{w\in\partial K_0}|f(w)|
	>c\|W\|_\infty
	\ge c\max_{w\in K_0}|w|.
	\]
	Together with \eqref{four:interior}, this proves
	\eqref{four:compact}.

	\medskip
	\noindent\textbf{Step 4: Polynomial approximation on a lemniscate.}
	We shall construct two polynomials $q$ and $g$ with real
	coefficients such that $q(0)=0$, $g$ is normalized and the
	compact lemniscate
	\[
	L=\{z\in\C:|q(z)|\le1\}
	\]
	has the following properties:
	\begin{equation}\label{four:lemniscate}
		\begin{aligned}
			q'(z)&\ne0
			&&(z\in\partial L),\\
			|g(z)|&>c|z|
			&&(z\in\partial L),\\
			|g(z)|&>c|z|
			&&(z\in L,\ g'(z)=0).
		\end{aligned}
	\end{equation}
	The boundary inequality in \eqref{four:lemniscate} will
	control critical points of $g+q^k$ that approach $\partial L$
	as $k\to\infty$.
	
	By \eqref{four:compact}, we may choose $M$ such that
	\[
	c\max_{z\in K_0}|z|
	<M<\min_{z\in\partial K_0}|f(z)|.
	\]
	Since $K_0$ has connected complement, Runge's approximation
	theorem (see~\cite[p.~271, Theorem~13.7]{Rud87}) allows us
	to approximate $f/M$ uniformly on $K_0$ by polynomials.
	Moreover, since $K_0$ is invariant under conjugation and
	$f(\bar z)=\overline{f(z)}$, replacing an approximating
	polynomial $h$ by
	\[
	\frac{h(z)+\overline{h(\bar z)}}{2}
	-\Rea h(0)
	\]
	gives a polynomial with real coefficients vanishing at $0$.
	
	We may therefore choose a real polynomial $q$ with $q(0)=0$
	such that
	\begin{equation}\label{four:qapprox}
		\max_{z\in K_0}|Mq(z)-f(z)|
		<\min\left\{
		M-c\max_{z\in K_0}|z|,\,
		\min_{z\in\partial K_0}|f(z)|-M
		\right\}.
	\end{equation}
	For $z\in\partial K_0$, the triangle inequality and
	\eqref{four:qapprox} give
	\[
	M|q(z)|
	\ge |f(z)|-|Mq(z)-f(z)|>M.
	\]
	Similarly, if $z\in K_0$ and $|q(z)|=1$, then
	\[
	|f(z)|
	\ge M-|Mq(z)-f(z)|
	>c\max_{w\in K_0}|w|
	\ge c|z|.
	\]
	Thus
	\begin{equation}\label{four:qboundary}
		\begin{aligned}
			|q(z)|&>1
			&&(z\in\partial K_0),\\
			|f(z)|&>c|z|
			&&(z\in K_0,\ |q(z)|=1).
		\end{aligned}
	\end{equation}
	
	Since the inequality in \eqref{four:qapprox} is strict,
	we may multiply $q$ by a positive constant sufficiently
	close to $1$ without violating \eqref{four:qapprox}.
	The polynomial $q$ has only finitely many critical values,
	so the constant can be chosen such that
	\[
	q'(z)\ne0\qquad\text{whenever }|q(z)|=1.
	\]
	
	By the first inequality in \eqref{four:qboundary},
	$L\cap\partial K_0=\varnothing$. Consequently,
	$L\cap K_0$ and $L\setminus K_0$ are disjoint compact sets.
	Keep the original definition of $f$ on a neighborhood of
	$L\cap K_0$ and set
	\[
	f(z)=4z
	\]
	on a disjoint neighborhood of $L\setminus K_0$.
	The neighborhoods may be chosen invariant under conjugation.
	Since $0\in K_0$ and $c<4$, it follows from
	\eqref{four:compact} and \eqref{four:qboundary} that
	\begin{equation}\label{four:f-on-L}
		\begin{aligned}
			|f(z)|&>c|z|
			&&(z\in\partial L),\\
			|f(z)|&>c|z|
			&&(z\in L,\ f'(z)=0).
		\end{aligned}
	\end{equation}
	
	We next approximate $f$ and $f'$ simultaneously on $L$.
	Choose $\varepsilon>0$ sufficiently small that
	\[
	L_\varepsilon
	=\{z\in\C:|q(z)|\le1+\varepsilon\}
	\]
	is contained in the domain of $f$. The complement of
	$L_\varepsilon$ is connected. Indeed, any bounded component
	of $\{z:|q(z)|>1+\varepsilon\}$ would contradict the maximum
	modulus principle.
	
	Apply Runge's theorem (see~\cite[p.~271, Theorem~13.7]{Rud87})
	on $L_\varepsilon$ and average with respect to conjugation.
	The resulting real polynomials $g_j$ converge uniformly to
	$f$ on $L_\varepsilon$. Since $L\subset\operatorname{int}L_\varepsilon$
	is compact, some $r>0$ satisfies
	$\overline{D(z,r)}\subset L_\varepsilon$ for every $z\in L$.
	Cauchy's estimate (see~\cite[p.~213, Theorem~10.26]{Rud87})
	now gives
	\[
	\max_{z\in L}|g_j'(z)-f'(z)|
	\le\frac1r\max_{z\in L_\varepsilon}|g_j(z)-f(z)|
	\longrightarrow0.
	\]
	Replacing $g_j$ by
	\[
	\frac{g_j(z)-g_j(0)}{g_j'(0)}
	\]
	for all sufficiently large $j$, we may assume that each
	$g_j$ is normalized. The normalization preserves convergence
	to $f$ in $C^1(L)$, since $g_j(0)\to0$ and $g_j'(0)\to1$.
	
	To verify that the inequalities in \eqref{four:f-on-L}
	persist under sufficiently close approximation, observe that
	\eqref{four:f-on-L} and compactness imply
	\[
	\min_{z\in\partial L}\bigl(|f(z)|-c|z|\bigr)>0
	\]
	and
	\[
	\min_{z\in L}
	\max\bigl\{|f(z)|-c|z|,\,|f'(z)|\bigr\}>0.
	\]
	By uniform convergence of $g_j$ and $g_j'$ on $L$, both
	minima remain positive when $f$ is replaced by $g_j$ for
	all sufficiently large $j$. Choosing one such polynomial
	$g=g_j$, we obtain \eqref{four:lemniscate}.

	\medskip
	\noindent\textbf{Step 5: The critical points of $g+q^k$.}
	For each integer $k\ge2$, define
	\[
	p_k(z)=g(z)+q(z)^k.
	\]
	Since $q(0)=0$ and $g$ is normalized, every $p_k$ is
	normalized and has real coefficients. Moreover, $p_k$ is
	nonlinear for all sufficiently large $k$.
	
	We claim that $p_k$ satisfies \eqref{four:target} for all
	sufficiently large $k$. Suppose otherwise. Passing to a
	subsequence, we can choose critical points $\zeta_k$ of $p_k$
	such that
	\begin{equation}\label{four:exception}
		p_k'(\zeta_k)=0,\qquad
		|p_k(\zeta_k)|\le c|\zeta_k|.
	\end{equation}
	In particular,
	\begin{equation}\label{four:qpower}
		|q(\zeta_k)|^k
		\le |g(\zeta_k)|+c|\zeta_k|.
	\end{equation}
	
	We first show that $(\zeta_k)$ is bounded. Since $q$ is
	nonconstant and $g'(0)=1$, we have
	\[
	\lim_{|z|\to\infty}
	\frac{|g(z)|+c|z|}{|q(z)|^{1+\deg g}}=0.
	\]
	If $|\zeta_k|\to\infty$ along a subsequence, then
	$|q(\zeta_k)|>1$ and $k>\deg g$ for all sufficiently large
	indices in the subsequence. By \eqref{four:qpower},
	\[
	1\le
	\frac{|g(\zeta_k)|+c|\zeta_k|}
	{|q(\zeta_k)|^k}
	\le
	\frac{|g(\zeta_k)|+c|\zeta_k|}
	{|q(\zeta_k)|^{1+\deg g}}
	\longrightarrow0,
	\]
	which is impossible.
	
	Passing to a further subsequence, we may therefore assume
	that $\zeta_k\to\zeta$. Since the right-hand side of
	\eqref{four:qpower} is bounded, we must have $|q(\zeta)|\le1$.
	Thus $\zeta\in L$. We distinguish two cases according to
	whether $\zeta$ belongs to the interior or the boundary of $L$.
	
	\medskip
	\noindent\textit{Case I: $|q(\zeta)|<1$.}
	By continuity, there is a neighborhood of $\zeta$ on which
	$|q|$ is bounded above by a constant strictly smaller than $1$.
	Hence
	\[
	q(\zeta_k)^k\longrightarrow0,\qquad
	kq(\zeta_k)^{k-1}q'(\zeta_k)\longrightarrow0.
	\]
	Since
	\[
	p_k'(\zeta_k)
	=g'(\zeta_k)+kq(\zeta_k)^{k-1}q'(\zeta_k)=0,
	\]
	we obtain $g'(\zeta)=0$. Letting $k\to\infty$ in the second
	inequality in \eqref{four:exception} gives
	\[
	|g(\zeta)|\le c|\zeta|,
	\]
	contrary to the third inequality in
	\eqref{four:lemniscate}.
	
	\medskip
	\noindent\textit{Case II: $|q(\zeta)|=1$.}
	In this case $\zeta\in\partial L$, so
	$q'(\zeta)\ne0$ by \eqref{four:lemniscate}.
	For all sufficiently large $k$, the identity
	$p_k'(\zeta_k)=0$ gives
	\[
	q(\zeta_k)^k
	=-\frac{q(\zeta_k)g'(\zeta_k)}
	{kq'(\zeta_k)}
	\longrightarrow0.
	\]
	Consequently,
	\[
	|g(\zeta)|
	=\lim_{k\to\infty}|p_k(\zeta_k)|
	\le c|\zeta|,
	\]
	contrary to the second inequality in
	\eqref{four:lemniscate}.
	
	Both cases lead to a contradiction. Hence, for all sufficiently
	large $k$,
	\[
	\min_{p_k'(\zeta)=0}
	\left|\frac{p_k(\zeta)}{\zeta}\right|>c.
	\]
	Since $0<c<4$ was arbitrary, we conclude that $K\ge4$ even
	when the supremum is restricted to polynomials with real
	coefficients. Theorem~\ref{thm:smale} gives $K\le4$.
	Therefore $K=4$.
\end{proof}

\section{Proof of Lemma~\ref{intro:small}}\label{sec:end}

We give a unified argument for $3\le n\le7$. The
Grace--Walsh--Szeg\H{o} coincidence theorem reduces the
problem to estimating the modulus of a polynomial in one
variable. A single recurrence then suffices for all five
values of $n$. Particular care is needed in the equality
case, since two additional points on the unit circle arise
when $n=7$.

\subsection{Polarization and equality on the closed unit disk}

Since a closed disk is convex, the coincidence theorem applies
even when the total degree of $F$ is less than $k$.

\begin{lem}[{Grace--Walsh--Szeg\H{o} coincidence theorem
	\cite[Theorem~1.1]{BB09}}]\label{walsh}
	Let $F$ be a symmetric multi-affine polynomial in $k$
	variables, and let $D$ be a closed disk in $\C$. For any
	$z_1,\ldots,z_k\in D$, there exists $z\in D$ such that
	\[
	F(z_1,\ldots,z_k)=F(z,\ldots,z).
	\]
\end{lem}

Recall that a symmetric multi-affine polynomial $F$ is
uniquely determined by its diagonal polynomial
\[
R(z)=F(z,\ldots,z).
\]
Indeed, if
\[
R(z)=\sum_{j=0}^k a_jz^j,
\]
then
\[
F(z_1,\ldots,z_k)
=\sum_{j=0}^k
\frac{a_j}{\binom{k}{j}}e_j(z_1,\ldots,z_k),
\]
where $e_j$ denotes the $j$th elementary symmetric polynomial
and $e_0=1$. We call $F$ the polarization of $R$ in $k$
variables.

The following lemma allows us to recover the original
arguments from an equality case for the diagonal polynomial.

\begin{lem}\label{polar}
	Let $F$ be a symmetric multi-affine polynomial in $k$
	variables and put $R(z)=F(z,\ldots,z)$. Suppose that $R$
	has exactly one zero $z_*$ in $\overline{\D}$ and that
	\[
	|z_*|=1,\qquad R'(z_*)\ne0.
	\]
	If $z_1,\ldots,z_k\in\overline{\D}$ and
	$F(z_1,\ldots,z_k)=0$, then
	\[
	z_1=\cdots=z_k=z_*.
	\]
\end{lem}

\begin{proof}
	We proceed by induction on $k$. The assertion is immediate
	for $k=1$. Suppose that $k\ge2$ and that the assertion holds
	for $k-1$ variables.
	
	We first show that at least one of the arguments equals $z_*$.
	Suppose otherwise. For every $\varepsilon>0$,
	\[
	|z_j+\varepsilon z_*|<1+\varepsilon,
	\qquad 1\le j\le k,
	\]
	since equality in the triangle inequality would require
	$z_j=z_*$. Moreover, all zeros of $R$ other than $z_*$
	lie outside $\overline{\D}$. Since $R$ has only finitely
	many zeros, we may choose $\varepsilon>0$ sufficiently small
	that
	\[
	|\lambda+\varepsilon z_*|>1+\varepsilon
	\]
	for every zero $\lambda\ne z_*$ of $R$.
	
	Choose $r$ such that
	\[
	\max_{1\le j\le k}|z_j+\varepsilon z_*|
	<r<1+\varepsilon.
	\]
	The closed disk centered at $-\varepsilon z_*$ with radius
	$r$ contains all the arguments $z_1,\ldots,z_k$ but no zero
	of $R$. This contradicts Lemma~\ref{walsh}.
	
	By symmetry, we may assume that $z_k=z_*$. Consider the
	diagonal polynomial of the remaining $k-1$ variables,
	\[
	R_1(z)=F(z,\ldots,z,z_*).
	\]
	Since $F$ is affine in each variable and symmetric,
	\begin{equation}\label{sm:polar-diagonal}
		R_1(z)=R(z)+\frac{z_*-z}{k}R'(z).
	\end{equation}
	Writing $R(z)=(z-z_*)G(z)$ in
	\eqref{sm:polar-diagonal}, we obtain
	\begin{equation}\label{sm:polar-factor}
		R_1(z)=\frac{z-z_*}{k}
		\bigl((k-1)G(z)+(z_*-z)G'(z)\bigr).
	\end{equation}
	
	It remains to show that the expression in parentheses
	in \eqref{sm:polar-factor} does not vanish on
	$\overline{\D}$. Let $\lambda_1,\ldots,\lambda_d$ be the
	zeros of $G$, counted with multiplicity. Since $z_*$ is a
	simple zero of $R$, we have $|\lambda_j|>1$ for every $j$.
	For $z\in\overline{\D}$,
	\begin{equation}\label{sm:polar-log}
		(k-1)+(z_*-z)\frac{G'(z)}{G(z)}
		=k-1-d+
		\sum_{j=1}^d\frac{\lambda_j-z_*}{\lambda_j-z}.
	\end{equation}
	If $z\ne z_*$, the M\"obius transformation
	\[
	\lambda\longmapsto
	\frac{\lambda-z_*}{\lambda-z}
	\]
	maps the exterior of the closed unit disk, including
	$\infty$, onto an open disk or an open half-plane whose
	boundary contains $0$. The image is convex, contains $1$
	and does not contain $0$. Hence the average of the $k-1$
	terms on the right-hand side of \eqref{sm:polar-log},
	with $1$ repeated $k-1-d$ times, is nonzero.
	For $z=z_*$, the right-hand side equals $k-1$.
	
	It follows from \eqref{sm:polar-factor} that $z_*$ is the
	unique zero of $R_1$ in $\overline{\D}$ and that the zero
	is simple. Applying the induction hypothesis to
	$F(z_1,\ldots,z_{k-1},z_*)$ completes the proof.
\end{proof}

\subsection{The diagonal polynomial}

By \eqref{secants}, the diagonal polynomial associated with
the critical point $\zeta_1$ is
\begin{equation}\label{sm:diagonal}
	H_n(z):=\int_0^1(1-t)(1-tz)^{n-2}\dd t
	=\frac{nz-1+(1-z)^n}{n(n-1)z^2},
\end{equation}
where the value at $z=0$ is understood by continuity.
We shall also need the zero-free property of $H_8$ in
\sect{sec:eight}.

\begin{lem}\label{zero}
	For $3\le n\le8$, the polynomial $H_n$ has no zeros in
	$\overline{\D}$.
\end{lem}

\begin{proof}
	Suppose that $H_n(z)=0$ for some $|z|\le1$, and put
	$v=1-z$. From \eqref{sm:diagonal},
	\begin{equation}\label{sm:zero-expansion}
		n(n-1)H_n(z)
		=\sum_{j=0}^{n-2}(n-1-j)v^j.
	\end{equation}
	Since $H_n(0)=1/2$, we have $v\ne1$. Multiplying
	\eqref{sm:zero-expansion} by $1-v$ gives
	\begin{equation}\label{sm:zero-sum}
		\sum_{j=1}^{n-1}v^j=n-1.
	\end{equation}
	If $|v|\le1$, equality in
	\[
	\left|\sum_{j=1}^{n-1}v^j\right|
	\le\sum_{j=1}^{n-1}|v|^j\le n-1
	\]
	would force $v=1$. Thus $|v|>1$.
	
	On the other hand, $|1-v|=|z|\le1$, so
	\[
	|v|\le2\cos(\arg v).
	\]
	It follows that $|\arg v|<\pi/3$. A positive real value
	of $v$ is impossible by \eqref{sm:zero-sum} and $|v|>1$.
	After conjugation, we may therefore assume that
	\[
	0<\theta:=\arg v<\frac{\pi}{3}.
	\]
	Multiplying \eqref{sm:zero-sum} by $1-v$ and dividing by $v$
	yields
	\begin{equation}\label{sm:zero-power}
		v^{n-1}=n-\frac{n-1}{v}.
	\end{equation}
	The right-hand side of \eqref{sm:zero-power} has positive
	imaginary part. If $(n-1)\theta<2\pi$, then necessarily
	$(n-1)\theta<\pi$. In that case,
	\[
	\Ima v^j>0,\qquad 1\le j\le n-1,
	\]
	contradicting \eqref{sm:zero-sum}.
	
	For $3\le n\le7$, the inequality $(n-1)\theta<2\pi$ follows
	immediately from $\theta<\pi/3$. For $n=8$, the only
	remaining possibility is
	\[
	\frac{2\pi}{7}<\theta<\frac{\pi}{3}.
	\]
	Consequently,
	\[
	|v|\le2\cos\theta
	<2\cos\frac{2\pi}{7}<\frac54.
	\]
	The last inequality follows from the fact that
	$2\cos(2\pi/7)$ is the positive zero of
	$s^3+s^2-2s-1$. However, \eqref{sm:zero-power} gives
	\[
	|v|^7=\left|8-\frac7v\right|
	\ge8\sin\theta>6,
	\]
	whereas $(5/4)^7<6$. This contradiction completes the proof.
\end{proof}

\subsection{The minimum modulus and the equality cases}

\begin{proof}[Proof of Lemma~\ref{intro:small}]
	By Lemma~\ref{walsh} and \eqref{secants}, there exists
	$z\in\overline{\D}$ such that
	\begin{equation}\label{sm:coincidence}
		\frac{p(\zeta_1)}{\zeta_1}=H_n(z).
	\end{equation}
	We first determine the minimum of $|H_n|$ on
	$\overline{\D}$ and then recover the original critical
	points.
	
	\medskip
	\noindent\textbf{Step 1: The minimum of $|H_n|$.}
	By Lemma~\ref{zero}, the function $1/H_n$ is holomorphic
	on a neighborhood of $\overline{\D}$. The maximum modulus
	principle (see~\cite[p.~212, Theorem~10.24]{Rud87})
	therefore reduces the problem to the unit circle.
	
	For $|z|=1$, put
	\[
	v=1-z,\qquad x=|v|^2=v+\bar v.
	\]
	In particular, $0\le x\le4$. Since $v$ and $\bar v$ are
	the roots of $t^2-xt+x=0$, the quantities
	$s_j=v^j+\bar v^j$ satisfy
	\begin{equation}\label{sm:recurrence}
		s_0=2,\qquad s_1=x,\qquad
		s_j=x(s_{j-1}-s_{j-2}),\quad j\ge2.
	\end{equation}
	Using $z=1-v$, we obtain
	\begin{equation}\label{sm:circle}
		|nz-1+v^n|^2-(n-1)^2
		=|(n-1)-nv+v^n|^2-(n-1)^2
		=nx+x^n+(n-1)s_n-nxs_{n-1}.
	\end{equation}
	Substitution of \eqref{sm:recurrence} into
	\eqref{sm:circle} gives
	\begin{equation}\label{sm:circle-table}
		\begin{array}{c|l}
			n & \displaystyle
			\frac{|nz-1+(1-z)^n|^2-(n-1)^2}{x}\\[5pt]
			\hline
			3 & 3\\
			4 & 4+6x\\
			5 & 5+10x^2\\
			6 & 6-10x^2+15x^3\\
			7 & 7(1-x)^2(1+2x+3x^2)
		\end{array}
	\end{equation}
	where the quotients at $x=0$ are interpreted by continuity.
	
	For $n=6$, the polynomial $6-10x^2+15x^3$ attains its
	minimum on $[0,\infty)$ at $x=4/9$, and the minimum is
	positive. The remaining signs in \eqref{sm:circle-table}
	are immediate. Hence
	\[
	|nz-1+(1-z)^n|\ge n-1,\qquad |z|=1.
	\]
	By \eqref{sm:diagonal} and the maximum modulus principle
	applied to $1/H_n$,
	\begin{equation}\label{sm:minimum}
		|H_n(z)|\ge\frac1n,\qquad |z|\le1.
	\end{equation}
	Since $H_n$ is nonconstant, equality in \eqref{sm:minimum}
	can occur only on the unit circle. By
	\eqref{sm:circle-table}, the equality points are
	\begin{equation}\label{sm:equality}
		\begin{cases}
			z=1,&3\le n\le6,\\
			z=1,\ e^{\ii\pi/3},\ e^{-\ii\pi/3},&n=7.
		\end{cases}
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 2: Recovery of the critical points.}
	The hypothesis $n|p(\zeta_1)|\le|\zeta_1|$, together with
	\eqref{sm:coincidence} and \eqref{sm:minimum}, implies
	\[
	\frac{p(\zeta_1)}{\zeta_1}=H_n(z_*)
	\]
	for some equality point $z_*$ in \eqref{sm:equality}.
	
	We claim that $H_n(z)-H_n(z_*)$ has exactly one zero in
	$\overline{\D}$ and that the zero is simple. Indeed,
	\eqref{sm:diagonal} gives
	\[
	H_n(1)=\frac1n,\qquad
	H_n'(1)=-\frac{n-2}{n(n-1)}\ne0.
	\]
	For $n=7$ and $z_*=e^{\pm\ii\pi/3}$, we have
	$(1-z_*)^6=1$. Hence
	\[
	H_7(z_*)=\frac1{7z_*},\qquad
	H_7'(z_*)=-\frac{2H_7(z_*)}{z_*}\ne0.
	\]
	In particular, the three equality points for $n=7$ have
	distinct images under $H_7$. Since every solution of
	$H_n(z)=H_n(z_*)$ in $\overline{\D}$ must be an equality
	point in \eqref{sm:minimum}, the claim follows.
	
	Finally, apply Lemma~\ref{polar} to the symmetric
	multi-affine polynomial
	\[
	\int_0^1(1-t)\prod_{j=2}^{n-1}(1-tu_j)\dd t
	-H_n(z_*).
	\]
	By \eqref{secants}, the polynomial vanishes at
	$(\omega_2,\ldots,\omega_{n-1})$. We conclude that
	\[
	\omega_2=\cdots=\omega_{n-1}=z_*.
	\]
	The alternatives in \eqref{sm:equality} give precisely
	the assertion of Lemma~\ref{intro:small}.
\end{proof}

\section{Proof of Lemma~\ref{orientation}}\label{sec:eight}

For $n=8$, the minimum modulus of $H_8$ on the closed unit
disk is strictly smaller than $1/8$. Thus the argument in
\sect{sec:end} no longer suffices. We instead use
the relative positions of three
critical points.

Throughout this section, put
\begin{equation}\label{p8:F}
	\begin{aligned}
		F(u_1,\ldots,u_6)
		&:=8\int_0^1(1-t)\prod_{j=1}^6(1-tu_j)\dd t,\\
		h(z)&:=F(z,\ldots,z)
		=8H_8(z)
		=\frac{8z-1+(1-z)^8}{7z^2}.
	\end{aligned}
\end{equation}
By Lemmas~\ref{walsh} and~\ref{zero},
\begin{equation}\label{p8:nonzero}
	F(u_1,\ldots,u_6)\ne0
	\qquad (|u_j|\le1,\ 1\le j\le6).
\end{equation}
Moreover, \eqref{secants} gives
\begin{equation}\label{p8:secant}
	F(\omega_2,\ldots,\omega_7)
	=8\frac{p(\zeta_1)}{\zeta_1}.
\end{equation}

\subsection{Two elementary observations}

We shall use the following elementary fact about symmetric
multi-affine polynomials in two variables.

\begin{lem}\label{p8:opposite}
	Let $A,B,C\in\C$ and $\rho>0$. Suppose that the minimum of
	\[
	|A+B(u+v)+Cuv|
	\]
	over
	\[
	|u|,|v|\le\rho,\qquad
	\Ima u\ge0,\quad\Ima v\le0
	\]
	is positive. Then the minimum is attained at a point at
	which at least one of $u$ and $v$ is real.
\end{lem}

\begin{proof}
	By scaling, we may assume that $\rho=1$. Suppose that no
	minimizer has a real coordinate, and let $(u,v)$ be a
	minimizer.
	
	If $|u|<1$, the minimum modulus principle applied to the
	affine function of $u$ shows that the function is constant
	in $u$. We could then replace $u$ by $0$, contrary to our
	assumption. The same argument applies to $v$. Thus
	$|u|=|v|=1$.
	
	If $B=0$, replacing $(u,v)$ by
	$(e^{\ii t}u,e^{-\ii t}v)$ leaves $uv$ unchanged. Varying
	$t$ until one coordinate becomes real gives a contradiction.
	
	Suppose that $B\ne0$. Write
	\[
	u=e^{\ii(\alpha+\delta)},\qquad
	v=e^{\ii(\alpha-\delta)}.
	\]
	Since $\Ima u>0>\Ima v$, we have $\sin\delta\ne0$.
	Dividing by $Be^{\ii\alpha}$, we see that
	\begin{equation}\label{p8:variation}
		\left|
		\frac{A}{B}e^{-\ii\alpha}
		+\frac{C}{B}e^{\ii\alpha}
		+2\cos\delta
		\right|^2
	\end{equation}
	has a positive local minimum at $(\alpha,\delta)$.
	
	Differentiation with respect to $\delta$ shows that
	\[
	\Rea\left(
	\frac{A}{B}e^{-\ii\alpha}
	+\frac{C}{B}e^{\ii\alpha}
	\right)+2\cos\delta=0.
	\]
	Since $\sin\delta\ne0$, we may vary $\delta$ continuously
	with $\alpha$ in a neighborhood of the minimizing point
	so that the real part remains zero. Along the resulting
	curve, \eqref{p8:variation} reduces to
	\[
	\left[
	\Ima\left(
	\frac{A}{B}e^{-\ii\alpha}
	+\frac{C}{B}e^{\ii\alpha}
	\right)
	\right]^2.
	\]
	The expression is the square of a real sinusoid and hence
	cannot have a positive local minimum. This contradiction
	proves the lemma.
\end{proof}

We verify the polynomial inequalities by expanding each
polynomial in the Bernstein basis on the interval in question.
For background on this basis, we refer to Farouki~\cite{Far12}.
Let $P$ be a real polynomial of degree at most $d$. For $a<b$, write
\begin{equation}\label{p8:bernstein}
	P(a+(b-a)t)
	=\sum_{k=0}^d b_k\binom dk t^k(1-t)^{d-k},
	\qquad 0\le t\le1,
\end{equation}
where
\begin{equation}\label{p8:coefficients}
	b_k=\sum_{j=0}^k
	\frac{\binom kj}{\binom dj}
	\frac{P^{(j)}(a)}{j!}(b-a)^j.
\end{equation}
Formula \eqref{p8:coefficients} follows by expanding $P$
at $a$ and using the binomial theorem. Since the Bernstein
basis functions in \eqref{p8:bernstein} are nonnegative
and sum to one,
\begin{equation}\label{p8:bernstein-bound}
	\min_{0\le k\le d}b_k
	\le P(x)\le
	\max_{0\le k\le d}b_k,
	\qquad a\le x\le b.
\end{equation}
All coefficient comparisons in this section involve only
polynomials of explicitly given degree and rational
endpoints.

\subsection{Proof of Lemma~\ref{orientation}(i)}

\begin{proof}
	Suppose that at least two critical points are distinct and
	that $8|p(\zeta_1)|\le|\zeta_1|$. By \eqref{p8:secant},
	\begin{equation}\label{p8:assumption}
		|F(\omega_2,\ldots,\omega_7)|\le1.
	\end{equation}
	We first show that the six ratios lie in the same open
	half-plane bounded by the real axis. We then estimate their
	angular spread and the modulus of $\omega_3$.
	
	\medskip
	\noindent\textbf{Step 1: Exclusion of real arguments.}
	For $s\in\C$, put
	\begin{equation}\label{p8:fs}
		f_s(z):=42F(s,z,z,z,z,z)
		=42h(z)+7(s-z)h'(z).
	\end{equation}
	The second equality in \eqref{p8:fs} follows from symmetry and
	multi-affinity. Using \eqref{p8:F}, we obtain
	\begin{equation}\label{p8:fs-expansion}
		f_s(z)
		= 168-280z+280z^2-168z^3+56z^4-8z^5
		+s(-56+140z-168z^2+112z^3-40z^4+6z^5).
	\end{equation}
	
	Suppose first that $-1\le s\le1$ and $|z|=1$. Put
	$x=|1-z|^2$ and
	\[
	D_s=|f_s(z)|^2-42^2.
	\]
	Since $f_s$ is affine in $s$, the function $D_s$ is
	quadratic in $s$. Its Bernstein representation on $[-1,1]$
	is
	\begin{equation}\label{p8:real-decomposition}
		4D_s=(1+s)^2D_1+2(1-s^2)E+(1-s)^2D_{-1},
	\end{equation}
	where
	\[
	E=D_0-|f_1-f_0|^2.
	\]
	Expanding \eqref{p8:fs-expansion} and using
	$z+\bar z=2-x$, we obtain
	\begin{equation}\label{p8:real-polynomials}
		\begin{aligned}
			D_1&=480x+112x^2+56x^4(4x-3),\\
			E&=504+432x+504x^4(2x-3),\\
			D_{-1}&=1152+112x(4-x)+x^4(3136x-3976).
		\end{aligned}
	\end{equation}
	For completeness, the following table gives lower bounds
	for the Bernstein coefficients of the three polynomials
	in \eqref{p8:real-polynomials}. We use degree four for
	$D_1/x$ and degree five for $E$ and $D_{-1}$.
	\begin{equation}\label{p8:real-table}
		\begin{array}{c|rr}
			& [0,1.1] &[1.1,4]\\ \hline
			D_1/x&480&707\\
			E&388&250\\
			D_{-1}&300&738
		\end{array}
	\end{equation}
	For example, the Bernstein coefficients of $D_1/x$ on
	$[0,1.1]$, calculated from \eqref{p8:coefficients}, are
	\[
	480,\quad510.8,\quad541.6,\quad516.498,\quad707.5504.
	\]
	The other entries follow from the same formula.
	
	By \eqref{p8:bernstein-bound} and \eqref{p8:real-table},
	\[
	D_1\ge480x,\qquad E\ge250,\qquad D_{-1}\ge300.
	\]
	Substitution into \eqref{p8:real-decomposition} gives
	\[
	|f_s(z)|\ge42,\qquad -1\le s\le1,\quad |z|=1,
	\]
	with equality only when $s=z=1$.
	
	By \eqref{p8:nonzero}, $f_s$ has no zeros in
	$\overline{\D}$ for $|s|\le1$. Applying the maximum modulus
	principle to $1/f_s$, we conclude that
	\begin{equation}\label{p8:real-minimum}
		|f_s(z)|\ge42,\qquad
		-1\le s\le1,\quad |z|\le1,
	\end{equation}
	with equality only when $s=z=1$.
	
	Suppose that one of the six arguments of $F$ is real and
	that $|F|\le1$. By symmetry, we may take the first argument
	to be $s\in[-1,1]$. Applying Lemma~\ref{walsh} to the
	remaining five arguments gives a point $z\in\overline{\D}$
	such that
	\[
	|f_s(z)|=42|F|\le42.
	\]
	By \eqref{p8:real-minimum}, we must have $s=z=1$ and
	$F=1$. Moreover, $f_1(z)-42$ has a unique zero in
	$\overline{\D}$ at $z=1$, and
	\[
	f_1'(1)=-30\ne0.
	\]
	Lemma~\ref{polar} therefore forces the other five arguments
	to equal $1$.
	
	We have proved that
	\begin{equation}\label{p8:real-conclusion}
		|F(u_1,\ldots,u_6)|\le1,\qquad
		|u_j|\le1,\qquad
		u_i\in\R\text{ for some }i
		\quad \Longrightarrow\quad u_1=\cdots=u_6=1.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 2: The half-plane property.}
	By \eqref{p8:assumption} and \eqref{p8:real-conclusion},
	none of $\omega_2,\ldots,\omega_7$ is real.
	
	Suppose that two of the ratios have imaginary parts of
	opposite signs. Fix the remaining four ratios and denote
	the two selected variables by $u$ and $v$. By symmetry
	and multi-affinity, we may write
	\[
	F=A+B(u+v)+Cuv
	\]
	for some $A,B,C\in\C$ depending on the four fixed ratios.
	
	By \eqref{p8:nonzero}, the minimum of $|F|$ over
	\[
	|u|,|v|\le1,\qquad
	\Ima u\ge0,\quad\Ima v\le0
	\]
	is positive. By \eqref{p8:assumption}, the minimum is at
	most $1$. Lemma~\ref{p8:opposite} now gives a minimizing
	pair with at least one real coordinate. By
	\eqref{p8:real-conclusion}, all six arguments must equal
	$1$, contradicting the fact that the four fixed ratios
	are nonreal.
	
	Thus all six ratios have imaginary parts of the same sign.
	After conjugation if necessary, we may assume that
	\begin{equation}\label{p8:upper}
		0<\arg\omega_j<\pi,\qquad 2\le j\le7.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 3: A lower bound for $|\omega_j|$.}
	We show that
	\begin{equation}\label{p8:radius-small}
		|\omega_j|>0.30,\qquad 2\le j\le7.
	\end{equation}
	By the definition of $E$ in \eqref{p8:real-decomposition}
	and the lower bound in \eqref{p8:real-table},
	\[
	|f_0|^2\ge42^2+|f_1-f_0|^2+250
	\qquad (|z|=1).
	\]
	For every $u\ge0$,
	\[
	0.91u^2-25.2u+250>0.
	\]
	Taking $u=|f_1-f_0|$, we obtain
	\[
	|f_0|>42+0.30|f_1-f_0|,
	\qquad |z|=1.
	\]
	Since $f_s=f_0+s(f_1-f_0)$,
	\[
	|f_s(z)|>42,\qquad |s|\le0.30,\quad |z|=1.
	\]
	The zero-free property \eqref{p8:nonzero} and the maximum
	modulus principle applied to $1/f_s$ extend the strict
	inequality to $|z|\le1$.
	
	If $|\omega_j|\le0.30$ for some $j$, fix
	$s=\omega_j$ and apply Lemma~\ref{walsh} to the remaining
	five ratios. We obtain $z\in\overline{\D}$ with
	\[
	|F(\omega_2,\ldots,\omega_7)|
	=\frac{|f_s(z)|}{42}>1,
	\]
	contradicting \eqref{p8:assumption}. This proves
	\eqref{p8:radius-small}.
	
	\medskip
	\noindent\textbf{Step 4: A lower bound for the angular spread.}
	Put
	\[
	\theta=\max_{2\le j\le7}\arg\omega_j.
	\]
	We shall prove that
	\begin{equation}\label{angle8}
		\cos(\theta/2)<0.906.
	\end{equation}
	The key observation is that
	\begin{equation}\label{p8:intersection}
		h(\overline{\D})\cap
		h\bigl(\{z:|1-z|\le0.85\}\bigr)
		\cap\overline{\D}=\{1\}.
	\end{equation}
	We establish \eqref{p8:intersection} by estimating the
	arguments of the values of $h$ on the two disks.
	
	\medskip
	\noindent\textit{The image of $|z|\le1$.}
	For $|z|=1$, put $x=|1-z|^2$. Expanding \eqref{p8:F}
	gives
	\begin{equation}\label{p8:UV}
		\begin{aligned}
			U(x):=7\Rea h(z)
			&=7-2x-\frac{x^2}{2}
			+x^4\left(1-2x+\frac{x^2}{2}\right),\\
			V(x):=49|h(z)|^2
			&=49+8x+14x^4(1-4x+2x^2).
		\end{aligned}
	\end{equation}
	We claim that
	\begin{equation}\label{p8:sector-circle}
		|z|=1,\quad |h(z)|\le1,\quad z\ne1
		\quad\Longrightarrow\quad
		\Rea h(z)<0.687|h(z)|.
	\end{equation}
	
	To verify \eqref{p8:sector-circle}, we use
	\eqref{p8:coefficients} for the polynomials in
	\eqref{p8:UV}. The last column of the following table gives
	strict lower bounds for their Bernstein coefficients.
	\begin{equation}\label{p8:sector-table}
		\begin{array}{c|c|c|c}
			\text{Polynomial}&\text{Interval}&d&
			\text{Lower bound}\\ \hline
			(V-49)/x &[0,0.84]&5&0.12\\
			(V-49)/x &[1.7,4]&5&6.62\\
			0.687^2V-U^2 &[0.84,1.5]&12&0.09\\
			-U &[1.5,1.7]&6&1.55
		\end{array}
	\end{equation}
	In particular, $V(x)\le49$ and $x>0$ imply
	$0.84<x<1.7$. For $0.84<x\le1.5$, the third row of
	\eqref{p8:sector-table} gives
	\[
	U(x)<0.687\sqrt{V(x)}.
	\]
	For $1.5\le x<1.7$, the same inequality follows from
	$U(x)<0$. This proves \eqref{p8:sector-circle}.
	
	Consider the open sector
	\[
	\{w:0<|w|<1,\ \Rea w>0.687|w|\}.
	\]
	By \eqref{p8:sector-circle}, the sector is disjoint from
	$h(\partial\D)$. Since $h$ has no zeros in
	$\overline{\D}$, all sufficiently small values in the
	sector are omitted by $h$. The argument principle
	(see~\cite[p.~225, Theorem~10.43(a)]{Rud87}) shows that
	the number of solutions of $h(z)=w$ in $\D$ is constant
	as $w$ varies over the sector. Hence the entire sector
	is omitted.
	
	By the open mapping theorem (see~\cite[p.~216, Theorem~10.32]{Rud87}),
	no point in $\D$ can be
	mapped to a point on the unit circle satisfying
	$\Rea w>0.687|w|$. Combining this observation with
	\eqref{p8:sector-circle}, we obtain
	\begin{equation}\label{p8:first-sector}
		|z|\le1,\quad |h(z)|\le1
		\quad\Longrightarrow\quad
		h(z)=1\quad\text{or}\quad
		\Rea h(z)\le0.687|h(z)|.
	\end{equation}
	The argument also shows that $h(z)=1$ has no solution
	in $\overline{\D}$ other than $z=1$.
	
	\medskip
	\noindent\textit{The image of $|1-z|\le0.85$.}
	We first show that
	\begin{equation}\label{p8:lens}
		|h(z)|>1,\qquad |z|<1,\quad |1-z|\le0.85.
	\end{equation}
	On the part of the unit circle satisfying $|1-z|\le0.85$,
	we have $x\le0.85^2<0.84$. The first row of
	\eqref{p8:sector-table} gives $|h(z)|\ge1$, with equality
	only at $z=1$.
	
	On the other boundary arc, $|1-z|=0.85$, put $X=|z|^2$.
	For $0.04\le X\le1$,
	\[
	|8z-1|^2=56X-1.22
	>(7X+0.85^8)^2.
	\]
	Indeed, the difference between the two sides is a concave
	quadratic polynomial in $X$ and is positive at both
	endpoints. Hence
	\[
	|8z-1+(1-z)^8|
	\ge |8z-1|-0.85^8>7|z|^2.
	\]
	For $|z|\le0.2$, the alternating coefficients of $h$ give
	\[
	|h(z)-4|\le h(-0.2)-4<3.
	\]
	Thus $|h(z)|>1$ on the entire arc $|1-z|=0.85$ inside
	the unit disk. Applying the maximum modulus principle to
	$1/h$ on the intersection of the two disks proves
	\eqref{p8:lens}.
	
	It remains to consider $|z|\ge1$ and $|1-z|\le0.85$.
	Put
	\[
	X=|z|^2,\qquad y=1-|1-z|^2.
	\]
	Then $X\ge1$, $0.2775\le y\le1$ and
	$2\Rea z=X+y$. A direct calculation yields
	\begin{equation}\label{p8:argument}
		\frac{\Rea((8z-1)/z^2)}{|(8z-1)/z^2|}
		=
		\frac{3.5X+1+3y-y^2/(2X)}
		{\sqrt{56X+1-8y}}.
	\end{equation}
	For fixed $X\ge1$, the numerator in
	\eqref{p8:argument} increases with $y$, whereas the
	denominator decreases. Setting $y=0.2775$ and differentiating
	with respect to $X$ shows that the resulting quotient is
	increasing for $X\ge1$. Consequently,
	\begin{equation}\label{p8:argument-main}
		\frac{\Rea((8z-1)/z^2)}{|(8z-1)/z^2|}
		\ge
		\frac{4.5+3(0.2775)-(0.2775)^2/2}
		{\sqrt{54.78}}>0.715.
	\end{equation}
	
	Moreover,
	\[
	\left|\frac{(1-z)^8}{8z-1}\right|
	=\frac{(1-y)^4}{\sqrt{56X+1-8y}}
	\le\frac{0.85^8}{\sqrt{54.78}}<0.037,
	\]
	where the quotient decreases with both $X$ and $y$.
	Thus adding $(1-z)^8/z^2$ to $(8z-1)/z^2$ changes the
	argument by at most $\arcsin(0.037)$. By
	\eqref{p8:argument-main},
	\begin{equation}\label{p8:second-sector}
		\frac{\Rea h(z)}{|h(z)|}
		\ge0.715\sqrt{1-0.037^2}
		-\sqrt{1-0.715^2}\cdot0.037
		>0.687.
	\end{equation}
	The combination of \eqref{p8:first-sector},
	\eqref{p8:lens} and \eqref{p8:second-sector} proves
	\eqref{p8:intersection}.
	
	\medskip
	\noindent\textit{Conclusion of Step~4.}
	Suppose that $2\sin(\theta/2)\le0.85$. For each
	$2\le j\le7$, put $r=|\omega_j|$. By
	\eqref{p8:upper} and \eqref{p8:radius-small},
	\[
		|1-\omega_j|^2
		=(1-r)^2+4r\sin^2\left(\frac{\arg\omega_j}{2}\right)
		\le(1-r)^2+0.85^2r
		\le0.85^2.
	\]
	The last inequality follows by convexity in $r$ and the
	endpoint values at $r=0.30$ and $r=1$.
	
	All six ratios therefore belong to both closed disks
	$|z|\le1$ and $|1-z|\le0.85$. Applying Lemma~\ref{walsh}
	separately on the two disks and using \eqref{p8:assumption},
	we obtain
	\[
	F(\omega_2,\ldots,\omega_7)
	\in h(\overline{\D})\cap
	h\bigl(\{z:|1-z|\le0.85\}\bigr)
	\cap\overline{\D}.
	\]
	By \eqref{p8:intersection}, we must have
	$F(\omega_2,\ldots,\omega_7)=1$.
	
	We have already shown that $h(z)-1$ has a unique zero in
	$\overline{\D}$ at $z=1$. Moreover, $h'(1)=-6/7\ne0$.
	Lemma~\ref{polar} therefore gives
	$\omega_2=\cdots=\omega_7=1$, contrary to the hypothesis.
	
	We conclude that $2\sin(\theta/2)>0.85$, and hence
	\[
	\cos(\theta/2)
	<\sqrt{1-\frac{0.85^2}{4}}<0.906.
	\]
	This proves \eqref{angle8}.
	
	\medskip
	\noindent\textbf{Step 5: The estimate $|\omega_3|>8/9$.}
	We shall prove that
	\begin{equation}\label{p8:third-target}
		|f_s(z)|>42,\qquad |s|\le1,\quad |z|\le\frac89.
	\end{equation}
	Recall from \eqref{p8:fs-expansion} that $f_s$ is affine
	in $s$. Thus it suffices to show that
	\begin{equation}\label{p8:third-circle}
		|f_0(z)|>42+|f_1(z)-f_0(z)|,
		\qquad |z|=\frac89.
	\end{equation}
	Indeed, \eqref{p8:third-circle} and the triangle inequality
	give \eqref{p8:third-target} on the boundary, and
	\eqref{p8:nonzero} allows us to apply the maximum modulus
	principle to $1/f_s$.
	
	Write $z=(8/9)u$, where $|u|=1$, and put
	$x=2-u-\bar u$. For a polynomial
	$P(z)=\sum_{j=0}^5a_jz^j$ with real coefficients, we have
\begin{equation}\label{p8:modulus}
	|P(ru)|^2
	=\sum_{j=0}^5 a_j^2r^{2j}
	+\sum_{j=1}^5(u^j+\bar u^j)
	\sum_{i=0}^{5-j}a_i a_{i+j}r^{2i+j},
\end{equation}
	where $r=8/9$. The quantities $u^j+\bar u^j$ are obtained
	from the recurrence
	\begin{equation}\label{p8:modulus-recurrence}
		u^{j+1}+\bar u^{j+1}
		=(2-x)(u^j+\bar u^j)
		-(u^{j-1}+\bar u^{j-1}).
	\end{equation}
	In particular, the right-hand side of
	\eqref{p8:modulus} is a polynomial in $x$ of degree at
	most five.
	
	For $L>1$, Cauchy's inequality gives
	\[
	(42+v)^2\le\frac{1764L}{L-1}+Lv^2,
	\qquad v\ge0.
	\]
	Consequently, \eqref{p8:third-circle} follows if
	\begin{equation}\label{p8:third-polynomial}
		|f_0(z)|^2-L|f_1(z)-f_0(z)|^2
		-\frac{1764L}{L-1}>0.
	\end{equation}
	Using the coefficients in \eqref{p8:fs-expansion} and
	\eqref{p8:modulus}--\eqref{p8:modulus-recurrence}, followed
	by \eqref{p8:coefficients}, we obtain the following strict
	lower bounds for the six Bernstein coefficients of the
	left-hand side of \eqref{p8:third-polynomial}.
	\begin{equation}\label{p8:third-table}
		\begin{array}{c|c|rrrrrr}
			x&L&b_0&b_1&b_2&b_3&b_4&b_5\\ \hline
			{[0,1]}&3.1&27&137&248&347&353&292\\
			{[1,4]}&2.7&174&160&82&2384&23634&153427
		\end{array}
	\end{equation}
	Every entry in \eqref{p8:third-table} is positive.
	By \eqref{p8:bernstein-bound}, this proves
	\eqref{p8:third-polynomial} and hence
	\eqref{p8:third-target}.
	
	Suppose now that $|\omega_3|\le8/9$. Since the critical
	points are ordered by increasing modulus,
	\[
	|\omega_j|\le|\omega_3|\le\frac89,
	\qquad 3\le j\le7.
	\]
	Fixing $\omega_2$ and applying Lemma~\ref{walsh} to the
	remaining five ratios, we obtain a point $|z|\le8/9$ with
	\[
	|F(\omega_2,\ldots,\omega_7)|
	=\frac{|f_{\omega_2}(z)|}{42}>1
	\]
	by \eqref{p8:third-target}. This contradicts
	\eqref{p8:assumption}. Hence $|\omega_3|>8/9$.
	
	Together with \eqref{p8:upper} and \eqref{angle8}, this
	completes the proof of part~(i).
\end{proof}

\subsection{Proof of Lemma~\ref{orientation}(ii)}\label{pair8}

\begin{proof}
	Put $\alpha=u_1$, $\beta=u_2$ and $R=9/8$. By
	Lemma~\ref{walsh}, we may replace $u_3,\ldots,u_6$ by a
	single point $z\in\overline{\D}$. It therefore suffices
	to prove
	\begin{equation}\label{p8:pair-target}
		|F(\alpha,\beta,z,z,z,z)|>1,\qquad |z|\le1,
	\end{equation}
	under the assumptions
\begin{equation}\label{p8:pair-assumptions}
	|\alpha|,|\beta|\le R,\qquad
	\Ima\alpha\le0\le\Ima\beta,\qquad
	\cos(\theta/2)\le0.906,
\end{equation}
	where $\theta$ is the smaller angle between $\alpha$
	and $\beta$.
	
	Expanding the integral in \eqref{p8:F}, we obtain
	\begin{equation}\label{p8:ABC}
		210F(\alpha,\beta,z,z,z,z)
		=A+B(\alpha+\beta)+C\alpha\beta,
	\end{equation}
	where
	\begin{equation}\label{p8:ABC-polynomials}
		\begin{aligned}
			A&=840-1120z+840z^2-336z^3+56z^4,\\
			B&=-280+560z-504z^2+224z^3-40z^4,\\
			C&=140-336z+336z^2-160z^3+30z^4.
		\end{aligned}
	\end{equation}
	The proof of \eqref{p8:pair-target} begins with an estimate
	on the unit circle. We divide the circle into two arcs
	according to the value of $x=|1-z|^2$.
	
	\medskip
	\noindent\textbf{Step 1: The arc $0\le x\le0.32$.}
	For $|z|=1$, direct multiplication in
	\eqref{p8:ABC-polynomials} gives
	\begin{equation}\label{p8:ABC-moduli}
		\begin{aligned}
			|A|^2&=78400+18816x-31360x^3+47040x^4,\\
			|B|^2&=1600+896x-4480x^3+11200x^4,\\
			|C|^2&=100+96x-1120x^3+4200x^4.
		\end{aligned}
	\end{equation}
	In particular,
	\begin{equation}\label{p8:AB-small}
		|A|\ge280+30x,\qquad
		|B|\le40+11.2x,
		\qquad 0\le x\le0.32.
	\end{equation}
	For the first inequality, the Bernstein coefficients of
	$|A|^2-(280+30x)^2$ on $[0,0.32]$ are
	\[
	0,\quad161.28,\quad307.2,\quad180.85888,\quad18.6056704.
	\]
	For the second inequality, \eqref{p8:ABC-moduli} gives
	\[
	(40+11.2x)^2-|B|^2
	=x^2(125.44+4480x-11200x^2)\ge0.
	\]
	
	The coefficient $C$ can be estimated more effectively by
	comparing it with $7B^2/(4A)$. Indeed, expansion of
	\eqref{p8:ABC-polynomials} gives
	\begin{equation}\label{p8:phase}
		|4AC-7B^2|^2
		=448^2x^2\bigl(
		1-150x^2+1930x^3+1575x^4
		+1050x^5+1750x^6\bigr).
	\end{equation}
	For $0\le x\le0.32$, the expression in parentheses is
	less than $100$. To see this, discard the negative term
	and evaluate the remaining polynomial at $x=0.32$.
	By \eqref{p8:AB-small} and \eqref{p8:phase},
	\begin{equation}\label{p8:C-error}
		\left|C-\frac{7B^2}{4A}\right|
		\le\frac{4480x}{4|A|}\le4x.
	\end{equation}
	
	We estimate the projection of
	$A+B(\alpha+\beta)+C\alpha\beta$ onto the direction of $A$.
	For fixed arguments of $\alpha$ and $\beta$, the projection
	is affine in each of $|\alpha|$ and $|\beta|$ separately.
	Its minimum on $[0,R]^2$ is therefore attained at a vertex.
	
	If either modulus is zero, \eqref{p8:AB-small} gives
	\[
	|A|-R|B|
	\ge280+30x-R(40+11.2x)>210.
	\]
	It remains to consider $|\alpha|=|\beta|=R$. Write
	\[
	\alpha+\beta=2R\cos(\theta/2)e^{\ii\gamma},
	\qquad
	\alpha\beta=R^2e^{2\ii\gamma},
	\]
	and put
	\[
	y=\Rea\left(-\frac{Be^{\ii\gamma}\bar A}
	{|B||A|}\right).
	\]
	Then $-1\le y\le1$ and
	\[
	\Rea\left(
	\frac{\bar A}{|A|}
	\frac{7B^2}{4A}\alpha\beta
	\right)
	=\frac{7R^2|B|^2}{4|A|}(2y^2-1).
	\]
	Using \eqref{p8:C-error}, we obtain
\begin{equation}\label{p8:projection}
	\Rea\left[\frac{\bar A}{|A|}
	\bigl(A+B(\alpha+\beta)+C\alpha\beta\bigr)\right]
	\ge |A|-2R|B|\cos(\theta/2)y
	+\frac{7R^2|B|^2}{4|A|}(2y^2-1)-4R^2x.
\end{equation}
	
	If $y\le0$, the right-hand side of \eqref{p8:projection}
	is bounded below by
	\[
	|A|-\frac{7R^2|B|^2}{4|A|}-4R^2x
	\ge280-\frac{7R^2\cdot44^2}{4\cdot280}
	-4R^2\cdot0.32>210.
	\]
	Suppose that $0\le y\le1$. By
	\eqref{p8:pair-assumptions}, the right-hand side of
	\eqref{p8:projection} is at least
	\[
	|A|-1.812R|B|y
	+\frac{7R^2|B|^2}{4|A|}(2y^2-1)-4R^2x.
	\]
	The last expression is decreasing in $y$ on $[0,1]$,
	since
	\[
	\frac{7R|B|}{|A|}
	\le\frac{7R\cdot44}{280}<1.812.
	\]
	Its minimum is therefore attained at $y=1$.
	
	The function
	\[
	(a,b)\longmapsto
	a-1.812Rb+\frac{7R^2b^2}{4a}
	\]
	is increasing in $a$ and decreasing in $b$ for
	$a\ge280$ and $0\le b\le44$. Substituting
	\eqref{p8:AB-small} into \eqref{p8:projection} and using
	\[
	\frac{(40+11.2x)^2}{280+30x}
	\ge\frac{40^2}{280},
	\]
	we conclude that the projection is at least
	\[
		280+30x-1.812R(40+11.2x)
		+\frac{7R^2\cdot40^2}{4\cdot280}-4R^2x
		=211.11625+2.1063x>210.
	\]
	Hence
	\begin{equation}\label{p8:small-arc}
		|A+B(\alpha+\beta)+C\alpha\beta|>210,
		\qquad 0\le x\le0.32.
	\end{equation}

	\medskip
	\noindent\textbf{Step 2: The arc $0.32\le x\le4$.}
	On the remaining arc, we first prove that
	\begin{equation}\label{real8}
		|A+sB|>210+R|B+sC|,
		\qquad -R\le s\le R.
	\end{equation}
	The significance of \eqref{real8} is that it gives the
	desired lower bound whenever one of $\alpha$ and $\beta$
	is real. Lemma~\ref{p8:opposite} will then allow us to
	remove the reality assumption.
	
	For real $s$, put
	\[
	P_s(x)=|A+sB|^2,\qquad
	Q_s(x)=|B+sC|^2.
	\]
	Using \eqref{p8:ABC-polynomials} and $z+\bar z=2-x$,
	we obtain the following coefficient table.
	\begin{equation}\label{p8:PQ}
		\begin{array}{c|cc}
			&P_s&Q_s\\ \hline
			1&(280-40s)^2&(40-10s)^2\\
			x&18816-1792s+896s^2
			&896-352s+96s^2\\
			x^2&5376s&336s\\
			x^3&112(s-1)(280-40s)
			&112(s-1)(40-10s)\\
			x^4&(840-280s)(56-40s)
			&(280-140s)(40-30s)
		\end{array}
	\end{equation}
	
	For $L>R^2$, Cauchy's inequality gives
	\[
	(210+Rv)^2
	\le\frac{44100L}{L-R^2}+Lv^2,\qquad v\ge0.
	\]
	Thus \eqref{real8} follows from
	\begin{equation}\label{p8:comparison}
		P_s(x)-LQ_s(x)-\frac{44100L}{L-R^2}>0.
	\end{equation}
	The left-hand side of \eqref{p8:comparison} is quadratic
	in $s$ and has degree at most four in $x$.
	
	For fixed $x$, denote the left-hand side of
	\eqref{p8:comparison} by $D(s)$. Its three Bernstein
	coefficients on $[-R,R]$ are
	\begin{equation}\label{p8:s-coefficients}
		D(-R),\qquad
		2D(0)-\frac{D(-R)+D(R)}2,\qquad
		D(R).
	\end{equation}
	Each expression in \eqref{p8:s-coefficients} is a
	polynomial in $x$. Applying \eqref{p8:coefficients} with
	$d=4$ to the three polynomials gives the following strict
	lower bounds for their Bernstein coefficients on the
	indicated intervals.
	\begin{equation}\label{p8:comparison-table}
		\begin{array}{c|c|rrr}
			x&L&D(-R)&
			\displaystyle 2D(0)-\frac{D(-R)+D(R)}2
			&D(R)\\[4pt] \hline
			{[0.32,0.8]}&7&268&15924&320\\
			{[0.8,1]}&4&1415&14575&4639\\
			{[1,1.5]}&2.9&6696&8279&1338\\
			{[1.5,4]}&2.9&10609&40265&35076
		\end{array}
	\end{equation}
	For example, the first entry in the last column is obtained
	by setting $s=9/8$ and $L=7$ in \eqref{p8:PQ} and applying
	\eqref{p8:coefficients} on $[0.32,0.8]$ to
	\[
	P_{9/8}(x)-7Q_{9/8}(x)
	-\frac{44100\cdot7}{7-81/64}.
	\]
	All entries in \eqref{p8:comparison-table} are positive.
	Applying \eqref{p8:bernstein-bound} first in $x$ and then
	in $s$ proves \eqref{p8:comparison} and hence
	\eqref{real8}.
	
	We now remove the assumption that one argument is real.
	For $0\le\rho\le R$, let
	\[
	m(\rho)=
	\min_{\substack{|\alpha|,|\beta|\le\rho\\
			\Ima\alpha\le0\le\Ima\beta}}
	|A+B(\alpha+\beta)+C\alpha\beta|.
	\]
	The function $m$ is continuous in $\rho$, as is seen by
	scaling both variables to the unit disk. By \eqref{real8}
	with $s=0$, we have $m(0)=|A|>210$.
	
	Suppose that $m(R)\le210$. By continuity, there exists
	$0<\rho\le R$ such that $m(\rho)=210$. Since the minimum
	is positive, Lemma~\ref{p8:opposite} gives a minimizing
	pair with one real coordinate. By symmetry, suppose that
	$\alpha=s\in[-R,R]$. Then \eqref{real8} gives
	\[
		|A+B(s+\beta)+Cs\beta|
		=|A+sB+(B+sC)\beta|
		\ge|A+sB|-R|B+sC|>210,
	\]
	a contradiction. We have therefore proved that
	\begin{equation}\label{p8:large-arc}
		|A+B(\alpha+\beta)+C\alpha\beta|>210,
		\qquad 0.32\le x\le4.
	\end{equation}

	\medskip
	\noindent\textbf{Step 3: Extension to the closed unit disk.}
	Combining \eqref{p8:ABC}, \eqref{p8:small-arc} and
	\eqref{p8:large-arc}, we obtain
	\begin{equation}\label{p8:boundary}
		|F(\alpha,\beta,z,z,z,z)|>1,\qquad |z|=1.
	\end{equation}
	To apply the maximum modulus principle to the reciprocal,
	we must first exclude zeros in $\D$.
	
	For $0\le t\le1$, consider the polynomial
	\[
	F(t\alpha,t\beta,z,z,z,z)
	\]
	as a function of $z$. Simultaneous scaling of $\alpha$
	and $\beta$ preserves the angle between them and decreases
	their moduli. Hence the proofs of \eqref{p8:small-arc}
	and \eqref{p8:large-arc} give
	\[
	|F(t\alpha,t\beta,z,z,z,z)|>1,
	\qquad |z|=1,\quad 0\le t\le1.
	\]
	At $t=0$, the polynomial has no zeros in
	$\overline{\D}$ by \eqref{p8:nonzero}. Since no zero
	can cross the unit circle during the deformation, the
	argument principle implies that the polynomial at $t=1$
	also has no zeros in $\overline{\D}$.
	
	Applying the maximum modulus principle to the reciprocal
	and using \eqref{p8:boundary}, we obtain
	\eqref{p8:pair-target}. This proves part~(ii).
\end{proof}

\section{Proof of Proposition~\ref{intro:poisson}:
	the area estimate}\label{sec:area}

\definecolor{smInk}{HTML}{20394D}
\definecolor{smBlue}{HTML}{255F97}
\definecolor{smSea}{HTML}{007872}
\definecolor{smRust}{HTML}{AB4524}
\definecolor{smPale}{HTML}{BCD0D9}
\tikzset{
  sm diagram/.style={font=\small,text=smInk,line cap=round,line join=round,
                     >={Latex[length=1.65mm,width=1.2mm]},inner sep=3.0pt},
  sm axis/.style={smInk!70,line width=0.45pt,->},
  sm guide/.style={smInk!60,line width=0.45pt,dash pattern=on 2.3pt off 2pt},
  sm curve/.style={smBlue,line width=0.92pt},
  sm cut/.style={smSea,line width=1.35pt},
  sm slice/.style={smRust,line width=1.25pt},
  sm dot/.style={circle,fill=smInk,inner sep=1.43pt,outer sep=0pt},
  sm open/.style={circle,draw=smInk,fill=white,line width=0.75pt,
                  inner sep=1.53pt,outer sep=0pt}
}

We use the normalization of the inverse branch introduced
in \sect{sec:notation}. Since $f(\D)$ contains no critical
point of $p$, the Koebe one-quarter theorem
(see~\cite[p.~18, Theorem~I.4.1]{GM05}) gives
\[
|\zeta_i|\ge\frac14,\qquad 1\le i\le n-1.
\]
If \eqref{bad} holds, the identity $p(\zeta_*)=1$ also gives
$|\zeta_*|\ge n$.

The first inequality in \eqref{hand:base} will follow from
an area identity relating the interior and exterior conformal
maps of a Jordan curve.

\subsection{Green functions and boundary normalization}

For $s>1/2$, put
\[
T_s=\{w\in\C:|w-s|<s\}
\]
and let $\Omega_s$ be the component of $p^{-1}(T_s)$
containing $f((0,1))$. In particular, $\Omega_1=\Omega$.

The domain $\Omega_s$ is simply connected. Indeed, if a
Jordan curve lies in $\Omega_s$, the maximum modulus
principle applied to $p-s$ shows that its interior lies
in $p^{-1}(T_s)$ and hence in $\Omega_s$. Moreover,
$p:\Omega_s\to T_s$ is proper, and $0$ lies on a regular
analytic arc of $\partial\Omega_s$ because $p(0)=0$
and $p'(0)=1$.

For a Greenian domain $U$, let $G_U(z,a)$ denote its
Green function with pole at $a$ and singular part
$-\log|z-a|$. At a regular boundary point $b$, write
$\mathcal P_U(a,b)$ for the inward normal derivative of
$G_U(z,a)$ with respect to $z$ at $b$. We shall use the
abbreviation
\[
X(z)=\mathcal P_\Omega(z,0).
\]

By the Riemann mapping theorem
(see~\cite[p.~283, Theorem~14.8]{Rud87}), choose a conformal
map $\Omega_s\to\D$. Its modulus tends to one at the boundary,
since the inverse image of every compact subdisk is compact.
Near $0$ the map is zero-free. Straighten the analytic boundary
arc and apply Schwarz reflection to $\ii$ times a local logarithm
of the map (see~\cite[p.~237, Theorem~11.14]{Rud87}).
The imaginary part of this function tends to zero on the arc.
The extension is conformal at $0$. Indeed, a zero of order
at least two in the expansion about the boundary value would
make the imaginary part change sign in the interior half-disk.
Sending the image of $0$ to infinity and rescaling by a positive
constant, we obtain a conformal map
\[
\Psi_s:\Omega_s\longrightarrow
\HH:=\{Z\in\C:\Rea Z>0\}
\]
normalized by
\begin{equation}\label{ar:normalization}
	\Psi_s(z)=\frac2z+O(1),\qquad z\to0.
\end{equation}
The normalization determines $\Psi_s$ up to an additive
purely imaginary constant.

In half-plane coordinates the Green function is the logarithm
of the ratio of the distances to the reflected pole and the
pole itself. Indeed, the logarithm vanishes on the imaginary
axis and at infinity and has the prescribed singularity at the
pole. Pulling it back by $\Psi_s$ gives
\[
G_{\Omega_s}(z,t)
=\log\left|
\frac{\Psi_s(t)+\overline{\Psi_s(z)}}
{\Psi_s(t)-\Psi_s(z)}
\right|.
\]
Since the inward normal at $0$ points along the positive
real axis, \eqref{ar:normalization} yields
\[
G_{\Omega_s}(z,t)
=t\Rea\Psi_s(z)+O(t^2),
\qquad t\downarrow0.
\]
Consequently,
\begin{equation}\label{ar:poisson}
	\mathcal P_{\Omega_s}(z,0)=\Rea\Psi_s(z).
\end{equation}
By \eqref{ar:poisson} with $s=1$, every critical point $\zeta_i\in\Omega$ satisfies
\begin{equation}\label{ar:critical}
	x_i=\Rea\Psi_1(\zeta_i).
\end{equation}

\subsection{An area identity for a Jordan curve}

For a holomorphic function
$F(w)=\sum_{j=0}^\infty c_jw^j$ on $\D$, write
\[
\|F\|_{\mathcal D}^2
:=\frac1\pi\int_\D|F'(w)|^2\dd A(w)
=\sum_{j=1}^\infty j|c_j|^2,
\]
where $\dd A$ denotes Euclidean area measure.

Let $U$ be a bounded Jordan domain with analytic boundary
passing through the origin. Choose conformal maps
\[
\varphi:\D\longrightarrow U,\qquad
\psi:\D\longrightarrow
\widehat{\C}\setminus\overline U
\]
such that
\[
\varphi(0)=b,\qquad \psi(0)=\infty,\qquad
\varphi(1)=\psi(1)=0.
\]
Writing $a$ for the residue of $\psi$ at $0$, we may
express the maps in the form
\begin{equation}\label{ar:maps}
	\varphi(w)=b(1-w)e^{F(w)},\qquad
	\psi(v)=a\frac{1-v}{v}e^{H(v)},
\end{equation}
where $F(0)=H(0)=0$. Both $F$ and $H$ extend holomorphically
across the unit circle. Put
\[
A=|\varphi'(1)|,\qquad B=|\psi'(1)|.
\]

\begin{lem}\label{area}
	Under the above assumptions,
	\begin{equation}\label{ar:identity}
		\log\frac{AB}{|b|^2}
		=\|F\|_{\mathcal D}^2+\|H\|_{\mathcal D}^2.
	\end{equation}
	Moreover,
	\begin{equation}\label{ar:exterior}
		\left\|
		\log\frac{\psi(v)}
		{(\psi(v)-b)(1-v)}
		\right\|_{\mathcal D}^2
		\le\log\frac{AB}{|b|^2}.
	\end{equation}
\end{lem}

\begin{proof}
	The identity follows by computing the integral of
	$1/(\pi|z|^2)$ on the two sides of $\partial U$.
	
	\medskip
	\noindent\textbf{Step 1: The contribution from the interior.}
	For $\varepsilon>0$, consider
	\[
	\frac1\pi\int_{U\cap\{|z|>\varepsilon\}}
	\frac{\dd A(z)}{|z|^2}.
	\]
	By \eqref{ar:maps},
	\[
	\frac{\varphi'(w)}{\varphi(w)}
	=F'(w)-\frac1{1-w}.
	\]
	Since $\varphi(1)=0$ and $|\varphi'(1)|=A$, we have
	\[
	|\varphi(w)|=A|1-w|+O(|1-w|^2)
	\qquad(w\to1).
	\]
	Thus the change of variables $z=\varphi(w)$ gives
	\begin{equation}\label{ar:interior-integral}
		\frac1\pi\int_{U\cap\{|z|>\varepsilon\}}
		\frac{\dd A(z)}{|z|^2}
		=
		\frac1\pi
		\int_{\D\cap\{|1-w|>\varepsilon/A\}}
		\left|F'(w)-\frac1{1-w}\right|^2
		\dd A(w)+o(1).
	\end{equation}
	Indeed, replacing the exact preimage of $|z|=\varepsilon$
	by the circle $|1-w|=\varepsilon/A$ changes the integral
	by $o(1)$, since the ratio of the two cut-off radii tends
	to one.
	
	For $0<\eta<2$, write $w=1-\rho e^{-\ii t}$. Since
	$|w|^2=1-2\rho\cos t+\rho^2$, the radial limits are
	$\eta<\rho<2\cos t$, as shown in Figure~\ref{fig:polar-cutoff}.
	Integrating $\dd\rho/\rho$ along each ray gives
	\begin{equation}\label{ar:singular-integral}
		\begin{aligned}
			\frac1\pi
			\int_{\D\cap\{|1-w|>\eta\}}
			\frac{\dd A(w)}{|1-w|^2}
			&=\frac2\pi\int_0^{\arccos(\eta/2)}
			\log\frac{2\cos t}{\eta}\dd t\\
			&=-\log\eta+o(1),
			\qquad\eta\downarrow0.
		\end{aligned}
	\end{equation}
	For the second equality in \eqref{ar:singular-integral}, use
	\[
	\int_0^{\pi/2}\log(2\cos t)\dd t=0,\qquad
	\frac{\pi}{2}-\arccos(\eta/2)=O(\eta).
	\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[sm diagram]
  \begin{scope}[x=1.98cm,y=1.98cm]
    \coordinate (P) at (1,0);
    \coordinate (A) at ($(P)+(145:0.6)$);
    \coordinate (B) at (-0.34202014,0.93969262);
    \fill[smSea!10] (0,0) circle[radius=1];
    \begin{scope}
      \clip (0,0) circle[radius=1];
      \fill[white] (P) circle[radius=0.6];
      \draw[sm cut] (P) circle[radius=0.6];
    \end{scope}
    \draw[sm curve] (0,0) circle[radius=1];
    \draw[sm axis] (-1.14,0)--(1.34,0) node[right] {$\Rea w$};
    \draw[sm guide] (P)--(A);
    \draw[sm slice] (A)--(B);
    \draw[smRust,line width=0.6pt] (P) ++(145:0.26)
      arc[start angle=145,end angle=180,radius=0.26];
    \node[smRust] at ($(P)+(162.5:0.385)$) {$t$};
    \node[sm dot,fill=smRust] at (A) {};
    \node[sm dot,fill=smRust] at (B) {};
    \node[above right=4pt,smRust] at (B) {$\rho=2\cos t$};
    \node[sm dot] at (0,0) {} node[below] at (0,0) {$0$};
    \node[sm open] at (P) {} node[below right] at (P) {$1$};
    \node[smBlue] at (-0.56,-0.45) {$\D$};
    \node[smSea] at (1.31,-0.49) {$\rho=\eta$};
    \draw[smSea,thin] (1.045,-0.49)--(0.755,-0.49)--(0.541,-0.386);
  \end{scope}
  \begin{scope}[shift={(7.75cm,-1.47cm)},x=2.28cm,y=2.30cm]
    \def\smangle{1.266104}
    \def\smheight{ln(cos(deg(\x))/0.3)}
    \path[fill=smSea!10] (-\smangle,0)
      plot[domain=-\smangle:\smangle,samples=105] (\x,{\smheight})--cycle;
    \draw[sm axis] (-1.47,0)--(1.48,0) node[above right] {$t$};
    \draw[sm axis] (0,-0.08)--(0,1.51) node[above] {$\log(\rho/\eta)$};
    \draw[sm curve] plot[domain=-\smangle:\smangle,samples=105] (\x,{\smheight});
    \draw[sm cut] (-\smangle,0)--(\smangle,0);
    \draw[sm slice] (0.610865,0)--(0.610865,{ln(cos(35)/0.3)})
      node[sm dot,fill=smRust] {};
    \node[sm dot,fill=smRust] at (0.610865,0) {};
    \node[smRust,below=1.5pt] at (0.610865,0) {$t$};
    \node[below left] at (0,0) {$0$};
    \node[below=1.5pt] at (-\smangle,0) {$-\arccos(\eta/2)$};
    \node[below=1.5pt] at (\smangle,0) {$\arccos(\eta/2)$};
    \node[smBlue] at (-0.57,0.54) {$\displaystyle\log\frac{2\cos t}{\eta}$};
  \end{scope}
\end{tikzpicture}
\caption{Polar coordinates about $1$ in \eqref{ar:singular-integral},
shown for $\eta=0.6$. The radial segment on the left becomes a vertical
segment of length $\log(2\cos t/\eta)$ on the right.}
\label{fig:polar-cutoff}
\end{figure}

	Furthermore, orthogonality of the monomials in the unit
	disk and $F(0)=0$ give
	\begin{equation}\label{ar:cross}
		\frac1\pi\int_\D
		\frac{F'(w)}{1-\bar w}\dd A(w)=F(1).
	\end{equation}
	The integrand in \eqref{ar:cross} is absolutely integrable
	because $F'$ is bounded on $\overline{\D}$.
	
	Expanding the square in \eqref{ar:interior-integral} and
	using \eqref{ar:singular-integral} and \eqref{ar:cross},
	we obtain
	\begin{equation}\label{ar:inside}
		\frac1\pi\int_{U\cap\{|z|>\varepsilon\}}
		\frac{\dd A(z)}{|z|^2}
		=\log\frac A\varepsilon
		+\|F\|_{\mathcal D}^2-2\Rea F(1)+o(1).
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 2: The contribution from the exterior.}
	By \eqref{ar:maps},
	\[
	\frac{\psi'(v)}{\psi(v)}
	=H'(v)-\frac1{1-v}-\frac1v.
	\]
	The singularities at $v=1$ and $v=0$ correspond to
	$z=0$ and $z=\infty$, respectively. Since
	\[
	|\psi(v)|=B|1-v|+O(|1-v|^2)
	\qquad(v\to1)
	\]
	and
	\[
	\psi(v)=\frac av+O(1)
	\qquad(v\to0),
	\]
	the cut-offs $|z|=\varepsilon$ and $|z|=R$ correspond,
	up to relative errors tending to zero, to
	\[
	|1-v|=\frac{\varepsilon}{B},
	\qquad
	|v|=\frac{|a|}{R}.
	\]
	
	The cross terms involving $1/v$ have integral zero over
	$\D$. Indeed, for any function $J$ holomorphic on $\D$
	for which the integral is absolutely convergent,
	\[
	\int_\D\frac{J(v)}{\bar v}\dd A(v)=0
	\]
	by integration over concentric circles. We apply the identity
	to $J(v)=H'(v)$ and $J(v)=1/(1-v)$.
	
	Using \eqref{ar:singular-integral} and the analogue of
	\eqref{ar:cross} for $H$, we obtain
	\begin{equation}\label{ar:outside-integral}
		\frac1\pi
		\int_{\{\varepsilon<|z|<R\}\setminus\overline U}
		\frac{\dd A(z)}{|z|^2}
		=
		2\log\frac R{|a|}
		+\log\frac B\varepsilon
		+\|H\|_{\mathcal D}^2-2\Rea H(1)+o(1)
	\end{equation}
	as $\varepsilon\downarrow0$ and $R\to\infty$.
	
	\medskip
	\noindent\textbf{Step 3: The area identity.}
	For sufficiently large $R$, the sum of the integrals
	in \eqref{ar:inside} and \eqref{ar:outside-integral} is
	\[
	\frac1\pi\int_{\varepsilon<|z|<R}
	\frac{\dd A(z)}{|z|^2}
	=2\log\frac R\varepsilon.
	\]
	Adding \eqref{ar:inside} and \eqref{ar:outside-integral},
	cancelling the logarithmic terms and passing to the limit
	gives
	\[
	\|F\|_{\mathcal D}^2+\|H\|_{\mathcal D}^2
	=2\Rea F(1)+2\Rea H(1)
	+2\log|a|-\log(AB).
	\]
	Differentiating \eqref{ar:maps} at $1$, we find that
	\[
	A=|b|e^{\Rea F(1)},\qquad
	B=|a|e^{\Rea H(1)}.
	\]
	Substitution yields \eqref{ar:identity}.
	
	\medskip
	\noindent\textbf{Step 4: The exterior estimate.}
	Consider the M\"obius transformation
	\[
	M(z)=\frac{z}{1-z/b}.
	\]
	Since $M(b)=\infty$ and $M(\infty)=-b$, the transformation
	interchanges the bounded and unbounded components of the
	complement of the boundary curve. Moreover,
	$M(0)=0$ and $M'(0)=1$, so the product of the boundary
	derivatives remains $AB$.
	
	The new interior map is $M\circ\psi$, and
	\[
	\frac{M(\psi(v))}{-b(1-v)}
	=\frac{\psi(v)}{(\psi(v)-b)(1-v)}.
	\]
	Applying \eqref{ar:identity} to the transformed curve and
	discarding the nonnegative exterior Dirichlet integral gives
	\eqref{ar:exterior}.
\end{proof}

\subsection{Application to polynomial lemniscates}

We now apply Lemma~\ref{area} to the domains $\Omega_s$.
Their boundaries need not be Jordan curves, so we first
approximate $\Omega_s$ from within by Jordan domains with
analytic boundaries.

\begin{cor}\label{energy}
	Let $s>1/2$ and let $\varphi:\D\to\Omega_s$ be a conformal
	map satisfying $\varphi(0)=b$ and $\varphi(1)=0$. Write
	\[
	\varphi(w)=b(1-w)e^{F(w)},\qquad F(0)=0.
	\]
	Then
	\begin{equation}\label{dir}
		\|F\|_{\mathcal D}^2
		\le\log\frac{ns}
		{\mathcal P_{\Omega_s}(b,0)|b|^2}.
	\end{equation}
	Moreover, there exist constants $a_s\ne0$ and $B_s\in\C$,
	depending only on $\Omega_s$, such that for every
	$b\in\Omega_s$, with $y=-b/a_s$,
	\begin{equation}\label{outside}
		|1-y|^2+
		\frac12\left|1+\frac{2B_sy}{a_s}+y^2\right|^2
		\le\log\frac{ns}
		{\mathcal P_{\Omega_s}(b,0)|b|^2}.
	\end{equation}
\end{cor}

\begin{proof}
	\noindent\textbf{Step 1: An upper bound for the exterior
		boundary derivative.}
	Choose $\chi:\D\to\Omega_s$ with $\chi(1)=0$ by composing
	$\Psi_s^{-1}$ with a half-plane map taking $1$ to infinity.
	The expansion in \eqref{ar:normalization} shows that $\chi$
	extends conformally across $1$.
	
	For $0<r<1$, put
	\[
	U_r=\chi(1-r+r\D).
	\]
	The domains $U_r$ have analytic Jordan boundaries, are
	tangent to $\partial\Omega_s$ at $0$, and increase to
	$\Omega_s$ as $r\uparrow1$.
	
	Let $\psi_r$ be the conformal map of $\D$ onto
	$\widehat{\C}\setminus\overline{U_r}$ satisfying
	\[
	\psi_r(0)=\infty,\qquad\psi_r(1)=0.
	\]
	We claim that
	\begin{equation}\label{ar:exterior-speed}
		|\psi_r'(1)|\le ns.
	\end{equation}
	Indeed, the exterior of $\overline{U_r}$ contains
	\[
	\{z:|p(z)-s|>s\}\cup\{\infty\}.
	\]
	Every bounded component of $\{|p-s|>s\}$ would contradict
	the maximum modulus principle. Since $\{|p-s|>s\}$ contains
	a neighborhood of infinity with the point at infinity removed,
	it is connected. Its Green function with pole at infinity is
	\[
	\frac1n\log\left|1-\frac{p(z)}s\right|.
	\]
	Since $p(0)=0$ and $p'(0)=1$, the inward normal derivative
	of the Green function at $0$, taken from the exterior side,
	is $1/(ns)$. On $\{|p-s|>s\}$ the exterior Green function
	of $\overline{U_r}$ minus $\frac1n\log|1-p/s|$ is harmonic
	even at infinity, since the logarithmic terms cancel.
	Its boundary values are nonnegative, so it is nonnegative
	by the minimum principle. Both Green functions vanish at $0$.
	Dividing their values at $-t$ by $t>0$ and letting $t\downarrow0$
	gives
	\[
	\frac1{|\psi_r'(1)|}\ge\frac1{ns},
	\]
	which proves \eqref{ar:exterior-speed}.
	
	\medskip
	\noindent\textbf{Step 2: The interior Dirichlet integral.}
	Fix $b\in\Omega_s$. For $r$ sufficiently close to $1$,
	we have $b\in U_r$. Choose the conformal map
	$\varphi_r:\D\to U_r$ satisfying
	\[
	\varphi_r(0)=b,\qquad\varphi_r(1)=0,
	\]
	and write
	\[
	\varphi_r(w)=b(1-w)e^{F_r(w)},\qquad F_r(0)=0.
	\]
	By Lemma~\ref{area} and \eqref{ar:exterior-speed},
	\begin{equation}\label{ar:exhaustion}
		\|F_r\|_{\mathcal D}^2
		\le\log\frac{ns|\varphi_r'(1)|}{|b|^2}.
	\end{equation}
	
	To compute the limit of the boundary derivative, put
	$\xi=\chi^{-1}(b)$. In the disk coordinates
	$w\mapsto\chi(1-r+rw)$, the point $b$ corresponds to
	\[
	\xi_r=\frac{\xi-1+r}{r}.
	\]
	The Poisson kernel of the unit disk
	(see~\cite[p.~5, formula~(I.1.7)]{GM05}) gives
	\[
	\frac1{|\varphi_r'(1)|}
	=\frac{1-|\xi_r|^2}
	{r|\chi'(1)|\,|1-\xi_r|^2}.
	\]
	Since $\xi_r\to\xi$ as $r\uparrow1$, we obtain
	\begin{equation}\label{ar:speed-limit}
		\lim_{r\uparrow1}|\varphi_r'(1)|
		=\frac1{\mathcal P_{\Omega_s}(b,0)}.
	\end{equation}
	
	The map $\varphi_r$ is the composition of
	$w\mapsto\chi(1-r+rw)$ with the disk automorphism
	\[
	w\longmapsto
	\frac{\xi_r+\frac{1-\xi_r}{1-\bar\xi_r}w}
	     {1+\bar\xi_r\frac{1-\xi_r}{1-\bar\xi_r}w}
	\]
	that sends $0$ to $\xi_r$ and fixes $1$. Since $\xi_r\to\xi$,
	we have $\varphi_r\to\varphi$ locally uniformly. The logarithms
	$F_r$ normalized by $F_r(0)=0$ therefore converge locally
	uniformly to $F$. Lower semicontinuity of the Dirichlet integral,
	which also follows directly from its coefficient
	representation, gives
	\[
	\|F\|_{\mathcal D}^2
	\le\liminf_{r\uparrow1}\|F_r\|_{\mathcal D}^2.
	\]
	Combining \eqref{ar:exhaustion} and \eqref{ar:speed-limit}
	proves \eqref{dir}.
	
	\medskip
	\noindent\textbf{Step 3: The first two exterior coefficients.}
	Write the Laurent expansion of $\psi_r$ at the origin as
	\[
	\psi_r(v)=\frac{a_r}{v}+B_r+O(v).
	\]
	The exhaustion $U_r$ is independent of $b$. Choose a disk
	$D(z_0,\delta)\subset U_r$ for all $r$ sufficiently close to $1$.
	The map $v\mapsto\delta/(\psi_r(v)-z_0)$ sends $\D$ into $\D$
	and vanishes at $0$. Schwarz's lemma
	(see~\cite[p.~254, Theorem~12.2]{Rud87}) gives $|a_r|\ge\delta$.
	The function $v\psi_r(v)$ is holomorphic on $\overline{\D}$
	and bounded on the circle by $\sup_{\Omega_s}|z|$. Hence
	$|a_r|\le\sup_{\Omega_s}|z|$. Furthermore,
	\[
	B_r=\frac1{2\pi}\int_0^{2\pi}
	\psi_r(e^{\ii t})\dd t
	\]
	is bounded because $\partial U_r\subset\overline{\Omega_s}$.
	
	Passing to a subsequence independent of $b$, we may assume
	that
	\begin{equation}\label{ar:coeff-limit}
		a_r\to a_s\ne0,\qquad B_r\to B_s.
	\end{equation}
	For each fixed $b\in\Omega_s$, expansion at $v=0$ gives
	\begin{equation}\label{ar:coefficient-expansion}
		\log\frac{\psi_r(v)}
		{(\psi_r(v)-b)(1-v)}
		= \left(1+\frac{b}{a_r}\right)v
		+\frac12\left(
		1-\frac{2B_rb}{a_r^2}+\frac{b^2}{a_r^2}
		\right)v^2+O(v^3).
	\end{equation}
	By \eqref{ar:exterior}, the Dirichlet integral of the
	left-hand side of \eqref{ar:coefficient-expansion} is at
	most
	\[
	\log\frac{ns|\varphi_r'(1)|}{|b|^2}.
	\]
	Keeping only the first two terms in its coefficient
	representation, we obtain
	\[
	\left|1+\frac{b}{a_r}\right|^2
	+\frac12\left|
	1-\frac{2B_rb}{a_r^2}+\frac{b^2}{a_r^2}
	\right|^2
	\le\log\frac{ns|\varphi_r'(1)|}{|b|^2}.
	\]
	Letting $r\uparrow1$ along the subsequence in
	\eqref{ar:coeff-limit} and using \eqref{ar:speed-limit}
	proves \eqref{outside}.
\end{proof}

\begin{proof}[Proof of the first inequality in
	Proposition~\ref{intro:poisson}]
	If $\zeta_i\in\Omega$, take $s=1$ and $b=\zeta_i$ in
	\eqref{dir}. Since the Dirichlet integral is nonnegative,
	\[
	0\le\log\frac{n}{x_i|\zeta_i|^2}.
	\]
	Hence $x_i|\zeta_i|^2\le n$. If $\zeta_i\notin\Omega$,
	the same inequality follows from the definition $x_i=0$.
\end{proof}

\section{Proof of Proposition~\ref{intro:poisson}:
	the inverse branch}\label{sec:inverse}

We now turn to the second inequality in \eqref{hand:base}.
The main idea is to express the numbers $x_i$ as the real
parts of critical points of a proper holomorphic map of
the right half-plane. We then estimate how far the inverse
branch fixing infinity can be continued along horizontal
lines.

\subsection{Two functions of the critical real parts}

For a nonzero vector $a=(a_1,\ldots,a_k)$ with nonnegative
entries, put
\begin{equation}\label{iv:vector}
    A=\sum_{i=1}^k a_i,\qquad
    a_*=\max_{1\le i\le k}a_i,
    \qquad C(a)=\frac{\sum_{i=1}^k a_i^2+a_*^2}{A+a_*},
    \qquad g(a)=A+C(a).
\end{equation}
We set $C(0)=g(0)=0$. For an empty list we also set
$A=a_*=C=g=0$. The bound $A+a_*$ suffices for
Proposition~\ref{intro:poisson}. We use $g(a)$ for the sharper
inverse estimate in \sect{sec:strong}.

Since $\sum_{i=1}^k a_i^2\le Aa_*$, we have
\[
\frac{\sum_{i=1}^k a_i^2}{A}
\le C(a)\le a_*.
\]
Consequently,
\begin{equation}\label{iv:vector-bounds}
	A^2+2\sum_{i=1}^k a_i^2
	\le g(a)^2,\qquad
	g(a)\le A+a_*.
\end{equation}

We shall also use the subadditivity of $g$. If either vector is
zero, equality is immediate. Otherwise, for nonnegative
vectors $a$ and $b$ of the same dimension, append $a_*$
and $b_*$ as additional coordinates. Cauchy's inequality
gives
\[
\frac{\sum_{i=1}^k(a_i+b_i)^2+(a_*+b_*)^2}
{\sum_{i=1}^k(a_i+b_i)+a_*+b_*}
\le C(a)+C(b).
\]
For a nonnegative vector $u$, the function
\[
t\longmapsto
\frac{\sum_{i=1}^k u_i^2+t^2}
{\sum_{i=1}^k u_i+t}
\]
is increasing for $t\ge\max_{1\le i\le k} u_i$, as follows by
differentiation and the inequality
$\sum_{i=1}^k u_i^2\le t\sum_{i=1}^k u_i$.
Since $\max_{1\le i\le k}(a_i+b_i)\le a_*+b_*$, we conclude that
\begin{equation}\label{iv:subadditive}
	C(a+b)\le C(a)+C(b),\qquad
	g(a+b)\le g(a)+g(b).
\end{equation}

\subsection{A hyperbolic derivative estimate}

The following lemma is related to Goel's comparison theorem
for finite Blaschke products~\cite[Lemma~2.3]{Goe26c}.
The use of arbitrary positive weights will allow us to
adapt the estimate to the real parts of the critical points.

\begin{lem}\label{hyp}
	Let $B$ be a proper holomorphic map between simply connected
	hyperbolic plane domains. Let $b_1,\ldots,b_k$ be its
	critical points, counted with multiplicity, and let $\beta$
	denote the modulus of its hyperbolic derivative.
	
	At a regular point $z$, let $G_i$ denote the Green function
	of the source domain with pole $b_i$, evaluated at $z$.
	For any positive numbers $w_1,\ldots,w_k$ satisfying
	$\sum_{i=1}^k w_i=1$, we have
	\begin{equation}\label{metric}
		-\log\beta
		\le\sum_{i=1}^k w_i
		\left[
		H\left(\left(1+\frac1{w_i}\right)G_i\right)
		-H(G_i)
		\right],
	\end{equation}
	where
	\[
	H(t)=\log\frac{\sinh t}{t},\qquad H(0)=0.
	\]
\end{lem}

\begin{proof}
	By conformal invariance, we may assume that both domains
	are the unit disk. In disk coordinates, $B$ is a finite
	Blaschke product. Indeed, properness implies that
	$|B(z)|\to1$ as $|z|\to1$ and that $B$ has only finitely
	many zeros. Dividing $B$ by the Blaschke product formed
	from its zeros and applying the maximum modulus principle
	to the quotient and its reciprocal shows that the quotient
	is a unimodular constant.
	
	We use the hyperbolic metric of curvature $-1$ and denote
	its Laplacian by $\Delta_{\mathrm{hyp}}$. In the unit disk,
	\[
	\beta(z)=
	\frac{(1-|z|^2)|B'(z)|}{1-|B(z)|^2}.
	\]
	Put $u=-\log\beta$. Direct differentiation gives
	\begin{equation}\label{iv:curvature}
		\Delta_{\mathrm{hyp}}u=1-e^{-2u}
	\end{equation}
	away from the critical points of $B$. To check the boundary
	limit, write the zeros of $B$ as $a_1,\ldots,a_N$, with
	multiplicities. Logarithmic differentiation on $|\xi|=1$ gives
	\begin{equation}\label{iv:blaschke-circle}
		\frac{\xi B'(\xi)}{B(\xi)}
		=\sum_{j=1}^N\frac{1-|a_j|^2}{|\xi-a_j|^2}>0 .
	\end{equation}
	Thus $B'$ has no zero on the circle. Its change of argument
	there is $2\pi(N-1)$ by \eqref{iv:blaschke-circle}, so $B'$
	has exactly $N-1$ zeros in $\D$ by the argument principle
	(see~\cite[p.~225, Theorem~10.43(a)]{Rud87}).
	The radial Taylor expansion gives
	\[
	1-|B(r\xi)|^2=(1-r^2)|B'(\xi)|+O((1-r)^2)
	\]
	uniformly in $\xi$. Since $|B'|$ has a positive minimum on
	the circle, we obtain
	\begin{equation}\label{iv:boundary-limit}
		\lim_{|z|\to1}u(z)=0.
	\end{equation}
	
	For each $i$, the Green function $G_i$ satisfies
	\[
	\Delta_{\mathrm{hyp}}G_i=0,\qquad
	|\nabla_{\mathrm{hyp}}G_i|=\sinh G_i
	\]
	away from $b_i$. The second identity follows by mapping
	$b_i$ to the origin and using $G_i(z)=-\log|z|$ in the
	resulting coordinates.
	
	For $a>0$, define
	\[
	V_a(t)=H((1+a)t)-H(t)
	=\log\frac{\sinh((1+a)t)}{(1+a)\sinh t}.
	\]
	A direct calculation gives
	\[
	V_a''(t)\sinh^2t
	=1-\frac{(1+a)^2\sinh^2t}{\sinh^2((1+a)t)}
	=1-e^{-2V_a(t)}.
	\]
	Hence the chain rule yields
	\begin{equation}\label{iv:model-curvature}
		\Delta_{\mathrm{hyp}}V_a(G_i)
		=1-e^{-2V_a(G_i)}.
	\end{equation}
	Moreover,
	\[
	V_a(t)=at+O(1)\quad(t\to\infty),
	\qquad V_a(0)=0.
	\]
	
	Fix the weights $w_1,\ldots,w_k$ and put
	\[
	U=\sum_{i=1}^k w_iV_{1/w_i}(G_i).
	\]
	Near a critical point of multiplicity $m$, exactly $m$
	terms in the sum have a logarithmic singularity. Since
	\[
	w_iV_{1/w_i}(G_i)=G_i+O(1)
	\]
	near $b_i$, the difference $u-U$ is bounded near every
	critical point.
	
	The function $t\mapsto1-e^{-2t}$ is concave. Thus
	\eqref{iv:model-curvature} and Jensen's inequality give
	\begin{equation}\label{iv:supersolution}
		\Delta_{\mathrm{hyp}}U
		=\sum_{i=1}^k w_i
		\left(1-e^{-2V_{1/w_i}(G_i)}\right)
		\le1-e^{-2U}.
	\end{equation}
	Combining \eqref{iv:curvature} and
	\eqref{iv:supersolution}, we obtain
	\[
	\Delta_{\mathrm{hyp}}(u-U)
	\ge e^{-2U}-e^{-2u}>0
	\qquad\text{wherever }u>U.
	\]
	For $\varepsilon>0$ subtract $\varepsilon\sum_{i=1}^k G_i$
	from $u-U$. The difference tends to $-\infty$ at every
	critical point and to zero on the unit circle by
	\eqref{iv:boundary-limit}. A positive maximum would occur
	at a regular point where $u>U$. There the hyperbolic
	Laplacian of the difference is strictly positive, since
	each $G_i$ is harmonic there. This contradicts the second
	derivative test. Letting $\varepsilon\downarrow0$ proves
	\eqref{metric}.
\end{proof}

\subsection{Continuation of the inverse branch}

\begin{prop}\label{boundary}
	Let $L:\HH\to\HH$ be a proper holomorphic map of finite
	degree satisfying
	\[
	L(Z)=Z+O(1),\qquad Z\to\infty.
	\]
	Let $a_1,\ldots,a_k$ be the real parts of its critical
	points, counted with multiplicity. Then the inverse branch
	of $L$ fixing infinity extends holomorphically and
	single-valuedly to
	\[
	\Rea w>A+a_*,
	\]
	where $A$ and $a_*$ are defined in \eqref{iv:vector}.
\end{prop}

\begin{proof}
	If $L$ is an automorphism of $\HH$, the assertion is
	immediate. We may therefore assume that $L$ has at least
	one critical point.
	
	Starting from infinity, continue the inverse branch along
	a horizontal line in the target half-plane. Properness
	implies that any finite obstruction to continuation in
	$\HH$ must be a critical value of $L$. Let $Q$ denote
	the real part of the first such obstruction. We shall
	prove that
	\begin{equation}\label{iv:target}
		Q\le A+a_*.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 1: An estimate for the hyperbolic
		derivative.}
	Replacing $L(Z)$ by $L(a_*Z)/a_*$, we may assume that
	$a_*=1$. In particular, $0<a_i\le1$ and at least one
	$a_i$ equals $1$. Put
	\[
	D=A+1,\qquad \lambda=\frac1D.
	\]
	
	For $Z\in\HH$ with $X=\Rea Z>1$, define
	\begin{equation}\label{iv:variables}
		t=\log\frac{X+1}{X-1},\qquad
		t_i=\log\frac{X+a_i}{X-a_i},
		\qquad h=\sum_{i=1}^k t_i,\qquad
		w_i=\frac{t_i}{h},\qquad y=Dt.
	\end{equation}
	If the critical point corresponding to $a_i$ is $b_i$,
	then
	\[
		G_{\HH}(Z,b_i)
		=\log\left|\frac{Z+\bar b_i}{Z-b_i}\right|
		\le\log\frac{X+a_i}{X-a_i}=t_i.
	\]
	The inequality follows by dropping the common squared
	imaginary part from the numerator and denominator of the
	squared modulus.
	
	Since
	\[
	H'(t)=\coth t-\frac1t>0,\qquad
	H''(t)=\frac1{t^2}-\frac1{\sinh^2t}>0
	\qquad(t>0),
	\]
	the function $H$ is increasing and convex. In particular,
	$t\mapsto H((1+a)t)-H(t)$ is increasing for every $a>0$.
	Applying Lemma~\ref{hyp} at $Z$ with the weights in
	\eqref{iv:variables}, we obtain
	\begin{equation}\label{iv:U}
		-\log\beta(Z)
		\le U(X):=\sum_{i=1}^k w_i
		\bigl(H(h+t_i)-H(t_i)\bigr).
	\end{equation}
	
	The power series for $\arctanh$ gives
	\[
	t_i=2\arctanh\frac{a_i}{X}
	\le2a_i\arctanh\frac1X=a_it.
	\]
	It follows that $h\le At$ and $t_i\le t$. Since
	$z\mapsto H(At+z)-H(z)$ is increasing,
	\[
		H(h+t_i)-H(t_i)
		\le H(At+t_i)-H(t_i)
		\le H((A+1)t)-H(t).
	\]
	Therefore,
	\begin{equation}\label{iv:U0}
		-\log\beta(Z)\le U(X)
		\le U_0(X):=H(Dt)-H(t).
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 2: Comparison of hyperbolic lengths.}
	Write the horizontal line in the target as
	$w=u+\ii v_0$, and let $Z(u)$ denote its lift under the
	inverse branch fixing infinity. Put
	\[
	X(u)=\Rea Z(u).
	\]
	Since $L(Z)=Z+O(1)$ at infinity,
	\begin{equation}\label{iv:asymptotic}
		\frac{X(u)}u\longrightarrow1
		\qquad(u\to\infty).
	\end{equation}
	The terminal critical point has real part at most $1$.
	Hence, as $u$ decreases from infinity towards $Q$, the
	lift must reach the line $\Rea Z=1$. Let $u_0\ge Q$
	denote the parameter of its first intersection with that
	line. Then
	\[
	X(u_0)=1,\qquad X(u)>1\quad(u>u_0).
	\]
	
	The hyperbolic metric of $\HH$ is $|\dd Z|/\Rea Z$.
	Since $L(Z(u))=u+\ii v_0$, we have
	\[
	\beta(Z(u))
	\frac{|Z'(u)|}{X(u)}=\frac1u.
	\]
	Using $|X'(u)|\le|Z'(u)|$ and \eqref{iv:U}, we obtain
	\begin{equation}\label{iv:differential}
		e^{-U(X(u))}
		\frac{|X'(u)|}{X(u)}
		\le\frac1u,\qquad u>u_0.
	\end{equation}
	Integrating \eqref{iv:differential} from $u_0$ to $T$
	gives
	\begin{equation}\label{iv:integral}
		\int_1^{X(T)}e^{-U(X)}\frac{\dd X}{X}
		\le\int_{u_0}^T
		e^{-U(X(u))}\frac{|X'(u)|}{X(u)}\dd u
		\le\log\frac{T}{u_0}.
	\end{equation}
	The first inequality follows by integrating a primitive
	of $e^{-U(X)}/X$ along the lifted curve. In particular,
	no monotonicity assumption on $X(u)$ is needed.
	
	Rearranging \eqref{iv:integral}, we find that
	\[
	\log u_0
	\le\log\frac{T}{X(T)}
	+\int_1^{X(T)}(1-e^{-U(X)})\frac{\dd X}{X}.
	\]
	Letting $T\to\infty$ and using \eqref{iv:asymptotic}
	and $Q\le u_0$, we conclude that
	\begin{equation}\label{iv:Q}
		\log Q\le
		\int_1^\infty(1-e^{-U(X)})\frac{\dd X}{X}.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 3: Evaluation of the comparison
		integral.}
	By the definition of $H$,
	\[
	e^{-U_0(X)}
	=\frac{D\sinh t}{\sinh(Dt)}.
	\]
	Since $X=\coth(t/2)$, differentiation gives
	\begin{equation}\label{iv:primitive}
		e^{-U_0(X)}
		=X\frac{\dd}{\dd X}\log\coth\frac{Dt}{2}.
	\end{equation}
	Integrating \eqref{iv:primitive} gives
	\begin{equation}\label{iv:exact-length}
		\int_1^\infty(1-e^{-U_0(X)})\frac{\dd X}{X}
		=\left[
		\log X-\log\coth\frac{Dt}{2}
		\right]_{X=1}^{X=\infty}
		=\log D.
	\end{equation}
	Indeed, as $X\downarrow1$, we have $t\to\infty$ and
	$\coth(Dt/2)\to1$. As $X\to\infty$, we have
	$t\sim2/X$ and $\coth(Dt/2)\sim X/D$.
	
	Put
	\begin{equation}\label{iv:Delta}
		\Delta=U_0-U\ge0.
	\end{equation}
	Subtracting \eqref{iv:Q} from \eqref{iv:exact-length},
	we obtain
	\[
	\log\frac DQ
	\ge\int_1^\infty
	e^{-U_0(X)}(e^\Delta-1)\frac{\dd X}{X}.
	\]
	Finally, the substitutions $X=\coth(t/2)$ and $y=Dt$
	give
	\[
	\frac{\dd X}{X}=-\frac{\dd t}{\sinh t},
	\qquad
	e^{-U_0(X)}\frac{\dd X}{X}
	=-\frac{\dd y}{\sinh y}.
	\]
	Thus
	\begin{equation}\label{length}
		\log\frac DQ
		\ge\int_0^\infty
		(e^\Delta-1)\frac{\dd y}{\sinh y}.
	\end{equation}
	Since $\Delta\ge0$, \eqref{length} implies $Q\le D=A+1$.
	Undoing the normalization $a_*=1$ proves
	\eqref{iv:target}.
	
	It follows that the inverse branch can be continued along
	every horizontal line throughout $\Rea w>A+a_*$. To see
	that the continuations define a single holomorphic function,
	fix a horizontal segment along which the continuation
	exists. Its lift is compact and contains no critical point
	of $L$, so finitely many local inverse branches cover the
	lift. The same local branches give the continuation along
	all sufficiently close horizontal segments. Since every
	continuation starts from the same inverse germ at infinity,
	the local inverses agree on their overlaps. This completes
	the proof.
\end{proof}

\begin{proof}[Proof of the second inequality in
	Proposition~\ref{intro:poisson}]
	Consider the proper holomorphic map
	\begin{equation}\label{iv:L}
		L=\left(\frac2p-1\right)\circ\Psi_1^{-1}
		:\HH\longrightarrow\HH.
	\end{equation}
	Indeed, $w\mapsto2/w-1$ maps $T_1$ conformally onto
	$\HH$, and $p:\Omega\to T_1$ is proper.
	
	By \eqref{ar:normalization} and $p(z)=z+O(z^2)$ near $0$,
	\[
	L(Z)=Z+O(1),\qquad Z\to\infty.
	\]
	The critical points of $L$ are precisely the points
	$\Psi_1(\zeta_i)$ with $\zeta_i\in\Omega$, counted with
	multiplicity. By \eqref{ar:critical}, their real parts
	are the corresponding $x_i$.
	
	For $w>1$, the inverse branch of $L$ fixing infinity is
	given by
	\begin{equation}\label{iv:inverse}
		L^{-1}(w)=\Psi_1\left(f\left(\frac2{1+w}\right)\right).
	\end{equation}
	Since $f(t)\to\zeta_*$ as $t\uparrow1$, we have
	\[
	\lim_{w\downarrow1}L^{-1}(w)=\Psi_1(\zeta_*).
	\]
	The point $\Psi_1(\zeta_*)$ is a critical point of $L$,
	because $p'(\zeta_*)=0$. Hence the inverse branch in
	\eqref{iv:inverse} cannot extend holomorphically across
	$w=1$.
	
	Suppose that
	\[
	\sum_{i=1}^{n-1}x_i+
	\max_{1\le i\le n-1}x_i<1.
	\]
	Since $x_i=0$ for $\zeta_i\notin\Omega$,
	Proposition~\ref{boundary} would imply that the inverse
	branch in \eqref{iv:inverse} is holomorphic in a
	neighborhood of $1$, a contradiction. Therefore
	\[
	\sum_{i=1}^{n-1}x_i+
	\max_{1\le i\le n-1}x_i\ge1.
	\]
\end{proof}

\subsection{A quantitative estimate for the error in the
	length comparison}\label{shared:quadratic}

The proof of Proposition~\ref{boundary} uses only the
nonnegativity of $\Delta$ in \eqref{length}. To obtain
a stronger estimate for the critical real parts, we now
derive an explicit lower bound for $\Delta$.

We retain the normalization $a_*=1$ and the notation
in \eqref{iv:variables}. In particular,
\[
D=A+1,\qquad \lambda=\frac1D,\qquad
y=Dt,\qquad h=\sum_{i=1}^k t_i.
\]
Put
\begin{equation}\label{iv:moments}
	b=\frac2X,\qquad
	\delta=\frac1A\sum_{i=1}^k a_i(1-a_i),
	\qquad
	\eta=\frac1A\sum_{i=1}^k a_i(1-a_i)^2.
\end{equation}
Since $0<a_i\le1$ and at least one $a_i$ equals $1$,
\begin{equation}\label{iv:moment-range}
	0\le\eta\le\delta\le\frac{A-1}{A}.
\end{equation}

We shall use the monotonicity of $H'$ and $H''$ to bound the
Taylor remainder in the length comparison.
For $t>0$,
\[
H'(t)=\coth t-\frac1t,\qquad
H''(t)=\frac1{t^2}-\frac1{\sinh^2t}.
\]
Thus $H'$ is increasing, with
\[
H'(0)=0,\qquad H''(0)=\frac13.
\]
Moreover, $H'$ is concave on $[0,\infty)$. Indeed,
\[
H'''(t)
=\frac{2\cosh t}{\sinh^3t}-\frac2{t^3},
\]
so it suffices to prove
\begin{equation}\label{iv:sinh}
	\left(\frac{\sinh t}{t}\right)^3\ge\cosh t.
\end{equation}
Logarithmic differentiation reduces \eqref{iv:sinh} to
\[
t(3+2\sinh^2t)-3\sinh t\cosh t\ge0.
\]
The left-hand side vanishes at $0$, and its derivative is
\[
4\sinh t\,(t\cosh t-\sinh t)\ge0.
\]
This proves \eqref{iv:sinh}. In particular, $H''$ is
nonnegative and decreasing.

Define
\begin{equation}\label{iv:A123}
	\begin{aligned}
		A_1&=b\bigl(H'(y)-H'(t)\bigr),\\
		A_2&=(t-b)
		\bigl((A-1)H'(Ab)+H'(Ab+t)\bigr),\\
		A_3&=bt\sum_{j=1}^6\frac{13-2j}{72}
		\left[
		H''(t)-H''\left(y-\frac{jt}{6}\right)
		\right].
	\end{aligned}
\end{equation}

\begin{lem}\label{iv:error}
	With the notation in \eqref{iv:moments} and \eqref{iv:A123},
	the error $\Delta$ in \eqref{iv:Delta} satisfies
	\begin{equation}\label{iv:error-bound}
		\Delta\ge
		\delta A_1+(2\delta-\eta)A_2+\eta A_3.
	\end{equation}
\end{lem}

\begin{proof}
	The estimate follows by separating the error caused by
	replacing $h$ with $At$ from the error caused by replacing
	each $t_i$ with $t$.
	
	\medskip
	\noindent\textbf{Step 1: The difference between $h$ and $At$.}
	The power series for $\arctanh$ gives
	\[
	t_i=2\sum_{j=0}^\infty
	\frac{a_i^{2j+1}}{(2j+1)X^{2j+1}},
	\qquad
	t=2\sum_{j=0}^\infty
	\frac1{(2j+1)X^{2j+1}}.
	\]
	Since $0<a_i\le1$, we have
	\begin{equation}\label{iv:t-bounds}
		a_ib\le t_i\le a_it,\qquad
		Ab\le h\le At.
	\end{equation}
	Furthermore,
	\begin{equation}\label{iv:ti-deficit}
		a_it-t_i
		=2\sum_{j=1}^\infty
		\frac{a_i-a_i^{2j+1}}{(2j+1)X^{2j+1}}
		\ge(a_i-a_i^3)(t-b).
	\end{equation}
	Summing \eqref{iv:ti-deficit} and using
	\[
	a_i-a_i^3
	=2a_i(1-a_i)-a_i(1-a_i)^2,
	\]
	we obtain
	\begin{equation}\label{iv:h-deficit}
		At-h\ge A(2\delta-\eta)(t-b).
	\end{equation}
	
	By convexity of $H$ and the lower bound $h\ge Ab$,
	\begin{equation}\label{iv:h-convex}
		\sum_{i=1}^k w_i
		\bigl(H(At+t_i)-H(h+t_i)\bigr)
		\ge(At-h)
		\sum_{i=1}^k w_i H'(h+t_i).
	\end{equation}
	Choose an index $i_0$ with $a_{i_0}=1$. Then
	$t_{i_0}=t$ and
	\[
	w_{i_0}=\frac th\ge\frac1A.
	\]
	Since $H'$ is increasing, we obtain
	\[
	\begin{aligned}
		\sum_{i=1}^k w_iH'(h+t_i)
		&\ge(1-w_{i_0})H'(Ab)
		+w_{i_0}H'(Ab+t)\\
		&\ge\frac1A
		\bigl((A-1)H'(Ab)+H'(Ab+t)\bigr).
	\end{aligned}
	\]
	Combining \eqref{iv:h-deficit} and \eqref{iv:h-convex}
	with the definition of $A_2$ in \eqref{iv:A123} yields
	\begin{equation}\label{iv:second-term}
		\sum_{i=1}^k w_i
		\bigl(H(At+t_i)-H(h+t_i)\bigr)
		\ge(2\delta-\eta)A_2.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 2: The difference between $t_i$ and $t$.}
	Put
	\[
	J(z)=H(At+z)-H(z),\qquad
	\varepsilon_i=t-t_i.
	\]
	By \eqref{iv:t-bounds},
	\begin{equation}\label{iv:epsilon}
		\varepsilon_i\ge(1-a_i)t,\qquad
		w_i=\frac{t_i}{h}\ge\frac{a_ib}{At}.
	\end{equation}
	Multiplying the two bounds in \eqref{iv:epsilon} and summing,
	we obtain
	\begin{equation}\label{iv:epsilon-moments}
		\sum_{i=1}^k w_i\varepsilon_i
		\ge\frac bA\sum_{i=1}^k a_i(1-a_i)
		=b\delta,
		\qquad \sum_{i=1}^k w_i\varepsilon_i^2
		\ge\frac{bt}{A}\sum_{i=1}^k a_i(1-a_i)^2
		=bt\eta.
	\end{equation}
	
	Since $y=(A+1)t$, Taylor's formula with integral remainder
	gives
	\begin{equation}\label{iv:Taylor}
		J(t)-J(t_i)
		= \varepsilon_i\bigl(H'(y)-H'(t)\bigr)
		+\varepsilon_i^2\int_0^1(1-r)
		\bigl(H''(t-r\varepsilon_i)
		-H''(y-r\varepsilon_i)\bigr)\dd r.
	\end{equation}
	Since $0\le\varepsilon_i\le t$ and $H''$ is decreasing,
	\[
		H''(t-r\varepsilon_i)
		-H''(y-r\varepsilon_i)
		\ge H''(t)-H''(y-rt).
	\]
	Multiplying \eqref{iv:Taylor} by $w_i$, summing over $i$
	and applying \eqref{iv:epsilon-moments}, we obtain
	\begin{equation}\label{iv:integral-error}
		\sum_{i=1}^k w_i\bigl(J(t)-J(t_i)\bigr)
		\ge \delta A_1
		+bt\eta\int_0^1(1-r)
		\bigl(H''(t)-H''(y-rt)\bigr)\dd r.
	\end{equation}
	
	For an explicit lower bound on the integral, divide
	$[0,1]$ into six equal subintervals. If
	$(j-1)/6\le r\le j/6$, then
	\[
	H''(t)-H''(y-rt)
	\ge H''(t)-H''\left(y-\frac{jt}{6}\right).
	\]
	Since
	\[
	\int_{(j-1)/6}^{j/6}(1-r)\dd r
	=\frac{13-2j}{72},
	\]
	we find that
	\[
	bt\int_0^1(1-r)
	\bigl(H''(t)-H''(y-rt)\bigr)\dd r
	\ge A_3.
	\]
	Substituting into \eqref{iv:integral-error} yields
	\begin{equation}\label{iv:first-third}
		\sum_{i=1}^k w_i\bigl(J(t)-J(t_i)\bigr)
		\ge\delta A_1+\eta A_3.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 3: Combination of the two errors.}
	By \eqref{iv:U}, \eqref{iv:U0} and the definition of $J$,
	we have the exact decomposition
	\[
		\Delta
		= \sum_{i=1}^k w_i
		\bigl(H(At+t_i)-H(h+t_i)\bigr)
		+\sum_{i=1}^k w_i
		\bigl(J(t)-J(t_i)\bigr).
	\]
	Applying \eqref{iv:second-term} to the first sum and
	\eqref{iv:first-third} to the second gives
	\[
	\Delta\ge
	\delta A_1+(2\delta-\eta)A_2+\eta A_3,
	\]
	as desired.
\end{proof}

\section{Analytic estimates for
	\texorpdfstring{$9\le n\le11$}{9 <= n <= 11}}
\label{sec:three}

In this section we develop the estimates common to the
proofs of Lemmas~\ref{intro:ranges} and~\ref{intro:comparison}
for $9\le n\le11$. Throughout the section, we assume that
\eqref{bad} holds and that at least two critical points
of $p$ are distinct.

We first use polarization to compare the moduli of the critical points.
We then exploit the inverse branch of $p$ to estimate
the first two moments of the reciprocals of the critical
points. Finally, we compare the integrals of $p'$ along
the two segments in \eqref{intro:split}.

The proofs for $9\le n\le11$ are entirely analytic.
In particular, we shall need only
Proposition~\ref{boundary} and the quantitative estimate
in \sect{shared:quadratic}.

\subsection{The Poisson kernels and the distances between
	critical points}

We use the normalization of \sect{sec:notation}. Put
\begin{equation}\label{com:normalization}
	R_i=\frac{|\zeta_i|}{n},\qquad
	u_i=nx_i,\qquad
	A_0=\sum_{i=1}^{n-1}u_i,
\end{equation}
and denote the decreasing rearrangement of
$u_1,\ldots,u_{n-1}$ by
\[
u_{(1)}\ge\cdots\ge u_{(n-1)}.
\]
Recall that $q_i=|p(\zeta_i)|$ and $q_*=1$.
By \eqref{com:normalization}, \eqref{bad} and \eqref{hand:base}, we have
\begin{equation}\label{com:21}
	q_i\le R_i,\qquad
	u_iq_i^2\le u_iR_i^2\le1,\qquad
	R_*\ge1,\qquad u_*\le1.
\end{equation}

For each $\zeta_i\in\Omega$, choose a conformal map
$\varphi_i:\D\to\Omega$ satisfying
\[
\varphi_i(0)=\zeta_i,\qquad
\varphi_i(1)=0.
\]
The conformal invariance of the Green function gives
\[
x_i=\frac1{|\varphi_i'(1)|}.
\]

We next estimate the pseudohyperbolic distances between
the critical points in disk coordinates. Let
$\varphi:\D\to\Omega$ be any conformal map satisfying
$\varphi(1)=0$, and write $\beta_i=\varphi^{-1}(\zeta_i)$
whenever $\zeta_i\in\Omega$. Put
\[
T_{ij}=-\log\bigl(1-\rho(\beta_i,\beta_j)^2\bigr),
\qquad
d_i=-\log(u_iq_i^2).
\]
The quantities $d_i$ are nonnegative by \eqref{com:21}.

Consider the functions
\[
F(z)=\log\frac{\varphi(z)}{\varphi(0)(1-z)},
\qquad
K_b(z)=-\log(1-\bar b z).
\]
We claim that
\begin{equation}\label{com:kernel-distance}
	\|F-K_{\beta_i}\|_{\mathcal D}^2\le d_i.
\end{equation}

Indeed, let $B$ be the automorphism of $\D$ satisfying
$B(0)=\beta_i$ and $B(1)=1$. The quotient
\[
\frac{1-B(z)}{1-z}
\]
is a constant multiple of $1-\bar\beta_i B(z)$.
Consequently,
\[
\log\frac{\varphi(B(z))}{\zeta_i(1-z)}
=(F-K_{\beta_i})(B(z))+\text{constant}.
\]
The Dirichlet integral is invariant under precomposition
with a disk automorphism. Applying \eqref{dir} to
$\varphi\circ B$ therefore gives
\[
    \|F-K_{\beta_i}\|_{\mathcal D}^2
    \le\log\frac{n}{x_i|\zeta_i|^2}
    =-\log(u_iR_i^2)
    \le-\log(u_iq_i^2)=d_i,
\]
which proves \eqref{com:kernel-distance}.

On the other hand, the power series of $K_b$ gives
\begin{equation}\label{com:kernel-identity}
    \|K_{\beta_i}-K_{\beta_j}\|_{\mathcal D}^2
    =\sum_{\ell=1}^{\infty}
    \frac{|\beta_i^\ell-\beta_j^\ell|^2}{\ell}
    =\log\frac{|1-\bar\beta_i\beta_j|^2}
    {(1-|\beta_i|^2)(1-|\beta_j|^2)}
    =T_{ij}.
\end{equation}

Let $I$ be a set of $k$ indices corresponding to critical
points in $\Omega$. The triangle inequality and
\eqref{com:kernel-distance}--\eqref{com:kernel-identity}
yield
\begin{equation}\label{com:22}
	T_{ij}\le(\sqrt{d_i}+\sqrt{d_j})^2,\qquad
	\sum_{\substack{i<j\\i,j\in I}}T_{ij}
	\le k\sum_{i\in I}d_i.
\end{equation}
For the second inequality, we use the identity
\[
\sum_{\substack{i<j\\i,j\in I}}
\|K_{\beta_i}-K_{\beta_j}\|_{\mathcal D}^2
=k\sum_{i\in I}\|K_{\beta_i}-F\|_{\mathcal D}^2
-\left\|\sum_{i\in I}(K_{\beta_i}-F)\right\|_{\mathcal D}^2.
\]
The last term is nonnegative, so
\eqref{com:kernel-distance} gives the desired bound.

\subsection{A quadratic estimate for the sum of the
	Poisson kernels}

The second inequality in \eqref{hand:base} gives a lower
bound for $A_0+u_{(1)}$. Under a suitable upper bound on
$u_{(1)}$, the error term in the length comparison
\eqref{length} yields a stronger quadratic inequality.

\begin{lem}\label{com:quad}
	Suppose that
	\[
	u_{(1)}\le
	\begin{cases}
		1.24,&n=9,\\
		1.29,&n=10,\\
		1.34,&n=11.
	\end{cases}
	\]
	Then
	\begin{equation}\label{com:31}
		n\le A_0+u_{(1)},\qquad
		n^2\le A_0^2+2\sum_{i=1}^{n-1}u_i^2+u_{(1)}^2.
	\end{equation}
	The first inequality holds without any additional
	assumption on $u_{(1)}$.
\end{lem}

\begin{proof}
	The first inequality in \eqref{com:31} follows directly
	from \eqref{hand:base}. To prove the second, we return to
	the length comparison in the proof of
	Proposition~\ref{boundary}.
	
	\medskip
	\noindent\textbf{Step 1: Normalization of the length
		comparison.}
	For the map $L$ in \eqref{iv:L}, the branch in
	\eqref{iv:inverse} terminates at the critical point
	$\Psi_1(\zeta_*)$ over $w=1$.
	
	The critical real parts of $L$ are the positive entries
	among $x_1,\ldots,x_{n-1}$. Dividing both half-plane
	coordinates by their maximum, we obtain the normalization
	$a_*=1$ used in \sect{shared:quadratic}, with
	\begin{equation}\label{com:length-parameters}
		A=\frac{A_0}{u_{(1)}},\qquad
		D=\frac{A_0+u_{(1)}}{u_{(1)}},\qquad
		Q=\frac{n}{u_{(1)}}.
	\end{equation}
	In particular,
	\begin{equation}\label{com:lambda}
		\lambda=\frac1D
		=\frac{u_{(1)}}{A_0+u_{(1)}}
		\le\frac{u_{(1)}}n<0.14.
	\end{equation}
	
	We retain the notation $t,b,y,\delta,\eta$ of
	\sect{shared:quadratic}. Thus
	\[
	t=\lambda y,\qquad
	b=2\tanh(t/2),\qquad
	0\le\eta\le\delta\le1.
	\]
	Applying the proof of Lemma~\ref{iv:error} with the integral
	remainder in \eqref{iv:integral-error} gives
	\begin{equation}\label{com:delta}
		\Delta\ge
		\delta A_1+(2\delta-\eta)A_2+\eta A_3,
	\end{equation}
	where
	\begin{equation}\label{com:A123}
		\begin{aligned}
			A_1&=b\bigl(H'(y)-H'(t)\bigr),\\
			A_2&=A(t-b)H'(Ab),\\
			A_3&=bt\int_0^1(1-s)
			\bigl(H''(t)-H''(y-st)\bigr)\dd s.
		\end{aligned}
	\end{equation}
	The expression for $A_2$ in \eqref{com:A123} is a lower
	bound for the corresponding expression in
	\sect{shared:quadratic}, since $H'$ is increasing.
	For $A_3$, we retain the integral remainder in Taylor's
	formula instead of replacing it by a lower sum.
	
	\medskip
	\noindent\textbf{Step 2: Evaluation of the required
		moments.}
	For a function $U$ on $(0,\infty)$, write
	\[
	\langle U\rangle
	=\int_0^\infty U(y)\frac{\dd y}{\sinh y}.
	\]
	We shall need the moments
	\[
	M_j=\langle y^j\rangle,\qquad
	N_j=\langle y^jH'(y)^2\rangle.
	\]
	Expanding $1/\sinh y$ into a geometric series gives
	\[
	M_j=2j!\sum_{k=0}^\infty\frac1{(2k+1)^{j+1}},
	\qquad j>0.
	\]
	In particular,
	\begin{equation}\label{com:moments}
		4.20<M_2<4.21,\qquad
		48<M_4<49,\qquad M_6<1450.
	\end{equation}
	For $M_2$, retaining the first five terms and bounding
	the tail by
	\[
	\int_5^\infty\frac{\dd x}{(2x+1)^3}
	\le\sum_{k=5}^\infty\frac1{(2k+1)^3}
	\le\int_{4.5}^\infty\frac{\dd x}{(2x+1)^3}
	\]
	gives the claimed bounds. The same argument with the
	first two terms suffices for $M_4$ and $M_6$.
	
	Since $H'(y)=\coth y-1/y$, integration by parts gives
	\begin{equation}\label{com:H-moments}
		\langle yH'(y)\rangle=1,\qquad
		\langle y^jH'(y)\rangle=(j-1)M_{j-1}
		\quad(j>2).
	\end{equation}
	To evaluate $N_2$ and $N_4$, put $S(y)=1/\sinh y$.
	A direct calculation gives
	\[
	H'(y)^2S(y)
	=\frac{S''(y)+S(y)}2+
	\frac{2S'(y)}y+\frac{S(y)}{y^2}.
	\]
	Multiplying by $y^2$ and $y^4$, respectively, and
	integrating by parts, we obtain
	\begin{equation}\label{com:N-moments}
		N_2=\frac{M_2-1}{2},\qquad
		N_4=\frac{M_4}{2}+M_2.
	\end{equation}
	The boundary contribution for $N_2$ is
	\[
	\left[\frac{y^2S'(y)}2+yS(y)\right]_0^\infty
	=-\frac12,
	\]
	whereas all the boundary terms for $N_4$ vanish.
	
	Finally, the identity
	\[
	H''(y)=1-\frac{2H'(y)}y-H'(y)^2
	\]
	and \eqref{com:H-moments}--\eqref{com:N-moments} yield
	\begin{equation}\label{com:Hsecond}
		\langle y^2H''(y)\rangle=\frac{M_2-3}{2}.
	\end{equation}
	
	\medskip
	\noindent\textbf{Step 3: Integration of the error terms.}
	Put
	\[
	r=\frac bt=\frac{2\tanh(t/2)}t,
	\qquad V=\frac{1-r}{t^2}.
	\]
	We shall use the elementary inequalities
	\begin{equation}\label{com:elementary}
		0<r\le1,\qquad
		\frac1{12}-\frac{t^2}{120}\le V\le\frac1{12},
		\qquad H''(t)\ge\frac13-\frac{t^2}{15}.
	\end{equation}
	The bounds on $V$ follow by integrating
	$(\tanh x)'=1-\tanh^2x$ successively and using
	\[
	x-\frac{x^3}{3}\le\tanh x\le x,\qquad
	\tanh^2x\ge x^2-\frac{2x^4}{3}.
	\]
	For the last inequality in \eqref{com:elementary}, it
	suffices to prove
	\[
	\left(1-\frac{t^2}{3}+\frac{t^4}{15}\right)
	\sinh^2t-t^2\ge0.
	\]
	The coefficients of $t^4$ and $t^6$ vanish, and all
	subsequent coefficients are nonnegative, as follows from
	\[
	\sinh^2t=\sum_{j=1}^\infty
	\frac{2^{2j-1}}{(2j)!}t^{2j}.
	\]
	
	Define
	\[
	L_1=\frac{1-D\langle A_1\rangle}{\lambda},
	\qquad L_j=D^2\langle A_j\rangle\quad(j=2,3),
	\qquad L_4=\frac{D^2}{2}\langle A_1^2\rangle.
	\]
	We claim that
	\begin{equation}\label{com:33}
		\begin{aligned}
			L_1&\le
			\frac{M_2}{3}+\frac{\lambda M_2}{6}
			-\frac{\lambda^2M_4}{36}
			+\frac{\lambda^4M_6}{360}<1.478,\\
			L_2&\ge
			(1-\lambda)^2
			\left(\frac{M_2}{6}
			-\frac{11\lambda^2M_4}{180}\right)>0.474,\\
			L_3&\ge
			\frac12\left(\frac{M_2}{3}
			-\frac{17\lambda^2M_4}{180}\right)
			-0.555\,\frac{M_2-3}{2}>0.318,\\
			L_4&\ge
			\frac{\left(N_2-\lambda^2N_4/12
				-2\lambda M_2/3\right)^2}{2N_2}>0.418.
		\end{aligned}
	\end{equation}
	
	We verify the four inequalities separately.
	
	\medskip
	\noindent\textit{The estimate for $L_1$.}
	By \eqref{com:A123} and $t=\lambda y$,
	\[
	DA_1=yr\bigl(H'(y)-H'(t)\bigr).
	\]
	Using $\langle yH'(y)\rangle=1$, we obtain
	\[
	L_1=\frac1\lambda
	\left\langle
	y(1-r)H'(y)+yrH'(t)
	\right\rangle.
	\]
	Since $H''$ is decreasing and $H''(0)=1/3$, we have
	$H'(t)\le t/3$. Moreover, \eqref{com:elementary} gives
	\[
	1-r\le\frac{t^2}{12},\qquad
	r\le1-\frac{t^2}{12}+\frac{t^4}{120}.
	\]
	It follows from \eqref{com:H-moments} that
	\[
		L_1
		\le\frac{\lambda}{12}\langle y^3H'(y)\rangle
		+\frac13\left\langle
		y^2\left(1-\frac{\lambda^2y^2}{12}
		+\frac{\lambda^4y^4}{120}\right)
		\right\rangle
		=\frac{M_2}{3}+\frac{\lambda M_2}{6}
		-\frac{\lambda^2M_4}{36}
		+\frac{\lambda^4M_6}{360}.
	\]
	After substitution of \eqref{com:moments}, the resulting
	upper bound is increasing on $0\le\lambda\le0.14$.
	Evaluation at $\lambda=0.14$ gives $L_1<1.478$.
	
	\medskip
	\noindent\textit{The estimate for $L_2$.}
	Since $Ab=(1-\lambda)ry$ and $H'$ is concave with
	$H'(0)=0$,
	\[
	H'(Ab)\ge(1-\lambda)rH'(y).
	\]
	By \eqref{com:elementary},
	\[
	Vr=V-t^2V^2
	\ge\frac1{12}-\frac{11t^2}{720}.
	\]
	Using $t-b=t^3V$ and \eqref{com:H-moments}, we deduce
	that
	\[
	\begin{aligned}
		L_2
		&\ge(1-\lambda)^2
		\langle y^3VrH'(y)\rangle\\
		&\ge(1-\lambda)^2
		\left(
		\frac{\langle y^3H'(y)\rangle}{12}
		-\frac{11\lambda^2\langle y^5H'(y)\rangle}{720}
		\right)\\
		&=(1-\lambda)^2
		\left(\frac{M_2}{6}
		-\frac{11\lambda^2M_4}{180}\right).
	\end{aligned}
	\]
	The lower bound $L_2>0.474$ follows from
	\eqref{com:lambda} and \eqref{com:moments}.
	
	\medskip
	\noindent\textit{The estimate for $L_3$.}
	Since $0<H''(t)\le1/3$, \eqref{com:elementary} gives
	\[
	rH''(t)
	\ge H''(t)-\frac{t^2}{36}
	\ge\frac13-\frac{17t^2}{180}.
	\]
	The function
	\[
	y^2H''(y)=1-\frac{y^2}{\sinh^2y}
	\]
	is increasing on $(0,\infty)$. Hence
	\[
	H''((1-s\lambda)y)
	\le\frac{H''(y)}{(1-s\lambda)^2},
	\qquad 0\le s\le1.
	\]
	Furthermore,
	\[
		\int_0^1\frac{1-s}{(1-s\lambda)^2}\dd s
		=\sum_{j=0}^\infty\frac{\lambda^j}{j+2}
		\le\frac12+\frac{0.14}{3(1-0.14)}
		<0.555.
	\]
	Substitution into the formula for $A_3$ in
	\eqref{com:A123}, followed by \eqref{com:Hsecond}, gives
	\[
	\begin{aligned}
		L_3
		&\ge\frac12\left(
		\frac{M_2}{3}-\frac{17\lambda^2M_4}{180}
		\right)-0.555\langle y^2H''(y)\rangle\\
		&=\frac12\left(
		\frac{M_2}{3}-\frac{17\lambda^2M_4}{180}
		\right)-0.555\,\frac{M_2-3}{2}>0.318.
	\end{aligned}
	\]
	
	\medskip
	\noindent\textit{The estimate for $L_4$.}
	By Cauchy's inequality,
	\[
	2L_4=\langle(DA_1)^2\rangle
	\ge\frac{\langle DA_1\,yH'(y)\rangle^2}{N_2}.
	\]
	Using $r\ge1-t^2/12$, $r\le1$ and $H'(t)\le t/3$, we
	obtain
	\[
	\begin{aligned}
		\langle DA_1\,yH'(y)\rangle
		&=\left\langle
		y^2rH'(y)\bigl(H'(y)-H'(t)\bigr)
		\right\rangle\\
		&\ge N_2-\frac{\lambda^2N_4}{12}
		-\frac{\lambda}{3}\langle y^3H'(y)\rangle\\
		&=N_2-\frac{\lambda^2N_4}{12}
		-\frac{2\lambda M_2}{3}>0.
	\end{aligned}
	\]
	Now \eqref{com:moments} and \eqref{com:N-moments} give
	the last inequality in \eqref{com:33}.
	
	\medskip
	\noindent\textbf{Step 4: The quadratic inequality.}
	By \eqref{com:delta}, we have $\Delta\ge\delta A_1\ge0$.
	Consequently,
	\[
	e^\Delta-1\ge\Delta+\frac{\delta^2A_1^2}{2}.
	\]
	Using \eqref{length} and \eqref{com:delta}, we obtain
	\begin{align}
		\log\frac DQ
		&\ge\lambda\delta(1-\lambda L_1)
		+\lambda^2(2\delta-\eta)L_2
		+\lambda^2\eta L_3+\lambda^2\delta^2L_4
		\notag\\
		&\ge\lambda\delta
		\left[
		1-\lambda\bigl(
		L_1-\min\{2L_2,L_2+L_3\}-\delta L_4
		\bigr)
		\right].
		\label{com:log-bound}
	\end{align}
	The second inequality follows by minimizing the affine
	expression in $\eta$ over $0\le\eta\le\delta$.
	
	Since $0\le\delta\le1$, \eqref{com:33} gives
	\[
		L_1-\min\{2L_2,L_2+L_3\}
		+\delta\left(\frac12-L_4\right)
		\le1.478-0.474-0.318+0.5-0.418
		<0.8.
	\]
	Putting $z=\lambda\delta(1-0.8\lambda)$ in
	\eqref{com:log-bound}, we conclude that
	\[
	\log\frac DQ\ge z+\frac{\lambda^2\delta^2}{2}.
	\]
	Since $0\le z\le\lambda<0.14$,
	\[
	(1-0.8\lambda)^2\le1-\lambda\le1-z.
	\]
	Therefore,
	\[
	\log\frac DQ
	\ge z+\frac{z^2}{2(1-z)}
	\ge-\log(1-z),
	\]
	where the last inequality follows by expanding
	$-\log(1-z)$ into its power series. Hence
	\begin{equation}\label{com:linear-refinement}
		Q\le D(1-z)=D-\delta(1-0.8\lambda).
	\end{equation}
	
	Returning to the original scale, put
	\[
	b_0=u_{(1)}-\frac{\sum_{i=1}^{n-1}u_i^2}{A_0}.
	\]
	By the definition of $\delta$, we have
	$b_0=u_{(1)}\delta$. Thus
	\eqref{com:length-parameters} and
	\eqref{com:linear-refinement} give
	\begin{equation}\label{com:n-linear}
		n\le A_0+u_{(1)}-(1-0.8\lambda)b_0.
	\end{equation}
	Cauchy's inequality and the first inequality in
	\eqref{com:31} imply
	\[
	0\le\frac{b_0}{u_{(1)}}
	\le1-\frac{A_0}{(n-1)u_{(1)}}
	\le1-\frac{n-u_{(1)}}{(n-1)u_{(1)}}<0.28.
	\]
	The last inequality follows by substituting the assumed
	upper bounds for $u_{(1)}$.
	
	Finally, squaring \eqref{com:n-linear} and using
	$\lambda(A_0+u_{(1)})=u_{(1)}$, we obtain
	\[
		n^2
		\le A_0^2+2\sum_{i=1}^{n-1}u_i^2+u_{(1)}^2
		-0.4u_{(1)}b_0+(1-0.8\lambda)^2b_0^2
		\le A_0^2+2\sum_{i=1}^{n-1}u_i^2+u_{(1)}^2.
	\]
	This proves the second inequality in \eqref{com:31}.
\end{proof}

\subsection{An estimate for a single critical point}

We next derive an upper bound for $x_i$ in terms of the
modulus $q_i$ of the corresponding critical value. We apply Julia's inequality at the boundary point $1$.

\begin{lem}[{Julia's inequality \cite[formula~(12)]{Boa10}}]\label{lem:julia}
	Let $G:\D\to\D$ be holomorphic. Suppose that $G$ extends
	holomorphically across $1$ and satisfies $G(1)=1$. Then
	$G'(1)>0$ and
	\begin{equation}\label{eq:julia}
		\frac{1-|G(z)|^2}{|1-G(z)|^2}
		\ge\frac1{G'(1)}
		\frac{1-|z|^2}{|1-z|^2},
		\qquad z\in\D.
	\end{equation}
\end{lem}

Fix a critical point $\zeta_i\in\Omega$ such that
$Q=q_i<1$. Throughout this subsection, write
\[
x=x_i,\qquad v=p(\zeta_i),\qquad
\varphi=\varphi_i.
\]
In particular, $\varphi(0)=\zeta_i$ and $\varphi(1)=0$.

\medskip
\noindent\textbf{Step 1: A lower bound from Julia's
	inequality.}
Consider the functions
\begin{equation}\label{com:Y}
	L(z)=\frac2{p(\varphi(z))}-1,\qquad
	Y(z)=\frac{L(z)-C}{L(z)+\bar C},
	\qquad C=\frac2v-1.
\end{equation}
Since $L$ is a proper holomorphic map of $\D$ onto $\HH$,
the function $Y$ is a finite Blaschke product. Put
\[
u=\Rea C,\qquad
\widehat u=\frac{2-Q}{Q}.
\]
Since $|v|=Q$, we have $0<u\le\widehat u$.

The point $\zeta_i$ is critical, so
\[
Y(0)=Y'(0)=0.
\]
Moreover, $\varphi'(1)=-1/x$ and $p'(0)=1$, whence
\[
Y(1)=1,\qquad Y'(1)=\frac ux.
\]
Factoring out the double zero at the origin, write
\begin{equation}\label{com:G}
	Y(z)=z^2G(z).
\end{equation}
If $G$ were constant, then $G(1)=1$ would give
$Y(z)=z^2$. In that case $Y$ would have only one critical
point in $\D$, namely $0$. Since $\zeta_*$ is a critical
point of $p$ in $\Omega$, we would have
$\zeta_i=\zeta_*$, contradicting $Q<1$.

Thus $G$ is a nonconstant holomorphic self-map of $\D$.
Lemma~\ref{lem:julia} gives
\[
G'(1)=\frac ux-2>0.
\]
In particular, $u>2x$.

We claim that there exists $r\in(0,1)$ such that
\begin{equation}\label{com:crossing}
	|p(\varphi(r))|\ge1.
\end{equation}
Indeed, the component of $\{z:|p(z)|<1\}$ containing
the origin is $f(\D)$. To see this, note that $f(\D)$
is open and relatively closed in that component, since
$p(f(w))=w$. Moreover, $f(\D)$ contains no critical point
of $p$. If \eqref{com:crossing} failed, the curve
$\varphi([0,1])$ would join $\zeta_i$ to the origin
inside $\{|p|<1\}$, a contradiction.

Fix $r$ satisfying \eqref{com:crossing}, and put
\[
y=r^2,\qquad
l=\frac{1-r}{1+r},\qquad
h=\frac{x}{u-2x},\qquad
A=\frac{1-|G(0)|}{1+|G(0)|}.
\]
Consider the Cayley transform
\[
H(z)=\frac{1+G(z)}{1-G(z)}.
\]
Since $h=1/G'(1)$, Julia's inequality
\eqref{eq:julia} gives
\[
\Rea\left(H(z)-h\frac{1+z}{1-z}\right)\ge0.
\]
At $z=0$, we also have
\[
\Rea H(0)=\frac{1-|G(0)|^2}{|1-G(0)|^2}
\ge A.
\]
Applying Harnack's inequality
(see~\cite[p.~47, Theorem~3.4]{ABR01}) to the nonnegative
harmonic function
$\Rea(H(z)-h(1+z)/(1-z))$, we obtain
\[
\Rea H(r)-\frac hl
\ge l\bigl(\Rea H(0)-h\bigr)
\ge l(A-h).
\]
Combining the last inequality with Julia's inequality
at $r$ gives
\begin{equation}\label{com:41}
	\Rea H(r)\ge
	\max\left\{\frac hl,\,
	h\left(\frac1l-l\right)+Al\right\}.
\end{equation}

\medskip
\noindent\textbf{Step 2: An upper bound from the critical
	value.}
For convenience, put
\[
a=1-y,\qquad
e=\frac{(Q^{-2}-1)(1-y^2)}y,\qquad
b=\frac{(Q^{-2}-1)(1-y)^2}{y}.
\]
We shall prove that
\begin{equation}\label{com:42}
	\Rea H(r)\le
	g(u):=\frac{(2-y)u-e}{u^2+au+b}.
\end{equation}

Write $D=\Rea H(r)$. Since $G=(H-1)/(H+1)$, the
M\"obius transformation
\[
H\longmapsto\frac{yG}{1-yG}
=\frac{y(H-1)}{(1-y)H+1+y}
\]
maps the half-plane $\Rea H\ge D$ onto a disk with center
and radius
\[
C_1=\frac{y(aD+y)}{a(aD+1+y)},
\qquad
T_1=\frac{y}{a(aD+1+y)}.
\]
By \eqref{com:Y} and \eqref{com:G},
\[
\frac1{p(\varphi(r))}
=\frac1v+u\frac{yG(r)}{1-yG(r)}.
\]
It follows from \eqref{com:crossing} that
\[
\left|\frac1v+uC_1\right|\le1+uT_1.
\]
Squaring both sides and using
\[
2\Rea\frac1v=1+u,\qquad
C_1+C_1^2-T_1^2
=\frac{yD}{a(aD+1+y)},
\]
we obtain
\[
D(u^2+au+b)\le(2-y)u-e.
\]
This is precisely \eqref{com:42}.

\medskip
\noindent\textbf{Step 3: Elimination of the argument of
	the critical value.}
We first use only the lower bound $\Rea H(r)\ge h/l$
in \eqref{com:41}. Combining it with \eqref{com:42}
gives
\begin{equation}\label{com:basic-comparison}
	\frac{x}{l}\le(u-2x)g(u).
\end{equation}
We claim that $(u-2x)g(u)$ is increasing whenever
$u>2x$ and $g(u)>0$.

The assertion is immediate if $g'(u)\ge0$. If $g'(u)<0$,
then
\[
\frac{\dd}{\dd u}\bigl((u-2x)g(u)\bigr)
>(ug(u))',
\]
and direct differentiation gives
\[
(ug(u))'
=\frac{(e+(2-y)a)u^2+2(2-y)bu-eb}
{(u^2+au+b)^2}>0.
\]
For the last inequality, we used $(2-y)u>e$, which
follows from $g(u)>0$.

We may therefore replace $u$ by $\widehat u$ on the
right-hand side of \eqref{com:basic-comparison}.
Substitution gives
\[
g(\widehat u)=\frac{y+Q-1}{y+1-Q}.
\]
In particular, $y>1-Q$. Setting $t=1-r$ and solving
\eqref{com:basic-comparison} for $x$, we obtain
\begin{equation}\label{com:43}
	x_i\le F(Q,t):=
	\frac{t(1-k/Q)}{D},
	\qquad
	k=t(2-t),\qquad
	D=2-3t+\frac{t^3}{2-Q}.
\end{equation}
Here $0<t<1-\sqrt{1-Q}$ and $k<Q$.

\medskip
\noindent\textbf{Step 4: Monotonicity and convexity of
	$F(Q,t)$.}
For $Q\le0.8981$, we may restrict the parameter in
\eqref{com:43} to $0<t\le0.5$.

Indeed, $0<t<1-\sqrt{1-Q}<0.69$, and $D>0$ on this
interval. Differentiation gives
\[
\frac{QD^2}{2}\frac{\partial F}{\partial t}
=Q-t(4-6t+3t^2)-\frac{t^3(Q-t)}{2-Q}.
\]
For $0.5\le t\le0.69$, the function
$t(4-6t+3t^2)$ is increasing and is at least $0.875$.
Since $Q>k>t$, the derivative is negative if
$Q\le0.875$. If $0.875<Q\le0.8981$, then
\[
t^3(Q-t)\ge t^3(0.875-t)>0.046,
\]
where the last inequality follows by comparing the
endpoint values on $[0.5,0.69]$. Hence
\[
Q-t(4-6t+3t^2)-\frac{t^3(Q-t)}{2-Q}
<0.8981-0.875-\frac{0.046}{1.125}<0.
\]
Thus $F(Q,t)$ decreases for $t\ge0.5$ in the admissible
range.

We next show that, for fixed $0<t\le0.5$, the function
$F(Q,t)$ is increasing in $Q$ whenever
$k\le Q\le0.8981$. In the remainder of this step, primes
denote differentiation with respect to $Q$. From
\eqref{com:43},
\[
\frac{Q^2D^2}{t}F'
=kD-Q(Q-k)D'.
\]
Since $D\ge0.5$, $k\ge1.5t$ and
$D'=t^3/(2-Q)^2$, we have
\[
kD>Q^2D'\ge Q(Q-k)D'.
\]
Therefore $F'>0$.

We shall also need convexity with respect to $Q^{-2}$.
For $0.45\le Q\le0.8981$ and $0<t\le0.5$, we have
\[
D\ge0.5+\frac{0.125}{1.55}>0.58.
\]
Direct differentiation gives
\begin{equation}\label{com:F-convex}
    \frac{D^2}{t}(Q^3F')'
    = kD-(3Q^2-kQ)D'
    -Q^2(Q-k)
    \left(D''-\frac{2(D')^2}{D}\right).
\end{equation}
Since
\[
0\le D''-\frac{2(D')^2}{D}
\le\frac{2D'}{2-Q},
\]
the right-hand side of \eqref{com:F-convex} is bounded
below by
\[
0.87t-
\frac{0.81t}{4\cdot1.1^2}
\left(3+\frac{1.8}{1.1}\right)>0.
\]
The inequality holds even if $Q<k$. Consequently,
\[
\frac{\dd^2 F}{\dd(Q^{-2})^2}
=\frac{Q^3}{4}(Q^3F')'>0.
\]
By continuity, the corresponding convexity statement
also holds for $t=0$.

We conclude that, for every $\lambda>0$, $0\le t\le0.5$
and $0.45\le Q_0\le Q\le Q_1\le0.8981$,
\begin{equation}\label{com:endpoint}
    Q^{-2}+n\lambda F(Q,t)
    \le\max\bigl\{
    Q_0^{-2}+n\lambda F(Q_0,t),
    \,Q_1^{-2}+n\lambda F(Q_1,t)\bigr\}.
\end{equation}

\medskip
\noindent\textbf{Step 5: Explicit upper bounds for $u_i$.}
For $n=9$ and $n=10$, \eqref{com:43} gives the bounds in
\eqref{com:table9} and \eqref{com:table10}, respectively.
In each column, $Q$ and $U$ mean that
\[
q_i\le Q\quad\Longrightarrow\quad u_i<U.
\]

\begin{equation}\label{com:table9}
	\begin{array}{c|rrrrrr}
		\multicolumn{7}{c}{n=9}\\ \midrule
		Q&0.640&0.675&0.772&0.811&0.814&0.855\\
		U&0.574&0.630&0.824&0.929&0.940&1.07\\
		t_0&0.230&0.250&0.314&0.355&0.356&0.395\\
		\midrule
		Q&0.865&0.870&0.878&0.890&0.8981&\\
		U&1.10&1.12&1.15&1.20&1.24&\\
		t_0&0.410&0.416&0.426&0.440&0.455&
	\end{array}
\end{equation}

\begin{equation}\label{com:table10}
	\begin{array}{c|rrrr}
		\multicolumn{5}{c}{n=10}\\ \midrule
		Q&0.840&0.850&0.871&0.881\\
		U&1.13&1.16&1.25&1.29\\
		t_0&0.380&0.390&0.417&0.430
	\end{array}
\end{equation}

We give a common verification of all entries in
\eqref{com:table9} and \eqref{com:table10}. If $x_i=0$,
there is nothing to prove. Otherwise, the monotonicity
established in Step~4 reduces the assertion to
\[
F(Q,t)<L:=\frac Un,\qquad 0\le t\le0.5.
\]
Clearing the denominator in \eqref{com:43}, we find that
the last inequality is equivalent to $M(t)>0$, where
\begin{equation}\label{com:cubic}
	M(t)=2LQ-(3LQ+Q)t+2t^2
	-\left(1-\frac{LQ}{2-Q}\right)t^3.
\end{equation}
Substitution of the listed values of $t_0$ into \eqref{com:cubic} gives, in
every column,
\[
M(t_0)>0.00014,\qquad |M'(t_0)|<0.016.
\]
Moreover, $M''(t)\ge1$ on $[0,0.5]$. Taylor's inequality
therefore gives
\[
\begin{aligned}
	M(t)
	&\ge M(t_0)+M'(t_0)(t-t_0)+\frac12(t-t_0)^2\\
	&\ge M(t_0)-\frac12M'(t_0)^2\\
	&>0.00014-\frac{0.016^2}{2}>0.
\end{aligned}
\]
This proves all the entries in \eqref{com:table9}
and \eqref{com:table10}.

For $q_i$ larger than the last threshold in the
corresponding table, we use $u_i\le q_i^{-2}$ from
\eqref{com:21}. Since
\[
0.8981^{-2}<1.24,\qquad
0.881^{-2}<1.29,
\]
we obtain
\begin{equation}\label{com:44}
	u_{(1)}<1.24\quad(n=9),\qquad
	u_{(1)}<1.29\quad(n=10).
\end{equation}
In particular, both inequalities in \eqref{com:31}
are now available for $n=9,10$. The corresponding bound
for $n=11$ will be established separately.

\subsection{Conventions for the explicit comparisons}
\label{sec:arithmetic}

All angles are measured in radians. All terminating
decimals denote exact rational numbers.

We briefly describe how the numerical comparisons in the
analytic proofs can be verified using rational arithmetic.
Machin's formula and the alternating series for the
arctangent give
\[
3.1415926<\pi<3.1415927.
\]
For trigonometric functions, we reduce the argument to
$[-\pi/2,\pi/2]$ and use consecutive partial sums of the
sine and cosine series. Inequalities involving inverse
trigonometric functions are verified by monotonicity on
the corresponding principal intervals.

For logarithms, multiplication by a suitable power of
two reduces the computation to $1\le x\le2$. We then use
\[
\log x
=2\sum_{j=0}^\infty
\frac1{2j+1}\left(\frac{x-1}{x+1}\right)^{2j+1},
\]
with a geometric bound for the remainder. For the exponential
function, we divide the argument by a power of two until
its modulus is at most one, bound the Taylor remainder by
twice the first omitted term and recover the original value
by repeated squaring. Bounds for square roots of positive
rational numbers can be verified by squaring.

We shall also use the following elementary polynomial
comparison. If $P$ has degree at most $d$ and $a<b$, then
\begin{equation}\label{com:Bernstein}
	P(a+(b-a)t)
	=\sum_{j=0}^d b_j\binom dj t^j(1-t)^{d-j},
\end{equation}
where
\begin{equation}\label{com:Bernstein-coeff}
	b_j=\sum_{\ell=0}^j
	\frac{\binom j\ell}{\binom d\ell}
	\frac{P^{(\ell)}(a)}{\ell!}(b-a)^\ell.
\end{equation}
Since the Bernstein basis functions in
\eqref{com:Bernstein} are nonnegative and sum to one,
\begin{equation}\label{com:Bernstein-bound}
	\min_{0\le j\le d}b_j
	\le P(x)\le
	\max_{0\le j\le d}b_j,\qquad a\le x\le b.
\end{equation}
For a polynomial in two variables, we apply
\eqref{com:Bernstein-coeff} successively in the two
variables. In particular, positivity of all the resulting
coefficients implies positivity on the entire rectangle.

\subsection{Two auxiliary estimates}

The first estimate relates the distance between two
critical values of a holomorphic self-map of $\D$ to
the distance between the corresponding critical points.

\begin{lem}\label{crit:pair}
	Let $J:\D\to\D$ be holomorphic, and let $\beta,\gamma$
	be critical points of $J$. Then
	\begin{equation}\label{crit:dist}
		\rho(J(\beta),J(\gamma))
		\le\frac12
		\left[-\log\bigl(1-\rho(\beta,\gamma)^2\bigr)
		\right]^{3/2}.
	\end{equation}
\end{lem}

\begin{proof}
	The assertion is immediate if $J(\beta)=J(\gamma)$.
	Otherwise, by composing $J$ with automorphisms of the
	source and target disks, we may assume that
	\[
	\beta=-t,\qquad\gamma=t,\qquad
	J(-t)=-w,\qquad J(t)=w
	\]
	for some $0<t,w<1$.
	
	The odd part of $J$ has the form
	\[
	\frac{J(z)-J(-z)}2=zG(z^2).
	\]
	It takes the value $w$ at $t$ and has derivative zero
	there. By Schwarz's lemma
	(see~\cite[p.~254, Theorem~12.2]{Rud87}), $G$ maps $\D$
	into $\overline{\D}$. Since
	\[
	G(t^2)+2t^2G'(t^2)=0,
	\]
	the Schwarz--Pick inequality
	(see~\cite[p.~255, formula~12.5(3)]{Rud87}) gives
	\[
	|G(t^2)|
	=2t^2|G'(t^2)|
	\le2t^2\frac{1-|G(t^2)|^2}{1-t^4}.
	\]
	If $|G(t^2)|\ge t^2$, the quotient on the right is at
	most one. If $|G(t^2)|<t^2$, the bound
	$|G(t^2)|\le2t^2$ is immediate. Thus
	\[
	w=t|G(t^2)|\le2t^3.
	\]
	Consequently,
	\[
	\rho(J(\beta),J(\gamma))
	=\frac{2w}{1+w^2}\le4t^3.
	\]
	On the other hand,
	\[
		-\log\bigl(1-\rho(\beta,\gamma)^2\bigr)
		=2\log\frac{1+t^2}{1-t^2}
		\ge4t^2.
	\]
	Combining the last two inequalities proves
	\eqref{crit:dist}.
\end{proof}

The second estimate concerns the elementary symmetric
functions of complex numbers with zero sum. It will be
used to control the terms of orders three through five
in the expansion of the first integral in
\eqref{intro:split}.

\begin{lem}\label{crit:symmetric}
	Let $d\ge8$ and let $\delta_1,\ldots,\delta_d\in\C$
	satisfy
	\[
	\sum_{i=1}^d\delta_i=0,\qquad
	\sigma^2=\sum_{i=1}^d|\delta_i|^2.
	\]
	If $e_j$ denotes the $j$th elementary symmetric function
	of $\delta_1,\ldots,\delta_d$, then
	\begin{equation}\label{com:symmetric}
		|e_3|\le\frac{d-2}{3\sqrt{d(d-1)}}\sigma^3,
		\qquad
		|e_4|\le\frac{d-2}{8d}\sigma^4,
		\qquad
		|e_5|\le0.072\sigma^5.
	\end{equation}
\end{lem}

\begin{proof}
	The assertion is trivial if $\sigma=0$. Otherwise, by
	homogeneity, we may assume that $\sigma=1$. Write
	\[
	s_j=\sum_{i=1}^d\delta_i^j.
	\]
	
	\medskip
	\noindent\textbf{Step 1: The cubic term.}
	Logarithmic differentiation of
	$\prod_{i=1}^d(1+\delta_i t)=\sum_{k=0}^d e_kt^k$
	and comparison of coefficients near $t=0$ give Newton's identities
	\begin{equation}\label{com:newton-identities}
		k e_k=\sum_{j=1}^k(-1)^{j-1}e_{k-j}s_j,\qquad
		e_0=1,\quad 1\le k\le d.
	\end{equation}
	Since $s_1=0$, \eqref{com:newton-identities} gives $3e_3=s_3$.
	Choose a component $a$ of largest modulus and put
	\[
	y=|a|^2,\qquad h=\frac1{d-1}.
	\]
	If $y\le1/2$, then
	\[
	|s_3|\le\sum_{i=1}^d|\delta_i|^3
	\le\sqrt y\sum_{i=1}^d|\delta_i|^2
	\le\frac1{\sqrt2}
	<\frac{d-2}{\sqrt{d(d-1)}}.
	\]
	
	Suppose that $y>1/2$. After relabeling, write
	\[
	\delta_d=a,\qquad
	\delta_i=w_i-ha,\quad 1\le i\le d-1.
	\]
	Since $\sum_{i=1}^d\delta_i=0$,
	\[
	\sum_{i=1}^{d-1}w_i=0,\qquad
	\sum_{i=1}^{d-1}|w_i|^2=1-(1+h)y.
	\]
	In particular, $y\le1/(1+h)$. Expanding the cubes gives
	\[
	s_3=(1-h^2)a^3
	-3ha\sum_{i=1}^{d-1}w_i^2
	+\sum_{i=1}^{d-1}w_i^3.
	\]
	Using
	\[
	\sum_{i=1}^{d-1}|w_i|^3
	\le\left(\sum_{i=1}^{d-1}|w_i|^2\right)^{3/2},
	\]
	we obtain
	\begin{equation}\label{com:cubic-bound}
		|s_3|
		\le (1-3h-4h^2)y^{3/2}
		+3h\sqrt y
		+\bigl(1-(1+h)y\bigr)^{3/2}.
	\end{equation}
	The right-hand side is convex on
	$[1/2,1/(1+h)]$. Indeed, the second derivative of the
	sum of the first two terms is
	\[
	\frac{3}{4y^{3/2}}
	\bigl((1-3h-4h^2)y-h\bigr)\ge0,
	\]
	since $0<h\le1/7$ and $y\ge1/2$. The last term in
	\eqref{com:cubic-bound} is also convex.
	
	At $y=1/(1+h)$, the right-hand side of
	\eqref{com:cubic-bound} equals
	\[
	\frac{d-2}{\sqrt{d(d-1)}}.
	\]
	At $y=1/2$, using $(1-h)^{3/2}\le1-h$, we obtain
	the upper bound
	\[
	\frac{2+2h-4h^2}{2\sqrt2}
	\le\frac{2+2/7-4/49}{2\sqrt2}
	<\frac6{\sqrt{56}}
	\le\frac{d-2}{\sqrt{d(d-1)}}.
	\]
	Convexity now proves the first inequality in
	\eqref{com:symmetric}.
	
	\medskip
	\noindent\textbf{Step 2: The quartic term.}
	Using \eqref{com:newton-identities} with $k=2,4$ gives
	\begin{equation}\label{com:quartic}
		8e_4=s_2^2-2s_4.
	\end{equation}
	We estimate the right-hand side of \eqref{com:quartic} by expressing it as
	a bilinear form associated with an orthogonal reflection.
	
	Let $\Pi$ be the orthogonal projection of $\R^d$ onto
	$\mathbf1^\perp$. On the real vector space of symmetric
	matrices with zero row sums, equipped with the Frobenius
	inner product, define
	\[
	L(W)=\Pi(W_{11},\ldots,W_{dd})^{\mathsf T}.
	\]
	For $v\in\mathbf1^\perp$, the adjoint of $L$ is
	\[
	L^*v=\Pi\diag(v)\Pi.
	\]
	Since $\Pi=I-\mathbf1\mathbf1^{\mathsf T}/d$ and
	$\sum_{i=1}^d v_i=0$, taking the diagonal entries gives
	\[
	LL^*v=\left(1-\frac2d\right)v.
	\]
	Thus
	\[
	\frac{d}{d-2}L^*L
	\]
	is an orthogonal projection. It follows that
	\[
	J=I-\frac{2d}{d-2}L^*L
	\]
	is an orthogonal reflection.
	
	Extend the operators complex linearly and denote by
	$[\cdot,\cdot]$ the bilinear Frobenius pairing without
	complex conjugation. For
	\[
	\delta=(\delta_1,\ldots,\delta_d)^{\mathsf T},
	\qquad W=\delta\delta^{\mathsf T},
	\]
	we have
	\[
	[W,W]=s_2^2,\qquad
	[LW,LW]=s_4-\frac{s_2^2}{d}.
	\]
	Consequently,
	\[
		\frac{d-2}{d}[W,JW]
		=\frac{d-2}{d}s_2^2
		-2\left(s_4-\frac{s_2^2}{d}\right)
		=s_2^2-2s_4=8e_4.
	\]
	The complex-linear extension of $J$ preserves the
	Hermitian Frobenius norm. Since
	\[
	\|W\|_{\mathrm F}
	=\sum_{i=1}^d|\delta_i|^2=1,
	\]
	Cauchy's inequality yields
	\[
	8|e_4|
	\le\frac{d-2}{d}\|W\|_{\mathrm F}\|JW\|_{\mathrm F}
	=\frac{d-2}{d}.
	\]
	
	\medskip
	\noindent\textbf{Step 3: The quintic term.}
	Since $\sum_{i=1}^d\delta_i=0$,
	\[
	\prod_{i=1}^d(1-\delta_i t)
	=\prod_{i=1}^d\bigl((1-\delta_i t)e^{\delta_i t}\bigr).
	\]
	The coefficient of $t$ in each factor on the right is
	zero, and for $j\ge2$ the coefficient of $t^j$ is
	\[
	-\frac{j-1}{j!}\delta_i^j.
	\]
	The only partitions of five into integers greater than
	one are $5$ and $2+3$. Comparing the coefficients of
	$t^5$, we obtain
	\[
		|e_5|
		\le\frac1{30}\sum_{i=1}^d|\delta_i|^5
		+\frac16\sum_{\substack{1\le i,j\le d\\i\ne j}}|\delta_i|^3|\delta_j|^2
		=\sum_{i=1}^d|\delta_i|^2
		\left(\frac{|\delta_i|}{6}
		-\frac{2|\delta_i|^3}{15}\right).
	\]
	The function $t/6-2t^3/15$ attains its maximum on
	$[0,\infty)$ at $t=\sqrt{5/12}$. Hence
	\[
	|e_5|\le\frac19\sqrt{\frac5{12}}<0.072.
	\]
	Restoring the original normalization completes the proof.
\end{proof}

\subsection{Reciprocal critical points and the two integrals}
\label{sec:segments}

In the normalization of \sect{sec:area}, put
\begin{equation}\label{com:W}
	W_1=\left|\sum_{j=1}^{n-1}\frac n{\zeta_j}\right|,
	\qquad
	W_2=\sum_{j=1}^{n-1}R_j^{-2}.
\end{equation}
Recall that
\[
a=\frac1{n-1}\sum_{j=1}^{n-1}\frac1{\zeta_j}.
\]
By \eqref{com:W}, $W_1=n(n-1)|a|$. Thus $W_1>0$ if and only if $a\ne0$. Whenever $a\ne0$,
write
\begin{equation}\label{com:alpha}
	\alpha_j=\frac1{a\zeta_j},\qquad
	\delta_j=\alpha_j-1=X_j+\ii Y_j,
	\qquad X_j,Y_j\in\R.
\end{equation}
Then
\[
\sum_{j=1}^{n-1}\alpha_j=n-1,\qquad
\sum_{j=1}^{n-1}\delta_j=0.
\]
Expanding the square in the definition of $v$ gives
\begin{equation}\label{com:variance}
    v
    =\frac1{n-1}\sum_{j=1}^{n-1}|\alpha_j|^2-1
    =\frac{(n-1)W_2}{W_1^2}-1.
\end{equation}
We also write
\[
B=\max_{1\le j\le n-1}X_j,\qquad
D=-\min_{1\le j\le n-1}X_j.
\]

To compare the two integrals in \eqref{intro:split},
we make the substitution
\begin{equation}\label{com:rescaling}
	p(z)\longmapsto ap(z/a).
\end{equation}
The rescaled polynomial is normalized, and its critical
points are $a\zeta_j=1/\alpha_j$. In particular, their
reciprocals have mean one. The substitution preserves
all critical quotients and moves the common endpoint of
the two integration segments from $b/a$ to $b$.

We retain the notation $p$ for the rescaled polynomial.
The quantities $R_i$, $W_1$ and $W_2$ always refer to the
original normalization in \sect{sec:area}.

\begin{lem}\label{lem:segments}
	Let $n\ge3$ and suppose that
	\[
	p(0)=0,\qquad
	p'(z)=\prod_{j=1}^{n-1}(1-\alpha_jz),\qquad
	\sum_{j=1}^{n-1}\alpha_j=n-1.
	\]
	Let $e_j$ denote the $j$th elementary symmetric function
	of $\delta_1,\ldots,\delta_{n-1}$, where
	$\delta_j=\alpha_j-1$. For $0<b\le1$, put
	\[
	T_j=T_j(b)=
	\sum_{\ell=j+1}^{n}\binom n\ell
	b^\ell(1-b)^{n-\ell}.
	\]
	Then
	\begin{equation}\label{com:first-segment}
		n\Rea p(b)
		=T_0+\frac{v-2v_x}{n-2}T_2
		+\sum_{j=3}^{n-1}
		\frac{(-1)^j\Rea e_j}{\binom{n-1}{j}}T_j.
	\end{equation}
	
	Fix a nonzero $\alpha=\alpha_i$ and put
	\[
	x=\Rea\alpha,\qquad
	y=|\alpha|^2,\qquad C=|1-b\alpha|^2.
	\]
	Along the segment
	\[
	z=b+t(1/\alpha-b),\qquad 0\le t\le1,
	\]
	write
	\begin{equation}\label{com:Q}
		Q=1-2\Rea z+(1+v)|z|^2.
	\end{equation}
	Then
	\begin{equation}\label{com:second-segment}
		n|\alpha|\,|p(1/\alpha)-p(b)|
		\le nC\left(\frac{n-1}{n-2}\right)^{(n-2)/2}
		\times\int_0^1(1-t)
		\left(Q-\frac{C(1-t)^2}{n-1}\right)^{(n-2)/2}
		\dd t.
	\end{equation}
	In particular, if $n|\alpha p(1/\alpha)|\le1$, then
	\begin{equation}\label{com:two-segments}
		n\sqrt y\,\Rea p(b)-1
		\le nC\left(\frac{n-1}{n-2}\right)^{(n-2)/2}
		\times\int_0^1(1-t)
		\left(Q-\frac{C(1-t)^2}{n-1}\right)^{(n-2)/2}
		\dd t.
	\end{equation}
\end{lem}

\begin{proof}
	For the first segment, expand
	\[
		p'(t)
		=\prod_{j=1}^{n-1}(1-t-t\delta_j)
		=\sum_{j=0}^{n-1}
		(-1)^je_jt^j(1-t)^{n-1-j},
	\]
	where $e_0=1$. Differentiating $T_j(b)$ gives
	\[
	T_j'(b)=n\binom{n-1}{j}b^j(1-b)^{n-1-j}.
	\]
	Since $T_j(0)=0$, integration from $0$ to $b$ yields
	\[
	np(b)=\sum_{j=0}^{n-1}
	\frac{(-1)^je_j}{\binom{n-1}{j}}T_j.
	\]
	Moreover, $e_1=0$ and
	\[
		2\Rea e_2
		=-\Rea\sum_{j=1}^{n-1}\delta_j^2
		=\sum_{j=1}^{n-1}(Y_j^2-X_j^2)
		=(n-1)(v-2v_x).
	\]
	Taking real parts proves \eqref{com:first-segment}.
	
	For the second segment, the identities
	\[
	\sum_{j=1}^{n-1}\alpha_j=n-1,\qquad
	\sum_{j=1}^{n-1}|\alpha_j|^2=(n-1)(1+v)
	\]
	give
	\begin{equation}\label{com:quadratic-mean}
		\frac1{n-1}\sum_{j=1}^{n-1}|1-\alpha_jz|^2
		=Q.
	\end{equation}
	The factor corresponding to $\alpha_i=\alpha$ satisfies
	\[
	1-\alpha z=(1-t)(1-b\alpha).
	\]
	Thus the $i$th term in the sum in \eqref{com:quadratic-mean}
	is $C(1-t)^2$ (Figure~\ref{fig:segments-map}). Applying the
	arithmetic--geometric mean inequality to the other $n-2$
	squared moduli gives
	\[
		|p'(z)|
		\le(1-t)\sqrt C
		\left(
		\frac{(n-1)Q-C(1-t)^2}{n-2}
		\right)^{(n-2)/2}.
	\]
	Integration along the segment, together with
	\[
	|\alpha|\,|1/\alpha-b|=\sqrt C,
	\]
	proves \eqref{com:second-segment}.
	
	Finally, if $n|\alpha p(1/\alpha)|\le1$, then
	\[
		n\sqrt y\,\Rea p(b)-1
		\le n|\alpha|\,|p(b)|
		-n|\alpha|\,|p(1/\alpha)|
		\le n|\alpha|\,|p(1/\alpha)-p(b)|.
	\]
	Combining the last inequality with
	\eqref{com:second-segment} proves \eqref{com:two-segments}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[sm diagram]
  \begin{scope}[x=5.1cm,y=5.1cm]
    \coordinate (O) at (0,0);
    \coordinate (D) at (0.5,0);
    \coordinate (P) at (0.75,0.65);
    \coordinate (Z) at ($(D)!0.42!(P)$);
    \fill[smBlue!5] (O)--(D)--(P)--cycle;
    \draw[sm guide] (O)--(P);
    \draw[sm axis] (-0.06,0)--(0.93,0) node[right] {$\Rea z$};
    \draw[sm curve,line width=1.4pt] (O)--(D);
    \draw[sm curve,-{Latex[length=2mm,width=1.55mm]}] (O)--($(O)!0.60!(D)$);
    \draw[sm cut] (D)--(P);
    \draw[sm cut,-{Latex[length=2mm,width=1.55mm]}] (Z)--($(Z)!0.63!(P)$);
    \node[sm dot] at (O) {} node[below] at (O) {$0$};
    \node[sm dot] at (D) {} node[below] at (D) {$b$};
    \node[sm dot] at (P) {} node[above] at (P) {$1/\alpha$};
    \node[sm dot,fill=smRust] at (Z) {} node[right=2pt,smRust] at (Z) {$z(t)$};
  \end{scope}
  \draw[smInk,->,line width=0.67pt] (5.16,1.72)--(7.85,1.72)
       node[midway,above=2pt] {$z\mapsto 1-\alpha z$};
  \begin{scope}[shift={(8.55cm,0)},x=5.1cm,y=5.1cm]
    \coordinate (O) at (0,0);
    \coordinate (P) at (1,0);
    \coordinate (D) at ({1-0.375/0.985},{0.325/0.985});
    \coordinate (Z) at ($(D)!0.42!(O)$);
    \fill[smBlue!5] (O)--(P)--(D)--cycle;
    \draw[sm axis] (-0.06,0)--(1.12,0);
    \draw[sm curve,line width=1.4pt] (P)--(D);
    \draw[sm curve,-{Latex[length=2mm,width=1.55mm]}] (P)--($(P)!0.60!(D)$);
    \draw[sm cut] (D)--(O);
    \draw[sm cut,-{Latex[length=2mm,width=1.55mm]}] (Z)--($(Z)!0.60!(O)$);
    \node[sm dot] at (P) {} node[below] at (P) {$1$};
    \node[sm dot] at (D) {} node[above right] at (D) {$1-b\alpha$};
    \node[sm dot] at (O) {} node[below] at (O) {$0$};
    \node[sm dot,fill=smRust] at (Z) {};
    \draw[smRust,thin] (Z)--(0.235,0.48)--(0.19,0.48);
    \node[smRust,above] at (0.26,0.49) {$(1-t)(1-b\alpha)$};
  \end{scope}
\end{tikzpicture}
\caption{The two segments in Lemma~\ref{lem:segments} and their
images under $z\mapsto1-\alpha z$. On the second segment the
distance to the image of the endpoint is $(1-t)\sqrt C$.}
\label{fig:segments-map}
\end{figure}

\section{\texorpdfstring{$n=9$}{n=9}}\label{deg9.1}

\noindent\textit{Proof of Lemma~\ref{intro:ranges}
	for $n=9$.}
Assume that \eqref{bad} holds for $n=9$ and that at least
two critical points are distinct. We use the normalization
of \sect{sec:area} and order the critical points so that
\[
|\zeta_1|\le\cdots\le|\zeta_8|.
\]

Our first objective is to prove that $W_1>0$ and
$1/4<v<0.7$. We begin by comparing the first three
critical radii. The resulting bounds, together with the
estimates for the Poisson kernels in \sect{sec:three},
will give an upper bound for $W_2$. Integration along
the inverse branch will then give a lower bound for
$W_1$. Finally, we use Lemma~\ref{lem:segments} to
exclude the ranges $0<v\le1/4$ and $v\ge0.7$.

\subsection{The second and third critical radii}\label{d9s1}

We shall prove that
\begin{equation}\label{d9:radii}
	|\zeta_1|>0.83|\zeta_2|,
	\qquad
	|\zeta_1|>0.79|\zeta_3|.
\end{equation}
Both inequalities follow from polarization and polynomial
comparisons on circles centered at the origin.

To estimate a polynomial on a circle, we express its squared
modulus as a polynomial in a real variable.
Let $P(z)=\sum_{j=0}^d a_jz^j$ have real
coefficients. For $z=ru$, $|u|=1$, put
$x=2-u-\bar u$. Then
\begin{equation}\label{d9:modulus}
    |P(ru)|^2
    = \sum_{j=0}^d a_j^2r^{2j}
    +\sum_{j=1}^d(u^j+\bar u^j)
    \sum_{i=0}^{d-j}a_i a_{i+j}r^{2i+j}.
\end{equation}
Since
\[
u^{j+1}+\bar u^{j+1}
=(2-x)(u^j+\bar u^j)
-(u^{j-1}+\bar u^{j-1}),
\]
the right-hand side of \eqref{d9:modulus} is a real
polynomial in $x$ of degree at most $d$.

\subsubsection{The second radius}\label{d9s1.1}

By \eqref{secants},
\[
9\frac{p(\zeta_1)}{\zeta_1}
=9\int_0^1(1-t)
\prod_{j=2}^8(1-t\omega_j)\dd t.
\]
If $|\zeta_1|\le0.83|\zeta_2|$, then
$|\omega_j|\le0.83$ for every $2\le j\le8$.
Lemma~\ref{walsh} would therefore give
\[
9\frac{p(\zeta_1)}{\zeta_1}=h(z)
\]
for some $|z|\le0.83$, where
\begin{equation}\label{d9e1.1}
	h(z)=9\int_0^1(1-t)(1-tz)^7\dd t
	=\frac{9z-1+(1-z)^9}{8z^2}.
\end{equation}
Thus it suffices to prove that $|h(z)|>1$ on
$|z|\le0.83$.

\medskip
\noindent\textbf{Step 1: Exclusion of zeros.}
Suppose that $h(z)=0$ for some $|z|\le0.83$, and put
$v=1-z$. Since $h(0)=9/2$, we have $v\ne1$.
By \eqref{d9e1.1},
\begin{equation}\label{d9:zero}
	\sum_{j=1}^8v^j=8,\qquad
	v^8=9-\frac8v.
\end{equation}
The first identity implies $|v|>1$, since equality in
\[
\left|\sum_{j=1}^8v^j\right|
\le\sum_{j=1}^8|v|^j\le8
\]
would otherwise force $v=1$.

After conjugation, write $v=|v|e^{\ii\theta}$ with
$0<\theta<\pi/3$. The second identity in
\eqref{d9:zero} implies $\sin(8\theta)>0$. If
$8\theta<\pi$, every term in the first sum in
\eqref{d9:zero} would have positive imaginary part.
Consequently,
\[
\frac\pi4<\theta<\frac\pi3.
\]
Since $|1-v|\le0.83$, we obtain
\[
    |v|
    \le\cos\theta+
    \sqrt{0.83^2-\sin^2\theta}
    <\frac1{\sqrt2}
    +\sqrt{0.83^2-\frac12}<1.15.
\]
On the other hand,
\[
|v|^9=|9v-8|
\ge9\sin\theta>\frac9{\sqrt2}.
\]
This is impossible because $1.15^9<9/\sqrt2$.
Hence $h$ has no zeros in $|z|\le0.83$.

\medskip
\noindent\textbf{Step 2: The boundary estimate.}
Expanding \eqref{d9e1.1} gives
\[
    h(z)
    = \frac92-\frac{21}2z+\frac{63}4z^2
    -\frac{63}4z^3+\frac{21}2z^4
    -\frac92z^5+\frac98z^6-\frac18z^7.
\]
On $|z|=0.83$, write $z=0.83u$ and
$x=2-u-\bar u$. By \eqref{d9:modulus},
$|h(z)|^2-1$ is a polynomial in $x$ of degree seven.

Applying \eqref{com:Bernstein-coeff} on the intervals
$[0,1.46]$ and $[1.46,4]$ gives the following strict
lower bounds for its Bernstein coefficients:
\begin{equation}\label{d9:second-table}
	\begin{array}{c|rrrrrrrr}
		x&b_0&b_1&b_2&b_3&b_4&b_5&b_6&b_7\\ \hline
		{[0,1.46]}
		&0.378&0.429&0.481&0.529&0.567&0.543&0.081&0.080\\
		{[1.46,4]}
		&0.080&0.079&1.47&9&39&145&498&1617
	\end{array}
\end{equation}
Every entry of \eqref{d9:second-table} is positive. Hence
\eqref{com:Bernstein-bound} gives $|h(z)|>1$ on
$|z|=0.83$.

Since $h$ has no zeros in $|z|\le0.83$, the maximum
modulus principle applied to $1/h$ yields
\begin{equation}\label{d9:h}
	|h(z)|>1,\qquad |z|\le0.83.
\end{equation}
The first inequality in \eqref{d9:radii} now follows
from Lemma~\ref{walsh} and \eqref{bad}.

\subsubsection{The third radius}\label{d9s1.2}

We next prove the second inequality in \eqref{d9:radii}.
Put
\[
F(s,z)=9\int_0^1(1-t)(1-st)(1-zt)^6\dd t.
\]
If $|\zeta_1|\le0.79|\zeta_3|$, then
$|\omega_j|\le0.79$ for $3\le j\le8$.
Fixing $s=\omega_2$ and applying Lemma~\ref{walsh} to
the remaining six ratios, we obtain
\[
9\frac{p(\zeta_1)}{\zeta_1}=F(s,z)
\]
for some $|s|\le1$ and $|z|\le0.79$.
We shall show that
\begin{equation}\label{d9e1.2}
	|F(s,z)|>1,\qquad |s|\le1,\quad |z|\le0.79.
\end{equation}

Since $F$ is affine in $s$, write
\[
F(s,z)=P(z)+sQ(z),
\]
where direct integration gives
\begin{align*}
	P(z)
	={}&\frac92-9z+\frac{45}4z^2-9z^3
	+\frac92z^4-\frac97z^5+\frac9{56}z^6,\\
	Q(z)
	={}&-\frac32+\frac92z-\frac{27}4z^2+6z^3
	-\frac{45}{14}z^4+\frac{27}{28}z^5-\frac18z^6.
\end{align*}

For every $v\ge0$, Cauchy's inequality gives
\[
(1+v)^2\le\frac53+\frac52v^2.
\]
Consequently, a sufficient condition for
$|P(z)|>1+|Q(z)|$ is
\begin{equation}\label{d9e1.3}
	|P(z)|^2-\frac52|Q(z)|^2-\frac53>0.
\end{equation}

On $|z|=0.79$, put $z=0.79u$ and $x=2-u-\bar u$.
By \eqref{d9:modulus}, the left-hand side of
\eqref{d9e1.3} is a polynomial in $x$ of degree six.
Formula \eqref{com:Bernstein-coeff} gives the following
strict lower bounds for its Bernstein coefficients:
\begin{equation}\label{d9:third-table}
	\begin{array}{c|rrrrrrr}
		x&b_0&b_1&b_2&b_3&b_4&b_5&b_6\\ \hline
		{[0,1.46]}
		&0.124&0.214&0.308&0.396&0.441&0.304&0.272\\
		{[1.46,4]}
		&0.272&0.216&0.474&2.55&11.8&45.9&159
	\end{array}
\end{equation}
By \eqref{d9:third-table} and \eqref{com:Bernstein-bound},
\eqref{d9e1.3} holds on $|z|=0.79$, and hence
\begin{equation}\label{d9:third-boundary}
	|F(s,z)|\ge|P(z)|-|Q(z)|>1,
	\qquad |s|\le1,\quad |z|=0.79.
\end{equation}

To exclude interior zeros, fix $|s|\le1$ and consider
the family of polynomials
\[
F((1-\lambda)z+\lambda s,z),
\qquad 0\le\lambda\le1.
\]
For $|z|=0.79$, the first argument has modulus at most
one. By \eqref{d9:third-boundary}, no polynomial in the
family vanishes on the circle. At $\lambda=0$, the
polynomial is $F(z,z)=h(z)$, which has no zeros in
$|z|\le0.79$ by \eqref{d9:h}. The argument principle
(see~\cite[p.~225, Theorem~10.43(a)]{Rud87}) shows that
the number of interior zeros remains zero as $\lambda$
increases from $0$ to $1$.

Applying the maximum modulus principle to $1/F(s,z)$
as a function of $z$ proves \eqref{d9e1.2}. This
contradicts \eqref{bad} and establishes the second
inequality in \eqref{d9:radii}.

\subsection{The four largest Poisson kernels}\label{d9s5}

We already know from \eqref{com:44} that $u_{(1)}<1.24$.
We now prove
\begin{equation}\label{d9e5.1}
	u_{(2)}<1.20,\qquad
	u_{(3)}<1.15,\qquad
	u_{(4)}<1.12.
\end{equation}
The main point is that several large Poisson kernels
force the corresponding critical points to be close in
the pseudohyperbolic metric. The additional critical
points then improve the lower bound in \eqref{com:41}.

Suppose, to the contrary, that there is a set $I$ of
$k$ indices satisfying $u_i\ge U$ for every $i\in I$,
where $k$ and $U$ are taken from one of the following
rows:
\begin{equation}\label{d9:parameters}
	\begin{array}{c|ccccc}
		k&U&Q_{\min}&Q_0&Q_1&a\\ \hline
		2&1.20&0.890&0.870&0.913&9.5\\
		3&1.15&0.878&0.860&0.933&9.5\\
		4&1.12&0.870&0.852&0.945&9.2
	\end{array}
\end{equation}
The parameters $Q_0$ and $a$ will be used to construct
a linear lower bound for the contribution of the
additional critical points.

\subsubsection{The contribution of the other critical
	points}\label{d9s5.1}

By the second inequality in \eqref{com:22},
\[
\sum_{i\in I}\sum_{\substack{j\in I\\j\ne i}}T_{ij}
\le2k\sum_{i\in I}d_i.
\]
Hence there exists $i\in I$ such that
\begin{equation}\label{d9:choice-i}
	\sum_{\substack{j\in I\\j\ne i}}T_{ij}
	\le2kd_i.
\end{equation}
Fix this index and use the disk coordinates
$\varphi=\varphi_i$. As in \eqref{com:Y} and
\eqref{com:G}, write
\[
Y(z)=z^2G(z),\qquad Q=q_i,\qquad x=x_i.
\]
By \eqref{com:21}, \eqref{com:table9} and
\eqref{d9:parameters},
\begin{equation}\label{d9:Qrange}
	Q_{\min}<Q\le\frac1{\sqrt U}<Q_1.
\end{equation}

If another selected critical point coincides with
$\zeta_i$, then $Y$ has a zero of order at least three
at the origin and hence $G(0)=0$. Otherwise, the
remaining $k-1$ selected critical points give nonzero
zeros of $Y'$ in the disk.

Put $s_0=e^{-1/(k+1)}$ and write
\[
Y(z)=\sum_{\ell=2}^\infty c_\ell z^\ell.
\]
Since $Y$ maps $\D$ into $\D$,
$\sum_{\ell=2}^\infty|c_\ell|^2\le1$. Moreover,
\[
\ell s_0^{\ell-1}\le(k+1)s_0^k,\qquad \ell\ge1.
\]
Parseval's identity therefore gives
\[
\frac1{2\pi}\int_0^{2\pi}
|Y'(s_0e^{\ii t})|^2\dd t
\le(k+1)^2s_0^{2k}.
\]
Applying Jensen's formula
(see~\cite[p.~307, Theorem~15.18]{Rud87}) to
$Y'(z)/z$, whose value at the origin is $2G(0)$,
we obtain
\begin{equation}\label{d9:Jensen}
	2|G(0)|\le(k+1)
	\prod_{\substack{j\in I\\j\ne i}}
	\rho(\beta_i,\beta_j).
\end{equation}
In deriving \eqref{d9:Jensen}, we discard unselected
zeros inside $|z|<s_0$ and retain all selected zeros.
A selected zero outside $|z|<s_0$ only increases the
resulting upper bound.

Since
\[
\rho(\beta_i,\beta_j)^2=1-e^{-T_{ij}},
\]
the concavity of $t\mapsto\log(1-e^{-t})$ and
\eqref{d9:choice-i} give
\[
    \prod_{\substack{j\in I\\j\ne i}}
    \rho(\beta_i,\beta_j)
    \le
    \left(1-\exp\left(-\frac{2kd_i}{k-1}\right)
    \right)^{(k-1)/2}
    \le
    \left(1-(UQ^2)^{2k/(k-1)}\right)^{(k-1)/2}.
\]
Here we used $d_i=-\log(u_iQ^2)\le-\log(UQ^2)$.
Consequently,
\begin{equation}\label{d9:G0}
	|G(0)|
	\le\frac{k+1}{2}
	\left(1-(UQ^2)^{2k/(k-1)}\right)^{(k-1)/2}.
\end{equation}

Put $L=a(Q-Q_0)$, with $a$ and $Q_0$ given by
\eqref{d9:parameters}. We claim that
\begin{equation}\label{d9e5.2}
	\frac{1-|G(0)|}{1+|G(0)|}\ge L.
\end{equation}
By \eqref{d9:Qrange}, $0<L<1$. Since $0<UQ^2\le1$,
Bernoulli's inequality yields
\[
1-(UQ^2)^{2k/(k-1)}
\le\frac{2k}{k-1}(1-UQ^2).
\]
Thus \eqref{d9:G0} shows that it suffices to verify
\begin{equation}\label{d9:G-polynomial}
    (1-L)^2-\frac{(k+1)^2}{4}(1+L)^2
    \left(\frac{2k}{k-1}(1-UQ^2)\right)^{k-1}
    >0.
\end{equation}
The left-hand side of \eqref{d9:G-polynomial} is a
polynomial in $Q$ of degree $2k$. On
$[Q_{\min},Q_1]$, formula \eqref{com:Bernstein-coeff}
gives the following strict lower bounds for its Bernstein
coefficients:
\[
\begin{array}{c|c|c|c}
	k&[Q_{\min},Q_1]&2k&\text{Lower bound}\\ \hline
	2&[0.890,0.913]&4&0.025\\
	3&[0.878,0.933]&6&0.019\\
	4&[0.870,0.945]&8&0.020
\end{array}
\]
This proves \eqref{d9:G-polynomial} and hence
\eqref{d9e5.2}.

\subsubsection{Elimination of the argument of the critical
	value}\label{d9s5.2}

Retain the notation $u,\widehat u,y,l$ and $g$ of
\eqref{com:41}--\eqref{com:42}. By \eqref{d9e5.2},
\begin{equation}\label{d9:g-lower}
	g(u)\ge
	\frac{x}{u-2x}\left(\frac1l-l\right)+Ll.
\end{equation}
We shall show that the difference between the two sides
of \eqref{d9:g-lower} is increasing in $u$. This will
allow us to replace $u$ by $\widehat u=(2-Q)/Q$.

Since
\[
\frac1l-l=\frac{4r}{1-r^2},
\]
it suffices to prove that
\begin{equation}\label{d9:g-derivative}
	-(u-2x)^2g'(u)
	<\frac{4xr}{1-r^2}.
\end{equation}
The inequality is immediate if $g'(u)\ge0$. Suppose
that $g'(u)<0$ and put $c=1-y$. Differentiating
\eqref{com:42}, we obtain
\[
    -(u-2x)^2g'(u)
    = \frac{(u-2x)^2}{(u+c+b/u)^2}
    \times
    \left(
    2-y-\frac{(2-y)b+(2u+c)e}{u^2}
    \right).
\]
By \eqref{d9:parameters} and \eqref{d9:Qrange},
\[
x>0.122,\qquad u<1.33,\qquad Q^{-2}-1>0.096.
\]
Substituting the definitions of $b$ and $e$ in
\eqref{com:42} gives
\begin{equation}\label{d9:g-upper}
    -(u-2x)^2g'(u)
    \le
    \left(\frac{1.086}{1.33+c}\right)^2
    \times\left[
    2-y-
    0.096\frac{(2.66+c)(1-y^2)+(2-y)c^2}
    {1.33^2y}
    \right]_+,
\end{equation}
where $[s]_+=\max\{s,0\}$.

To compare \eqref{d9:g-upper} with the right-hand side
of \eqref{d9:g-derivative}, recall that $y=r^2$ and
$c=1-r^2$. Clearing the positive denominators, it suffices
to prove
\begin{equation}\label{d9:g-test}
    4\cdot0.122\,r(1.33+c)^2\,1.33^2y
    -1.086^2c
    \bigl((2-y)1.33^2y
    -0.096\bigl((2.66+c)(1-y^2)+(2-y)c^2\bigr)
    \bigr)>0.
\end{equation}
The left-hand side is a polynomial in $r$ of degree seven.
By \eqref{com:Bernstein-coeff}, its Bernstein coefficients
are greater than $0.137$ on $[0,0.5]$ and greater than
$0.133$ on $[0.5,1]$. Thus \eqref{d9:g-test} proves
\eqref{d9:g-derivative}.

We may now replace $u$ by $\widehat u$ in
\eqref{d9:g-lower}. Since
\[
g(\widehat u)=\frac{r^2+Q-1}{r^2+1-Q}
\]
and $x=u_i/9\ge U/9$, we obtain
\begin{equation}\label{d9e5.3}
	\frac{r^2+Q-1}{r^2+1-Q}
	\ge
	\frac{UQ}{18-(9+2U)Q}\frac{4r}{1-r^2}
	+L\frac{1-r}{1+r}.
\end{equation}

\subsubsection{The final polynomial comparison}\label{d9s5.3}

We show that \eqref{d9e5.3} is impossible for every row
of \eqref{d9:parameters}. Multiplying
\eqref{d9e5.3} by
\[
\bigl(18-(9+2U)Q\bigr)(1-r^2)(r^2+1-Q)>0
\]
and recalling that $L=a(Q-Q_0)$, we obtain the necessary
condition
\begin{equation}\label{d9:N}
	\begin{aligned}
		0\ge{}&4UQr(r^2+1-Q)\\
		&+a(Q-Q_0)\bigl(18-(9+2U)Q\bigr)
		(1-r)^2(r^2+1-Q)\\
		&-\bigl(18-(9+2U)Q\bigr)
		(1-r^2)(r^2+Q-1).
	\end{aligned}
\end{equation}
The right-hand side is a polynomial of degree at most
three in $Q$ and four in $r$.

For each row of \eqref{d9:parameters}, apply
\eqref{com:Bernstein-coeff} first in $Q$ on
$[Q_{\min},Q_1]$ and then in $r$ on the three intervals
listed below. The entries are strict lower bounds for
all $4\cdot5$ Bernstein coefficients on the corresponding
rectangles.
\begin{equation}\label{d9:N-table}
	\begin{array}{c|ccc}
		k&0\le r\le0.55&0.55\le r\le0.60&0.60\le r\le1\\
		\hline
		2&0.039&0.036&0.060\\
		3&0.034&0.032&0.054\\
		4&0.015&0.013&0.033
	\end{array}
\end{equation}
Every entry in \eqref{d9:N-table} is positive. Hence
the right-hand side of \eqref{d9:N} is positive
throughout the admissible range, contradicting
\eqref{d9:N}. This proves \eqref{d9e5.1}.

\subsection{The smallest critical radius and the moments
	of the reciprocals}\label{d9s6}

\subsubsection{The marked critical point}\label{d9s6.1}

We first prove the joint estimate
\begin{equation}\label{d9e6.1}
	u_{(1)}+u_*\le2.12.
\end{equation}
Suppose otherwise and put $u=u_{(1)}$. Since
$u_*\le1$ and $u<1.24$, the assumption
$u+u_*>2.12$ implies
\[
u>1.12,\qquad u_*>0.88.
\]
Choose $i$ with $u_i=u$ and put $Q=q_i$. By
\eqref{com:table9} and \eqref{com:21},
\begin{equation}\label{d9:marked-Q}
	0.87<Q<0.945.
\end{equation}

Both $\zeta_i$ and $\zeta_*$ belong to $\Omega$.
Apply Lemma~\ref{crit:pair} to the disk map
$p\circ\varphi-1$ at the critical points
$\beta_i,\beta_*$. Since $p(\zeta_*)=1$, we have
\[
\rho(p(\zeta_i)-1,p(\zeta_*)-1)
=|p(\zeta_i)-1|\ge1-Q.
\]
Consequently,
\[
1-Q\le\frac12T_{i*}^{3/2}.
\]
Put
\[
a=\sqrt{-\log(uQ^2)},\qquad
b=\sqrt{-\log u_*}.
\]
By \eqref{com:22},
\begin{equation}\label{d9:marked-distance}
	(a+b)^2\ge T_{i*}
	\ge\bigl(2(1-Q)\bigr)^{2/3}.
\end{equation}
Moreover, \eqref{d9:marked-Q} and the lower bounds for
$u$ and $u_*$ imply
\[
a^2<0.166,\qquad b^2<0.128.
\]

Using $1-e^{-t}\ge t-t^2/2$ for $t\ge0$, followed by
Cauchy's inequality and \eqref{d9:marked-distance}, we
obtain
\begin{align}
	1+Q^{-2}-u-u_*
	&=Q^{-2}(1-e^{-a^2})+1-e^{-b^2}\notag\\
	&\ge0.917Q^{-2}a^2+0.936b^2\notag\\
	&\ge\frac{(a+b)^2}{Q^2/0.917+1/0.936}\notag\\
	&\ge\frac{(2(1-Q))^{2/3}}
	{Q^2/0.917+1/0.936}.
	\label{d9:marked-deficit}
\end{align}
The denominator in \eqref{d9:marked-deficit} is less
than $1.94$ on $[0.87,0.89]$ and less than $2.05$
on $[0.89,0.945]$. Hence
\[
u+u_*
\le1+Q^{-2}-\frac{(2(1-Q))^{2/3}}{D},
\]
where $D=1.94$ and $D=2.05$ on the respective intervals.

For either value of $D$, the right-hand side is decreasing
in $Q$, since
\[
-\frac2{Q^3}
+\frac{2\cdot2^{2/3}}{3D(1-Q)^{1/3}}
<-2+\frac{2\cdot2^{2/3}}
{3\cdot1.94\cdot0.055^{1/3}}<0.
\]
Evaluating at the two left endpoints gives
\[
u+u_*
\le\max\left\{
1+\frac1{0.87^2}-\frac{0.26^{2/3}}{1.94},
1+\frac1{0.89^2}-\frac{0.22^{2/3}}{2.05}
\right\}<2.12.
\]
This contradiction proves \eqref{d9e6.1}.

\subsubsection{A lower bound for the smallest critical
	radius}\label{d9s6.2}

We claim that
\begin{equation}\label{d9:R1}
	R_1>0.64.
\end{equation}
Suppose that $R_1\le0.64$. By \eqref{d9:radii} and
\eqref{com:21},
\[
q_1\le0.64,\qquad
q_2<\frac{0.64}{0.83}<0.772,\qquad
q_3<\frac{0.64}{0.79}<0.811.
\]
The corresponding entries in \eqref{com:table9} give
\begin{equation}\label{d9:three-small}
	u_1<0.574,\qquad u_2<0.824,\qquad u_3<0.929.
\end{equation}
Since $q_*=1$, the marked index is distinct from
$1,2,3$.

The first inequality in \eqref{com:31} gives
$9\le A_0+u_{(1)}\le9u_{(1)}$, so $u_{(1)}\ge1$.
If $u_{(1)}=1$, all eight entries must equal $1$,
contrary to \eqref{d9:three-small}. Thus $u_{(1)}>1$.
In particular, an index attaining $u_{(1)}$ is distinct
from the marked index and the indices $1,2,3$.

By \eqref{com:44} and \eqref{d9e6.1},
\[
u_{(1)}+u_*\le2.12,\qquad
u_{(1)}^2+u_*^2\le1.24^2+0.88^2.
\]
The other three entries are bounded above by
$1.20$, $1.15$ and $1.12$, respectively, by
\eqref{d9e5.1}. Combining the bounds gives
\[
    A_0
    <0.574+0.824+0.929+2.12+1.20+1.15+1.12
    =7.917
\]
and
\[
    \sum_{i=1}^8u_i^2
    <0.574^2+0.824^2+0.929^2+1.24^2+0.88^2
    +1.20^2+1.15^2+1.12^2<8.21.
\]
The second inequality in \eqref{com:31} now yields
\[
81<7.917^2+2\cdot8.21+1.24^2<81,
\]
a contradiction. This proves \eqref{d9:R1}.

\subsubsection{A lower bound for the sum of the Poisson
	kernels}\label{d9s6.3}

We shall prove that
\begin{equation}\label{d9:A0}
	A_0>7.85,\qquad
	R_1\le0.675\ \Longrightarrow\ A_0>7.908.
\end{equation}

We use the following elementary consequence of summation
by parts. If $a_1\ge\cdots\ge a_k\ge0$ and
$b_1\ge\cdots\ge b_k\ge0$ satisfy
\[
\sum_{j=1}^\ell a_j\le\sum_{j=1}^\ell b_j,
\qquad 1\le\ell\le k,
\]
then
\begin{equation}\label{d9:majorization}
	\sum_{j=1}^k a_j^2\le\sum_{j=1}^k b_j^2.
\end{equation}
Indeed, apply summation by parts to
$\sum_{j=1}^k(b_j-a_j)(a_j+b_j)$ and use the fact that
$a_j+b_j$ is decreasing.

\medskip
\noindent\textbf{Case I: The general lower bound.}
Suppose that $A_0\le7.85$. By \eqref{com:44} and
\eqref{d9e5.1}, the partial sums of
$(u_{(1)},\ldots,u_{(8)})$ are bounded above by the
corresponding partial sums of
\[
(1.24,1.20,1.15,1.12,1.12,1.12,0.90,0).
\]
The first six comparisons follow from the individual
upper bounds, and the final two follow from
$A_0\le7.85$. Thus \eqref{d9:majorization} gives
\[
\sum_{i=1}^8u_i^2\le8.8733<8.874.
\]
By \eqref{com:31},
\[
81<7.85^2+2\cdot8.874+1.24^2<81,
\]
a contradiction.

\medskip
\noindent\textbf{Case II: $R_1\le0.675$.}
By \eqref{d9:radii} and \eqref{com:21},
\[
q_1\le0.675,\qquad q_2<0.814,\qquad q_3<0.855.
\]
Hence \eqref{com:table9} gives
\begin{equation}\label{d9:three-medium}
	u_1<0.630,\qquad u_2<0.940,\qquad u_3<1.07.
\end{equation}
The marked index is again distinct from $1,2,3$.

Suppose that $A_0\le7.908$. We compare the partial sums
of $(u_{(1)},\ldots,u_{(8)})$ with those of
\begin{equation}\label{d9:comparison-vector}
	(1.24,1.20,1.15,1.12,1.07,0.94,0.88,0.308).
\end{equation}
The first four comparisons follow from \eqref{com:44}
and \eqref{d9e5.1}. Since $u_*\le1$ and the three
entries in \eqref{d9:three-medium} are at most $1.07$,
at least four of the eight entries are at most $1.07$.
Consequently,
\begin{equation}\label{d9:fifth}
	u_{(5)}\le1.07.
\end{equation}

For the first six entries, suppose first that the marked
index is among them. By \eqref{d9e6.1}, its contribution
together with the largest entry is at most
$2.12=1.24+0.88$. The remaining four entries are bounded
by $1.20,1.15,1.12,1.07$, respectively. If the marked
index is absent, at least two of the indices $1,2,3$
occur among the first six, so at least one of the first
six entries is at most $0.94$. In either case, the sum
of the first six entries does not exceed the corresponding
sum in \eqref{d9:comparison-vector}.

For the first seven entries, if the marked index is
present, remove it together with the largest entry.
At least one of the five remaining entries is at most
$0.94$, by \eqref{d9:three-medium}. If the marked index
is absent, the first seven entries contain all three
indices $1,2,3$, so their two smallest entries are at
most $0.94$ and $0.63$. This proves the seventh partial
sum comparison. The eighth follows from $A_0\le7.908$.

Applying \eqref{d9:majorization} to
\eqref{d9:comparison-vector}, we obtain
\[
\sum_{i=1}^8u_i^2\le8.452264<8.453.
\]
Therefore \eqref{com:31} implies
\[
81<7.908^2+2\cdot8.453+1.24^2<81,
\]
a contradiction. This completes the proof of
\eqref{d9:A0}.

\subsubsection{An upper bound for the second moment}
\label{d9s6.4}

We next prove that
\begin{equation}\label{d9:W2}
	W_2<12.2802,\qquad 0.64^2W_2<5.03.
\end{equation}
The main idea is to estimate $R_i^{-2}+\lambda u_i$
rather than $R_i^{-2}$ alone. Summation will then allow
us to use the lower bounds for $A_0$ in \eqref{d9:A0}.

Remove the marked index and arrange the remaining seven
indices in decreasing order of $u_i$. We may choose the
first index so that $u_i=u_{(1)}$. Indeed, if
$u_{(1)}=u_*$, then $u_{(1)}\le1$, and the first
inequality in \eqref{com:31} forces all eight entries
to equal $1$.

Choose $s,b,\lambda$ according to
\begin{equation}\label{d9:moment-parameters}
	\begin{array}{c|ccc}
		&s&b&\lambda\\ \hline
		R_1\le0.675&0.64&0.574&2.10\\
		R_1>0.675&0.675&0.630&1.83
	\end{array}
\end{equation}
In both cases, $R_i\ge s$ for every $i$, and the
corresponding entry in \eqref{com:table9} gives
$9F(s,t)<b$ for $0\le t\le0.5$.

For the second through seventh remaining indices, we use
the parameters in the following table:
\begin{equation}\label{d9:moment-table}
	\begin{array}{c|ccc}
		\text{Rank}&U&Q&Z\\ \hline
		2&1.20&0.890&1.263\\
		3&1.15&0.878&1.300\\
		4&1.12&0.870&1.322\\
		5\text{--}7,\ R_1\le0.675&1.10&0.865&1.337\\
		5\text{--}7,\ R_1>0.675&1.12&0.870&1.322
	\end{array}
\end{equation}
By \eqref{d9e5.1} and \eqref{d9:fifth}, every entry
satisfies $u_i\le U$. Moreover, $Q^{-2}<Z$ in every row.

We claim that
\begin{equation}\label{d9:individual-moment}
	R_i^{-2}+\lambda u_i\le Z+\lambda U.
\end{equation}
If $R_i\ge Q$, the assertion is immediate. Suppose that
$s\le R_i<Q$. Since $q_i\le R_i$, the monotonicity in
Step~4 of the single-point estimate gives a parameter
$0\le t\le0.5$ such that
\[
u_i\le9F(R_i,t).
\]
If $u_i=0$, we may simply take $t=0$.

By \eqref{com:endpoint} and \eqref{com:table9},
\[
\begin{aligned}
	R_i^{-2}+\lambda u_i
	&\le R_i^{-2}+9\lambda F(R_i,t)\\
	&\le\max\bigl\{
	s^{-2}+9\lambda F(s,t),
	Q^{-2}+9\lambda F(Q,t)\bigr\}\\
	&\le\max\{s^{-2}+\lambda b,Z+\lambda U\}.
\end{aligned}
\]
For the two rows of \eqref{d9:moment-parameters}, we have
\[
\begin{aligned}
	0.64^{-2}+2.10\cdot0.574
	&<1.337+2.10\cdot1.10,\\
	0.675^{-2}+1.83\cdot0.630
	&<1.322+1.83\cdot1.12.
\end{aligned}
\]
In each case, the right-hand side is the smallest value
of $Z+\lambda U$ among the applicable rows of
\eqref{d9:moment-table}. This proves
\eqref{d9:individual-moment}.

It remains to estimate the contribution of the first
remaining index and the marked index. We claim that
\begin{equation}\label{d9:joint-moment}
	R_i^{-2}+\lambda u_i+R_*^{-2}+\lambda u_*
	\le2.322+2.12\lambda.
\end{equation}
If $R_i\ge0.87$, use $R_i^{-2}<1.322$,
$R_*^{-2}\le1$ and \eqref{d9e6.1}.
If $R_i<0.87$, the endpoint comparison on $[s,0.87]$
gives
\[
R_i^{-2}+\lambda u_i\le1.322+1.12\lambda,
\]
while \eqref{com:21} gives
$R_*^{-2}+\lambda u_*\le1+\lambda$.
This proves \eqref{d9:joint-moment} in both cases.

Summing \eqref{d9:individual-moment} and
\eqref{d9:joint-moment}, we obtain
\[
W_2\le
\begin{cases}
	10.218+2.10(8.89-A_0),&R_1\le0.675,\\
	10.173+1.83(8.95-A_0),&R_1>0.675.
\end{cases}
\]
Substituting the respective lower bounds for $A_0$ in
\eqref{d9:A0} proves \eqref{d9:W2}.

\subsubsection{Radial integration along the inverse branch}
\label{d9s6.5}

We now use the upper bound for $W_2$ to obtain a lower
bound for $W_1$. Put
\[
S=0.64,\qquad V_0=5.03,\qquad w=SW_1.
\]
By \eqref{d9:R1}, $|9S/\zeta_i|<1$ for every $i$.
For $0<t<1$ and $\theta\in\R$, expansion of
$\log|p'(9Ste^{\ii\theta})|$ gives
\[
\begin{aligned}
	\log|p'(9Ste^{\ii\theta})|
	&=-\Rea\sum_{j=1}^\infty
	\frac{t^je^{\ii j\theta}}j
	\sum_{i=1}^8\left(\frac{9S}{\zeta_i}\right)^j\\
	&\ge-wt-
	\sum_{j=2}^\infty\frac{t^j}j
	\sum_{i=1}^8\left|\frac{9S}{\zeta_i}\right|^2\\
	&=-wt+S^2W_2\bigl(\log(1-t)+t\bigr).
\end{aligned}
\]
Since $\log(1-t)+t\le0$, \eqref{d9:W2} implies
\begin{equation}\label{d9:radial}
	|p'(9Ste^{\ii\theta})|
	\ge(1-t)^{V_0}e^{(V_0-w)t}.
\end{equation}

Consider the curve $f([0,1))$, whose image under $p$ is
the interval $[0,1)$. Since its limiting point $\zeta_*$
satisfies $|\zeta_*|\ge9$, the curve meets the circle
$|z|=9S$. Let $\Gamma$ denote the initial part of the
curve up to its first intersection with that circle.

The length of $p(\Gamma)$ is at most one. By
\eqref{d9:radial} and $|\dd |z||\le|\dd z|$,
\[
    1
    \ge\int_\Gamma|p'(z)|\,|\dd z|
    \ge9S\int_0^1(1-t)^{V_0}e^{(V_0-w)t}\dd t.
\]
The second inequality follows by integrating a primitive
of the radial lower bound along $\Gamma$. No monotonicity
of $|f(t)|$ is required.

Suppose that $w\le4.71$. Since $V_0-w\ge0.32$, the
inequality $e^x\ge1+x+x^2/2$ gives
\[
    \frac1{5.76}
    \ge\int_0^1(1-t)^{5.03}e^{0.32t}\dd t
    \ge\frac1{6.03}
    \left(1+\frac{0.32}{7.03}
    +\frac{0.32^2}{7.03\cdot8.03}\right)
    >\frac1{5.76},
\]
a contradiction. Therefore
\begin{equation}\label{d9:W1}
	0.64W_1=w>4.71.
\end{equation}
In particular, $W_1>0$ and hence $a\ne0$.

By \eqref{com:alpha}, \eqref{com:variance},
\eqref{d9:W2} and \eqref{d9:W1},
\begin{equation}\label{d9:moment-conclusions}
    \max_{1\le i\le8}|\alpha_i|
    \le\frac8{SW_1}<\frac8{4.71}<1.7,
    \qquad v=\frac{8W_2}{W_1^2}-1
    <\frac{8\cdot5.03}{4.71^2}-1<0.814.
\end{equation}
Since at least two critical points are distinct, we also
have $v>0$.

\subsubsection{The variance of the real parts}\label{d9s6.6}

The estimate for $v$ in \eqref{d9:moment-conclusions}
can be strengthened by retaining the angular dependence
of the quadratic term in the expansion of $\log|p'|$.
We shall prove that
\begin{equation}\label{d9e6.3}
	v\ge0.6\quad\Longrightarrow\quad
	v_x>3.36v-1.93.
\end{equation}

Suppose that $v\ge0.6$. Rotate the reciprocals
$9S/\zeta_i$ by a common unimodular constant so that
their sum is positive. By \eqref{com:alpha}, the rotated
reciprocals are $w\alpha_i/8$. Put
\[
V=S^2W_2=\frac{w^2}{8}(1+v),
\qquad h=\frac{wt}{8}.
\]
Absorbing the common rotation into $\theta$, we obtain
\begin{equation}\label{d9:angular-log}
    \log|p'(9Ste^{\ii\theta})|
    \ge -wt+V\bigl(\log(1-t)+t\bigr)
    +8h(1-\cos\theta)
    +h^2\sum_{i=1}^8
    \bigl(\Ima(e^{\ii\theta}\alpha_i)\bigr)^2.
\end{equation}
Indeed, the linear term in the logarithmic expansion is
$-wt\cos\theta$. For the quadratic term, we use
$\Rea z^2=|z|^2-2(\Ima z)^2$, and for every higher-order
term we use $|9S/\zeta_i|\le1$.

Since $\alpha_i=1+X_i+\ii Y_i$ and
$\sum_{i=1}^8X_i=\sum_{i=1}^8Y_i=0$,
\[
    \frac18\sum_{i=1}^8
    \bigl(\Ima(e^{\ii\theta}\alpha_i)\bigr)^2
    = (1+v_x)\sin^2\theta
    +(v-v_x)\cos^2\theta
    +\frac14\sin\theta\cos\theta
    \sum_{i=1}^8X_iY_i.
\]
Cauchy's inequality therefore yields
\begin{equation}\label{d9:angular-square}
    \frac18\sum_{i=1}^8
    \bigl(\Ima(e^{\ii\theta}\alpha_i)\bigr)^2
    \ge (v-v_x)+(1-v+2v_x)\sin^2\theta
    -2\sqrt{v_x(v-v_x)}\,|\sin\theta|.
\end{equation}
Using $1-\cos\theta\ge\sin^2\theta/2$ and completing
the square in $|\sin\theta|$, we deduce from
\eqref{d9:angular-square} that
\begin{equation}\label{d9:angular-correction}
    8h(1-\cos\theta)
    +h^2\sum_{i=1}^8
    \bigl(\Ima(e^{\ii\theta}\alpha_i)\bigr)^2
    \ge
    8h^2(v-v_x)
    \left(1-\frac{2v_xh}{1+2h(1-v+2v_x)}\right).
\end{equation}

The fraction in \eqref{d9:angular-correction} is
increasing in $v_x$ for fixed $v$ and $h$. Using
$v_x\le v<0.814$ and
\[
\frac w8
=\sqrt{\frac{V}{8(1+v)}}
\le\sqrt{\frac{5.03}{8\cdot1.6}}<0.627,
\]
we obtain
\begin{equation}\label{d9:angular-B}
	1-\frac{2v_xh}{1+2h(1-v+2v_x)}
	\ge B(t):=
	1-\frac{2\cdot0.814\cdot0.627t}
	{1+2\cdot1.814\cdot0.627t}.
\end{equation}
Since $8h^2=Vt^2/(1+v)$,
\eqref{d9:angular-log}--\eqref{d9:angular-B} give
\begin{equation}\label{d9:angular-bound}
    \log|p'(9Ste^{\ii\theta})|
    \ge -wt+V(\log(1-t)+t)
    +V\frac{v-v_x}{1+v}t^2B(t).
\end{equation}

For fixed $v$ and $v_x$, the right-hand side of
\eqref{d9:angular-bound} decreases as $V$ increases,
with $w=\sqrt{8V/(1+v)}$. Indeed,
\[
\log(1-t)+t\le-\frac{t^2}{2},
\qquad
\frac{v-v_x}{1+v}B(t)<\frac12.
\]
We may therefore replace $V$ by $V_0=5.03$ and $w$ by
\[
w_0=\sqrt{\frac{8V_0}{1+v}}.
\]
Integrating along the inverse branch as in
\sect{d9s6.5}, we obtain
\begin{equation}\label{d9:angular-integral}
    \frac1{5.76}\ge
    \int_0^1(1-t)^{V_0}
    \exp\left(
    (V_0-w_0)t+
    V_0\frac{v-v_x}{1+v}t^2B(t)
    \right)\dd t.
\end{equation}

Since $v\ge0.6$, we have $V_0-w_0>0$. We apply
\[
e^{a+b}\ge1+a+\frac{a^2}{2}+b,
\qquad a,b\ge0,
\]
to the integrand in \eqref{d9:angular-integral}.
The function $B(t)$ is convex. Jensen's inequality with
respect to the probability measure proportional to
$t^2(1-t)^{V_0}\dd t$ gives
\[
\frac{\int_0^1t^2(1-t)^{V_0}B(t)\dd t}
{\int_0^1t^2(1-t)^{V_0}\dd t}
\ge B\left(\frac3{V_0+4}\right)>0.8.
\]
Evaluating the remaining beta integrals and rearranging
\eqref{d9:angular-integral}, we find that
\begin{equation}\label{d9:vx-function}
    v_x>F(v):= v-\frac{1+v}{1.6V_0}
    \bigl(C-(V_0+3)(V_0-w_0)
    -(V_0-w_0)^2\bigr),
\end{equation}
where
\[
C=\left(\frac{V_0+1}{5.76}-1\right)
(V_0+2)(V_0+3).
\]

Substitution of $w_0=\sqrt{8V_0/(1+v)}$ shows that
$F(v)$ is an affine function of $v$ minus a positive
multiple of $\sqrt{1+v}$. Thus $F$ is convex. At
$v=0.7$, direct substitution gives
\[
F(0.7)>0.425,\qquad
3.35<F'(0.7)<3.38.
\]
For the derivative, one may use
\[
    F'(v)
    = 1-\frac{C-(V_0+3)(V_0-w_0)-(V_0-w_0)^2}
    {1.6V_0}
    +\frac{(V_0+3+2(V_0-w_0))w_0}{3.2V_0}.
\]
The tangent line at $v=0.7$ therefore lies above
$3.36v-1.93$ throughout $[0.6,0.814]$. Combining
convexity with \eqref{d9:vx-function} proves
\eqref{d9e6.3}.

\subsection{Symmetric functions and integration along
	two segments}\label{d9s7}

We now make the substitution \eqref{com:rescaling}.
By \eqref{d9:W1}, $a\ne0$, so the substitution is
well defined. In the new normalization,
\begin{equation}\label{d9e7.1}
	p'(z)=\prod_{i=1}^8(1-\alpha_i z),\qquad
	\sum_{i=1}^8\alpha_i=8,\qquad
	9|\alpha_i p(1/\alpha_i)|\le1.
\end{equation}
Recall that $\delta_i=\alpha_i-1=X_i+\ii Y_i$ and
$B=\max_{1\le i\le 8} X_i$. We shall repeatedly use
\begin{equation}\label{d9:elementary}
	|\delta_i|^2\le7v,\qquad
	v_x\le\min\{v,7B^2\},\qquad
	0\le B<0.7.
\end{equation}
Indeed, since $\sum_{j=1}^8\delta_j=0$,
\[
|\delta_i|^2
=\left|\sum_{\substack{1\le j\le 8\\j\ne i}}\delta_j\right|^2
\le7\sum_{\substack{1\le j\le 8\\j\ne i}}|\delta_j|^2
=7(8v-|\delta_i|^2).
\]
This gives $|\delta_i|^2\le7v$. Similarly,
$\sum_{i=1}^8X_i=0$ implies $-7B\le X_i\le B$.
Averaging $(B-X_i)(X_i+7B)\ge0$ gives $v_x\le7B^2$.
Finally, $B<0.7$ follows from
\eqref{d9:moment-conclusions}.

\subsubsection{Bounds for the elementary symmetric
	functions}\label{d9s7.1}

Let $e_j$ denote the $j$th elementary symmetric function
of $\delta_1,\ldots,\delta_8$. Applying
Lemma~\ref{crit:symmetric} with $d=8$ and
$\sigma^2=8v$, we obtain
\begin{equation}\label{d9:symmetric}
	|e_3|\le\frac2{\sqrt{56}}(8v)^{3/2},
	\qquad
	|e_4|\le\frac3{32}(8v)^2,
	\qquad
	|e_5|\le0.072(8v)^{5/2}.
\end{equation}

For the remaining elementary symmetric functions, the
arithmetic--geometric mean inequality gives
\[
    \left|\prod_{i=1}^8(1+t\delta_i)\right|^2
    \le
    \left(\frac18\sum_{i=1}^8|1+t\delta_i|^2\right)^8
    =(1+v|t|^2)^8.
\]
Integrating over $|t|=r$ and using Parseval's identity
(see~\cite[p.~211, Theorem~10.22]{Rud87}), we obtain
\begin{equation}\label{d9e7.2}
    \sum_{j=0}^8|e_j|^2r^{2j}
    \le(1+vr^2)^8,
    \qquad |e_j| \le v^{j/2}
    \sqrt{\frac{8^8}{j^j(8-j)^{8-j}}},
    \qquad 1\le j\le8.
\end{equation}
For the second inequality, minimize
$(1+vr^2)^8/r^{2j}$ at $r^2=j/((8-j)v)$ when $j<8$.
For $j=8$, let $r\to\infty$, with the convention $0^0=1$.

\subsubsection{The two integration segments}\label{d9s7.2}

For $0<b<1$, put
\[
F=9\Rea p(b).
\]
The first identity in Lemma~\ref{lem:segments} gives
\begin{equation}\label{d9e7.3}
	F=T_0+\frac{v-2v_x}{7}T_2+
	\sum_{j=3}^8
	\frac{(-1)^j\Rea e_j}{\binom8j}T_j.
\end{equation}
For a fixed $\alpha=\alpha_i$, put
\[
x=\Rea\alpha,\qquad y=|\alpha|^2,\qquad
C=|1-b\alpha|^2.
\]
Along the segment $z=b+t(1/\alpha-b)$, write
\[
Q=1-2\Rea z+(1+v)|z|^2.
\]
By \eqref{com:two-segments}, \eqref{d9e7.1} and
$(8/7)^{7/2}<1.6$,
\begin{equation}\label{d9e7.4}
	\sqrt y\,F-1
	\le14.4C\int_0^1(1-t)
	\left(Q-\frac{C(1-t)^2}{8}\right)^{7/2}\dd t.
\end{equation}
We shall use \eqref{d9e7.3} to bound the left-hand side
of \eqref{d9e7.4} from below and the quadratic mean
estimate to bound its right-hand side from above.

\subsection{Exclusion of small and large variances}
\label{d9s8}

\subsubsection{The case $0<v\le1/4$}\label{d9s8.1}

Suppose that $0<v\le1/4$ and choose
\[
b=\frac1{1+v}.
\]

\medskip
\noindent\textbf{Step 1: A lower bound for the first
	integral.}
We claim that
\begin{equation}\label{d9:small-F}
	F\ge1+\frac{0.08v-2v_x}{7}.
\end{equation}
To verify \eqref{d9:small-F}, we estimate the error
terms in \eqref{d9e7.3} after multiplication by $7/v$.

Since $1-b=v/(1+v)\le1/5$,
\[
\frac{7(1-T_0)}v+1-T_2
\le7\cdot0.2^8+\frac{613}{5^9}<0.001.
\]
For $j=3,4,5$, use \eqref{d9:symmetric} and $T_j\le1$.
For $j=6,7,8$, use the second inequality in
\eqref{d9e7.2}. The resulting upper bounds are
\begin{equation}\label{d9:small-errors}
	\begin{array}{c|cccccc}
		j&3&4&5&6&7&8\\ \hline
		\displaystyle
		\frac{7|e_j|T_j}{v\binom8j}
		&0.378&0.150&0.204&0.110&0.055&0.015
	\end{array}
\end{equation}
For the last three columns, note that
\[
T_j=(1+v)^{-9}
\sum_{\ell=0}^{8-j}\binom9\ell v^\ell.
\]
Each term in $v^{j/2-1}T_j$ is increasing on $[0,1/4]$
for $j\ge6$, since
\[
\frac j2-1+\ell\ge2>
\frac{9v}{1+v}.
\]
Thus we may evaluate the upper bounds at $v=1/4$, where
\[
T_6<0.739,\qquad T_7<0.437,\qquad T_8<0.135.
\]
The sum of the six entries in \eqref{d9:small-errors}
and the contribution from $T_0,T_2$ is less than $0.92$.
Substitution into \eqref{d9e7.3} proves
\eqref{d9:small-F}.

\medskip
\noindent\textbf{Step 2: Reduction to the two endpoints.}
Choose an index $i$ satisfying $X_i=B$, so that
$x=1+B$. Put
\[
S=1+v,\qquad d=\frac vS.
\]
By \eqref{d9:elementary},
\begin{equation}\label{d9:small-range}
	(1+B)^2\le y\le1+2B+7v.
\end{equation}
Since $b=1/S$, direct substitution gives
\begin{equation}\label{d9:small-Q}
	C=1-\frac{2x}{S}+\frac{y}{S^2},
	\qquad
	Q=d+\frac{SC}{y}t^2.
\end{equation}
Discarding the nonnegative term $C(1-t)^2/8$ in
\eqref{d9e7.4}, we obtain
\begin{equation}\label{d9:small-comparison}
	\sqrt y\,F-1
	\le14.4C\int_0^1(1-t)
	\left(d+\frac{SC}{y}t^2\right)^{7/2}\dd t.
\end{equation}

For fixed $t$, the function
\[
q\longmapsto q(d+St^2q)^{7/2}
\]
is convex on $[0,\infty)$. Hence its perspective,
\[
(C,y)\longmapsto
C\left(d+\frac{SC}{y}t^2\right)^{7/2},
\]
is convex for $C\ge0$ and $y>0$. Since $C$ is affine in
$y$ by \eqref{d9:small-Q}, the right-hand side of
\eqref{d9:small-comparison} is convex in $y$. The left-hand
side is concave because $F>0$ by \eqref{d9:small-F}.
It therefore suffices to contradict
\eqref{d9:small-comparison} at the two endpoints in
\eqref{d9:small-range}.

\medskip
\noindent\textbf{Step 3: The endpoint $y=1+2B+7v$.}
At this endpoint,
\[
C=\frac{v(7+v-2B)}{S^2},\qquad
H:=d+\frac{SC}{y}=\frac{8v}{y}.
\]
Both $C$ and $H$ are decreasing functions of $B$.
Replacing $B$ by $0$ therefore increases the right-hand
side of \eqref{d9:small-comparison} and decreases the
lower bound for its left-hand side.

For $0\le t\le1$, we have $t^2\le t$. Consequently,
\begin{align}
	&\int_0^1(1-t)\bigl(d+(H-d)t^2\bigr)^{7/2}\dd t
	\notag\\
	&\qquad\le
	\int_0^1(1-t)\bigl(d+(H-d)t\bigr)^{7/2}\dd t
	\notag\\
	&\qquad\le
	\frac{H^{7/2}}{(9/2)(11/2)(1-d/H)^2}.
	\label{d9:small-integral}
\end{align}
For the last inequality, substitute
$s=d/H+(1-d/H)t$ and extend the resulting integral
to $0\le s\le1$.

At $B=0$, we have
\[
S(1-d/H)=\frac{7+v}{8},\qquad
H=\frac{8v}{1+7v}\le\frac8{11}.
\]
By \eqref{d9:small-integral}, the right-hand side of
\eqref{d9:small-comparison}, divided by $v$, is at most
\[
\frac{4\cdot1.6\cdot64}{11(7+v)}
\left(\frac8{11}\right)^{7/2}<2.
\]
On the other hand, \eqref{d9:small-F} and $v_x\le v$
give
\[
\sqrt y\,F-1
\ge\sqrt{1+7v}\left(1-\frac{2v}{7}\right)-1
\ge2v.
\]
The last inequality follows by concavity in $v$ and
comparison at $v=0$ and $v=1/4$. Thus
\eqref{d9:small-comparison} fails at the right endpoint.

\medskip
\noindent\textbf{Step 4: The endpoint $y=(1+B)^2$.}
At this endpoint,
\[
C=\frac{(B-v)^2}{S^2},\qquad
H=d+\frac{SC}{y}=\frac{v+B^2}{(1+B)^2}.
\]

Suppose first that $B\le2v$. Then
$C\le v^2/S^2$ and $H\le v$. Hence the right-hand side
of \eqref{d9:small-comparison}, multiplied by $7/v$,
is at most
\[
\frac{50.4v^{9/2}}{(1+v)^2}<0.07.
\]
By \eqref{d9:elementary},
\[
v_x\le\min\{v,7B^2\}\le B\sqrt{7v}.
\]
Since $B\le2v\le1/2$, we have
\[
\frac{2(1+B)v_x}{7}
\le2(1+B)B\sqrt{\frac v7}\le B.
\]
It follows from \eqref{d9:small-F} that
\[
(1+B)F-1\ge\frac{0.08v}{7},
\]
contradicting \eqref{d9:small-comparison}.

Suppose next that $B>2v$. Then
\[
B\le\sqrt{7v}<1.5,\qquad
C\le B^2,\qquad H\le0.4.
\]
The right-hand side of \eqref{d9:small-comparison},
divided by $B$, is at most
\[
7.2\cdot1.5\cdot0.4^{7/2}<0.44.
\]
However, by \eqref{d9:small-F} and $v_x\le v<B/2$,
\[
\frac{(1+B)F-1}{B}
\ge1-\frac{1+B}{7}>0.64.
\]
Thus \eqref{d9:small-comparison} also fails at the
left endpoint. The convexity argument in Step~2 now
excludes the entire range $0<v\le1/4$.

\subsubsection{The case $v\ge0.7$}\label{d9s8.2}

Suppose that $v\ge0.7$. By \eqref{d9:moment-conclusions},
\eqref{d9e6.3} and \eqref{d9:elementary},
\begin{equation}\label{d9:large-range}
	\begin{gathered}
		0.7\le v<0.814,\qquad
		v_x>3.36v-1.93\ge0.422,\\
		v<0.575+0.298v_x,\qquad
		0.245<B<0.7,\qquad
		|\alpha_i|<1.7.
	\end{gathered}
\end{equation}

\medskip
\noindent\textbf{Step 1: Lower bounds for the first
	integral.}
Take $b=1/2$ and put $F=9\Rea p(1/2)$. We claim that
\begin{equation}\label{d9e8.1}
	\begin{aligned}
		F&>0.76,\\
		F&>0.85,\qquad (1+B)F>1.10
		\qquad\text{if }B\le0.4.
	\end{aligned}
\end{equation}

At $b=1/2$, the binomial sums in \eqref{d9e7.3} satisfy
\begin{equation}\label{d9:binomial}
	512(T_0,T_2,T_3,T_4,T_5,T_6,T_7,T_8)
	=(511,466,382,256,130,46,10,1).
\end{equation}
By \eqref{d9:symmetric}, the contribution of the quartic
term in \eqref{d9e7.3}, multiplied by seven, is bounded
in modulus by
\[
\frac{7T_4}{\binom84}|e_4|
\le0.3v^2.
\]
For the terms of orders five through eight, take
$r^2=2/v$ in \eqref{d9e7.2}. Then
\[
\sum_{j=0}^8\frac{2^j|e_j|^2}{v^j}\le3^8.
\]
Cauchy's inequality and \eqref{d9:binomial} give
\begin{equation}\label{d9:tail}
	\begin{aligned}
		7\sum_{j=5}^8\frac{|e_j|T_j}{\binom8j}
		&\le
		7\cdot81
		\left(\sum_{j=5}^8
		\frac{T_j^2v^j}{2^j\binom8j^2}\right)^{1/2}\\
		&\le v^{5/2}
		\sqrt{0.455^2+0.228^2v+0.123^2v^2+0.070^2v^3}.
	\end{aligned}
\end{equation}
Since $v<0.814$, the last expression is less than
$0.465v^2$.

For the cubic term, \eqref{d9:symmetric} gives
\[
\frac{7T_3}{\binom83}|e_3|
\le\frac{2T_3}{\sqrt7}v^{3/2}
<0.565v^{3/2}.
\]
Using $v_x\le v$ in \eqref{d9e7.3}, we obtain
\begin{equation}\label{d9:F-general}
	F>0.998-\frac{0.911v+0.765v^2+0.565v^{3/2}}7
	>0.76.
\end{equation}

To improve \eqref{d9:F-general} when $B\le0.4$, we estimate
the real part of $e_3$ directly. Since $X_i\le B$,
\[
\frac18\sum_{i=1}^8
(B-X_i)\left(X_i+\frac{v_x}{B}\right)^2\ge0.
\]
Expanding and using $\sum_{i=1}^8X_i=0$, we obtain
\[
\frac18\sum_{i=1}^8X_i^3
\le Bv_x-\frac{v_x^2}{B}.
\]
Moreover, $X_i\ge-7B$ by \eqref{d9:elementary}.
Newton's identities therefore yield
\begin{equation}\label{d9:real-cubic}
    \frac{3\Rea e_3}{8}
    =\frac18\sum_{i=1}^8(X_i^3-3X_iY_i^2)
    \le Bv_x-\frac{v_x^2}{B}+21B(v-v_x).
\end{equation}

By \eqref{d9:large-range}, we have $2v_x>v$. Since
\[
0<\frac14-\frac{T_3}{3}<0.00131,\qquad
0.00131\frac{v_x^2}{B}<0.004,
\]
substitution of \eqref{d9:tail} and
\eqref{d9:real-cubic} into \eqref{d9e7.3} gives
\begin{equation}\label{d9:F-refined}
    7(0.998-F)
    \le0.911(2v_x-v)+0.765v^2
    +\frac14\left(
    Bv_x-\frac{v_x^2}{B}+21B(v-v_x)
    \right)+0.004.
\end{equation}
For $0.7\le v\le0.814$, convexity and comparison at
the endpoints give
\[
0.765v^2\le1.16v-0.435.
\]
Using this inequality and $v<0.575+0.298v_x$ in
\eqref{d9:F-refined}, we obtain
\begin{align}
	7(0.998-F)
	&\le(1.897-3.435B)v_x-\frac{v_x^2}{4B}
	+3.019B-0.287\notag\\
	&\le B(1.897-3.435B)^2+3.019B-0.287.
	\label{d9:F-B}
\end{align}
The last inequality follows by completing the square
in $v_x$.

Put
\[
L(B)=B(1.897-3.435B)^2+3.019B-0.287.
\]
On $[0.245,0.4]$, direct differentiation gives
\[
0<L'(B)\le3.019.
\]
Since $L(0.4)<1.031$, \eqref{d9:F-B} implies
\[
F>0.998-\frac{1.031}{7}>0.85.
\]
Furthermore,
\[
\frac{\dd}{\dd B}
\left[(1+B)\left(0.998-\frac{L(B)}7\right)\right]
>0.85-\frac{1.4\cdot3.019}{7}>0.
\]
Evaluation at $B=0.245$ therefore gives
$(1+B)F>1.10$. This proves \eqref{d9e8.1}.

\medskip
\noindent\textbf{Step 2: An upper bound for the second
	integral.}
Choose $\alpha=\alpha_i$ with $x=\Rea\alpha=1+B$.
Then
\[
x^2\le y=|\alpha|^2\le2.89,\qquad
C=|1-\alpha/2|^2=\frac y4-B.
\]
Along the segment $z=1/2+t(1/\alpha-1/2)$,
\eqref{com:Q} gives
\begin{equation}\label{d9:segment-Q}
	Q=\frac{1+v}{4}
	+(1-v)\left(\frac12-\frac xy\right)t
	+(1+v)\frac Cy t^2.
\end{equation}
Since $x\ge1.245$, $y\le2.89$ and $0.7\le v<0.814$,
we obtain
\[
    Q
    \le\frac{1.814}{4}
    +0.3\left(\frac12-\frac{1.245}{2.89}\right)
    +1.814\frac Cy t^2
    \le0.476+1.814\frac Cy t^2.
\]
Substitution into \eqref{d9e7.4} yields
\begin{equation}\label{d9e8.2}
	\sqrt y\,F-1
	\le14.4C\int_0^1(1-t)
	\left(0.476+1.814\frac Cy t^2\right)^{7/2}
	\dd t.
\end{equation}

The left-hand side of \eqref{d9e8.2} is concave in $y$.
The right-hand side is convex in $y$, since $C=y/4-B$
is affine and
\[
q\longmapsto q(0.476+1.814qt^2)^{7/2}
\]
is convex for $q\ge0$. As in the proof of
\eqref{d9:small-comparison}, it suffices to compare the
two sides at $y=x^2$ and $y=2.89$.

For the endpoint calculations, put
\[
J(b)=\int_0^1(1-t)(0.476+bt^2)^{7/2}\dd t.
\]
We shall use
\begin{equation}\label{d9:J}
	J(0.17)<0.047,\qquad J(0.301)<0.058.
\end{equation}
Indeed, Cauchy's inequality bounds $J(b)$ by the geometric
mean of the corresponding integrals with exponents three
and four. For $j=3,4$, the binomial theorem gives
\[
\int_0^1(1-t)(0.476+bt^2)^j\dd t
=\sum_{\ell=0}^j\binom j\ell
\frac{0.476^{j-\ell}b^\ell}{(2\ell+1)(2\ell+2)}.
\]
Substituting $b=0.17$ and $b=0.301$ proves \eqref{d9:J}.

\medskip
\noindent\textbf{Step 3: Comparison at the endpoints.}
At $y=x^2$, we have
\[
C=\frac{(1-B)^2}{4}<0.143,\qquad
\frac{1.814C}{y}<0.17.
\]
If $B\le0.4$, the right-hand side of \eqref{d9e8.2}
is less than
\[
14.4\cdot0.143\cdot0.047<0.10,
\]
whereas the left-hand side exceeds $0.10$ by
\eqref{d9e8.1}. If $B\ge0.4$, then $C\le0.09$ and
\[
14.4\cdot0.09\cdot0.047
<0.064=1.4\cdot0.76-1.
\]
Thus \eqref{d9e8.2} fails at $y=x^2$ in both cases.

At $y=2.89$, we have
\[
C=0.7225-B<0.478,\qquad
\frac{1.814C}{y}<0.301.
\]
For $B\le0.4$, \eqref{d9e8.1} and \eqref{d9:J} give
\[
14.4\cdot0.478\cdot0.058
<0.445=1.7\cdot0.85-1.
\]
For $B\ge0.4$, we have $C\le0.3225$ and
\[
14.4\cdot0.3225\cdot0.058
<0.292=1.7\cdot0.76-1.
\]
Hence \eqref{d9e8.2} also fails at $y=2.89$.

By the convexity argument in Step~2, the inequality
\eqref{d9e8.2} cannot hold for any $x^2\le y\le2.89$.
This excludes $v\ge0.7$.

Together with \sect{d9s8.1} and \eqref{d9:W1}, we have
proved that
\[
a\ne0,\qquad \frac14<v<0.7.
\]
This is the first row of \eqref{intro:windows} and
completes the proof of Lemma~\ref{intro:ranges} for $n=9$.
\hfill$\square$

\subsection{Proof of Lemma~\ref{intro:comparison} for
	\texorpdfstring{$n=9$}{n=9}}\label{d9s9}

We retain the normalization \eqref{d9e7.1}. By
Lemma~\ref{intro:ranges},
\[
\frac14<v<0.7.
\]
We shall prove \eqref{intro:gap} with $b=1/2$.

Suppose, to the contrary, that \eqref{intro:gap} fails
for every index. In the normalization
\eqref{com:rescaling}, this means that
\begin{equation}\label{d9:failure}
	9|\alpha_i|
	\left(
	|p(1/2)|-
	|p(1/\alpha_i)-p(1/2)|
	\right)\le1,
	\qquad 1\le i\le8.
\end{equation}
We shall derive a contradiction by selecting an index
according to the size of $B=\max_{1\le i\le 8}X_i$.

\subsubsection{A lower bound for the first integral}
\label{d9s9.1}

Put
\[
F=9\Rea p(1/2).
\]
We shall prove the following lower bounds:
\begin{equation}\label{d9:F-table}
	\begin{array}{c|cc}
		B&F&(1+B)F-1\\ \hline
		{[0,0.05]}&>1.0105&\text{--}\\
		{[0.05,0.11]}&>0.974&>0.060\\
		{[0.11,0.30]}&>0.875&>0.072\\
		{[0.30,0.7]}&>0.808&>0.072
	\end{array}
\end{equation}

We first observe that
\begin{equation}\label{d9:small-B}
	B\le0.11\quad\Longrightarrow\quad v<0.6.
\end{equation}
Indeed, if $v\ge0.6$, then \eqref{d9e6.3} would imply
\[
v_x>3.36\cdot0.6-1.93=0.086,
\]
whereas \eqref{d9:elementary} gives
$v_x\le7\cdot0.11^2<0.086$.

Since $v<0.7$, the quartic estimate in \sect{d9s8.2}
and the tail estimate \eqref{d9:tail} give
\begin{equation}\label{d9:tail-small}
	7\sum_{j=4}^8\frac{|e_j|T_j}{\binom8j}
	<0.722v^2.
\end{equation}
In fact,
\[
0.3+\sqrt{0.7}
\sqrt{0.455^2+0.228^2\cdot0.7
	+0.123^2\cdot0.7^2+0.070^2\cdot0.7^3}
<0.722.
\]
Using the absolute bound for the cubic term in
\eqref{d9:symmetric}, we obtain
\begin{equation}\label{d9:F808}
	F>0.998-
	\frac{0.911v+0.565v^{3/2}+0.722v^2}{7}
	>0.808.
\end{equation}

For $B>0$, we can improve the estimate by using the
one-sided bound \eqref{d9:real-cubic}. Substituting
\eqref{d9:binomial}, \eqref{d9:real-cubic} and
\eqref{d9:tail-small} into \eqref{d9e7.3}, we obtain
\begin{equation}\label{d9e9.1}
    7(F-0.998)
    \ge 0.91v-0.722v^2-1.821v_x
    -0.25Bv_x
    +\frac{0.248v_x^2}{B}
    -5.23B(v-v_x).
\end{equation}
If $B=0$, then every $X_i$ vanishes because
$\sum_{i=1}^8X_i=0$. In particular, $v_x=0$ and
$\Rea e_3=0$. Thus
\begin{equation}\label{d9:Bzero}
	7(F-0.998)\ge0.91v-0.722v^2.
\end{equation}

\medskip
\noindent\textbf{Case I: $0<B\le0.21$.}
The derivative of the right-hand side of \eqref{d9e9.1}
with respect to $v_x$ is
\[
-1.821+4.98B+\frac{0.496v_x}{B}.
\]
Since $v_x\le7B^2$, the derivative is at most
\[
-1.821+8.452B<0.
\]
We may therefore substitute $v_x=7B^2$ in
\eqref{d9e9.1}, obtaining
\begin{equation}\label{d9:F-small-B}
    7(F-0.998)\ge
    0.91v-0.722v^2-5.23Bv
    -12.747B^2+47.012B^3.
\end{equation}
The same inequality holds at $B=0$ by
\eqref{d9:Bzero}.

For fixed $B$, the right-hand side of
\eqref{d9:F-small-B} is concave in $v$. By
\eqref{d9:small-B}, it suffices to compare $v=0.25,0.6$
when $B\le0.11$ and $v=0.25,0.7$ when
$0.11\le B\le0.21$.

\medskip
\noindent\textbf{Case II: $0.21\le B\le0.35$.}
Completing the square in $v_x$ in \eqref{d9e9.1}
gives
\begin{equation}\label{d9:F-medium-B}
    7(F-0.998)\ge
    0.91v-0.722v^2-5.23Bv
    -\frac{B(1.821-4.98B)^2}{0.992}.
\end{equation}
The right-hand side is again concave in $v$, so only
the endpoint values $v=0.25,0.7$ need to be considered.

For clarity, we give the polynomial comparisons for
Cases~I and~II in a single table. For each indicated
endpoint of $v$, let $P(B)$ denote the lower bound for
$F$ obtained from \eqref{d9:F-small-B} or
\eqref{d9:F-medium-B}, as appropriate. The polynomial
$P(B)$ has degree at most three, and $(1+B)P(B)-1$
has degree at most four. The last two columns give
strict lower bounds for their Bernstein coefficients,
calculated from \eqref{com:Bernstein-coeff}.
\begin{equation}\label{d9:F-verification}
	\begin{array}{c|c|cc}
		B&v&P(B)&(1+B)P(B)-1\\ \hline
		{[0,0.05]}&0.25&1.0110&0.0240\\
		&0.60&1.0127&0.0388\\ \midrule
		{[0.05,0.11]}&0.25&0.9904&0.0615\\
		&0.60&0.9764&0.0633\\ \midrule
		{[0.11,0.21]}&0.25&0.9667&0.0993\\
		&0.70&0.9105&0.0742\\ \midrule
		{[0.21,0.30]}&0.25&0.9633&0.1696\\
		&0.70&0.8769&0.1016\\ \midrule
		{[0.30,0.35]}&0.25&0.9583&0.2400\\
		&0.70&0.8551&0.1400
	\end{array}
\end{equation}
The bounds in \eqref{d9:F-verification}, together with
concavity in $v$, prove \eqref{d9:F-table} for
$0\le B\le0.35$.

\medskip
\noindent\textbf{Case III: $0.35\le B<0.7$.}
By \eqref{d9:F808},
\[
F>0.808,\qquad
(1+B)F-1>1.35\cdot0.808-1>0.072.
\]
This completes the proof of \eqref{d9:F-table}.

\subsubsection{Convexity of the upper bound for the
	second integral}\label{d9s9.2}

Fix an index $i$ and put
\[
\alpha=\alpha_i,\qquad x=\Rea\alpha,\qquad
y=|\alpha|^2,\qquad C=1-x+\frac y4.
\]
By \eqref{d9:segment-Q}, along the segment
$z=1/2+t(1/\alpha-1/2)$, we have
\begin{equation}\label{d9:Q-explicit}
    Q(x,y,v;t)
    :=\frac18\sum_{j=1}^8|1-\alpha_jz|^2
    =\frac{1+v}{4}
    +(1-v)\left(\frac12-\frac xy\right)t
    +(1+v)\frac Cy t^2.
\end{equation}

The assumed failure of \eqref{intro:gap}, expressed in
\eqref{d9:failure}, gives
\[
\sqrt y\,F-1
\le9|\alpha|\,|p(1/\alpha)-p(1/2)|.
\]
Applying \eqref{com:second-segment} and using
$(8/7)^{7/2}<1.6$, we obtain
\begin{equation}\label{d9e9.2}
	\sqrt y\,F-1
	\le14.4C\int_0^1(1-t)
	\left(Q(x,y,v;t)-\frac{C(1-t)^2}{8}\right)^{7/2}
	\dd t.
\end{equation}

We now derive a convex upper bound for the right-hand
side of \eqref{d9e9.2}. Suppose that the chosen index
satisfies
\begin{equation}\label{d9:X}
	x\ge X(y)=A-\lambda y,\qquad
	A\ge1,\quad\lambda\ge0,\quad
	0<X(y)\le\sqrt y.
\end{equation}
Put
\[
G(y)=1-X(y)+\frac y4.
\]
Then $0\le C\le G(y)$.

Let $V$ and $d$ be constants satisfying
\begin{equation}\label{d9:Vd}
	v\le V\le0.7,\qquad
	0\le d\le\frac{G(y)}8,\qquad
	\frac{V}{1+V}>\frac92d.
\end{equation}
We claim that
\begin{equation}\label{d9e9.3}
    \sqrt y\,F-1
    \le E(y):= 14.4G(y)\int_0^1(1-t)
    \times
    \bigl(Q(X(y),y,V;t)-d(1-t)^2\bigr)^{7/2}\dd t.
\end{equation}

First, $Q$ is increasing in $v$, as follows from
$Q=1-2\Rea z+(1+v)|z|^2$. For fixed $y$ and $v$,
\eqref{d9:Q-explicit} shows that $Q$ is decreasing in
$x$. Hence
\[
Q(x,y,v;t)\le Q(X(y),y,V;t).
\]
Moreover, since $X(y)^2\le y$, the value $Q(X(y),y,V;t)$
is realized by a complex number of modulus $\sqrt y$
and real part $X(y)$. Completing the square gives
\begin{equation}\label{d9:Q-lower}
	Q(X(y),y,V;t)
	\ge\min_{z\in\C}
	\bigl(1-2\Rea z+(1+V)|z|^2\bigr)
	=\frac{V}{1+V}.
\end{equation}

If $G(y)=0$, then $C=0$ and \eqref{d9e9.3} follows
immediately. Otherwise, write $C=\gamma G(y)$ with
$0\le\gamma\le1$. By \eqref{d9:Vd},
\[
\frac C8\ge\gamma d.
\]
For fixed $Q=Q(X(y),y,V;t)$,
\[
    \frac{\dd}{\dd\gamma}
    \left[\gamma
    \bigl(Q-\gamma d(1-t)^2\bigr)^{7/2}\right]
    =
    \bigl(Q-\gamma d(1-t)^2\bigr)^{5/2}
    \left(Q-\frac92\gamma d(1-t)^2\right)\ge0,
\]
where the last inequality follows from
\eqref{d9:Q-lower} and \eqref{d9:Vd}.
Replacing $\gamma$ by $1$ therefore increases the upper
bound in \eqref{d9e9.2}. This proves \eqref{d9e9.3}.

We next show that $E(y)$ is convex. For fixed $t$,
substitution of $X(y)=A-\lambda y$ into
\eqref{d9:Q-explicit} gives
\[
Q(X(y),y,V;t)-d(1-t)^2
=D(t)-\frac{H(t)}y,
\]
where $D(t)$ is independent of $y$ and
\[
H(t)=(1-V)At+(1+V)(A-1)t^2\ge0.
\]
Write $q(y)=D(t)-H(t)/y$. Since
\[
G(y)=\left(\lambda+\frac14\right)y-(A-1),
\]
we have
\[
2G'(y)q'(y)+G(y)q''(y)
=\frac{2(A-1)H(t)}{y^3}\ge0.
\]
Consequently,
\[
    \frac{\dd^2}{\dd y^2}\bigl(G(y)q(y)^{7/2}\bigr)
    = \frac72q(y)^{5/2}
    \bigl(2G'(y)q'(y)+G(y)q''(y)\bigr)
    +\frac{35}{4}G(y)q(y)^{3/2}q'(y)^2
    \ge0.
\]
Integration in $t$ proves the convexity of $E(y)$.

Since $F>0$ by \eqref{d9:F-table}, the function
$\sqrt y\,F-1$ is concave. We have therefore established
the following endpoint criterion:
\begin{equation}\label{d9:endpoint-criterion}
    \sqrt{y_0}\,F-1>E(y_0),\qquad
    \sqrt{y_1}\,F-1>E(y_1)
    \quad \Longrightarrow\quad
    \sqrt y\,F-1>E(y)
    \qquad(y_0\le y\le y_1).
\end{equation}
In particular, the two strict endpoint inequalities
contradict \eqref{d9e9.3} throughout $[y_0,y_1]$.

\subsubsection{Explicit integral comparisons}\label{d9s9.3}

For a quadratic polynomial $T(t)=a+bt+ct^2$ that is
nonnegative on $[0,1]$, put
\[
J_j=\int_0^1(1-t)T(t)^j\dd t.
\]
We shall use the following strict upper bounds:
\begin{equation}\label{d9:integral-table}
	\begin{array}{c|rrr|ccc}
		\text{Row}&a&b&c&J_3&J_4&J_{7/2}\\ \hline
		1&0.372&-0.120&0.303&0.0288&0.0114&0.0182\\
		2&0.401&-0.070&0.249&0.0377&0.0163&0.0249\\
		3&0.425&0.042&0.396&0.0715&0.0400&0.054\\
		4&0.372&0.069&0.422&0.0590&0.0320&0.045\\
		5&0.330&0.226&0.427&0.0695&0.0425&0.055\\
		6&0.322&-0.220&0.300&0.0140&0.0045&0.009\\
		7&0.347&-0.160&0.300&0.0210&0.0075&0.014\\
		8&0.305&0.253&0.412&0.0640&0.0395&0.052
	\end{array}
\end{equation}

For $j=3,4$, the multinomial theorem gives the exact
formula
\begin{equation}\label{d9:integral-formula}
	J_j=
	\sum_{\ell=0}^j\sum_{m=0}^{j-\ell}
	\frac{j!}{\ell!\,m!\,(j-\ell-m)!}
	\frac{a^{j-\ell-m}b^\ell c^m}
	{(\ell+2m+1)(\ell+2m+2)}.
\end{equation}
Thus the first two integral columns in
\eqref{d9:integral-table} follow by rational arithmetic.
For the last column, Cauchy's inequality gives
\begin{equation}\label{d9:integral-CS}
	J_{7/2}^2\le J_3J_4.
\end{equation}

For example, substituting the first row of
\eqref{d9:integral-table} into
\eqref{d9:integral-formula} gives
\[
J_3<0.0288,\qquad J_4<0.0114.
\]
Hence
\[
J_{7/2}<\sqrt{0.0288\cdot0.0114}<0.0182.
\]
The remaining rows follow from
\eqref{d9:integral-formula} and
\eqref{d9:integral-CS} in the same manner.

\subsubsection{The case $B\ge0.05$}\label{d9s9.4}

Choose an index $i$ satisfying $X_i=B$. Then
\[
x=\Rea\alpha_i=1+B,\qquad
x^2\le y\le2.89.
\]
In \eqref{d9:X} and \eqref{d9:Vd}, take
\[
X(y)=x,\qquad
G(y)=1-x+\frac y4,\qquad
d=\frac{(1-x/2)^2}{8}.
\]
Since $G$ is increasing and $G(x^2)=(1-x/2)^2$,
we have $d\le G(y)/8$. By \eqref{d9:small-B}, we may
choose
\[
V=
\begin{cases}
	0.6,&0.05\le B\le0.11,\\
	0.7,&0.11<B<0.7.
\end{cases}
\]
The remaining conditions in \eqref{d9:Vd} are immediate.

By \eqref{d9:endpoint-criterion}, it suffices to compare
the two sides of \eqref{d9e9.3} at $y=x^2$ and $y=2.89$.

\medskip
\noindent\textbf{Step 1: The endpoint $y=x^2$.}
At this endpoint, $\alpha=x$ is real and
\[
z=\frac12+t\left(\frac1x-\frac12\right).
\]
For fixed $t$ and $V$, write
\[
C=(1-x/2)^2,\qquad
Q=1-2z+(1+V)z^2,\qquad
R=Q-\frac{C(1-t)^2}{8}.
\]
We claim that $CR^{7/2}$ is decreasing in $x$ on the
range under consideration.

Indeed, direct differentiation gives
\begin{equation}\label{d9:decreasing}
    \frac{2-x}{CR^{5/2}}
    \frac{\partial}{\partial x}(CR^{7/2})
    = -2Q+\frac98C(1-t)^2
    +\frac{7t(2-x)}{x^2}
    \bigl(1-(1+V)z\bigr).
\end{equation}
The last term is a concave quadratic polynomial in $t$.
Completing the square gives
\[
\frac{7t(2-x)}{x^2}
\bigl(1-(1+V)z\bigr)
\le\frac{7(1-(1+V)/2)^2}{2(1+V)x}.
\]
Since $Q\ge V/(1+V)\ge1/3$, $C\le1/4$, $x\ge1$
and $V\ge0.5$, the right-hand side of
\eqref{d9:decreasing} is at most
\[
-\frac23+\frac9{32}
+\frac{7(1-1.5/2)^2}{3}<0.
\]
This proves the claimed monotonicity.

For $0.05\le B\le0.11$, we may therefore take
$x=1.05$ and $V=0.6$. Substitution gives
\[
C<0.226,\qquad
R\le0.372-0.120t+0.303t^2.
\]
By row~1 of \eqref{d9:integral-table},
\[
E(x^2)<14.4\cdot0.226\cdot0.0182<0.060.
\]
However, the second row of \eqref{d9:F-table} gives
$xF-1>0.060$.

For $0.11<B<0.7$, take $x=1.11$ and $V=0.7$.
Then
\[
C<0.1981,\qquad
R\le0.401-0.070t+0.249t^2.
\]
By row~2 of \eqref{d9:integral-table},
\[
E(x^2)<14.4\cdot0.1981\cdot0.0249<0.072.
\]
The third and fourth rows of \eqref{d9:F-table} give
$xF-1>0.072$. Thus in both cases,
\begin{equation}\label{d9:left-endpoint}
	xF-1>E(x^2).
\end{equation}

\medskip
\noindent\textbf{Step 2: The endpoint $y=2.89$.}
To bound the integral in \eqref{d9e9.3}, we increase
$V$ to $0.7$, decrease $x$ to $1.05$ and discard the
subtracted term $d(1-t)^2$. By \eqref{d9:Q-explicit},
\[
Q(1.05,2.89,0.7;t)
\le0.425+0.042t+0.396t^2.
\]
Row~3 of \eqref{d9:integral-table} therefore gives
\[
E(2.89)\le14.4(0.7225-B)\cdot0.054.
\]
Here we retain the actual value
$G(2.89)=0.7225-B$ in the factor outside the integral.

Using the last three rows of \eqref{d9:F-table}, we
obtain the following comparisons:
\[
\begin{array}{c|l}
	B&\text{Comparison at }y=2.89\\ \hline
	{[0.05,0.11]}
	&14.4\cdot0.6725\cdot0.054
	<1.7\cdot0.974-1\\
	{[0.11,0.30]}
	&14.4\cdot0.6125\cdot0.054
	<1.7\cdot0.875-1\\
	{[0.30,0.7]}
	&14.4\cdot0.4225\cdot0.054
	<1.7\cdot0.808-1.
\end{array}
\]
Consequently,
\begin{equation}\label{d9:right-endpoint}
	1.7F-1>E(2.89).
\end{equation}
By \eqref{d9:endpoint-criterion},
\eqref{d9:left-endpoint} and \eqref{d9:right-endpoint},
the inequality \eqref{d9e9.3} cannot hold for any
$x^2\le y\le2.89$. This excludes $B\ge0.05$.

\subsubsection{The case $0\le B<0.05$}\label{d9s9.5}

It remains to consider $B<0.05$. In this case,
\eqref{d9:small-B} and \eqref{d9:F-table} give
\begin{equation}\label{d9:last-range}
	0.25<v<0.6,\qquad F>1.0105.
\end{equation}
Choosing an index with maximal real part alone no longer
gives a sufficiently strong estimate. We instead choose
an index by averaging a linear combination of
$\Rea\alpha_i$ and $|\alpha_i|^2$.

\medskip
\noindent\textbf{Step 1: Choice of the critical point.}
For each of the three ranges of $v$, choose $A_1$ and
$V$ according to the following table:
\begin{equation}\label{d9:last-table}
	\begin{array}{c|cc|c|cc}
		v&A_1&V&r&
		\text{Row at }y=r^2&
		\text{Row at }y=2.89\\ \hline
		{[0.25,0.4]}&1.25&0.4&(1.024,1.025)&6&8\\
		{[0.4,0.5]}&1.40&0.5&(1.039,1.040)&7&8\\
		{[0.5,0.6]}&1.50&0.6&(1.049,1.050)&1&5
	\end{array}
\end{equation}
The last two columns refer to the rows of
\eqref{d9:integral-table}.

Since
\[
\frac18\sum_{i=1}^8\Rea\alpha_i=1,\qquad
\frac18\sum_{i=1}^8|\alpha_i|^2=1+v\ge A_1,
\]
we have
\[
\frac18\sum_{i=1}^8
\left(\Rea\alpha_i+\frac{|\alpha_i|^2}{8}\right)
\ge1+\frac{A_1}{8}.
\]
Thus there exists an index $i$ such that
\begin{equation}\label{d9:last-index}
	x=\Rea\alpha_i\ge
	X(y):=1+\frac{A_1-y}{8},
	\qquad y=|\alpha_i|^2.
\end{equation}
For this choice,
\[
G(y)=1-X(y)+\frac y4
=\frac{3y-A_1}{8}.
\]

Let $r$ be the positive solution of $r=X(r^2)$.
Equivalently,
\[
(r-1)(r+9)=A_1-1,
\qquad r=\sqrt{24+A_1}-4.
\]
The bounds for $r$ in \eqref{d9:last-table} follow by
squaring. Since $\sqrt y\ge x\ge X(y)$ and $X$ is
decreasing, we have
\begin{equation}\label{d9:last-y}
	r^2\le y\le2.89.
\end{equation}

We split the range in \eqref{d9:last-y} at $y=2$ and apply
\eqref{d9e9.3} separately on
$[r^2,2]$ and $[2,2.89]$. The parameters are chosen as
follows:
\begin{equation}\label{d9:last-parameters}
	\begin{array}{c|cc}
		y&\text{Upper bound for }v&d\\ \hline
		[r^2,2]&V&0.028\\
		{[2,2.89]}&\max\{V,0.5\}&0.07
	\end{array}
\end{equation}
Since $G$ is increasing,
\[
G(r^2)=(1-r/2)^2,\qquad
G(2)=\frac{6-A_1}{8}.
\]
The values in \eqref{d9:last-table} show that
\[
\frac{G(r^2)}8>0.028,\qquad
\frac{G(2)}8>0.07.
\]
Moreover,
\[
\frac{0.4}{1.4}>\frac92\cdot0.028,\qquad
\frac{0.5}{1.5}>\frac92\cdot0.07.
\]
Thus all the hypotheses in \eqref{d9:X} and
\eqref{d9:Vd} hold on the corresponding intervals.

It remains to apply \eqref{d9:endpoint-criterion} at
$y=r^2$, $y=2$ and $y=2.89$.

\medskip
\noindent\textbf{Step 2: The endpoint $y=r^2$.}
At the left endpoint, $X(r^2)=r$ and
\[
G(r^2)=(1-r/2)^2.
\]
For the three rows of \eqref{d9:last-table}, respectively,
\[
G(r^2)<0.239,\qquad
G(r^2)<0.231,\qquad
G(r^2)<0.2262.
\]
Substituting $X(r^2)=r$ into \eqref{d9:Q-explicit}
and taking $d=0.028$, we obtain the following
coefficientwise upper bounds for the quadratic polynomial
inside the integral in \eqref{d9e9.3}:
\[
\begin{array}{c|l}
	A_1&Q(r,r^2,V;t)-0.028(1-t)^2\\ \hline
	1.25&\le0.322-0.220t+0.300t^2\\
	1.40&\le0.347-0.160t+0.300t^2\\
	1.50&\le0.372-0.120t+0.303t^2.
\end{array}
\]
Rows~6, 7 and~1 of \eqref{d9:integral-table} therefore
give, respectively,
\[
\begin{aligned}
	14.4\cdot0.239\cdot0.009
	&<1.024\cdot1.0105-1,\\
	14.4\cdot0.231\cdot0.014
	&<1.039\cdot1.0105-1,\\
	14.4\cdot0.2262\cdot0.0182
	&<1.049\cdot1.0105-1.
\end{aligned}
\]
Using \eqref{d9:last-range} and the lower bounds for
$r$ in \eqref{d9:last-table}, we conclude that
\begin{equation}\label{d9:last-left}
	E(r^2)<rF-1.
\end{equation}

\medskip
\noindent\textbf{Step 3: The common endpoint $y=2$.}
To obtain an upper bound valid for both intervals in
\eqref{d9:last-parameters}, we use the larger variance
bound $V'=\max\{V,0.5\}$ and the smaller subtraction
parameter $d=0.028$.

For $V'=0.5$, substitution into \eqref{d9:Q-explicit}
gives
\[
Q(X(2),2,V';t)-0.028(1-t)^2
\le0.347+0.080t+0.418t^2.
\]
For $0\le t\le1$, we have
\[
0.347+0.080t+0.418t^2
\le0.372+0.069t+0.422t^2.
\]
For $V'=0.6$, direct substitution gives the same upper
bound $0.372+0.069t+0.422t^2$.

Since $G(2)\le0.59375$, row~4 of
\eqref{d9:integral-table} yields
\[
E(2)\le14.4\cdot0.59375\cdot0.045
<1.41\cdot1.0105-1.
\]
By \eqref{d9:last-range}, we obtain
\begin{equation}\label{d9:last-middle}
	E(2)<\sqrt2\,F-1.
\end{equation}
The inequality holds for both choices of parameters in
\eqref{d9:last-parameters}.

\medskip
\noindent\textbf{Step 4: The endpoint $y=2.89$.}
For the first two rows of \eqref{d9:last-table}, we
have
\[
X(2.89)\ge0.795,\qquad
G(2.89)\le0.9275.
\]
Taking $V'=0.5$ and $d=0.07$ gives
\[
Q(X(2.89),2.89,V';t)-0.07(1-t)^2
\le0.305+0.253t+0.412t^2.
\]
By row~8 of \eqref{d9:integral-table},
\[
E(2.89)
\le14.4\cdot0.9275\cdot0.052
<1.7\cdot1.0105-1.
\]

For the last row of \eqref{d9:last-table},
\[
X(2.89)=0.82625,\qquad
G(2.89)=0.89625.
\]
Taking $V'=0.6$ and $d=0.07$ gives
\[
Q(X(2.89),2.89,V';t)-0.07(1-t)^2
\le0.330+0.226t+0.427t^2.
\]
By row~5 of \eqref{d9:integral-table},
\[
E(2.89)
\le14.4\cdot0.89625\cdot0.055
<1.7\cdot1.0105-1.
\]
Hence, in all three ranges of $v$,
\begin{equation}\label{d9:last-right}
	E(2.89)<1.7F-1.
\end{equation}

Applying \eqref{d9:endpoint-criterion} to $[r^2,2]$
with \eqref{d9:last-left} and \eqref{d9:last-middle},
and to $[2,2.89]$ with \eqref{d9:last-middle} and
\eqref{d9:last-right}, we obtain
\[
E(y)<\sqrt y\,F-1,\qquad r^2\le y\le2.89.
\]
This contradicts \eqref{d9e9.3} for the index chosen
in \eqref{d9:last-index}.

We have now excluded both $B\ge0.05$ and $0\le B<0.05$.
Consequently, the assumption \eqref{d9:failure} is false.
There exists an index $i$ such that
\[
|p(1/2)|>
\frac1{9|\alpha_i|}
+|p(1/\alpha_i)-p(1/2)|.
\]
Undoing the substitution \eqref{com:rescaling}, we obtain
\[
\left|\int_0^{1/(2a)}p'(z)\dd z\right|
>
\frac{|\zeta_i|}{9}
+\left|\int_{1/(2a)}^{\zeta_i}p'(z)\dd z\right|.
\]
This is \eqref{intro:gap} with $n=9$ and $b=1/2$,
and completes the proof of Lemma~\ref{intro:comparison}
for $n=9$.
\hfill$\square$

\section{\texorpdfstring{$n=10$}{n=10}. Bounds on the reciprocals}\label{deg10.1}
\noindent\textit{Proof of Lemma~\ref{intro:ranges} for $n=10$.}
Assume \eqref{bad} for $n=10$ and suppose that at least two critical
points are distinct. We use the normalization of \sect{sec:notation}.
Our first aim is to show that $a\ne0$. To do so, we bound $W_2$
from above by comparing the ordered Poisson kernels, then bound $W_1$
from below by integrating along $f([0,1))$. Once $W_1>0$, we can
rescale $p$ so that the nine reciprocals have mean one.

\subsection{Comparison of two critical radii}\label{d10s1}
Only the inequality $10|p(\zeta_1)|\le|\zeta_1|$ is needed to prove
\begin{equation}\label{d10e1.1}
	|\zeta_1|>0.75|\zeta_2|,\qquad |\zeta_1|>0.71|\zeta_3| .
\end{equation}
We give the reduction for both $n=10$ and $n=11$. The two radii
in the argument are
\begin{equation}\label{rad:choices}
	\begin{array}{c|cc}
		n&r_2&r_3\\ \hline
		10&0.75&0.71\\
		11&0.70&0.655
	\end{array}
\end{equation}
By \eqref{secants} and $\omega_1=1$,
\begin{equation}\label{rad:polar}
	\frac{np(\zeta_1)}{\zeta_1}
	=n\int_0^1(1-t)\prod_{j=2}^{n-1}(1-t\omega_j)\dd t .
\end{equation}
We will show that the modulus in \eqref{rad:polar} exceeds one
if $|\omega_2|\le r_2$ or $|\omega_3|\le r_3$.

\subsubsection{The second radius}\label{d10s1.1}
Suppose $|\omega_2|\le r_2$. The integral in \eqref{rad:polar}
is symmetric and affine in each of $\omega_2,\ldots,\omega_{n-1}$.
By Lemma~\ref{walsh}, its value, including the factor $n$, equals
$h(z)$ at some $|z|\le r_2$, where
\begin{equation}\label{rad:h}
	h(z)=n\int_0^1(1-t)(1-zt)^{n-2}\dd t
	=\frac{nz-1+(1-z)^n}{(n-1)z^2},\qquad h(0)=\frac n2 .
\end{equation}
We first show that $h$ has no zero in the closed disk. If $h(z)=0$,
then $z\ne0$ and $V=1-z$ satisfies
\begin{equation}\label{rad:zero}
	V^n=nV-(n-1),\qquad \sum_{j=0}^{n-1}V^j=n .
\end{equation}
The sum in \eqref{rad:zero} forces $|V|>1$, since equality in the
triangle inequality for $|V|\le1$ would require $V=1$. Also
$\Rea V>0$, and $V$ cannot be real since $V>1$ would make the
sum greater than $n$. After conjugation we may take
$\theta=\arg V\in(0,\pi/2)$. If $(n-1)\theta\le\pi$, the sum
in \eqref{rad:zero} has positive imaginary part. Hence $n\theta>\pi$.
Since $\arg(nV-(n-1))\in(\theta,\pi)$, the first identity in
\eqref{rad:zero} gives $n\theta\ge2\pi+\arg(nV-(n-1))$.
In particular $\theta>2\pi/(n-1)$.

For $n=10$ we have $\cos\theta<0.767$, and for $n=11$ we have
$\cos\theta<0.810$. Solving $|1-V|\le r_2$ for $|V|$ gives
\begin{equation}\label{rad:upper}
	|V|\le\cos\theta+\sqrt{r_2^2-\sin^2\theta}
	<\begin{cases}1.16& (n=10),\\1.193& (n=11).\end{cases}
\end{equation}
On the other hand, \eqref{rad:zero} gives
\begin{equation}\label{rad:lower}
	|V|^{2n}=(1+n(|V|-1))^2+2n(n-1)|V|(1-\cos\theta).
\end{equation}
First use $|V|>1$ in the right side of \eqref{rad:lower} to get
$|V|^n>6$. Thus $|V|>1.1$. Substituting $1.1$ in the right side
of \eqref{rad:lower} now gives $|V|^n>7$ in both cases, contrary
to \eqref{rad:upper}.

It remains to bound $|h|$ on the circle. We describe the arithmetic
also for use with the third radius. For a real polynomial
$P(z)=\sum_{j=0}^d c_jz^j$ and $|u|=1$, put $X=2-u-\bar u$.
Then $0\le X\le4$ and
\begin{equation}\label{rad:modulus}
	|P(ru)|^2=\sum_{j=0}^d c_j^2r^{2j}
	+\sum_{0\le j<k\le d}c_jc_kr^{j+k}C_{k-j}(X),
	\quad C_0=2,\quad C_1=2-X,\quad
	C_{j+1}=(2-X)C_j-C_{j-1}.
\end{equation}
Indeed, $C_j=u^j+\bar u^j$. On $[a,b]$ the Bernstein coefficients
of a polynomial $P$ of degree at most $d$ are
\begin{equation}\label{rad:bernstein}
	b_j=\sum_{\ell=0}^j\frac{\binom j\ell}{\binom d\ell}
	\frac{P^{(\ell)}(a)}{\ell!}(b-a)^\ell,\qquad 0\le j\le d .
\end{equation}
Their minimum is a lower bound for $P$ because the Bernstein basis
is nonnegative and sums to one. For $n=10$ we apply
\eqref{rad:modulus} and \eqref{rad:bernstein} with $d=8$.
The columns correspond, in order, to the six intervals with
successive endpoints
\begin{equation}\label{rad:mesh}
	0,\quad 1,\quad 1.3,\quad 1.5,\quad 1.7,\quad 2,\quad 4 .
\end{equation}
For $|h(0.75u)|^2-1$ the minimum coefficients are greater than
\[
0.648,\quad 0.482,\quad 0.257,\quad 0.214,\quad 0.341,\quad 3.075,
\]
respectively. The maximum modulus principle applied to $1/h$ gives
$|h(z)|>1$ throughout $|z|\le0.75$. This contradicts \eqref{bad}
and proves the first inequality in \eqref{d10e1.1}.

\subsubsection{The third radius}\label{d10s1.2}
Suppose $|\omega_3|\le r_3$. Keep $s=\omega_2$ fixed and apply
Lemma~\ref{walsh} to $\omega_3,\ldots,\omega_{n-1}$ in
\eqref{rad:polar}. The resulting expression has the form
\begin{equation}\label{rad:third}
	n\int_0^1(1-t)(1-st)(1-zt)^{n-3}\dd t
	=h(z)+(s-z)\frac{h'(z)}{n-2}=P(z)+sQ(z),
\end{equation}
where $|s|\le1$, $|z|\le r_3$, $Q=h'/(n-2)$ and $P=h-zQ$.
On $|z|=r_3$ it suffices to prove
\begin{equation}\label{d10e1.2}
	|P(z)|^2-2|Q(z)|^2-2>0 .
\end{equation}
Indeed, $2|Q|^2+2\ge(1+|Q|)^2$, so $|P+sQ|>1$ on the circle
for every $|s|\le1$. For $0\le\lambda\le1$ the polynomial
$P(z)+((1-\lambda)z+\lambda s)Q(z)$ has no boundary zero.
Its number of interior zeros is constant, since the integral
of its logarithmic derivative around the circle, divided by
$2\pi\ii$, is continuous in $\lambda$ and integer-valued.
At $\lambda=0$ the polynomial is $h$, which has no zero for
$|z|\le r_2$. Since $r_3<r_2$, the maximum modulus principle
applied to $1/(P+sQ)$ gives $|P+sQ|>1$ for $|z|\le r_3$.

For $n=10$ use $z=0.71u$ in \eqref{d10e1.2}. Both $P$ and $Q$
have degree at most seven. Formulas \eqref{rad:modulus} and
\eqref{rad:bernstein} with $d=7$ give the respective lower bounds
\[
0.127,\quad 0.418,\quad 0.391,\quad 0.392,\quad 0.484,\quad 1.363
\]
on the six intervals of \eqref{rad:mesh}. Thus \eqref{rad:third}
contradicts \eqref{bad}, proving the second inequality in
\eqref{d10e1.1}.

\subsection{The five largest Poisson kernels}\label{d10s5}
We first bound the five largest entries individually. Pairing
the largest entry with the marked one will then give a lower
bound on the sum. More precisely, we claim
\begin{equation}\label{d10e5.1}
	\begin{split}
		u_{(1)}<1.29,\quad u_{(2)}<1.25,\quad u_{(3)}<1.20,\quad
		u_{(4)}<1.16,\quad u_{(5)}<1.13,\\
		u_*+u_{(1)}\le 2.16,\qquad A_0>8.834 .
	\end{split}
\end{equation}

\subsubsection{Zeros of the derivative}\label{d10s5.1}
The bound for $u_{(1)}$ is \eqref{com:44}. Fix a row of
Table~\ref{ten:kernels} and suppose that $u_j\ge U$ for all
$j$ in a set $I$ of $k$ indices. We count repeated critical
points with their multiplicities.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			k & U & Q_0 & Q_1 & a & D_1 & \kappa_0 & \kappa_1 \\\midrule
			2 & 1.25 & 0.851 & 0.895 & 8 & 0.352 & 0.454 & 0.507 \\
			3 & 1.20 & 0.840 & 0.913 & 8.5 & 0.620 & 0.420 & 0.504 \\
			4 & 1.16 & 0.830 & 0.929 & 8.45 & 0.836 & 0.393 & 0.503 \\
			5 & 1.13 & 0.821 & 0.941 & 8.33 & 0.999 & 0.373 & 0.502 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for excluding $u_{(k)}\ge U$ when $n=10$.}
	\label{ten:kernels}
\end{table}

Summing $\sum_{j\in I\setminus\{i\}}T_{ij}$ over $i\in I$
counts each pair twice. By \eqref{com:22} we can therefore choose
$i\in I$ such that
\begin{equation}\label{ten:index}
	\sum_{j\in I\setminus\{i\}} T_{ij}\le 2k d_i,\qquad
	d_i=-\log(u_iQ^2),\qquad Q=q_i .
\end{equation}
By \eqref{com:21} and the single-point test \eqref{com:43},
$0.84<Q\le U^{-1/2}<Q_1$. For $k=2,3$ the lower bounds improve
to $0.871,0.850$, respectively. Set $x=x_i=u_i/10$ and use
the map $\varphi_i$ with $\varphi_i(0)=\zeta_i$ and $\varphi_i(1)=0$.
In the notation of \eqref{com:41}, $Y(z)=z^2G(z)$.
If $\zeta_j=\zeta_i$ for some $j\in I\setminus\{i\}$, the zero
of $Y'$ at zero has multiplicity at least two, so $G(0)=0$.
Otherwise, the other $k-1$ selected zeros of $Y'$ have moduli
$\rho(\beta_i,\beta_j)$. Put $s_0=\exp(-1/(k+1))$. The Taylor
coefficients of $Y$ have squared moduli summing to at most one
because $|Y|\le1$. Since $j s_0^{j-1}\le(k+1)s_0^k$ for every
$j\ge1$, the root mean square of $Y'$ on $|z|=s_0$ is at most
$(k+1)s_0^k$. For $G(0)\ne0$, Jensen's formula for $Y'(z)/z$
(see~\cite[p.~307, Theorem~15.18]{Rud87}) gives
\begin{equation}\label{ten:jensen}
	2|G(0)|\le(k+1)\prod_{\substack{j\in I\\j\ne i}}\rho(\beta_i,\beta_j).
\end{equation}
In \eqref{ten:jensen} an omitted interior zero removes a factor
less than one, and a selected zero outside the circle contributes
a factor $\rho(\beta_i,\beta_j)/s_0\ge1$. The inequality also
holds when $G(0)=0$. Since $\log(1-e^{-t})$ is increasing and
concave, \eqref{ten:index} gives
\begin{equation}\label{ten:G}
	|G(0)|\le\frac{k+1}{2}(1-J)^{(k-1)/2},\qquad
	J=(Q\sqrt U)^{4k/(k-1)} .
\end{equation}
Put $L=a(Q-Q_0)$. We claim
\begin{equation}\label{d10e5.2}
	\frac{1-|G(0)|}{1+|G(0)|}\ge L.
\end{equation}
To prove \eqref{d10e5.2}, note that $0<L<1$. Put $y=UQ^2$.
For $0<y\le1$ we have
\[
J=y^{2k/(k-1)}
\ge y^4\left(1+\frac{2k-4}{k-1}(1-y)\right),
\]
by $-\log y\ge1-y$ and $e^t\ge1+t$. Hence by \eqref{ten:G}
it suffices to prove
\begin{equation}\label{ten:Gtest}
	4(1-L)^2-(k+1)^2(1+L)^2
	\left[1-y^4\left(1+\frac{2k-4}{k-1}(1-y)\right)\right]^{k-1}>0.
\end{equation}
Substitute $L=a(Q-Q_0)$ and $y=UQ^2$ in \eqref{ten:Gtest}.
For each interval in $Q$, we use \eqref{rad:bernstein}
with the value of $d$ in the third column. The last column
gives a strict lower bound for the smallest Bernstein coefficient.
\[
\begin{array}{c|c|c|c}
	k&Q&d&\min_{0\le j\le d} b_j\\ \hline
	2 &[0.871,0.895]&10&>0.505\\
	3 &[0.850,0.913]&22&>0.527\\
	4 &[0.840,0.929]&32&>0.106\\
	5 &[0.840,0.941]&42&>0.0000006
\end{array}
\]
The polynomial is positive on the whole interval in each row.
This proves \eqref{d10e5.2}.

\subsubsection{Crossing the unit circle}\label{d10s5.2}
Put $u=\Rea(2/p(\zeta_i)-1),\ s=(2-Q)/Q$, so $2x<u\le s$. Let $r$ denote the
crossing parameter and
$l=(1-r)/(1+r),\ y=r^2,\ c=1-y,\ e_0=Q^{-2}-1,\ b=e_0c^2/y,\ e=e_0c(1+y)/y$.
Combining \eqref{com:41}, \eqref{com:42} and~\eqref{d10e5.2} gives
\begin{equation}\label{d10e5.3}
	g(u):=\frac{(2-y)u-e}{u^2+cu+b}
	\ge\frac{x}{u-2x}(1/l-l)+Ll.
\end{equation}
We next show that increasing $u$ to $s$ preserves
\eqref{d10e5.3}. The derivative of the difference between the
two sides is $g'(u)+4rx/((1-r^2)(u-2x)^2)$. Since $x\ge0.113$,
it suffices to check
\begin{equation}\label{ten:derivative}
	-(u-2x)^2g'(u)
	=\left(\frac{u-2x}{u+c+b/u}\right)^2
	\left(2-y-\frac{(2-y)b+(2u+c)e}{u^2}\right)
	\le 0.113\frac{4r}{1-r^2}.
\end{equation}
When the product in \eqref{ten:derivative} is positive, both factors increase
with $u$. If $r\ge0.7$ use $s<1.382,\ 2x\ge0.226$ and multiply by $1-y$. It
suffices to have
\[
\frac{1.156^2(1-y)(2-y)}{(1.382+1-y)^2}<0.452r .
\]
The left side decreases and $r=0.7$ suffices.
If $r\le0.7$ substitute $u=s,\ 2x=0.226$ and cancel. With $w=1-Q$ the expression
on the left of \eqref{ten:derivative} is bounded above by
\begin{equation}\label{ten:w}
	\frac{(0.774+1.226w)^2}{1-w}
	\frac{y\big[(1+5w-2w^2)y-5w+w^2\big]}
	{(y+w)^2(2-w-(1-2w)y)} .
\end{equation}
The expression in \eqref{ten:w}, when positive, decreases on $0.059\le
w\le0.16$. Indeed the bracket is at most $0.49$ with derivative at most $-2.54$,
and the sum of logarithmic derivatives of the other factors is at most
$2\cdot1.226/0.774+1/0.84+1/1.5<2.54/0.49$.
Substitution at $w=0.059$ gives a bound at most
\begin{equation}\label{ten:y}
	0.762\left(\frac y{y+0.059}\right)^2
	\frac{[1.289-0.291/y]_+}{1.941-0.882y}.
\end{equation}
The positive part in \eqref{ten:y} vanishes for $r\le0.47$.
For $0.47<r\le0.5$, the right side of \eqref{ten:y} is below
$0.05$, while $0.452r/(1-y)>0.27$. For $0.5\le r\le0.7$,
the corresponding bounds are $0.285$ and $0.301$. This proves
\eqref{ten:derivative}. We may now set $u=s$ in \eqref{d10e5.3}
and decrease $x$ to $U/10$, since $x/(s-2x)$ increases with $x$.

\subsubsection{Two endpoint comparisons}\label{d10s5.3}
Write $f=10-2U,\ j=10+2U,\ L_0=a(1-Q_0)$. Clearing denominators, \eqref{d10e5.3}
requires
\begin{equation}\label{ten:N}
	N(w)=4U(1-w)r(y+w)+(L_0-aw)(f+jw)(1-r)^2(y+w)
	-(f+jw)(1-y)(y-w)\le0 .
\end{equation}
The cubic coefficient in \eqref{ten:N} is nonpositive and the quadratic
coefficient is $j(1-r^2)-4Ur-(af-jL_0+ajr^2)(1-r)^2$. In each row $af-jL_0>44$
so the quadratic coefficient divided by $1-r$ is below
$30-56(1-r)-4.52/(1-r)<0$. Hence $N$ is concave.
At the endpoints $Q=Q_0,Q_1$ in Table~\ref{ten:kernels}, use respectively
$D=0,D_1$ and $\kappa=\kappa_0,\kappa_1$ as lower bounds for $L$ and
$4UQ/(f+jw)$ at the two endpoints. A lower bound for $N/(f+jw)$ is
\begin{equation}\label{ten:S}
	S(r)=(1+D)(r^4+w)+(\kappa-2D)r(r^2+w)-(1-D)(1+w)r^2 .
\end{equation}
At $Q=Q_0$ all four rows give $S(0.60)>0.0029,\ |S'(0.60)|<0.086$ with
$S''>1.75$ for $r\ge0.5$, so the Taylor lower bound is positive. On $[0,0.5]$
the derivative $S'$ is convex with $S'(0.5)<0$. Thus $S$ can have no interior
minimum on $[0,0.5]$.
Both $S(0)$ and $S(0.5)$ are positive.
At $Q=Q_1$ the first three rows give $S(0.58)>0.002,\ |S'(0.58)|<0.04$ and the
last gives $S(0.59)>0.0004,\ |S'(0.59)|<0.012$. In each row $S''>1.5$ for
$r\ge0.5$, again giving a positive Taylor lower bound. Also $S'<0$ on $[0,0.5]$
since after removing from $S'$ its constant term $(\kappa-2D)w<0$, division of
the remainder by $r$ gives a convex quadratic negative at zero and $0.5$. By
\eqref{ten:S}, $N$ is positive at both endpoints of
$[1-Q_1,1-Q_0]$. Concavity contradicts \eqref{ten:N}.
Together with \eqref{com:44} this proves the five individual
bounds in \eqref{d10e5.1}.

\subsection{The marked point and the smallest critical radius}\label{d10s6}

\subsubsection{The marked point and the sum}\label{d10s6.2}
Suppose $u_{(1)}+u_*>2.16$ and take $i$ with $u_i=u_{(1)}$.
Since $u_*\le1$ and $u_i<1.29$, we have $u_i>1.16$ and
$u_*>0.87$. By \eqref{com:21} and the single-point bound
at $Q=0.85$, we have $0.85<Q=q_i<0.929$. It follows that
\begin{equation}\label{ten:logs}
	d_i=-\log(u_iQ^2)<0.178,\qquad d_*=-\log u_*<0.14.
\end{equation}
For \eqref{ten:logs} use $e^t>1+t+t^2/2+t^3/6$ at
$t=0.178,0.14$. The map $p\circ\varphi-1$ vanishes at $\beta_*$
and has modulus at least $1-Q$ at $\beta_i$. Thus
\eqref{crit:dist} and \eqref{com:22} give
\begin{equation}\label{ten:distance}
	2(1-Q)\le T_{i*}^{3/2}\le(\sqrt{d_i}+\sqrt{d_*})^3.
\end{equation}
Using $1-e^{-t}\ge t-t^2/2$ with \eqref{ten:logs}, followed by
Cauchy's inequality and \eqref{ten:distance}, we obtain
\begin{equation}\label{ten:loss}
	1+Q^{-2}-u_i-u_*\ge0.911Q^{-2}d_i+0.93d_*
	\ge\frac{(2(1-Q))^{2/3}}{Q^2/0.911+1/0.93}.
\end{equation}
The denominator in \eqref{ten:loss} is less than $1.91$ for
$0.85\le Q\le0.87$ and less than $2.03$ for $0.87\le Q\le0.929$.
For each choice of the upper bound $D$, the function
$1+Q^{-2}-(2(1-Q))^{2/3}/D$ decreases on the corresponding
interval, since its derivative is
$-2Q^{-3}+4/(3D(2(1-Q))^{1/3})<0$. Substituting $0.85$ and
$0.87$ at the respective left endpoints gives $u_i+u_*<2.16$
in both cases, a contradiction.

We now use the second inequality in \eqref{com:31}, which applies
because $u_{(1)}<1.29$. If $A_0\le8.834$, the first five bounds
in \eqref{d10e5.1} imply that every partial sum of the decreasing
rearrangement of the $u_i$ is at most the corresponding partial
sum of
\[
(1.29,1.25,1.20,1.16,1.13,1.13,1.13,0.544,0)
\]
Partial summation shows that the sum of squares is bounded by the
sum of squares of the displayed vector. Indeed, if $a_j,b_j$ are
two decreasing nonnegative lists, then
\begin{equation}\label{ten:partial}
	\sum_{j=1}^k a_j\le\sum_{j=1}^k b_j\quad(1\le k\le d)
	\quad\Longrightarrow\quad
	\sum_{j=1}^d a_j^2\le\sum_{j=1}^d b_j^2 .
\end{equation}
To see this, sum $(b_j-a_j)(b_j+a_j)$ by parts, using the
monotonicity of $b_j+a_j$. By \eqref{com:31} and \eqref{ten:partial},
\[
100\le A_0^2+2\sum_{i=1}^9 u_i^2+u_{(1)}^2
\le 8.834^2+2(9.8429+0.544^2)+1.29^2<100 ,
\]
a contradiction. This completes~\eqref{d10e5.1}.

\subsubsection{The smallest radius}\label{d10s6.3}
We prove
\begin{equation}\label{d10e6.3}
	R_1>0.52.
\end{equation}
Indeed if $R_1\le0.52$ then~\eqref{d10e1.1} gives $q_1\le0.52,\ q_2<0.69334,\ q_3<0.7324$. For the single-point comparisons
\[
(Q,U,t_0)=(0.52,0.459,0.169),\quad(0.69334,0.734,0.260),
\quad(0.7324,0.816,0.287)
\]
each row has $M(t_0)>0.00006,\ |M'(t_0)|<0.006$. Since $M''\ge1$, Taylor's
inequality gives $M(t)\ge M(t_0)-M'(t_0)^2/2>0$. By \eqref{com:43},
$u_1<0.459,\ u_2<0.734,\ u_3<0.816$.
The marked index and a maximizing index are distinct and outside the first
three. Indeed, $q_*=1$ and \eqref{com:31} gives $A_0+u_{(1)}\ge10$ and if
$u_{(1)}\le1$ we would have all $u_i=1$, which is impossible. By~\eqref{d10e5.1}
the marked and largest entries sum to at most $2.16$ and their squares to at
most $1.29^2+0.87^2$. Bound the other four entries successively by
$1.25,1.20,1.16,1.13$. Hence
\[
A_0\le8.909,\qquad
\sum_{i=1}^9 u_i^2\le8.046+0.459^2+0.734^2+0.816^2<9.462.
\]
But $8.909^2+2\cdot9.462+1.29^2<100$ contradicts \eqref{com:31},
proving~\eqref{d10e6.3}.

\subsection{Moments of the reciprocals}\label{d10s7}
We use the notation of \sect{sec:segments}. We shall prove that
$W_1>0$ and that
\begin{equation}\label{d10e7.1}
	W_2<16.14,\quad 0.52W_1>4.167,\quad \max_{1\le i\le 9}|\alpha_i|<2.16,\quad
	v<1.263,\qquad v_x>3.38v-3.05 .
\end{equation}
To bound $W_2$ we express the single-point estimate by a decreasing convex
function and compare prefix sums after truncation, using all the available order
bounds.

\subsubsection{A decreasing convex function}\label{d10s7.1}
The polynomial test for \eqref{com:43} with $n=10$ is
\begin{equation}\label{ten:M}
	M(t)=\frac{UQ}{10}(2-3t)-Qt+2t^2-
	\left(1-\frac{UQ}{10(2-Q)}\right)t^3>0
	\qquad(0\le t\le0.5).
\end{equation}
Since $M''\ge1$, it suffices that $M(t_0)>M'(t_0)^2/2$.
Each row of Table~\ref{ten:singles} gives $q_i\le Q\Rightarrow u_i<U$. At the
points listed $M(t_0)>0.00015,\ |M'(t_0)|<0.015$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccc}\toprule
			Q & U & t_0 \\\midrule
			0.550 & 0.500 & 0.181 \\
			0.595 & 0.571 & 0.204 \\
			0.734 & 0.840 & 0.290 \\
			0.775 & 0.930 & 0.316 \\
			0.860 & 1.20 & 0.405 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Single-point tests for $n=10$ in \eqref{ten:M}.}
	\label{ten:singles}
\end{table}

For fixed $0\le t\le0.5$ the function $F(z^{-1/2},t)$ is convex on the interval
corresponding to $0.45\le z^{-1/2}\le0.8981$ since its derivative is
$-Q^3\partial_Q F(Q,t)/2,\ Q=z^{-1/2}$. Use two lists of nodes with coordinates
$(U,Q)$.
For $R_1<0.55$ take $(0.459,0.52),(0.571,0.595),(0.930,0.775)$.
For $R_1\ge0.55$ take $(0.500,0.55),(0.934,0.775)$.
Append to both lists the four nodes
\[
(1.13,0.84),\qquad(1.16,0.85),\qquad
(1.20,0.86),\qquad(1.25,0.871).
\]
Let $G$ be the piecewise linear interpolant through the corresponding
$(U,Q^{-2})$. Comparison of successive slopes shows that it is decreasing and
convex. For example, the last three absolute slopes lie respectively in
$(1.10,1.11),(0.79,0.81),(0.67,0.69)$. Write $b$ for the first abscissa. Then
\[
b\le w_i\le1.25,\qquad w_i\le\max(b,u_i),
\]
implies
\begin{equation}\label{d10e7.2}
	R_i^{-2}\le G(w_i).
\end{equation}

Indeed $R_i$ is at least the first value of $Q$ by $R_1>0.52$ and the division
into two cases. If $R_i\ge0.871$ or $w_i=b$ the result is immediate. Otherwise
locate $R_i$ between consecutive nodes. Put $z=R_i^{-2}$. By $q_i\le R_i$ and
the single-point crossing estimate there is some $0<t\le0.5$ with
\[
w_i\le u_i\le 10F(z^{-1/2},t).
\]
Use the chord of the convex function on the right and the single-point bounds at
both nodes. This gives $w_i\le G^{-1}(R_i^{-2})$, proving~\eqref{d10e7.2}.

\subsubsection{Prefix sums}\label{d10s7.2}
Remove $u_*$ from the nine entries and choose a largest entry $u_{(1)}$ among
the remaining eight. This is possible since if $u_{(1)}=u_*$ then $10\le
A_0+u_{(1)},\ u_*\le1$ forces all $u_i=1$. Replace the chosen entry by
$u_{(1)}+u_*-1$, then increase each of the eight entries below $b$ to $b$.
Denote the results by $w_i$. By $u_{(1)}+u_*\le2.16,\ u_*\le1$ each
satisfies~\eqref{d10e7.2} and
\[
\sum_{\substack{1\le i\le 9\\i\ne *}}w_i\ge A_0-1>7.834.
\]
In decreasing order the first five are bounded by $1.25,1.20,1.16,1.16,1.13$.
The bound $1.16$ occurs twice since we have reduced the maximum to at most
$1.16$.

For $R_1\ge0.55$ we obtain
\begin{equation}\label{d10e7.3}
	\sum_{\substack{1\le i\le 9\\i\ne *}} G(w_i)\le
	\sum_{j=1}^8 G(h_j),\qquad
	h=(1.25,1.20,1.16,1.16,1.13,0.934,0.500,0.500).
\end{equation}
To justify \eqref{d10e7.3}, reduce the $w_i$ to a total of $7.834$
without letting any entry fall below $b$, and rearrange in decreasing
order. Since $G$ is decreasing, the reduction can only increase
the sum of its values. The first five partial sums are bounded by
the first five partial sums of $h$. For the last three, subtract
the lower bound $b$ for each omitted entry from $7.834$.
The two lists have equal totals. For any decreasing list $(a_i)$,
\begin{equation}\label{ten:convex}
	\sum_{i=1}^d(a_i-t)_+
	=\max_{0\le k\le d}\left(\sum_{i=1}^k a_i-kt\right).
\end{equation}
A convex piecewise linear function is affine plus a nonnegative
linear combination of $(w-t)_+$ over its breakpoints $t$. Applying
\eqref{ten:convex} at each breakpoint proves \eqref{d10e7.3}.

If $R_1<0.55$ then by \eqref{com:21} and \eqref{d10e1.1}
$q_1<0.55,\ q_2<0.734,\ q_3<0.775$. Thus $u_1<0.50,\ u_2<0.84,\ u_3<0.93$. None
of the first three indices is marked, since $q_*=1$. None maximizes $u_i$, since
\eqref{com:31} gives $u_{(1)}\ge1$. By~\eqref{d10e5.1},
\[
\sum_{i=1}^9 u_i^2\le 1.29^2+0.87^2+1.25^2+1.20^2+1.16^2+1.13^2
+0.50^2+0.84^2+0.93^2<9.867.
\]
If $A_0\le8.86$ then $8.86^2+2\cdot9.867+1.29^2<100$, contradicting
\eqref{com:31}. Hence $\sum_{1\le i\le 9,\, i\ne *} w_i>7.86$ and the sixth largest entry is at most
$0.93$. Reduce the sum to $7.86$ subject to $w_i\ge b$ and compare prefix sums
with
\[
h=(1.25,1.20,1.16,1.16,1.13,0.930,0.571,0.459)
\]
and apply \eqref{ten:convex}. Thus \eqref{d10e7.3} holds with
the new vector $h$ also for $R_1<0.55$.
Finally $R_*^{-2}\le1$ by \eqref{com:21}, so by~\eqref{d10e7.2} and~\eqref{d10e7.3},
\begin{equation}\label{ten:Wtwo}
	\begin{split}
		W_2&\le 1+0.871^{-2}+0.86^{-2}+2\cdot0.85^{-2}+0.84^{-2}
		+0.775^{-2}+
		\begin{cases}
			2\cdot0.55^{-2} &R_1\ge0.55,\\
			0.595^{-2}+0.52^{-2} &R_1<0.55
		\end{cases}\\
		&<7.86+1.665+\max(2\cdot3.306,\,2.825+3.699)<16.14 .
	\end{split}
\end{equation}

\subsubsection{Radial integration}\label{d10s7.3}
Set $S=0.52$, $w=SW_1$ and $V=S^2W_2$. By \eqref{ten:Wtwo},
$V<V_0=4.365$. Since $R_i>S$ by \eqref{d10e6.3}, the series
for $\log(1-z/\zeta_i)$ converges on $|z|\le10S$. At
$z=10St e^{\ii\theta}$, bound the real part of the linear term
in the sum of the logarithms below by $-wt$. For $j\ge2$,
$\sum_{i=1}^9(10S/|\zeta_i|)^j\le V$. Hence
\begin{equation}\label{ten:radial}
	\log|p'(10St e^{\ii\theta})|\ge-wt+V(\log(1-t)+t)
	\qquad(0\le t<1).
\end{equation}
The curve $f([0,1))$ starts at zero and tends to $\zeta_*$,
where $|\zeta_*|\ge10$. Stop the curve when it first meets
$|z|=10S$. Its image under $p$ has length at most one.
Since $|\dd z|\ge|\dd |z||$, integrating the exponential
of \eqref{ten:radial} and increasing $V$ to $V_0$ gives
\begin{equation}\label{ten:lift}
	\frac1{5.2}\ge\int_0^1(1-t)^{V_0}\exp((V_0-w)t)\,dt .
\end{equation}
If $w\le4.167$ then $V_0-w\ge0.198$. Keeping the first three terms of the
exponential series in \eqref{ten:lift} gives a lower bound of
\[
\frac{1+0.198/6.365+0.198^2/(6.365\cdot7.365)}{5.365}
>\frac1{5.2},
\]
a contradiction. Thus $W_1>0$ and
\begin{equation}\label{ten:scaled}
	|\alpha_i|\le9/w<2.16,\qquad v=\frac{9V}{w^2}-1<1.263 .
\end{equation}

\subsubsection{Variance of real parts}\label{d10s7.4}
For $v<0.9$ the inequality $v_x>3.38v-3.05$ follows from
$v_x\ge0$. Suppose $v\ge0.9$. Choose the origin of the angular
coordinate so that the numbers $10S/\zeta_i$ become $w\alpha_i/9$
after rotation. Put $h=wt/9$. In the logarithmic expansion used
in \eqref{ten:radial}, the exact linear term is $-9h\cos\theta$.
For the quadratic term use
$-\Rea(z^2)/2=-|z|^2/2+(\Ima z)^2$. Thus the right side of
\eqref{ten:radial} can be increased by
\begin{equation}\label{ten:rotation}
	9h(1-\cos\theta)+h^2\sum_{i=1}^9(\Ima(e^{i\theta}\alpha_i))^2
	\ \ge\ 9h^2(v-v_x)
	\left(1-\frac{2v_xh}{1+2h(1-v+2v_x)}\right).
\end{equation}
For the inequality in \eqref{ten:rotation}, use $1-\cos\theta\ge\sin^2\theta/2$,
Cauchy's inequality on the cross term and completion of the square in
$|\sin\theta|$. Since $h\le\sqrt{V_0/(9\cdot1.9)}\,t<0.506t$ we have
$1+2h(1-v)>0$, so the fraction in parentheses increases in $v_x$. Increase $v_x$
to $v$ only in that fraction, then increase $v,h$ to their upper bounds. The
parentheses are bounded below by
\[
B(t)=1-\frac{2\cdot1.263\cdot0.506t}
{1+2\cdot2.263\cdot0.506t}.
\]

Keep $v,v_x$ fixed. Increase $V$ to $V_0$ and simultaneously $w$ to
$w_0=\sqrt{9V_0/(1+v)}$. The logarithmic lower bound decreases with $V$ since
its derivative in $V$ is at most $-wt/(2V)-t^2/2+0.56t^2<0$ with $w/(2V)>0.47$.
Thus
\begin{equation}\label{ten:angular-int}
	\frac1{5.2}\ge\int_0^1(1-t)^{V_0}
	\exp\left(Dt+V_0\frac{v-v_x}{1+v}t^2 B(t)\right)dt,
	\qquad D=V_0-w_0>-0.19.
\end{equation}
For any $a\ge0$ we have $e^{Dt+a}\ge1+Dt+a e^{-0.19t}$. Under the weight
$t^2(1-t)^{V_0}$ the function $B(t)e^{-0.19t}$ has average at least $0.69$ since
the two factors are positive, decreasing and convex, hence their product is
convex, and
\[
\bar t=\frac3{V_0+4}<0.359,\qquad
B(0.359)(1-0.19\cdot0.359)>0.69 .
\]
Integrating the linear lower bound in \eqref{ten:angular-int} gives
\begin{equation}\label{ten:tangent}
	v_x>F(v):=v-\frac{1+v}{1.38V_0}\big(C-(V_0+3)D\big),\qquad
	C=\left(\frac{V_0+1}{5.2}-1\right)(V_0+2)(V_0+3).
\end{equation}
The function $F$ in \eqref{ten:tangent} is affine minus a positive multiple of
$\sqrt{1+v}$, hence convex. By $1.487<C<1.488$ and, at $v=1$, by
$4.4319<w_0<4.432$, we get
\[
F(1)>0.342,\qquad 3.37<F'(1)<3.39 .
\]
Since $|v-1|\le0.263$ in the range under consideration,
the tangent at $v=1$ gives $v_x>3.38v-3.05$. This proves
\eqref{d10e7.1}. Solving for $v$ gives the convenient bound
\begin{equation}\label{ten:linear}
	v<0.903+0.296v_x .
\end{equation}

\subsection{A stronger radial estimate}\label{d10s8}
By \eqref{ten:scaled}, $a\ne0$. For the rest of the proof
when $n=10$, replace $p(z)$ by $a p(z/a)$ as in \sect{sec:segments}.
We keep the notation $p$ for the rescaled polynomial. Its critical
points are $1/\alpha_i$, where $\alpha_i=1/(a\zeta_i)$, and
\begin{equation}\label{ten:meanscale}
	p'(z)=\prod_{i=1}^{9}(1-\alpha_i z),\qquad
	\sum_{i=1}^{9}\alpha_i=9,\qquad
	|\alpha_i|\le L=2.16,\qquad 10|\alpha_i p(1/\alpha_i)|\le1.
\end{equation}
We will use \eqref{ten:meanscale} to prove
\begin{equation}\label{d10e8.1}
	v<0.74+0.87v_x .
\end{equation}
We estimate the real and imaginary parts in each factor separately and use a
real symmetric matrix of order two to handle rotation.

\subsubsection{A scalar inequality}\label{d10s8.1}
For $0<r\le0.35,\ h=r/(1-r)$ define
\begin{equation}\label{ten:f}
	f(z)=\int_0^1\frac{t\,dt}{1-zt},\quad z<1,\qquad
	g=f(1.16h).
\end{equation}
Then $z^2 f(z)=-\log(1-z)-z$. If $x^2+y^2\le L^2$,
\begin{equation}\label{d10e8.2}
	\log |1-r(x+iy)|
	\ge\log(1-r)-h(x-1)-h^2 g(x-1)^2+d h^2 y^2,
\end{equation}
where $d$ is chosen from Table~\ref{ten:scalar} according to the upper bound on $r$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			r \;\text{upper} & q\ge h & d & A & D & k_0 \\\midrule
			0.10 & 0.112 & 0.400 & 0.818 & 5.69 & 0.16 \\
			0.20 & 0.250 & 0.330 & 0.420 & 1.14 & 0.27 \\
			0.29 & 0.410 & 0.274 & 0.301 & 0.425 & 0.34 \\
			0.35 & 0.540 & 0.238 & 0.261 & 0.244 & 0.34 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Constants in the logarithmic inequality \eqref{d10e8.2}.}
	\label{ten:scalar}
\end{table}

For $y=0$, \eqref{d10e8.2} follows by monotonicity of $f$. Otherwise write
$u=1-x$. By $1+hu>0$ and the inequality $\log(1+s)\ge 2s/(2+s)$ for $s\ge0$, an
admissible value of $d$ in~\eqref{d10e8.2} is
\begin{equation}\label{ten:d}
	\frac{1}{2(1+hu)^2+h^2 y^2}
	+\frac{u^2}{y^2}\big(g-f(-hu)\big).
\end{equation}
In \eqref{ten:d}, for $u\le0$ the second term is nonnegative and the first is at
least $1/(2+q^2 L^2)$, which suffices. In \eqref{ten:d}, for $u\ge0$ put $k=hu$.
The integral formula gives
\[
\frac12-f(-k)\ge\frac{k}{3(1+k)},\qquad
g-\frac12\ge\frac{1.16h}{3}+\frac{(1.16h)^2}{4}
+\frac{(1.16h)^3}{5}.
\]
Increasing $y^2$ to $L^2$ gives a lower bound at least
\[
D_q(k)=\frac{1}{2(1+k)^2+q^2 L^2}
+Ak^2+D\frac{k^3}{1+k},
\]
where
\[
A\le L^{-2}\left(\frac{1.16}{3q}+\frac{1.16^2}4+
\frac{1.16^3q}5\right),\qquad
D\le\frac{1}{3L^2 q^2}.
\]
Here the right side of the first inequality decreases in $q$ on $0<q\le0.54$. In
each row $D_q''(k)\ge 2A$ since the first and last terms are convex on $k\ge0$,
using only $6(1+k)^2>q^2L^2$ for the first. At the listed $k_0$ we have
respectively
\[
\begin{array}{c|cccc}
	D_q(k_0)\text{ lower bound}&0.404&0.332&0.2756&0.2392\\
	|D_q'(k_0)|\text{ upper bound}&0.014&0.005&0.027&0.019
\end{array}
\]
Substitution in $D_q(k)\ge D_q(k_0)-D_q'(k_0)^2/(4A)$ proves~\eqref{d10e8.2}.

\subsubsection{Rotation}\label{d10s8.2}
If $v_x>0.30$ then $v<0.903+0.296v_x<0.74+0.87v_x$, so we need only consider
$v_x\le0.30$, when $v<1$. Set $c=\cos\theta,\ s=\sin\theta$ and write
\[
v_\theta=\frac19\sum_{i=1}^9\big(\Rea(e^{i\theta}(\alpha_i-1))\big)^2
\le\big(\sqrt {v_x}\,|c|+\sqrt{v-v_x}\,|s|\big)^2 .
\]
Apply~\eqref{d10e8.2} to $x+iy=e^{i\theta}\alpha_i$ for
$1\le i\le9$ and average. We have
\[
\frac19\sum_{i=1}^9 (\Rea(e^{i\theta}\alpha_i)-1)^2=v_\theta+(1-c)^2,\qquad
\frac19\sum_{i=1}^9 (\Ima(e^{i\theta}\alpha_i))^2=v-v_\theta+s^2 .
\]
Since $2(1-c)=s^2+(1-c)^2$ and $g\le0.916<1/(2h)$ we get
\begin{equation}\label{d10e8.3}
	\frac19\log|p'(r e^{i\theta})|
	\ge \log(1-r)+h^2\left(dv-(g+d)v_\theta+
	\big(1/(2h)+d\big)s^2\right).
\end{equation}
The rows of Table~\ref{ten:weights} cover successive intervals of $r$ starting
at zero. In each row $G\ge g+d,\ K_0\le 1/(2h)+d$ and
\begin{equation}\label{d10e8.4}
	(g+d)v_\theta-\big(1/(2h)+d\big)s^2\le\lambda v_x+e .
\end{equation}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccccc}\toprule
			r \;\text{right end} & d & g \;\text{upper} & G & K_0 & \lambda & e & \text{min. weight} & \text{max. weight} \\\midrule
			0.100 & 0.400 & 0.550 & 0.950 & 4.900 & 1.11 & 0.004 & 0.0175 & 0.0176 \\
			0.200 & 0.330 & 0.630 & 0.960 & 2.330 & 1.34 & 0.014 & 0.0629 & 0.0631 \\
			0.250 & 0.274 & 0.690 & 0.964 & 1.774 & 1.48 & 0.027 & 0.0379 & 0.0382 \\
			0.290 & 0.274 & 0.760 & 1.034 & 1.498 & 1.70 & 0.056 & 0.0288 & 0.0291 \\
			0.315 & 0.238 & 0.815 & 1.053 & 1.325 & 1.75 & 0.087 & 0.01635 & 0.0168 \\
			0.350 & 0.238 & 0.916 & 1.154 & 1.166 & 1.85 & 0.177 & 0.0204 & 0.0208 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Rotation bounds and radial weights for $n=10$.}
	\label{ten:weights}
\end{table}

For column three substitute $z=1.16h,\ f(z)\le\sum_{j=0}^6
z^j/(j+2)+z^7/(9(1-z))$ at the right endpoint.
To prove~\eqref{d10e8.4}, increase $v$ to one only in the Cauchy bound on
$v_\theta$. The resulting quadratic form has matrix
\[
\begin{pmatrix}
	Gv_x & G\sqrt{v_x(1-v_x)}\\
	G\sqrt{v_x(1-v_x)} & G(1-v_x)-K_0
\end{pmatrix}.
\]
Write $J=K_0G,\ \Delta=K_0-G$. Its largest eigenvalue is
$(\sqrt{\Delta^2+4Jv_x}-\Delta)/2$ which by a tangent bound on the square root
is at most
\[
\lambda v_x+\frac{(J/\lambda-\Delta)^2}{4J/\lambda}.
\]
In each row the constant term is less than $e$ in column seven. This
proves~\eqref{d10e8.4}.

\subsubsection{Integration}\label{d10s8.3}
After the change of scale in \sect{d10s8}, the radius of convergence of the
inverse at zero is $|a|=W_1/90$. The lift of the segment to the marked
singularity ends at modulus at least $10|a|=W_1/9>0.35$. By~\eqref{d10e8.3},
\eqref{d10e8.4} and $e^t\ge1+t$, radial integration gives
\begin{equation}\label{ten:lift2}
	\frac{W_1}{9}\ge 10\int_0^{0.35}(1-r)^9\,dr+
	90\int_0^{0.35}r^2(1-r)^7(dv-\lambda v_x-e)\,dr .
\end{equation}
To obtain \eqref{ten:lift2}, first integrate the positive
exponential lower bound along the lifted curve, using arclength
to dominate radial displacement. Only then apply $e^t\ge1+t$,
since the linear lower bound may change sign. The last two columns
of Table~\ref{ten:weights} bound the weights in the second integral.
Each weight is the difference of the endpoint values of
\[
90\int_0^r s^2(1-s)^7 ds
=\frac{1-(1-r)^8(1+8r+36r^2)}4 .
\]
Substitution of the six rows of Table~\ref{ten:weights} into
\eqref{ten:lift2} yields, for $v_x\le0.30$,
\begin{equation}\label{d10e8.5}
	W_1/9>0.977+0.054v-0.279v_x .
\end{equation}
If $v\ge0.74+0.87v_x$ then
\[
\frac{W_2}{9}=(1+v)(W_1/9)^2>
(1.74+0.87v_x)(1.01696-0.23202v_x)^2 .
\]
The right side is concave on $0\le v_x\le0.30$ and both endpoint values exceed
$16.14/9$, a contradiction. This proves~\eqref{d10e8.1}.

\subsubsection{Symmetric functions}\label{d10s8.4}
With $B=\max_{1\le i\le 9} X_i$, the identity $\sum_{i=1}^9\delta_i=0$ gives
\begin{equation}\label{ten:deviations}
	|\delta_i|^2\le8v,\qquad v_x\le\min(v,8B^2),\qquad 0\le B<1.16.
\end{equation}
Since the critical points do not all coincide, $v>0$.
For \eqref{ten:deviations}, apply Cauchy's inequality to
$\delta_i=-\sum_{1\le j\le 9,\, j\ne i}\delta_j$ to obtain
$|\delta_i|^2\le8(9v-|\delta_i|^2)$. Also,
$X_i=-\sum_{1\le j\le 9,\, j\ne i}X_j\ge-8B$. Averaging
$(B-X_i)(X_i+8B)\ge0$ gives $v_x\le8B^2$.
Let $e_j$ denote the elementary symmetric functions of the nine $\delta_i$ and
set $\sigma^2=9v$. We need
\begin{equation}\label{ten:symmetric}
	\frac{|e_3|}{\sigma^3}\le\frac{7}{3\sqrt{72}},\qquad
	\frac{|e_4|}{\sigma^4}\le\frac7{72}.
\end{equation}
Both follow from Lemma~\ref{crit:symmetric} with $d=9$.

\section{\texorpdfstring{$n=10$}{n=10}. Comparison of the two integrals}\label{deg10.9}
\noindent\textit{Continuation of the proof of Lemma~\ref{intro:ranges} for $n=10$.}
We keep the scale of \sect{d10s8}. We first prove $v>1/2$,
then restrict $B$ from both sides. For large $B$ we use the
factor whose reciprocal has the smallest real part. For small
$B$ we estimate the cubic term in the first integral without
taking its absolute value.

\subsection{Excluding small variance}\label{d10s9}
We prove $v>1/2$. For $0<b<1$ put $F_b=10\Rea p(b)$.
The first identity in Lemma~\ref{lem:segments} gives
\begin{equation}\label{d10e9.1}
	F_b=T_0+\frac{v-2v_x}{8}T_2+
	\sum_{j=3}^9\frac{(-1)^j\Rea e_j}{\binom9j}T_j .
\end{equation}
Choose $\alpha=\alpha_i$ and use $x,y,C,z,Q$ as in
Lemma~\ref{lem:segments}. Since $10(9/8)^4<16.02$, the second
inequality of the lemma gives
\begin{equation}\label{d10e9.2}
	\sqrt y\, F_b-1\le 16.02 C\int_0^1(1-t)
	(Q-C(1-t)^2/9)^4\,dt .
\end{equation}
For small $v$ we may drop the subtraction in \eqref{d10e9.2}.
The convexity argument also applies when $n=11$.
Suppose $Q\le d+SCt^2/y$, where $d,S\ge0$, and $C\le G(y)$
for a nonnegative affine function $G$. For fixed $t$ and
$\gamma\ge1$, the function $\psi(u)=u(d+St^2u)^\gamma$ is
convex for $u\ge0$. Consequently
\begin{equation}\label{ten:perspective}
	y\longmapsto G(y)\left(d+St^2\frac{G(y)}y\right)^\gamma
	=y\psi\left(\frac{G(y)}y\right)
\end{equation}
is convex for $y>0$. Indeed, if $y=\lambda y_1+(1-\lambda)y_2$,
then $G(y)/y$ is the average of $G(y_1)/y_1$ and $G(y_2)/y_2$
with weights $\lambda y_1/y$ and $(1-\lambda)y_2/y$.
For $\gamma=4$, integration preserves convexity in
\eqref{ten:perspective}. Since $\sqrt y\,F_b-1$ is concave when
$F_b>0$, strict reverse inequalities at both endpoints exclude
\eqref{d10e9.2} on the entire interval.

\subsubsection{The tail of the expansion}\label{d10s9.1}
By the quadratic mean, for complex $z$ we have
\[
\left|\prod_{i=1}^9(1+\delta_i z)\right|^2\le(1+v|z|^2)^9.
\]
Averaging on $|z|^2=2/v$ and using Cauchy's inequality gives
\begin{equation}\label{ten:tail}
	8\sum_{j=5}^9\frac{|e_j|T_j}{\binom9j}
	\le\left(\sum_{j=5}^9 (2v)^j D_j^2 T_j^2\right)^{1/2},
	\qquad D_j=\frac{8\cdot3^{9/2}}{2^j\binom9j}.
\end{equation}
For $j=5,\ldots,9$, the respective upper bounds for $D_j$ are
$0.279,0.209,0.244,0.488,2.193$. By \eqref{ten:symmetric},
\begin{equation}\label{ten:low}
	8|e_3|T_3/\tbinom93\le v^{3/2}T_3/\sqrt2,\qquad
	8|e_4|T_4/\tbinom94\le v^2T_4/2 .
\end{equation}

\subsubsection{Variance at most one quarter}\label{d10s9.2}
Take $S=1+v,\ b=1/S$. We have
\begin{equation}\label{d10e9.3}
	F_b>1+\frac{0.1v-2v_x}{8}.
\end{equation}
To prove \eqref{d10e9.3}, multiply the errors in~\eqref{d10e9.1} by $8/v$. We
have $8(1-T_0)/v+1-T_2<0.001$ by $1-b\le0.2$ and $1-b\le v$. By \eqref{ten:low}
the cubic and quartic contributions are at most $0.354,0.125$ respectively. In
\eqref{ten:tail} take the upper bound at $v=1/4$, using $T_j\le1$ for the first
three and the bounds $T_8\le0.376,\ T_9\le0.108$ at that endpoint for the last
two. Indeed $v^{j/2-1}T_j=v^{j/2-1}(1+v)^{-10}\sum_{\ell=0}^{9-j}\binom{10}\ell
v^\ell$ increases for $j\ge8$ on the interval in question. Thus the tail
contributes at most
\[
\frac1{\sqrt2}\sqrt{0.279^2+0.209^2+0.244^2+
	(0.488\cdot0.376)^2+(2.193\cdot0.108)^2}<0.37 .
\]
The errors sum to less than $0.9$, proving~\eqref{d10e9.3}.
Choose $\alpha$ with $x=1+B$. By \eqref{ten:deviations}, $(1+B)^2\le
y\le1+2B+8v$. Set $d=v/S$. Then
\[
C=1-2x/S+y/S^2,\qquad Q=d+SCt^2/y,\qquad H=d+SC/y .
\]
At the right endpoint $H=9v/y$ and $C,H$ are nonincreasing with $B$. Setting
$B=0$ increases the right side and decreases the left. Use $t^2\le t$ and
integrate the resulting power of $d/H+(1-d/H)t$ over the extended interval
$[0,1]$ to get
\[
\int_0^1(1-t)(d+(H-d)t^2)^4dt
\le\frac{H^4}{30(1-d/H)^2}.
\]
Since $S(1-d/H)=(8+v)/9$ the right side of~\eqref{d10e9.2} divided by $v$ is at most
\[
\frac{16.02\cdot81}{30(8+v)}(3/4)^4<2.2 .
\]
The left side exceeds $\sqrt{1+8v}(1-v/4)-1\ge2.2v$ by concavity and comparison
at $0,1/4$.
At the left endpoint $C=(B-v)^2/S^2,\ H=(v+B^2)/(1+B)^2$. If $B\le2v$ then $C\le
v^2/S^2,\ H\le v$, so the right side of~\eqref{d10e9.2} times $8/v$ is at most
$64.08 v^5<0.063$. By $v_x\le\min(v,8B^2)$ we have
$2(1+B)v_x/8\le2(1+B)B\sqrt{v/8}\le B$ so the left side exceeds $0.1v/8$. If
$B>2v$ then $B<1.16,\ H\le0.4,\ C\le B^2$, the right side divided by $B$ is
below $8.01\cdot1.16\cdot0.4^4<0.24$, and the left divided by $B$ is at least
$1-(1+B)/8>0.72$. Both endpoints give contradictions.

\subsubsection{Variance between one quarter and one half}\label{d10s9.3}
Take $b=2/3$. By~\eqref{d10e9.1},
\begin{equation}\label{d10e9.4}
	F_b>0.99994+\frac{0.991v-2v_x-1.6v^2-\min(0.25,7Bv)}8.
\end{equation}
Indeed $T_0>0.99994,\ T_2>0.991,\ T_4<0.924$. For $j=5,\ldots,9$ in
\eqref{ten:tail}, the $D_jT_j$ are respectively below
$0.221,0.118,0.074,0.052,0.039$ by direct comparison using
$T_j=3^{-10}\sum_{\ell=j+1}^{10}\binom{10}\ell 2^\ell$. Thus the terms of order
four and above times eight have total modulus at most
\[
(2v)^2\left(0.116+\sqrt{0.221^2+0.118^2+0.074^2+0.052^2+0.039^2}\right)
<1.6v^2 .
\]
The cubic term times eight has modulus at most $0.25$. Also $3\Rea
e_3=\sum_{i=1}^9(X_i^3-3X_iY_i^2)$ and $-8B\le X_i\le B$, so the one-sided error for
the cubic times eight is at most $7Bv$.
For $B\ge0.02$ take $x=1+B$. For $B<0.02$, the average of
$\Rea\alpha_i+(|\alpha_i|^2-1-v)/20$ is one, so some index satisfies
$x\ge1+(1+v-y)/20$. Express the two choices as $x\ge X(y)$ and let $r$ be the
positive root of $r=X(r^2)$. Then
\[
r^2\le y\le2.16^2,\qquad G=1-4X(y)/3+4y/9\ge C .
\]
By $v\le0.5$ we have $Q\le1/3+3Ct^2/(2y)$, so \eqref{ten:perspective} reduces
the comparison to the two endpoints. Write
\begin{equation}\label{ten:I}
	I(H)=\sum_{\ell=0}^4\binom4\ell
	\frac{(1/3)^{4-\ell}(H-1/3)^\ell}{(2\ell+1)(2\ell+2)} .
\end{equation}
Expanding the fourth power in \eqref{d10e9.2} and using \eqref{ten:I}, $\sqrt
y\, F_b-1\le16.02 G I(1/3+3G/(2y))$.
At the left endpoint set $u=r-1$. Then $G=(1-2u)^2/9$ and
$H=1/3+3G/(2y)=(0.5+u^2)/(1+u)^2\le0.5$ since $u\le1.16$. By $I(0.5)<0.009$ the
right side is below $0.0161(1-2u)^2$, vanishing for $u=0.5$.
If $B<0.02$ then $u(22+u)=v$, hence $u\ge v/23$. By~\eqref{d10e9.4},
$F_b>1+f(v)$ where $f(v)=-0.00086+(0.851v-1.6v^2)/8$. This function is positive
on the interval and $f(v)+v/23>0.0161$, by concavity and comparison at the
endpoints.
If $B\ge0.02$ then $u=B$ and~\eqref{d10e9.4} gives
$F_b>0.855,\ F_b>0.99994-2B^2+(0.0955-\min(0.25,3.5B))/8$. On $[0.02,0.08]$ use
$3.5B$ and on $[0.08,0.22]$ use $0.25$ as the subtracted term. Each lower bound
for $rF_b-1$ is concave and exceeds $0.021$ at both ends. For $B\ge0.22$ use
$1.22\cdot0.855-1>0.0161\cdot1.32^2$.
At the right endpoint, if $B\ge0.02$ then $G<1.715,\ H<0.886$. If $B<0.02$ then
$G<1.969,\ H<0.967$. By $I(0.886)<0.026,\ I(0.967)<0.032$ we have
\[
16.02\cdot1.715\cdot0.026<2.16\cdot0.855-1,\qquad
16.02\cdot1.969\cdot0.032<2.16-1 .
\]
Thus both endpoints violate \eqref{d10e9.2}. Together with the
case $0<v\le1/4$ this proves
\begin{equation}\label{ten:v}
	v>1/2 .
\end{equation}

\subsection{A uniform estimate on the first segment}\label{d10s10}
Fix $b=2/5,\ F=10\Rea p(b)$. We prove
\begin{equation}\label{d10e10.1}
	F>0.687,\qquad
	\begin{array}{c|ccccc}
		B\text{ upper bound}&0.3&0.4&0.5&0.6&0.7\\ \hline
		F\text{ lower bound}&0.830&0.821&0.812&0.801&0.789
	\end{array}
\end{equation}
The first inequality in \eqref{d10e10.1} holds for every $B$.
Each column gives a stronger bound when $B$ does not exceed
the value in its first row.
By~\eqref{d10e9.1},
\[
8F=8T_0+(v-2v_x)T_2+\sum_{j=3}^9
\frac{8(-1)^j\Rea e_j}{\binom9j}T_j .
\]
Direct binomial expansion gives
$T_0>0.9939,\ 0.8327<T_2<0.833,\ 0.1764<2T_3/7<0.1765,\ T_4<0.368$. By
\sect{d10s8.4} and $3e_3=\sum_{i=1}^9\delta_i^3$ the cubic and quartic terms in $8F$
have moduli at most $0.437v^{3/2},0.184v^2$ respectively. On the circle
$|t|^2=3/(2v)$ estimate the mean square of $\prod_{i=1}^9(1+t\delta_i)$ by the
quadratic mean to get
\[
\sum_{j=0}^9 |e_j|^2(3/(2v))^j\le(5/2)^9 .
\]
By Cauchy's inequality the terms of order five to nine have total modulus at most
\begin{equation}\label{ten:high}
	v^{5/2}\sqrt{0.237^2+0.096^2v+0.041^2v^2+0.019^2v^3+0.009^2v^4}
	<0.268v^{5/2}.
\end{equation}
The constants bound $8T_j(5/2)^{9/2}(2/3)^{j/2}/\binom9j$ respectively, using
\[
(T_5,T_6,T_7,T_8,T_9)<(0.1663,0.0548,0.0123,0.00168,0.000105).
\]
Combining \eqref{ten:high} with the cubic and quartic bounds gives
\[
8(0.9939-F)<0.833 v+0.437v^{3/2}+0.184v^2+0.268v^{5/2} .
\]
At $v=1.263$ this gives $F>0.687$.
For every $C\ge B,\ 0<C\le0.7$, by $\sum_{i=1}^9(C-X_i)(X_i+v_x/C)^2\ge0$ and
$X_i>-3.16$ we obtain
\begin{equation}\label{ten:cubic}
	\frac19\sum_{i=1}^9\Rea(\delta_i^3)\le Cv_x-v_x^2/C+9.48(v-v_x).
\end{equation}
The coefficient of the cubic average in $8F$ is $-2T_3/7$. If we replace the
bound in \eqref{ten:cubic} by its minimum with $2.475v^{3/2}$, its modulus is at
most $2.475v^{3/2}$. Hence we can first replace $2T_3/7$ by $0.1765$ and then
discard the extra bound. Together with the error from $T_2$ this costs less than
$0.002$. Thus
\begin{equation}\label{ten:F}
	\begin{split}
		8(0.9939-F)
		&\le 0.833(2v_x-v)+0.184v^2+0.268v^{5/2}+0.002
		+0.1765\big(Cv_x-v_x^2/C+9.48(v-v_x)\big)\\
		&\le(0.1765C-0.007)v_x-0.1765v_x^2/C+0.841v+0.184v^2+0.268v^{5/2}+0.002 .
	\end{split}
\end{equation}
The last step uses $0.1765\cdot9.48=1.67322$. Put $V=\max(0.9,v)$, so
$V\le0.903+0.296v_x$. Comparing endpoints on $[0.9,1.263]$ and using convexity
gives
\[
0.184V^2+0.268V^{5/2}\le1.16V-0.686.
\]
Increase $v$ to $V$ in \eqref{ten:F}, then use the chord bound
for $0.184V^2+0.268V^{5/2}$ and \eqref{ten:linear}. Completing
the square in $v_x$ gives
\[
8(0.9939-F)\le1.123+(0.586+0.1765C)v_x-0.1765v_x^2/C
\le1.123+\frac{C(0.586+0.1765C)^2}{0.706}.
\]
The choices $C=0.3,0.4,0.5,0.6,0.7$ prove~\eqref{d10e10.1}.

\subsection{An upper bound on the largest real part}\label{d10s11}
Put
\[
b=0.4,\quad F=10\Rea p(b),\quad B=\max_{1\le i\le 9}(\Rea\alpha_i-1),
\qquad x=\Rea\alpha,\quad y=|\alpha|^2,\quad H=1-0.8x+0.16y,
\]
where $\alpha$ is one of the nine normalized reciprocals. We prove
\begin{equation}\label{d10e11.1}
	B<0.44 .
\end{equation}
The argument uses the secant inequality at just one index,
chosen to maximize $\Rea\alpha_i$.

\subsubsection{The second segment}\label{d10s11.1}
Integrate along $z=b+t(1/\alpha-b)$, keeping $1-\alpha z=(1-t)(1-b\alpha)$ and
applying the quadratic mean to the remaining eight factors. By $10|\alpha
p(1/\alpha)|\le1,\ 10(9/8)^4<16.02$,
\begin{equation}\label{d10e11.2}
	\sqrt y\,F-1\le 16.02 H\int_0^1(1-t)
	\big(Q(x,y,v;t)-H(1-t)^2/9\big)^4\,dt ,
\end{equation}
where
\[
Q=1-2\Rea z+(1+v)|z|^2
=0.36+0.16v+2(0.6-0.4v)(0.4-x/y)t+(1+v)Ht^2/y .
\]
An equivalent expression is
\[
Q=(0.36+0.16v)(1-t)^2+
2\big(0.6-(0.6-0.4v)x/y\big)t(1-t)
+\big(1-(2x-1-v)/y\big)t^2 .
\]
Take $X\le x,\ V\ge v,\ V\le1.263,\ G=1-0.8X+0.16y$. If $0<X\le\sqrt y$ then
$Q(X,y,V;t)$ is at least the original $Q$. First use monotonicity in $v$ in the
first form, then monotonicity in $x$ in the second. Also $Q(X,y,V;t)\ge V/(1+V)$
since a complex number still exists with real part $X$ and squared modulus $y$.
Fix $d$ satisfying $0\le d\le G/9,\ 5d\le V/(1+V)$. Then the right side
of~\eqref{d10e11.2} is bounded by
\begin{equation}\label{d10e11.3}
	E(y)=16.02G\int_0^1(1-t)
	\big(Q(X,y,V;t)-d(1-t)^2\big)^4\,dt.
\end{equation}
Indeed $H=\gamma G,\ 0\le\gamma\le1$. First decrease $H/9$ in parentheses to
$\gamma d$ and then increase $\gamma$ inside and outside to one. This is valid
since $\gamma(q-\gamma d(1-t)^2)^4$ is nondecreasing in $\gamma$ where
$q=Q(X,y,V;t)$.
For constant $X\ge1.25$ the expression~\eqref{d10e11.3} is convex in $y$. Indeed
the parentheses are $q=D(t)-L(t)/y$ where
\[
L(t)=2(0.6-0.4V)Xt(1-t)+(2X-1-V)t^2\ge0 .
\]
Hence $2G'q'+Gq''=2(0.8X-1)L(t)/y^3\ge0$ and differentiating twice gives
convexity of $Gq^4$. The left side is concave in $y$ and only the endpoints need
comparison.

\subsubsection{Large real part}\label{d10s11.2}
For $B\ge0.44$ take $x=1+B$. Put $V=1.263$ and use the parameters in
Table~\ref{ten:largepars}, where $f$ is the lower bound on $F$ from the first
integral. Each row has $X^2\le y\le 2.16^2$ with $G\ge(1-0.4X)^2$, so $d$ is
valid on the full interval.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccc}\toprule
			B & X & f & d \\\midrule
			{}[0.44,0.50] & 1.44 & 0.812 & 0.0199 \\
			{}[0.50,0.70] & 1.50 & 0.789 & 0 \\
			{}[0.70,1.16] & 1.70 & 0.687 & 0 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters in \eqref{d10e11.3} for $B\ge0.44$.}
	\label{ten:largepars}
\end{table}

At both endpoints in $y$ use the upper bounds $a,c,e$ from Table~\ref{ten:large}
for the three coefficients in parentheses in~\eqref{d10e11.3}. Thus the
parentheses are bounded by $a+ct+et^2$. Here
\begin{equation}\label{ten:J}
	J=\int_0^1 (1-t)(a+ct+et^2)^4\,dt
	=\sum_{\substack{j,k\ge0\\j+k\le4}}
	\frac{4!\,a^{4-j-k}c^je^k}
	{(4-j-k)!\,j!\,k!\,(j+2k+1)(j+2k+2)} .
\end{equation}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			X & y \;\text{end} & G \;\text{upper} & a & c & e & J \;\text{upper} \\\midrule
			1.44 & \text{left} & 0.180 & 0.543 & 0 & 0.178 & 0.0555 \\
			1.44 & \text{right} & 0.595 & 0.543 & 0.058 & 0.269 & 0.074 \\
			1.50 & \text{left} & 0.160 & 0.563 & 0 & 0.161 & 0.063 \\
			1.50 & \text{right} & 0.547 & 0.563 & 0.015 & 0.266 & 0.0755 \\
			1.70 & \text{left} & 0.103 & 0.563 & 0 & 0.081 & 0.056 \\
			1.70 & \text{right} & 0.387 & 0.563 & 0.007 & 0.188 & 0.067 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds at $y=X^2$ and $y=2.16^2$ for $B\ge0.44$.}
	\label{ten:large}
\end{table}

For the coefficients substitute successively
\[
0.56208-d,\qquad 0.1896(0.4-X/y)+2d,\qquad 2.263G/y-d .
\]
Formula \eqref{ten:J} gives the last column of Table~\ref{ten:large}. Substitute
the bounds for $G,J$ into $16.02GJ$. At the left endpoints the three values are
below $0.161,0.162,0.093$ while $Xf-1$ exceeds $0.169,0.183,0.167$ respectively.
At the right endpoints the values are below $0.706,0.662,0.416$ while $2.16 f-1$
exceeds $0.753,0.704,0.483$ respectively. Convexity yields a contradiction,
proving~\eqref{d10e11.1}.
The bound~\eqref{d10e11.1} still allows very small $B$. The convexity argument
for $X\ge1.25$ in \sect{d10s11.1} will then need modification.

\subsection{Real parts close to the mean}\label{d10s12}
Use the normalization $p'(z)=\prod_{i=1}^9(1-\alpha_i z),\ \sum_{i=1}^9\alpha_i=9$. Under
the assumption of secant moduli at most $1/10$ and at least two distinct
critical points, we prove
\begin{equation}\label{d10e12.1}
	B>0.05 .
\end{equation}
To move the first endpoint from $0.4$ to $0.5$ we control the argument of the
derivative on the real axis. On the second segment we use a linear lower bound
for the real part of a reciprocal, proving monotonicity after integration.

\subsubsection{Integration to the first endpoint}\label{d10s12.1}
Suppose $B\le0.05$. Write $\delta_i=\alpha_i-1=X_i+iY_i$. Since $-0.4\le
X_i\le0.05$, averaging $(0.05-X_i)(X_i+0.4)\ge0$ gives $v_x\le0.02$.
By~\eqref{d10e8.1} and~\eqref{d10e8.5},
\[
0.5<v<0.758,\qquad W_1/9>0.977+0.054v-0.279v_x .
\]
Since $R_i>0.52$ we have
\[
|\alpha_i|^2<\frac{1}{(0.52 W_1/9)^2}<
\begin{cases}
	3.73 & (0.5<v\le0.6),\\
	3.68 & (0.6<v<0.758).
\end{cases}
\]
Hence $|Y_i|^2\le3.73-0.6^2=3.37$.
In the first integral let $e_j$ be the elementary symmetric functions of
$\delta_i$. We keep the signs in the cubic and quartic estimates. First,
\[
\frac19\Rea\sum_{i=1}^9\delta_i^3
\le 0.05v_x+1.20(v-v_x) .
\]
Next $8e_4=(\sum_{i=1}^9\delta_i^2)^2-2\sum_{i=1}^9\delta_i^4$. By Cauchy's inequality and
$\Rea\delta_i^4\le 0.16X_i^2+3.37Y_i^2$,
\begin{equation}\label{ten:quartic}
	\Rea e_4\ge\frac{81}{8}(v^2-8v_x(v-v_x))-\frac94\cdot3.37v
	\ge10.125v^2-9.2025v .
\end{equation}
The lower bound in \eqref{ten:quartic} is negative. Since
$8T_4/\binom94\le0.02337$ the quartic contribution is at least
$0.236v^2-0.216v$. Combining the quartic contribution with \eqref{ten:high}
gives
\begin{equation}\label{d10e12.2}
	\begin{split}
		8(10\Rea p(0.4)-0.9939)
		&\ge 0.8327v-1.666v_x-0.1765(0.05v_x+1.2(v-v_x))\\
		&\qquad +0.236v^2-0.216v-0.268v^{5/2}\\
		&\ge 0.4049v-0.0293+0.236v^2-0.268v^{5/2}.
	\end{split}
\end{equation}
The last line increases on the interval by differentiation.

\subsubsection{The argument on the real axis}\label{d10s12.2}
Suppose $0.4\le s\le0.5,\ k=s/(1-1.05s)$. The real parts of all factors are
positive, so take the continuous argument
\[
\phi(s)=-\sum_{i=1}^9 \arctan\frac{kY_i}{1+k(0.05-X_i)} .
\]
Replacing each denominator by one costs in total at most
\[
\tfrac12\sum_{i=1}^9\log(1+k(0.05-X_i))\le 0.225 k,
\]
since $|(d/dt)\arctan(u e^{-t})|\le1/2$.
On $[0.4,0.475]$ we have $k<0.948,\ |kY_i|<1.745$ and on $[0.475,0.5]$ we have
$k\le20/19,\ |kY_i|<1.94$. Use respectively
\[
    |\arctan t-0.68t|<0.145,\quad |t|\le1.745,
    \qquad |\arctan t-0.646t|<0.162,\quad |t|\le1.94 .
\]
For $\arctan t-at$ it suffices to compare the positive endpoint and
$t=\sqrt{1/a-1}$, using $\arctan t=\pi/4+\arctan((t-1)/(t+1))$ and the partial
sums of orders $9$ and $11$ for $\arctan((t-1)/(t+1))$. Since $\sum_{i=1}^9Y_i=0$ the
bounds on $|\phi(s)|$ on the two intervals are respectively $1.52,1.696$. On the
first $\Rea p'(s)\ge0$ and on the second
\[
\Rea p'(s)\ge-0.13|p'(s)|,\qquad
|p'(s)|\le(1-2s+1.758s^2)^{9/2}<0.45^{9/2}.
\]
Hence $F=10\Rea p(0.5)>10\Rea p(0.4)-0.0009$.
Table~\ref{ten:near} gives the bounds obtained from
\eqref{d10e12.2}, with $F>f$ and $v\le V$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			v & f & V & A & y_+ \\\midrule
			(0.5,0.6] & 1.016 & 0.60 & 1.50 & 3.73 \\
			(0.6,0.7] & 1.020 & 0.70 & 1.60 & 3.68 \\
			(0.7,0.758) & 1.025 & 0.758 & 1.70 & 3.68 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds for the two segments when $B\le0.05$.}
	\label{ten:near}
\end{table}

\subsubsection{Monotonicity on the second segment}\label{d10s12.3}
Since $\Rea\alpha_i$ and $|\alpha_i|^2$ have means $1,1+v$ respectively, choose
$\alpha=\alpha_i$ with
\[
x:=\Rea\alpha\ge X(y)=1+0.1(A-y),\qquad y=|\alpha|^2.
\]
Let $r$ be the positive root of $r=X(r^2)$. Then
\[
r^2\le y\le y_+,\qquad (r-1)(r+11)=A-1 .
\]
Write $H=1-x+y/4,\ G=1-X(y)+y/4=0.35y-0.1A$. Integrate along
$z=1/2+t(1/\alpha-1/2)$. As in \sect{d10s11} keep one factor and use the
quadratic mean on the other eight, obtaining
\[
\sqrt y F-1\le 16.02 H \int_0^1(1-t)
\big(Q(x,y,v;t)-H(1-t)^2/9\big)^4\,dt ,
\]
where
\[
Q(x,y,v;t)=\frac{1+v}4+(1-v)(1/2-x/y)t+(1+v)Ht^2/y .
\]
Increase $v$ to $V$ and decrease $x$ to $X(y)$. The resulting $q=Q(X(y),y,V;t)$
is no smaller. With $d$ as in Table~\ref{ten:pieceD}, we claim that
\begin{equation}\label{d10e12.3}
	\sqrt y F-1\le E(y):=16.02G\int_0^1(1-t)
	\big(q-d(1-t)^2\big)^4\,dt .
\end{equation}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			y \;\text{interval} & [r^2,2] & [2,2.9] & [2.9,3.4] & [3.4,y_+] \\\midrule
			d & 0.024 & 0.058 & 0.093 & 0.113 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Choice of $d$ in \eqref{d10e12.3}.}
	\label{ten:pieceD}
\end{table}

Indeed on each interval $d\le G/9$. Write $\gamma=H/G$ and first reduce $H/9$ to
$\gamma d$ in parentheses. It suffices to prove that
\[
\int_0^1(1-t)\gamma(q-\gamma d(1-t)^2)^4\,dt
\]
increases on $0\le\gamma\le1$. On the first interval this holds pointwise by
$q\ge V/(1+V)\ge5d$. On the other three $X(y)\le1,\ y\ge2$, so $q$ increases
with $t$ and $q\ge(1+V)/4\ge0.40$. Differentiating in $\gamma$ gives the
integrand
\[
(1-t)(q-\gamma d(1-t)^2)^3(q-5\gamma d(1-t)^2).
\]
Under the weight $1-t$ the last two factors increase together. Hence the mean of
their product is at least the product of the means. The last factor has mean at
least $0.40-5d/2>0$. This proves~\eqref{d10e12.3}.
On each interval $E$ is convex in $y$. Indeed $q-d(1-t)^2=D(t)-L(t)/y$ with
$L(t)=(1-V)(1+0.1A)t+(1+V)0.1At^2\ge0$. Use $2G'\partial_y q+G\partial_y^2q=0.2A
L(t)/y^3\ge0$ and differentiate twice. The left side of~\eqref{d10e12.3} is
concave, so compare only the endpoints.

\subsubsection{Endpoint comparisons}\label{d10s12.4}
In Table~\ref{ten:nearJ}, $a+ct+et^2$ bounds $q-d(1-t)^2$ coefficientwise and
$J$ denotes
\[
\int_0^1(1-t)(a+ct+et^2)^4\,dt .
\]
Use \eqref{ten:J} for the last column of Table~\ref{ten:nearJ}. At shared
endpoints use the smaller $d$. The first three rows follow the order of
Table~\ref{ten:near}, with $r$ respectively in $(1.041,1.042)$, $(1.049,1.050)$
and $(1.058,1.059)$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			y & \text{case} & G \;\text{upper} & a & c & e & J \;\text{upper} \\\midrule
			r^2 & \text{row 1} & 0.230 & 0.376 & -0.135 & 0.316 & 0.0135 \\
			r^2 & \text{row 2} & 0.227 & 0.401 & -0.087 & 0.326 & 0.0185 \\
			r^2 & \text{row 3} & 0.222 & 0.416 & -0.059 & 0.325 & 0.023 \\
			2 & \text{all} & 0.550 & 0.416 & 0.055 & 0.460 & 0.0445 \\
			2.9 & \text{all} & 0.865 & 0.382 & 0.166 & 0.467 & 0.0525 \\
			3.4 & \text{row 2,3} & 1.030 & 0.347 & 0.249 & 0.440 & 0.0525 \\
			3.68 & \text{row 2,3} & 1.128 & 0.327 & 0.296 & 0.427 & 0.0527 \\
			3.4,3.73 & \text{row 1} & 1.156 & 0.307 & 0.332 & 0.397 & 0.0495 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Endpoint bounds for \eqref{d10e12.3}.}
	\label{ten:nearJ}
\end{table}

For combined rows with several choices of $V,A$ increase the whole of $q$ using
the largest $V$ and smallest $A$ before comparing coefficients by
\[
(1+V)/4-d,\quad (1-V)(1/2-X(y)/y)+2d,\quad
(1+V)G/y-d .
\]
The last row of Table~\ref{ten:nearJ} covers two endpoints.
At $y=3.4$ use $d=0.093$ and the sharper bound $G<1.04$.
At $y=3.73$ decrease $d$ from $0.113$ to $0.107$ so that
the same three coefficient bounds apply. For instance, at
$y=3.73$ the linear and quadratic coefficients satisfy
\[
0.4(0.5-0.777/3.73)+0.214<0.332,\qquad
1.60\cdot1.1555/3.73-0.107<0.397 .
\]
For the first three rows of Table~\ref{ten:nearJ} the upper
bounds on $16.02GJ$ are $0.050,0.068,0.082$, respectively.
Each is smaller than the corresponding $rf-1$ from
Table~\ref{ten:near}. For the remaining endpoints we obtain
\[
\begin{array}{c|ccccc}
	y&2&2.9&3.4&3.68&3.73\\ \hline
	16.02GJ\ \text{upper bound}&0.393&0.728&0.867&0.953&0.917
\end{array}
\]
and every entry is less than $\sqrt y\,f-1$ for the applicable
rows of Table~\ref{ten:near}. Thus \eqref{d10e12.3} fails at
every endpoint, proving \eqref{d10e12.1}.

\subsection{Weighting the factor with smallest real part}\label{d10s13}
We improve \eqref{d10e11.1} to
\begin{equation}\label{d10e13.1}
	B<1/4 .
\end{equation}
By \eqref{d10e7.1}, \eqref{ten:v} and \eqref{ten:linear},
\[
\max_{1\le i\le 9}|\alpha_i|<2.16,\qquad
0.5<v<\min(1.263,0.903+0.296v_x).
\]
Since $\sum_{i=1}^9 X_i=0$ and $X_i\ge-3.16$,
$D=-\min_{1\le i\le 9}X_i\le\min(8B,3.16)$. Averaging
$(B-X_i)(X_i+D)\ge0$ gives
\begin{equation}\label{ten:BD}
	v_x\le BD\le8B^2 .
\end{equation}

\subsubsection{The first segment}\label{d10s13.1}
Assume $1/4\le B<0.44$. Take $b=0.4,\ F=10\Rea p(b)$. By \sect{d10s10},
\begin{equation}\label{d10e13.2}
	F>0.9955-0.246v_x,\qquad F>0.817,\qquad
	F>0.830\ \text{if }B\le0.31,\quad F>0.821\ \text{if }B\le0.4 .
\end{equation}
Indeed keeping the sign of $2v_x-v$ in the quadratic term gives
\[
8(0.9939-F)\le1.666v_x+
f(v)+0.001,\qquad
f(v)=0.437v^{3/2}+0.184v^2+0.268v^{5/2}-0.833v .
\]
The function $f$ is convex on the positive axis. At $0.5,0.903,1.263$ it is
respectively below $-0.16,-0.017,0.344$. Compare endpoints of both intervals and
use $v<0.903+0.296v_x$ to get $f(v)\le-0.017+0.300v_x$. For the other three
bounds use $C=0.44,0.31,0.4$ respectively in the final estimate of
\sect{d10s10}.
Split $B$ into intervals A and B given by $[0.25,0.30]$ and $(0.30,0.44)$
respectively. Use respectively $X=1.25,1.30$ and $B_1=0.30,0.44$. For the index
with maximal real part set $\alpha=\alpha_i,\ x=\Rea\alpha=1+B,\ y=|\alpha|^2$.
We have $X^2\le y\le2.16^2$. For fixed $B,D$ Table~\ref{ten:DF} gives lower
bounds on $xF-1$ and $2.16 F-1$. The last column gives the weight for the second
segment.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			D \;\text{range} & \text{group} & xF-1 \;\text{lower} & 2.16F-1 \;\text{lower} & \tau \\\midrule
			{}[0,1.25] & I & 0.148 & 0.857 & 1 \\
			{}[1.25,1.60] & II & 0.121 & 0.776 & 0.55 \\
			{}[1.60,1.95] & III & 0.094 & 0.764 & 0.40 \\
			{}[1.95,3.16] & IV & 0.0685 & 0.764 & 0.35 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Strict lower bounds on the first segment and weights for the second.}
	\label{ten:DF}
\end{table}

In interval B the first three bounds of column three improve to
$0.174,0.140,0.107$ respectively and the fourth to $0.0755$. For the first three
groups denote the upper endpoint by $D_1$ for the variable $D$. Use
$(1+B)(0.9955-0.246BD_1)-1$, a concave function of $B$, and compare the
endpoints. For column four use $B\le0.44$ for the first two groups and $F>0.817$
for the others.
For group IV in interval A, if $B\le0.2875$ use $(1+B)(0.9955-1.968 B^2)-1$ by
$D\le8B$ and again compare endpoints. If $B\ge0.2875$ use $1.2875\cdot0.830-1$.
In interval B split at $0.31,0.4$ and use respectively
$1.30\cdot0.830-1,\ 1.31\cdot0.821-1,\ 1.40\cdot0.817-1$.

\subsubsection{Weighted quadratic means}\label{d10s13.2}
Let $H=1-0.8x+0.16y,\ z=b+t(1/\alpha-b)$ and $0\le t\le1$. On the second segment
keep $1-\alpha z=(1-t)(1-b\alpha)$. Choose $j$ with $\Rea\alpha_j=1-D$. Since
$B>0$ this $j$ differs from $i$. Among the eight remaining squared moduli
multiply only the one indexed by $j$ by $\tau$ and apply the
arithmetic-geometric mean inequality. In place of~\eqref{d10e11.2} we obtain
\begin{equation}\label{d10e13.3}
	\sqrt y\, F-1\le\frac{16.02 H}{\sqrt\tau}
	\int_0^1(1-t)\big(Q(x,y,v;t)-H(1-t)^2/9
	-\mu |1-\alpha_j z|^2\big)^4\,dt ,
	\qquad \mu=(1-\tau)/9.
\end{equation}
Here $Q=1-2\Rea z+(1+v)|z|^2$.
For $\mu>0$ put $a=D-1>0$. Orthogonal projection gives
\begin{equation}\label{d10e13.4}
	|1-\alpha_j z|^2\ge
	(\Rea z/|z|+a|z|)^2
	\ge M(x,y,D;t):=1-(1-x^2/y)t+2a\Rea z+a^2|z|^2 .
\end{equation}
Indeed $(\Ima z)^2/|z|^2=(1-x^2/y)t^2/(y|z|^2)$ and
\[
y|z|^2-t=(1-t)\big(b^2y(1-t)+(2bx-1)t\big)\ge0,
\]
using $x\ge1.25$. For $\mu=0$ simply omit the $M$ terms.
Use \eqref{d10e13.4} in \eqref{d10e13.3}. In groups II to IV first increase $v$
to $0.903+0.296B_1 D$. Then
\[
\frac{\partial}{\partial D}(Q-\mu M)
=0.296 B_1|z|^2-2\mu\{\Rea z+(D-1)|z|^2\}\le0 .
\]
Indeed $\Rea z\ge x|z|^2$ since this holds at both endpoints and the difference
is concave in $t$. Also $2\mu(x+D-1)\ge0.15>0.296 B_1$. Thus decrease $D$ to the
lower endpoint $D_0$ of the group. Increase the resulting variance bound to $V$
as in Table~\ref{ten:V13}. In group I increase the variance bound using the
right endpoint $D=1.25$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			\text{case} & I & II & III & IV \\\midrule
			\text{A} & 1.014 & 1.014 & 1.046 & 1.077 \\
			\text{B} & 1.066 & 1.066 & 1.112 & 1.157 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters in the four ranges of $D$.}
	\label{ten:V13}
\end{table}

\subsubsection{Convexity and monotonicity at the endpoints}\label{d10s13.3}
Put $q=Q(x,y,V;t)-\mu M(x,y,D_0;t),\ C=(1-bx)^2,\ R=q-C(1-t)^2/9$. By $H\ge C$
and~\eqref{d10e13.3},
\begin{equation}\label{d10e13.5}
	\sqrt y F-1\le E(x,y)=\frac{16.02 H}{\sqrt\tau}
	\int_0^1(1-t)R^4\,dt .
\end{equation}
Let $a=D_0-1$ with $a=0$ in group I. Write $m=1+\mu a,\ N=1+V-\mu a^2$. Then
\[
q\ge1-\mu-2m\Rea z+N|z|^2
\ge1-\mu-m^2/N>0.32,
\]
since $m\le1.073,\ N\ge1.927,\ \mu<0.073$. Hence $R>0.29$.
For fixed $x$ we have $R=A(t)-L(t)/y$ where
\[
L(t)=2(0.6-0.4V)xt(1-t)+(2x-1-V)t^2+
\mu\big(x^2t+2axt+a^2(2bxt(1-t)+t^2)\big)\ge0 .
\]
Thus $2(\partial_y H)(\partial_y R)+H\partial_y^2R=2(0.8x-1)L(t)/y^3\ge0$, so
$E$ is convex in $y$ on $[x^2,2.16^2]$. By concavity of the left side
in~\eqref{d10e13.5} compare the endpoints for the actual fixed $x$.
Both $E(x,x^2)$ and $E(x,2.16^2)$ decrease with $x$. Thus on the right alone we
can decrease $x$ to $X$.
At $y=x^2$ we have $z=b+(1/x-b)t$ real, with $H=C,\ q=1-\mu-2mz+Nz^2$.
Differentiation gives
\begin{equation}\label{ten:deriv-x}
	\frac{\frac{d}{dx}(C R^4)}{2b(1-bx)R^3}
	=-q+\frac59 C(1-t)^2+
	\frac4{bx}(z-b)(m-Nz).
\end{equation}
The last term is at most $(m-bN)^2/(bxN)\le 0.303^2/(0.5\cdot1.927)<0.096$ and
$C\le0.25$, so the right side is negative.
At $y=2.16^2$ the quantity $Q(x,y,V;t)$ is nonincreasing with $x$ and
$M(x,y,D_0;t)$ is nondecreasing with $x$. Hence $\partial_x
R\le2b(1-bx)/9\le0.4/9$ and $H\le0.747$ so
\[
R^{-3}\partial_x(HR^4)\le-0.8R+4H\cdot0.4/9<0 .
\]

\subsubsection{Rational integrals}\label{d10s13.4}
Write $J=\int_0^1(1-t)(a_0+c t+e t^2)^4dt$. At both endpoints decrease $x$ to
$X$ and put $G=1-0.8X+0.16y$. Then decrease $C/9$ to $d=0.0277$ in A or $0.0255$
in B, increasing the integral. The resulting coefficients are
\begin{equation}\label{d10e13.6}
	\begin{split}
		&0.36+0.16V-\mu(1+ba)^2-d,\\
		&2(0.6-0.4V)(b-X/y)+\mu\big(1-X^2/y+2a(1+ba)(b-X/y)\big)+2d,\\
		&(1+V-\mu a^2)G/y-d .
	\end{split}
\end{equation}
Table~\ref{ten:weighted} bounds the three coefficients in
\eqref{d10e13.6} by $a_0,c,e$, respectively. Its last column
follows from \eqref{ten:J}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			\text{end} & \text{case} & \text{group} & a_0 & c & e & J \;\text{upper} \\\midrule
			\text{left} & \text{A} & I & 0.495 & -0.100 & 0.295 & 0.036 \\
			\text{left} & \text{B} & I & 0.506 & -0.077 & 0.257 & 0.040 \\
			\text{left} & \text{A} & II & 0.435 & -0.111 & 0.295 & 0.0215 \\
			\text{left} & \text{B} & II & 0.445 & -0.087 & 0.257 & 0.024 \\
			\text{left} & \text{A} & III & 0.398 & -0.129 & 0.296 & 0.0145 \\
			\text{left} & \text{B} & III & 0.411 & -0.099 & 0.260 & 0.0174 \\
			\text{left} & \text{A} & IV & 0.368 & -0.155 & 0.295 & 0.0098 \\
			\text{left} & \text{B} & IV & 0.383 & -0.119 & 0.261 & 0.0119 \\
			\text{right} & \text{both} & I & 0.506 & 0.107 & 0.295 & 0.070 \\
			\text{right} & \text{A} & II & 0.435 & 0.145 & 0.295 & 0.049 \\
			\text{right} & \text{B} & II & 0.445 & 0.129 & 0.288 & 0.0495 \\
			\text{right} & \text{A} & III & 0.398 & 0.162 & 0.296 & 0.0403 \\
			\text{right} & \text{B} & III & 0.411 & 0.144 & 0.291 & 0.0413 \\
			\text{right} & \text{both} & IV & 0.383 & 0.174 & 0.295 & 0.0375 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for the weighted integral in \eqref{d10e13.5}.}
	\label{ten:weighted}
\end{table}

Substitute into $16.02GJ/\sqrt\tau$, bounding $16.02/\sqrt{\tau}$ in the four
groups by $16.02,21.61,25.34,27.09$ respectively. At the left endpoints $G$
equals $0.25,0.2304$ in A and B respectively, giving upper bounds in the four
groups of
\[
\begin{array}{c|rrrr}
	&\mathrm I&\mathrm{II}&\mathrm{III}&\mathrm{IV}\\ \hline
	\text{A}&0.145&0.117&0.092&0.067\\
	\text{B}&0.148&0.120&0.102&0.075
\end{array}
\]
At the right endpoints $G$ is at most $0.747,0.707$ in A and B respectively, so
common upper bounds are
\[
0.838,\quad 0.758\ \text{(B) or}\ 0.792\ \text{(A)},
\quad 0.763,\quad 0.759 .
\]
For the right endpoint in II, interval A, also use $v_x\le0.30\cdot1.60$
and~\eqref{d10e13.2} to get $2.16F-1>0.89$. Elsewhere the lower bounds from
\sect{d10s13.1} apply directly. In each case the left side exceeds the upper
bound on the right, a contradiction proving~\eqref{d10e13.1}.

\subsection{The cubic moment and convexity in the parameter}\label{d10s14}
It remains to exclude
\begin{equation}\label{d10e14.1}
	0.05\le B\le 0.14,
\end{equation}
In view of \eqref{d10e12.1}, excluding \eqref{d10e14.1} will give $B>0.14$.

\subsubsection{A one-sided cubic moment estimate}\label{d10s14.1}
Assume~\eqref{d10e14.1}. By $-8B\le X_i\le B$, $v_x\le8B^2\le0.1568$. From
\eqref{d10e8.1}, \eqref{d10e8.5} and \eqref{d10e6.3} we obtain
\[
v<0.74+6.96B^2\le0.876416,\quad
L:=\max_{1\le i\le 9}|\alpha_i|\le\frac{1}{0.52(0.977+0.054v-0.279v_x)} .
\]
Use the two ranges in Table~\ref{ten:ranges}. The last two columns give upper bounds.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccc}\toprule
			\text{range} & V & L^2 & M\ge\max_{1\le i\le 9}|Y_i| \\\midrule
			v\le0.70 & 0.70 & 3.68+18B^2 & 1.81+1.6B \\
			v>0.70 & 0.74+6.96B^2 & 3.60+18B^2 & 1.78+1.6B \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Modulus and imaginary part bounds for $0.05\le B\le0.14$.}
	\label{ten:ranges}
\end{table}

For column three decrease $v$ to $0.50,0.70$ respectively and increase $v_x$ to
$8B^2$. For the resulting convex function of $B^2$ compare zero and $0.14^2$.
For column four use $Y_i^2\le L^2-(1-8B)_+^2$, square and compare quadratics
separately for $B\le1/8$ and $B\ge1/8$. In particular $L^2<4.05$.
Write $\mathbb E$ for the average over the nine indices. For
$\delta=X+iY=\alpha-1$ we have
\begin{equation}\label{d10e14.2}
    \mathbb E\Rea\delta^3
    =4\mathbb EX^3+6v_x-3\mathbb E(X|\alpha|^2)
    \le4Bv_x-4v_x^2/B+6v_x+3B(L^2-1-v),
\end{equation}
using $\mathbb E(B-X)(X+v_x/B)^2\ge0$ and $\mathbb E((B-X)|\alpha|^2)\le BL^2$.
Estimate the cubic term of the first integral by~\eqref{d10e14.2} to get
\begin{equation}\label{d10e14.3}
	\begin{split}
		8(10\Rea p(0.4)-0.9939)
		&\ge 0.833v-0.184v^2-0.268v^{5/2}-0.002\\
		&\qquad -0.5295B(L^2-1-v)
		-(2.725+0.706B)v_x+0.706v_x^2/B .
	\end{split}
\end{equation}
To control the rounding error in \eqref{d10e14.3}, first
cap the upper bound in \eqref{d10e14.2} at $2.475v^{3/2}$,
as in \sect{d10s10}. After rounding the coefficients, remove
the cap. The term $-0.002$ accounts for the rounding error.
The expression $-(2.725+0.706B)v_x+0.706v_x^2/B$ decreases
for $0\le v_x\le8B^2$ and $B\le0.14$, so we may put $v_x=8B^2$.
The function $0.833v-0.184v^2-0.268v^{5/2}$ is concave.
Evaluating it at the endpoints of $[0.5,0.7]$ and $[0.7,0.877]$
gives lower bounds of $0.323$ and $0.383$, respectively.
Substituting the corresponding values of $L^2$ from
Table~\ref{ten:ranges} into \eqref{d10e14.3} now gives
\begin{equation}\label{d10e14.4}
	10\Rea p(0.4)>f(B):=a-cB-2.725B^2+3.75B^3,\quad
	(a,c)=
	\begin{cases}
		(1.034,0.145)&v\le0.70,\\
		(1.0415,0.126)&v>0.70 .
	\end{cases}
\end{equation}

When $v>0.70,\ B\le0.06$ we may add $0.005$ to the right of~\eqref{d10e14.4}.
Indeed $v_x\le0.0288,\ |X_i|\le0.48,\ Y_i^2\le3.60+18\cdot0.06^2-0.52^2<3.395$.
The quartic identity of \sect{d10s12.1} gives
\[
\Rea e_4\ge10.125v^2-(81\cdot0.0288+2.25\cdot3.395)v
\ge10.125v^2-9.98v .
\]
Since the lower bound is negative and $8T_4/\binom94\le0.02337$, replace
$-0.184v^2$ in~\eqref{d10e14.3} by $0.236v^2-0.234v$. The gain exceeds $0.04$.

\subsubsection{The argument on the real axis}\label{d10s14.2}
Put $F=10\Rea p(0.5)$. Fix $0.4\le s\le0.5,\ k=s/(1-(1+B)s)$. As in
\sect{d10s12.2} the continuous argument of $p'(s)$, denoted by $\phi$, satisfies
\[
\left|\phi+\sum_{i=1}^9\arctan(kY_i)\right|
\le 4.5 Bk .
\]
Let $E(T)=\inf_{a\in\R}\max_{|t|\le T}|\arctan t-at|$. We have
\[
E(T)\le\max(0.095,T/8-0.080).
\]
Indeed at $T=1.4$ take $a=0.745$ and compare $1.4$ and $\sqrt{1/0.745-1}$ to get
$E(1.4)<0.095$. Use the alternating series in $\arctan
t=\pi/4+\arctan((t-1)/(t+1))$. Also, by concavity of the arctangent on the
positive axis,
\[
E(T)=\max_{0\le h\le1}
\frac{\arctan(hT)-h\arctan T}{1+h}.
\]
Indeed an allowed error $e$ requires $a\le(\arctan T+e)/T$ at the endpoint. With
equality there, concavity gives the lower error bound $-e$ and the upper bound
$e$ is equivalent to requiring that each displayed term be at most $e$. The
derivative of each term on the right with respect to $T$ is
\[
\frac{h(1-h)T^2}{(1+h^2 T^2)(1+T^2)}
\le\frac{h(1-h)}{(1+h)^2}\le1/8.
\]
Start at $1.4$ to obtain the estimate.
Since $\sum_{i=1}^9Y_i=0,\ k\le1/0.86$ we have
\[
|\phi|\le9E(Mk)+4.5 B k,\qquad
\Rea p'(s)\ge-|p'(s)|(A k-2.29)_+,\qquad A=1.125M+4.5B .
\]
Here $9\cdot0.095+4.5B k<\pi/2$ and $2.29<\pi/2+0.72$. The quadratic mean gives
$|p'(s)|\le(1-2s+(1+V)s^2)^{9/2}\le(0.36+0.16V)^{9/2}$. Thus
\begin{equation}\label{d10e14.5}
	F>f(B)-\ell(B),\qquad
	\ell(B)=10(0.36+0.16V)^{9/2}\int_{0.4}^{0.5}(A k-2.29)_+\,ds .
\end{equation}
For $v>0.70$ and $B\le0.06$ we may add $0.005$ to the right of~\eqref{d10e14.5}.
The function $\ell$ is nonnegative, increasing and convex, since products of
nonnegative increasing convex functions are convex. Write
$k_0=k(0.4),\ k_1=k(0.5)$. Bound $k(s)$ by its chord and take the triangular
area under the positive part of the line to get
\begin{equation}\label{ten:ell}
	\ell(B)\le(0.36+0.16V)^{9/2}
	\frac{(Ak_1-2.29)_+^2}{2A(k_1-k_0)}.
\end{equation}
Substitution in \eqref{ten:ell} gives Table~\ref{ten:elltable}.
The blank entry is unused.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccc}\toprule
			B & 0.05 & 0.06 & 0.14 \\\midrule
			v\le0.70 & 0.0008 & {} & 0.0173 \\
			v>0.70 & 0.0006 & 0.0014 & 0.0206 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for $\ell(B)$ on the first segment.}
	\label{ten:elltable}
\end{table}

By \eqref{d10e14.4} and Table~\ref{ten:elltable}, $F>0.950$.
Moreover,
\[
(1+B)(f(B)-\ell(B))-1
\]
is concave since $(1+B)f(B)$ has negative second derivative on this interval.
For the lower variance range, endpoint comparison gives $(1+B)F-1>0.070$. In the
higher range at $0.05,0.06,0.14$, including the improvement at $0.05$, the lower
bounds exceed $0.084,0.084,0.094$ respectively. Retain the improvement
throughout $[0.05,0.06]$ and omit it on $[0.06,0.14]$.

\subsubsection{Endpoints on the second segment}\label{d10s14.3}
Choose $x=\Rea\alpha=1+B,\ y=|\alpha|^2$, so $x^2\le y\le4.05$. Put
$G=1-x+y/4,\ C=(1-x/2)^2$. Integrating as in \sect{d10s12.3} and using $G\ge C$
gives
\[
\sqrt y F-1\le 16.02G\int_0^1(1-t)R^4\,dt ,
\]
where
\[
R=\frac{1+V}4+(1-V)(1/2-x/y)t+
(1+V)Gt^2/y-C(1-t)^2/9 .
\]
The right side is convex in $y$ as $R$ is positive of the form $D(t)-L(t)/y$
with $L(t)=(1-V)xt+(1+V)(x-1)t^2\ge0$ and $1-x\le0$.
At $y=4.05$ increase $V$ to $0.877$ and decrease $x$ to $1.05$, decreasing the
subtracted $C/9$ directly to $0.020$. We get
$G\le0.963,\ R\le0.450+0.070t+0.427t^2$, and the corresponding fourth power
integral is below $0.056$, so
\[
16.02\cdot0.963\cdot0.056 < 0.950\sqrt{4.05}-1.
\]

At $y=x^2$ put $z=0.5+(0.5/x)(1-B)t$. We have
$G=C,\ R=q-C(1-t)^2/9,\ q=1-2z+(1+V)z^2$. For $V=0.70$ the right side decreases
with $B$. Indeed
\[
\frac{(C R^4)'}{\sqrt C R^3}
=-q+\frac59 C(1-t)^2+\frac{8}{x}(z-0.5)(1-1.7z)<0,
\]
where primes denote derivatives in $B$. Completing the square bounds the last
term by $2\cdot0.15^2/(1.7x)$, and $q\ge0.70/1.70$.
For $V=0.74+6.96B^2$ the function $C R^4$ is convex in $B$. It suffices to show
convexity of the positive function $\sqrt{1-B}\,R$. Its second derivative
divided by $\sqrt{1-B}$ is
\[
q''-\frac{q'}{1-B}-\frac{q}{4(1-B)^2}
-\frac5{48}(1-t)^2 .
\]
Put $S=1+V,\ z'=-t/(1+B)^2,\ z''=-2z'/(1+B)$. Since $|z'|\le z/(1+B)$, terms
containing $S',S''$ sum to at least
\[
13.92\left(1-\frac{4B}{1+B}-\frac{B}{1-B}\right)z^2
\ge4.8z^2 .
\]
Of the remaining terms $2S(z')^2\ge0$ and
\[
2(Sz-1)(z''-z'/(1-B))\ge-0.8z
\]
by $Sz-1\ge-0.13$. Since $0.5\le z\le1,\ q\le1$, the total lower bound is
$4.8z^2-0.8z-0.34-5/48>0$, proving convexity.
It remains to check the four rows of Table~\ref{ten:lowJ}. Use $(a,c,e)$ as
coefficientwise upper bounds for $R$ at the left endpoint. Put
$J=\int_0^1(1-t)(a+ct+et^2)^4dt$, using \eqref{ten:J}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			V & B & a & c & e & J \;\text{upper} \\\midrule
			0.70 & 0.05 & 0.400 & -0.085 & 0.323 & 0.0185 \\
			0.74+6.96B^2 & 0.05 & 0.415 & -0.059 & 0.335 & 0.023 \\
			0.74+6.96B^2 & 0.06 & 0.417 & -0.054 & 0.323 & 0.0235 \\
			0.74+6.96B^2 & 0.14 & 0.449 & -0.005 & 0.247 & 0.031 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for $J$ at the left endpoint when $0.05\le B\le0.14$.}
	\label{ten:lowJ}
\end{table}

The upper bounds on $16.02 C J$ are respectively $0.067,0.084,0.084,0.092$, each
strictly below the corresponding lower bound in \sect{d10s14.2}. Use
monotonicity for the lower variance range. For the higher range use convexity of
the right side and concavity of the lower bound on the left on each of the two
intervals. Convexity in $y$ then gives the contradiction.
We have excluded \eqref{d10e14.1}. Together with \eqref{d10e12.1}
and \eqref{d10e13.1}, this gives $0.14<B<1/4$. Since $a\ne0$
by \eqref{ten:scaled}, the second row of
\eqref{intro:windows} follows.\hfill$\square$

\subsection{Proof of Lemma~\ref{intro:comparison} for \texorpdfstring{$n=10$}{n=10}}\label{d10s15}
In the normalization \eqref{ten:meanscale}, the two segments
in \eqref{intro:split} meet at $b=2/5$. Suppose that
\eqref{intro:gap} fails for every $i$. Since
$\Rea p(b)\le |p(b)|$ and the critical points are $1/\alpha_i$,
multiplication by $10|\alpha_i|$ gives
\begin{equation}\label{ten:failure}
	10|\alpha_i|\Rea p(b)-1
	\le 10|\alpha_i|\,|p(1/\alpha_i)-p(b)|
	\qquad(1\le i\le9).
\end{equation}
Choose $\alpha=\alpha_i$ with maximal real part. By
\eqref{intro:windows}, \eqref{ten:BD}, \eqref{ten:v},
\eqref{d10e8.1} and \eqref{ten:linear}, we may work on the
closed interval for $B$ in
\begin{equation}\label{ten:window}
	\begin{gathered}
		0.14\le B\le0.25,\quad x=1+B,\quad s=v_x/B,\quad 0\le s\le D\le 8B,\\
		0.5<v<\min(0.74+0.87Bs,0.903+0.296Bs).
	\end{gathered}
\end{equation}
We will bound the two sides of \eqref{ten:failure} separately.
For fixed $B,s,v$ the comparison reduces to $y=x^2$ and $y=2.16^2$,
where $y=|\alpha|^2$.

\subsubsection{First segment}\label{d10s15.1}
Put $b=0.4,\ F=10\Rea p(b),\ L=\max_{1\le i\le 9}|\alpha_i|$. By \sect{d10s13.1}
and~\eqref{d10e14.3}, where the cubic moment estimate applies for every positive
$B$,
\begin{equation}\label{d10e15.1}
	\begin{split}
		F&>0.9955-0.246Bs,\\
		8(F-0.9939)&\ge
		0.833v-0.184v^2-0.268v^{5/2}-0.002\\
		&\qquad -B\left(0.5295(L^2-1-v)+(2.725+0.706B)s-0.706s^2\right).
	\end{split}
\end{equation}
We have $L\le2.16$ and for $Bs\le 0.30$ we can also use $L\le
1/(0.52(0.977+0.054v-0.279Bs))$ by \eqref{d10e6.3} and \eqref{d10e8.5}. Since
$v\le1.051$, the first three terms on the second line sum to more than $0.323$
by concavity and comparison of endpoints. To bound the quadratic in $s$ in the
last parentheses on $0\le s\le 2$, increase $B$ to $0.25$ and then $s$ to two.
Thus using $L^2-1-v<3.166$ we have
\begin{equation}\label{ten:Fmin}
	F>0.888,\qquad B\le0.2\Longrightarrow F>0.922.
\end{equation}
For the second inequality in \eqref{ten:Fmin}, use $B\le0.20$
and $s\le8B\le1.60$ in \eqref{d10e15.1}.

\subsubsection{Weights on the second segment}\label{d10s15.2}
Choose $\alpha$ with maximal real part, put $y=|\alpha|^2,\ H=1-0.8x+0.16y,\ C=(1-bx)^2,\ z=b+(1/\alpha-b)t$ and use
\begin{equation}\label{ten:tau}
	\begin{array}{c|ccc}
		s &[0,0.8]&[0.8,1.2]&[1.2,2]\\ \hline
		\tau &1&0.64&0.55
	\end{array}
	\qquad \mu=(1-\tau)/9,\qquad a=s-1.
\end{equation}
Either choice applies at shared endpoints. For $\alpha_j$ with minimal real part we have
\begin{equation}\label{d10e15.2}
	|1-\alpha_j z|^2
	\ge(\Rea z/|z|+a|z|)^2
	\ge M=1-1.10(1-x^2/y)t+2a\Rea z+a^2|z|^2 .
\end{equation}
The first step holds even for $a<0$ since $\Rea z\ge x|z|^2$ and $D\ge s$. The
second follows from
\[
y|z|^2\ge(bx(1-t)+t)^2\ge 2bxt\ge t/1.10
\]
where the second inequality uses $2bx\le1$ and
$(bx(1-t)+t)^2-2bxt=b^2x^2(1-t)^2+(1-2bx)t^2$.
Take $v\le V\le1.051$ and set
\[
R=1-2\Rea z+(1+V)|z|^2-\mu M-C(1-t)^2/9 .
\]
Among the eight remaining squared moduli multiply only that indexed by $j$ by
$\tau$ and take the arithmetic mean. Since $H\ge C$, \eqref{d10e15.2} and
\eqref{ten:failure} give
\begin{equation}\label{d10e15.3}
	\sqrt y\,F-1\le E(y)=
	\frac{16.02}{\sqrt\tau} H\int_0^1(1-t)R^4dt .
\end{equation}
For every $x^2\le y\le2.16^2$ we have
\[
R\ge 1-\mu-\frac{(1+\mu a)^2}{1+V-\mu a^2}-C/9>0 .
\]
For $\mu>0$ we have $a\ge-0.2$, so
\[
M\ge (1-0.4b)(1-t)+t\big(-0.10+(1.10x^2-0.4x)/y\big)>0 .
\]

\subsubsection{Reduction to the endpoints}\label{d10s15.3}
Even when $1-0.8x$ is nonnegative, the right side minus the left is convex. Fix
$t$, write $R=A(t)-J_0(t)/y$ and set $h=1-0.8x$. Differentiate in $y$ and
complete the square to get
\[
(H R^4)''
=\frac{4R^2}{y^2}\left(3H(J_0/y)^2-2Rh J_0/y\right)
\ge-\frac{4h^2}{3H y^2}R^4 .
\]
Thus for $\big(E(y)-\sqrt y F\big)''\ge0$ it suffices to show
\[
\frac{16.02}{\sqrt\tau}\int_0^1(1-t)R^4dt
\le\frac{3HF\sqrt y}{16h^2}
\]
No comparison is needed for $h=0$. By $M\ge0$ and convexity of $1-2\Rea
z+(1+V)|z|^2$ in $t$ with endpoint values at most $0.53,1$ respectively, the
left side is below $21.61\int_0^1(1-t)(0.6+0.4t)^4dt<4$. By
$H\ge0.25,\ h\le0.088,\ F>0.888,\ \sqrt y\ge1.14$ the right side exceeds six.

\subsubsection{The right endpoint}\label{d10s15.4}
At $y=2.16^2$, if $s\ge1.2$, first take $V=0.903+0.296Bs$, then decrease $s$ to
$1.2$ since
\[
\partial_s R=0.296B|z|^2-2\mu\{\Rea z+(s-1)|z|^2\}\le0 .
\]
In Table~\ref{ten:right} A means $B\le0.2$ and B means $B\ge0.2$. Use the
respective lower bounds $x_0=1.14,1.20$. Increase the upper variance bound to
$V$ as indicated. Decrease $x$ to $x_0$ only in $H$ and $1-2\Rea z+(1+V)|z|^2$.
Reduce $C/9$ to $0.0277$. In the second group use $M\ge0.84-0.794t$ since $\Rea
z\le0.4,\ 1.10(1-1.14^2/2.16^2)<0.794$. In the third use $M\ge1.16-0.857t$ since
$a=0.20$ and $\Rea z\ge0.4(1-t)+1.14t/2.16^2$. Use $a_0+ct+et^2$ to bound $R$,
and put $J=\int_0^1(1-t)(a_0+ct+et^2)^4dt$. Use \eqref{ten:J} for the last
column.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			s & \text{case} & V & a_0 & c & e & J \;\text{upper} \\\midrule
			{}[0,0.8] & \text{both}\;,\;\text{take}\; x_0=1.14 & 0.914 & 0.480 & 0.129 & 0.316 & 0.067 \\
			{}[0.8,1.2] & \text{A} & 0.949 & 0.451 & 0.156 & 0.322 & 0.060 \\
			{}[0.8,1.2] & \text{B} & 0.992 & 0.458 & 0.146 & 0.309 & 0.060 \\
			{}[1.2,2] & \text{A} & 0.975 & 0.431 & 0.164 & 0.326 & 0.054 \\
			{}[1.2,2] & \text{B} & 0.992 & 0.434 & 0.157 & 0.309 & 0.053 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds at $y=2.16^2$ in \eqref{d10e15.3}.}
	\label{ten:right}
\end{table}

In rows one, two and four $H<0.835$ and in rows three and five $H<0.787$. Thus
the right sides of~\eqref{d10e15.3} are respectively below
$0.897,1.004,0.946,0.975,0.902$. For the first three rows use
$v_x\le0.20,0.24,0.30$ respectively in the first inequality of~\eqref{d10e15.1}.
For rows four and five use \eqref{ten:Fmin}, which gives $F>0.922$ and
$F>0.888$, respectively. In all cases $2.16F-1>E(2.16^2)$.

\subsubsection{The necessary condition at the left endpoint}\label{d10s15.5}
By \sect{d10s15.3} the difference $E(y)-\sqrt y F+1$ is
convex. Since it is negative at $y=2.16^2$ by \sect{d10s15.4},
\eqref{d10e15.3} requires a nonnegative value at $y=x^2$.
At this endpoint $z=0.4+(1/x-0.4)t$ is real and
$M=(1+(s-1)z)^2$. Choose $V=v$ in \eqref{d10e15.3}.
The right endpoint was excluded using an upper bound on $V$,
so the exclusion holds for $V=v$ as well. Thus
\begin{equation}\label{ten:left}
	\begin{aligned}
		(1+B)F-1&\le \frac{16.02(1-0.4(1+B))^2}{\sqrt\tau}
		\int_0^1(1-t)R(t)^4\,dt,\\
		R(t)&=1-2z+(1+v)z^2-\mu(1+(s-1)z)^2
		-\frac{(1-0.4(1+B))^2}{9}(1-t)^2.
	\end{aligned}
\end{equation}
In \eqref{ten:left} we can enlarge $v$ in $R(t)$ independently
of the value of $v$ used to estimate $F$.

\subsection{Excluding the last real endpoint}\label{d10s16}
We show that \eqref{ten:left} is impossible over the full range
\eqref{ten:window}. Keep $\tau$ and $\mu$ from \eqref{ten:tau}
and put
\[
w=1/x,\quad z=b+(w-b)t,\quad C=(1-bx)^2,\quad F=10\Rea p(b).
\]
In this notation \eqref{ten:left} reads
\begin{equation}\label{ten:CK}
	x F-1\le C K,\qquad K=\frac{16.02}{\sqrt\tau}
	\int_0^1(1-t)R^4\,dt ,
\end{equation}
where
\begin{equation}\label{d10e16.1}
	R=1-2z+(1+v)z^2-\mu(1+(s-1)z)^2-C(1-t)^2/9 .
\end{equation}
The lower bound for $R$ in \sect{d10s15.2} shows that
$R>0$ in \eqref{d10e16.1}. Thus an upper bound on $R$ gives
an upper bound on $K$.

\subsubsection{The left side}\label{d10s16.1}
With $L=\max_{1\le i\le 9}|\alpha_i|$ set
\[
U(v)=0.833v-0.184v^2-0.268v^{5/2},\qquad
T(B,s)=(2.725+0.706B)s-0.706s^2.
\]
The cubic moment estimate gives
\begin{equation}\label{d10e16.2}
	8(F-0.9939)\ge U(v)-0.002-B\big(0.5295(L^2-1-v)+T(B,s)\big).
\end{equation}
On $0\le s\le8B$ the function $T$ increases with $s$ since $2.725-10.59B>0$. The
function $U$ is concave. Comparing endpoints gives
\[
\begin{array}{c|cc}
	& 0.5\le v\le0.70& 0.70\le v\le1.051\\ \hline
	U(v)\text{ lower bound}&0.323&0.360\\
	0.5295(L^2-1-v)\text{ upper bound}&1.677&1.571
\end{array}
\]
using $L\le2.16$. Increase $s$ to $8B$ to obtain
\[
xF-1>c+(1+c-d)B-(2.725+d)B^2+2.217B^3+4.942B^4.
\]
The two columns use $(c,d)=(0.034,0.210),(0.0386,0.1964)$ respectively. Both
lower bounds increase on $[0.14,0.25]$. Indeed in their derivatives use the
tangent to $6.651B^2+19.768B^3$ at $0.22$ to see positivity. Thus
\begin{equation}\label{d10e16.3}
    v\le0.70 \ \Longrightarrow\ xF-1>0.099,
    \qquad v>0.70,\quad B\ge0.18 \ \Longrightarrow\ xF-1>0.113 .
\end{equation}
For $v>0.70,\ v_x=Bs\le0.30$ we also have
\begin{equation}\label{d10e16.4}
	xF-1>
	(1+B)\left(1.041-\frac B8
	\left[1.007+(2.725+1.898B)s-0.706s^2\right]\right)-1 .
\end{equation}
Indeed $v\le0.9918$ so $U(v)>0.38$. Radial integration gives
\[
L^2\le\frac{1}{0.52^2(1.0148-0.279v_x)^2}
\le3.60+2.25v_x ,
\]
using convexity at $v_x=0,0.30$ for the last step. Substitute
into~\eqref{d10e16.2} to get~\eqref{d10e16.4}.

\subsubsection{Variance at most seven tenths}\label{d10s16.2}
Put $q=1-2z+1.7z^2,\ R_0=q-C(1-t)^2/9$. On $b\le z\le1/1.14$ we have $R_0\le
q<0.56$. For $\tau=0.64$ we have $1+(s-1)z\ge0.8$. For $\tau=0.55$ this factor
is at least one. Hence
\[
R^4/\sqrt\tau\le1.04 R_0^4 .
\]
It suffices to compare $1.25(1-0.04\cdot0.8^2/0.56)^4$ and
$(1-0.05/0.56)^4/\sqrt{0.55}$.
For each $t$ the function $C R_0^4$ decreases with $x$. By \eqref{ten:deriv-x}
the derivative has the sign of
\[
-q+\tfrac59 C(1-t)^2+\tfrac4{bx}(z-b)(1-1.7z).
\]
The last term is at most $0.32^2/(1.7bx)$ and $C\le0.296,\ q\ge 0.7/1.7$,
proving negativity. Take $x=1.14$ to obtain
\[
R_0\le0.440-0.201t+0.355t^2,\qquad
\int_0^1(1-t)(0.440-0.201t+0.355t^2)^4dt<0.0181 .
\]
Thus $CK<16.02\cdot0.296\cdot1.04\cdot0.0181<0.090$ contradicting~\eqref{d10e16.3}.

\subsubsection{Intervals for larger variance}\label{d10s16.3}
Table~\ref{ten:CKlower} gives lower bounds on $xF-1$. The last two columns
correspond to the left and right endpoints for $B$. Interpolate linearly in $B$
between them. Either row applies in an overlap.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			\text{row} & s & B & \text{left} & \text{right} \\\midrule
			1 & [0,0.8] & [0.14,0.25] & 0.127 & 0.179 \\
			2 & [0.8,1.2] & [0.14,0.25] & 0.114 & 0.150 \\
			3 & [1.2,1.45] & [0.15,0.20] & 0.113 & 0.128 \\
			4 & [1.2,1.45] & [0.20,0.25] & 0.120 & 0.120 \\
			5 & [1.45,2] & [0.18,0.25] & 0.113 & 0.113 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Strict lower bounds for $xF-1$ when $v>0.70$.}
	\label{ten:CKlower}
\end{table}

For the first three rows use~\eqref{d10e16.4} and increase $s$ to the right
endpoint of each row. The resulting lower bound is concave in $B$. The quadratic
inside the brackets increases on $0\le s\le1.45$. In row four $v\le1.011$, so
$U(v)>0.37$. By~\eqref{d10e16.2},
\[
xF-1>(1+B)
\left(1.0399-\frac B8[1.571+T(B,1.45)]\right)-1 .
\]
Again use concavity at the endpoints. Row five uses~\eqref{d10e16.3}. The left
endpoints for $B$ in rows three and five follow from $s\le8B$.

\subsubsection{Convexity in the reciprocal variable}\label{d10s16.4}
Increase $R$ in each row to
\begin{equation}\label{d10e16.5}
	\widehat R=1-\mu-2(1+\mu a)z+
	(1+V-\nu)z^2-C(1-t)^2/9,
\end{equation}
with the parameters in Table~\ref{ten:nu}. In row two take $u=0.8,1.2$
respectively and use the larger integral.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccc}\toprule
			\text{row} & V & a & \nu \\\midrule
			1 & 0.74+0.696B & 0 & 0 \\
			2 & 0.74+0.87u B & u-1 & 0 \\
			3 & 0.7075+1.2615B & 0.20 & 0.002 \\
			4 & 0.903+0.3552B & 0.20 & 0.002 \\
			5 & 0.903+0.4292B & 0.45 & 0.010125 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters of $\widehat R$ in \eqref{d10e16.5}.}
	\label{ten:nu}
\end{table}

The first row uses the upper bound on $v$. In row two use $v\le0.74+0.87Bs$ and
omit $(s-1)^2 z^2$ in the subtracted square. The resulting expression is affine
in $s$ and the fourth power of its positive part is convex, so use the larger
endpoint integral.
In row three first use $v=0.74+0.87Bs$ as an upper bound. At $s=1.2$ take the
tangent to the negative square in $R$. Relative to $s=1.2$ the increase is at
most
\[
(s-1.2) z^2\big(0.87B-0.1(1/z+0.2)\big)
\le 0.25z^2(0.87B-0.13).
\]
Since $z\le1/1.15,\ B\ge0.15$ the right side is nonnegative. Include it in the
coefficient of $z^2$ for row three. Rows four and five use $v=0.903+0.296Bs$ as
upper bound. The result decreases in $s$ since $0.296B<0.10(1/z+s-1)$.
Substitute the respective left endpoints.
Write $V=\alpha+\beta B$. For fixed $t$, the right-hand side of
\eqref{d10e16.5} is convex in $w=1/(1+B)$. Indeed,
$z=b(1-t)+wt$ is affine in $w$, and
\[
(1+V-\nu)z^2=(1+\alpha-\beta-\nu)z^2+\beta z^2/w .
\]
The coefficient $1+\alpha-\beta-\nu$ is positive in every row.
Both summands are convex, since $(z^2/w)''=2b^2(1-t)^2/w^3\ge0$.
Finally $C=(1-b/w)^2$ has second derivative $2b(3b-2w)/w^4<0$. Thus
\[
\widehat K=\frac{16.02}{\sqrt\tau}
\int_0^1 (1-t)(\widehat R_+)^4 dt
\]
is convex in $w$, as is the maximum of the two such functions in row two.

\subsubsection{Rational comparisons}\label{d10s16.5}
For every row of \sect{d10s16.3} take $B$ at its two endpoints. Put $l=w-b$ and
bound the three coefficients in~\eqref{d10e16.5},
\[
1-\mu-2(1+\mu a)b+(1+V-\nu)b^2-C/9,\quad
2l((1+V-\nu)b-1-\mu a)+2C/9,\quad (1+V-\nu)l^2-C/9
\]
by $A,D,T$, respectively. Each quadratic $A+Dt+Tt^2$ is
positive on $[0,1]$. Formula \eqref{ten:J} with
$(a,c,e)=(A,D,T)$ gives the column for $J$ in
Table~\ref{ten:last}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			\text{row} & \text{end} & A & D & T & J \;\text{upper} & \widehat K \;\text{upper} \\\midrule
			1 & \text{left} & 0.462 & -0.187 & 0.386 & 0.0243 & 0.390 \\
			1 & \text{right} & 0.479 & -0.131 & 0.279 & 0.0280 & 0.450 \\
			2 & \text{left}\;,u=0.8 & 0.428 & -0.179 & 0.386 & 0.0187 & 0.376 \\
			2 & \text{left}\;,u=1.2 & 0.423 & -0.176 & 0.397 & 0.0187 & 0.376 \\
			2 & \text{right}\;,\;\text{both} & 0.447 & -0.110 & 0.293 & 0.0234 & 0.470 \\
			3 & \text{left} & 0.413 & -0.171 & 0.386 & 0.0170 & 0.368 \\
			3 & \text{right} & 0.426 & -0.136 & 0.338 & 0.0196 & 0.424 \\
			4 & \text{left} & 0.428 & -0.131 & 0.341 & 0.0203 & 0.439 \\
			4 & \text{right} & 0.433 & -0.115 & 0.291 & 0.0203 & 0.439 \\
			5 & \text{left} & 0.417 & -0.147 & 0.364 & 0.0185 & 0.400 \\
			5 & \text{right} & 0.425 & -0.122 & 0.293 & 0.0185 & 0.400 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Endpoint bounds for $J$ and $\widehat K$ when $v>0.70$.}
	\label{ten:last}
\end{table}

Write the endpoints for $B$ in a row of Table~\ref{ten:CKlower} as $B_0,B_1$ and
the corresponding entries in the last column of Table~\ref{ten:last} as
$k_0,k_1$ with $k_1\ge k_0$. Let $\theta=(B-B_0)/(B_1-B_0)$. By convexity in $w$
and monotonicity of $C$,
\begin{equation}\label{ten:CKupper}
	CK\le C(B_0)
	\left(k_0+\theta\,\frac{1+B_1}{1+B_0}(k_1-k_0)\right).
\end{equation}
Indeed in interpolation with respect to $w$ the right endpoint has weight
$\theta(1+B_1)/(1+B)$. The final bound is affine in $B$. For $\theta=0,1$ the
five rows have upper bounds at most
\[
(0.116,0.136),\quad(0.112,0.142),\quad(0.108,0.125),\quad
(0.119,0.119),\quad(0.112,0.112).
\]
In each row, both endpoint values of the affine upper bound
in \eqref{ten:CKupper} are at most the corresponding entries
in Table~\ref{ten:CKlower}. The entries in Table~\ref{ten:CKlower} are strict
lower bounds for $xF-1$. Linear interpolation therefore gives
$CK<xF-1$ on every row, contrary to \eqref{ten:CK}. The case
$v\le0.70$ was excluded in \sect{d10s16.2}. We conclude that
\eqref{ten:failure} cannot hold for every $i$, which proves
\eqref{intro:gap} for $n=10$.\hfill$\square$

\section{\texorpdfstring{$n=11$}{n=11}. The critical radii and Poisson kernels}\label{deg11.1}
\noindent\textit{Proof of Lemma~\ref{intro:ranges} for $n=11$.}
Assume \eqref{bad} for $n=11$ and suppose that at least two
critical points are distinct. We keep the inverse normalization of
\sect{sec:notation}. To estimate $W_2$ we need upper bounds on
$u_{(1)},\ldots,u_{(7)}$. For the first five it suffices to estimate
$G(0)$ in the disk centered at a critical point. For the sixth and
seventh we integrate a bound on the derivative along a radius.

\subsection{The second and third critical radii}\label{d11s1}
We use only $11|p(\zeta_1)|\le|\zeta_1|$ to prove
\begin{equation}\label{d11e1.1}
	|\zeta_1|>0.70|\zeta_2|,\qquad |\zeta_1|>0.655|\zeta_3| .
\end{equation}
Use $n=11$ in \eqref{rad:choices}--\eqref{rad:h}.

\subsubsection{Second radius}\label{d11s1.1}
The argument in \eqref{rad:zero}--\eqref{rad:lower} excludes
zeros of $h$ for $|z|\le0.70$. For $|u|=1$, formulas
\eqref{rad:modulus} and \eqref{rad:bernstein} with $d=9$ give
the following lower bounds on the six intervals of \eqref{rad:mesh},
in the order listed there,
\begin{equation}\label{d11e1.2}
	|h(0.70u)|^2-1>
	\begin{cases}
		0.869 & 0\le X\le1,\\
		0.725 & 1\le X\le1.3,\\
		0.348 & 1.3\le X\le1.5,\\
		0.057 & 1.5\le X\le1.7,\\
		0.047 & 1.7\le X\le2,\\
		1.758 & 2\le X\le4.
	\end{cases}
\end{equation}
By \eqref{d11e1.2} the maximum of $|1/h|$ on the closed disk
is less than one. Lemma~\ref{walsh} applied to \eqref{rad:polar}
therefore gives $|\omega_2|>0.70$.

\subsubsection{Third radius}\label{d11s1.2}
Take $P,Q$ from \eqref{rad:third} with $n=11$. For $z=0.655u$,
\eqref{rad:modulus} and \eqref{rad:bernstein} with $d=8$ give
lower bounds for $|P(z)|^2-2|Q(z)|^2-2$ on the intervals
of \eqref{rad:mesh}. In order, the bounds are
\[
0.415,\quad 0.661,\quad 0.479,\quad 0.270,\quad 0.178,\quad 0.338 .
\]
Consequently,
\begin{equation}\label{d11e1.3}
	|P(z)|>1+|Q(z)|\qquad (|z|=0.655).
\end{equation}
By \eqref{d11e1.3} the deformation in \sect{d10s1.2} has no
boundary zero. It follows that $|P(z)+sQ(z)|>1$ for
$|s|\le1$ and $|z|\le0.655$. If $|\omega_3|\le0.655$,
Lemma~\ref{walsh} applied to $\omega_3,\ldots,\omega_{10}$ would
contradict $11|p(\zeta_1)|\le|\zeta_1|$ by \eqref{rad:third}.
This proves \eqref{d11e1.1}.

\subsection{The marked kernel and an arbitrary kernel}\label{d11s5}
We shall prove
\begin{equation}\label{d11e5.1}
	u_i<1.34,\qquad u_i+u_*\le2.15 .
\end{equation}
For the second inequality in \eqref{d11e5.1} we use the
normalization $p(\zeta_*)=1$.

\subsubsection{Single-point bounds}\label{d11s5.2}
By \eqref{com:21}, $u_iq_i^2\le u_iR_i^2\le1$. If $u_i>0$ and
$Q=q_i\le0.865$, then \eqref{com:43} gives
$u_i\le11F(Q,t)$ for some $0<t\le0.5$. To bound $u_i$ at
$Q=0.818$ and $Q=0.865$, take
\begin{equation}\label{eleven:single}
	(Q,U,t_0)=(0.818,1.15,0.36),\qquad (0.865,1.34,0.41).
\end{equation}
For $L=U/11$ the inequality $11F(Q,t)<U$ is equivalent to
$M(t)>0$, where
\begin{equation}\label{eleven:M}
	M(t)=2LQ-(3LQ+Q)t+2t^2-(1-LQ/(2-Q))t^3 .
\end{equation}
For both triples in \eqref{eleven:single},
$M(t_0)>0.00010,\ |M'(t_0)|<0.007,\ M''\ge1$ on the interval in question, so
$M(t)>0$. Together with $0.865^2\cdot1.34>1$ this proves the first bound
of~\eqref{d11e5.1}.
Let $a=u_i>1.15$, so $Q=q_i>0.818$. We have
\begin{equation}\label{d11e5.3}
	a\le Q^{-2}\le Z:=1.495-0.82(a-1.15).
\end{equation}
For $Q\ge0.865$ we have
$Q^{-2}+0.82(a-1.15)\le0.865^{-2}+0.82(1.34-1.15)<1.495$.
For $0.818\le Q\le0.865$, the function
$Q^{-2}+0.82\cdot11F(Q,t)$ is convex in $Q^{-2}$ by the
calculation following \eqref{com:43}. Its endpoint values are
bounded by $0.818^{-2}+0.82\cdot1.15$ and
$0.865^{-2}+0.82\cdot1.34$ by \eqref{eleven:single}.
Subtracting $0.82\cdot1.15$ gives \eqref{d11e5.3}.

\subsubsection{Concavity in one variable}\label{d11s5.3}
Suppose $a+u_*>2.15$. Then $a>1.15$ by \eqref{com:21}.
The disk map $p\circ\varphi-1$ takes the value zero at $\beta_*$
and has modulus at least $1-Q$ at $\beta_i$. With $T=T_{i*}$,
\eqref{crit:dist} and \eqref{com:22} give
\begin{equation}\label{d11e5.4}
	(2-2Q)^{1/3}\le\sqrt T
	<\sqrt{-\log(aQ^2)}+\sqrt{-\log(2.15-a)} .
\end{equation}
By \eqref{d11e5.3} it suffices to consider $Z^{-1/2}\le Q\le1/\sqrt a$. The
right side of \eqref{d11e5.4} minus the left side decreases in $Q$. Indeed
$Z^{-1/2}>0.817,\ 1/\sqrt a<0.933$ and $d=\log(Z/a)<0.264$. The derivative is
\[
-\frac1{Q\sqrt{-\log(aQ^2)}}+\frac{2}{3(2-2Q)^{2/3}} .
\]
For $Q\le0.9$ the first term is below $-2.1$ and the second below $1.96$. For
$Q\ge0.9$ use $-\log(aQ^2)<0.072$, giving bounds below $-3.7$ and $2.6$
respectively. Use continuity at the endpoints.
Thus it suffices on $1.15<a\le Z$ to show
\[
U(a):=\sqrt d+\sqrt e-B^{1/3}<0,\qquad
e=-\log(2.15-a),\qquad B=2-2/\sqrt Z .
\]
Inside this interval $0<d<0.264,\ 0<e<0.212,\ |d'|=0.82/Z+1/a>1.29,\ d''<0.757$. Thus
\[
(\sqrt d)''=(2dd''-(d')^2)/(4d^{3/2})<-2.3,\qquad
(\sqrt e)''<0,
\]
using $e''=(e')^2$. Also $B>0.27,\ |B'|=0.82Z^{-3/2}<0.53,\ |B''|=1.5\cdot0.82^2
Z^{-5/2}<0.49$, so
\[
(-B^{1/3})''\le\frac{0.49}{3\cdot0.27^{2/3}}+
\frac{2\cdot 0.53^2}{9\cdot0.27^{5/3}}<1,
\]
giving $U''<-1.3$. At $a=1.26$ we have $Z=1.4048$ and can use
\[
0.329<\sqrt d<0.330,\qquad 0.341<\sqrt e<0.342,\qquad
0.678<B^{1/3}<0.679 .
\]
For example set $b=(x-1)/(x+1)$ and at $x=1.4048/1.26,1/0.89$ compare
$2b+2b^3/3\le\log x\le2b+2b^3/(3(1-b^2))$ for the logarithms. By
\[
U'=\frac{d'}{2\sqrt d}+\frac1{2(2.15-a)\sqrt e}
+\frac{0.82}{3Z^{3/2}B^{2/3}}
\]
we get $|U'(1.26)|<0.10$ and $U(1.26)<-0.006$. Hence $U(a)<-0.006+0.10^2/2.6<0$,
including the right endpoint. This contradicts~\eqref{d11e5.4} and
proves~\eqref{d11e5.1}.

\subsection{Zeros of the derivative and a disk radius}\label{d11s6}
Let $I$ be a set of $k\ge2$ indices such that $u_j\ge U>1$
for $j\in I$. By \eqref{com:21}, $q_j\le U^{-1/2}<1$.
Summing the pairwise distances as in \eqref{ten:index} gives
an index $i\in I$ for which
\begin{equation}\label{eleven:index}
	\sum_{j\in I\setminus\{i\}}T_{ij}\le 2k d_i,\qquad
	d_i=-\log(u_iQ^2),\qquad Q=|p(\zeta_i)| .
\end{equation}
Choose $\varphi_i$ so that $\varphi_i(0)=\zeta_i$ and
$\varphi_i(1)=0$. Write $\beta_j=\varphi_i^{-1}(\zeta_j)$ for
$j\in I$, so $T_{ij}=-\log(1-|\beta_j|^2)$. Put
\begin{equation}\label{eleven:disk}
	L=\frac2{p\circ\varphi_i}-1,\qquad C=L(0),\qquad
	Y=\frac{L-C}{L+\bar C}=z^2G(z),\qquad
	\sigma=\frac{2k}{k-1},\quad D=(UQ^2)^{-\sigma}.
\end{equation}
For $0\le t<1$ set
\[
b_t=\frac{t}{1+t}+\frac{t u_i}{(1-t^2)U},\qquad l_t=\frac{1-t}{1+t}.
\]
If
\begin{equation}\label{d11e6.1}
	b_t(b_t-1)\le l_t^2,\qquad t u_i/U\le\sigma(1-t)^2
\end{equation}
then
\begin{equation}\label{d11e6.2}
	\frac{|Y'(t)|}{1-|Y(t)|^2}
	\le\frac{(k+1)t}{1-t^2}
	\left(\frac{t^2+(1-t)^2(D-1)}{1+(1-t)^2(D-1)}\right)^{(k-1)/2}.
\end{equation}
To prove \eqref{d11e6.2}, precompose $Y$ with the disk
automorphism $z\mapsto(t+z)/(1+tz)$ and postcompose with
$w\mapsto(w-Y(t))/(1-\overline{Y(t)}w)$. The resulting map
fixes zero. Its selected critical points have moduli
$t$ and $\rho(t,\beta_j)$ for $j\in I\setminus\{i\}$.
On $|z|=s=\exp(-1/(k+1))$ the root mean square of its derivative
is at most $(k+1)s^k$, by the coefficient calculation used in
\eqref{ten:jensen}. Jensen's formula for the derivative
(see~\cite[p.~307, Theorem~15.18]{Rud87}) therefore gives
\begin{equation}\label{eleven:jensen}
	\frac{(1-t^2)|Y'(t)|}{1-|Y(t)|^2}
	\le (k+1)t\prod_{j\in I\setminus\{i\}}\rho(t,\beta_j).
\end{equation}
A selected zero outside $|z|=s$ contributes a factor at least
one before the powers of $s$ cancel. If $Y'(t)=0$,
\eqref{eleven:jensen} holds directly.
In the conformal coordinates, the disk automorphism moving $0$ to $\beta_j$
while fixing one has derivative $|1-\beta_j|^2/(1-|\beta_j|^2)$ at one. By the
chain rule $u_j/u_i=(1-|\beta_j|^2)/|1-\beta_j|^2$, so
\begin{equation}\label{eleven:rho}
	\frac{1}{1-\rho(t,\beta_j)^2}
	=l_t e^{T_{ij}}+\frac{t}{1+t}
	+\frac{t u_i}{(1-t^2)u_j}
	\le l_t e^{T_{ij}}+b_t .
\end{equation}
The function $T\mapsto\log(1-1/(l_t e^T+b_t))$ is increasing
where it is finite. Its second derivative has the sign of
$b_t(b_t-1)-l_t^2 e^{2T}$, which is nonpositive by
\eqref{d11e6.1}. If any factor of the product in
\eqref{eleven:jensen} is zero, the conclusion is immediate.
Otherwise apply concavity to the logarithm of the product, using
\eqref{eleven:rho} and \eqref{eleven:index}. We may replace
each $T_{ij}$ by the upper bound $\sigma d_i$ for their average.
For $1\le v\le u_i/U$ the function
\[
(1-t)^2 D v^{-\sigma}+tv
\]
decreases by~\eqref{d11e6.1} and $D v^{-\sigma}\ge1$. Use $v=1$ to get~\eqref{d11e6.2}.
Divide~\eqref{d11e6.2} by $t$ and let $t\downarrow0$. Since $Y(z)=z^2G(z)$,
\begin{equation}\label{eleven:center}
	|G(0)|\le \frac{k+1}{2}(1-D^{-1})^{(k-1)/2} .
\end{equation}
In particular, \eqref{eleven:center} remains valid when
critical points coincide, since Jensen's formula counts zeros
with multiplicity.

\subsection{The five largest kernels}\label{d11s7}
We prove
\begin{equation}\label{d11e7.1}
	u_{(1)}<1.34,\quad u_{(2)}<1.28,\quad u_{(3)}<1.23,\quad
	u_{(4)}<1.19,\quad u_{(5)}<1.17.
\end{equation}
To prove $u_{(2)}<1.28$ in \eqref{d11e7.1}, we strengthen
the two-point comparison for arbitrary $n$.

\subsubsection{Two zeros of a derivative in the disk}\label{d11s7.1}
Suppose the disk map $Y(z)=z^2G(z)$ has a critical point $\beta$ in addition to
zero. Put $r=|\beta|^2$. Then
\begin{equation}\label{d11e7.2}
	|G(0)|^2\le\frac{9r}{4(1+r/3)} .
\end{equation}
By $2G(\beta)+\beta G'(\beta)=0$ and the Schwarz--Pick
inequality (see~\cite[p.~255, formula~12.5(3)]{Rud87}), $|G(\beta)|\le\sqrt
r/(2(1-r))$. A second application of Schwarz--Pick gives
\[
|G(0)|\le\frac{\sqrt r+|G(\beta)|}{1+\sqrt r\,|G(\beta)|}
\le\sqrt r\,\frac{3-2r}{2-r}
\le\frac32\sqrt r(1-r/6).
\]
Now use $(1-r/6)^2(1+r/3)\le1$ to obtain~\eqref{d11e7.2}. For a multiple
critical point at zero use $r=0$.

\subsubsection{A lower bound at the center}\label{d11s7.2}
The first inequality of \eqref{d11e7.1} is part of
\eqref{d11e5.1}. For each row of Table~\ref{el:kernels}, suppose
$u_j\ge U$ for $k$ indices.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			k & U & Q_0 & Q_1 & a & D_1 & \kappa_0 & \kappa_1 \\\midrule
			2 & 1.28 & 0.833 & 0.884 & 7.7 & 0.392 & 0.398 & 0.452 \\
			3 & 1.23 & 0.820 & 0.902 & 7.8 & 0.639 & 0.368 & 0.450 \\
			4 & 1.19 & 0.810 & 0.917 & 8.2 & 0.877 & 0.345 & 0.448 \\
			5 & 1.17 & 0.805 & 0.925 & 8.33 & 0.999 & 0.334 & 0.448 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for excluding $u_{(k)}\ge U$ for $2\le k\le5$.}
	\label{el:kernels}
\end{table}

Choose $i$ by \eqref{eleven:index} and use the coordinates
of \eqref{eleven:disk}. By \eqref{eleven:single} and
\eqref{com:21},
\begin{equation}\label{eleven:Q}
	0.818<Q<0.925,\qquad Q_0<Q\le1/\sqrt U<Q_1 .
\end{equation}
The first two rows also use $q_i\le0.833\Rightarrow u_i<1.23$. In
\eqref{eleven:M} take $Q=0.833,\ U=1.23,\ t_0=0.375$, giving
$M(t_0)>0.001,\ |M'(t_0)|<0.01$.
Set $H=(1+G)/(1-G)$ and $J=a(Q-Q_0)$, using $a$ and $Q_0$
from Table~\ref{el:kernels}. We claim
\begin{equation}\label{d11e7.3}
	\Rea H(0)\ge\frac{1-|G(0)|}{1+|G(0)|}
	\ge J .
\end{equation}
By \eqref{eleven:Q}, $0<J<1$. Put $y=UQ^2\le1$. When $k=2$,
\eqref{eleven:index} gives $|\beta_j|^2\le1-y^4$ for the other
selected index $j$. By \eqref{d11e7.2}, it suffices to check
\begin{equation}\label{eleven:two}
	4(1-J)^2\big(1+(1-y^4)/3\big)-9(1+J)^2(1-y^4)>0 .
\end{equation}
For $3\le k\le5$ we use \eqref{eleven:center} instead.
The tangent inequality for $y^{-(k-3)/(k-1)}$ at $y=1$ gives
\[
y^{2k/(k-1)}\ge y^3\left(1+\frac{k-3}{k-1}(1-y)\right).
\]
It therefore suffices to check
\begin{equation}\label{eleven:many}
	4(1-J)^2-(k+1)^2(1+J)^2
	\left[1-y^3\left(1+\frac{k-3}{k-1}(1-y)\right)\right]^{k-1}>0.
\end{equation}
For clarity, the following are strict lower bounds on the Bernstein
coefficients of the left sides of \eqref{eleven:two} and
\eqref{eleven:many}, computed by \eqref{rad:bernstein} in $Q$
after substitution of $J=a(Q-Q_0)$ and $y=UQ^2$,
\[
\begin{array}{c|c|c|c}
	k&Q&d&\min_{0\le j\le d} b_j\\ \hline
	2 &[0.833,0.8585]&10&>0.080\\
	2 &[0.8585,0.884]&10&>0.084\\
	3 &[0.833,0.902]&14&>0.126\\
	4 &[0.818,0.917]&26&>0.060\\
	5 &[0.818,0.925]&34&>0.0000006
\end{array}
\]
Thus $|G(0)|\le(1-J)/(1+J)$ for all four choices of $k$.
Since $\Rea H(0)=(1-|G(0)|^2)/|1-G(0)|^2$, we obtain
\eqref{d11e7.3}.

\subsubsection{Crossing the unit circle}\label{d11s7.3}
Put $x=u_i/11,\ u=\Rea C,\ S=(2-Q)/Q$. On the radius from zero to one there is
$0<r<1$ with $|p(\varphi_i(r))|=1$. Set
$y=r^2,\ l=(1-r)/(1+r),\ w=1-Q,\ c=1-y,\ e_0=Q^{-2}-1,\ b=e_0c^2/y,\ e=e_0c(1+y)/y$.
After subtracting the boundary atom, apply Harnack's inequality
(see~\cite[p.~47, Theorem~3.4]{ABR01}) together with \eqref{com:42} and
\eqref{d11e7.3} to obtain
\begin{equation}\label{d11e7.4}
	2x<u\le S,\quad
	g(u):=\frac{(2-y)u-e}{u^2+cu+b}\ge
	\frac{x}{u-2x}(1/l-l)+Jl .
\end{equation}
We can take $u=S$. Indeed for $g'<0$ it suffices that
\begin{equation}\label{eleven:deriv}
	-(u-2x)^2g'(u)
	=\left(\frac{u-2x}{u+c+b/u}\right)^2
	\left(2-y-\frac{(2-y)b+(2u+c)e}{u^2}\right)
	\le 0.106\frac{4r}{1-r^2}.
\end{equation}
The product in \eqref{eleven:deriv} increases with $u$ when positive. For
$r\ge0.71$ use $S<1.445,\ 2x>0.212$ and multiply by $1-y$. It suffices to have
\[
\frac{1.233^2(1-y)(2-y)}{(1.445+1-y)^2}<0.424r .
\]
The left side decreases, so substitute $r=0.71$.
For $r\le0.71$ substitute $u=S,\ 2x=0.212$ and cancel to obtain the bound
\begin{equation}\label{eleven:w}
	\frac{(0.788+1.212w)^2}{1-w}
	\frac{y\big[(1+5w-2w^2)y-5w+w^2\big]}
	{(y+w)^2(2-w-(1-2w)y)} .
\end{equation}
The expression in \eqref{eleven:w} decreases wherever it is positive on
$0.075\le w\le0.182$. Indeed the bracket is below $0.322$ with derivative below
$-2.11$, and the sum of logarithmic derivatives of the other factors is at most
$2\cdot1.212/0.788+1/0.818+1/(2-0.182-0.505)<2.11/0.322$. At $w=0.075$ we get
the bound
\[
0.836\left(\frac y{y+0.075}\right)^2
\frac{[1.364-0.369/y]_+}{1.925-0.85y}.
\]
Positivity requires $r>0.52$. Even at $y=0.505$ the bound on the left is below
$0.28$ whereas $0.424r/(1-y)>0.30$. Thus in~\eqref{d11e7.4} we may increase $u$
to $S$ and then decrease $x$ to $U/11$.

\subsubsection{The endpoints}\label{d11s7.4}
Write $f=11-2U,\ j=11+2U,\ J_0=a(1-Q_0)$. Clearing denominators, \eqref{d11e7.4}
requires
\begin{equation}\label{eleven:N}
	N(w)=4U(1-w)r(y+w)+(J_0-aw)(f+jw)(1-r)^2(y+w)
	-(f+jw)(1-y)(y-w)\le0 .
\end{equation}
The cubic coefficient in \eqref{eleven:N} is nonpositive and the quadratic
coefficient is $j(1-r^2)-4Ur-(af-jJ_0+ajr^2)(1-r)^2$. Each row has $af-jJ_0>47$
so the quadratic coefficient divided by $1-r$ is below
$32.24-60.34(1-r)-4.68/(1-r)<0$. Thus $N$ is concave.
At $Q=Q_0,Q_1$ use respectively $D=0,D_1$ and $\kappa=\kappa_0,\kappa_1$ as
lower bounds on $J$ and $4UQ/(f+jw)$. A lower bound on $N/(f+jw)$ is
\begin{equation}\label{eleven:S}
	S(r)=(1+D)(r^4+w)+(\kappa-2D)r(r^2+w)-(1-D)(1+w)r^2 .
\end{equation}
For the quartic in \eqref{eleven:S}, in the order $k=2,3,4,5$ take
$r_0=0.60,0.62,0.63,0.64$ at the left endpoints and $r_0=0.60,0.60,0.61,0.62$ at
the right endpoints. In every row
\begin{equation}\label{el:smin}
	S(r_0)>0.002,\quad |S'(r_0)|<0.043,\quad
	S''(r)>1.3\quad(r\ge0.5).
\end{equation}
The bound on $S''$ in \eqref{el:smin} follows by evaluating $S''(0.5)$, since
$S''$ increases on $[0.5,\infty)$. Taylor's inequality gives
$S(r)>0.002-0.043^2/(2\cdot1.3)>0$ on $r\ge0.5$.
On $[0,0.5]$ at the left endpoint $S'$ is convex with $S'(0.5)<0$, so compare
the ends for $S$. At the right endpoint remove from $S'$ its negative constant
term $(\kappa-2D)w$. Dividing the rest by $r$ gives a convex quadratic negative
at zero and $0.5$. Hence $N>0$, contradicting~\eqref{d11e7.4} and
proving~\eqref{d11e7.1}.

\subsection{The sixth and seventh kernels}\label{d11s8}
With the normalization and hypothesis of \sect{d11s7} we prove
\begin{equation}\label{d11e8.1}
	u_{(6)}<1.11,\qquad u_{(7)}<1.09.
\end{equation}
The center estimate \eqref{eleven:center} suffices for
$Q\le0.87$. When $Q>0.87$ we also need information at $t=1/3$.
We obtain it by integrating \eqref{d11e6.2}.

\subsubsection{Integration of the derivative along a radius}\label{d11s8.1}
Fix a row of Table~\ref{el:six} and suppose $u_j\ge U$ for
$k$ indices. The constants $a$ and $b$ will be the slopes of
$J$ on either side of $Q=0.87$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			k & U & Q_0 & Q_1 & a & b & B \\\midrule
			6 & 1.11 & 0.790 & 0.950 & 7.1 & 11.3 & 3.72 \\
			7 & 1.09 & 0.784 & 0.958 & 7.2 & 10.8 & 4.25 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Slopes of $J$ and constants in the bound for $G$ on $[0,1/3]$.}
	\label{el:six}
\end{table}

Choose $i$ by \eqref{eleven:index}, and use $Y,G,\sigma,D$
from \eqref{eleven:disk}. The test \eqref{eleven:M} with
$(Q,U,t_0)=(0.79,1.09,0.33)$ gives $M(t_0)>0.002$ and
$|M'(t_0)|<0.02$. Hence $Q>0.790$, and \eqref{com:21}
gives $Q_0<Q\le U^{-1/2}<Q_1$. Put $H=(1+G)/(1-G)$ and
\[
\nu=(k-1)/2,
\qquad P_0=1-1/D,\qquad P_1=\frac{1+3P_0}{9-5P_0}.
\]
We will use the two bounds
\begin{equation}\label{d11e8.2}
	|G(0)|\le(\nu+1)P_0^\nu,\qquad
	|G(t)|\le B\max(P_0,P_1)^\nu,\quad 0\le t\le1/3 .
\end{equation}
The first inequality in \eqref{d11e8.2} is \eqref{eleven:center}.
For the second, $u_i/U<1.34/1.09$ implies, for $0\le t\le1/3$,
\[
\frac{t}{1+t}+\frac{tu_i}{(1-t^2)U}<1,\qquad
tu_i/U\le\sigma(1-t)^2.
\]
Thus \eqref{d11e6.1} holds. The fraction in parentheses in
\eqref{d11e6.2} has derivative with the sign of
$t-(D-1)(1-t)^2$. Its maximum on $[0,1/3]$ is therefore attained
at $0$ or $1/3$, where the values are $P_0$ and $P_1$.
Since $Y(0)=0$, for $0<t\le1/3$ we obtain
\[
t^2|G(t)|=|Y(t)|\le\arctanh |Y(t)|
\le\int_0^t\frac{|Y'(s)|}{1-|Y(s)|^2}\dd s
\le-\frac{k+1}{2}\log(1-t^2)\max(P_0,P_1)^\nu .
\]
Now $-t^{-2}\log(1-t^2)\le9\log(9/8)<1.061$.
The values of $B$ in Table~\ref{el:six} exceed
$1.061(k+1)/2$. Division by $t^2$ and continuity at zero
prove the second inequality in \eqref{d11e8.2}.

\subsubsection{The real part at the center}\label{d11s8.2}
For $Q_0\le Q\le0.87$ put $J=a(Q-Q_0)$. We prove
\begin{equation}\label{d11e8.3}
	\Rea H(0)\ge J .
\end{equation}
It suffices to show
\[
P_0\le g(Q):=\left(\frac{1-J}{(\nu+1)(1+J)}\right)^{1/\nu}.
\]
First suppose $J\le1/\nu$. Then
\[
g''=\frac{4a^2 g(1-\nu J)}{\nu^2(1-J^2)^2}\ge0,
\qquad -P_0''=2\sigma(2\sigma-1)(1-P_0)/Q^2>9 .
\]
For the second inequality substitute $Q_0$. At $Q=0.83$ use respectively
\[
\begin{array}{c|cc}
	k&6&7\\ \hline
	P_0&(0.474,0.476)&(0.486,0.489)\\
	g&(0.479,0.481)&(0.500,0.502)\\
	|g'-P_0'|&<0.10&<0.22
\end{array}
\]
For the first two lines compare fifth and third powers. For the last substitute
$g'=-2ag/(\nu(1-J^2)),\ P_0'=-2\sigma(1-P_0)/Q$. Taylor's inequality gives
$g>P_0$.
For $1/\nu\le J\le a(0.87-Q_0)$ we claim $P_0^\nu(1+J)/(1-J)$ decreases. More
generally, if $\lambda(Q)$ is affine with slope $c>0$ and $|\lambda|<1$, then
\begin{equation}\label{d11e8.4}
	\frac{d}{dQ}\left(P_0^\nu\frac{1+\lambda}{1-\lambda}\right)\le0
	\quad\Longleftrightarrow\quad
	2\sigma \nu(1-\lambda^2)+2c Q
	\ge 2c U^{-\sigma}Q^{1-2\sigma}
\end{equation}
when $P_0>0$. On the right of the equivalence the left member is concave and the
right member convex, so compare endpoints. Equivalently use $2\sigma
\nu(1-\lambda^2)(1-P_0)\ge 2c Q P_0$. For $\lambda=J$ at $J=1/\nu$ the
respective bounds are $Q<0.847,0.831,\ P_0<0.426,0.489$ and at $Q=0.87$ they are
$P_0<0.343,0.363$. Substitution gives~\eqref{d11e8.4}, proving~\eqref{d11e8.3}.

\subsubsection{A lower bound at one third of the radius}\label{d11s8.3}
For $0.87\le Q\le Q_1$ put
\[
J=a(0.87-Q_0)+b(Q-0.87),\qquad \mu=(J+0.336)/2 .
\]
The values of $\mu$ are respectively $0.452+5.65(Q-0.87)$ and
$0.4776+5.4(Q-0.87)$. We claim
\begin{equation}\label{d11e8.5}
	B\max(P_0,P_1)^\nu\le\frac{1-\mu}{1+\mu},\qquad
	\Rea H(1/3)\ge\mu
\end{equation}
for the actual $Q$.
When $P_0\ge0.2$ we have $P_0\ge P_1$. Take $\lambda=\mu$ in~\eqref{d11e8.4}. At
$Q=0.87$ use the bounds for $P_0$ in \sect{d11s8.2}. At $P_0=0.2$ use
$Q<0.91,0.92$ respectively. Both endpoints satisfy~\eqref{d11e8.4}. Thus it
suffices to use at $Q=0.87$ the respective upper bounds
$3.72\cdot0.343^{5/2},\ 4.25\cdot0.363^3$.
When $P_0\le0.2$ we have $P_0\le P_1\le0.2$. If $Q\le Q_1-0.01$ use
$\mu\le0.8475,0.8988$ respectively. If $Q\ge Q_1-0.01$ then $P_0\le
2\sigma(Q_1-Q)/Q_1<0.051$ gives $P_1<0.135$ and we can use $\mu\le0.904,0.9528$
directly. This proves~\eqref{d11e8.5} by~\eqref{d11e8.2}.

\subsubsection{Crossing the unit circle}\label{d11s8.4}
Take $x=u_i/11,\ u=\Rea C,\ S=(2-Q)/Q$. In the notation of \sect{d11s7.3} choose
$r$ with $|p(\varphi_i(r))|=1$. We have $r>1/3$. For $Q\le0.87$ this follows
from $r^2>1-Q$. For $Q\ge0.87$ the quantity $|Y(r)|$ is the pseudohyperbolic
distance between the critical value and the crossing point in the target disk.
Their Euclidean distance is at least $1-Q$ and $1-|p(\zeta_i)-1|^2\le Q(2-Q)$,
so the distance formula gives $|Y(r)|\ge1-Q$. If $r\le1/3$, \eqref{d11e8.2}
and~\eqref{d11e8.5} give
\[
|Y(r)|\le (1-\mu)/9<1-Q .
\]
For the last step use affinity at $0.87,Q_1$.
Set $y=r^2,\ w=1-Q,\ l=(1-r)/(1+r),\ h=x/(u-2x)$. Write
\[
c=1-y,\ e_0=Q^{-2}-1,\ b_0=e_0 c^2/y,\ e=e_0c(1+y)/y,\quad
g(u)=\frac{(2-y)u-e}{u^2+cu+b_0} .
\]
Subtract the Poisson kernel of mass $h$ at one from $\Rea H$.
Its value at $r$ is $h/l$ and its value at $1/3$ is $2h$.
The remainder is nonnegative and harmonic. Harnack's inequality
(see~\cite[p.~47, Theorem~3.4]{ABR01}) bounds its value at $r$
from below by $l$ times its value at zero, or by $2l$ times its
value at $1/3$ since $r>1/3$. Inserting \eqref{d11e8.3} and
\eqref{d11e8.5} into the two comparisons and using \eqref{com:42}
gives
\begin{equation}\label{d11e8.6}
    g(u)\ge h(1/l-l)+Jl   \quad  (Q\le0.87),
    \qquad g(u)\ge h(1/l-4l)+2\mu l \quad  (Q\ge0.87).
\end{equation}
To increase $u$ to $S$ in~\eqref{d11e8.6} it suffices for $g'(u)<0$ to have
\begin{equation}\label{d11e8.7}
	-(u-2x)^2g'(u)\le 0.099(1/l-4l).
\end{equation}
For $r\ge0.76$ use $S<1.552,\ 2x>0.198$ as in \sect{d11s7.3}. It suffices to prove
\[
\frac{1.354^2(1-y)(2-y)}{(1.552+1-y)^2}
<0.099(-3+10r-3r^2).
\]
The left side decreases and the right side increases, so compare at $r=0.76$.
For $r\le0.76$ increase the left side to $u=S$ and take $2x=0.198$, obtaining
\begin{equation}\label{eleven:w6}
	\frac{(0.802+1.198w)^2}{1-w}
	\frac{y\big[(1+5w-2w^2)y-5w+w^2\big]}
	{(y+w)^2(2-w-(1-2w)y)} .
\end{equation}
Where positive, the expression in \eqref{eleven:w6} decreases on $0.042\le
w\le0.216$. Indeed the bracket is at most $0.49$ with derivative below $-2.11$,
and the sum of logarithmic derivatives of the other factors is at most
$2\cdot1.198/0.802+1/0.784+1/1.2-2/0.794<2.11/0.49$.
At $w=0.042$ positivity of the bracket requires $r>0.415$. Clearing the last
positive factor, \eqref{d11e8.7} follows if
\[
0.759\frac{y(1.207y-0.208)}{(y+0.042)^2}
\le 0.099\left[1.042(1/l-4l)+0.916(-3+10r-3r^2)\right].
\]
The left side is concave in $r$ since its second derivative has the sign of
$-3D_0 y^2+(3D_0+5\cdot0.208)\cdot0.042 y-0.208\cdot0.042^2$ where
$D_0=2\cdot1.207\cdot0.042+0.208,\ y>3\cdot0.042$. The right side is convex
since $(1/l-4l)''=4/(1-r)^3-16/(1+r)^3\ge6.75$. At $r=0.52$ the right side minus
the left exceeds $0.07$ with absolute derivative below $0.10$. Its tangent
gives~\eqref{d11e8.7}.

\subsubsection{Endpoint comparisons}\label{d11s8.5}
In~\eqref{d11e8.6} take $u=S$ and then $x=U/11$, giving
\[
h=\frac{UQ}{22-(11+2U)Q}<0.112.
\]
For $Q\ge0.87$ we have $2\mu-3h=J+0.336-3h\ge J$.
Thus both alternatives in \eqref{d11e8.6} imply
\begin{equation}\label{eleven:both}
	\frac{y-w}{y+w}\ge
	\frac{4UQ}{22-(11+2U)Q}\frac r{1-r^2}+Jl .
\end{equation}
Clearing denominators in \eqref{eleven:both} and subtracting the left from the
right gives a numerator piecewise concave in $w$. Indeed as in \sect{d11s7.4}
write $J=J_0-a_0w,\ f=11-2U,\ j=11+2U$, so $a_0 f-jJ_0>42.6$. The cubic
coefficient is nonpositive and the quadratic coefficient divided by $1-r$ is
below $30.88-55.78(1-r)-4.36/(1-r)<0$. Compare only $Q_0,0.87,Q_1$.
At each endpoint use $D_1,\kappa$ as lower bounds on $J,\ 4UQ/(f+jw)$
respectively. We need
\[
S(r)=(1+D_1)(r^4+w)+(\kappa-2D_1)r(r^2+w)
-(1-D_1)(1+w)r^2>0 .
\]
The last three columns of Table~\ref{el:quartic} give a lower bound for
$S(r_0)$, an upper bound for $|S'(r_0)|$ and, on $r\ge0.5$, a lower bound for
$S''$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			k & Q & D_1 & \kappa & r_0 & \text{lower} & \text{upper} & \text{lower} \\\midrule
			6 & 0.790 & 0 & 0.3035 & 0.64 & 0.002 & 0.065 & 1.35 \\
			7 & 0.784 & 0 & 0.2929 & 0.65 & 0.002 & 0.065 & 1.35 \\
			6 & 0.870 & 0.568 & 0.3678 & 0.64 & 0.0015 & 0.050 & 1.35 \\
			7 & 0.870 & 0.619 & 0.360 & 0.64 & 0.0015 & 0.050 & 1.35 \\
			6 & 0.950 & 1.472 & 0.446 & 0.63 & 0.003 & 0.020 & 0.80 \\
			7 & 0.958 & 1.569 & 0.4455 & 0.63 & 0.003 & 0.020 & 0.80 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Checks for the quartic $S$ at $Q_0$, $0.87$ and $Q_1$.}
	\label{el:quartic}
\end{table}

In each row $S''$ increases for $r\ge1/3$, so compare $S''(0.5)$. Taylor's
inequality gives $S>0$ on $r\ge0.5$. On $[1/3,0.5]$ the derivative $S'$ is
convex and negative at both ends, so again $S>0$. This excludes~\eqref{d11e8.6},
proving~\eqref{d11e8.1}.

\subsubsection{The sum and several critical radii}\label{d11s8.6}
Put $A_0=\sum_{i=1}^{10} u_i$ and arrange $R_i=|\zeta_i|/11$ in nondecreasing order. We have
\begin{equation}\label{d11e8.8}
	A_0>9.814,\qquad
	R_2>0.345,\quad R_3>0.55,\quad R_4>0.63 .
\end{equation}
First, by~\eqref{com:31},
\[
11\le A_0+u_{(1)},\qquad
121\le A_0^2+2\sum_{i=1}^{10} u_i^2+u_{(1)}^2.
\]
The bound $u_{(1)}<1.34$ in \eqref{d11e5.1} justifies
the second inequality in \eqref{com:31}. Suppose $A_0\le9.814$.
By \eqref{d11e7.1} and \eqref{d11e8.1}, the sum of the $k$
largest $u_i$ is at most the sum of the first $k$ entries of
\[
(1.34,1.28,1.23,1.19,1.17,1.11,1.09,1.09,0.314,0)
\]
By \eqref{ten:partial} the sum of squares is at most $11.3402+0.314^2$. But
$9.814^2+2(11.3402+0.314^2)+1.34^2<121$, a contradiction. In particular since
the first eight sum to at most $9.50$, at most one critical point is outside
$\Omega$.
The next three rows give $q_i\le Q\Rightarrow u_i<U$.
\[
(Q,U,t_0)=(0.345,0.297,0.103),\quad(0.55,0.55,0.181),\quad
(0.63,0.695,0.224).
\]
For each triple, \eqref{eleven:M} gives $M(t_0)>0.00014$,
$|M'(t_0)|<0.015$ and $M''\ge1$. Suppose the asserted lower bound
for $R_j$ in \eqref{d11e8.8} fails for some $j=2,3,4$.
Since $q_i\le R_i\le R_j$ for $i\le j$, all of $u_1,\ldots,u_j$
are below the corresponding $U<1$. The marked index lies outside
this list because $q_*=1$. A maximizing index also lies outside it,
since $11\le A_0+u_{(1)}$ forces $u_{(1)}\ge1$, with equality
only when all ten entries equal one. In particular $u_{(1)}>u_*$.
Use \eqref{d11e5.1} for the pair consisting of the marked and
maximizing indices. For the other $8-j$ entries use the bounds
for ranks $2,\ldots,9-j$ in \eqref{d11e7.1} and \eqref{d11e8.1}.
We obtain
\[
A_0<2.15+
\begin{cases}
	7.07+2\cdot0.297&j=2,\\
	5.98+3\cdot0.55&j=3,\\
	4.87+4\cdot0.695&j=4 .
\end{cases}
\]
All three contradict $A_0>9.814$, proving~\eqref{d11e8.8}.

\subsection{The second moment and the nearest secant}\label{d11s9}
Use $R_1=|\zeta_1|/11$ and the moments $W_1,W_2$ of
\sect{sec:segments}. We prove
\begin{equation}\label{d11e9.1}
	R_1>0.425,\qquad W_2<13.74+\frac{1.65}{\min(R_1,0.5)^2},
\end{equation}
and for $R_1\le0.46$ derive constraints involving two real parameters and one
complex parameter for the nearest secant.

\subsubsection{Single-point bounds and the smallest radius}\label{d11s9.1}
Each row of Table~\ref{el:single} gives $q_i\le Q\Rightarrow u_i<U$
by \eqref{eleven:M}.
In each row $M(t_0)>0.00020,\ |M'(t_0)|<0.012,\ M''\ge1$ on $0\le t\le0.5$, so
$M$ is positive.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccc}\toprule
			Q & U & t_0 \\\midrule
			0.425 & 0.384 & 0.130 \\
			0.6072 & 0.644 & 0.211 \\
			0.649 & 0.720 & 0.234 \\
			0.500 & 0.490 & 0.161 \\
			0.635 & 0.704 & 0.227 \\
			0.720 & 0.904 & 0.280 \\
			0.800 & 1.11 & 0.340 \\
			0.815 & 1.15 & 0.360 \\
			0.850 & 1.28 & 0.390 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Single-point tests for $n=11$.}
	\label{el:single}
\end{table}

If $R_1\le0.425$, then \eqref{d11e1.1} and \eqref{com:21}
give $q_1\le0.425$, $q_2<0.6072$ and $q_3<0.649$.
By Table~\ref{el:single}, $u_1<0.384$, $u_2<0.644$ and $u_3<0.720$.
Since $q_*=1$, none of the first three indices is marked.
By \eqref{com:31} a maximum at most one would force all ten
entries to equal one. Hence $u_{(1)}>1\ge u_*$, and the maximum
occurs outside the first three indices.
Combine the marked and largest entries. By $u_*+\max_{1\le i\le 10}u_i\le 2.15,\ \max_{1\le i\le 10}u_i<1.34$ their squares sum to at most $1.34^2+0.81^2$. Bound the other five
respectively by $1.28,1.23,1.19,1.17,1.11$ to get
\[
\sum_{i=1}^{10} u_i<8.13+0.384+0.644+0.720=9.878,\qquad
\sum_{i=1}^{10} u_i^2<9.6201+0.384^2+0.644^2+0.720^2<10.71.
\]
But $9.878^2+2\cdot10.71+1.34^2<121$ contradicts \eqref{com:31}, so $R_1>0.425$.

\subsubsection{Second moment}\label{d11s9.2}
Put $Z=\min(R_1,0.5)^{-2}$. In the variable $w$ let $G$ be the piecewise linear
interpolant through the following nodes with ordinates $Q^{-2}$ and abscissae
$U$.
\[
\begin{array}{c|rrrrrrr}
	U&0.39&0.49&0.704&0.904&1.11&1.15&1.28\\
	Q&0.425&0.500&0.635&0.720&0.800&0.815&0.850
\end{array}
\]
In the first column increase $0.384$ to $0.39$. All slopes are negative, with
absolute values respectively in
$(15,16),(7,7.2),(2.7,2.8),(1.7,1.8),(1.4,1.5),(0.9,1)$. Thus $G$ is decreasing
and convex. Choose $b\in[0.39,0.49]$ satisfying $G(b)=Z$.
We claim that whenever $b\le w_i\le1.28,\ w_i\le\max(b,u_i)$ we have
\begin{equation}\label{d11e9.2}
	R_i^{-2}\le G(w_i).
\end{equation}
If $w_i=b$, use $G(b)=Z\ge R_i^{-2}$. If $R_i\ge0.85$, use
$G(1.28)=0.85^{-2}$. Otherwise \eqref{com:21} and \eqref{com:43}
give $w_i\le u_i\le11F(R_i,t)$ for some $0<t\le0.5$.
For fixed $t$ the function $F(z^{-1/2},t)$ is convex on the interval
corresponding to $0.425\le z^{-1/2}\le0.85$. Its derivative is $-Q^3\partial_Q
F(Q,t)/2,\ Q=z^{-1/2}$. In the calculation of $(Q^3\partial_Q F)^\prime$
following \eqref{com:43}, the denominator bound is now $0.5+0.125/1.575>0.579$.
The first term is at least $1.5\cdot0.579t$ and the other two sum to at least
$-0.78t$ so $Q^3\partial_Q F$ still increases. Use a chord between adjacent
nodes and the single-point bounds there to get $w_i\le G^{-1}(R_i^{-2})$,
proving~\eqref{d11e9.2}.
Remove $u_*$ and replace a largest entry $u_{(1)}$ of the remaining nine by
$u_{(1)}+u_*-1$. If $u_*=u_{(1)}$ all $u_i=1$ and we may choose another maximum.
Increase all nine entries below $b$ to $b$ and denote the results by $w_i$. By
\eqref{com:21} and \eqref{d11e5.1} each $w_i$ satisfies the hypotheses of
\eqref{d11e9.2}, and \eqref{d11e8.8} gives
\[
\sum_{\substack{1\le i\le 10\\i\ne *}}w_i\ge\sum_{i=1}^{10} u_i-1>8.814 .
\]
In decreasing order the first six are bounded by $1.28,1.23,1.19,1.17,1.15,1.11$.
Put $T=1.684-2b$, so $0.704\le T\le0.904$. Decrease the nine entries without
going below $b$ until they sum to $8.814$ and rearrange. For each $k$ the sum of
the first $k$ entries is bounded by the corresponding partial sum of
\[
h=(1.28,1.23,1.19,1.17,1.15,1.11,T,b,b)
\]
For $k\le6$ use the individual bounds, and for $k>6$ subtract
$(9-k)b$ from the total $8.814$. Since $G$ is decreasing,
reducing the entries can only increase the sum of its values.
By \eqref{ten:convex}, $\sum_{1\le i\le 10,\, i\ne *}G(w_i)\le\sum_{j=1}^9G(h_j)$.
Since $R_*^{-2}\le1$, the first six and the marked term contribute to the bound
on $W_2$ at most
\[
1+0.8^{-2}+(5-27/13)\cdot0.815^{-2}+(27/13)\cdot0.85^{-2}<9.84.
\]
The last two contribute at most $2Z$. For the seventh use $G(T)$, affine on
$4\le Z\le0.425^{-2}$ as a function of $Z$ with endpoint values
$0.635^{-2},0.720^{-2}$ respectively. Thus
\[
G(T)\le2.481-0.35(Z-4).
\]
Adding the contributions gives
$W_2<9.84+2Z+2.481-0.35(Z-4)<13.74+1.65Z$, proving
\eqref{d11e9.1}.

\subsubsection{Radial integration}\label{d11s9.3}
Suppose $R_1\le0.46$. Write
\[
L=1.65+13.74 R_1^2,\qquad w=R_1W_1 .
\]
Then $R_1^2 W_2<L$. On the inverse branch to the marked singularity, before the
first visit to radius $11R_1$, expand $\log|p'(11R_1t e^{i\theta})|$. Using
$11R_1/|\zeta_i|\le1$ and the sum in the linear term gives the pointwise lower
bound $-wt+L(\log(1-t)+t)$. Along $z=f(s)$ take $t=|z|/(11R_1)$. Since
$|p'(z)||dz|=ds$ and $|dz|\ge 11R_1|dt|$, integration of the positive
exponential bound against $|dt|$ dominates its integral from zero to one. No
monotonicity of $|f(s)|$ is needed, by integrating up to smaller radii and
passing to the limit. Hence
\begin{equation}\label{eleven:lift}
	\frac{1}{11R_1}\ge\int_0^1(1-t)^L e^{(L-w)t}dt .
\end{equation}
If $w\le 11R_1-1.11$, put $d=L+1-11R_1$. Then $0<d<0.50$ since the quadratic
increases on $[0.425,0.46]$. Since $L-w\ge d+0.11$, the first three terms of the
exponential series bound the integral in \eqref{eleven:lift} from below by
\begin{equation}\label{el:Llift}
	\frac{1}{L+1}\left(1+\frac{d+0.11}{L+2}
	+\frac{(d+0.11)^2}{(L+2)(L+3)}\right)>\frac{1}{11R_1} .
\end{equation}
Clearing denominators in \eqref{el:Llift} and using
$L+1=11R_1+d$ reduces the comparison with $1/(11R_1)$ to
\[
0.11\cdot11R_1-d-d^2+\frac{11R_1}{11R_1+2+d}(d+0.11)^2>0.
\]
Decrease $11R_1$ to $4.675$ and the fraction to $0.65$. The resulting lower
bound decreases in $d$ and is positive at $0.50$. Thus
\begin{equation}\label{d11e9.3}
	w>11R_1-1.11>3.565.
\end{equation}

\subsubsection{Moments for the nearest secant}\label{d11s9.4}
For the ratios in \eqref{secants} put
\begin{equation}\label{eleven:ratios}
	z=\tfrac19\sum_{j=2}^{10}\omega_j,\quad q=|z|^2,\quad
	X=|1-z|^2,\qquad \widetilde v=\tfrac19\sum_{j=2}^{10}|\omega_j-z|^2 .
\end{equation}
The variance $\widetilde v$ is taken over $\omega_2,\ldots,\omega_{10}$.
In particular, $\omega_1=1$ does not enter the mean $z$. Since
$\Rea z=(1+q-X)/2$, we have
\begin{equation}\label{eleven:identities}
	w^2=|1+9z|^2=10+90q-9X,\qquad
	R_1^2 W_2=1+9(q+\widetilde v).
\end{equation}
For $R_1\le0.46$ we claim
\begin{equation}\label{d11e9.4}
	q>0.03+0.10X,\qquad q+\widetilde v<0.396,\qquad \widetilde v<1/3-0.10X .
\end{equation}
For the first two inequalities in \eqref{d11e9.4}, substitute
\eqref{d11e9.3} and $L\le1.65+13.74\cdot0.46^2<4.564$
into \eqref{eleven:identities}. Subtracting the first identity
from ten times the second gives
\[
90\widetilde v+9X<10L-w^2
<16.5+137.4 R_1^2-(11R_1-1.11)^2<30,
\]
where the quadratic is increasing and we used $R_1\le0.46$.
This proves the third inequality.
Thus to raise the lower bound on the smallest radius to $0.46$ it suffices to
exclude, under~\eqref{d11e9.4}, the inequality
\begin{equation}\label{eleven:secant}
	\left|11\int_0^1(1-t)\prod_{j=2}^{10}(1-t\omega_j)\,dt\right|\le1 .
\end{equation}

\section{\texorpdfstring{$n=11$}{n=11}. The nearest critical secant}\label{deg11.10}
We will prove $R_1>1/2$. We first exclude small variance for
the ten normalized reciprocals. We then return to the inverse
normalization and compare the nearest secant in \eqref{eleven:secant}
with $h(z)$ from \eqref{rad:h}, where $z$ is the mean of the nine
ratios in \eqref{eleven:ratios}. The error depends on
$\widetilde v$, the variance of the nine ratios.

\subsection{Symmetric functions and small variance}\label{d11s10}
We first give a bound independent of the radius of the inverse.
Under~\eqref{bad} we have
\begin{equation}\label{d11e10.1}
	3\left|\sum_{i=1}^{10}1/\zeta_i\right|^2<20\sum_{i=1}^{10}|1/\zeta_i|^2 .
\end{equation}
If $W_1=0$ the assertion is immediate. Otherwise make the temporary
change of scale $p(z)\mapsto a p(z/a)$ of \sect{sec:segments}. Thus
\[
p'(z)=\prod_{i=1}^{10}(1-\alpha_i z),\quad 11|\alpha_i p(1/\alpha_i)|\le1,\qquad
\sum_{i=1}^{10}\alpha_i=10 .
\]
Here $v$ and $v_x$ are the variances of the ten normalized reciprocals
and their real parts, respectively, and $B=\max_{1\le i\le 10} X_i$.
Since $v=10W_2/W_1^2-1$, failure of \eqref{d11e10.1} would give
$v\le1/2$. The critical points are not all equal, so $v>0$.
Moreover,
\begin{equation}\label{eleven:deviations}
	|\delta_i|^2\le9v,\qquad v_x\le\min(v,9B^2).
\end{equation}
Indeed, $|\delta_i|^2=|\sum_{1\le j\le 10,\, j\ne i}\delta_j|^2
\le9(10v-|\delta_i|^2)$. Also $X_i\ge-9B$, so averaging
$(B-X_i)(X_i+9B)\ge0$ proves the second inequality.

\subsubsection{Symmetric functions}\label{d11s10.1}
We use the bounds for $e_3,e_4$ in Lemma~\ref{crit:symmetric}
with $d=9$ for the centered ratios and $d=10$ for the centered
normalized reciprocals.

\subsubsection{The integrals}\label{d11s10.2}
For the ten deviations $\delta_i$ we have $\sigma^2=10v$.
Let $0<b<1$ and $F_b=11\Rea p(b)$. Lemma~\ref{lem:segments} gives
\begin{equation}\label{d11e10.2}
	F_b=T_0+\frac{v-2v_x}9 T_2+
	\sum_{j=3}^{10}\frac{(-1)^j\Rea e_j}{\binom{10}j}T_j .
\end{equation}
Choose $\alpha=\alpha_i$ and use $x,y,C,z,Q$ as in
Lemma~\ref{lem:segments}. Since $11(10/9)^{9/2}<17.68$, we obtain
\begin{equation}\label{d11e10.3}
	\sqrt y F_b-1\le 17.68 C\int_0^1(1-t)
	(Q-C(1-t)^2/10)^{9/2}\,dt .
\end{equation}
For $C=0$, \eqref{d11e10.3} simply reads $\sqrt y F_b\le1$.
For $C>0$ we may omit the subtracted term. If
$Q\le d+SCt^2/y$ with $d,S\ge0$ and $C\le G(y)$ for a
nonnegative affine function $G$, \eqref{ten:perspective} with
$\gamma=9/2$ gives a convex upper bound in $y$. When $F_b>0$
the left side of \eqref{d11e10.3} is concave, so strict reverse
inequalities at both endpoints suffice.

\subsubsection{Variance at most one quarter}\label{d11s10.3}
Take $S=1+v,\ b=1/S,\ d=v/S$. We have
\begin{equation}\label{d11e10.4}
	F_b>1+(0.15v-2v_x)/9 .
\end{equation}
Multiply the errors of~\eqref{d11e10.2} by $9/v$. Since $1-b\le\min(0.2,v)$, we
have $9(1-T_0)/v+1-T_2<0.001$. By \sect{d11s10.1} the cubic and quartic errors
are respectively at most $2\sqrt v/3\le1/3,\ 3v/7<0.108$. By the quadratic mean
$\left|\prod_{i=1}^{10}(1+\delta_i z)\right|\le(1+v|z|^2)^5$. Use Cauchy's coefficient
estimate (see~\cite[p.~213, Theorem~10.26]{Rud87}) on $|z|^2=j/((10-j)v)$,
taking limits for $j=10$, to get
\begin{equation}\label{eleven:tail}
	\frac{9|e_j|T_j}{v\binom{10}j}
	\le\frac{9\cdot 2^{2-j}}{\binom{10}j}
	\sqrt{\frac{10^{10}}{j^j(10-j)^{10-j}}},\qquad 0^0=1 .
\end{equation}
For $j=5,\ldots,10$ the respective upper bounds in \eqref{eleven:tail} are
$0.143,0.078,0.050,0.039,0.036,0.036$. The sum of the errors is below $0.85$,
giving~\eqref{d11e10.4}.
Choose $x=1+B$. By \eqref{eleven:deviations},
\[
(1+B)^2\le y\le1+2B+9v,\qquad
Q=d+SCt^2/y,\quad H=d+SC/y .
\]
At the right endpoint $H=10v/y$ and $C,H$ are nonincreasing with $B$. Setting
$B=0$ increases the right side and decreases the estimate for $\sqrt y$ on the
left. Use $t^2\le t$ and integrate the resulting power of $d/H+(1-d/H)t$ over
the extended interval $[0,1]$ to get
\[
\int_0^1(1-t)(d+(H-d)t^2)^{9/2}dt
\le\frac{H^{9/2}}{(11/2)(13/2)(1-d/H)^2}.
\]
Since $S(1-d/H)=(9+v)/10$ the right side of~\eqref{d11e10.3} divided by $v$ is at most
\[
\frac{17.68\cdot100}{(11/2)(13/2)(9+v)}
(10/13)^{9/2}<2.
\]
The left exceeds $\sqrt{1+9v}(1-2v/9)-1>2v$ by concavity and comparison at $0,1/4$.
At the left endpoint $C=(B-v)^2/S^2,\ H=(v+B^2)/(1+B)^2$. If $B\le2v$ then $C\le
v^2,\ H\le v$ so the right side of~\eqref{d11e10.3} times $9/v$ is at most
$79.56 v^{11/2}<0.04$. By $v_x\le \min(v,9B^2)$ we have
$2(1+B)v_x/9\le2(1+B)B\sqrt v/3\le B$ so the left side exceeds $0.15v/9$. If
$B>2v$ then $B\le1.5,\ H\le0.4,\ C\le B^2$ since for $B>v$ the quantity $H$
increases with $B$. The right side divided by $B$ is at most
$8.84\cdot1.5\cdot0.4^{9/2}<0.22$ and the left divided by $B$ is at least
$1-(1+B)/9>0.72$. Both endpoints yield contradictions.

\subsubsection{Variance between one quarter and one half}\label{d11s10.4}
Take $b=2/3$. By~\eqref{d11e10.2},
\begin{equation}\label{d11e10.5}
	F_b>0.99994+\frac{0.991v-2v_x-1.6v^2-\min(0.24,7Bv)}9.
\end{equation}
Indeed $T_0>0.99994,\ T_2>0.991$. The cubic term times nine has modulus at most
$2v^{3/2}/3<0.24$. By $3\Rea e_3=\sum_{i=1}^{10}(X_i^3-3X_iY_i^2)$ and $-9B\le X_i\le B$
the one-sided error can also be taken as $7Bv$. The quartic term times nine has
modulus at most $3v^2/7$. On $|z|^2=3/(2v)$ average the square of the quadratic
mean bound and apply Cauchy's inequality to obtain
\[
9\sum_{j=5}^{10}\frac{|e_j|T_j}{\binom{10}j}
\le (2v)^{5/2}\sqrt{\sum_{j=5}^{10}D_j^2},\qquad
D_j=\frac{9(5/2)^5 T_j}{3^{j/2}\binom{10}j}.
\]
By $T_j=3^{-11}\sum_{\ell=j+1}^{11}\binom{11}\ell 2^\ell$ we have
$D_5<0.199,\ D_6<0.113,\ D_j<0.076\ (7\le j\le10)$. For the last four terms
check only $7,10$ since $T_j/\binom{10}j$ is the moment of $t/(1-t)$ with
respect to $11(1-t)^{10}\,dt$ on $[0,b]$ of order $j$, log-convex in $j$. Now
$0.108+\sqrt{0.199^2+0.113^2+4\cdot0.076^2}<0.4$ gives~\eqref{d11e10.5}.
For $B\ge0.02$ choose a reciprocal with $x=1+B$.
For $B<0.02$ the average of
$\Rea\alpha_i+(|\alpha_i|^2-1-v)/20$ equals one.
There is therefore an index for which $x\ge1+(1+v-y)/20$.
In either case we have $x\ge X(y)$, where
\[
X(y)=
\begin{cases}
	1+B & B\ge0.02,\\
	1+(1+v-y)/20 & B<0.02 .
\end{cases}
\]
Let $r$ be the positive solution of $r=X(r^2)$.
Since $\sqrt y\ge x$ and $X$ is nonincreasing,
\[
y\ge r^2,\qquad G(y)=1-4X(y)/3+4y/9\ge C .
\]
Also $|\alpha-1|^2\le9/2$ gives $x\ge(1+y-9/2)/2$. The two lower bounds for the
real part intersect at
\[
y_+=5.5+2L,\qquad
L=\begin{cases} B & B\ge0.02,\\ (v-4.5)/22 & B<0.02 .\end{cases}
\]
We have $r^2\le y_+$, using for $B\ge0.02$ the bound $B^2\le4.5$ and in the
other case $r<1.03$. Since $v\le1/2$, completing the square gives
$Q\le1/3+3Ct^2/(2y)$. For $y\ge y_+$ the upper bound on $C$ from the second real
part estimate decreases with $y$. Thus it suffices there to check $y_+$. On the
remaining interval compare $r^2,y_+$ by convexity as in \sect{d11s10.2}. Write
\[
I(H)=\int_0^1(1-t)(1/3+(H-1/3)t^2)^{9/2}dt .
\]
Then $\sqrt y F_b-1\le17.68 G I(H)$ where $H=1/3+3G/(2y)$.
At the left endpoint put $u=r-1$. Then $G=(1-2u)^2/9,\ H=(0.5+u^2)/(1+u)^2$.
Since $0\le u\le\sqrt{4.5}$ we have $H<0.52$. If $u\le0.5$ then $H\le0.5$, and
by
\[
I(0.5)\le\sqrt{0.5}\sum_{j=0}^4\binom4j
\frac{(1/3)^{4-j}(1/6)^j}{(2j+1)(2j+2)}<0.0064
\]
the right side is at most $0.0126(1-2u)^2$.
For $B<0.02$ we have $u(22+u)=v$, hence $u\ge v/23$. By~\eqref{d11e10.5},
$F_b>1+f(v)$ where $f(v)=-0.00086+(0.851v-1.6v^2)/9$. This function is positive
throughout and $f(v)+v/23>0.0126$ by concavity and comparison at the endpoints.
For $B\ge0.02$ we have $u=B$. By~\eqref{d11e10.5}, $F_b>0.87$ and
\[
F_b>0.99994-2B^2+(0.0955-\min(0.24,3.5B))/9.
\]
On $[0.02,0.08]$ subtract $3.5B$ and on $[0.08,0.22]$ subtract $0.24$. The
resulting bounds on $rF_b-1$ are concave and exceed $0.020$ at both ends. For
$0.22\le B\le0.5$ use $1.22\cdot0.87-1>0.0126$. Finally when $B\ge0.5$ we have
$G/B<0.56$. By $I(H)\le0.52^{9/2}/2$ the right side is below $0.27B$ while the
left exceeds $0.61B$.
At the right endpoint $G=(19-4L)/9,\ H=10/(11+4L)$. Both decrease with $L$. If
$B\ge0.02$ decrease $L$ to zero, otherwise to $-17/88$. With the resulting $H$
estimate $I(H)$. In both cases $1/(3H)<3/8$ so
\[
I(H)\le H^{9/2}\sqrt{A_4 A_5},\quad
A_k=\sum_{j=0}^k\binom kj\frac{(3/8)^{k-j}(5/8)^j}{(2j+1)(2j+2)} ,
\]
where $A_4<0.0402,\ A_5<0.0259,\ \sqrt{A_4 A_5}<0.0323$. If $B\ge0.02$ the right
side $17.68G I(H)$ is below $0.80$ and the left exceeds $0.87\sqrt{5.5}-1>1$. If
$B<0.02$ then $G<2.2,\ H^{9/2}<0.91$ so the right side is below $1.15$ and the
left exceeds $\sqrt{5.5-34/88}-1>1.26$. Both endpoints give contradictions,
proving~\eqref{d11e10.1}.

\subsection{The nearest secant and the error from centering}\label{d11s11}
Return to the inverse normalization of \sect{sec:notation}.
Assume $R_1\le0.46$ and take $z,q,X,\widetilde v$ from
\eqref{eleven:ratios}. We claim that
\begin{equation}\label{d11e11.1}
	0.8<X<1.75 .
\end{equation}
The proof uses \eqref{d11e9.4} and the secant inequality
\eqref{eleven:secant}. Write $F$ for the complex secant
$11p(\zeta_1)/\zeta_1$, so $|F|\le1$.

\subsubsection{Errors in the symmetric functions}\label{d11s11.1}
Put $V=1-z$, $Y=11V-10$ and $R=|Y|=\sqrt{110q-10+11X}$.
By \eqref{rad:h}, $h(z)=(V^{11}-Y)/(10z^2)$.
For $2\le j\le 9$ define
\[
B_j=(j+1)(j+2)\int_0^1 t^j(1-t)
\left(1+(\sqrt X-1)t\right)^{9-j}\,dt .
\]
The integrand is nondecreasing in $\sqrt X$. Expanding the power
and integrating term by term gives
\begin{equation}\label{eleven:Bj}
	B_j=\sum_{\ell=0}^{9-j}\binom{9-j}\ell
	(\sqrt X-1)^\ell\frac{(j+1)(j+2)}{(j+\ell+1)(j+\ell+2)}.
\end{equation}
For $0\le \widetilde v\le1/3$ we have
\begin{equation}\label{d11e11.2}
    |F-h(z)| \le \widetilde v\,C(X,\widetilde v),
    \quad C(X,\widetilde v)=4.125B_2+4.09\sqrt {\widetilde v} B_3+2.888\widetilde v B_4
    +6.4\widetilde v^{3/2}\max(1,X^2).
\end{equation}
Indeed, denote by $e_j$ the elementary symmetric functions of the nine numbers
$\omega_i-z$. Expand $F$ at the center $z$. Since $e_1=0$ and
$|1-zt|=|1-t+tV|\le1+(\sqrt X-1)t$ we have
\begin{equation}\label{eleven:expansion}
	|F-h(z)|\le 11\sum_{j=2}^9\frac{|e_j|}{(j+1)(j+2)}B_j .
\end{equation}
Now $|e_2|\le 9\widetilde v/2$ and by \sect{d11s10.1},
\[
|e_3|\le\frac7{3\sqrt{72}}(9\widetilde v)^{3/2},\qquad
|e_4|\le\frac7{72}(9\widetilde v)^2 .
\]
This gives the first three terms of~\eqref{d11e11.2}. For $\widetilde v=0$ we
are done, so assume $\widetilde v>0$. On $|t|^2=3/(2\widetilde v)$ bound the
mean square of $\prod_{i=2}^{10}(1+t(\omega_i-z))$ by the quadratic mean to get
\[
\sum_{j=0}^9|e_j|^2(3/(2\widetilde v))^j\le(5/2)^9.
\]
For $j\ge5$ we have $B_j\le\max(1,X^2)$. By Cauchy's inequality the tail
contributes at most
\begin{equation}\label{eleven:tail2}
	\widetilde v^{5/2}\max(1,X^2)
	\sqrt{5.88^2+3.60^2\widetilde v+2.29^2\widetilde v^2+1.50^2\widetilde v^3+1.00^2\widetilde v^4}
	\le6.4\widetilde v^{5/2}\max(1,X^2).
\end{equation}
For $j=5,\ldots,9$, the five constants in \eqref{eleven:tail2}
bound $11(5/2)^{9/2}(2/3)^{j/2}/((j+1)(j+2))$, respectively.
Substituting in \eqref{eleven:expansion} proves \eqref{d11e11.2}.
Since $|F|\le1$ and $|h(z)|=|V^{11}-Y|/(10q)$, it follows that
\begin{equation}\label{d11e11.3}
	|V^{11}-Y|\le10q(1+\widetilde v C(X,\widetilde v)).
\end{equation}

\subsubsection{Excluding the lower range}\label{d11s11.2}
Table~\ref{el:smallX} bounds the terms of \eqref{d11e11.2}
for $X\le0.8$. Use the upper endpoint for $\sqrt X$ in
\eqref{eleven:Bj}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			X \;\text{range} & \sqrt X & \widetilde v & B_2 & B_3 & B_4 & C \\\midrule
			{}[0,0.6] & 0.775 & 1/3 & 0.390 & 0.400 & 0.430 & 4.30 \\
			{}[0.6,0.7] & 0.837 & 0.274 & 0.505 & 0.515 & 0.550 & 4.60 \\
			{}[0.7,0.75] & 0.867 & 0.264 & 0.570 & 0.580 & 0.612 & 4.92 \\
			{}[0.75,0.8] & 0.895 & 0.259 & 0.642 & 0.652 & 0.681 & 5.37 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds in \eqref{d11e11.2} for $X\le0.8$.}
	\label{el:smallX}
\end{table}

In the first row write $s=\sqrt q$. Then $s>0.28$ since $s^2>0.03+0.1(1-s)^2$.
We have $R\ge11s-1$. By $\widetilde v<0.396-q$ it suffices to show
\[
f(s):=11s-27.028s^2+43s^4>1+0.6^{11/2}.
\]
On $[0.28,0.33]$ we have $f'<0$ by convexity of $f'$ and comparison at the
endpoints. On $[0.33,0.63]$ the function $f$ is convex and
$f(0.385)>1.16,\ |f'(0.385)|<0.03$, so use the tangent. Thus $R-X^{11/2}$
exceeds the right side of~\eqref{d11e11.3}.
In the other three rows denote by $A,B$ the two endpoints for $X$ and by $c$ the
last column. It suffices to prove
\begin{equation}\label{eleven:LU}
	L(q):=\sqrt{110-(10-11A)/q}-B^{11/2}/\sqrt q
	>10\sqrt q(1+c(0.396-q))=:U(q).
\end{equation}
In \eqref{eleven:LU}, $L$ increases, while $U$ is maximal at
$(0.396+1/c)/3$. For each interval of $q$ in Table~\ref{el:LU},
evaluate $L$ at its left endpoint and $U$ at the point of the
interval closest to $(0.396+1/c)/3$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccc}\toprule
			A & q \;\text{interval} & L \;\text{lower} & U \;\text{upper} \\\midrule
			0.60 & [0.09,0.12] & 8.00 & 7.90 \\
			0.60 & [0.12,0.396] & 8.60 & 8.53 \\
			0.70 & [0.10,0.11] & 8.65 & 8.02 \\
			0.70 & [0.11,0.396] & 8.81 & 8.80 \\
			0.75 & [0.105,0.125] & 8.74 & 8.70 \\
			0.75 & [0.125,0.14] & 8.96 & 8.90 \\
			0.75 & [0.14,0.16] & 9.08 & 9.07 \\
			0.75 & [0.16,0.396] & 9.21 & 9.19 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Lower bounds for $L$ and upper bounds for $U$ in \eqref{eleven:LU}.}
	\label{el:LU}
\end{table}

The intervals in Table~\ref{el:LU} cover the range of $q$
allowed by \eqref{d11e9.4} in the last three rows of
Table~\ref{el:smallX}. Thus $X\le0.8$ is impossible.

\subsubsection{Excluding the upper range}\label{d11s11.3}
At $X=1.75,\ \widetilde v\le0.159$, \eqref{d11e11.2} gives $C(X,\widetilde v)<28.5$. Use
\begin{equation}\label{eleven:chord}
	B_j\le\frac{2+(j+1)X^{(9-j)/2}}{j+3}
\end{equation}
to bound the first three terms by taking chords of $(1+(\sqrt X-1)t)^{9-j}$. For
$X\ge1.75$ we have $\widetilde v<0.159$ and the largest exponent in
\eqref{eleven:chord} for $j=2,3,4$ is $7/2$. Thus
\[
C(X,\widetilde v)\le 28.5(X/1.75)^{7/2}.
\]
Also $X\le(1+\sqrt{0.396})^2<2.66,\ R<7.94$. Therefore
\[
\begin{split}
	10q(1+\widetilde v C(X,\widetilde v))
	&\le (X/1.75)^{7/2}\frac{10(1+28.5\cdot0.396)^2}{4\cdot28.5}\\
	&< (X/1.75)^{7/2}\big(1.75^{11/2}-7.94\big)
	\le X^{11/2}-R .
\end{split}
\]
The strict inequality contradicts \eqref{d11e11.3}. Together with
\sect{d11s11.2} it proves \eqref{d11e11.1}.
For $0.8<X<1.75$ we still have to compare the arguments of
$V^{11}$ and $Y$.

\subsubsection{The error in the middle range}\label{d11s11.4}
On $1\le X\le1.75$ we have
\begin{equation}\label{d11e11.4}
	C(X,\widetilde v)<7.63X^2.
\end{equation}
Set $r=\sqrt X-1\in[0,0.325]$. Then
\[
\widetilde v<d=7/30-0.2r-0.1r^2,\qquad
\sqrt {\widetilde v}\le\sqrt d\le f=0.484-0.206r-0.103r^2 ,
\]
by a tangent bound on the square root. Increase $\widetilde v,\sqrt {\widetilde
	v}$ in~\eqref{d11e11.2} to $d,f$ respectively to get the upper bound
\[
4.125 B_2+4.09 f B_3+2.888 d B_4+6.4df(1+r)^4 .
\]
In increasing powers of $r$ the coefficients through degree eight are bounded by
\[
7.51,\quad 28.23,\quad 46.74,\quad43.25,\quad
24.36,\quad 8.82,\quad 2.0,\quad 0.21,\quad 0,
\]
by \eqref{eleven:Bj}. For example, the first three coefficients
in powers of $r$ are $(1,4.2,8.4)$ for $B_2$, $(1,4,50/7)$
for $B_3$ and $(1,25/7,75/14)$ for $B_4$. Subtract the polynomial
majorant from $7.63(1+r)^4$. All coefficients of $r^j$ with
$j\ge2$ in the difference are nonpositive. The difference is
therefore concave on $[0,0.325]$. Its values at both endpoints
exceed $0.07$, proving \eqref{d11e11.4}.

\subsection{The argument of the nearest secant}\label{d11s12}
We now use the argument of $V^{11}/Y$ to exclude the entire
interval in \eqref{d11e11.1}. We will prove
\begin{equation}\label{d11e12.1}
	R_1=\min_{1\le i\le 10} |\zeta_i|/11>0.46.
\end{equation}

\subsubsection{A scalar inequality}\label{d11s12.1}
Suppose $R_1\le0.46$. By \eqref{d11e9.4} and
\eqref{d11e11.1}, the variables in \eqref{eleven:ratios} satisfy
\begin{equation}\label{d11e12.2}
	0.8<X<1.75,\qquad q>0.03+0.10X,\qquad
	q+\widetilde v<0.396,\qquad \widetilde v<1/3-0.10X.
\end{equation}
Recall that $V=1-z$, $Y=11V-10$ and $R=|Y|$.
Since \eqref{d11e12.2} gives $q>0$, dividing \eqref{d11e11.3}
by $\sqrt q$ gives
\begin{equation}\label{d11e12.3}
	\frac{|V^{11}-Y|}{\sqrt q}
	\le 10\sqrt q\,(1+\widetilde v C(X,\widetilde v)).
\end{equation}
For $X\ge1$ use $C<7.63 X^2$ from \eqref{d11e11.4}.
For $X\le1$ use Table~\ref{el:errors}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			X \;\text{range} & \widetilde v \;\text{upper} & B_2 & B_3 & B_4 & C \\\midrule
			{}[0.8,0.9] & 0.254 & 0.808 & 0.815 & 0.833 & 6.46 \\
			{}[0.9,0.96] & 0.244 & 0.920 & 0.924 & 0.932 & 7.12 \\
			{}[0.96,1] & 0.238 & 1 & 1 & 1 & 7.63 \\
			{}[0.8,1],\ q\ge0.25 & 0.146 & 1 & 1 & 1 & 6.48 \\
			{}[0.8,1],\ q\ge0.30 & 0.096 & 1 & 1 & 1 & 5.87 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds for the error in \eqref{d11e12.3} for $X\le1$.}
	\label{el:errors}
\end{table}

Compute $B_j$ from \eqref{eleven:Bj}. In the first two rows increase $\sqrt X$
to $0.949,0.98$ respectively. If $C\le c$ write
\begin{equation}\label{eleven:U}
	U(q,c)=10\sqrt q(1+c(0.396-q)),\qquad
	U_*(c)=\frac{20(1+0.396c)^{3/2}}{3\sqrt{3c}} .
\end{equation}
Then the right side of~\eqref{d11e12.3} is at most $U(q,c)$ with maximum at
$q=(0.396+1/c)/3$ equal to $U_*(c)$.

\subsubsection{Bounds on the arguments}\label{d11s12.2}
Take $\Ima V>0$ and let $\theta=\arg V,\ \phi=\arg Y$ lie in $(0,\pi)$. Write
$D=11\theta-\phi$. This is possible since $q>(1-\sqrt X)^2$ and $q<(1+\sqrt
X)^2$, conjugating if necessary. By
\begin{equation}\label{eleven:angles}
	\cos\theta=\frac{X+1-q}{2\sqrt X},\qquad
	\cos\phi=\frac{5.5(X+1-q)-10}{R}
\end{equation}
the function $D$ increases for fixed $X$ with $q$. Indeed $R^2\partial_\theta
D=55(X+21q-1)>0$. For fixed $q$,
\begin{equation}\label{eleven:angleD}
	-\partial_XD=\frac{1}{\Ima V}\left(2.25-
	\frac{2.75(1-q)}X+\frac{\Rea Y}{2R^2}\right).
\end{equation}
The expression in parentheses in \eqref{eleven:angleD} increases in $X$ since
$\partial_X(\Rea Y/R^2)=(665.5q-5.5)/R^4$. For a lower bound in $X$ compare only
the endpoint values of $D$. For $X\ge1,\ q\ge0.25$ the bracket is positive and
the upper bound on $D$ is obtained at $X=1$.
In Table~\ref{el:angles} $q_0$ is a lower bound on $q$. The last column gives
strict lower bounds on $D$ using $q=q_0$ at both endpoints for $X$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccc}\toprule
			X & q_0 & D \;\text{lower} \\\midrule
			{}[0.8,0.9] & 0.11 & 1.7 \\
			{}[0.8,0.9] & 0.13 & 2.10 \\
			{}[0.9,1] & 0.12 & 2.10 \\
			{}[1,1.25] & 0.13 & 2.29 \\
			{}[1.25,1.45] & 0.155 & 2.29 \\
			{}[1.45,1.60] & 0.175 & 2.29 \\
			{}[1.60,1.75] & 0.19 & 2.03 \\
			{}[1,1.75] & 0.25 & 2.73 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Lower bounds for $D=11\theta-\phi$.}
	\label{el:angles}
\end{table}

For example at $(X,q)=(1.60,0.175)$ we have $\theta>0.288,\ \phi<0.872$. At
$X=1$, Table~\ref{el:anglesupper} gives the complementary upper bounds on $D$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			q & 0.25 & 0.29 & 0.32 & 0.35 & 0.38 & 0.396 \\\midrule
			\theta \;\text{upper} & 0.506 & 0.546 & 0.574 & 0.601 & 0.627 & 0.641 \\
			\phi \;\text{lower} & 1.64 & 1.67 & 1.695 & 1.715 & 1.736 & 1.745 \\
			D \;\text{upper} & 3.93 & 4.35 & 4.62 & 4.90 & 5.17 & 5.31 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for $D=11\theta-\phi$ at $X=1$.}
	\label{el:anglesupper}
\end{table}

Use $3.1415<\pi<3.1416$ and alternating sine and cosine series through orders
ten to thirteen. We shall use $D$ in
\begin{equation}\label{d11e12.4}
	|V^{11}-Y|^2=R^2+X^{11}-2RX^{11/2}\cos D .
\end{equation}

\subsubsection{Squared distance at most one}\label{d11s12.3}
For the upper bound on $D$ first increase $q$ to the upper endpoint and use
$\theta\le\arcsin\sqrt q,\ \phi\ge\phi(1,q)$. For fixed $q$ the angle $\phi$
decreases with $X$ as follows by differentiating $\cos\phi$. Hence
\[
\begin{array}{c|ccc}
	q\text{ upper bound}&0.25&0.30&0.396\\ \hline
	D\text{ upper bound}&4\pi/3&4.71&5.80
\end{array}
\]
For the three columns use $\theta\le\pi/6,\ \theta<0.58,\ \theta<0.682$ and
$\phi>1.64,1.68,1.745$ respectively.
For $q\le0.25$ first take $X\le0.9,\ q\le0.13$. Here $\cos D<0$, so the left
side of~\eqref{d11e12.3} is at least $\sqrt{110-1.2/0.11}>9.95$ whereas the
right side is at most $U(0.13,6.46)<9.82$, a contradiction. Otherwise
Table~\ref{el:angles} and the bound $D<4\pi/3$ give $\cos D\le-0.5$.
By~\eqref{d11e12.4},
\begin{equation}\label{eleven:Xsmall}
	\frac{|V^{11}-Y|}{\sqrt q}
	\ge\sqrt{110+(11X-10)/q}+X^{11/2} .
\end{equation}
On the first three intervals in Table~\ref{el:errors},
the right side of \eqref{eleven:Xsmall} exceeds $10.30,11.00,11.38$,
respectively. Use $q\ge0.13$, $q\ge0.12$ and $q\le0.25$ in the
respective intervals. By \eqref{eleven:U}, the corresponding
values of $U_*(c)$ are below $10.20,10.80,11.26$. Each comparison
contradicts \eqref{d11e12.3}.
For $0.25\le q\le0.30$, we have $\cos D\le0$, so the left side is at least
$\sqrt{110-1.2/0.25}>10.25$ and the right at most $U(0.25,6.48)<9.74$. Finally
for $q\ge0.30$ we have $\cos D<0.90$, the left side is at least
$\sqrt{110-1.2/0.30}-0.90/\sqrt{0.30}>8.65$ and the right at most
$U(0.30,5.87)<8.58$. This excludes $X\le1$.

\subsubsection{Squared distance at least one with a small mean}\label{d11s12.4}
Suppose $X\ge1$ and $q\le0.25$. Write $y=X^2$. By \sect{d11s12.2}, $D<3.93$ and
on $1\le X\le1.60$ we have $D>2.29$ while on $1.60\le X\le1.75$ we have
$D>2.03$. By~\eqref{d11e12.4},
\[
\frac{|V^{11}-Y|}{\sqrt q}\ge
\sqrt{70+44X}+
\begin{cases}
	1.30y^{11/4} & (1\le X\le1.60),\\
	0.86y^{11/4} & (1.60\le X\le1.75).
\end{cases}
\]
using $\cos D<-0.65,-0.43$ respectively. On the other hand, on $1\le y\le1.75^2$ we have
\[
U_*(7.63y)<4.05+7.23y,
\]
since $y^{-1/2}(1+ay)^{3/2}$ has second derivative $3/(4y^{5/2}\sqrt{1+ay})$ and
the endpoints suffice.
In the first interval $\sqrt{70+44\sqrt y}\ge9.93+0.74y$ by concavity and
comparison of endpoints. By
\begin{equation}\label{d11e12.5}
	\max_{y\ge0}(A y-B y^{11/4})
	=\frac{7A}{11}\left(\frac{4A}{11B}\right)^{4/7}
	\qquad(A,B>0)
\end{equation}
we have $6.49 y-1.30 y^{11/4}<5.84<9.93-4.05$, so the left side exceeds the
right. In the second interval $7.23y-0.86y^{11/4}$ decreases and at $y=2.56$ is
below $7.2$ while $\sqrt{70+44X}>11.84$, again a contradiction.

\subsubsection{Squared distance at least one with a larger mean}\label{d11s12.5}
Suppose $X\ge1$ and $q\ge0.25$. Project in the direction with argument
$\phi+\alpha$ the vector $Y-V^{11}$ to obtain
\begin{equation}\label{eleven:projection}
	\frac{|V^{11}-Y|}{\sqrt q}\ge
	\sqrt{110+(11X-10)/q}\cos\alpha+
	\frac{\cos(D-\pi-\alpha)}{\sqrt q}\,y^{11/4}.
\end{equation}
Table~\ref{el:project} compares the two sides of \eqref{d11e12.3}.
For the lower bound $A+B y^{11/4}$, use \eqref{eleven:projection}
and minimize $\cos(D-\pi-\alpha)$ at the two ends of the interval
for $D$, using $D>2.73$ from Table~\ref{el:angles}. For the upper
bound $a+by$, evaluate $U(q,7.63y)$ at the left endpoint of the
$q$ interval, since it decreases for $q\ge0.25$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			q & \alpha & A & B & a & b & a+\max(b y-B y^{11/4}) \;\text{upper} \\\midrule
			{}[0.25,0.29] & 0.38 & 9.87 & 1.25 & 5 & 5.57 & 9.72 \\
			{}[0.29,0.32] & 0.47 & 9.46 & 0.92 & 5.39 & 4.36 & 9.22 \\
			{}[0.32,0.35] & 0.49 & 9.35 & 0.50 & 5.66 & 3.29 & 9.16 \\
			{}[0.35,0.38] & 0.60 & 8.74 & 0.22 & 5.92 & 2.08 & 8.64 \\
			{}[0.38,0.396] & 0.70 & 8.09 & 0.15 & 6.17 & 0.76 & 6.90 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Projection bounds for $X\ge1$ and $q\ge0.25$.}
	\label{el:project}
\end{table}

Use~\eqref{d11e12.5} for the last column, comparing seventh powers. Since the
last column is below the third throughout, \eqref{d11e12.3} is impossible. This
proves~\eqref{d11e12.1}.

\subsection{Quadratic and cubic errors for the nearest secant}\label{d11s13}
Use the notation of \sect{d11s11.1}, dropping the assumption $R_1\le0.46$. Take
$V=1-z=r e^{i\theta}$, conjugating if necessary so that $0\le\theta\le\pi$.
Define
\[
A_j(V)=(j+1)(j+2)\int_0^1 t^j(1-t)(1-t+tV)^{9-j}\,dt,\qquad
B_j=A_j(r).
\]
To keep cancellation in the integrals, for $0\le \widetilde v\le1/3$ use
\begin{equation}\label{d11e13.1}
	\begin{split}
		&\left|11\int_0^1(1-t)\prod_{i=2}^{10}(1-t\omega_i)\,dt
		-\frac{V^{11}-11V+10}{10z^2}\right|\\
		&\quad\le \widetilde v\left(4.125|A_2(V)|+4.09\sqrt {\widetilde v} |A_3(V)|+
		2.888\widetilde vB_4+6.4\widetilde v^{3/2}\max(1,r^4)\right).
	\end{split}
\end{equation}
At $z=0$ use the removable value of the quotient. To obtain
\eqref{d11e13.1}, retain the integrals multiplying $e_2$ and
$e_3$ in the expansion leading to \eqref{eleven:expansion}
until after integration. Their moduli then involve $|A_2(V)|$
and $|A_3(V)|$. Use \eqref{eleven:tail2} for $j\ge5$.

\subsubsection{Two complex polynomials}\label{d11s13.1}
For $0.8\le r\le1.35,\ \theta_0\le\theta\le0.75$ we have
\begin{equation}\label{d11e13.2}
	|A_j(V)|\le B_j\sqrt{1-k_j/H},\qquad j=2,3,
\end{equation}
where
\[
H=\begin{cases}
	1.12,&0.8\le r\le1,\\
	1.24,&1<r\le1.2,\\
	1.56,&1.2<r\le1.35 .
\end{cases}
\]
Table~\ref{el:kcoef} lists $k_j$ and the numbers $b_d$ for the proof.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccccc}\toprule
			\theta_0 & k_2 & k_3 & b_1 & b_2 & b_3 & b_4 & b_5 & b_6 & b_7 \\\midrule
			0.32 & 0.285 & 0.207 & 0.10 & 0.39 & 0.85 & 1.42 & 2.05 & 2.40 & 0.97 \\
			0.38 & 0.374 & 0.280 & 0.14 & 0.55 & 1.16 & 1.89 & 2.64 & 2.40 & 0.97 \\
			0.43 & 0.451 & 0.343 & 0.18 & 0.69 & 1.44 & 2.29 & 3.09 & 2.40 & 0.97 \\
			0.48 & 0.529 & 0.409 & 0.225 & 0.85 & 1.73 & 2.68 & 3.47 & 2.40 & 0.97 \\
			0.53 & 0.602 & 0.473 & 0.27 & 1.02 & 2.03 & 3.04 & 3.64 & 2.40 & 0.97 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Constants in \eqref{d11e13.2} and lower bounds for the angular factors.}
	\label{el:kcoef}
\end{table}

For example, for $1\le r\le1.2,\ 0.43\le\theta\le0.75$ we have
$|A_2(V)|<0.798B_2,\ |A_3(V)|<0.851B_3$.

\subsubsection{Verification of the bounds}\label{d11s13.2}
Since $0<d\theta<2\pi$ endpoint comparison gives $2-2\cos(d\theta)\ge b_d$. Use
the alternating cosine series through degree sixteen, reducing larger arguments
using $3.14159<\pi<3.14160$ to $[0,\pi/2]$.
For given $j$ write $A_j(V)=\sum_{\ell=0}^{9-j}a_\ell V^\ell/N$. Binomial
expansion and the beta integral give
\[
\begin{array}{c|c|rrrrrrrr}
	j&N&a_0&a_1&a_2&a_3&a_4&a_5&a_6&a_7\\\hline
	2&660&16&42&72&100&120&126&112&72\\
	3&462&7&24&50&80&105&112&84&0
\end{array}
\]
Indeed $a_\ell/N=(j+1)(j+2)\binom{9-j}\ell
(j+\ell)!(10-j-\ell)!/11!$. Thus
\[
B_j^2-|A_j(V)|^2
\ge \frac1{N^2}\sum_{d=1}^{9-j}\sum_{\ell=0}^{9-j-d}
b_d a_\ell a_{\ell+d} r^{2\ell+d}.
\]
Put $C_d=\sum_{\ell=0}^{9-j-d} a_\ell a_{\ell+d},\ M_d=\sum_{\ell=0}^{9-j-d}(2\ell+d)a_\ell a_{\ell+d}$.
Expanding the two sums gives Table~\ref{el:cdcoef}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccccc}\toprule
			j & \text{term} & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\\midrule
			2 & C_d & 60192 & 49104 & 35552 & 22476 & 11904 & 4816 & 1152 \\
			2 & M_d & 525888 & 415008 & 289344 & 175944 & 89664 & 34944 & 8064 \\
			3 & C_d & 34936 & 25300 & 15400 & 7623 & 2800 & 588 & 0 \\
			3 & M_d & 291896 & 199760 & 113960 & 52668 & 18032 & 3528 & 0 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Coefficients $C_d$ and $M_d$ for $1\le d\le7$.}
	\label{el:cdcoef}
\end{table}

Set
\[
K_j=\frac{\sum_{d=1}^{9-j} b_d C_d}{N^2},\qquad
m_j=\frac{\sum_{d=1}^{9-j} b_d M_d}{\sum_{d=1}^{9-j} b_d C_d}.
\]
Taking the scalar products of the corresponding rows gives
\[
K_j\ge k_j,\qquad 7.9<m_2<8.1,\qquad
7.27<m_3<7.60 .
\]
By the weighted arithmetic-geometric mean inequality $B_j^2-|A_j(V)|^2\ge k_j r^{m_j}$.
Finally $B_j^2/r^{m_j}$ is convex in $\log r$ since it is a nonnegative linear
combination of exponentials. Check at the four endpoints that it does not exceed
the corresponding $H$. At $0.8,1,1.2,1.35$ the values of $B_2$ are at most
$0.428,1,2.270,4.064$ respectively and the values of $B_3$ are at most
$0.435,1,2.151,3.655$. For $r<1$ use an upper bound on $m_j$ and for $r>1$ a
lower bound. For example $1.2^{0.27}>1.049$ follows by using $\log(1.2)>0.18$
and $e^x\ge1+x+x^2/2$ at $x=0.0486$. This proves~\eqref{d11e13.2}.

\subsection{The smallest radius between 0.46 and 0.50}\label{d11s14}
By \eqref{d11e12.1} it remains to consider
\[
0.46<R_1=\tfrac1{11}\min_{1\le i\le 10}|\zeta_i|\le0.50,\qquad
|\zeta_1|=11R_1 .
\]
We prove
\begin{equation}\label{d11e14.1}
	\left|1-\tfrac19\sum_{j=2}^{10}\omega_j\right|>1.
\end{equation}
In the notation of \eqref{eleven:ratios}, \eqref{d11e14.1} says
that $r=|1-z|>1$. We will first exclude $r\le0.8$ and then
$0.8\le r\le1$.

\subsubsection{Parameter ranges}\label{d11s14.1}
In the notation of \sect{d11s9} set
\[
L=1.65+13.74R_1^2,\quad d=L+1-11R_1,\quad
w=\left|1+\sum_{j=2}^{10}\omega_j\right| .
\]
Then $5.06<11R_1\le5.5,\ 0<d\le0.585$. In the lower bound for
\eqref{eleven:lift} replace $0.11$ by $0.12$ to obtain $w>11R_1-1.12$. The
needed comparison is
\[
0.12\cdot11R_1-d-d^2+\frac{11R_1}{11R_1+2+d}(d+0.12)^2
\ge 0.12\cdot5.06-d-d^2+0.66(d+0.12)^2>0,
\]
Substitute $d=0.585$. With the notation of \sect{d11s9.4}, put
$V=1-z$ and $r=|V|$, so that $X=r^2$.
Since $w^2=10+90q-9X,\ 1+9(q+\widetilde v)=R_1^2 W_2<L\le5.085$,
\begin{equation}\label{d11e14.2}
	0.061+0.1X<q<0.266+0.1X,\quad q+\widetilde v<0.454,\quad
	\widetilde v<0.352-0.1X .
\end{equation}
The upper bound on $q$ in \eqref{d11e14.2} follows from~\eqref{d11e10.1}, which
gives $3w^2<20R_1^2W_2$. The points cannot all coincide since then $R_1=1$. For
the bound on $\widetilde v$ in \eqref{d11e14.2}, use $90\widetilde
v+9X<10L-(11R_1-1.12)^2\le50.85-4.38^2$. We have $\widetilde v<1/3$ since for
$X<0.19$ one has $q\ge(1-\sqrt X)^2>0.31$.
Put $Y=11V-10,\ R=|Y|$. Keeping the individual factors $B_j$ in the tail
estimate \eqref{eleven:tail2}, the argument of \eqref{d11e13.1} gives
\begin{equation}\label{d11e14.3}
	\frac{|V^{11}-Y|}{\sqrt q}\le 10\sqrt q(1+\widetilde vC),\quad
	R^2=110q-10+11X,
\end{equation}
where
\begin{equation}\label{eleven:C}
	C=4.125|A_2(V)|+4.09\sqrt {\widetilde v} |A_3(V)|+2.888\widetilde vB_4+
	\widetilde v^{3/2}\sqrt{\sum_{j=5}^9 h_j^2 B_j^2 \widetilde v^{j-5}},
	\; (h_5,\ldots,h_9)=(5.88,3.60,2.29,1.50,1).
\end{equation}
For the last term retain $B_j$ in the Cauchy bound of \sect{d11s11.1}.

\subsubsection{Excluding the lower range}\label{d11s14.2}
At $r=0.75$ and $r=0.8$, the entries in each row of
\eqref{el:radialB} bound the corresponding $B_j$ from above.
\begin{equation}\label{el:radialB}
	\begin{array}{c|rrrrrrrr}
		&B_2&B_3&B_4&B_5&B_6&B_7&B_8&B_9\\\hline
		0.75&0.346&0.351&0.390&0.442&0.527&0.642&0.796&1\\
		0.80&0.428&0.435&0.475&0.526&0.605&0.707&0.837&1
	\end{array}
\end{equation}
The upper bounds follow by expanding the binomials in the integrals. Thus for
$r\le0.75$ we have $C<3.4$ and for $0.75\le r\le0.8$ we use $\widetilde v<0.296$
to get $C<3.80$.
In the first interval put $s=\sqrt q,\ s^2>0.061+0.1(1-s)^2$, so $s>0.32$. Using
$R\ge11s-1$ in~\eqref{d11e14.3} we get
\[
f(s)=11s-25.436s^2+34s^4\le 1+0.75^{11}.
\]
But $f'$ is convex on $[0.32,0.40]$ with negative endpoint values. On
$[0.40,0.674]$ we have $f''>14$ and $f(0.43)>1.18,\ |f'(0.43)|<0.12$. Taylor's
inequality gives a contradiction.
On the second interval the left side of~\eqref{d11e14.3} is at least
$\sqrt{110-3.8125/q}-0.8^{11}/\sqrt q$, an increasing function. On
$[0.117,0.15]$ and $[0.15,0.454]$ it exceeds $8.53,8.97$ respectively. Bound the
right side by
\[
U(q,c)=10\sqrt q(1+c(0.454-q)),\quad c=3.80
\]
which on the two intervals is below $8.36,8.94$ respectively, by substitution of
$0.15$ and $(0.454+1/c)/3$. By~\eqref{d11e14.2} we have $q>0.117$, a
contradiction.

\subsubsection{The error up to modulus one}\label{d11s14.3}
Here $q\in(0.125,0.366)$ and after conjugation $0<\theta=\arg V<\pi$. Put
\[
t=1-X^{3/2},\qquad 0\le t\le0.488 .
\]
We bound the expression in \eqref{eleven:C} by $c(1-t)$
using the values of $c$ in Table~\ref{el:upone}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			q & \theta_0 & \widetilde v \;\text{upper} & \lvert A_2\rvert/B_2 & \lvert A_3\rvert/B_3 & c \\\midrule
			{}[0.125,0.16] & 0.32 & 0.288 & 0.864 & 0.904 & 7.40 \\
			{}[0.16,0.186] & 0.38 & 0.288 & 0.817 & 0.867 & 7.11 \\
			{}[0.186,0.227] & 0.43 & 0.268 & 0.773 & 0.834 & 6.64 \\
			{}[0.227,0.25] & 0.48 & 0.229 & 0.727 & 0.797 & 5.94 \\
			{}[0.25,0.275] & 0.48 & 0.204 & 0.727 & 0.797 & 5.67 \\
			{}[0.275,0.30] & 0.53 & 0.179 & 0.681 & 0.761 & 5.15 \\
			{}[0.30,0.33] & 0.53 & 0.154 & 0.681 & 0.761 & 4.88 \\
			{}[0.33,0.366] & 0.53 & 0.124 & 0.681 & 0.761 & 4.57 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds for $C/r^3$ when $0.8\le r\le1$.}
	\label{el:upone}
\end{table}

Indeed $\cos\theta=(r+(1-q)/r)/2$. Comparing endpoints gives $\theta\ge\theta_0$
and also $\theta\le\arcsin\sqrt q<0.75$. Columns four and five follow from
\eqref{d11e13.2}. Increase $\widetilde v$ and both ratios to the indicated upper
bounds. The resulting bound on $C/r^3$ is convex in $\log r$. The last square
root divided by $r^3$ is the Euclidean norm of a vector of nonnegative convex
functions, hence also convex. Compare only $0.8,1$. At $r=0.8$
\eqref{el:radialB} bounds the radical by $3.45$ and the first three $B_j$ by
$0.428,0.435,0.475$. At $r=1$ we have $B_j=1$ and the radical is at most $6.4$.
This gives the last column.

\subsubsection{Arguments}\label{d11s14.4}
Put $D=11\theta-\arg Y$ with $0<\arg Y<\pi$. Table~\ref{el:projectone} gives
lower bounds $l-bt+a(1-t)^{11/3}$ for the left side of~\eqref{d11e14.3} and
upper bounds $U_0-kt$ for the right.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			q & D \;\text{lower} & D \;\text{upper} & l & b & a & U_0 & k \\\midrule
			0.125\text{ to }0.14 & 1.45 & 3.00 & 10.82 & 3.20 & -0.35 & 10.73 & 4.90 \\
			0.14\text{ to }0.15 & 1.80 & 3.00 & 10.80 & 2.85 & 0.55 & 11.11 & 5.09 \\
			0.15\text{ to }0.16 & 1.99 & 3.00 & 10.78 & 2.64 & 0.98 & 11.47 & 5.26 \\
			0.16\text{ to }0.175 & 2.18 & 3.40 & 10.75 & 2.45 & 1.34 & 11.69 & 5.29 \\
			0.175\text{ to }0.186 & 2.46 & 3.40 & 10.73 & 2.26 & 1.72 & 12.05 & 5.45 \\
			0.186\text{ to }0.227 & 2.62 & 3.86 & 10.69 & 2.07 & 1.56 & 12.04 & 7.16 \\
			0.227\text{ to }0.25 & 3.0 & 4.13 & 10.67 & 1.73 & 1.09 & 11.21 & 6.05 \\
			0.25\text{ to }0.275 & 3.0 & 4.43 & 10.65 & 1.56 & 0.52 & 10.79 & 5.31 \\
			0.275\text{ to }0.30 & 3.0 & 4.71 & 10.64 & 1.42 & 0 & 10.10 & 4.33 \\
			0.30\text{ to }0.33 & 3.0 & 5.05 & 10.63 & 1.31 & -0.62 & 9.61 & 3.47 \\
			0.33\text{ to }0.366 & 3.0 & 5.45 & 10.61 & 1.19 & -1.18 & 9.01 & 2.42 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Comparison in \eqref{d11e14.3} for $0.8\le r\le1$.}
	\label{el:projectone}
\end{table}

For the lower argument bounds take the smallest $q$ in each row and compare
$X=0.64,1$. For the upper bounds substitute the largest $q$ in $11\arcsin\sqrt
q-\arg Y|_{X=1}$ as in \sect{d11s12.2} and \sect{d11s12.3}. Use
\[
|Y-V^{11}|/\sqrt q\ge R/\sqrt q-(1-t)^{11/3}\cos D/\sqrt q .
\]
The first term is concave in $t$. Comparing $t=0,0.488$ gives $l-bt$. For the
second use $-\cos D/\sqrt q\ge a$.
For the first five rows take the upper endpoint of $q$ denoted by $q_1$ and use
$\widetilde v\le0.252+0.074t$ and the upper bound
$10\sqrt{q_1}(1+c(0.252-0.178t-0.074t^2))$. Thus in rows one through five the
right side is at most $U_0-kt-2t^2$. For the other rows use the maximum of
$U(q,c)$ minus the minimum of $10c\sqrt q(0.454-q)$ times $t$.
In the first row use $X\le0.79,\ t>0.297$. For $a\le0$ lower $a(1-t)^{11/3}$ to
$a$. For $a>0$ use $(1-t)^{11/3}\ge1-11t/3+3.5t^2$ by a cubic Taylor bound.
Specifically in the seven rows with $a>0$ use $e=2$ for the first five and $e=0$
thereafter. Then
\[
l+a-U_0-\frac{(\max(0,11a/3+b-k))^2}{14a+4e}>0.08,
\]
by minimization of the quadratic lower bound. This gives a strict contradiction
in every row.

\subsection{The intermediate range for the nearest secant}\label{d11s15}
Under the assumption $0.46<R_1\le0.50$, we strengthen
\eqref{d11e14.1} to
\begin{equation}\label{d11e15.1}
	r=\left|1-\tfrac19\sum_{j=2}^{10}\omega_j\right|>1.20 .
\end{equation}
By \eqref{d11e14.1}, $r>1$. Suppose $1<r\le1.20$ and write
\[
X=r^2,\quad y=r^4,\quad t=y-1,\qquad
0\le t\le1.0736 .
\]
Call $1\le r\le1.10$ the first interval and $1.10\le r\le1.20$ the second.
By~\eqref{d11e14.2},
\begin{equation}\label{d11e15.2}
	0.061+0.1X<q<0.266+0.1X,\quad q+\widetilde v<0.454,\quad \widetilde v<0.352-0.1X.
\end{equation}
By \eqref{d11e15.2}, $0.161<q<0.410$ and on the first interval $q<0.387$. Take
$0<\theta=\arg V<\pi,\ \phi=\arg Y\in(0,\pi)$ where $V=1-z,\ Y=11V-10,\ R=|Y|$.
By~\eqref{d11e14.3} every real $\alpha$ satisfies
\begin{equation}\label{d11e15.3}
	\frac{R\cos\alpha}{\sqrt q}
	+\frac{\cos(D-\pi-\alpha)}{\sqrt q}y^{11/4}
	\le 10\sqrt q(1+\widetilde v C),\qquad D=11\theta-\phi .
\end{equation}
The left side is obtained by projecting $Y-V^{11}$ in the direction with
argument $\phi+\alpha$ and dividing by $\sqrt q$. We give incompatible upper and
lower bounds.

\subsubsection{The error}\label{d11s15.1}
Write $B_j=A_j(r)$. Take $\theta_0\le\theta$. By \sect{d11s13.1} we have
$|A_2(V)|\le u B_2,\ |A_3(V)|\le w B_3$ where
\[
\begin{array}{c|ccccc}
	\theta_0&0.32&0.38&0.43&0.48&0.53\\ \hline
	u&0.878&0.836&0.798&0.758&0.718\\
	w&0.913&0.880&0.851&0.819&0.787
\end{array}
\]
Use $H=1.24,\ \theta\le\arcsin\sqrt{0.410}<0.75$ here. For $d=r-1$ we have
\[
B_2/y\le1+0.474d,\quad B_3/y\le1+0.188d,\quad B_4/y\le1,
\]
since $B_j/r^4$ is a nonnegative linear combination of integer powers, convex as
a function of $r$. Substitute $r=1,1.20$. On the first interval also use
$B_2/y\le1.036,\ B_3/y\le1.011$ by substituting $1,1.10$. Thus for the two
intervals respectively use
\begin{equation}\label{d11e15.4}
	C/y\le4.125u a+4.09 w b\sqrt {\widetilde v}+2.888\widetilde v+6.4\widetilde
	v^{3/2},\qquad
	(a,b)=(1.036,1.011),\ (1.095,1.038).
\end{equation}

We may also replace $a,b$ simultaneously by one if we replace $\widetilde
v,\sqrt {\widetilde v}$ on the right by $0.252,0.502$ respectively. Indeed
substitution of
\[
\widetilde v\le0.252-0.2d,\qquad\sqrt {\widetilde v}\le0.502-0.199d,\qquad
\widetilde v^{3/2}\le0.252\cdot0.502-0.142d
\]
and $a=1+0.474d,\ b=1+0.188d$ gives a decreasing quadratic in $d$. It suffices
to check the linear coefficient which is bounded above by
\[
4.125\cdot0.878\cdot0.474+4.09\cdot0.787(0.188\cdot0.502-0.199)
-0.2\cdot2.888-6.4\cdot0.142<0 .
\]

In Table~\ref{el:intermediate}, subscripts $1$ and $2$ refer to
$1\le r\le1.10$ and $1.10\le r\le1.20$, respectively. For
interval $i$, $\theta_i$ is the lower bound for $\theta$ used
in \eqref{d11e13.2}, and $\gamma_i$ bounds $C/y$. We obtain
\begin{equation}\label{d11e15.5}
	10\sqrt q(1+\widetilde v C)\le A+b_i y .
\end{equation}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			q & \theta_1 & \theta_2 & \gamma_1 & \gamma_2 & A & b_1 & b_2 \\\midrule
			0.161\text{ to }0.212 & 0.38 & 0.32 & 6.80 & 7.06 & 4.30 & 7.93 & 8.23 \\
			0.212\text{ to }0.237 & 0.43 & 0.38 & 6.58 & 6.80 & 4.605 & 7.34 & 7.59 \\
			0.237\text{ to }0.259 & 0.43 & 0.38 & 6.34 & 6.80 & 4.87 & 6.71 & 7.19 \\
			0.259\text{ to }0.285 & 0.48 & 0.43 & 5.87 & 6.33 & 5.09 & 5.83 & 6.29 \\
			0.285\text{ to }0.305 & 0.48 & 0.43 & 5.58 & 6.04 & 5.34 & 5.04 & 5.46 \\
			0.305\text{ to }0.323 & 0.48 & 0.43 & 5.37 & 5.82 & 5.53 & 4.43 & 4.80 \\
			0.323\text{ to }0.343 & 0.53 & 0.48 & 4.95 & 5.38 & 5.69 & 3.70 & 4.01 \\
			0.343\text{ to }0.360 & 0.53 & 0.48 & 4.73 & 5.16 & 5.86 & 3.08 & 3.36 \\
			0.360\text{ to }0.375 & 0.53 & 0.48 & 4.54 & 4.96 & 6.00 & 2.57 & 2.80 \\
			0.375\text{ to }0.387 & 0.53 & 0.48 & 4.37 & 4.79 & 6.13 & 2.12 & 2.32 \\
			0.387\text{ to }0.410 &  & 0.53 &  & 4.44 & 6.23 &  & 1.86 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds on the right side of \eqref{d11e15.3}.}
	\label{el:intermediate}
\end{table}

For row one use $\cos\theta\le0.45r+0.4695/r$ at both ends of each interval. For
other rows evaluate $\cos\theta=(r+(1-q)/r)/2$ at the lower end for $q$ and the
upper end for $r$ on each interval, since for $r\ge1$ it increases in $r$. In
the first two rows and the second interval of row three take the improvement
after~\eqref{d11e15.4}. Elsewhere take $\widetilde v=0.454-q_0$
in~\eqref{d11e15.4}, with $q_0$ the left endpoint of the row.
Except in row one $10\sqrt q(1+(0.454-q)\gamma_i y)$ decreases with $q$, so
substitution of $q_0$ gives~\eqref{d11e15.5}. For example in the first interval
of row three use
\begin{gather*}
	4.125\cdot0.798\cdot1.036+4.09\cdot0.851\cdot1.011\cdot0.466
	+2.888\cdot0.217+6.4\cdot0.217\cdot0.466<6.34 ,\\
	10\sqrt{0.237}\cdot0.217\cdot6.34<6.71.
\end{gather*}
In the first row use
\[
\max_{0\le q\le0.454}10\sqrt q(1+(0.454-q)\gamma_i y)
=\frac{20(1+0.454\gamma_i y)^{3/2}}{3\sqrt{3\gamma_i y}}.
\]
This is convex in $y$, so compare $1,2.074$.

\subsubsection{Arguments and projections}\label{d11s15.2}
The $D_i$ in Table~\ref{el:intermediateD} are upper bounds for the two
intervals. For the indicated $\alpha$ we have
\begin{equation}\label{d11e15.6}
	\frac{R\cos\alpha}{\sqrt q}\ge L+Ht,\qquad
	\frac{\cos(D-\pi-\alpha)}{\sqrt q}\ge B_i^* .
\end{equation}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			q & D_1 & D_2 & \alpha & L & H & B_1^* & B_2^* \\\midrule
			0.161\text{ to }0.212 & 3.54 & 3.54 & 0 & 10.70 & 0.93 & 1.95 & 1.95 \\
			0.212\text{ to }0.237 & 3.80 & 3.80 & 0.14 & 10.57 & 0.83 & 1.78 & 1.78 \\
			0.237\text{ to }0.259 & 4.03 & 3.87 & 0.20 & 10.44 & 0.76 & 1.51 & 1.69 \\
			0.259\text{ to }0.285 & 4.29 & 4.11 & 0.29 & 10.19 & 0.67 & 1.22 & 1.45 \\
			0.285\text{ to }0.305 & 4.49 & 4.29 & 0.35 & 9.98 & 0.61 & 0.97 & 1.26 \\
			0.305\text{ to }0.323 & 4.66 & 4.46 & 0.40 & 9.79 & 0.56 & 0.76 & 1.06 \\
			0.323\text{ to }0.343 & 4.84 & 4.63 & 0.44 & 9.60 & 0.52 & 0.52 & 0.85 \\
			0.343\text{ to }0.360 & 5.00 & 4.77 & 0.44 & 9.60 & 0.50 & 0.25 & 0.61 \\
			0.360\text{ to }0.375 & 5.13 & 4.895 & 0.46 & 9.50 & 0.48 & 0.065 & 0.44 \\
			0.375\text{ to }0.387 & 5.24 & 4.99 & 0.44 & 9.59 & 0.47 & -0.15 & 0.25 \\
			0.387\text{ to }0.410 &  & 5.17 & 0.54 & 9.09 & 0.42 &  & 0.12 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds on the left side of \eqref{d11e15.3}.}
	\label{el:intermediateD}
\end{table}

Here $R/\sqrt q=\sqrt{110+(11\sqrt{1+t}-10)/q}$. Substituting the right endpoint
for $q$ in each row and multiplying by $\cos\alpha$ gives a concave function of
$t$. Compare at $0,1.0736$ to get the first part of~\eqref{d11e15.6}.
By \eqref{eleven:angles} and \eqref{eleven:angleD} the angle $D$ increases in
$q$, and for fixed $q$ a lower bound in $X$ follows by comparing endpoints. For
upper bounds, when $q\ge0.212$ the formula
\[
2.25-2.75(1-q)/X+\frac{\Rea Y}{2R^2}>0
\]
shows that $D$ decreases in $X$. The bracket increases in $X$ and at $X=1$ the
last term exceeds $-0.025$. Thus compare only at the right endpoints of the
rows, taking $X=1,1.21$ respectively.
In row one we have $D>2.70$ by dividing $X$ into
$[1,1.21],[1.21,1.345],[1.345,1.44]$ and taking $q=0.161,0.182,0.1955$
respectively at both ends. In all other rows $D>3.00$ by using $q=0.212$ and
$X=1,1.44$. Substitution of the lower and upper endpoints for $D$ in the cosine
gives the second part of~\eqref{d11e15.6}. Use
the identities \eqref{eleven:angles} and the alternating sine
and cosine series through orders $13$ to $16$, reducing angles
to the first quadrant with $3.14159<\pi<3.14160$.

\subsubsection{Two quadratic comparisons}\label{d11s15.3}
By~\eqref{d11e15.3}, \eqref{d11e15.5} and~\eqref{d11e15.6},
\begin{equation}\label{d11e15.7}
	0\ge L-A-b_i+(H-b_i)t+B_i^*(1+t)^{11/4} .
\end{equation}
On the first interval $0\le t<0.465$ we have
\[
(1+t)^{11/4}\ge 1+2.75t+2.40 t^2 .
\]
For $B_1^*>0$ substitute this lower bound into the right side
of~\eqref{d11e15.7}. The resulting quadratic $a+bt+ct^2$ is strictly positive on
$[0,0.465]$. Indeed in the first six rows $a-(\min(b,0))^2/(4c)>0.10$. In rows
seven to nine substitution of $t=0.465$ gives a negative derivative and a value
above $0.08$. In row ten $B_1^*<0$, so use $t=0.465$ and $1.465^{11/4}<2.87$.
For the second interval $t\ge0.46$ write $s=t-0.46$. Then
\[
(1+t)^{11/4}\ge 2.82+5.32s+3.19s^2 .
\]
This is the quadratic Taylor lower bound at $1.46$ with coefficients checked by
taking fourth powers. After substitution in~\eqref{d11e15.7} the resulting
quadratic in $s$ has constant term above $0.10$ in the first ten rows and
nonnegative linear coefficient in the first eight. For the other three rows use
$a-(\min(b,0))^2/(4c)>0.10$. This excludes~\eqref{d11e15.7},
proving~\eqref{d11e15.1}.

\subsection{The smallest radius exceeds one half}\label{d11s16}
Let $n=11$ and use the normalization of \sect{sec:notation}.
We show that \eqref{bad} implies
\begin{equation}\label{d11e16.1}
	R_1=\min_{1\le i\le 10} |\zeta_i|/11>1/2 .
\end{equation}
The improvement from $0.46$ to $1/2$ will allow us to replace
the estimate for $W_2$ in \eqref{d11e9.1} by a uniform bound.

\subsubsection{The remaining parameters}\label{d11s16.1}
If $R_1\le1/2$, then \eqref{d11e12.1} and \eqref{d11e15.1}
give $0.46<R_1\le1/2$ and $r=|V|>1.20$.
By \eqref{d11e14.2},
\[
0.061+0.1r^2<q<0.266+0.1r^2,\qquad \widetilde v<0.352-0.1r^2,\qquad q+\widetilde
v<0.454 .
\]
We also have
\begin{equation}\label{d11e16.2}
	|V^{11}-Y|\le 10q(1+\widetilde v C),\qquad R=|Y|=\sqrt{110q-10+11r^2}.
\end{equation}
Since $r>1$, \eqref{d11e11.2} allows the choice
\[
C=4.125 B_2+4.09\sqrt {\widetilde v} B_3+2.888\widetilde vB_4+6.4\widetilde v^{3/2}r^4 .
\]

\subsubsection{Modulus at least 1.35}\label{d11s16.2}
On $1\le r\le1.35$ we have
\begin{equation}\label{eleven:r135}
	B_2/r^4\le1.225,\qquad B_3/r^4\le1.102,\qquad
	B_4/r^4\le1 .
\end{equation}
Indeed all three ratios are convex in $r$. At $r=1$ they equal one and at
$r=1.35$ the binomial expansion gives $B_2<4.064,\ B_3<3.655,\ B_4<3.12$.
For $r\ge1.35$ we have $\widetilde v<0.17$. Applying \eqref{eleven:r135} at
$r=1.35$ gives $C\le26.5(r/1.35)^7$ since at $r=1.35,\ \widetilde v=0.17$ we
have $C<26.5$ and each term of $C$ has degree at most seven in $r$ with
nonnegative coefficients. Also $r\le1+\sqrt q<1.674,\ R<8.42$ so
\[
    10q(1+\widetilde vC)
    \le(r/1.35)^7\frac{10(1+26.5\cdot0.454)^2}{4\cdot26.5}
    <(r/1.35)^7\big(1.35^{11}-8.42\big)< r^{11}-R .
\]
contradicting~\eqref{d11e16.2}.

\subsubsection{Modulus between 1.20 and 1.35}\label{d11s16.3}
Write $X=r^2,\ y=r^4$. Then
\[
1.44\le X\le1.8225,\qquad y\ge2.0736,\quad 0.205<q<0.44825 .
\]
Increase the right side to $0.449$. After conjugation we may take $0<\theta=\arg
V<\pi$ since $(r-1)^2<q<(1+r)^2$. Put $D=11\theta-\arg Y$ with $0<\arg Y<\pi$.
Project the difference in~\eqref{d11e16.2} along $\arg Y+\alpha$ to get
\begin{equation}\label{d11e16.3}
	\sqrt{110+(11X-10)/q}\cos\alpha+
	\frac{\cos(D-\pi-\alpha)}{\sqrt q}y^{11/4}
	\le 10\sqrt q(1+\widetilde v C).
\end{equation}
Each row of Table~\ref{el:comp16} gives an upper bound on $C/y$ denoted by $c$
and an upper bound on the right of~\eqref{d11e16.3} given by $a+by$. The left
side is at least $L+B y^{11/4}$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccccc}\toprule
			q & c & a & b & D \;\text{lower} & D \;\text{upper} & \alpha & L & B \\\midrule
			0.205\text{ to }0.250,r\le1.30 & 8.34 & 5 & 8.68 & 2.50 & 3.46 & 0 & 11.54 & 1.60 \\
			0.205\text{ to }0.250,r\ge1.30 & 8.34 & 5 & 8.68 & 2.31 & 3.46 & 0 & 11.54 & 1.32 \\
			0.250\text{ to }0.273 & 8.30 & 5 & 8.47 & 2.55 & 3.67 & 0 & 11.45 & 1.57 \\
			0.273\text{ to }0.290 & 8.01 & 5.23 & 7.59 & 2.72 & 3.82 & 0 & 11.39 & 1.43 \\
			0.290\text{ to }0.320 & 7.79 & 5.39 & 6.89 & 2.90 & 4.10 & 0.22 & 11.04 & 1.29 \\
			0.320\text{ to }0.350 & 7.43 & 5.66 & 5.64 & 3.20 & 4.34 & 0.29 & 10.76 & 1.03 \\
			0.350\text{ to }0.380 & 7.04 & 5.92 & 4.34 & 3.20 & 4.58 & 0.36 & 10.46 & 0.75 \\
			0.380\text{ to }0.410 & 6.64 & 6.17 & 3.04 & 3.20 & 4.81 & 0.42 & 10.16 & 0.49 \\
			0.410\text{ to }0.449 & 6.20 & 6.41 & 1.75 & 3.20 & 5.10 & 0.52 & 9.60 & 0.19 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for the comparison in \eqref{d11e16.3}.}
	\label{el:comp16}
\end{table}

For the first three constants use
\[
C/y\le 4.125\cdot1.225+4.09\cdot1.102\sqrt {\widetilde v}
+2.888\widetilde v+6.4\widetilde v^{3/2}
\]
and increase $\widetilde v$ to $\min(0.208,0.454-q_0)$ with $q_0$ the lower
endpoint of each row. For the first two rows use $q\le0.25,\ \widetilde
v\le0.208$ directly. For the others take $q=q_0$ since $10\sqrt q(1+(0.454-q)c
y)$ decreases with $q$.
For the angles use \sect{d11s12.2}. Since $X\ge1.44,\ q\ge0.205$,
\[
2.25-2.75(1-q)/X+\frac{\Rea Y}{2R^2}>0 .
\]
Thus $D$ increases with $q$ and decreases with $X$. For the upper bounds take
$X=1.44$ and increase $q$ to the right endpoint in each row. For lower bounds
from row three onwards take $X=1.8225,\ q=q_0$. In row one split into $1.44\le
X\le1.56,\ 1.56\le X\le1.69$ taking $q=0.205,0.217$ respectively at the right
endpoints for $X$. For row two use $q>0.230$ and $X\le1.8225$. Use
\eqref{eleven:angles}.

For example, for the lower bound in row two use $\theta>0.283,\ \arg Y<0.79$ at
$q=0.230,\ X=1.8225$. Compare cosines by the alternating series through order
sixteen. For the last two columns use $X\ge1.44$ and both endpoints for $D$.
Thus~\eqref{d11e16.3} implies $L+B y^{11/4}\le a+by$. Every row has
\[
L+B r_0^{11}>a+b r_0^4,\qquad (11/4)B r_0^7>b ,
\]
taking $r_0=1.30$ only in row two and $r_0=1.20$ elsewhere. For $y\ge r_0^4$
convexity gives the opposite strict inequality. This proves~\eqref{d11e16.1}.

\subsection{Upper bounds on the normalized variance}\label{d11s17}
By \eqref{d11e16.1}, all ten radii exceed $1/2$.
For the moments of \sect{sec:segments} we will prove
\begin{equation}\label{d11e17.1}
	W_2<19.79,\qquad W_1>8.832 .
\end{equation}
For the ten normalized reciprocals in \sect{sec:segments} we further obtain
\begin{equation}\label{d11e17.2}
	\max_{1\le i\le 10}|\alpha_i|<2.265,\qquad
	1/2<v<1.54,\qquad v<1.102+0.295v_x .
\end{equation}
Here $v$ is the variance of the ten numbers $1/(a\zeta_i)$
about one. The variance $\widetilde v$ in \eqref{eleven:ratios}
was taken over the nine ratios with $2\le i\le10$ and will
no longer be needed.

\subsubsection{Keeping part of the largest term}\label{d11s17.1}
Write $M=u_{(1)}$ and $T=\sum_{i=1}^{10}u_i^2$.
Combining \eqref{d11e5.1}, \eqref{d11e7.1},
\eqref{d11e8.1} and \eqref{d11e8.8} gives
\[
A_0>9.814,\qquad
(u_{(1)},\ldots,u_{(6)})<(1.34,1.28,1.23,1.19,1.17,1.11),
\qquad M+u_*\le2.15,\quad u_*\le1 .
\]
Here $u_{(j)}$ is the entry of rank $j$. Since $A_0+M\ge11$ we have $M\ge1$ and
if $M=1$ all entries agree. Choose a largest entry distinct in index from the
marked one.
Remove the marked entry, decrease the chosen maximum to $\min(M,1.15)$ and
increase all entries below $0.478$ to $0.478$. Denote the resulting nine numbers
by $w_i$. Then
\begin{equation}\label{d11e17.3}
	A_0\le1+\sum_{\substack{1\le i\le 10\\i\ne *}}w_i,\qquad
	T\le1.1292+\sum_{\substack{1\le i\le 10\\i\ne *}}w_i^2 .
\end{equation}
For $M\le1.15$ use $u_*\le1$. For $M>1.15$ use $M+u_*\le2.15$ and
$M^2+u_*^2\le1.34^2+0.81^2$.
We claim that
\begin{equation}\label{eleven:sumw}
	\sum_{\substack{1\le i\le 10\\i\ne *}}w_i>8.888 .
\end{equation}
Otherwise, for each $k$ the sum of the $k$ largest $w_i$ would
be at most the sum of the first $k$ entries of
\[
h=(1.28,1.23,1.19,1.17,1.15,1.11,0.802,0.478,0.478)
\]
Use the individual bounds at the first six positions and the total and lower
bound $0.478$ elsewhere. By \eqref{ten:partial}, $\sum_{1\le i\le 10,\, i\ne *} w_i^2\le\sum_{j=1}^9 h_j^2$.
By~\eqref{d11e17.3}, $A_0\le9.888,\ T<10.721$. Before squaring in the proof of
Lemma~\ref{com:quad}, use $\lambda=M/(A_0+M)$ and $b_0=M-T/A_0$ to obtain
\[
11\le A_0+T/A_0+0.8\frac M{A_0+M}(M-T/A_0)
\le A_0+0.902T/A_0+0.098\cdot1.34<11,
\]
using $M/(A_0+M)\le1.34/11,\ M\ge T/A_0$. For the last step increase $A_0,T$ to
their indicated bounds since $A_0>9.814$ ensures monotonicity in $A_0$. This
proves the claim.

\subsubsection{A convex comparison}\label{d11s17.2}
Let $G$ be the piecewise linear interpolant through the points
$(U,Q^{-2})$ specified in Table~\ref{el:Gnodes}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			U & 0.478 & 0.802 & 1.11 & 1.15 & 1.28 \\\midrule
			Q & 0.500 & 0.690 & 0.804 & 0.818 & 0.850 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Nodes of the piecewise linear function $G$.}
	\label{el:Gnodes}
\end{table}

All slopes are negative with absolute values respectively in
$(5.8,5.9),(1.79,1.81),(1.30,1.33),(0.84,0.86)$, so $G$ is convex and
decreasing. At each node $q_i=|p(\zeta_i)|\le Q\Rightarrow u_i<U$. The last two
columns follow from \sect{d11s5} and \sect{d11s9}. For the first three put
\[
m(t)=\frac{UQ}{11}\left(2-3t+\frac{t^3}{2-Q}\right)-t(Q-2t+t^2)
\]
and take $t_0=0.161,0.260,0.345$ respectively. Then
$m(t_0)>0.00015,\ |m'(t_0)|<0.008$ and for $0\le t\le0.5$ we have $m''(t)\ge1$,
so the polynomial is positive. Apply the single-point estimate.
Since all $R_i>0.50$, by the chord argument of \sect{d11s9.2} for $i\ne *$ we
have $R_i^{-2}\le G(w_i)$. At the chosen maximum we can also use
$G(\min(1.28,M))$. Put
\[
d=(1.28-\max(1.15,M))_+ .
\]
By \eqref{eleven:sumw}, we can reduce the $w_i$ to a total of
$8.888$ without letting an entry fall below $0.478$. After
decreasing rearrangement, each partial sum is at most the
corresponding partial sum of the vector
\[
h'=(1.28-d,1.23,1.19,1.17,1.15,1.11,0.802+d,0.478,0.478),
\]
since the first entry is at most $\min(1.28,M)$ and the other positions follow
as in \sect{d11s17.1}. Even if $h'$ is not in decreasing order, decreasing
rearrangement only increases its prefix sums. By \eqref{ten:convex} and the
monotonicity of $G$, $\sum_{1\le i\le 10,\, i\ne *} G(w_i)\le\sum_{j=1}^9 G(h'_j)$.
The difference of two slopes gives $\sum_{j=1}^9 G(h'_j)\le\sum_{j=1}^9 G(h_j)-0.93d$. The
improved upper bound at the chosen maximum is below $G(w_i)$ by at least
$0.84(0.13-d)$ since when $M\ge1.15$, before reducing the sum of the nine
entries we could increase this abscissa from $1.15$ to $1.28-d$. The prefix
comparison bounds $\sum_{1\le i\le 10,\, i\ne *} G(w_i)$ before reduction of the sum, so this improvement
can be subtracted. Finally $R_*^{-2}\le1$ and thus
\begin{equation}\label{eleven:Wtwo}
	\begin{split}
		W_2&\le1+\sum_{j=1}^9G(h_j)-0.84\cdot0.13\\
		&=1+8+0.69^{-2}+0.804^{-2}+\tfrac{38}{13}\cdot0.818^{-2}
		+\tfrac{27}{13}\cdot0.85^{-2}-0.84\cdot0.13<19.79 .
	\end{split}
\end{equation}

\subsubsection{Radial integration and real variance}\label{d11s17.3}
Take $w=W_1/2$, $V=W_2/4$ and $V_0=4.95$. By
\eqref{eleven:Wtwo}, $V<V_0$. Stop the inverse curve when it
reaches modulus $5.5$. Since $R_1>1/2$, the logarithmic
expansion used in \eqref{eleven:lift} is valid up to that point.
It yields
\begin{equation}\label{eleven:lift55}
	\frac1{5.5}\ge\int_0^1(1-t)^{V_0}
	\exp((V_0-w)t)\,dt .
\end{equation}
For $w\le4.416$ the integral in \eqref{eleven:lift55} is at least
\[
\frac1{5.95}\left(1+\frac{0.534}{6.95}
+\frac{0.534^2}{6.95\cdot7.95}\right)
>\frac1{5.5}.
\]
This gives~\eqref{d11e17.1}. By $|\alpha_i|=10/(W_1R_i),\ v=10V/w^2-1$
and~\eqref{d11e10.1} we obtain the first two bounds of~\eqref{d11e17.2}.
To prove $v<1.102+0.295v_x$ in \eqref{d11e17.2}, it remains to consider
$v\ge1.10$. In the radial estimate keep the angle of the linear term and the
squared imaginary part of the quadratic term. Specifically, for each factor use
\[
\log|1-z|\ge-\Rea z+(\Ima z)^2+
|z|^2t^{-2}(\log(1-t)+t)\qquad (|z|\le t<1,\ t>0).
\]
This follows by keeping two terms of the logarithmic series and bounding the
rest by moduli. Take $h=wt/10$. Rotate the ten numbers $5.5/\zeta_i$ to
$w\alpha_i/10$. To the radial lower bound $-wt+V(\log(1-t)+t)$ we may now add
\[
\begin{split}
	10h(1-\cos\theta)+h^2\sum_{i=1}^{10}(\Ima(e^{i\theta}\alpha_i))^2
	&\ge10 h^2(v-v_x)\left(1-\frac{2v_xh}{1+2h(1-v+2v_x)}\right)\\
	&\ge V\frac{v-v_x}{1+v}t^2 B(t),\qquad
	B(t)=1-\frac{1.54 t}{1+2.54t}.
\end{split}
\]
For the first step use $1-\cos\theta\ge \sin^2\theta/2$ and
$\big|\sum_{i=1}^{10}\Rea\alpha_i\Ima\alpha_i\big|\le10\sqrt{v_x(v-v_x)}$ and complete
the square in $|\sin\theta|$. For the second use $h\le\sqrt{V_0/21}\,t<t/2$,
increase $v_x$ in the fraction to $v$ and then increase $v$ to $1.54$. Fix
$v,v_x$ and increase $V,w$ simultaneously to $V_0,w_0=\sqrt{10V_0/(1+v)}$. The
logarithmic lower bound decreases since its derivative with respect to $V$ is at
most
\[
-\frac{w t}{2V}-\frac{t^2}2+\frac{1.54}{2.54}t^2<0
\quad(0<t<1).
\]
Thus with $D=V_0-w_0>0.09$ we have
\[
\frac1{5.5}\ge\int_0^1(1-t)^{V_0}
\exp\left(Dt+V_0\frac{v-v_x}{1+v}t^2 B(t)\right)\,dt .
\]

Under the weight $t^2(1-t)^{V_0}$ the mean of $t$ is $\bar t=3/8.95$. By
convexity and $B(t)\ge B(1)$ the weighted mean of $B(t)e^{Dt}$ is at least
$B(\bar t)+0.09\bar t B(1)>0.736$. For $x\ge0$ use $e^{Dt+x}\ge 1+Dt+D^2t^2/2+x
e^{Dt}$ and integrate to get
\begin{equation}\label{eleven:tangent}
	v_x\ge F(v)=v-\frac{1+v}{1.472 V_0}
	\left(C-7.95 D-D^2\right),\qquad
	C=(5.95/5.5-1)\,6.95\cdot7.95 .
\end{equation}
The function $F$ in \eqref{eleven:tangent} is affine minus a positive multiple
of $\sqrt{1+v}$, hence convex. At $v=1.25$ we have $4.6904<w_0=\sqrt{22}<4.6905$
giving $F(1.25)>0.510,\ 3.39<F'(1.25)<3.41$. Use the tangent there and
$|v-1.25|\le0.29$ to get $v_x>0.507+3.4(v-1.25)$. This proves the last bound
of~\eqref{d11e17.2}.

\section{\texorpdfstring{$n=11$}{n=11}. Upper bounds for the largest real part}\label{deg11.18}
By \eqref{d11e17.1}, $a\ne0$. For the rest of the proof for
$n=11$, replace $p(z)$ by $a p(z/a)$ as in \sect{sec:segments}.
We will first show $B<0.57$ by splitting the integral at $0.29$.
Moving the division point to $0.35$ and using the same weights
in the two integrals will give $B<0.21$.

\subsection{A logarithmic estimate for the first segment}\label{d11s18}
In the new scale, \eqref{bad} takes the form
\begin{equation}\label{el:scale}
	p'(z)=\prod_{i=1}^{10}(1-\alpha_i z),\quad p(0)=0,\quad\sum_{i=1}^{10}\alpha_i=10,
	\qquad 11|\alpha_i p(1/\alpha_i)|\le1.
\end{equation}
The quantities $W_1,W_2,R_i$ retain their values from \sect{d11s17}.
We shall repeatedly use \eqref{d11e10.2} and \eqref{d11e10.3}.
By \eqref{d11e17.2}, $B<1.265$ and $v<1.54$. We first show
\begin{equation}\label{d11e18.1}
	11\Rea p(0.29)>0.830 .
\end{equation}

We claim that for $|z|\le A\le2.19$ we have
\begin{equation}\label{el:exp}
	\Rea e^z\ge 1-A .
\end{equation}
By the minimum principle for harmonic functions
(see~\cite[p.~7, Corollary~1.9]{ABR01}), it suffices to consider $z=A
e^{i\theta},\ 0\le\theta\le\pi$. The derivative with respect to $\theta$ is $-A
e^{A\cos\theta}\sin(\theta+A\sin\theta)$. For $0\le A\le1$ the minimum is
$e^{-A}$ and for $1<A\le\pi/2$ the real part is nonnegative. For $\pi/2<A\le
2/\sin 2$ the minimum $g(A)$ occurs at the unique interior solution of
$\theta+A\sin\theta=\pi$ since the left side is strictly concave and equals
$\pi$ at the right endpoint. Here $\theta<\pi/2$ and
$g'(A)=-e^{A\cos\theta}<-1$. Thus $g(A)+A$ decreases and it suffices to check
$A=2/\sin2$. Then $\theta=\pi-2$ and $g(A)=e^{-2\cot2}\cos2>-1.06$ with
$A>2.19$. Use $0.909<\sin2<0.910,\ -0.417<\cos2<-0.416,\ e^{0.918}<2.51$.
For $0\le t\le0.29$ put $h=t/(1-t)$. Then
\begin{equation}\label{el:log}
	\left|\log\frac{p'(t)}{(1-t)^{10}}\right|
	=\left|-h^2\sum_{i=1}^{10}\delta_i^2 f(h\delta_i)\right|
	\le A=10 v h^2 f(hB),\qquad f(z)=\int_0^1\frac{s\,ds}{1-sz}.
\end{equation}
Here the logarithm vanishes at zero. Since
$\Rea(1-h\delta_i)\ge1-hB>0$, the integral defining $f$
gives $|f(h\delta_i)|\le f(hB)$. The linear terms in the
logarithmic expansion sum to zero. This proves \eqref{el:log}.
As $hB<0.517$, we have
\[
f(hB)\le \tfrac12+hB/3+(hB)^2/4+(hB)^3/(5\cdot0.483)<0.8,
\]
so $A<2.19$. Applying \eqref{el:exp} to the logarithm in
\eqref{el:log} yields $\Rea p'(t)\ge(1-t)^{10}(1-A)$.
Put $T_j=\sum_{\ell=j+1}^{11}\binom{11}\ell 0.29^\ell 0.71^{11-\ell}$.
Differentiation gives $11\int_0^{0.29}(1-t)^{10} h^j dt=T_j/\binom{10}j$.
Therefore
\[
11\Rea p(0.29)\ge T_0-v\left(
T_2/9+BT_3/36+B^2T_4/84+\frac{10B^3T_5}{252\cdot5\cdot0.483}
\right).
\]
Binomial expansion gives
$T_0>0.976,\ T_2<0.663,\ T_3<0.404,\ T_4<0.192,\ T_5<0.071$. Substitution of
$B=1.265,\ v=1.54$ proves~\eqref{d11e18.1}.

\subsection{A three-point bound on the second segment}\label{d11s19}
We combine the first-segment bound \eqref{d11e18.1} with
\eqref{d11e10.3} at $b=0.29$. The goal is to prove
\begin{equation}\label{d11e19.1}
	B=\max_{1\le i\le 10}\Rea\alpha_i-1<0.57 .
\end{equation}

\subsubsection{Three-point quadrature}\label{d11s19.1}
For $q$ a nonnegative convex quadratic on $[0,1]$ we have
\begin{equation}\label{d11e19.2}
	\int_0^1(1-t)q(t)^{9/2}dt
	\le\frac{9q(0)^{9/2}+25q(0.4)^{9/2}+2q(1)^{9/2}}{72}.
\end{equation}
For $q>0$ the fourth derivative of $f=q^{9/2}$ is nonnegative.
Indeed, each term is a positive multiple of a power of $q$ times
$(q')^4$, $(q')^2q''$ or $(q'')^2$. Let $P$ be the cubic
interpolating $f$ at $0,0.4,1$ and $f'$ at $0.4$. For each
$t$ other than the nodes, the interpolation remainder is
\[
f(t)-P(t)=\frac{f^{(4)}(\xi)}{4!}\,t(t-0.4)^2(t-1)\le0
\qquad(0<\xi<1).
\]
The formula follows by subtracting a multiple of
$u(u-0.4)^2(u-1)$ from $f(u)-P(u)$ to create a zero at $u=t$
and applying Rolle's theorem four times. The weights on the
right of \eqref{d11e19.2} integrate $1,t,t^2,t^3$ exactly
against $(1-t)\dd t$, with moments $1/2,1/6,1/12,1/20$.
Integrating $f\le P$ proves \eqref{d11e19.2}. For nonnegative
$q$ apply the result to $q+\varepsilon$ and let
$\varepsilon\downarrow0$.

\subsubsection{The second integral}\label{d11s19.2}
Suppose some $\alpha=\alpha_i$ satisfies $x=\Rea\alpha\ge X=1.57$. Let
\[
y=|\alpha|^2,\quad b=0.29,\quad H=1-2bx+b^2 y,\quad
z=b+t(1/\alpha-b).
\]
Use \eqref{d11e10.3} with $b=0.29$ and $C=H$.
By \eqref{d11e18.1},
\begin{equation}\label{d11e19.3}
	0.830\sqrt y-1
	\le 17.68 H\int_0^1(1-t)
	\left(Q(x,y,v;t)-\tfrac H{10}(1-t)^2\right)^{9/2}dt ,
\end{equation}
where
\[
\begin{split}
	Q(x,y,v;t)&=1-2\Rea z+(1+v)|z|^2\\
	&=(1-2b+(1+v)b^2)(1-t)^2
	+2(1-b-(1-(1+v)b)x/y)t(1-t)\\
	&\hspace{35mm}+(1-(2x-1-v)/y)t^2 .
\end{split}
\]
Take $V=1.54,\ G=1-2bX+b^2y,\ d=0.0296$. Then $G\ge(1-bX)^2>10d$.
In \eqref{d11e19.3}, increasing $v$ to $V$ and decreasing $x$ to $X$ can only
increase $Q$. Write $H=\gamma G,\ 0\le\gamma\le1$. Reduce $H/10$ in parentheses
to $\gamma d$ and then increase $\gamma$ to one. Indeed
\[
\gamma\left(Q(X,y,V;t)-\gamma d(1-t)^2\right)^{9/2}
\]
increases with $\gamma$ since $Q(X,y,V;t)\ge V/(1+V)>5.5d$. Thus with
$q(t)=Q(X,y,V;t)-d(1-t)^2$ we have
\begin{equation}\label{d11e19.4}
	\frac{0.830\sqrt y-1}{G}
	\le 17.68\int_0^1(1-t)q(t)^{9/2}dt .
\end{equation}

\subsubsection{The reciprocal of the squared modulus}\label{d11s19.3}
The right side of \eqref{d11e19.4} is convex in $s=1/y$ since $q$ is positive
and affine in $s$. The left side is
\[
\Phi(s)=\frac{f\sqrt s-s}{b^2+c s},\qquad f=0.830,\quad c=1-2bX=0.0894.
\]
On the interval corresponding to $X^2\le y\le 2.265^2$ the function $\Phi$ is
concave. Indeed put $u=cs/b^2$. Then
\begin{equation}\label{el:concavity}
	\frac{4s^{3/2}(b^2+cs)^3}{b^4}\Phi''(s)
	=8u\sqrt s-f(1+6u-3u^2).
\end{equation}
We have $0\le u<0.432,\ \sqrt s<0.637$. Increase $\sqrt s$ to $0.637$. The
resulting convex quadratic is negative at $0,0.432$. Thus we need only
disprove~\eqref{d11e19.4} at the endpoints for $y$.
The polynomial
\[
q(t)=0.633614+0.5268(0.29-X/y)t+2.54(G/y)t^2-d(1-t)^2
\]
is convex in $t$. At each endpoint, Table~\ref{el:three} bounds
$G$ and the three values of $q$ used in \eqref{d11e19.2}.
The last column bounds $J=\int_0^1(1-t)q(t)^{9/2}\dd t$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			y & G & q(0) & q(0.4) & q(1) & J \;\text{upper} \\\midrule
			1.57^2 & 0.297 & 0.605 & 0.600 & 0.757 & 0.0563 \\
			2.265^2 & 0.521 & 0.605 & 0.662 & 0.884 & 0.0845 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Three-point comparison for $B\ge0.57$.}
	\label{el:three}
\end{table}

The last column follows from~\eqref{d11e19.2} using rational bounds on square
roots. Then $17.68 GJ$ is respectively below $0.296,0.779$ while $0.830\sqrt
y-1$ equals $0.3031,0.87995$ respectively. Both contradict~\eqref{d11e19.4},
proving~\eqref{d11e19.1}.

\subsection{Integration on the real axis to 0.35}\label{d11s20}
Under $B\le0.57,\ v\le1.54$ we have
\begin{equation}\label{d11e20.1}
	F=11\Rea p(0.35)>0.850.
\end{equation}
We refine \sect{d11s18} by keeping a quadratic gain on smaller disks.

\subsubsection{Minimum real part of the exponential on a disk}\label{d11s20.1}
Set $g(A)=\min_{|z|\le A}\Rea e^z$. As in \sect{d11s18}, for $0\le A\le1$ we
have $g(A)=e^{-A}$. For $1<A<\pi$ put $y/\sin y=A,\ 0<y<\pi$. Then
\[
g(A)=e^{-y\cot y}\cos y,\qquad
g'(A)=-e^{-y\cot y}.
\]
Since $y/\sin y$ and $-y\cot y$ both strictly increase, $g$ is concave on
$[1,\pi)$. In particular
\begin{equation}\label{d11e20.2}
	g(A)\ge1-A+0.36\min(A,1)^2\qquad (0\le A\le1.90).
\end{equation}
For $A\le1$ use $(e^{-A}-1+A)/A^2=\int_0^1(1-s)e^{-As}ds\ge e^{-1}>0.36$. For
$1\le A\le1.90$ compare endpoints using
$1.84/\sin(1.84)>1.90,\ g(1.84/\sin(1.84))>-0.46$ at the second endpoint.

\subsubsection{Integration to 0.31}\label{d11s20.2}
For $0\le t\le0.35$ take $h=t/(1-t)$. We have
\[
\Rea p'(t)\ge(1-t)^{10}g(A(t)),\qquad
A(t)=15.4h^2 f(0.57h),\quad f(z)=\int_0^1\frac{s\,ds}{1-sz}.
\]
Here $A(t)$ enlarges the bound on the modulus of the logarithm and $g$
decreases. For $t\le0.31$ we have $0.57h<0.257$ so
\[
f(0.57h)\le 0.5+0.57h/3+(0.57h)^2/4+(0.57h)^3/(5\cdot0.743)<0.607,
\qquad A(t)<1.90 .
\]
Write $T_j(b)=\sum_{\ell=j+1}^{11}\binom{11}\ell b^\ell(1-b)^{11-\ell}$ and
abbreviate $T_j=T_j(0.31)$. We have
\[
T_0>0.983,\quad T_2<0.713,\quad T_3<0.461,\quad
T_4<0.234,\quad T_5<0.092.
\]
Integrating the first two terms of~\eqref{d11e20.2} with the upper bound on $f$ gives
\[
11\int_0^{0.31}(1-t)^{10}(1-A(t))dt
\ge T_0-1.54\left(\frac{T_2}9+\frac{0.57T_3}{36}
+\frac{0.57^2 T_4}{84}+\frac{10\cdot0.57^3T_5}{252\cdot5\cdot0.743}\right)
>0.983-1.54\cdot0.0877 .
\]
For the remainder use $A(t)\ge7.7h^2$. At $t=0.26$ we have $0.950<7.7h^2<1$.
Also $T_4(0.26)>0.130$, so
\[
11\int_0^{0.31}(1-t)^{10}\cdot0.36\min(A(t),1)^2dt
\ge 0.36\left(\frac{7.7^2\cdot0.130}{210}
+0.950^2(0.74^{11}-0.69^{11})\right)>0.0195 .
\]

\subsubsection{The remaining interval}\label{d11s20.3}
Table~\ref{el:intervals} lists successive right endpoints for the partition of
$[0.31,0.35]$. Use $u$ for the left and $t$ for the right endpoint of each
interval.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			t & A(t) \;\text{upper} & y & g(y/\sin y) \;\text{lower} & (1-u)^{11}-(1-t)^{11} \;\text{upper} \\\midrule
			0.32 & 2.10 & 2.00 & -1.06 & 0.00252 \\
			0.33 & 2.32 & 2.06 & -1.45 & 0.00218 \\
			0.34 & 2.57 & 2.16 & -2.40 & 0.00190 \\
			0.35 & 2.84 & 2.24 & -3.70 & 0.00162 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Bounds for the integral from $0.31$ to $0.35$.}
	\label{el:intervals}
\end{table}

Use $f(z)\le 0.5+z/3+z^2/4+z^3/(5(1-z))$ for column two. In every row $y/\sin y$
exceeds that column. The alternating trigonometric series through orders fifteen
to eighteen and thirteen terms of the exponential series with a geometric
remainder suffice. Since $A$ increases and $g$ decreases,
$11\Rea(p(0.35)-p(0.31))>-0.0165$. Adding the two terms from \sect{d11s20.2}
gives
\[
F>0.983-1.54\cdot0.0877+0.0195-0.0165>0.850.
\]

\subsection{Keeping a factor with smallest real part}\label{d11s21}
Keep the normalization \eqref{el:scale}, set $b=0.35$ and write
$F=11\Rea p(b)$. From \eqref{d11e17.2} and \eqref{d11e19.1},
\begin{equation}\label{el:BD}
	\max_{1\le i\le 10}|\alpha_i|<2.265,\quad B<0.57,\quad
	v<1.102+0.295v_x,\qquad v_x=\tfrac1{10}\sum_{i=1}^{10}X_i^2\le BD .
\end{equation}
The inequality $v_x\le BD$ follows by averaging $(B-X_i)(X_i+D)\ge0$. Also
$F>0.850$ by \eqref{d11e20.1}. We prove
\begin{equation}\label{d11e21.1}
	B<0.40 .
\end{equation}

\subsubsection{A weighted integral bound}\label{d11s21.1}
Choose $x=\Rea\alpha=1+B$ maximal and put $y=|\alpha|^2$. We give a comparison
valid in the following ranges.
\[
1.31\le X\le1.46,\quad X\le x,\quad B\le C\le0.57,\quad
0.85\le f\le F,\qquad 0\le d\le (1-bX)^2/10.
\]
Take $1.102\le V\le1.54$ and choose $a,\mu$ in either of two ways.
In the unweighted case assume $v\le V$ and take $a=\mu=0$. In the weighted case
choose $1\le D_0\le\min(D,2.50)$ and put $a=D_0-1$. Assume
\[
0<\mu\le0.07,\quad 2\mu(X+a)\ge0.295 C,\quad
V\ge1.102+0.295 C D_0 .
\]
In both cases set $\tau=1-10\mu,\ \eta=1.008$. Put
\[
G=1-2bX+b^2 y,\quad
r=b(1-t)+Xt/y,\qquad
s=b^2(1-t)^2+(2bXt(1-t)+t^2)/y ,
\]
and define
\[
q(t)=1-\mu+\mu\eta(1-X^2/y)t-2(1+\mu a)r+
(1+V-\mu a^2)s-d(1-t)^2.
\]
Then at least one of the endpoints $y=X^2,2.265^2$ satisfies
\begin{equation}\label{d11e21.2}
	f\sqrt y-1\le\frac{17.68 G}{\sqrt\tau}
	\frac{9q(0)^{9/2}+25q(0.4)^{9/2}+2q(1)^{9/2}}{72}.
\end{equation}

\par\medskip
\noindent\textbf{Step 1: Keep the factor at the selected point.}
On $z=b+t(1/\alpha-b)$ put $H=|1-b\alpha|^2$. Retain
$1-\alpha z=(1-t)(1-b\alpha)$ and choose an index $j$ minimizing
$\Rea\alpha_j$. Since $B>0$ and $\sum_{j=1}^{10} X_j=0$, the minimum
is strictly smaller than the maximum, so $j\ne i$.
Multiply $|1-\alpha_j z|^2$ by $\tau$ before applying the
arithmetic--geometric mean inequality to the nine remaining
squared moduli. The sum decreases by
$10\mu|1-\alpha_j z|^2$ and the product of the moduli acquires
the factor $\sqrt\tau$. As in \eqref{d11e19.3}, we obtain
\begin{equation}\label{d11e21.3}
	f\sqrt y-1\le\frac{17.68 H}{\sqrt\tau}\int_0^1(1-t)
	\left(1-2\Rea z+(1+v)|z|^2
	-\mu|1-\alpha_j z|^2-H(1-t)^2/10\right)^{9/2}dt .
\end{equation}
\par\medskip
\noindent\textbf{Step 2: Estimate the weighted factor.}
In the weighted case, by $\Rea\alpha_j=1-D\le0$, projection gives
\begin{equation}\label{el:projectfactor}
	|1-\alpha_j z|^2\ge
	(\Rea z/|z|+(D-1)|z|)^2
	\ge 1-\eta(1-x^2/y)t+2(D-1)\Rea z+(D-1)^2|z|^2 .
\end{equation}
Indeed $y|z|^2\ge(bX(1-t)+t)^2\ge t/\eta$ since
$4bX(1-bX)\ge4\cdot0.4585\cdot0.5415>1/\eta$ and $(\Ima
z)^2/|z|^2=(1-x^2/y)t^2/(y|z|^2)$.
Increase $v$ to $1.102+0.295 C D$ and apply \eqref{el:projectfactor}. The
derivative of the parentheses with respect to $D$ is at most
\[
(0.295 C-2\mu(X+D-1))|z|^2\le0.
\]
Here use $\Rea z\ge X|z|^2$ by comparison at both ends and concavity. Thus
decrease $D$ to $D_0$ and increase the corresponding variance bound to $V$.
\par\medskip
\noindent\textbf{Step 3: Reduce the comparison to two endpoints.}
In both cases decrease $x$ to $X$, temporarily keeping $H$ fixed. Then $1-2\Rea
z+(1+V)|z|^2$ does not decrease since $1-(1+V)b>0$ and the projection bound does
not increase. The expressions for $\Rea z,|z|^2$ become $r,s$. Write $H=\gamma
G,\ 0\le\gamma\le1$. Decrease $H/10$ to $\gamma d$, then increase $\gamma$ to
one. For monotonicity in the last step use
\[
q(t)+d(1-t)^2\ge 1-\mu-\frac{(1+\mu a)^2}{1+V-\mu a^2}
>0.30>5.5d .
\]
The resulting right side of~\eqref{d11e21.3} is
$17.68G\int_0^1(1-t)q(t)^{9/2}dt/\sqrt\tau$.
Write $c=1-2bX,\ u=c/(b^2 y)$, so $-0.105\le u\le0.395$. By
\eqref{el:concavity}, $(f\sqrt y-1)/G$ is concave in $1/y$. The necessary
inequality $8u/\sqrt y-f(1+6u-3u^2)\le0$ is immediate for $u\le0$. For $u\ge0$
decrease $\sqrt y,f$ to $1.31,0.85$ and use convexity at $u=0,0.395$. On the
other hand $q$ is affine in $1/y$, giving convexity of the integral in $1/y$.
Thus only the endpoints are needed. Finally the quadratic coefficient of $q(t)$
is $(1+V-\mu a^2)G/y-d>0$ since $G/y=b^2(1+u)$. The quadrature bound
\eqref{d11e19.2} gives~\eqref{d11e21.2}.

\subsubsection{Excluding the upper range}\label{d11s21.2}
Take $f=0.850$. For $D\le1$ use the unweighted estimate and for $D\ge1$ use
$D_0=1$. In Table~\ref{el:21pars}, $\mu_1$ denotes the weighted choice of $\mu$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			\text{group} & X & C & V & d & \mu_1 \\\midrule
			\text{A} & 1.40 & 0.46 & 1.238 & 0.0260 & 0.050 \\
			\text{B} & 1.46 & 0.57 & 1.271 & 0.0239 & 0.058 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for the two choices of weight in \eqref{d11e21.2}.}
	\label{el:21pars}
\end{table}

In Table~\ref{el:21nodes}, \emph{left} and \emph{right} refer to $X^2,2.265^2$
respectively. The quantity $J$ denotes the three-point sum in~\eqref{d11e21.2}
divided by 72. All numerical estimates are upper bounds.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			\text{group} & \text{end} & \mu & G & q(0) & q(0.4) & q(1) & J \\\midrule
			\text{A} & \text{left} & 0 & 0.261 & 0.549 & 0.550 & 0.714 & 0.0383 \\
			\text{A} & \text{left} & 0.050 & 0.261 & 0.499 & 0.500 & 0.664 & 0.0255 \\
			\text{A} & \text{right} & 0 & 0.649 & 0.549 & 0.624 & 0.891 & 0.0670 \\
			\text{A} & \text{right} & 0.050 & 0.649 & 0.499 & 0.587 & 0.872 & 0.0524 \\
			\text{B} & \text{left} & 0 & 0.240 & 0.555 & 0.556 & 0.696 & 0.0393 \\
			\text{B} & \text{left} & 0.058 & 0.240 & 0.497 & 0.498 & 0.638 & 0.0245 \\
			\text{B} & \text{right} & 0 & 0.607 & 0.555 & 0.624 & 0.874 & 0.0660 \\
			\text{B} & \text{right} & 0.058 & 0.607 & 0.497 & 0.580 & 0.850 & 0.0491 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for $G$, the three nodal values and $J$.}
	\label{el:21nodes}
\end{table}

Substitute the three bounds on $q$ using rational upper bounds on the square
roots. The right side of~\eqref{d11e21.2} at each left endpoint is below $0.18$
whereas the left is at least $0.19$. At each right endpoint the right side is
below $0.86$ and the left exceeds $0.92$. This proves~\eqref{d11e21.1}.

\subsection{The cubic moment in the first integral}\label{d11s22}
Continue with $F=11\Rea p(0.35)$. By \eqref{el:BD} and
\eqref{d11e21.1},
\[
0\le B<0.40,\quad v_x\le BD,\quad D\le3.265,\qquad
0.50<v<1.102+0.295v_x<1.49.
\]
We prove
\begin{equation}\label{d11e22.1}
	\begin{split}
		F&>0.991-0.210v_x ,\\
		F&>1.027-\beta B-(0.274+0.064B)v_x+0.064v_x^2/B\qquad (B>0),
	\end{split}
\end{equation}
where for $v\le1$ take $\beta=0.175$ and for $v\ge1$ take $\beta=0.127$.

\subsubsection{Symmetric functions}\label{d11s22.1}
Take $b=0.35$ in \eqref{d11e10.2} and write $T_j=T_j(0.35)$.
By the binomial theorem
\begin{equation}\label{el:T}
	\begin{array}{c}
		T_0>0.9912,\quad 0.799<T_2<0.801,\qquad 0.574<T_3<0.575,\quad T_4<0.333,\\
		(T_5,T_6,T_7,T_8,T_9,T_{10})<(0.150,0.051,0.0125,0.0021,0.000208,0.000010).
	\end{array}
\end{equation}
With $\sigma^2=10v$, Lemma~\ref{crit:symmetric} for $d=10$
and the identity $3e_3=\sum_{i=1}^{10}\delta_i^3$ give
\[
\left|\sum_{i=1}^{10}\delta_i^3\right|\le\frac8{\sqrt{90}}\sigma^3,
\qquad |e_4|\le 0.1\sigma^4 .
\]

On $|t|^2=1/v$ apply the quadratic mean to $\prod_{i=1}^{10}(1+t\delta_i)$, giving $\sum_{j=0}^{10}
|e_j|^2 v^{-j}\le 2^{10}$. Thus orders five through ten contribute in modulus at
most
\begin{equation}\label{el:tail}
	v^{5/2}\left(\sum_{j=5}^{10}
	\left(\frac{32T_j}{\binom{10}j}\right)^2v^{j-5}\right)^{1/2}
	<0.0222 v^{5/2}.
\end{equation}
The last inequality in \eqref{el:tail} follows by substituting
the six upper bounds for $T_5,\ldots,T_{10}$ from \eqref{el:T}
and using $v<1.49$ inside the square root.

\subsubsection{A lower bound for the real part}\label{d11s22.2}
By $3e_3=\sum_{i=1}^{10}\delta_i^3$ we obtain
\[
F>0.991-0.178v_x+f(v),\qquad
f(v)=0.0887v-0.0426v^{3/2}-0.0159v^2-0.0222v^{5/2}.
\]
The function $f$ is concave and positive at $0.5,1.102$. At $1.49$ it exceeds
$-0.0411$. Hence for $v>1.102$ we have $f(v)>-0.106(v-1.102)>-0.032v_x$, proving
the first bound of~\eqref{d11e22.1}.
For the second let $\mathbb E$ denote the average over ten entries. We have
\begin{equation}\label{el:cubic}
	\mathbb E\Rea\delta^3
	=4\mathbb EX^3+6v_x-3\mathbb E(X|\alpha|^2)
	\le4Bv_x-4v_x^2/B+6v_x+3B(4.131-v),
\end{equation}
using $\mathbb E(B-X)(X+v_x/B)^2\ge0$ and $\mathbb E((B-X)|\alpha|^2)\le2.265^2 B$.
In the expansion of $F$ the coefficient of the average cubic moment is
$-T_3/36$. Change this coefficient to $-0.016$. Since the modulus of the average
is at most $8v^{3/2}/3<4.86$ the error is below $0.0003$. Substituting
\eqref{el:cubic} into \eqref{d11e10.2} gives
\begin{equation}\label{el:cubicF}
	F>0.9908-0.1983B-(0.274+0.064B)v_x+0.064v_x^2/B
	+(0.0887+0.048B)v-0.0159v^2-0.0222v^{5/2}.
\end{equation}
The sum of the three terms involving $v$ in \eqref{el:cubicF} is concave in $v$.
Compare endpoints of $[0.5,1]$ and $[1,1.49]$ to obtain lower bounds greater
than $0.0364+0.024B$ and $0.0365+0.0715B$ respectively. This
proves~\eqref{d11e22.1}.
In particular for $B>0$ minimizing the quadratic in~\eqref{d11e22.1} gives
\begin{equation}\label{d11e22.2}
	F>1.027-B\left(\beta+
	\frac{(0.274+0.064B)^2}{0.256}\right).
\end{equation}
If $D\le2$ the quadratic decreases on $0\le v_x\le BD$ and we may substitute
$v_x=BD$ directly.

\subsection{Reducing the upper bound to 0.31}\label{d11s23}
The cubic estimate \eqref{d11e22.1} allows us to strengthen
\eqref{d11e21.1} to
\begin{equation}\label{d11e23.1}
	B=\max_{1\le i\le 10}\Rea\alpha_i-1<0.31 .
\end{equation}
Suppose $0.31\le B<0.40$ and use $0.31\le B\le0.34,\ 0.34\le B\le0.40$ to define
groups A and B. Take $x=1+B,\ b=0.35,\ F=11\Rea p(b)$. For the two groups use
respectively
\[
\begin{array}{c|rrrr}
	&X&C&d_L&d_R\\\hline
	\text{A}&1.31&0.34&0.0281&0.0418\\
	\text{B}&1.34&0.40&0.0260&0.0398
\end{array}
\]
Thus $X\le x,\ B\le C$.

\subsubsection{Keeping the actual real part until the endpoint comparison}\label{d11s23.1}
Modify~\eqref{d11e21.2} as follows. First keep the actual $x$, using $x$ in
place of $X$ in the derivation and taking $f=F$. Without weights allow $1\le
V\le1.54$ since then $q+d(1-t)^2\ge V/(1+V)\ge0.50$.
Put $G=1-2bx+b^2 y$. On $x^2\le y\le 2.265^2$ use
\[
d(y)=d_L+\frac{b^2 x^4}{10}\left(\frac1{x^2}-\frac1y\right)
\]
in place of the constant $d$. Since $10d_L\le(1-bx)^2$ we have $0<d(y)\le G/10$.
Even if $d(y)$ is increased to $G/10$, for the comparison in $\gamma$ of
\sect{d11s21.1} we only need
\[
1-\mu-(1+\mu a)^2/(1+V-\mu a^2)>5.5 G/10,
\]
where $0\le\mu\le0.06,\ 0\le a\le0.71,\ V\ge1.20$ or $\mu=a=0,\ V\ge1$. The left
side exceeds $0.43$ and the right is at most $0.392$. Since $d(y)$ is affine in
$1/y$ the same endpoint argument applies. For convexity of $q$ in $t$ use
$d(y)\le G/10$.
At $y=x^2$ take $d_L$. At $y=2.265^2$ decrease $d(y)$ to $d_R$. Indeed
$b^2x^2(1-x^2/2.265^2)/10>0.0139$ as seen by substitution of $x=1.31$.
Only now decrease $x$ to $X$ on the right. At the right endpoint $G$ decreases
with $x$ and $q(t)$ is nonincreasing with $x$. At the left endpoint $G=(1-bx)^2$
and
\[
q(t)=1-\mu-2(1+\mu a)z+(1+V-\mu a^2)z^2-d_L(1-t)^2,\quad
z=b(1-t)+t/x .
\]
For $t=0$ the quantity $q(t)$ is unchanged. For $t=0.4,1$ we have
$z\ge0.21+0.4/1.40>0.495$ and except for $V=1,\ \mu=0$ we have $(1+\mu
a)/(1+V-\mu a^2)<0.49$, so decreasing to $X$ can only increase the bound. For
$V=1,\ \mu=0$ this still holds at $t=1$. At $t=0.4$ use
$1-2z+2z^2=0.5+2(z-0.5)^2$ and compare $x=X,1.40$. The larger value is again at
$X$.
Put $Y=2.265^2$. At $y=x^2$ we compare $xF-1$ with an upper
bound computed at $(X,X^2)$. At $y=Y$ we compare $2.265F-1$ with
an upper bound computed at $(X,Y)$. In particular, we keep the
actual value of $x$ in $xF-1$. Both upper bounds have the form
\begin{equation}\label{d11e23.2}
	E=\frac{17.68G}{72\sqrt{1-10\mu}}
	\left(9q(0)^{9/2}+25q(0.4)^{9/2}+2q(1)^{9/2}\right)
\end{equation}
where
\begin{equation}\label{el:nodes23}
	\begin{split}
		G&=1-2bX+b^2y,\qquad
		r=b(1-t)+Xt/y,\quad s=b^2(1-t)^2+(2bXt(1-t)+t^2)/y,\\
		q(t)&=1-\mu+1.008\mu(1-X^2/y)t-2(1+\mu a)r+
		(1+V-\mu a^2)s-d(1-t)^2 .
	\end{split}
\end{equation}

\subsubsection{Parameters and the first segment}\label{d11s23.2}
In Table~\ref{el:AB}, for $v\le1$ use row zero. Elsewhere take $v\ge1$ and
select the row by $D=1-\min_{1\le i\le 10}\Rea\alpha_i$. With weights let the lower endpoint
of the range for $D$ be $D_0$ and take $a=D_0-1$. The values of $V$ and $\mu$
meet the conditions of \sect{d11s21}. In particular with weights
$2\mu(X+a)\ge0.295 C$ and $V\ge1.102+0.295 C D_0$. The last two columns bound
$xF-1$ from below.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			\text{row} & D & \mu & a & V \;\text{A} & V \;\text{B} & \text{A} & \text{B} \\\midrule
			0 & \text{any} & 0 & 0 & 1 & 1 & 0.136 & 0.139 \\
			I & [0,1] & 0 & 0 & 1.203 & 1.220 & 0.212 & 0.231 \\
			II & [1,1.24] & 0.045 & 0 & 1.203 & 1.220 & 0.192 & 0.208 \\
			III & [1.24,1.49] & 0.052 & 0.24 & 1.227 & 1.249 & 0.181 & 0.181 \\
			IV & [1.49,1.71] & 0.058 & 0.49 & 1.252 & 1.278 & 0.173 & 0.172 \\
			V & [1.71,3.265] & 0.060 & 0.71 & 1.274 & 1.304 & 0.155 & 0.164 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters and strict lower bounds for $xF-1$ in groups A and B.}
	\label{el:AB}
\end{table}

For rows 0 and V apply \eqref{d11e22.2} with $\beta=0.175$
and $\beta=0.127$, respectively.
For rows I and II use $F>0.991-0.210 BD$. In rows III and IV of group B
substitute the upper endpoint for $D$ in
\[
F>1.027-B(0.127+(0.274+0.064B)D-0.064D^2).
\]
For rows III and IV of group A replace $1.027,0.127$ by $1.0408,0.1503$
respectively. Indeed $1\le v\le1.274$, so concavity and endpoint comparison in
\eqref{el:cubicF} give
\[
(0.0887+0.048B)v-0.0159v^2-0.0222v^{5/2}
\ge 0.050+0.048B
\]
for $0.31\le B\le0.34$. In every row the lower bound for $F$
multiplied by $1+B$ is concave in $B$. Evaluate at the two
endpoints of each group to obtain the last two columns of
Table~\ref{el:AB}.
At the right endpoint always use $2.265F-1>0.925$ since $F>0.850$. In rows I
through V of group A we can also use $\beta=0.127,\ B\le0.34$ to get
$2.265F-1>0.96$.

\subsubsection{Three-point quadrature}\label{d11s23.3}
In Tables~\ref{el:23A} and~\ref{el:23B}, the first triple bounds $q(0),q(0.4),q(1)$
at $y=X^2$ and the second triple bounds the corresponding values
at $y=Y$. The columns $E_L,E_R$ give upper bounds from
\eqref{d11e23.2}. At $y=X^2$, $G<0.2933$ in group A and
$G<0.282$ in group B. At $y=Y$ the respective bounds are
$0.712$ and $0.691$.
\par\medskip\noindent\textbf{Case I: $0.31\le B\le0.34$ (group A).}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccccc}\toprule
			\text{row} & q(0) & q(0.4) & q(1) & E_L & q(0) & q(0.4) & q(1) & E_R \\\midrule
			0 & 0.517 & 0.491 & 0.639 & 0.128 & 0.504 & 0.598 & 0.880 & 0.72 \\
			I & 0.542 & 0.545 & 0.758 & 0.202 & 0.529 & 0.622 & 0.919 & 0.86 \\
			II & 0.497 & 0.500 & 0.713 & 0.189 & 0.484 & 0.589 & 0.905 & 0.94 \\
			III & 0.484 & 0.486 & 0.699 & 0.180 & 0.471 & 0.579 & 0.900 & 0.94 \\
			IV & 0.469 & 0.467 & 0.677 & 0.164 & 0.456 & 0.566 & 0.893 & 0.94 \\
			V & 0.458 & 0.452 & 0.657 & 0.147 & 0.445 & 0.556 & 0.886 & 0.90 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Three-point quadrature for $0.31\le B\le0.34$.}
	\label{el:23A}
\end{table}

\par\medskip\noindent\textbf{Case II: $0.34\le B\le0.40$ (group B).}

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccccc}\toprule
			\text{row} & q(0) & q(0.4) & q(1) & E_L & q(0) & q(0.4) & q(1) & E_R \\\midrule
			0 & 0.519 & 0.491 & 0.622 & 0.122 & 0.506 & 0.596 & 0.868 & 0.69 \\
			I & 0.546 & 0.548 & 0.744 & 0.196 & 0.533 & 0.622 & 0.911 & 0.83 \\
			II & 0.501 & 0.503 & 0.699 & 0.184 & 0.488 & 0.589 & 0.895 & 0.91 \\
			III & 0.489 & 0.491 & 0.689 & 0.177 & 0.476 & 0.579 & 0.892 & 0.91 \\
			IV & 0.474 & 0.473 & 0.669 & 0.162 & 0.461 & 0.567 & 0.885 & 0.91 \\
			V & 0.464 & 0.459 & 0.651 & 0.148 & 0.450 & 0.558 & 0.879 & 0.88 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Three-point quadrature for $0.34\le B\le0.40$.}
	\label{el:23B}
\end{table}

Use \eqref{el:nodes23} to bound the nodal values rationally. For instance in row
III of group A at the left endpoint $q(0)<0.484,\ q(0.4)<0.486,\ q(1)<0.699$.
Substitution gives
\[
E_L\le\frac{17.68\cdot0.2933}{72\sqrt{0.48}}
(9\cdot0.484^{9/2}+25\cdot0.486^{9/2}+2\cdot0.699^{9/2})<0.180 .
\]
Comparing the $E_L$ column with Table~\ref{el:AB} and the
$E_R$ column with the bounds on $2.265F-1$ in \sect{d11s23.2}
rules out both endpoints in every row. This proves \eqref{d11e23.1}.

\subsection{Weights common to both integrals}\label{d11s24}
In the notation of \sect{d11s22} let $B>0$ and fix $x=1+B=\Rea\alpha_i,\ y=|\alpha_i|^2$. Define
\begin{equation}\label{el:weights}
	\lambda_j=\frac{B-X_j}{10B},\qquad h=v_x/B,\qquad
	U=\sum_{j=1}^{10}\lambda_j|\alpha_j|^2 .
\end{equation}
We have $\lambda_i=0,\ \lambda_j\ge0,\ \sum_{j=1}^{10}\lambda_j=1$ and
\begin{equation}\label{el:moments}
	\sum_{j=1}^{10}\lambda_j\Rea\alpha_j=1-h,\quad
	(1-h)^2\le U<5.131,\quad
	\sum_{j=1}^{10}\lambda_j^2=(1+h/B)/10 .
\end{equation}
The identities in \eqref{el:moments} follow by expanding
\eqref{el:weights} and using $\sum_{j=1}^{10}X_j=0$ and
$\sum_{j=1}^{10}X_j^2=10v_x$. The lower bound on $U$ is Cauchy's
inequality, and the upper bound follows from $2.265^2<5.131$.
The advantage of keeping $U$ is that a small value improves
the first integral, whereas a large value improves the bound
for the second.

\subsubsection{First segment}\label{d11s24.1}
Retain $\mathbb E[(B-X)|\alpha|^2]=BU$ in \eqref{el:cubic} to obtain
\[
\mathbb E\Rea\delta^3\le 4Bv_x-4v_x^2/B+6v_x+3B(U-1-v).
\]
Substitute the cubic moment into \eqref{d11e10.2}, using
\eqref{el:T} and \eqref{el:tail} for the coefficients and the
tail. With the rounding error used in \eqref{el:cubicF} we obtain
\begin{equation}\label{d11e24.1}
	\begin{split}
		F=11\Rea p(0.35)>&0.9908-0.048B(U-1)-(0.274+0.064B)v_x+0.064v_x^2/B\\
		&+(0.0887+0.048B)v-0.0159v^2-0.0222v^{5/2},
	\end{split}
\end{equation}
giving an improvement when $U$ is small.

\subsubsection{Second segment}\label{d11s24.2}
Take $b=0.35,\ H=1-2bx+b^2 y,\ z=b+t(1/\alpha_i-b)$. For $0\le \rho<1$ put
\begin{equation}\label{el:rho}
	C_\rho=\prod_{j=1}^{10}(1-\rho\lambda_j)^{-1/2},\qquad \mu=\rho/10 .
\end{equation}
Apply the argument of \eqref{d11e21.3}, multiplying the squared modulus indexed
by $j$ by $1-\rho\lambda_j$ while keeping the factor indexed by $i$ unchanged.
This gives
\begin{equation}\label{d11e24.2}
	\sqrt y F-1\le 17.68 H C_\rho
	\int_0^1(1-t)\left(1-2\Rea z+(1+v)|z|^2
	-\mu\sum_{j=1}^{10}\lambda_j|1-\alpha_j z|^2-H(1-t)^2/10\right)^{9/2}dt .
\end{equation}
The product constant satisfies
\begin{equation}\label{el:product}
	C_\rho\le\exp\left(\frac{\rho}2+
	\frac{1+h/B}{20}\big(-\log(1-\rho)-\rho\big)\right)
	\le(1-\rho)^{-1/2}
\end{equation}
by expanding the logarithm and using $\sum_{j=1}^{10}\lambda_j^k\le\sum_{j=1}^{10}\lambda_j^2$ for $k\ge2$.
Put $L=U-(1-h)^2$. By Cauchy's inequality
$\left|\sum_{j=1}^{10}\lambda_j\Ima\alpha_j\right|\le\sqrt L$. For any $0\le \tau<1$
completing the square gives
\begin{equation}\label{el:weighted}
	\begin{split}
		\sum_{j=1}^{10}\lambda_j|1-\alpha_j z|^2
		&\ge1+2(h-1)\Rea z+U|z|^2-2\sqrt L|\Ima z|\\
		&\ge1+2(h-1)\Rea z+\big((1-h)^2+\tau L\big)|z|^2
		-\frac{(\Ima z)^2}{(1-\tau)|z|^2}.
	\end{split}
\end{equation}
Bound the last ratio by
\begin{equation}\label{el:eta}
	(\Ima z)^2/|z|^2\le \eta t(1-x^2/y),\qquad
	\eta=1/(4bx(1-bx))
\end{equation}
Indeed,
\[
y|z|^2\ge(bx(1-t)+t)^2
=4bx(1-bx)t+\big(bx-(1-bx)t\big)^2.
\]
Together with $(\Ima z)^2=(1-x^2/y)t^2/y$ this proves
\eqref{el:eta}. At $y=x^2$, $z$ is real and the sum on the
left of \eqref{el:weighted} equals $1+2(h-1)z+U z^2$.

\subsubsection{Convexity for fixed weights}\label{d11s24.3}
Substitute \eqref{el:weighted} and \eqref{el:eta} in
\eqref{d11e24.2}. For fixed $B,h,v,y,\rho,\tau$, the expression
raised to the power $9/2$ is now affine in $U$. Its positive
part raised to that power is convex. The lower bound in
\eqref{d11e24.1} is affine in $U$, so it suffices to compare
the two sides at $U=(1-h)^2$ and $U=5.131$. The weights $\rho$
and $\tau$ must remain fixed in this comparison.

\subsection{The maximal deviation is less than one quarter}\label{d11s25}
Using the weights in \eqref{el:weights}, we now show
\begin{equation}\label{d11e25.1}
	B=\max_{1\le i\le 10}\Rea\alpha_i-1<0.25 .
\end{equation}
Suppose $0.25\le B\le0.31$, the only range left by
\eqref{d11e23.1} in which \eqref{d11e25.1} can fail.
Choose $\alpha=\alpha_i$ with $x=\Rea\alpha=1+B$, and set
$y=|\alpha|^2$, $Y=2.265^2$ and $u=5.131-U$.
By \eqref{d11e17.2}, \eqref{eleven:deviations} and
\eqref{el:moments}, $x^2\le y\le Y$ and
\begin{equation}\label{d11e25.2}
	0\le h\le9B<2.8,\quad 0\le U\le5.131,\qquad
	0.5<v<1.102+0.295Bh\le1.102+0.09145h,\qquad v<1.358.
\end{equation}

\subsubsection{First segment}\label{d11s25.1}
Take $b=0.35,\ F=11\Rea p(b)$. If $v\le0.86$, \eqref{d11e22.2} gives
\begin{equation}\label{d11e25.3}
	xF-1>0.125,\qquad 2.265F-1>0.96.
\end{equation}
Indeed, $F>1.027-B(0.175+(0.274+0.064B)^2/0.256)$.
Both the polynomial on the right and its product with $1+B$
are concave for $B\ge0$, so their minima occur at the endpoints
of the interval under consideration.
For $v\ge0.86$ use the common weights on the first segment to get
\[
F>1.037-B(0.151+0.294h-0.064h^2)+0.048B u.
\]
Here use $(0.0887+0.048B)v-0.0159v^2-0.0222v^{5/2}\ge 0.0462+0.0473B$ by
concavity, comparing $v=0.86,1.358$ and $B=0.25,0.31$. Since
$0.151+0.294h-0.064h^2$ is positive and at most $0.489$, multiplying the lower
bound by $1+B$ gives a function increasing in $B$. Hence
\begin{equation}\label{d11e25.4}
	\begin{split}
		xF-1&>0.249-0.092h+0.020h^2+0.015u,\\
		2.265F-1&>1.242-0.207h+0.0449h^2+0.027u .
	\end{split}
\end{equation}
In the second line take $B=0.31$ for the negative contribution and in the $u$
term take $B=0.25$.

\subsubsection{Parameters on the second segment}\label{d11s25.2}
Let $z=b+t(1/\alpha-b),\ 0\le t\le1,\ G=1-2bx+b^2 y$. For $v\le0.86$ use
\[
V=0.86,\quad \mu=0,\quad C=1.
\]
For $v\ge0.86$ use
\[
V=1.102+0.09145h,\quad \mu=0.05,\qquad C=1.298+0.054h .
\]
For $v\ge0.86$, use $\rho=0.50$ and $\tau=0.40$ in
\eqref{el:rho} and \eqref{el:weighted}. By \eqref{el:product}
and $B\ge0.25$,
\begin{equation}\label{el:crhochord}
	C_\rho\le\exp\left(0.25+\frac{1+h/B}{20}(\log2-0.5)\right)
	\le \exp(0.25+0.00966(1+4h))\le1.298+0.054h.
\end{equation}
For the affine bound in \eqref{el:crhochord}, take the chord of the exponential
on the interval $0\le h\le2.8$ from \eqref{d11e25.2}. Here and below use
$\log2<0.6932$ and ten terms of the exponential series with geometric remainder.
Write
\[
m=1+\mu(h-1),\quad N=1+V-0.4\mu U,\quad
d=\frac{1-2bx+b^2(4.4-4.84/y)}{10}.
\]
By $y-4.4+4.84/y\ge0$, $d\le G/10$. At $y=x^2$ we have $d>0.0275$ and at $y=Y$
we have $d>0.0505$ by substituting $x=1.31$ respectively. We take $1.31$ on the
left since $1-2bx+b^2(4.4-4.84/x^2)$ decreases with $x$.
Using the common weights on the second segment, since $4bx(1-bx)\ge
0.984375>1/1.016$, we get
\begin{equation}\label{d11e25.5}
	\frac{\sqrt y F-1}{G}
	\le17.68 C\int_0^1(1-t)q(t)^{9/2}dt ,
\end{equation}
where
\[
q(t)=1-\mu-2m\Rea z+N|z|^2+
\frac{1.016\mu}{0.60}(1-x^2/y)t-d(1-t)^2 .
\]
We dropped the nonnegative term $0.60(1-h)^2|z|^2$ from the lower bound. On the
right $q$ is a positive convex quadratic since $q\ge1-\mu-m^2/N-d>0$ and the
quadratic coefficient satisfies $NG/y-d>0$.

\subsubsection{Concavity after taking a power}\label{d11s25.3}
We give a comparison also useful for smaller $x$. Put
\[
s=1/y,\quad c=1-2bx,\qquad
\Phi(s)=\frac{F\sqrt s-s}{b^2+c s}=\frac{F\sqrt y-1}{G}.
\]
For $\Phi>0,\ 0\le w=cs/(b^2+cs)\le0.62$ the function $\Phi^{2/9}$ is concave in
$s$. Indeed put $A=2s\Phi'/\Phi$. By $A=1-\sqrt s/(F-\sqrt s)-2w$
differentiation gives
\begin{equation}\label{el:power}
    4s^2\left(\frac{\Phi''}{\Phi}
    -\frac79\left(\frac{\Phi'}{\Phi}\right)^2\right)
    =-2+2w+(1-4w)A-\tfrac79 A^2
    \le -2+2w+\tfrac9{28}(1-4w)^2<0 ,
\end{equation}
since the quadratic in $w$ in \eqref{el:power} is convex and negative at $0$ and
$0.62$. Here $w\le0.125/(1-0.35\cdot1.25)^2<0.40$ and by~\eqref{d11e25.3}
and~\eqref{d11e25.4} we have $\Phi>0$.
On the other hand $q$ is affine in $s$ since
\[
\Rea z=b(1-t)+xt/y,\qquad
|z|^2=b^2(1-t)^2+(2bxt(1-t)+t^2)/y .
\]
Thus the $2/9$ power of the integral in \eqref{d11e25.5}
is the $L^{9/2}((1-t)\dd t)$ norm of a function affine in $s$.
Minkowski's inequality (see~\cite[p.~63, Theorem~3.5(2)]{Rud87})
makes this norm convex in $s$.
By \eqref{el:power}, the $2/9$ power of the left side is
concave in $s$. If \eqref{d11e25.5} holds anywhere, it must
therefore hold at $y=x^2$ or $y=Y$.

\subsubsection{Bounds at the three nodes}\label{d11s25.4}
At $y=x^2$ and $y=Y$ apply \eqref{d11e19.2}. Write
\begin{equation}\label{el:J3}
	J=\big(9q(0)^{9/2}+25q(0.4)^{9/2}+2q(1)^{9/2}\big)/72 .
\end{equation}
At the left and right endpoints respectively we have $17.68G<5.60,13.33$,
so~\eqref{d11e25.5} implies
\begin{equation}\label{d11e25.6}
	xF-1\le 5.60 C J\qquad\text{or}\qquad
	2.265F-1\le13.33 C J
\end{equation}
at the corresponding endpoint.
First reduce $d$ to its endpoint bounds of \sect{d11s25.2}. At $y=Y$ decrease
$x$ to $1.25$ since $m>Nb$. On the left $z=b(1-t)+t/x$ is real. For $v\ge0.86$
we may at $t=0.4,1$ decrease $x$ to $1.25$ by $m/N<0.50$ and $z\ge
0.21+0.4/1.31>0.515$. For $v\le0.86$ compare both endpoints $x=1.25,1.31$. In
that case the three values of $q$ on the left and right are respectively below
\[
(0.501,0.455,0.591),\qquad (0.478,0.585,0.876).
\]
Thus the right side of~\eqref{d11e25.6} is respectively below $0.11,0.70$,
contradicting~\eqref{d11e25.3}.
For $v\ge0.86$ Table~\ref{el:q25} gives the coefficients of the nodal upper
bounds $a-eh-kU$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			\text{end} & t & a & e & k \\\midrule
			\text{left} & 0 & 0.516 & 0.0237 & 0.00245 \\
			\text{left} & 0.4 & 0.524 & 0.0273 & 0.00561 \\
			\text{left} & 1 & 0.776 & 0.0214 & 0.01280 \\
			\text{right} & 0 & 0.493 & 0.0237 & 0.00245 \\
			\text{right} & 0.4 & 0.617 & 0.0200 & 0.00232 \\
			\text{right} & 1 & 0.957 & 0.0064 & 0.00389 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Coefficients of the upper bounds $a-eh-kU$ when $v\ge0.86$.}
	\label{el:q25}
\end{table}

For example on the left at $t=0.4$ take $z=0.53$ and substitute in
$0.95-2(0.95+0.05h)z+(2.102+0.09145h-0.02U)z^2-0.0275\cdot0.36$. All six affine
functions in Table~\ref{el:q25} are positive on $0\le h\le2.8,\ 0\le U\le5.131$.
The resulting $J$ is convex in $U$ and~\eqref{d11e25.4} is affine in $U$. Thus
compare only the endpoints for $U$.

\subsubsection{Final quadratic comparisons}\label{d11s25.5}
Substituting the three entries for each endpoint from
Table~\ref{el:q25} into \eqref{el:J3} gives Table~\ref{el:J25}.
A dash indicates that the chord over the full interval suffices.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			\text{end} & U & h=0 & h=1.4 & h=2.8 \\\midrule
			\text{left} & 0 & 0.0344 & \text{--} & 0.0192 \\
			\text{left} & 5.131 & 0.0266 & 0.0196 & 0.0142 \\
			\text{right} & 0 & 0.0677 & \text{--} & 0.0498 \\
			\text{right} & 5.131 & 0.0622 & \text{--} & 0.0453 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for $J$ when $v\ge0.86$.}
	\label{el:J25}
\end{table}

For example the three values at the midpoint of row two are at most
$0.471,0.458,0.681$. Weight by $9,25,2$ the respective powers $9/2$, sum and
divide by 72. Since after the affine replacements $J$ is convex in $h$, a chord
$j(h)$ between consecutive entries gives an upper bound on the full interval.
Write $L(h)$ for the corresponding bound in~\eqref{d11e25.4}, with $M=5.60$ or
$13.33$ on the left and right respectively. Thus we need
\begin{equation}\label{el:five}
	L(h)-M(1.298+0.054h) j(h)>0 .
\end{equation}
Table~\ref{el:J25} gives five chords, since the second row
is split at $h=1.4$. On each interval the difference in
\eqref{el:five} is a quadratic $a+bh+ch^2$ with $c>0$ and
$a-b^2/(4c)>0$. Completing the square rules out both alternatives
in \eqref{d11e25.6}, proving \eqref{d11e25.1}.

\subsection{A sum of squares for centered complex numbers}\label{d11s26}
We sharpen the estimate \eqref{el:tail} by averaging over the circle. The
argument will also apply for $12\le n\le17$. Suppose $d\ge10$ and
$\sum_{j=1}^d\delta_j=0,\ \sum_{j=1}^d|\delta_j|^2=dv,\ v>0$. Denote by $e_j$
the elementary symmetric functions of the $d$ numbers. Then
\begin{equation}\label{d11e26.1}
	\sum_{j=0}^d|e_j|^2v^{-j}<0.48\cdot2^d.
\end{equation}

\subsubsection{An arithmetic-geometric mean inequality with remainder}\label{d11s26.1}
Let $w_i\ge0,\ \sum_{i=1}^d w_i=d$ and put $S=\sum_{i=1}^d(w_i-1)^2$. Then
\begin{equation}\label{d11e26.2}
	\prod_{\substack{1\le i\le d\\i}} w_i\le (1+aS)^{-1},\qquad
	a=\begin{cases}3/8&d=10,11,\\1/3&d\ge12.\end{cases}
\end{equation}
For $S=0$ equality holds. For fixed $S>0$ the feasible set is compact, so the
product has a maximum. If the maximum is zero, \eqref{d11e26.2} is immediate. At
a positive product the gradients of the two constraints are independent.
Lagrange multipliers for $\sum_{i=1}^d\log w_i$ give $1/w_i=\alpha+\beta w_i$ so we have
two values $r<q$ with $\beta=-1/(rq)$. The larger $q$ occurs at most once.
Otherwise use a vector supported on two entries equal to $q$ with components
$1,-1$. It is orthogonal to both gradients, while the second derivative of the
Lagrangian in that direction is $2(-1/q^2+1/(rq))>0$, contradicting maximality.
Write $q=1+t,\ r=1-t/(d-1)$ with $0<t<d-1,\ S=dt^2/(d-1)$. Taking the
logarithmic derivative of $(1+t)(1-t/(d-1))^{d-1}(1+aS)$, the condition for a
nonpositive derivative is
\[
(d-1)(1-2a)-2a(d-2)t+a(d+2)t^2\ge0 .
\]
This quadratic has minimum $(d-1)(1-2a)-a(d-2)^2/(d+2)$. For $a=1/3$ it equals
$(5d-6)/(3(d+2))>0$ and in both remaining cases substitution also gives
positivity. Thus the product with the correction factor is at most its value for
$t=0$, proving~\eqref{d11e26.2}.

\subsubsection{Averaging over the circle}\label{d11s26.2}
Write $z_i=\delta_i/\sqrt v$ and put
\[
w_i=\tfrac12|1+e^{i\theta}z_i|^2,\qquad
w_i-1=\tfrac12(|z_i|^2-1)+\Rea(e^{i\theta}z_i).
\]
The $w_i$ sum to $d$. For $z_i\ne0$ put $c_i=(|z_i|^2-1)/(2|z_i|)$. Then
\[
S\ge\sum_{\substack{1\le i\le d\\z_i\ne0}}|z_i|^2(c_i+\cos(\theta+\arg z_i))^2 .
\]
By~\eqref{d11e26.2} and convexity and monotonic decrease of $1/(1+x)$ on
$x\ge0$, using weights $|z_i|^2/d$, we get
\[
\prod_{i=1}^d w_i\le\sum_{\substack{1\le i\le d\\z_i\ne0}}\frac{|z_i|^2}{d}
\frac1{1+ad(c_i+\cos(\theta+\arg z_i))^2}.
\]
Since $ad\ge15/4$ put $A=15/4$. It suffices to show for real $c$ that
\[
I=\frac1{2\pi}\int_0^{2\pi}\frac{d\theta}{1+A(c+\cos\theta)^2}<0.48 .
\]
Set $b=\sqrt A\,c$. Taking the real part of the mean of $1/(1+i b+i\sqrt
A\cos\theta)$ gives
\[
I=\Rea\big((1+i b)^2+A\big)^{-1/2}.
\]
Take the square root with positive real part. Indeed the substitution
$u=\tan(\theta/2)$ gives an integral on the real axis with denominator
$1+i(b+\sqrt A)+(1+i(b-\sqrt A))u^2$. Use $\int_{\mathbb
	R}du/(P+Qu^2)=\pi/(\sqrt P\sqrt Q)$, first for positive real $P,Q$ and then by
analytic continuation in each variable to the right half-plane.
Put $t=b^2-(A-1),\ R=\sqrt{t^2+15}$. Squaring gives
\[
2I^2=\frac{R+2-t}{R^2}.
\]
By $R\le4+t^2/8$ and
\[
0.46(15+t^2)-(6+t^2/8-t)=0.9+t+0.335t^2>0,
\]
we get $I^2<0.23<0.48^2$. Finally apply Parseval's identity (see~\cite[p.~211,
Theorem~10.22]{Rud87}) on the circle to the product,
\[
2^{-d}\sum_{j=0}^d|e_j|^2v^{-j}
=\frac1{2\pi}\int_0^{2\pi}\prod_{i=1}^d w_i\,d\theta<0.48 .
\]
proving~\eqref{d11e26.1}.

\subsubsection{Application to \texorpdfstring{$n=11$}{n=11}}\label{d11s26.3}
For $d=10$, \eqref{d11e26.1} reduces the right side of
\eqref{el:tail} by a factor $\sqrt{0.48}$. In particular,
$0.0222\sqrt{0.48}<0.0154$. Inserting the improved tail bound
in \eqref{d11e24.1} and writing $u=5.131-U$ gives
\begin{equation}\label{el:betterF}
	F>0.9908-0.1983B+0.048Bu-(0.274+0.064B)v_x+0.064v_x^2/B
	+(0.0887+0.048B)v-0.0159v^2-0.0154v^{5/2}.
\end{equation}
Here $B>0$. By \sect{d11s25} we know $v<1.102+0.295\cdot9/16<1.269$. For
$0.90\le v\le1.269$ the last three terms sum to a concave function of $v$ and
both endpoint values exceed $0.055+0.0432B$. Thus
\begin{equation}\label{el:F90}
	F>1.0457-0.1552B+0.048Bu-(0.274+0.064B)v_x+0.064v_x^2/B .
\end{equation}

\subsection{Reducing the bound to 0.21}\label{d11s27}
Under the hypotheses of \sect{d11s25} we prove
\begin{equation}\label{d11e27.1}
	B<0.21.
\end{equation}
By \eqref{d11e25.1} it suffices to exclude $0.21\le B\le0.25$.
Choose $\alpha$ with maximal real part and set
\[
b=0.35,\quad x=\Rea\alpha=1+B,\quad y=|\alpha|^2,\quad
Y=2.265^2,\quad F=11\Rea p(b),\qquad h=v_x/B .
\]
Use $U$ from \eqref{el:weights} and $u=5.131-U$. By
\eqref{eleven:deviations}, $0\le h\le9B\le2.25$, so
\eqref{d11e17.2} and \eqref{el:moments} give
$0\le U\le5.131$ and $0.5<v<1.102+0.07375h<1.269$.

\subsubsection{First segment}\label{d11s27.1}
By \eqref{el:betterF} and \eqref{el:F90},
\[
F>0.9908-0.1983B+0.048Bu-0.290Bh+0.064Bh^2+
(0.0887+0.048B)v-0.0159v^2-0.0154v^{5/2}.
\]
On $[0.97,1.269]$ and $[0.5,0.97]$ use concavity in $v$ and compare endpoints to get
\[
F>A-\beta B+0.048Bu-0.290Bh+0.064Bh^2,\qquad
\begin{array}{c|cc}
	&A&\beta\\\hline
	v\ge0.97&1.0474&0.1518\\
	v\le0.97&1.0284&0.1743
\end{array}
\]
For both rows multiplication of the right side by $1+B$ gives an increasing
function of $B$ by $\beta+0.290h-0.064h^2\le0.503$. Write
\[
L=0.2287-0.0737h+0.01625h^2+0.01219 u,\qquad
R=1.286-0.1643h+0.0362h^2+0.0228u .
\]
Then
\begin{equation}\label{d11e27.2}
	\begin{array}{c|cc}
		&xF-1&2.265F-1\\\hline
		v\ge0.97&>L&>R\\
		v\le0.97&>L-0.029&>R-0.056
	\end{array}
\end{equation}
For the column headed $xF-1$ in \eqref{d11e27.2}, take
$B=0.21$. For $2.265F-1$, take $B=0.25$ in the negative
terms and $B=0.21$ in the term containing $u$.

\subsubsection{Second segment and nodes}\label{d11s27.2}
Use \sect{d11s25.2} through \sect{d11s25.4} with
\[
\mu=0.05,\qquad \tau=0.54,\qquad C=1.298+0.064h,\quad
V=\begin{cases}
	1.102+0.07375h & v\ge0.97,\\
	0.970+0.07375h & v\le0.97.
\end{cases}
\]
For the product bound use $\exp(0.25+0.00966(1+h/0.21))\le C$ by checking
$0,2.25$ only. By $4bx(1-bx)>1/1.025$ set
\[
\begin{split}
	z&=b+t(1/\alpha-b),\qquad G=1-2bx+b^2 y,\\
	d&=(1-2bx+b^2(3.90-3.8025/y))/10,\qquad
	m=0.95+0.05h,\quad N=1+V-0.027U,\\
	q(t)&=0.95-2m\Rea z+N|z|^2+
	\frac{1.025\cdot0.05}{0.46}(1-x^2/y)t-d(1-t)^2 .
\end{split}
\]
Then $d\le G/10$ since $(y-1.95)^2\ge0$. Also $q(t)>0$ and the quadratic is
convex in $t$ since $0.95-m^2/N-d>0,\ NG/y-d>0$. Drop the nonnegative term
$0.46(1-h)^2|z|^2$ in the squared modulus bound of \sect{d11s24}. We obtain
\begin{equation}\label{d11e27.3}
	\frac{F\sqrt y-1}{G}
	\le17.68C\int_0^1(1-t)q(t)^{9/2}dt .
\end{equation}
Raise both sides of \eqref{d11e27.3} to the power $2/9$.
Since $0<(1-2bx)/G\le0.153/(1-0.35\cdot1.21)^2<0.62$,
\eqref{el:power} gives concavity on the left in $1/y$.
The norm argument in \sect{d11s25.3} gives convexity on the right.
It suffices to test $y=x^2$ and $y=Y$. Applying \eqref{d11e19.2}
with $J$ as in \eqref{el:J3} gives at least one of the inequalities
\begin{equation}\label{d11e27.4}
	xF-1\le 5.88C J\quad(y=x^2),\qquad
	2.265F-1\le13.82C J\quad(y=Y),
\end{equation}
using $G\le(1-0.35\cdot1.21)^2$ and $G\le0.153+0.1225Y$ at the two ends respectively.
At the left and right endpoints respectively reduce $d$ to $0.0304,0.0510$. Both
lower bounds for $d$ follow by taking $x=1.25$. Then decrease $x$ to $1.21$ to
increase the nodal bounds. At the right this follows from $m>Nb$. At the left
$z=b(1-t)+t/x$ is real and $m/N<0.533$, bounding this ratio by taking
$U=5.131,\ V=0.970+0.07375h$ and comparing endpoints for $h$. For $t=0.4$ the
mean of the endpoint values of $z=0.21+0.4/x$ exceeds $0.535$, so the quadratic
in $z$ is larger at $x=1.21$. For $t=0,1$ the comparison is immediate.
If $v\ge0.97$ the nodal bounds in Table~\ref{el:q27} are $A_0-e h-kU$. For
$v\le0.97$ subtract also the last column $d_0$ since the difference in $V$ is
$0.132$ and the change in $q$ is $0.132|z|^2$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccc}\toprule
			\text{end} & t & A_0 & e & k & d_0 \\\midrule
			\text{left} & 0 & 0.5122 & 0.0259 & 0.00330 & 0.016 \\
			\text{left} & 0.4 & 0.5264 & 0.0324 & 0.00788 & 0.038 \\
			\text{left} & 1 & 0.8156 & 0.0322 & 0.01840 & 0.090 \\
			\text{right} & 0 & 0.4916 & 0.0259 & 0.00330 & 0.016 \\
			\text{right} & 0.4 & 0.6270 & 0.0219 & 0.00310 & 0.015 \\
			\text{right} & 1 & 0.9920 & 0.0092 & 0.00526 & 0.025 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Coefficients for the three nodes when $0.21\le B\le0.25$.}
	\label{el:q27}
\end{table}

For instance at the left endpoint with $t=1$ use
$0.95-2(0.95+0.05h)/1.21+(2.102+0.07375h-0.027U)/1.21^2$ and at the right with
$t=0.4$ use $\Rea z=0.21+0.484/Y,\ |z|^2=0.0441+0.36328/Y$.

\subsubsection{A comparison for both variance ranges}\label{d11s27.3}
Let $J_*$ denote the result of using $A_0-e h-kU$ from Table~\ref{el:q27} at the
three nodes of \eqref{el:J3}. If $v\le0.97$, then at the left and right
endpoints respectively,
\[
J\le J_*-0.0045,\qquad J\le J_*-0.0050.
\]
Indeed for each nodal bound $w$ we have
\[
w^{9/2}-(w-d_0)^{9/2}\ge\tfrac92 d_0(w-d_0/2)^{7/2},
\]
by a midpoint lower bound for the derivative. The three $w$ on the left are at
least $0.436,0.413,0.648$ and on the right at least $0.416,0.561,0.944$.
Substitute and use the three weights. Since
$5.88\cdot1.298\cdot0.0045>0.029,\ 13.82\cdot1.298\cdot0.0050>0.056$,
by~\eqref{d11e27.2} and~\eqref{d11e27.4} it suffices for both ranges to prove
\begin{equation}\label{d11e27.5}
	L>5.88C J_*,\qquad R>13.82 C J_*
\end{equation}
at the respective endpoints.
Since $L,R$ are affine in $U$ and $J_*$ is convex in $U$ compare only
$U=0,5.131$. Table~\ref{el:j27} gives upper bounds for $J_*$, rounding each
square root upwards.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			\text{end} & U & h=0 & h=1.125 & h=2.25 \\\midrule
			\text{left} & 0 & 0.0367 & 0.0279 & 0.0209 \\
			\text{left} & 5.131 & 0.0253 & 0.0187 & 0.0136 \\
			\text{right} & 0 & 0.0746 & \text{--} & 0.0570 \\
			\text{right} & 5.131 & 0.0661 & \text{--} & 0.0501 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Upper bounds for $J_*$ at the interpolation points.}
	\label{el:j27}
\end{table}

The function $J_*$ is also convex in $h$ so substitute into~\eqref{d11e27.5} the
chord between consecutive entries. The six resulting quadratics have strictly
positive minima. For example in the first interval of the first row we need
\[
0.2287+0.01219\cdot5.131-0.0737h+0.01625h^2
-5.88(1.298+0.064h)\left(0.0367-\frac{0.0088}{1.125}h\right)>0 .
\]
The constant exceeds $0.0110$, the linear coefficient has modulus below $0.0280$
and the quadratic coefficient exceeds $0.0191$. Check the other intervals
similarly by $a-b^2/(4c)>0$ for $a+bh+ch^2$. This proves~\eqref{d11e27.1}.

\section{\texorpdfstring{$n=11$}{n=11}. Radial integration and quadrature}\label{deg11.28}
By \eqref{d11e27.1}, $B<0.21$. To reduce the upper bound on $B$ we first
relate $v$ and $v_x$ by integrating along the inverse curve.
We then use a four-point quadrature rule at $b=0.35$ and $b=0.42$
to obtain $B<0.15$ and $B<0.115$, respectively.

\subsection{A scalar comparison for radial integration}\label{d11s28}
The scalar inequality \eqref{d10e8.2} does not depend on the
number of factors of $p'$. We use it with $L=2.16$ and with $d$
from Table~\ref{ten:scalar}. For $0<r\le0.35$ take $h=r/(1-r)$
and $g=f(1.16h)$ as in \eqref{ten:f}. The bounds needed for the
rotation are
\begin{equation}\label{d11e28.1}
	g+d\le G,\qquad k\le\frac1{2h}+d,\qquad g\le\frac1{2h}.
\end{equation}
The first column of Table~\ref{el:rotation} lists successive right
endpoints, starting from $r=0$. Since $g$ increases and $1/(2h)$
decreases, it suffices to check \eqref{d11e28.1} at the right
endpoint of each interval. For the third column use
\[
f(z)\le\sum_{\ell=0}^{11}\frac{z^\ell}{\ell+2}
+\frac{z^{12}}{14(1-z)},\qquad z=1.16h .
\]

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccc}\toprule
			r & d & g \;\text{upper} & G & k \\\midrule
			0.100 & 0.400 & 0.550 & 0.950 & 4.900 \\
			0.200 & 0.330 & 0.630 & 0.960 & 2.330 \\
			0.250 & 0.274 & 0.690 & 0.964 & 1.774 \\
			0.290 & 0.274 & 0.760 & 1.034 & 1.498 \\
			0.315 & 0.238 & 0.815 & 1.053 & 1.325 \\
			0.350 & 0.238 & 0.916 & 1.154 & 1.166 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Rotation bounds in \eqref{d11e28.1} for $L=2.16$.}
	\label{el:rotation}
\end{table}

\subsection{Radial integration and real variance}\label{d11s29}
Set $w=W_1/10$. By \eqref{d11e17.1}, \eqref{d11e17.2},
\eqref{d11e27.1} and $v_x\le9B^2$,
\begin{equation}\label{el:prior}
	(1+v)w^2=W_2/10<1.979,\quad
	\max_{1\le i\le 10}|\alpha_i|<2/w<2.265,\quad
	v_x<0.397,\qquad 0.5<v<1.22 .
\end{equation}
We prove
\begin{equation}\label{d11e29.1}
	\begin{gathered}v<0.865+0.91v_x,\\
		w>0.9807+0.0537v-0.248v_x,\quad w>0.9893+0.0537v-0.316v_x .\end{gathered}
\end{equation}
Both linear bounds for $w$ in \eqref{d11e29.1} will be used.
The first stage of the proof also gives $\max_{1\le i\le 10}|\alpha_i|<2.16$.

\subsubsection{The scalar estimate and rotation}\label{d11s29.1}
In the normalization \eqref{el:scale}, the inverse at zero is
$af(\,\cdot\,/a)$, so its radius of convergence is $|a|=w/11$.
The lift of the segment to the marked singularity ends at
$a\zeta_*$, whose modulus is $wR_*\ge w$. For
$0<r\le r_0\le0.35$, take $h=r/(1-r)$. If $|\alpha_i|\le L$,
use $g=f((L-1)h)$, where $f$ in the definition of $g$ is the
scalar integral in \eqref{ten:f}.
For $x+i y=e^{i\theta}\alpha_i$ we have
\begin{equation}\label{d11e29.2}
	\log |1-r(x+iy)|
	\ge\log(1-r)-h(x-1)-h^2g(x-1)^2+d h^2 y^2 .
\end{equation}
For $L=2.16$, \eqref{d11e29.2} is \eqref{d10e8.2}.
When $L=2.265$ and $r_0=0.33$, multiply the values of $d$ in
Table~\ref{ten:scalar} by $0.909$. To see why this is sufficient,
put $u=1-x$. For $u\ge0$, replacing $y^2$ by $L^2$
in \eqref{ten:d} gives the lower bound
\begin{equation}\label{el:d}
	\frac1{2(1+hu)^2+h^2L^2}+\frac{u^2}{L^2}\big(g-f(-hu)\big).
\end{equation}
Upon increasing $L$ the quantity $g$ increases and the expression in
\eqref{el:d} is at least $2.16^2/2.265^2>0.909$ times the original. For $u\le0$
the second term is nonnegative and for the first use $1/(2+h^2L^2)$. All
logarithms are defined since $r_0L<1$.
On each interval for $r$ take $g+d\le G,\ 1/(2h)+d\ge k,\ g\le1/(2h)$.
Sum~\eqref{d11e29.2} and use $2(1-\cos\theta)=\sin^2\theta+(1-\cos\theta)^2$ and
\[
\tfrac1{10}\sum_{i=1}^{10}(\Rea(e^{i\theta}(\alpha_i-1)))^2
\le(\sqrt {v_x}\,|\cos\theta|+\sqrt{v-v_x}\,|\sin\theta|)^2 ,
\]
to obtain
\begin{equation}\label{el:eigen}
	\tfrac1{10}\log |p'(re^{i\theta})|
	\ge \log(1-r)+h^2(dv-E(v,v_x)),\quad
	E(v,v_x)=\frac{\sqrt{(k-Gv)^2+4kGv_x}-(k-Gv)}2 .
\end{equation}
In \eqref{el:eigen}, $E$ is the maximum of the quadratic form $G(\sqrt
{v_x}\,X+\sqrt{v-v_x}\,Y)^2-kY^2$ on the unit circle. It increases with $v$ and
the increase is at most $G$ times the increase in $v$, also when $v_x=0$.
First integrate the exponential of the lower bound from \eqref{el:eigen}
radially and then apply $e^t\ge1+t$. We get
\begin{equation}\label{d11e29.3}
	w\ge 1-(1-r_0)^{11}+\sum_{j=1}^6 m_j(d_jv-E_j(v,v_x)).
\end{equation}
In each of the two applications below, $m_j$ is the increment
over the $j$th of the six radial intervals of
\[
110\int_0^r s^2(1-s)^8ds
=\tfrac29[1-(1-r)^9(1+9r+45r^2)] .
\]

\subsubsection{Reducing the modulus bound to 2.16}\label{d11s29.2}
Take $L=2.265$. The rows of Table~\ref{el:g22} give successive right endpoints
starting at zero. In the power series for $g$ use the right endpoint values of
$z=1.265h$ in $\sum_{\ell=0}^{11} z^\ell/(\ell+2)+z^{12}/(14(1-z))$ to verify
the bounds on $g$. The last two columns correspond to $V=1.22,\ 0.81$
respectively and apply for $v\le V$ in bounding $E(v,v_x)\le v_x+e$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccccc}\toprule
			r & d & g \;\text{upper} & G & k & m_j \;\text{lower} & m_j \;\text{upper} & e_{1.22} & e_{0.81} \\\midrule
			0.100 & 0.363 & 0.560 & 0.923 & 4.863 & 0.01990 & 0.01991 & 0.032 & 0.009 \\
			0.200 & 0.299 & 0.640 & 0.939 & 2.299 & 0.06511 & 0.06513 & 0.118 & 0.046 \\
			0.250 & 0.249 & 0.711 & 0.960 & 1.749 & 0.03604 & 0.03606 & 0.182 & 0.076 \\
			0.290 & 0.249 & 0.792 & 1.041 & 1.473 & 0.02581 & 0.02583 & 0.290 & 0.135 \\
			0.315 & 0.216 & 0.865 & 1.081 & 1.303 & 0.01408 & 0.01411 & 0.361 & 0.173 \\
			0.330 & 0.216 & 0.920 & 1.136 & 1.231 & 0.00750 & 0.00780 & 0.433 & 0.214 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Radial weights and tangent bounds for $L=2.265$.}
	\label{el:g22}
\end{table}

For the last two columns of Table~\ref{el:g22}, use monotonicity
in $v$ and the tangent to the square root in \eqref{el:eigen}
at $(kG)^2$. This gives
\[
E(v,v_x)\le E(V,v_x)\le v_x+\frac{(kG-k+GV)^2}{4kG}.
\]
By~\eqref{d11e29.3},
\begin{equation}\label{el:firstw}
	w>
	\begin{cases}
		0.956+0.0465v-0.169v_x& v\ge0.81,\\
		0.973+0.0465v-0.169v_x& v\le0.81 .
	\end{cases}
\end{equation}
Substituting $v=0.81,0.50$ and $v_x=0.397$ respectively in \eqref{el:firstw}
gives bounds exceeding $2/2.16$. Thus we can take $L=2.16$.

\subsubsection{Comparison at the proposed bound}\label{d11s29.3}
Put $v_0=0.865+0.91v_x$. In~\eqref{d11e29.3} use $L=2.16,\ r_0=0.35$. Take
$d,G,k$ from Table~\ref{el:rotation}. The two pairs $(\lambda,e)$ each give
$E(v_0,v_x)\le\lambda v_x+e$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccccc}\toprule
			r & d & G & k & m_j \;\text{lower} & m_j \;\text{upper} & \lambda_1 & e_1 & \lambda_2 & e_2 \\\midrule
			0.100 & 0.400 & 0.950 & 4.900 & 0.01990 & 0.01991 & 1.14 & 0.0003 & 1.11 & 0.004 \\
			0.200 & 0.330 & 0.960 & 2.330 & 0.06511 & 0.06513 & 1.44 & 0.0016 & 1.30 & 0.021 \\
			0.250 & 0.274 & 0.964 & 1.774 & 0.03604 & 0.03606 & 1.68 & 0.004 & 1.39 & 0.041 \\
			0.290 & 0.274 & 1.034 & 1.498 & 0.02581 & 0.02583 & 2.12 & 0.010 & 1.55 & 0.080 \\
			0.315 & 0.238 & 1.053 & 1.325 & 0.01408 & 0.01411 & 2.39 & 0.0195 & 1.60 & 0.112 \\
			0.350 & 0.238 & 1.154 & 1.166 & 0.01676 & 0.01680 & 2.97 & 0.062 & 1.64 & 0.223 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Two affine bounds on $E(v_0,v_x)$ for each radial interval.}
	\label{el:wcoeff}
\end{table}

For the last four columns of Table~\ref{el:wcoeff} set $D=k-0.865G,\ b=0.91G,\ J=kG$ and check
\[
(\lambda v_x+e)(\lambda v_x+e+D-bv_x)-Jv_x\ge0 .
\]
Each row has $\lambda>b$ and
\[
\big((2\lambda-b)e+\lambda D-J\big)^2
<4\lambda(\lambda-b)e(e+D).
\]
Thus the quadratic is positive. For example in the last row for the second pair
use $D=0.16779,\ b=1.05014,\ J=1.345564$, giving a left side below $0.330$ and a
right side above $0.337$.
Write $H(v)$ for the right side of~\eqref{d11e29.3} with $v_x$ fixed.
Multiplying and summing the entries of Table~\ref{el:wcoeff} gives
\begin{equation}\label{d11e29.4}
	H(v_0)>\max\{1.0356-0.267v_x,\ 1.0272-0.199v_x\}
	>\sqrt{1.979/(1+v_0)} .
\end{equation}
In the second inequality use the first line for $0\le v_x\le0.13$ and the second
elsewhere. The radical is convex, so compare $0,0.13,0.397$ respectively.
By the bound on the increase of $E$ in \eqref{el:eigen}, for $v\ge v_0$ we have
\[
H(v)\ge H(v_0)-(v-v_0)\sum_{j=1}^6 m_jG_j\ge H(v_0)-0.206(v-v_0).
\]
Here $\sum_{j=1}^6 m_j<0.178,\ G_j\le1.154$. On $v\le1.22$ the derivative of
$\sqrt{1.979/(1+v)}$ is below $-0.212$. Thus~\eqref{d11e29.4} would give
$w>\sqrt{1.979/(1+v)}$, contrary to \eqref{el:prior}. Hence $v<v_0$.
Finally increase only $E_j(v,v_x)$ in~\eqref{d11e29.3} to $E_j(v_0,v_x)$,
keeping $v$ elsewhere. The two sets of lines in Table~\ref{el:wcoeff} give the
two lower bounds for $w$ in~\eqref{d11e29.1}.

\subsection{Four-point quadrature and the largest real part}\label{d11s30}
We keep the weights in \eqref{el:weights} and prove
\begin{equation}\label{d11e30.1}
	B<0.15 .
\end{equation}
Suppose $0.15\le B\le0.21$. By \eqref{d11e29.1}, \eqref{el:weights} and
\eqref{el:moments},
\[
\begin{split}
	x&=1+B=\Rea\alpha_i,\quad y=|\alpha_i|^2,\quad x^2\le y\le Y=4.666,\\
	h&=v_x/B\in[0,1.89],\qquad
	U=\sum_{j=1}^{10}\frac{x-\Rea\alpha_j}{10B}|\alpha_j|^2\in[0,Y],\\
	&0.5<v<\min(1.22,0.865+0.91Bh).
\end{split}
\]

\subsubsection{Four nodes}\label{d11s30.1}
For a convex quadratic $q(t)$ positive on the whole real axis, put $f=q^{9/2}$. Then
\begin{equation}\label{d11e30.2}
	\int_0^1(1-t)f(t)\,dt\le J(q):=
	\frac{f(0)}{15}+\frac{51+10\sqrt2}{240}f(t_1)
	+\frac{51-10\sqrt2}{240}f(t_2)+\frac{f(1)}{120},
	\qquad t_{1,2}=\frac{3\mp\sqrt2}{7}.
\end{equation}
We check the sign of the sixth derivative. Write $q(t+u)=a+du+cu^2$ where
$a>0,\ c\ge0$. In $q(t+u)^{9/2}$ the coefficient of $u^6$ has only one possibly
negative term, the last in
\[
\binom{9/2}3 a^{3/2}c^3+
6\binom{9/2}4 a^{1/2}c^2d^2+
5\binom{9/2}5 a^{-1/2}cd^4+
\binom{9/2}6 a^{-3/2}d^6 .
\]
Since $q$ is positive on the real axis, $d^2\le4ac$.
The last two terms have nonnegative sum because
$\binom{9/2}6=-\binom{9/2}5/12$. Hence $f^{(6)}\ge0$.
Let $P$ be the polynomial of degree at most five matching $f$
at the four nodes and $f'$ at $t_1,t_2$. The remainder argument
used for \eqref{d11e19.2} now gives
\[
f(t)-P(t)=\frac{f^{(6)}(\xi)}{6!}
t(t-1)(t-t_1)^2(t-t_2)^2\le0
\]
away from the nodes, with $0<\xi<1$. The weights in
\eqref{d11e30.2} integrate $t^j$ exactly for $0\le j\le5$.
Indeed, substitute $7t_i^2=6t_i-1$ for $i=1,2$ to obtain
$1/((j+1)(j+2))$, the integral of $(1-t)t^j$.
Integrating $f\le P$ proves \eqref{d11e30.2}.

\subsubsection{The two integrals}\label{d11s30.2}
Take $b=0.35,\ F=11\Rea p(b)$. By \eqref{el:betterF},
\begin{equation}\label{d11e30.3}
	F>
	\begin{cases}
		1.028-0.469B & v\le0.725,\\
		1.0395-BT & v\ge0.725,
	\end{cases}
	\quad T=0.048(U-1.725)+0.288h-0.064h^2.
\end{equation}
Indeed $0.0887v-0.0159v^2-0.0154v^{5/2}$ is concave and at $0.5,0.725,1.22$
exceeds $0.0372,0.0487,0.059$ respectively. Use
$0.048(Y-1.50)+0.288h-0.064h^2<0.469$ in row one and retain $U$ in row two.
Keep $z=b+t(1/\alpha_i-b),\ G=1-2bx+b^2 y$. For $v\le0.725$ use
$\mu=0,\ C=1,\ V=0.725$. For $v\ge0.725$ use
$\mu=0.05,\ C=1.415,\ V=0.865+0.91Bh$. Put
\[
\begin{split}
	m&=1+\mu(h-1),\qquad N=1+V-0.54\mu U,\\
	d&=(1-2bx+b^2(3.50-3.0625/y))/10,\\
	q(t)&=1-\mu-2m\Rea z+N|z|^2+
	\frac{1.04\mu}{0.46}(1-x^2/y)t-d(1-t)^2 .
\end{split}
\]
Then $d\le G/10$. At $y=x^2,Y$ respectively we have $d>0.032,0.050$ by taking
$x=1.21$, using in the first case that $d(x,x^2)$ decreases in $x$.
In \eqref{el:weighted} take $\tau=0.54$ and use $1/(4bx(1-bx))<1.04$ and
$C_\rho\le\sqrt2<1.415$ for $\mu=0.05$ to obtain
\begin{equation}\label{d11e30.4}
	\frac{\sqrt y F-1}{G}
	\le17.68C\int_0^1(1-t)q(t)^{9/2}\,dt .
\end{equation}
By \eqref{el:power} and the norm argument in \sect{d11s25.3}, taking the power
$2/9$ gives concavity on the left in $1/y$ and convexity on the right since
\[
0\le(1-2bx)/G\le 0.195/(1-0.35\cdot1.15)^2<0.62 ,
\]
and $q(t)$ is affine in $1/y$, while for $0\le t\le1$ we have
$q(t)\ge1-\mu-m^2/N-d>0$. Thus we need only disprove~\eqref{d11e30.4} at
$y=x^2,Y$.

\subsubsection{Endpoint quadratics}\label{d11s30.3}
At the left and right endpoints reduce $d$ to $0.032,0.050$ respectively,
retaining the notation $q$. On the right decrease $x$ to $1.15$ with $V$ fixed.
This increases $q$ since $m>Nb$ and $1-x^2/Y$ increases. Write $l=1/x$. On the
left $z=b+(l-b)t$ and on the right
\[
\Rea z=b(1-t)+1.15t/Y,\quad
|z|^2=b^2(1-t)^2+(0.805t(1-t)+t^2)/Y .
\]

We verify the extra hypothesis of~\eqref{d11e30.2} at both ends. On the left
change variables from $t$ to real $z$. This gives
\[
q(t)=1-\mu-2mz+Nz^2-0.032(l-z)^2/(l-b)^2.
\]
Since $l\le0.870,\ 0.032/(l-b)^2<0.142$, for $z\ge0$ we have
\[
q(t)\ge 0.95-2.09z+1.725z^2-0.142(0.870^2+z^2)>0 .
\]
For $z<0$ the constant term is still positive, the linear term is at least
$(1.90-2\cdot0.142\cdot0.870)|z|$ and the quadratic term is positive.
On the right put $q=a+dt+ct^2$ where $d$ denotes just the linear coefficient.
Then $a>0.39,\ c>0.22,\ |d|<0.30$. Indeed
\[
c=N(0.195+0.1225Y)/Y-0.050,\qquad
d=2(m-Nb)(b-1.15/Y)+0.10+
\tfrac{1.04\mu}{0.46}(1-1.15^2/Y).
\]
Thus both quadratics are positive on the whole real line. By~\eqref{d11e30.2}
and~\eqref{d11e30.4} at least one of the following holds,
\begin{equation}\label{d11e30.5}
	xF-1\le 6.32 C J(q),\qquad 2.16F-1\le13.56 C J(q),
\end{equation}
using $\sqrt Y>2.16$ at the right endpoint.
For $v\le0.725$ the four values of $q$ on the left are below
$(0.480,0.428,0.434,0.566)$ by endpoint comparison of the convex quadratics in
$l$. The four values on the right are below $(0.462,0.516,0.677,0.878)$.
Substitution in~\eqref{d11e30.2} gives $J<0.013,0.048$. The corresponding right
sides of~\eqref{d11e30.5} are below $0.083,0.651$ and by row one
of~\eqref{d11e30.3} the left sides exceed $0.10,1.00$, a contradiction.

\subsubsection{Parameter comparisons for larger variance}\label{d11s30.4}
Let $v\ge0.725$. At $y=Y$ increase $V$ to $0.865+0.91\cdot0.21h$. At $y=x^2$ put
$V=0.865+0.91Bh$. Then $J$ is convex in $l=1/(1+B)$ since
\[
Nz^2=(1.865-0.91h-0.027U)z^2+0.91h z^2/l .
\]
The first coefficient is nonnegative and the second term is the square of an
affine function divided by a positive affine function. The remaining terms are
affine in $l$. Put
\[
L(B)=(1+B)(1.0395-BT)-1 .
\]
For $T\ge0$ the function $L$ is concave. For $T<0$ setting $T$ equal to zero
loses part of the bound. To retain this term use
\[
L(B)=L(0.15)+(B-0.15)[1.0395-(1.15+B)T].
\]
Since $-0.083<T<0.458$ the bracket is positive and throughout the interval at
least $0.99[1.0395-1.36T]$, as for $T<0$ the loss is at most $0.06\cdot0.083$.
Denote by $\theta=(1/1.15-l)/(1/1.15-1/1.21)$ the interpolation weight in $l$.
Then
\[
B-0.15=0.06\theta\frac{1+B}{1.21}\ge0.057\theta,
\]
and hence
\[
L(B)\ge (1-\theta)L(0.15)+\theta(L(0.21)-0.0043),
\]
since $(0.06-0.99\cdot0.057)(1.0395+1.36\cdot0.083)<0.0043$. Use this linear
lower bound at the left and compare only $B=0.15,0.21$.
Groups A and B in Table~\ref{el:four} refer to the left endpoint with
$B=0.15,0.21$ respectively and C to the right. For each group take $h=0,1.89$
and $U=0,Y$. We give bounds on the four nodes and on $J$ using~\eqref{d11e30.2}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			\text{group} & U & h & q(0) & q(t_1) & q(t_2) & q(1) & J \\\midrule
			A & 0 & 0 & 0.482 & 0.451 & 0.515 & 0.709 & 0.0197 \\
			A & 0 & 1.89 & 0.448 & 0.419 & 0.506 & 0.740 & 0.0166 \\
			A & Y & 0 & 0.467 & 0.423 & 0.458 & 0.614 & 0.0135 \\
			A & Y & 1.89 & 0.432 & 0.392 & 0.448 & 0.645 & 0.01095 \\
			B & 0 & 0 & 0.482 & 0.453 & 0.500 & 0.655 & 0.0184 \\
			B & 0 & 1.89 & 0.460 & 0.442 & 0.530 & 0.745 & 0.0201 \\
			B & Y & 0 & 0.467 & 0.426 & 0.446 & 0.569 & 0.0129 \\
			B & Y & 1.89 & 0.445 & 0.416 & 0.477 & 0.660 & 0.0139 \\
			C & 0 & 0 & 0.464 & 0.532 & 0.719 & 0.963 & 0.0601 \\
			C & 0 & 1.89 & 0.442 & 0.512 & 0.717 & 0.994 & 0.0577 \\
			C & Y & 0 & 0.449 & 0.518 & 0.701 & 0.936 & 0.0533 \\
			C & Y & 1.89 & 0.427 & 0.498 & 0.699 & 0.967 & 0.0513 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Four-point quadrature at $b=0.35$ for $v\ge0.725$.}
	\label{el:four}
\end{table}

Bracket $\sqrt2$ between $1.41421,1.41422$. For example the nodes in group A are
obtained from
\[
0.95-2(0.95+0.05h)z+(1.865+0.1365h-0.027U)z^2-0.032(1-t)^2 ,
\quad z=0.35+(1/1.15-0.35)t .
\]

In each group $J$ is convex separately in $U,h$. Let $j(h)$ denote the chord
between the final entries for a fixed group and $U$. By~\eqref{d11e30.3} for
group C use
\[
2.16F-1>
R=1.2453-0.4536(0.288h-0.064h^2)+0.324\cdot0.048\cdot1.725
-0.4536\cdot0.048U .
\]
The left sides are affine in $U$ so it suffices to prove the following three
inequalities for $U=0,Y$,
\[
    \mathrm A: \quad  L(0.15)>8.95 j(h),
    \qquad \mathrm B: \quad  L(0.21)-0.0043>8.95 j(h),
    \qquad \mathrm C: \quad  R>19.19 j(h).
\]
Each difference is a quadratic $a+bh+ch^2$ with $c>0,\ a-b^2/(4c)>0$. For
example in group A at $U=0$ we need
\[
0.195425+0.1725\cdot 0.048\cdot1.725-0.04968h+0.01104h^2
>8.95(0.0197-0.0031h/1.89).
\]
For the other five pairs of rows in Table~\ref{el:four}, use
the two tabulated values of $J$ to form the chord in $h$ and
evaluate $a-b^2/(4c)$ for the corresponding quadratic difference.
Since $6.32\cdot1.415<8.95$ and $13.56\cdot1.415<19.19$, the
strict inequalities exclude both alternatives in \eqref{d11e30.5}.
This proves \eqref{d11e30.1}.

\subsection{Moving the division point to 0.42}\label{d11s31}
We now move the division point from $0.35$ to $0.42$ to prove
\begin{equation}\label{d11e31.1}
	B<0.115 .
\end{equation}
Suppose $0.115\le B\le0.15$. By \sect{d11s29},
\[
\begin{gathered} v_x\le9B^2\le0.2025,\; 0\le h=v_x/B\le1.35,\\
	0.5<v<0.865+0.91Bh<1.05,\quad
	w>0.9807+0.0537v-0.248v_x>2/2.1 .\end{gathered}
\]
Hence $\max_{1\le i\le 10}|\alpha_i|<2.1,\ 0\le U\le Y=4.41$.

\subsubsection{First segment}\label{d11s31.1}
Take $b=0.42,\ F=11\Rea p(b)$. We first prove
\begin{equation}\label{d11e31.2}
	F>11\Rea p(0.35)-0.0037.
\end{equation}
Put $E(T)=\inf_{a\in\R}\max_{|t|\le T}|\arctan t-at|$. We have
\begin{equation}\label{el:atan}
	E(T)\le\max(0.095,T/8-0.080).
\end{equation}
Indeed at $T=1.4$ take $a=0.745$ and compare $1.4$ and $\sqrt{1/0.745-1}$ to get
$E(1.4)<0.095$. Use the alternating series in $\arctan
t=\pi/4+\arctan((t-1)/(t+1))$. Concavity of the arctangent on the positive axis
gives
\begin{equation}\label{el:atanmax}
	E(T)=\max_{0\le h\le1}
	\frac{\arctan(hT)-h\arctan T}{1+h}.
\end{equation}
An allowed error $e$ requires $a\le(\arctan T+e)/T$ at the endpoint. With
equality there, concavity gives the lower error bound $-e$ and the upper bound
$e$ is equivalent to requiring the quotient in \eqref{el:atanmax} for every
$h\in[0,1]$ to be at most $e$. The derivative of each term with respect to $T$
is
\[
\frac{h(1-h)T^2}{(1+h^2 T^2)(1+T^2)}
\le\frac{h(1-h)}{(1+h)^2}\le1/8.
\]
For $T\le1.4$, use $E(T)\le E(1.4)<0.095$. For $T>1.4$,
integrate the derivative bound from $1.4$ to $T$ in
\eqref{el:atanmax} to get $E(T)\le0.095+(T-1.4)/8$.
This proves \eqref{el:atan}.
Let $0.35\le s\le0.42,\ k=s/(1-1.15s)$. Substitution of $\alpha_j=1+X_j+iY_j$
gives the continuous argument of $p'(s)$ in the form
\[
\phi(s)=-\sum_{j=1}^{10} \arctan\frac{kY_j}{1+k(0.15-X_j)} .
\]
Inequality \eqref{el:atan} with $|(d/du)\arctan(te^{-u})|\le1/2$ and
$\sum_{j=1}^{10}Y_j=0$ yields
\[
|\phi|\le \max(0.95,2.625k-0.80)+0.75k.
\]
Since $k<0.813,\ 0.95+0.75\cdot0.813<1.57$,
\[
\Rea p'(s)\ge-|p'(s)|(3.375 k-2.37)_+,\qquad
|p'(s)|\le(1-2s+2.05s^2)^5<0.552^5,
\]
where the modulus bound follows from the quadratic mean applied
to $|1-\alpha_j s|^2$. Replace the convex function $k(s)$ by
its chord on $[0.35,0.42]$. The integral of the positive part
of the resulting affine function is the area of a triangle, so
\[
11\int_{0.35}^{0.42} |p'(s)|(3.375 k-2.37)_+\,ds
\le 11\cdot0.552^5\cdot0.07
\frac{(3.375 k(0.42)-2.37)^2}
{6.75(k(0.42)-k(0.35))}<0.0037.
\]
This proves~\eqref{d11e31.2}.
By \eqref{el:betterF} and~\eqref{d11e31.2},
\begin{equation}\label{d11e31.3}
	F>
	\begin{cases}
		1.024-0.407B& v\le0.79,\\
		1.0384-BT& v\ge0.79,
	\end{cases}
	\quad T=0.048(U-1.79)+0.284h-0.064h^2.
\end{equation}
Indeed $0.0887v-0.0159v^2-0.0154v^{5/2}$ at $0.5,0.79,1.05$ exceeds
$0.0372,0.0513,0.058$ respectively. Use concavity between them and also
$0.048(Y-1.50)+0.284h-0.064h^2<0.407$ for the first row.

\subsubsection{Endpoints on the second segment}\label{d11s31.2}
Let $\alpha_i$ have largest real part and put $x=1+B,\ y=|\alpha_i|^2$. For
$v\le0.79$ use $\mu=0,\ C=1,\ V=0.79$. For $v\ge0.79$ use
$\mu=0.04,\ C=1.291,\ V=0.865+0.91Bh$. Set
\[
\begin{split}
	z&=b+t(1/\alpha_i-b),\qquad G=1-2bx+b^2 y,\\
	m&=1+\mu(h-1),\quad N=1+V-0.60\mu U,\quad
	d=(1-2bx+b^2(3.16-2.4964/y))/10,\\
	q(t)&=1-\mu-2m\Rea z+N|z|^2+
	\frac{1.005\mu}{0.40}(1-x^2/y)t-d(1-t)^2 .
\end{split}
\]
We have $d\le G/10$. At $y=x^2,Y$ respectively we have $d>0.0255,0.049$ by
substituting $x=1.15$, using on the left that $d(x,x^2)$ decreases with $x$.
Complete the square as in \sect{d11s24.2}. With $\tau=0.60,\ 1/(4bx(1-bx))<1.005$ and $0.6^{-1/2}<1.291$ we get
\begin{equation}\label{d11e31.4}
	\frac{\sqrt y F-1}{G}
	\le17.68C\int_0^1(1-t)q(t)^{9/2}\,dt .
\end{equation}
Raise both sides of \eqref{d11e31.4} to the power $2/9$.
Since $0<(1-2bx)/G\le0.0634/(1-0.42\cdot1.115)^2<0.62$,
\eqref{el:power} gives concavity on the left in $1/y$.
The right side is convex by the norm argument in \sect{d11s25.3},
since $q$ is affine in $1/y$ and $q(t)\ge1-\mu-m^2/N-d>0$ for
$0\le t\le1$. We need only exclude \eqref{d11e31.4} at
$y=x^2$ and $y=Y$.
At $y=x^2$ and $y=Y$, decrease $d$ to $0.0255,0.049$ respectively, then on the
right decrease $x$ to $1.115$ leaving $V$ unchanged, to increase $q$. Here use
$m>Nb$. Put $l=1/x$. On the left $z=0.42+(l-0.42)t$ and on the right
\[
\Rea z=0.42+(1.115/Y-0.42)t,\qquad
|z|^2=0.1764+(0.84\cdot1.115/Y-0.3528)t+(0.0634+0.1764Y)t^2/Y .
\]

Both quadratics are positive on the whole real axis. On the left put
$t=(z-b)/(l-b)$, so $0.0255/(l-b)^2<0.127$. For $z\ge0$ we have
\[
q(t)\ge0.96-2.028z+1.759z^2-0.127(0.897^2+z^2)>0 .
\]
For $z<0$ writing $q$ as a quadratic in $|z|$ gives all coefficients positive.
On the right by substitution the constant exceeds $0.36$, the quadratic
coefficient exceeds $0.28$ and the linear coefficient has modulus below $0.29$.
Applying \eqref{d11e30.2} to \eqref{d11e31.4} shows that
at least one of the two inequalities must hold,
\begin{equation}\label{d11e31.5}
	xF-1\le 5.00 C J(q),\qquad
	2.1F-1\le14.88 C J(q),
\end{equation}
using $17.68(1-0.42\cdot1.115)^2<5$ on the left and
$17.68(0.0634+0.1764Y)<14.88$ on the right.
For $v\le0.79$ the four values of $q$ are respectively below
\[
(0.451,0.430,0.486,0.647),\qquad (0.427,0.485,0.659,0.901),
\]
using convexity in $l$ on the left and comparing endpoints. Substitution gives
$J<0.0153,0.041$, so the two right sides in~\eqref{d11e31.5} are respectively
below $0.077,0.611$. By row one of~\eqref{d11e31.3}, comparing at
$B=0.115,0.15$, the left sides respectively exceed $0.089,1.02$, a
contradiction.

\subsubsection{Larger variance}\label{d11s31.3}
Let $v\ge0.79$. At $y=Y$ first increase $V$ to $0.865+0.1365h$ and decrease $U$
to zero. Substitution at the four nodes for $h=0,1.35$ yields common upper
bounds
\begin{equation}\label{el:right31}
	(0.434,0.502,0.701,0.985).
\end{equation}
Each nodal value is affine in $h$, so \eqref{el:right31}
holds for $0\le h\le1.35$. By \eqref{d11e30.2}, $J<0.0528$.
The second right side of \eqref{d11e31.5} is therefore below
$1.015$, whereas $T<0.393$ in \eqref{d11e31.3} gives
$2.1F-1>1.05$.
Consider $y=x^2$ and put $L(B)=(1+B)(1.0384-BT)-1$. We have
\begin{equation}\label{el:L31}
	L(B)\ge (1-\theta)L(0.115)+\theta(L(0.15)-0.002),
	\qquad \theta=\frac{1/1.115-l}{1/1.115-1/1.15}.
\end{equation}
Indeed $B-0.115=0.035\theta(1+B)/1.15>0.0339\theta$ for $\theta>0$, and
\[
L(B)-L(0.115)=(B-0.115)[1.0384-(1.115+B)T].
\]
Since $-0.086<T<0.393$ the bracket is at least $0.995[1.0384-1.265T]$ and
$(0.035-0.995\cdot0.0339)(1.0384+1.265\cdot0.086)<0.002$.
On the other hand $J$ is convex in $l$ by $Nz^2=(1.865-0.91h-0.024U)z^2+0.91h
z^2/l$ and affinity of $z$ in $l$. By \eqref{el:L31} it suffices to compare
$B=0.115$ and $B=0.15$.
Table~\ref{el:b42} lists upper bounds for the four nodal values
of $q$ and for their weighted sum $J(q)$ in \eqref{d11e30.2}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			B & U & h & q(0) & q(t_1) & q(t_2) & q(1) & J \\\midrule
			0.115 & 0 & 0 & 0.458 & 0.452 & 0.543 & 0.739 & 0.0217 \\
			0.115 & 0 & 1.35 & 0.437 & 0.434 & 0.538 & 0.756 & 0.0199 \\
			0.115 & Y & 0 & 0.439 & 0.422 & 0.487 & 0.654 & 0.0147 \\
			0.115 & Y & 1.35 & 0.419 & 0.405 & 0.483 & 0.671 & 0.0133 \\
			0.15 & 0 & 0 & 0.458 & 0.452 & 0.530 & 0.702 & 0.0203 \\
			0.15 & 0 & 1.35 & 0.445 & 0.446 & 0.545 & 0.747 & 0.0214 \\
			0.15 & Y & 0 & 0.439 & 0.423 & 0.478 & 0.622 & 0.0140 \\
			0.15 & Y & 1.35 & 0.426 & 0.417 & 0.493 & 0.667 & 0.0146 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Four-point quadrature at $b=0.42$ for $v\ge0.79$ and $y=x^2$.}
	\label{el:b42}
\end{table}

At each node substitute
\[
0.96-2(0.96+0.04h)z+(1.865+0.91Bh-0.024U)z^2-0.0255(1-t)^2 .
\]
Since $J$ is convex separately in $h$ and $U$, for the two rows with the same
$B,U$ use the chord in $h$ of the last column, denoted by $j(h)$. It suffices at
$U=0,Y$ to compare
\[
L(0.115)>6.46 j(h),\qquad L(0.15)-0.002>6.46 j(h)
\]
for the respective groups. All four differences are quadratics $a+bh+ch^2$ and
substitution gives $c>0,\ a-b^2/(4c)>0$. This contradicts the first inequality
of~\eqref{d11e31.5}, proving~\eqref{d11e31.1}.

\section{\texorpdfstring{$n=11$}{n=11}. The remaining real variances}\label{sec:elevenlast}
\noindent\textit{Conclusion of the proof of Lemma~\ref{intro:ranges} for $n=11$.}
We split the integral at $b=0.45$. The second segment ends at a
critical point $1/\alpha_i$, and its contribution depends on both
$\Rea\alpha_i$ and $|\alpha_i|^2$. Choosing the largest real part
alone gives too little control over the modulus. We use the first
two moments of $\Rea\alpha_j$ to select an index for which a single
affine inequality relates the two quantities.

\subsection{Selecting an endpoint by two real moments}\label{d11s32}
In the normalization \eqref{el:scale}, write
$X_j=\Rea\alpha_j-1$, $y_j=|\alpha_j|^2$ and $w=W_1/10$.
By \eqref{eleven:deviations} and \eqref{d11e31.1},
$v_x\le9B^2<0.1191$. Since $-9B\le X_j\le B$, we have
\begin{equation}\label{el:totals}
	\begin{gathered}
		-1.035<X_j<0.115,\qquad v_x<0.1191,\\
		\sum_{j=1}^{10}X_j=0,\qquad
		\sum_{j=1}^{10}X_j^2=10v_x,\qquad
		\sum_{j=1}^{10}y_j=10(1+v).
	\end{gathered}
\end{equation}
The marked index $*$ is particularly useful here. In the original
scale $R_*\ge1$, so $y_*=1/(wR_*)^2\le1/w^2$. By \eqref{el:prior},
$y_j<4/w^2$ for every $j$.

\subsubsection{An average excluding the marked point}\label{d11s32.1}
Take $1<r\le1.16,\ 3.65\le Y\le4.20,\ 0<\beta\le0.103$ and require
\begin{equation}\label{el:sel}
	Y\ge4/w^2,\quad A=r+\beta r^2\ge10/9,\quad
	x_H=A-\beta Y\ge0.72 .
\end{equation}
Write $a=r-1,\ e=x_H-1,\ X(y)=A-\beta y$. Let $\lambda\ge0$ and $f(X)=X+\lambda
X^2$, and assume
\begin{equation}\label{el:sel-f}
	2\lambda e\ge-1,\qquad
	f(-1.035)\le f(e),\qquad f(X_*)\le f_* .
\end{equation}
Since $X_*\le\sqrt{y_*}-1\le1/w-1$ and $f$ is convex,
we may take $f_*=\max\{f(-1.035),f(1/w-1)\}$.
If
\begin{equation}\label{d11e32.1}
	f(a)-\beta[1+\lambda(a+e)]
	\left(\frac{10(1+v)-1/w^2}{9}-r^2\right)
	<\frac{10\lambda v_x-f_*}{9},
\end{equation}
then $1+X_i\ge X(y_i)$ for some $i\ne *$. Such an index
necessarily satisfies $r^2\le y_i\le Y$. Indeed, if $y_i<r^2$,
then $1+X_i\le\sqrt{y_i}<r<X(y_i)$, and the upper bound follows
from \eqref{el:sel}.
Suppose instead that $1+X_j<X(y_j)$ for every $j\ne *$.
For $y_j<r^2$ we have $X_j<a$, and for $y_j\ge r^2$ we have
$X_j<a-\beta(y_j-r^2)$. Thus $X_j$ lies between $-1.035$ and
$a-\beta(y_j-r^2)_+$. The upper endpoint belongs to $[e,a]$,
where $f$ is increasing by \eqref{el:sel-f}. Convexity and
$f(-1.035)\le f(e)$ now give
\begin{equation}\label{el:chord}
	f(X_j)\le f(a-\beta(y_j-r^2)_+)
	\le f(a)-\beta[1+\lambda(a+e)](y_j-r^2),
\end{equation}
where the second inequality uses the chord of $f$ on $[e,a]$
when $y_j\ge r^2$ and the nonnegativity of the chord slope
$1+\lambda(a+e)$ when $y_j<r^2$. By \eqref{el:totals},
\[
\sum_{\substack{1\le j\le 10\\j\ne *}} f(X_j)=10\lambda v_x-f(X_*)\ge10\lambda v_x-f_*,
\qquad
\sum_{\substack{1\le j\le 10\\j\ne *}} y_j\ge10(1+v)-1/w^2.
\]
Averaging \eqref{el:chord} over the nine unmarked indices therefore
reverses the strict inequality in \eqref{d11e32.1}.

\subsubsection{Reduction to two endpoints}\label{d11s32.2}
Take $b=0.45,\ 0.65\le V\le0.97,\ V\ge v,\ 0.955\le F\le11\Rea p(b)$. For
$r^2\le y\le Y$ put
\begin{equation}\label{el:H}
	\begin{split}
		x&=X(y),\quad G=1-0.90x+0.2025y,\quad k=G'=0.2025+0.90\beta,\\
		Q(t)&=0.10+0.2025(1+V)+2(1-b(1+V))(b-x/y)t+
		(1+V)Gt^2/y,\\
		q(t)&=Q(t)-G(1-t)^2/10,\qquad
		H(y)=17.68G J(q)-F\sqrt y+1 .
	\end{split}
\end{equation}
We use $J(q)$ from \eqref{d11e30.2}. We claim that
\eqref{d11e32.1} implies
\begin{equation}\label{d11e32.2}
	\max(H(r^2),H(Y))\ge0 .
\end{equation}
Choose $i$ as in \sect{d11s32.1}. By the triangle inequality,
$F\le11\Rea p(b)$ and the secant bound in \eqref{el:scale} give
\begin{equation}\label{el:splitineq}
	F\sqrt{y_i}-1\le11\sqrt{y_i}\,|p(1/\alpha_i)-p(b)|.
\end{equation}
In the rest of the proof of \eqref{d11e32.2}, we use the
secant bound only through \eqref{el:splitineq}.

Write $y=y_i$ and $G_i=|1-b\alpha_i|^2=1-0.90(1+X_i)+0.2025y$.
On $z=b+t(1/\alpha_i-b)$ we have
$|1-\alpha_i z|=(1-t)\sqrt{G_i}$ and
$\sqrt y\,|\dd z|=\sqrt{G_i}\,\dd t$. Apply the quadratic mean
inequality to the other nine factors of $p'(z)$ in
\eqref{el:splitineq}. Since $11(10/9)^{9/2}<17.68$, we obtain
\begin{equation}\label{el:seg45}
	F\sqrt y-1\le17.68 G_i\int_0^1(1-t)
	(Q(t)-G_i(1-t)^2/10)^{9/2}\,dt .
\end{equation}
To obtain $Q(t)$ in \eqref{el:seg45}, first increase $v$ to $V$
in $1-2\Rea z+(1+v)|z|^2$. Then decrease $1+X_i$ to $x=X(y)$.
The coefficient of $1+X_i$ in the resulting quadratic is
$-2t[1-b(1+V)(1-t)]/y\le0$, so neither change decreases the
upper bound.
We next show that replacing $G_i$ by $G$ in \eqref{el:seg45}
can only increase the right-hand side. We have $0\le G_i\le G$.
Replace $G_i$ by $g\in[0,G]$ and differentiate with respect to $g$.
After division by $17.68$, the derivative is
\begin{equation}\label{el:derivG}
	\int_0^1(1-t)(Q(t)-g(1-t)^2/10)^{7/2}
	(Q(t)-0.55g(1-t)^2)\,dt .
\end{equation}
For $x=X(y)$ we have $0<x\le r\le\sqrt y$. Choose $\alpha$ with
$\Rea\alpha=x$ and $|\alpha|^2=y$, and write $z=b+t(1/\alpha-b)$.
Completing the square gives
$Q(t)=1-2\Rea z+(1+V)|z|^2\ge V/(1+V)>0.39$.
If $y\le2.3$, then \eqref{el:sel} gives
\[
0.55G=0.55(1-0.90A+ky)\le0.55\cdot0.2952\cdot2.3
<0.374<Q(t).
\]
If $y\ge2.3$ and $x/y>b$, then $G<1-0.2025y$ and again
$0.55G<Q(t)$. In both cases the integrand in \eqref{el:derivG}
is nonnegative.

It remains to consider $y\ge2.3$ and $x/y\le b$. Now $Q$ is
increasing on $[0,1]$, as are $Q(t)-g(1-t)^2/10$ and
$Q(t)-0.55g(1-t)^2$. We have $Q(t)-g(1-t)^2/10>0$, and the mean of
$Q(t)-0.55g(1-t)^2$ is at least
\[
Q(0)-0.55G/2
\ge 0.10+0.2025\cdot1.65
-0.275(1-0.90\cdot0.72+0.2025\cdot4.20)>0
\]
with respect to $2(1-t)\dd t$. The mean of the product of two
increasing functions is at least the product of their means,
as follows by integrating the product of their differences at
two independent points. Taking the two functions to be
$(Q(t)-g(1-t)^2/10)^{7/2}$ and $Q(t)-0.55g(1-t)^2$ proves
that \eqref{el:derivG} is nonnegative.
To apply \eqref{d11e30.2} with $g=G$, we check that $q$ is
positive on the entire real axis. For $z=b+t(1/\alpha-b)$,
\[
q(t)=1-2\Rea z+(1+V)|z|^2-|1-\alpha z|^2/10
\ge 0.9-2|1-\alpha/10||z|+(1+V-y/10)|z|^2>0
\]
for every real $t$, since $|1-\alpha/10|^2=1-0.2x+0.01y<0.90$
and $1+V-y/10\ge1.23$. Thus \eqref{el:seg45} with $G_i$ replaced
by $G$ and the quadrature bound \eqref{d11e30.2} give
\begin{equation}\label{el:Hi}
	H(y_i)\ge0 .
\end{equation}

\subsubsection{The interior of the interval}\label{d11s32.3}
To deduce \eqref{d11e32.2} from \eqref{el:Hi}, we show that
the graph of $H$ lies below the chord joining its endpoints.
At each quadrature node, the terms of $Q(t)$ that depend on $y$
sum to $-L(t)/y$, where
\[
L(t)=2(1-b(1+V))At+(1+V)(0.90A-1)t^2\ge0.
\]
In particular, $Q(t)$ is largest at $y=Y$. Since $G=c+ky$
with $c=1-0.90A\le0$, differentiation of \eqref{el:H} yields
\begin{equation}\label{el:diffq}
	2k q_y+G q_{yy}=-2cL(t)/y^3-0.2k^2(1-t)^2
	\ge-0.2k^2(1-t)^2 .
\end{equation}
Since $G\ge(1-0.45r)^2>0.228$, at the three nodes $t=0,t_1,t_2$ respectively we have
\begin{equation}\label{el:nodeceil}
	q(0)<0.479,\qquad q(t_1)<0.532,\qquad q(t_2)<0.773 .
\end{equation}
For \eqref{el:nodeceil}, increase $V$ to $0.97$ and evaluate
$Q$ at $y=Y$, $x=x_H$. Use
\[
b-x_H/Y\le 0.45-0.72/4.2,\quad
G(Y)/Y\le 0.2025+0.352/3.65,\quad
t_1<0.227,\quad t_2<0.631 .
\]
By \eqref{el:diffq}, the second derivative of each summand satisfies
\[
(Gq^{9/2})_{yy}
=\tfrac92 q^{7/2}(2kq_y+Gq_{yy})
+\tfrac{63}4Gq^{5/2}q_y^2
\ge-0.90k^2(1-t)^2q^{7/2}.
\]
Using $k\le0.2952$ and \eqref{el:nodeceil} in \eqref{el:H} gives
\begin{equation}\label{el:Hsecond}
	H''(y)\ge \frac F{4y^{3/2}}-0.044 .
\end{equation}
Using the four weights in \eqref{d11e30.2}, it suffices to check
\[
17.68\cdot0.90\cdot0.2952^2
\left(\frac{0.479^{7/2}}{15}
+0.272\cdot0.599\cdot0.532^{7/2}
+0.154\cdot0.137\cdot0.773^{7/2}\right)<0.044 .
\]
The lower bound for the contribution at $t=1$ is zero because
of the factor $(1-t)^2$.
Although \eqref{el:Hsecond} does not imply convexity on the whole
interval, it controls the slope of every secant through the left
endpoint. For $r^2<y\le Y$, integration by parts gives
\begin{equation}\label{el:secantslope}
	\begin{split}
		(y-r^2)H'(y)-H(y)+H(r^2)
		&=\int_{r^2}^y (s-r^2)H''(s)\,ds\\
		&\ge\frac{(y-r^2)^2}{2}
		\left(\frac F{\sqrt y(\sqrt y+r)^2}-0.044\right)>0,
	\end{split}
\end{equation}
where the strict inequality follows from
$F/[\sqrt y(\sqrt y+r)^2]\ge0.955/(2.05\cdot3.21^2)>0.044$.
Dividing \eqref{el:secantslope} by $(y-r^2)^2$ shows that
$(H(y)-H(r^2))/(y-r^2)$ is increasing. Comparing its values at
$y$ and $Y$ gives
\[
H(y)\le\frac{Y-y}{Y-r^2}H(r^2)+\frac{y-r^2}{Y-r^2}H(Y).
\]
Taking $y=y_i$ and using \eqref{el:Hi} proves \eqref{d11e32.2}.

\subsection{The fourth moment on the first segment}\label{d11s33}
We next bound $11\Rea p(0.45)$ from below. Retaining the
fourth-order term in \eqref{d11e10.2} will allow us to use
the same division point throughout the range of $v_x$.
Under \eqref{el:scale}, with at least two distinct critical
points, we claim that
\begin{equation}\label{d11e33.1}
	v_x<0.1191,\qquad v<0.849+v_x,\qquad
	|\alpha_i|^2<4/w^2\le Y_0:=4.1325-0.45v+2.58v_x .
\end{equation}
For $b=0.45$ we have
\begin{equation}\label{d11e33.2}
	11\Rea p(b)>a+0.0837v+d v^2-(0.290+0.169v)v_x+0.714v_x^2 ,
\end{equation}
We take $a=0.9678$ and $d=0.0069$ throughout the range in
\eqref{d11e33.1}. When $v_x\le0.025$, we can improve the
coefficients to $a=0.9696$ and $d=0.00785$.

\subsubsection{Two moments}\label{d11s33.1}
The bound on $v_x$ is part of \eqref{el:totals}. If
$v\ge0.849+v_x$, the second lower bound for $w$ in
\eqref{d11e29.1} gives
\[
(1+v)w^2>(1.849+v_x)(0.9893+0.0537\cdot0.849-0.2623v_x)^2>1.979,
\]
contrary to \eqref{el:prior}. The polynomial in $v_x$ is
concave on $[0,0.12]$ and exceeds $1.979$ at both endpoints.
In particular, $0.5<v<0.97$. By \eqref{el:prior} and
\eqref{d11e29.1}, it remains to show that
\[
\frac4{(0.9893+0.0537v-0.316v_x)^2}\le4.1325-0.45v+2.58v_x .
\]
The left side minus the right side is convex on
$[0.5,0.97]\times[0,0.12]$ and is less than $-0.007$ at all
four vertices. This proves \eqref{d11e33.1}.

\subsubsection{The quartic term and the tail}\label{d11s33.2}
Write $\delta_j=\alpha_j-1=X_j+iY_j$ and let $\mathbb E$
denote the average over the ten indices. Since
$\sum_{j=1}^{10}\delta_j=0$, Newton's identities give
$8e_4=(\sum_{j=1}^{10}\delta_j^2)^2-2\sum_{j=1}^{10}\delta_j^4$.
Taking real parts yields
\[
8\Rea e_4
=100(v-2v_x)^2-400(\mathbb EXY)^2-20\mathbb E\Rea\delta^4 .
\]
By~\eqref{d11e33.1}, $Y_j^2\le Y_0-(1+X_j)^2$. Using $-2X-7X^2\le1/7$ and
$X_j^2\le1.035^2$ gives
\[
\Rea\delta^4=X^4+Y^2(Y^2-6X^2)
\le1.072 X^2+(Y_0-0.857)Y^2 .
\]
Averaging and using $(\mathbb EXY)^2\le v_x(v-v_x)$, we obtain
\begin{equation}\label{d11e33.3}
	\Rea e_4\ge12.5v^2-100v_x(v-v_x)
	-2.5[1.072v_x+(Y_0-0.857)(v-v_x)].
\end{equation}
In \eqref{d11e10.2} with $b=0.35$, the coefficient of $\Rea e_4$
is $T_4/210$. By \eqref{el:T},
\[
0.331<0.574-330\cdot0.35^4\cdot0.65^7
< T_3-330\cdot0.35^4\cdot0.65^7=T_4<0.333.
\]
Since $|e_4|\le10v^2$ and $v<0.97$, replacing $T_4/210$ by
$0.00158$ changes the sum by less than $0.00006$. For the terms
with $j\ge5$, Cauchy's inequality and \eqref{d11e26.1} bound
the absolute value of the sum by
\[
32\sqrt{0.48}\,v^{5/2}
\left(\sum_{j=5}^{10}
\left(\frac{T_j}{\binom{10}j}\right)^2 v^{j-5}\right)^{1/2}
< 0.01455v^{5/2},
\]
where the numerical bound uses $v<0.97$ and the six upper
bounds for $T_5,\ldots,T_{10}$ in \eqref{el:T}.
In the proof of \eqref{el:cubic}, use
$\mathbb E((B-X)|\alpha|^2)\le BY_0$ from \eqref{d11e33.1}.
The last term on the right of \eqref{el:cubic} then becomes
$3B(Y_0-1-v)$. For $0<B<0.115$, substituting $0.115$ for $B$
in the upper bound for the cubic moment and using
\eqref{el:T} in \eqref{d11e10.2} gives
\begin{equation}\label{el:fourth35}
	11\Rea p(0.35)>
	0.9907+0.0887v-0.282v_x+0.556v_x^2-0.00552(Y_0-1-v)
	+0.00158\Rea e_4-0.01455v^{5/2}.
\end{equation}
If $B=0$, then every $X_j=0$, so $v_x=\mathbb E\Rea\delta^3=0$
and \eqref{el:fourth35} also holds. Insert \eqref{d11e33.3} into
\eqref{el:fourth35}. In the positive term
$0.00395(Y_0-1.929)v_x$, use $Y_0>3.65$. In the remaining
terms, use the expression for $Y_0$ in \eqref{d11e33.1}.
Collecting coefficients gives
\begin{equation}\label{d11e33.4}
	11\Rea p(0.35)>
	0.9734+0.0837v+0.02152v^2-0.01455v^{5/2}
	-(0.290+0.169v)v_x+0.714v_x^2 .
\end{equation}

\subsubsection{From 0.35 to 0.45}\label{d11s33.3}
For $0.35\le s\le0.45$, put $k(s)=s/(1-1.115s)$ and choose
$M\ge\max_{1\le j\le 10} |Y_j|$. Let $D=1.25M+0.575$. Applying
\eqref{el:atan} to the argument of $p'(s)$ as in \sect{d11s31.1}
gives, for the continuous argument that vanishes at zero,
\[
|\arg p'(s)|\le \max\{0.95,1.25Mk(s)-0.80\}+0.575k(s).
\]
Since $0.95+0.575k(0.45)<1.57$, the argument bound and the
quadratic mean inequality give
\begin{equation}\label{el:deriv45}
	\Rea p'(s)\ge -|p'(s)|(Dk(s)-2.37)_+,\qquad
	|p'(s)|\le (0.30+0.1225(1+v))^5,
\end{equation}
By \eqref{d11e29.1} and \eqref{el:prior}, we have $w>0.978$
and $|Y_j|<2/w$, so we may take $M=2.05$. If $v_x\le0.025$,
then $w>1.0082$ and we may take $M=1.985$. Let $V$ be the
corresponding upper bound for $v$ from \eqref{d11e33.1}.
Replace $k$ in \eqref{el:deriv45} by its chord on $[0.35,0.45]$
and integrate the positive part of the resulting affine function.
We obtain
\begin{equation}\label{el:move45}
	\begin{split}
		11\Rea(p(0.35)-p(0.45))
		&\le 1.1 (0.30+0.1225(1+V))^5
		\frac{(Dk(0.45)-2.37)^2}{2D(k(0.45)-k(0.35))}\\
		&<
		\begin{cases}
			0.0056 & (V=0.97,\ M=2.05),\\
			0.0038 & (V=0.874,\ M=1.985).
		\end{cases}
	\end{split}
\end{equation}
Subtract the appropriate bound in \eqref{el:move45} from
\eqref{d11e33.4}. For $v<0.97$ use $v^{5/2}\le v^2$, and
for $v<0.874$ use $v^{5/2}\le0.936v^2$. The two choices give
the asserted coefficients in \eqref{d11e33.2}.

\subsection{Excluding \texorpdfstring{$v_x\le0.025$}{vx at most 0.025}}\label{d11s34}
We prove
\begin{equation}\label{d11e34.1}
	v_x>0.025 .
\end{equation}
Suppose that $v_x\le0.025$. Combining \eqref{d11e29.1},
\eqref{d11e33.1} and \eqref{d11e33.2}, we find
\begin{equation}\label{el:low}
    0.5<v<0.874,\quad w>0.9814+0.0537v,
    \quad 11\Rea p(0.45)>0.96279+0.07947v+0.00785v^2.
\end{equation}
For the second line of \eqref{el:low}, take $a=0.9696$,
$d=0.00785$ and increase $v_x$ to $0.025$ in \eqref{d11e33.2}.
The right-hand side decreases with $v_x$ on $[0,0.025]$.

\subsubsection{Choosing the index}\label{d11s34.1}
We apply \eqref{d11e32.1} with $\lambda=0$.
Table~\ref{el:lowpars} covers $0.5<v<0.874$ by five intervals
$[v_0,V]$. In each row, $Y\ge4/w^2$ and $F\le11\Rea p(0.45)$
follow by evaluating the lower bounds in \eqref{el:low} at $v_0$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			\text{row} & v_0 & V & Y & F & r & x_H \\\midrule
			1 & 0.50 & 0.65 & 3.94 & 1.004 & 1.046 & 0.760 \\
			2 & 0.61 & 0.71 & 3.90 & 1.014 & 1.055 & 0.785 \\
			3 & 0.71 & 0.77 & 3.85 & 1.023 & 1.065 & 0.795 \\
			4 & 0.77 & 0.825 & 3.83 & 1.028 & 1.072 & 0.805 \\
			5 & 0.825 & 0.874 & 3.81 & 1.0335 & 1.077 & 0.817 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for \eqref{el:lowselect} when $v_x\le0.025$.}
	\label{el:lowpars}
\end{table}

For each row of Table~\ref{el:lowpars}, set
$\beta=(r-x_H)/(Y-r^2)$. Direct substitution gives
$0.096<\beta<0.101$ and $r+\beta r^2\ge10/9$.
Since $X_*\le1/w-1\le\sqrt Y/2-1$, we may take
$f_*=\sqrt Y/2-1$. As $v\ge v_0$ and $1/w^2\le Y/4$,
a sufficient condition for \eqref{d11e32.1} is
\begin{equation}\label{el:lowselect}
	r-1-\beta\left(\frac{10(1+v_0)-Y/4}{9}-r^2\right)
	<(1-\sqrt Y/2)/9.
\end{equation}
For instance, row~5 gives $\beta=0.26/(3.81-1.077^2)$.
The left side of \eqref{el:lowselect} is below $0.0024$ and
the right side exceeds $0.0026$. In all five rows the right
side minus the left side exceeds $0.00043$. Thus
\eqref{d11e32.2} holds in each interval.

\subsubsection{Endpoints}\label{d11s34.2}
At $y=r^2$ and $y=Y$, the line $x=X(y)$ gives $x=r$ and
$x=x_H$, respectively. With $G=1-0.90x+0.2025y$, the quadratic
in \eqref{el:H} takes the form
\begin{equation}\label{d11e34.2}
	q(t)=0.10+0.2025(1+V)-G/10
	+[(1.10-0.90V)(0.45-x/y)+G/5]t+G[(1+V)/y-0.1]t^2 .
\end{equation}

Table~\ref{el:lownodes} gives upper bounds for the four values
of $q$ in \eqref{d11e34.2} and for $J(q)$ in \eqref{d11e30.2}.
In all endpoint tables, \emph{left} denotes $(x,y)=(r,r^2)$ and
\emph{right} denotes $(x,y)=(x_H,Y)$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			\text{row} & \text{end} & q(0) & q(t_1) & q(t_2) & q(1) & J \\\midrule
			1 & \text{left} & 0.407 & 0.381 & 0.435 & 0.597 & 0.0094 \\
			1 & \text{right} & 0.323 & 0.422 & 0.689 & 1.034 & 0.045 \\
			2 & \text{left} & 0.419 & 0.401 & 0.467 & 0.642 & 0.0121 \\
			2 & \text{right} & 0.339 & 0.433 & 0.694 & 1.037 & 0.047 \\
			3 & \text{left} & 0.432 & 0.420 & 0.499 & 0.684 & 0.0155 \\
			3 & \text{right} & 0.353 & 0.443 & 0.702 & 1.047 & 0.0495 \\
			4 & \text{left} & 0.443 & 0.437 & 0.527 & 0.724 & 0.0191 \\
			4 & \text{right} & 0.365 & 0.453 & 0.710 & 1.057 & 0.0523 \\
			5 & \text{left} & 0.454 & 0.453 & 0.553 & 0.760 & 0.0229 \\
			5 & \text{right} & 0.376 & 0.461 & 0.716 & 1.064 & 0.0546 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Endpoint bounds for $q$ and $J(q)$ when $v_x\le0.025$.}
	\label{el:lownodes}
\end{table}

For example, at the right endpoint of row~5 we have
$G=1.036225$. By \eqref{d11e34.2},
$q(t)<0.37587+0.2812t+0.4062t^2$ for $0\le t\le1$.
Substitution at $0,(3-\sqrt2)/7,(3+\sqrt2)/7,1$ gives the four
entries in Table~\ref{el:lownodes}.

All comparisons in the endpoint tables can be checked with rational
arithmetic. Enclose each square root between consecutive multiples
of $10^{-8}$ by squaring. For a node in an interval, evaluate
the convex quadratic \eqref{d11e34.2} at both ends and take the
larger value. In \eqref{d11e30.2}, use the tabulated upper bounds
for $q$, writing $q^{9/2}=q^4\sqrt q$, and round each positive
weight upwards. The same procedure applies to $\sqrt Y$ in the
selection inequalities.

Using the last column of Table~\ref{el:lownodes} in \eqref{el:H}
gives $-H(r^2)>0.0036$ and $-H(Y)>0.0170$ in every row.
This contradicts \eqref{d11e32.2} and proves \eqref{d11e34.1}.

\subsection{Excluding \texorpdfstring{$v_x\ge0.055$}{vx at least 0.055}}\label{d11s35}
We next prove
\begin{equation}\label{d11e35.1}
	v_x<0.055.
\end{equation}
Suppose that $0.055\le v_x<0.1191$. We cover the range by
two closed intervals,
\[
\mathrm{B}:\quad 0.055\le v_x\le0.0875,\qquad
\mathrm{C}:\quad 0.0875\le v_x\le0.12.
\]

\subsubsection{Choosing the index}\label{d11s35.1}
By \eqref{d11e33.1}, $v<0.937$ in group~B and $v<0.969$
in group~C. Substituting the upper endpoint of each interval
for $v_x$ in \eqref{d11e29.1} and \eqref{d11e33.2} gives
\begin{equation}\label{el:high}
	\begin{array}{c|cc}
		&w\text{ lower bound}&11\Rea p(0.45)\text{ lower bound}\\ \hline
		\mathrm B&0.96165+0.0537v&0.94789+0.06891v+0.0069v^2\\
		\mathrm C&0.95138+0.0537v&0.94328+0.06342v+0.0069v^2
	\end{array}
\end{equation}
In Table~\ref{el:highpars} each row covers $v_0\le v\le V$,
with $v_x\ge v_{x,0}$. In row~B5, \eqref{d11e33.1} gives
$v_x>v-0.849\ge0.066$. Evaluating \eqref{el:high} at $v=v_0$
gives $4/w^2\le Y$ and $11\Rea p(0.45)\ge F$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			\text{row} & v_0 & V & v_{x,0} & Y & F & r & x_H \\\midrule
			B1 & 0.50 & 0.68 & 0.055 & 4.10 & 0.984 & 1.070 & 0.790 \\
			B2 & 0.68 & 0.795 & 0.055 & 4.03 & 0.997 & 1.086 & 0.817 \\
			B3 & 0.795 & 0.88 & 0.055 & 3.97 & 1.0065 & 1.098 & 0.842 \\
			B4 & 0.88 & 0.915 & 0.055 & 3.94 & 1.013 & 1.104 & 0.860 \\
			B5 & 0.915 & 0.937 & 0.066 & 3.92 & 1.016 & 1.112 & 0.865 \\
			C1 & 0.50 & 0.72 & 0.0875 & 4.20 & 0.976 & 1.090 & 0.810 \\
			C2 & 0.72 & 0.85 & 0.0875 & 4.10 & 0.992 & 1.105 & 0.840 \\
			C3 & 0.85 & 0.93 & 0.0875 & 4.04 & 1.002 & 1.120 & 0.878 \\
			C4 & 0.93 & 0.969 & 0.0875 & 4.00 & 1.008 & 1.130 & 0.890 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for \eqref{el:highselect} when $v_x\ge0.055$.}
	\label{el:highpars}
\end{table}

In \eqref{el:sel} and \eqref{el:sel-f} take
\[
\lambda=0.8,\quad f(X)=X+0.8X^2,\quad f_*=f(\sqrt Y/2-1),\qquad
\beta=\frac{r-x_H}{Y-r^2}.
\]
Here $x_H\ge0.79$, so $f(-1.035)<f(-0.21)\le f(x_H-1)$.
Also $f(X_*)\le f_*$ by convexity on $[-1.035,\sqrt Y/2-1]$.
Each row of Table~\ref{el:highpars} satisfies \eqref{el:sel}
with $0.086<\beta<0.097$. For \eqref{d11e32.1} it suffices to check
\begin{equation}\label{el:highselect}
	f(r-1)-\beta[1+0.8(r+x_H-2)]
	\left(\frac{10(1+v_0)-Y/4}9-r^2\right)
	<(8v_{x,0}-f_*)/9 .
\end{equation}
In row~C4, for instance, the left side of \eqref{el:highselect}
is below $0.076$ and the right side exceeds $0.077$.
Over all nine rows of Table~\ref{el:highpars} the difference
between the right and left sides exceeds $0.00199$.
Consequently \eqref{d11e32.2} holds in both groups.

\subsubsection{The two endpoints}\label{d11s35.2}
For each row of Table~\ref{el:highpars}, evaluate \eqref{d11e34.2}
at $(x,y)=(r,r^2)$ and $(x_H,Y)$. Table~\ref{el:highnodes}
gives upper bounds at the four nodes and for the weighted sum
in \eqref{d11e30.2}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			\text{row} & \text{end} & q(0) & q(t_1) & q(t_2) & q(1) & J \\\midrule
			B1 & \text{left} & 0.414 & 0.392 & 0.446 & 0.600 & 0.0104 \\
			B1 & \text{right} & 0.329 & 0.427 & 0.688 & 1.025 & 0.0446 \\
			B2 & \text{left} & 0.438 & 0.429 & 0.506 & 0.681 & 0.0165 \\
			B2 & \text{right} & 0.356 & 0.447 & 0.702 & 1.041 & 0.0494 \\
			B3 & \text{left} & 0.456 & 0.455 & 0.548 & 0.739 & 0.0229 \\
			B3 & \text{right} & 0.377 & 0.461 & 0.711 & 1.050 & 0.0530 \\
			B4 & \text{left} & 0.464 & 0.466 & 0.565 & 0.761 & 0.0253 \\
			B4 & \text{right} & 0.386 & 0.468 & 0.713 & 1.050 & 0.0541 \\
			B5 & \text{left} & 0.468 & 0.473 & 0.573 & 0.769 & 0.0270 \\
			B5 & \text{right} & 0.391 & 0.472 & 0.716 & 1.054 & 0.0552 \\
			C1 & \text{left} & 0.423 & 0.406 & 0.463 & 0.614 & 0.0122 \\
			C1 & \text{right} & 0.337 & 0.433 & 0.690 & 1.025 & 0.0454 \\
			C2 & \text{left} & 0.450 & 0.446 & 0.529 & 0.706 & 0.0197 \\
			C2 & \text{right} & 0.368 & 0.455 & 0.706 & 1.042 & 0.0510 \\
			C3 & \text{left} & 0.467 & 0.471 & 0.566 & 0.754 & 0.0258 \\
			C3 & \text{right} & 0.389 & 0.470 & 0.712 & 1.044 & 0.0538 \\
			C4 & \text{left} & 0.475 & 0.483 & 0.583 & 0.774 & 0.0291 \\
			C4 & \text{right} & 0.398 & 0.477 & 0.719 & 1.053 & 0.0563 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Endpoint bounds for $q$ and $J(q)$ when $v_x\ge0.055$.}
	\label{el:highnodes}
\end{table}

For example, at the left endpoint of row~B3 we have
$G=(1-0.45\cdot1.098)^2$. The last column of
Table~\ref{el:highnodes} gives
$17.68GJ(q)<0.104<1.0065\cdot1.098-1$.
Substituting the tabulated bounds for $J(q)$ in \eqref{el:H}
gives $-H(r^2)>0.0015$ and $-H(Y)>0.0116$ in all nine rows.
The contradiction to \eqref{d11e32.2} proves \eqref{d11e35.1}.
With \eqref{d11e34.1} this proves the final row of
\eqref{intro:windows}.\hfill$\square$

\subsection{Proof of Lemma~\ref{intro:comparison} for \texorpdfstring{$n=11$}{n=11}}\label{d11s36}
Work in the normalization \eqref{el:scale} and take $b=9/20$.
Suppose that \eqref{intro:gap} fails for every index $i$.
The two integrals in \eqref{intro:gap} become $p(b)$ and
$p(1/\alpha_i)-p(b)$ in the new scale. Multiplying by
$11|\alpha_i|$ and using $\Rea p(b)\le |p(b)|$ gives
\[
11|\alpha_i|\Rea p(b)-1
\le 11|\alpha_i|\,|p(1/\alpha_i)-p(b)|
\qquad (1\le i\le10).
\]
In particular, \eqref{el:splitineq} holds for any
$F\le11\Rea p(b)$. Thus, once we verify \eqref{d11e32.1},
the argument in Sections~\ref{d11s32.2} and~\ref{d11s32.3} gives
\eqref{d11e32.2}.

By \eqref{d11e34.1} and \eqref{d11e35.1}, it suffices to
consider the closed interval
\begin{equation}\label{d11e36.1}
	0.025\le v_x\le0.055 .
\end{equation}
Substituting $v_x=0.055$ in the bounds
\eqref{d11e29.1}, \eqref{d11e33.1} and \eqref{d11e33.2}
gives, throughout \eqref{d11e36.1},
\begin{equation}\label{el:mid}
    v<0.904,\qquad w>0.97192+0.0537v,
    \qquad 11\Rea p(0.45)>0.9540+0.0744v+0.0069v^2.
\end{equation}

\subsubsection{Choice of the critical point}\label{d11s36.1}
The six intervals $[v_0,V]$ in Table~\ref{el:midpars} cover
$0.5<v<0.904$. Both lower bounds in \eqref{el:mid} increase
with $v$, so evaluating them at $v_0$ gives $4/w^2\le Y$ and
$11\Rea p(b)\ge F$. In rows~A1--A5 we take $v_{x,0}=0.025$.
In row~A6, \eqref{d11e33.1} gives $v_x>v-0.849\ge0.040$.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{cccccccc}\toprule
			\text{row} & v_0 & V & v_{x,0} & Y & F & r & x_H \\\midrule
			A1 & 0.50 & 0.65 & 0.025 & 4.02 & 0.992 & 1.056 & 0.783 \\
			A2 & 0.65 & 0.75 & 0.025 & 3.95 & 1.005 & 1.068 & 0.795 \\
			A3 & 0.75 & 0.82 & 0.025 & 3.91 & 1.013 & 1.077 & 0.807 \\
			A4 & 0.82 & 0.866 & 0.025 & 3.88 & 1.019 & 1.086 & 0.817 \\
			A5 & 0.866 & 0.889 & 0.025 & 3.86 & 1.023 & 1.090 & 0.830 \\
			A6 & 0.889 & 0.904 & 0.040 & 3.85 & 1.025 & 1.098 & 0.846 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Parameters for the choice of $i$ when $0.025\le v_x\le0.055$.}
	\label{el:midpars}
\end{table}

By \eqref{el:totals} and Cauchy's inequality,
\[
X_j^2=\left(\sum_{\substack{1\le k\le 10\\k\ne j}}X_k\right)^2
\le9(10v_x-X_j^2).
\]
Hence $X_j^2\le9v_x\le0.495$. We may therefore replace
$-1.035$ by $-0.704$ in \eqref{el:sel-f}. Take
\[
\lambda=1,\quad f(X)=X+X^2,\quad f_*=f(\sqrt Y/2-1),\qquad
\beta=\frac{r-x_H}{Y-r^2}.
\]
Since $x_H\ge0.783$, we have
$f(-0.704)<f(-0.217)\le f(x_H-1)$.
Convexity on $[-0.704,\sqrt Y/2-1]$ gives $f(X_*)\le f_*$.
Each row of Table~\ref{el:midpars} satisfies \eqref{el:sel}
with $0.093<\beta<0.100$. Since $v\ge v_0$, $v_x\ge v_{x,0}$
and $1/w^2\le Y/4$, it suffices for \eqref{d11e32.1} to verify
\begin{equation}\label{el:midselect}
	f(r-1)-\beta(r+x_H-1)
	\left(\frac{10(1+v_0)-Y/4}9-r^2\right)<(10v_{x,0}-f_*)/9 .
\end{equation}
For instance, in row~A5 we have $\beta=0.26/(3.86-1.09^2)$.
The left side of \eqref{el:midselect} is below $0.0287$ and
the right side exceeds $0.0296$. In all six rows the right
side minus the left side exceeds $0.00125$. Thus
\eqref{d11e32.2} holds on each interval.

\subsubsection{Endpoint comparisons}\label{d11s36.2}
For each row of Table~\ref{el:midpars}, substitute
$(x,y)=(r,r^2)$ and $(x_H,Y)$ into \eqref{d11e34.2}.
Table~\ref{el:midnodes} gives upper bounds for the four nodal
values and for $J(q)$ in \eqref{d11e30.2}.

\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{ccccccc}\toprule
			\text{row} & \text{end} & q(0) & q(t_1) & q(t_2) & q(1) & J \\\midrule
			A1 & \text{left} & 0.407 & 0.382 & 0.432 & 0.587 & 0.0093 \\
			A1 & \text{right} & 0.324 & 0.422 & 0.685 & 1.022 & 0.0436 \\
			A2 & \text{left} & 0.428 & 0.414 & 0.487 & 0.663 & 0.0142 \\
			A2 & \text{right} & 0.347 & 0.439 & 0.699 & 1.041 & 0.0483 \\
			A3 & \text{left} & 0.443 & 0.436 & 0.523 & 0.713 & 0.0186 \\
			A3 & \text{right} & 0.363 & 0.452 & 0.708 & 1.054 & 0.0518 \\
			A4 & \text{left} & 0.452 & 0.450 & 0.545 & 0.742 & 0.0218 \\
			A4 & \text{right} & 0.374 & 0.459 & 0.714 & 1.060 & 0.0538 \\
			A5 & \text{left} & 0.457 & 0.457 & 0.556 & 0.756 & 0.0236 \\
			A5 & \text{right} & 0.380 & 0.464 & 0.715 & 1.060 & 0.0545 \\
			A6 & \text{left} & 0.461 & 0.463 & 0.561 & 0.759 & 0.0247 \\
			A6 & \text{right} & 0.385 & 0.467 & 0.715 & 1.056 & 0.0547 \\
			\bottomrule\end{array}
	\end{estimates}
	\caption{Endpoint bounds for $q$ and $J(q)$ when $0.025\le v_x\le0.055$.}
	\label{el:midnodes}
\end{table}

Using the last column of Table~\ref{el:midnodes} in
\eqref{el:H}, we obtain
\[
H(r^2)<-0.0022,\qquad H(Y)<-0.0080
\]
in all six rows. This contradicts \eqref{d11e32.2}.
Hence \eqref{intro:gap} holds for some $i$ when $n=11$,
which completes the proof of Lemma~\ref{intro:comparison}.\hfill$\square$

\section{Strip coordinates and the Schwarzian derivative}\label{common:cut}
For $n\ge18$ we need a lower bound for the mass carried by
critical values outside each circle $|w|=r$. The circular cut gives the lower
bound in Lemma~\ref{intro:cut}. A change of disk coordinates
then converts the mass bound into information about the locations
of the critical points, as required in
Proposition~\ref{intro:concentration}. We also use the strip
and disk coordinates for $12\le n\le17$.

\subsection{The circular cut}
Return to the normalization of \sect{sec:area}. For $0<r<1$
and $s>1/2$, let $J=T_s\cap\{|w|>r\}$. In polar coordinates,
$J$ is given by $r<|w|<2s\cos(\arg w)$. Intersecting with
$\D$ adds the condition $|w|<1$. Both regions are simply
connected. Let $V$ be the component of $p^{-1}(J)$ containing
$f(J\cap\D)$. If a Jordan curve lies in $V$, its image under
$p$ has winding number zero about every point outside $J$.
The argument principle therefore puts the entire interior of
the curve in $V$. In particular, $V$ is simply connected.

We choose strip coordinates so that the lower edge maps to
the circular cut and the point over $1$ lies on the imaginary
axis. Put
\begin{equation}\label{cut:geometry}
	\alpha=\arccos(r/(2s)),\quad a=\sqrt{s^2/r^2-1/4},\quad
	b=2\arctan((s-1/2)/a),\quad h=\alpha-b .
\end{equation}
Since $s>1/2$ and $a\tan(\alpha/2)=s/r-1/2$, we have
$0<b<\alpha<\pi/2$. Write $k=\pi/\alpha$, $l=\pi/(\pi-b)$
and $d=\pi/h$. Define
\begin{equation}\label{cut:maps}
	Z(w)=s\left(\tfrac12+a\tan((\alpha+i w)/2)\right)^{-1},
	\qquad Y(w)=f(Z(w)).
\end{equation}
The map $Z$ sends $0<\Ima w<\alpha$ conformally onto $J$.
Indeed, writing $x=\Rea w$ and $\theta=\alpha-\Ima w$ in
\eqref{cut:maps}, we obtain
\begin{equation}\label{cut:polar}
	\frac{s}{Z(w)}=\frac12+
	a\,\frac{\sin\theta+i\sinh x}{\cosh x+\cos\theta},
	\qquad
	\left|\frac{s}{Z(w)}\right|^2
	=\frac{s^2}{r^2}
	+\frac{a\sin\theta-2a^2\cos\theta}{\cosh x+\cos\theta}.
\end{equation}
The tangent in \eqref{cut:maps} is a fractional linear function
of $\exp(-w+i\alpha)$. It is injective on the strip, and
\eqref{cut:polar} maps the two edges onto the arcs $|Z|=r$
and $\Rea(s/Z)=1/2$ bounding $J$. In particular, $Z(0)=r$
and $Z(ih)=1$ by \eqref{cut:geometry}, as shown in
Figure~\ref{fig:cut}.

We shall use $Y=f\circ Z$ on the strip
\begin{equation}\label{cut:inverseband}
	\alpha-\pi<\Ima w<h .
\end{equation}
Here $b<\theta<\pi$, so $\Rea(s/Z)>1/2$. If the numerator
of the fraction in the second identity of \eqref{cut:polar}
is nonnegative, then $|s/Z|\ge s/r>s$. Otherwise the minimum
occurs at $x=0$, where $s/Z=1/2+a\tan(\theta/2)>s$.
Thus $Z(w)\in T_s\cap\D$ throughout \eqref{cut:inverseband},
and $Y(w)\in V$ when $0<\Ima w<h$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[sm diagram]
  \pgfmathsetmacro{\smA}{acos(0.375)}
  \pgfmathsetmacro{\sma}{sqrt(16/9-0.25)}
  \pgfmathsetmacro{\smb}{2*atan(0.5/\sma)}
  \pgfmathsetmacro{\smh}{2.8*(1-\smb/\smA)}
  \begin{scope}[yshift=-1.4cm]
    \fill[smSea!9] (-2.46,0) rectangle (2.46,2.8);
    \draw[sm curve] (-2.46,2.8)--(2.46,2.8) node[above left] {$\Ima w=\alpha$};
    \draw[sm cut] (-2.46,0)--(2.46,0) node[below left] {$\Ima w=0$};
    \draw[sm guide] (0,-0.13)--(0,3.04);
    \draw[smRust,densely dashed,line width=0.85pt] (-2.46,\smh)--(2.46,\smh);
    \node[sm dot,fill=smRust] at (0,\smh) {};
    \node[above left,smRust] at (0,\smh) {$ih$};
    \node[sm open,draw=smSea] at (0,0) {};
    \node[below left] at (0,0) {$0$};
    \draw[sm cut,->] (-1.78,0)--(-0.96,0);
    \draw[sm curve,->] (-1.78,2.8)--(-0.96,2.8);
    \node[smInk] at (-1.28,1.92) {$0<\Ima w<\alpha$};
  \end{scope}
  \draw[smInk,->,line width=0.72pt] (2.87,0)--(4.65,0) node[midway,above] {$Z$};
  \begin{scope}[shift={(6.65cm,0)},x=1.98cm,y=1.98cm]
    \fill[smSea!9] (1,0) ++({-2*\smA}:1)
      arc[start angle={-2*\smA},end angle={2*\smA},radius=1]
      arc[start angle=\smA,end angle=-\smA,radius=0.75]--cycle;
    \draw[sm guide] (\smA:0.75) arc[start angle=\smA,end angle={360-\smA},radius=0.75];
    \draw[sm guide] (1,0) ++({2*\smA}:1) arc[start angle={2*\smA},end angle={360-2*\smA},radius=1];
    \draw[sm curve] (1,0) ++({-2*\smA}:1) arc[start angle={-2*\smA},end angle={2*\smA},radius=1];
    \draw[sm cut] ({-\smA}:0.75) arc[start angle={-\smA},end angle=\smA,radius=0.75];
    \draw[sm cut,->] (58:0.75) arc[start angle=58,end angle=36,radius=0.75];
    \draw[sm curve,->] (1,0) ++(65:1) arc[start angle=65,end angle=40,radius=1];
    \draw[smRust,densely dashed,line width=0.85pt]
      plot[domain=-5:5,samples=101,variable=\t]
      ({(0.5*(cosh(\t)+cos(\smb))+\sma*sin(\smb))/
          (0.25*(cosh(\t)+cos(\smb))+\sma*sin(\smb)+\sma*\sma*(cosh(\t)-cos(\smb)))},
       {-\sma*sinh(\t)/
          (0.25*(cosh(\t)+cos(\smb))+\sma*sin(\smb)+\sma*\sma*(cosh(\t)-cos(\smb)))});
    \fill[smInk] (0,0) circle[radius=1pt] node[below left] {$0$};
    \node[sm open,draw=smSea] at (0.75,0) {};
    \node[below left,smSea] at (0.75,0) {$r$};
    \node[sm dot,fill=smRust] at (1,0) {};
    \node[below right,smRust] at (1,0) {$1$};
    \node at (1.51,0.12) {$J$};
    \node[smBlue] at (1.92,0.83) {$\partial T_s$};
    \node[smSea] at (-0.17,0.86) {$|Z|=r$};
  \end{scope}
\end{tikzpicture}
\caption{The strip map \eqref{cut:maps} for $s=1$ and $r=3/4$.
The lower edge maps to the circular cut, and the upper edge to the
outer arc. The dashed arc through $1$ is the image of $\Ima w=h$.
In particular, $Z(0)=r$ and $Z(ih)=1$.}
\label{fig:cut}
\end{figure}

\subsection{The Schwarzian on the cut}
For each critical point in $V$, counted with multiplicity, put
\begin{equation}\label{cut:normal}
	a_i(x)=\left.\partial_y G_V(Y(x+iy),\zeta_i)\right|_{y=0+},
	\qquad a_{\Sigma}(x)=\sum_{\zeta_i\in V}a_i(x),\qquad
	a_*(x)=\max_{\zeta_i\in V}a_i(x).
\end{equation}
The star on $a_*$ denotes a pointwise maximum. The maximizing
index may depend on $x$ and need not be the marked index of
$\zeta_*$. We take both the sum and the maximum to be zero
if $V$ contains no critical point.

Map $V$ conformally onto the upper half-plane and denote
the composite with $Y$ by $\Phi$. In disk coordinates the
proper map $p:V\to J$ is a finite Blaschke product. The lift
of the open cut is a proper boundary arc, so we can place
the pole of the half-plane map outside its closure.
Reflection across the arc makes $\Phi$ real analytic on $\R$,
with $\Phi'(x)>0$. For the rest of the strip argument, write
\[
q=-2\mathfrak S\Phi,\qquad
\mathfrak S\Phi=\frac{\Phi^{(3)}}{\Phi'}
-\frac32\left(\frac{\Phi''}{\Phi'}\right)^2 .
\]
We claim that
\begin{equation}\label{potential}
	k^2\le q\le\min\left\{d^2,\ k^2+a_{\Sigma}^2+
	2\sum_{\zeta_i\in V}a_i^2\right\}.
\end{equation}
Fix $x\in\R$. Taylor expansion at $x$ gives
\begin{equation}\label{cut:schwarzian}
	\log\frac{|\Phi'(x+iy)|\sin(ky)}{k\Ima\Phi(x+iy)}
	=\frac{q(x)-k^2}{6}\,y^2+O(y^3)
	\qquad(y\downarrow0).
\end{equation}
The left side is minus the logarithm of the hyperbolic derivative
of $p:V\to J$ at $Y(x+iy)$. Schwarz--Pick makes it nonnegative.
If we replace $k$ by $d$, the quotient inside the logarithm
becomes the hyperbolic derivative of $\Phi$ on $0<\Ima w<h$,
which is at most one. Hence $k^2\le q\le d^2$.

For $a_{\Sigma}(x)>0$ take $w_i=a_i(x)/a_{\Sigma}(x)$ in \eqref{metric}.
Since $G_V(Y(x+iy),\zeta_i)=a_i(x)y+O(y^2)$ and
$\log(\sinh t/t)=t^2/6+O(t^4)$, comparison of the coefficients
of $y^2$ in \eqref{metric} and \eqref{cut:schwarzian} yields
\[
q-k^2\le\sum_{\zeta_i\in V}(2+1/w_i)a_i^2
=a_{\Sigma}^2+2\sum_{\zeta_i\in V}a_i^2 .
\]
If $a_{\Sigma}(x)=0$, then $p:V\to J$ is unbranched and hence conformal,
so $q=k^2$. This proves \eqref{potential}.

We will also need a lower bound involving just one critical point,
\begin{equation}\label{cut:onepole}
	q-k^2\ge3a_*^2 .
\end{equation}
In disk coordinates let $u$ be the negative logarithm of the
hyperbolic derivative of $p:V\to J$, and fix $\zeta_i\in V$.
Put $v=\log\cosh G_V(\cdot,\zeta_i)$. Equations
\eqref{iv:curvature} and \eqref{iv:model-curvature} with $a=1$
give $\Delta_{\mathrm{hyp}}(v-u)=e^{-2u}-e^{-2v}$ off the
critical points. Both functions tend to zero on the boundary.
At $\zeta_i$ the logarithmic singularity of $u$ has multiplicity
at least one, so $v-u$ is bounded above near every critical point.
For $\varepsilon>0$, the function
\[
 v-u-\varepsilon\sum_{\zeta_j\in V}G_V(\cdot,\zeta_j)
\]
tends to $-\infty$ at every critical point. At a positive
interior maximum its hyperbolic Laplacian would be strictly
positive, a contradiction. Letting $\varepsilon\downarrow0$
gives $u\ge v$. Now
$\log\cosh t=t^2/2+O(t^4)$ and \eqref{cut:schwarzian} give
$q-k^2\ge3a_i^2$ for every $i$ with $\zeta_i\in V$.

\section{Centering the critical points in one disk}\label{sec:center}

In this section we work in $\Omega=\Omega_1$. Assume \eqref{bad}
and choose a nonempty set $I$ of indices with $\zeta_i\in\Omega$.
We allow an integer $m_0$ with $|I|\le m_0\le n-1$ so that
the bounds also apply when only some of the critical points
are used. By \eqref{weight}, $t_i=nx_iq_i^2$ belongs to $[0,1]$
and is positive for $i\in I$. Write
\begin{equation}\label{cut:weights}
	\begin{gathered}
		Z=\frac1n\sum_{i\in I}t_i,\qquad a=\frac{nZ}{m_0},\qquad
		\lambda_i=\frac{t_i}{nZ}\quad(i\in I),\\
		d_i=-\log t_i\quad(\zeta_i\in\Omega),\qquad
		\bar d=\av d_i=\sum_{i\in I}\lambda_i d_i\le-\log a .
	\end{gathered}
\end{equation}
All averages in the disk argument use the weights $\lambda_i$.
For the inequality in \eqref{cut:weights}, concavity of the
logarithm gives
\[
\bar d=\sum_{i\in I}\lambda_i\log(1/\lambda_i)-\log(nZ)
\le\log|I|-\log(nZ)\le-\log a .
\]

Choose a conformal map $\varphi:\D\to\Omega$ so that
\begin{equation}\label{cut:centered}
	\varphi(0)=b,\qquad \varphi(1)=0,\qquad
	\beta_i=\varphi^{-1}(\zeta_i),\qquad
	\av\beta=\sum_{i\in I}\lambda_i\beta_i=0 .
\end{equation}
To see that such a map exists, let $z_i$ be the coordinates
of the selected points in any initial disk map. Minimize
\[
\sum_{i\in I}\lambda_i
\log\frac{|1-\bar w z_i|^2}{(1-|w|^2)(1-|z_i|^2)}
\qquad(w\in\D).
\]
The sum tends to infinity as $|w|\to1$. Differentiation with
respect to $\bar w$ at a minimum gives
$\av((z_i-w)/(1-\bar w z_i))=0$. A rotation puts the boundary
point over $0$ at $1$ without changing the zero mean.
The center $b$ depends on $I$.

Write $\varphi(z)=b(1-z)\exp F(z)$ with $F(0)=0$. By conformal
invariance of the Green function and \eqref{dir},
\begin{equation}\label{cut:xcenter}
	x_0=X(b),\qquad
	x_i=x_0\frac{1-|\beta_i|^2}{|1-\beta_i|^2},\qquad
	\|F\|_{\mathcal D}^2\le d_0:=\log\frac{n}{x_0|b|^2}.
\end{equation}
In the Dirichlet space of \sect{sec:area}, the kernel
$K_w(z)=-\log(1-\bar w z)$ satisfies
$\langle F,K_w\rangle_{\mathcal D}=F(w)$ and
$\|K_w\|_{\mathcal D}^2=-\log(1-|w|^2)$.
Set $T_i=-\log(1-|\beta_i|^2)$ and $\bar K=\av K_\beta$.
For every $\zeta_i\in\Omega$, \eqref{bad} and
\eqref{cut:xcenter} give
\begin{equation}\label{dist}
	d_i\ge-\log(n x_i R_i^2)=d_0+T_i-2\Rea F(\beta_i)
	\ge\|F-K_{\beta_i}\|_{\mathcal D}^2.
\end{equation}
The absence of a linear term in $\bar K$ follows from
\eqref{cut:centered}. We use the notation
\begin{equation}\label{cut:moments}
	u=\av|\beta|^2,\qquad G=\|\bar K\|_{\mathcal D}^2
	=\sum_{j=2}^{\infty}|\av\beta^j|^2/j,\qquad
	\delta=\av T-G,\quad d_c=\bar d-\delta .
\end{equation}

\begin{lem}\label{center}
	With the notation of \eqref{cut:weights}--\eqref{cut:moments},
	\begin{equation}\label{cut:centerbounds}
		0\le u\le\delta,\qquad G\le u\delta-u^2/2\le\delta^2/2,\qquad
		d_c\ge\max\{\|F-\bar K\|_{\mathcal D}^2,(\sqrt{d_0}-\sqrt G)^2\}.
	\end{equation}
	For $|z|=r<1$, put $N(z)=\sum_{i\in I}(1-|(\beta_i-z)/(1-\bar\beta_i z)|^2)$. Then
	\begin{equation}\label{mass}
		\frac{N(z)}{m_0}\ge a\exp(d_c-G)\,\frac{1-r^2}{1+ur^2}.
	\end{equation}
\end{lem}
\begin{proof}
	Expanding $-\log(1-|\beta_i|^2)$ and using \eqref{cut:centered}
	gives
	\[
	\delta=u+\sum_{j=2}^{\infty}
	\frac{\av|\beta|^{2j}-|\av\beta^j|^2}{j}\ge u.
	\]
	Averaging the middle expression in \eqref{dist} yields
	\[
	d_c\ge d_0-2\Rea\langle F,\bar K\rangle_{\mathcal D}+G .
	\]
	Replacing $d_0$ by $\|F\|_{\mathcal D}^2$ gives the first lower
	bound for $d_c$ in \eqref{cut:centerbounds}. Applying Cauchy's
	inequality to the inner product and using \eqref{cut:xcenter}
	gives the second.
	
	For \eqref{mass}, use $m_0a\lambda_i=t_i$. The weighted
	arithmetic--geometric mean inequality, applied first to the
	quotient and then to the denominator, gives
	\[
	\frac{N(z)}{m_0 a(1-r^2)}
	=\av\frac{\exp(d_i-T_i)}{|1-\bar\beta_i z|^2}
	\ge \frac{\exp(\bar d-\av T)}{\av |1-\bar\beta_i z|^2}.
	\]
	By \eqref{cut:centered}, the denominator is $1+ur^2$.
	The exponent is $d_c-G$ by \eqref{cut:moments}, proving
	\eqref{mass}.
	
	It remains to bound $G$. If $u=0$, every selected $\beta_i$
	vanishes, so $G=0$. Suppose $u>0$. In the weighted space
	$\ell^2(I,\lambda)$, the vectors $1$ and $\bar\beta/\sqrt u$
	are orthonormal by \eqref{cut:centered}. Projecting $\beta^j$
	onto their span gives
	\begin{equation}\label{cut:projection}
		|\av\beta^j|^2+\frac{|\av\beta^{j+1}|^2}{u}
		\le\av|\beta|^{2j}\qquad(j\ge1).
	\end{equation}
	Multiply \eqref{cut:projection} by
	$b_j=u\int_0^1 x^j/(1+ux)\dd x$ and sum over $j\ge1$.
	Since $b_j+b_{j-1}/u=1/j$ and $\av\beta=0$, the sum on the
	left is $G$. For the right side, separate $u^j$ from the
	nonnegative difference $\av|\beta|^{2j}-u^j$. We have
	\[
	\sum_{j=1}^{\infty}b_j u^j
	=\int_0^1\frac{u^2x}{1-u^2x^2}\dd x
	=-\tfrac12\log(1-u^2),\qquad
	b_j\le\frac{u}{j(1+u)},
	\]
	where the inequality follows from $x/(1+ux)\le1/(1+u)$.
	Using the bound for $b_j$ only on the difference gives
	\[
	G\le-\tfrac12\log(1-u^2)+\frac{u}{1+u}(\delta+G+\log(1-u)).
	\]
	After collecting the terms in $G$, we obtain
	\begin{equation}\label{cut:entropy}
		G\le u\delta-\tfrac12\big((1+u)\log(1+u)
		+(1-u)\log(1-u)\big).
	\end{equation}
	The expression in parentheses vanishes to second order at zero
	and has second derivative $2/(1-u^2)\ge2$. Hence \eqref{cut:entropy} gives
	$G\le u\delta-u^2/2\le\delta^2/2$, as claimed.
\end{proof}

\subsection{From the disk radius to the weight and back}
Suppose $\bar d\le D$ and $d_{c,l}\le d_c\le d_{c,h}$.
By \eqref{cut:centerbounds}, $u\le\delta\le h_0:=D-d_{c,l}$.
Let $u_h$ be any upper bound for $u$ with $u_h\le h_0$.
Taking $u_h=h_0$ is always possible. Since $t h_0-t^2/2$
increases on $[0,h_0]$, \eqref{cut:centerbounds} gives
\begin{equation}\label{cut:upperG}
	G\le G_h:=u_hh_0-u_h^2/2,\qquad
	d_0\le(\sqrt{d_{c,h}}+\sqrt{G_h})^2 .
\end{equation}
The linear term of $K_{\beta_i}-\bar K$ has squared norm
$|\beta_i|^2$. The remaining terms of $K_{\beta_i}$ have
squared norm $T_i-|\beta_i|^2$. Applying the reverse triangle
inequality first to the remaining terms, then to
$F-K_{\beta_i}=(F-\bar K)-(K_{\beta_i}-\bar K)$, gives
by \eqref{dist}, \eqref{cut:centerbounds} and \eqref{cut:upperG}
\begin{equation}\label{radial}
	-\log(n x_i R_i^2)\ge(\sqrt{J(T_i)}-\sqrt{d_{c,h}})_+^2,\quad
	J(T)=s(T)+(\sqrt{T-s(T)}-\sqrt{G_h})_+^2,\quad s(T)=1-e^{-T}.
\end{equation}
Both $s(T)$ and $T-s(T)$ are increasing, so $J$ is increasing.
Inequality \eqref{radial} applies to every $\zeta_i\in\Omega$,
including indices outside $I$.

Conversely, suppose $d_i\le d$ and put $L=\sqrt d+\sqrt{d_{c,h}}$.
By \eqref{dist} and \eqref{cut:centerbounds},
$\|K_{\beta_i}-\bar K\|_{\mathcal D}\le L$, so initially
$T_i\le(L+\sqrt{G_h})^2$. Given any upper bound $T_i\le U$,
put $v=\sqrt{U-s(U)}$ and $b_1=\min(v,\sqrt{G_h})$. Then
\begin{equation}\label{reverse}
	T_i\le L^2+2b_1v-b_1^2 .
\end{equation}
Indeed, \eqref{radial} gives $J(T_i)\le L^2$, and
$T_i-J(T_i)\le\max_{0\le t\le\sqrt{G_h}}(2tv-t^2)=2b_1v-b_1^2$.
Thus \eqref{reverse} can be iterated with the new upper bound
in place of $U$.

\section{Concentration of the critical values}\label{sec:power}

Use the centered map of \eqref{cut:centered}. To estimate how
far $p(\zeta_i)$ can lie from $p(b)$, map the target disk
$T_1$ onto $\D$, sending $p(b)$ to $0$ and $0$ to $1$.
Explicitly, set
\begin{equation}\label{cut:blaschke}
	L(z)=2/p(\varphi(z))-1,\quad c=L(0),\quad v_0=p(b),\quad Q=|v_0|,
	\qquad Y(z)=\frac{L(z)-c}{L(z)+\bar c}.
\end{equation}
Since $p:\Omega\to T_1$ is proper, $Y$ is a finite Blaschke
product. It fixes $0$ and $1$, and its critical points are
precisely the $\beta_i$ with $\zeta_i\in\Omega$. Only the
indices in $I$ will enter the derivative bound.

\subsection{A power bound}
Take $n=m_0+1$ and the indices in $I$ in Lemma~\ref{productder}.
For $r=|z|$ and $0<C\le a\exp(d_c-G)$, we obtain
\begin{equation}\label{cut:product}
	\frac{(1-|z|^2)|Y'(z)|}{1-|Y(z)|^2}
	\le(m_0+1)\prod_{i\in I}\left|\frac{z-\beta_i}{1-\bar\beta_i z}\right|
	\le(m_0+1)\left(1-C\frac{1-r^2}{1+u_h r^2}\right)^{m_0/2}.
\end{equation}
Indeed, append $m_0-|I|$ factors equal to one to the product
in \eqref{cut:product}. The mean of the squared factors is
$1-N(z)/m_0$. Apply the arithmetic--geometric mean inequality
and use \eqref{mass} with $u\le u_h$. Taking $z=0$ in
\eqref{mass} shows that $C\le1$.

For $0<b_2<1$ put $\eta=b_2^2$, $R=-\log b_2$ and set
\begin{equation}\label{cut:recursion}
	v=1-C\frac{1-\eta}{1+u_h\eta},\qquad
	\ell=\frac{C(1+u_h)\eta}{v(1+u_h\eta)^2},\qquad
	J_0=1,\quad J_j=\frac{1+2j(1-\ell)J_{j-1}}{1+2j}\quad(j\ge1).
\end{equation}
The expression in parentheses in \eqref{cut:product} is
nonnegative and concave as a function of $r^2$. Its tangent
at $\eta$ is $v(1-\ell+\ell r^2/\eta)$. The tangent is
nonnegative at zero, so $0<\ell\le1$. Integration by parts
gives the recurrence in \eqref{cut:recursion} for
\[
J_j=\int_0^1(1-\ell+\ell t^2)^j\dd t .
\]
For $|z|\le b_2$, integrate \eqref{cut:product} along a radius,
using $1-|Y|^2\le1$ and $1-r^2\ge1-\eta$. After the substitution
$r=b_2t$, the base $1-\ell+\ell t^2$ belongs to $[0,1]$,
so decreasing its exponent to $\lfloor m_0/2\rfloor$ yields
an upper bound. Consequently, for $\gamma>0$,
\begin{equation}\label{power}
	(m_0+1)\frac{b_2 J_{\lfloor m_0/2\rfloor}}{1-\eta}\,v^{m_0/2}
	\le e^{-\gamma R}\quad\Longrightarrow\quad
	|Y(z)|\le\max(b_2,|z|)^\gamma .
\end{equation}
The hypothesis of \eqref{power} gives $|Y|\le b_2^\gamma$ on
$|z|\le b_2$. On $b_2<|z|<1$, apply the maximum principle to
the subharmonic function $\log|Y(z)|-\gamma\log|z|$.

\subsection{The gain at a critical point}\label{common:gain}
Assume the conclusion of \eqref{power}. Write $W=\gamma R$,
$\sigma=2\Rea v_0-Q^2=1-|v_0-1|^2$. The expansion
$\varphi(z)=(1-z)/x_0+O((1-z)^2)$ at 1 gives
\begin{equation}\label{cut:multiplier}
	M=Y'(1)=\Rea c/x_0=\sigma/(Q^2x_0)\ge\gamma .
\end{equation}
The inequality $M\ge\gamma$ follows by letting $z\uparrow1$
in \eqref{power} along the real axis. On $0<\Rea t<R$ put
\begin{equation}\label{cut:gstrip}
	g(t)=e^{\gamma t}Y(e^{-t}),\qquad |g(t)|\le1 .
\end{equation}
If $g$ is constant, then $g(0)=1$ gives $Y(z)=z^\gamma$.
Holomorphy at zero forces $\gamma$ to be an integer. Since
$\zeta_*$ is a critical point in $\Omega$, we have $\gamma\ge2$
and $\varphi(0)=\zeta_*$. In particular $v_0=1$.

Otherwise Schwarz--Pick on the strip gives
\[
|g'(t)|\le\frac{\pi(1-|g(t)|^2)}{2R\sin(\pi\Rea t/R)} .
\]
If $e^{-t}=\beta_i$, then $Y'(\beta_i)=0$, so $g'(t)=\gamma g(t)$.
With $y=\gamma\Rea t$, the bound on $g'$ becomes
$|g(t)|^2+2(W/\pi)\sin(\pi y/W)|g(t)|\le1$.
Solving for $|g(t)|$ gives the endpoint of the following estimate
for every $\zeta_i\in\Omega$,
\begin{equation}\label{gain}
	|Y(\beta_i)|\le E_W(y)=
	\exp\left(-y-\arsinh\left(\frac W\pi\sin\frac{\pi y}W\right)\right)
	\quad\text{for }0\le y\le\min(W,-\gamma\log|\beta_i|).
\end{equation}
In fact $E_W$ is decreasing, since
\[
\frac{\dd}{\dd y}\log E_W(y)
=-1-\frac{\cos(\pi y/W)}
{\sqrt{1+(W/\pi)^2\sin^2(\pi y/W)}}\le0 .
\]
For $|\beta_i|\le b_2$, including $\beta_i=0$, use
\eqref{power} and $E_W(W)=e^{-W}$. The monomial case is
immediate. We may decrease $W$ in \eqref{gain} and shorten
the interval accordingly, since $\sin t/t$ decreases on $(0,\pi)$.

For $v_1=p(\varphi(z))$, $q=|v_1|$, the exact disk distance gives
\begin{equation}\label{cut:distance}
	\frac{|Y(z)|^2}{1-|Y(z)|^2}
	=\frac{|v_1-v_0|^2}{(2\Rea v_1-q^2)(2\Rea v_0-Q^2)}
	\ge\frac{(q-Q)^2}{(2q-q^2)(2Q-Q^2)} .
\end{equation}
Rearranging \eqref{cut:distance} yields
\begin{equation}\label{cut:B}
	|Y(z)|\ge\frac{|q-Q|}{q+Q-qQ},\qquad
	|Y(z)|\le e<1\ \Longrightarrow\
	\begin{cases}
		Q\ge B(q,e),\\
		q\ge B(Q,e),
	\end{cases}
	\quad B(q,e)=\frac{q(1-e)}{1+(1-q)e}.
\end{equation}
For fixed $e$, $B(q,e)$ increases with $q$. Thus $q_i>r$ and
$|Y(\beta_i)|\le e$ imply $Q\ge B(r,e)$. Conversely, if
$Q\ge Q_*$ with $0<Q_*\le1$, then
\begin{equation}\label{small}
	q_i<B(Q_*,E_W(y))\quad\Longrightarrow\quad
	T_i>-\log(1-\exp(-2y/\gamma)),\qquad 0<y\le W .
\end{equation}
Indeed, $T_i\le-\log(1-e^{-2y/\gamma})$ would imply
$|\beta_i|\le e^{-y/\gamma}$, so \eqref{gain} and
\eqref{cut:B} would give $q_i\ge B(Q_*,E_W(y))$.
Substituting the lower bound on $T_i$ from \eqref{small}
into \eqref{radial} bounds $nx_iR_i^2$ and hence $t_i$.
\subsection{A disk test for crossing the unit circle}
The next lemma uses only the normalization \eqref{cut:blaschke}.
In particular, the center $b$ of the disk map need not satisfy
$\av\beta=0$. We write $b_0=\varphi(0)$ and $v_0=p(b_0)$ to
leave $b$ free for the radius parameter in the lemma.

\begin{lem}\label{thedisk}
	Let $Q=|v_0|<1$, $\sigma=2\Rea v_0-Q^2$, $0<r,b<1$
	and $s\ge0$. If $|p(\varphi(r))|\ge1$ and
	$|Y(r)-b/(1+s)|\le sb/(1+s)$, then
	\begin{equation}\label{dcond}
		0<1-Q^2\le
		\frac{\sigma b\big(s(2-b)-1+b-\sigma/Q^2\big)}
		{(1-b)(1-b+s(1+b))}.
	\end{equation}
	If $s$ is a fixed positive multiple of $\sigma-a$ with $a>0$,
	the right-hand side of \eqref{dcond} is increasing in $\sigma$
	wherever it is positive, with $Q$, $b$ and $a$ held fixed.
\end{lem}
\begin{proof}
	The disk for $Y(r)$ maps under $Y\mapsto Y/(1-Y)$ to the disk of center
	$C_1$ and radius $T_1$ given by
	\begin{equation}\label{cut:image}
		H=(1-b)(1-b+s(1+b)),\qquad C_1=b(1-b+sb)/H,\qquad T_1=sb/H .
	\end{equation}
	By \eqref{cut:blaschke},
	\[
	\frac1{p(\varphi(r))}=\frac1{v_0}
	+\frac{\sigma}{Q^2}\frac{Y(r)}{1-Y(r)} .
	\]
	Since $|p(\varphi(r))|\ge1$, the disk in \eqref{cut:image}
	must satisfy
	\[
	\left|1+\frac{\sigma v_0}{Q^2}C_1\right|
	\le Q+\frac{\sigma}{Q}T_1 .
	\]
	Squaring, using $2\Rea v_0=\sigma+Q^2$ and substituting
	$C_1+C_1^2-T_1^2=b/H$ gives \eqref{dcond}.
	For the monotonicity assertion, divide the right-hand side
	by $\sigma$. The resulting quotient has affine numerator and
	denominator in $\sigma$. At $\sigma=a$ the numerator is negative
	and the denominator is positive. Since the denominator remains
	positive, the quotient is increasing wherever it is positive.
\end{proof}

\subsection{Locating the center by the inverse branch}
We give a second lower bound for $Q$. For any $C_0$ such that
$(1-|\beta_i|^2)q_i^2/Q^2\le C_0$ for all $i\in I$ we have
\begin{equation}\label{boundaryscale}
	\frac{\gamma\sigma}{M}\ge \frac{\gamma a(1+u)}{nC_0}.
\end{equation}
In fact, by \eqref{cut:weights}, \eqref{cut:xcenter} and
\eqref{cut:multiplier},
\[
\frac{1+u}{C_0}\le
\av\frac{Q^2|1-\beta_i|^2}{q_i^2(1-|\beta_i|^2)}
=\frac{|I|nQ^2x_0}{m_0a}
=\frac{|I|n\sigma}{m_0aM}.
\]
The lower bound uses $\av|1-\beta|^2=1+u$. Since $|I|\le m_0$,
the factor $|I|/m_0$ can be discarded to obtain \eqref{boundaryscale}.

We shall use the fact that $f(\D)$ is the component of
$\{|p|<1\}$ containing zero. Indeed, it is open, and if
$f(w_j)\to z$ with $|p(z)|<1$, then $w_j\to p(z)$ and
$z=f(p(z))$. Hence $f(\D)$ is relatively closed in $\{|p|<1\}$.
Differentiating $p\circ f=\mathrm{id}$ shows that
\begin{equation}\label{cut:path}
	\text{every path from $0$ to a critical point meets $\{|p|\ge1\}$.}
\end{equation}

\begin{lem}\label{locate}
	Let $0<a_0\le\gamma\sigma/M$ and $0<y_*<W$ with
	$\exp(-2y_*/\gamma)\ge\delta$. For $b_3=\exp(-y)$ put
	\[
	S_y=(1/a_0-1)\frac W\pi\tan\frac{\pi y}{2W},\qquad
	L_y=\frac{b_3(2-b_3)(S_y-1)_+}
	{(1-b_3)(1-b_3+S_y(1+b_3))}.
	\]
	Then $Q\ge\min(1-\exp(-y_*),\inf_{0<y<y_*}\sqrt{(1-L_y)_+})$.
\end{lem}
\begin{proof}
	We may assume $Q<1$. Then $g$ in \eqref{cut:gstrip} is
	nonconstant, $g(0)=1$ and $g'(0)=\gamma-M$. Map the strip
	to the right half-plane by $t\mapsto\tan(\pi t/(2R))$.
	Lemma~\ref{lem:julia} gives $M>\gamma$ and, for $0<t<R$,
	\begin{equation}\label{cut:stripjulia}
		\Rea\frac{1+g(t)}{1-g(t)}
		\ge\frac{\pi}{(M-\gamma)R}\cot\frac{\pi t}{2R}.
	\end{equation}
	Put $y=\gamma t$ and
	$s=(\sigma/a_0-1)(W/\pi)\tan(\pi y/(2W))$.
	Since $M/\gamma\le\sigma/a_0$, \eqref{cut:stripjulia} implies
	$\Rea((1+g(t))/(1-g(t)))\ge1/s$. Equivalently,
	\[
	\left|Y(e^{-t})-\frac{b_3}{1+s}\right|\le\frac{sb_3}{1+s}.
	\]
	If $|p(\varphi(e^{-t}))|\ge1$, Lemma~\ref{thedisk} gives
	\begin{equation}\label{cut:obstruct}
		1-Q^2\le L_y .
	\end{equation}
	Indeed, first replace $\sigma/Q^2$ in the bracket of
	\eqref{dcond} by $\sigma$, increasing the upper bound.
	The monotonicity argument of Lemma~\ref{thedisk}, now with
	$Q=1$ on the right, allows us to increase $\sigma$ to $1$.
	This replaces $s$ by $S_y$ and gives \eqref{cut:obstruct}.
	
	Suppose the conclusion of the lemma fails. Then
	\eqref{cut:obstruct} is impossible for $0<y<y_*$, so
	$|p(\varphi(z))|<1$ on the real segment $e^{-y_*/\gamma}<z<1$.
	On $|z|\le e^{-y_*/\gamma}$ we have $|Y(z)|\le e^{-y_*}$ by
	\eqref{power}. If $|p(\varphi(z))|\ge1$ there,
	\eqref{cut:B} would imply $Q\ge B(1,e^{-y_*})=1-e^{-y_*}$.
	Thus $|p\circ\varphi|<1$ throughout the disk as well.
	
	By \eqref{cut:centerbounds}, some $i\in I$ satisfies
	$|\beta_i|^2\le u\le\delta\le e^{-2y_*/\gamma}$. The real
	segment followed by a segment in the disk maps under $\varphi$
	to a path from $0$ to $\zeta_i$ on which $|p|<1$.
	This contradicts \eqref{cut:path}.
\end{proof}

\section{Analytic estimates for the inverse branch}\label{hand:inverse}

We begin the proof of Lemma~\ref{intro:cut}. Throughout the
argument we suppose $n\ge18$ and assume \eqref{bad}.

\subsection{The estimate needed at the boundary}

Use the inverse normalization of \sect{sec:notation} and the bounds
in \eqref{weight}. Write $x_+=\max(x,0)$.

We first express Proposition~\ref{boundary} in a form that
allows the target domain to vary with the cut.

\begin{lem}\label{hand:boundary}
	Let $B:U\to V$ be a proper holomorphic map of finite degree between
	simply connected hyperbolic plane domains, regular at a point $b$ of an
	analytic boundary arc mapped to an analytic arc through $B(b)$. The
	local inverse taking $B(b)$ to $b$ extends to the region
	\begin{equation}\label{horodisk}
		|B'(b)|\mathcal P_V(w,B(b))>
		\sum_{B'(\zeta)=0}\mathcal P_U(\zeta,b)+\max_{B'(\zeta)=0}\mathcal P_U(\zeta,b),
	\end{equation}
	where $\zeta$ ranges over the critical points in $U$. Both terms on the
	right are zero when $\deg B=1$.
\end{lem}
\begin{proof}
	Choose right half-plane coordinates in $U$ and $V$ with
	principal parts $2/(z-b)$ and $2/(w-B(b))$, respectively,
	after rotating the inward normals to the positive real axis.
	The real parts of the coordinates are the corresponding Poisson
	kernels. Multiplying the target coordinate by $|B'(b)|$ makes
	the transformed map $Z+O(1)$ at infinity. Its critical real
	parts are $\mathcal P_U(\zeta,b)$. Proposition~\ref{boundary}
	now gives exactly \eqref{horodisk}. For $\deg B=1$ the inverse
	is conformal on all of $V$.
\end{proof}

For $p:\Omega\to T_1$ at zero, the identity
$\mathcal P_{T_1}(w,0)=\Rea(2/w-1)$ recovers the second estimate
in Proposition~\ref{intro:poisson}. We shall now vary the target domain.

\subsection{A bound at a double zero}
We apply Lemma~\ref{thedisk} with the disk centered at a
critical point. The double zero of $Y$ will give a bound for
$x_i$ that becomes stronger as $q_i$ decreases.
\begin{lem}\label{abscap}
	For $0.28\le y\le0.503$ we have
	\begin{equation}\label{smallcap}
		q_i^2\le y\quad\Longrightarrow\quad x_i\le 0.010+0.135y .
	\end{equation}
\end{lem}
\begin{proof}
	If $\zeta_i\notin\Omega$, then $x_i=0$. Otherwise choose
	$\varphi(0)=\zeta_i$, $\varphi(1)=0$ and use \eqref{cut:blaschke}
	with $Q=q_i$. As $Q<1$, the path $\varphi([0,1])$ meets
	$\{|p|\ge1\}$ at an interior point by \eqref{cut:path}.
	Fix $0<r<1$ with $|p(\varphi(r))|\ge1$.
	
	Since $p'(\zeta_i)=0$, we have $Y(z)=z^2G(z)$ with
	$|G|\le1$ and $G(1)=1$. If $G$ were constant, the only
	critical point of $Y$ would be zero, forcing $\zeta_i=\zeta_*$
	and $Q=1$. Thus $G$ is nonconstant and
	Lemma~\ref{lem:julia} gives
	\begin{equation}\label{cut:double}
		\Rea\frac{1+G(r)}{1-G(r)}
		\ge\frac{1+r}{(Y'(1)-2)(1-r)}.
	\end{equation}
	As $G'(1)=Y'(1)-2$, the half-plane inequality
	\eqref{cut:double} is equivalent to the disk inclusion
	of Lemma~\ref{thedisk} with
	\begin{equation}\label{cut:doublepars}
		b=r^2,\qquad s=\left(\frac{\sigma}{Q^2 x_i}-2\right)\frac{1-r}{1+r}.
	\end{equation}
	In \eqref{cut:doublepars}, $s$ is a positive multiple of
	$\sigma-2Q^2x_i$. Increase $\sigma$ to $Q(2-Q)$ in
	\eqref{dcond} and \eqref{cut:doublepars}. After clearing
	denominators and cancelling the positive factor
	$1+Q+r^2-2Qr^2$, we obtain
	$s(r^2-1+Q)\ge r^2+1-Q$. Thus
	\[
	r^2>1-Q,\qquad s\ge\frac{r^2+1-Q}{r^2-1+Q}.
	\]
	
	Put $t=1-r$. Since $Q\le\sqrt{0.503}<8/9$, we have $t<2/3$. Solving for $x_i$ gives
	\begin{equation}\label{cut:tcap}
		x_i\le\frac{t(Q-2t+t^2)}{Q(2-3t+t^3/(2-Q))}
		\le\frac{t(Q-2t+t^2)}{Q(2-3t)}.
	\end{equation}
	For fixed $t$, the last quotient in \eqref{cut:tcap} increases
	with $Q$. Replace $Q$ by $\sqrt y$ and differentiate in $t$.
	The derivative has the sign of $\sqrt y-t(4-6t+3t^2)$.
	The function $t(4-6t+3t^2)$ increases from $0$ to $8/9$
	on $[0,2/3]$, since its derivative is $(2-3t)^2$.
	There is therefore a unique maximizer $t$. With
	$J=4-6t+3t^2$ and $tJ=\sqrt y$, we obtain
	\begin{equation}\label{cut:capB}
		x_i\le B(y)=\frac{t(1-t)}J,\qquad
		B'(y)=\frac{2-t}{2t(2-3t)J^3}.
	\end{equation}
	For $0.28\le y\le0.503$ we have $0.17<t<0.276$.
	The logarithmic derivative of $B'(y)$ with respect to $t$ is
	\begin{equation}\label{cut:logcap}
		-\frac{2}{t(2-t)}+\frac{3}{2-3t}+\frac{18(1-t)}{J}>0 .
	\end{equation}
	Each summand in \eqref{cut:logcap} increases on this interval.
	For the third summand, the sign of the derivative is the sign
	of $2-6t+3t^2$. Substitution at $t=0.17$ proves positivity.
	Thus $B$ is convex. At $y=0.28$ and $0.503$ we have $t<0.174$
	and $t<0.276$, respectively. By \eqref{cut:capB},
	$B(0.28)<0.0478$ and $B(0.503)<0.0779$. Comparing the chord
	of $B$ with $0.010+0.135y$ proves \eqref{smallcap}.
	
	For smaller critical values, \eqref{cut:capB} gives two bounds. First,
	\begin{equation}\label{cap:extend}
		x_i\le 0.0105+0.135q_i^2 \qquad (0.45\le q_i\le\sqrt{0.503}).
	\end{equation}
	It suffices to treat $0.45^2\le y\le0.28$. At the left endpoint
	$0.139<t<0.14$, so $B<0.0375$ and $B'<0.13$. The expression in
	\eqref{cut:logcap} is increasing for $0.139\le t\le0.174$. Indeed the
	first two terms increase, and the derivative of $(1-t)/J$ has the sign
	of $2-6t+3t^2>0$. Hence $B'-0.135$ can change sign only from negative to
	positive on this interval. Both endpoint values of $B-0.135y$ are below
	$0.0105$. This proves \eqref{cap:extend}.
	
	Second, dividing the bound in \eqref{cut:capB} by $q_i=tJ$ gives
	\begin{equation}\label{xlin}
		x_i\le 0.084 q_i\quad(q_i\le0.45),\qquad
		x_i\le 0.080 q_i\quad(q_i\le0.35).
	\end{equation}
	Indeed, $(1-t)/J^2$ increases on $0<t<0.14$. At $tJ=0.45$
	we have $t<0.14$, and at $tJ=0.35$ we have $t<0.11$.
\end{proof}

\subsection{A cut near the origin}
For $0<r<1$ put
\begin{equation}\label{cut:tailmass}
	S(r)=\sum_{\substack{1\le i\le n-1\\ q_i>r}}x_i,\qquad
	X_r=\max_{\substack{1\le i\le n-1\\q_i>r}}x_i .
\end{equation}
The index sets in \eqref{cut:tailmass} are nonempty because
$q_*=1$. As $r\downarrow0$, the following estimate tends to
the second inequality in \eqref{hand:base}.

\begin{lem}\label{hand:semicircle}
	For $B\ge6$ let $t=\sqrt3/B$ and $J=(1+t)/(1-t)^3-0.60t$. Then
	\begin{equation}\label{cut:semibound}
		1-t^2\le S\left(\frac2{B+1}\right)+J X_{2/(B+1)} .
	\end{equation}
\end{lem}
\begin{proof}
	In the half-plane coordinates of \sect{sec:inverse} write
	\[
	L(Z)=2/p(\Psi_1^{-1}(Z))-1,\qquad
	g(w)=\Psi_1(f(2/(1+w)))\quad(w\in\HH,\ |1+w|>2).
	\]
	Then $L\circ g(w)=w$ and $g(w)=w+O(1)$ at infinity.
	Let $J_B=\HH\cap\{|w|<B\}$ and take the component $V$ of
	$L^{-1}(J_B)$ containing $g(\HH\cap\{\sqrt3<|w|<B\})$.
	The maximum principle for $|L|$ inside Jordan curves in $V$
	shows that $V$ is simply connected. Every critical point
	$C_i=\Psi_1(\zeta_i)$ in $V$ satisfies
	$q_i=2/|1+L(C_i)|>2/(B+1)$.
	
	\par\medskip
	\noindent\textbf{Step 1: Compare normal derivatives on the semicircle.}\enspace
	Write $w=\rho(\sin\theta+i\cos\theta)$, $0<\theta<\pi$.
	Let $Q_B$ and $a_i$ be the values of $-B\partial_\rho$ at
	$\rho=B$ applied to $G_{J_B}(1,w)$ and
	$h_i(w)=G_V(C_i,g(w))$, respectively. We claim that
	\begin{equation}\label{cut:semipoisson}
		Q_B(\theta)\le\sum_{C_i\in V}a_i(\theta)
		+\max_{C_i\in V}a_i(\theta).
	\end{equation}
	Otherwise Lemma~\ref{hand:boundary}, applied at the boundary point
	$w$ and its lift $g(w)$, would extend the local inverse of $L$
	to a horodisk containing $1$ in its interior. The normalizing
	factors agree because $|L'(g(w))g'(w)|=1$.
	
	We must check that the continuation reaches the marked lift
	of $1$. Map $J_B$ onto $\HH$ by $W=B/w-w/B$. The image of
	$1$ is $A=B-1/B$ and the image of the chosen boundary point
	is $i\lambda$, $|\lambda|\le2$. The horodisk through $A$ is
	\[
	|W-i\lambda|^2\le(\Rea W)(A+\lambda^2/A).
	\]
	Join $i\lambda$, $A/3+i\lambda$, $A/3$ and $A$ in order by
	line segments. Since $\lambda^2\le A^2/3$, all four vertices
	belong to the closed disk, hence so do the segments.
	On the first two segments,
	$|W|\le\sqrt{A^2/9+4}<B/\sqrt3-\sqrt3/B$, which implies
	$|w|>\sqrt3$. On the last segment, $w$ decreases along the
	real axis to $1$. The inverse therefore agrees with $g$ up
	to the endpoint and tends to $\Psi_1(\zeta_*)$ there.
	A holomorphic inverse cannot take a critical value to a
	critical point. This proves \eqref{cut:semipoisson}.
	
	\par\medskip
	\noindent\textbf{Step 2: Integrate against the first sine mode.}\enspace
	On $\rho>\sqrt3$ the function $G_{\HH}(C_i,g(w))$ is harmonic
	because $g$ avoids the critical points of $L$. It vanishes on
	the straight sides by reflection and equals
	$2x_i\sin\theta/\rho+O(\rho^{-2})$ at infinity. Its first sine
	coefficient is exactly $2x_i/\rho$, since the radial equation for
	that coefficient has solutions $\rho$ and $1/\rho$.
	
	Fix $\sqrt3<R<B$, set $s=R/B$, and let $b_j$ be the sine
	coefficients of $h_i$ on $\rho=R$, normalized by $2/\pi$.
	Domain monotonicity and $|\sin(j\theta)|\le j\sin\theta$ give
	\begin{equation}\label{cut:sincoeff}
		|b_j|\le j b_1\le 2jx_i/R .
	\end{equation}
	The radial factor of the $j$th sine mode with zero outer data is
	$((B/\rho)^j-(\rho/B)^j)/(s^{-j}-s^j)$. Differentiation at
	$\rho=B$ therefore yields the absolutely convergent expansion
	\begin{equation}\label{cut:sines}
		a_i(\theta)=\sum_{j=1}^{\infty}\frac{2j b_j s^j}{1-s^{2j}}\sin(j\theta).
	\end{equation}
	Integrate \eqref{cut:semipoisson} against
	$B\sin\theta\,\dd\theta/(2\pi)$. The left side equals $1$
	by the Poisson formula for $\Rea w$
	at $w=1$. Indeed, apply the disk formula
	(see~\cite[p.~5, formula~(I.1.7)]{GM05}) after mapping $J_B$
	conformally onto $\D$ with $1$ sent to $0$. The diameter
	contributes zero. On the open semicircle, the pullback of
	normalized arc length is $Q_B(\theta)\dd\theta/(2\pi)$ by
	the chain rule for the normal derivative of the Green function.
	The corners have harmonic measure zero. By orthogonality and
	\eqref{cut:sincoeff}--\eqref{cut:sines}, each $a_i$ contributes
	at most $x_i/(1-s^2)$. For the maximum, take absolute values
	in \eqref{cut:sines} and use
	$\int_0^\pi\sin\theta\,|\sin(j\theta)|\dd\theta\le\pi/2$.
	For $j=2$ the integral is $4/3$, so the coefficient of $s$
	can be reduced from $4$ to $32/(3\pi)<3.40$. We obtain
	\[
	1-s^2\le S\left(\frac2{B+1}\right)+X_{2/(B+1)}
	\left(\sum_{j=1}^{\infty} j^2s^{j-1}-0.60s\right).
	\]
	Since the sum equals $(1+s)/(1-s)^3$, letting $R\downarrow\sqrt3$
	proves \eqref{cut:semibound}.
\end{proof}

\section{An analytic estimate on the circular cut}\label{hand:sec:cut}

The coefficient of $X_r$ in \eqref{cut:semibound} grows as
$r$ increases. We now compare normal derivatives on a circular
cut for every $0<r<1$. In \eqref{cut:geometry} take $s=1$, so
\begin{equation}\label{cut:s1}
	\alpha=\arccos(r/2),\quad b=\pi-2\alpha,\quad h=\alpha-b,\quad
	\xi=b/\alpha,\quad a=\tfrac12\tan\alpha.
\end{equation}
Thus $0<\xi<1$. Set
\begin{equation}\label{cut:height}
	k=\pi/\alpha,\quad l=k/2,\quad d=\pi/h,\quad \eta=lh,\quad
	H=\alpha\sin\eta,\qquad \lambda=\frac{\pi}{\pi-\alpha+H}.
\end{equation}
Here $\eta=\pi(1-\xi)/2$ and $h<H<\alpha$, since
$2\eta/\pi<\sin\eta<1$. For $h\le v\le\alpha$ define
\begin{equation}\label{cut:ev}
	l_v=\frac{\pi}{\pi-\alpha+v},\qquad
	e_v(x)=\frac{l_v\tan\alpha\sin(l_v v)}{\cosh(l_v x)+\cos(l_v v)} .
\end{equation}
For $3/4\le L\le2$ put
\begin{equation}\label{cut:Phi}
	\Phi_L=\frac{\arctan(\tan(\pi \xi/2)\tanh(L\eta))}{\pi \xi/2}.
\end{equation}
For each $\xi$, let $\kappa$ be the smallest entry in
\eqref{cut:kappa} whose interval contains $\xi$.
\begin{equation}\label{cut:kappa}
	\begin{array}{c|ccccc}
		\xi &[0.25,0.70]&[0.16,0.80]&[0.16,0.90]&[0.16,1)&(0,1)\\ \midrule
		\kappa &0.93&0.94&0.96&0.975&1
	\end{array}
\end{equation}

\begin{prop}\label{circle}
	For $0<r<1$ and $3/4\le L\le2$ we have
	\begin{align}
		S(r)&\ge \tfrac12(1+\Phi_L)I(r)-2L\kappa X_r,\qquad S(r)\ge I(r)/2,\label{hand:cutbound}\\
		I(r)&=1-\xi\tan\alpha\left(\tan(\alpha/2)-\lambda\tan(\lambda H/2)\right)
		\notag\\
		&\ge 1-\xi^2(0.47+0.24\xi+0.29\xi^2)+0.12\xi^4(1-\xi).\label{profile}
	\end{align}
	An alternative to the first inequality in \eqref{hand:cutbound} is
	\begin{equation}\label{weightedcut}
		S(r)\ge I(r)-\tfrac12(1-\Phi_L)\xi e_H(Lh)-2L\kappa X_r,
	\end{equation}
	where $e_H$ is given by \eqref{cut:ev}.
\end{prop}

We first compare the normal derivatives in the image domain
and in its chosen inverse image. The comparison produces
a sum and a pointwise maximum. The integral of the sum is
controlled by $S(r)$, while the maximum accounts for the term
$2L\kappa X_r$. We complete the proof in \sect{sec:strip}.

\subsection{The Poisson kernels on the cut}
Use the strip coordinates $Z,Y$ of \sect{common:cut} with $s=1$,
as in Figure~\ref{fig:cut}. In particular, $J=T_1\cap\{|w|>r\}$
and $V$ is the component of $p^{-1}(J)$ containing $f(J\cap\D)$.
We have $Z(ih)=1$, and $Y=f\circ Z$ is holomorphic on
$\alpha-\pi<\Ima w<h$. The number $H$ in \eqref{cut:height}
will serve as a comparison height. Write $\mu=\pi/H$.

The map
$w\mapsto\exp(\pi w/H)$ takes $0<\Ima w<H$ onto the upper
half-plane. At $w=x+iy$, the harmonic measure of the upper
edge, parametrized by $t+iH$, is
\begin{equation}\label{strip:kernel}
	\frac{\sin(\pi y/H)}
	{2H\bigl(\cosh(\pi(x-t)/H)+\cos(\pi y/H)\bigr)}\dd t .
\end{equation}
Indeed, substitute $-\exp(\pi t/H)$ for the boundary variable in
the half-plane Poisson formula
(see~\cite[p.~148, Theorem~7.5]{ABR01}). The Jacobian is
$(\pi/H)\exp(\pi t/H)$. Replacing $y$ by $H-y$ gives the kernel
on the lower edge. Every bounded harmonic function on the half-plane
is the Poisson integral of an $L^\infty$ function
(see~\cite[p.~153, Theorem~7.17(b)]{ABR01}).
Its nontangential limits agree with that function almost everywhere
(see~\cite[p.~160, Theorem~7.28]{ABR01}).

On the cut set $E(x)=X(Y(x))$, where $X$ is the Poisson kernel
of $\Omega$ at $0$. Let $F(x)=\lim_{y\uparrow h}X(Y(x+iy))$.
The limit exists because a lift approaching the boundary has
a connected cluster set contained in a finite fibre of $p$.
The function $e_v$ in \eqref{cut:ev} is $2a$ times the Poisson
kernel at $i(\alpha-\pi)$ of the strip $\alpha-\pi<\Ima w<v$,
evaluated at $x$. In particular, $l_h=l$, $l_H=\lambda$ and
$l_\alpha=1$. Applying \eqref{strip:kernel} with width
$\pi-\alpha+h$ gives
\begin{equation}\label{hand:split}
	E=e_h+B_h*F,\quad B_h(x)=\frac{l\sin\eta}{2\pi(\cosh(lx)-\cos\eta)},
	\qquad 0<E\le e_\alpha.
\end{equation}
To justify the upper bound in \eqref{hand:split}, pull back
the target Green function by $p$ and keep only the pole tending
to $0$. Since $p'(0)=1$, passing to the normal derivative gives
$X(z)\le\mathcal P_{T_1}(p(z),0)$. At $z=Y(x)$ the right side is
$\Rea(2/Z(x)-1)=e_\alpha(x)$, which decays exponentially at
both ends of the cut.

At $w=i(\alpha-\pi)$ the map $Z$ has derivative of modulus
$1/(2a)$, so the pole of $X\circ Y$ contributes exactly $e_h$
on the cut. After subtracting the pole, the harmonic function
has zero lower boundary data and upper boundary data $F$.
The contribution from the upper edge is $B_h*F$ by
\eqref{strip:kernel}.

Retain $a_i$, $a_{\Sigma}$ and $a_*$ from \eqref{cut:normal}. The
inward normal derivative on the lower edge of the strip
$0<\Ima w<\alpha$ for the pole $ih$ is
\begin{equation}\label{cut:Q}
	Q(x)=\frac{k\sin(kh)}{\cosh(kx)-\cos(kh)} .
\end{equation}
Then
\begin{equation}\label{hand:poisson}
	Q\le a_{\Sigma}+a_*,\qquad \int_\R E a_i\le 2\pi x_i.
\end{equation}
For the first inequality in \eqref{hand:poisson}, follow the
segment from $x$ to $ih$. At height $u/k$ the target Poisson
kernel at $Z(x)$, multiplied by $|Z'(x)|$, is
\[
\frac{k\sin u}{\cosh(|x|u/h)-\cos u},\qquad 0<u\le kh .
\]
This function decreases to $Q(x)$. For $u\ge\pi/2$ the sign
of the derivative is immediate. For $0<u<\pi/2$ put
$v=|x|u/h$ and use $\tan u\ge u$ and
$\cosh v-v\sinh v\le1$. If $Q(x)>a_{\Sigma}(x)+a_*(x)$,
\eqref{horodisk} would extend the local inverse along the
whole segment and across its endpoint, since
$|p'(Y(x))|\,|Y'(x)|=|Z'(x)|$. The lift ends at $\zeta_*$.
Indeed, near $1$ the image under $f$ of the connected set
$\D\cap\{|w-1|<\epsilon\}$ lies in one of the disjoint
neighborhoods of the points of $p^{-1}(1)$. The real radius
selects the neighborhood of $\zeta_*$. A regular inverse
at the endpoint is therefore impossible.

For the integral inequality in \eqref{hand:poisson}, represent
the positive harmonic function $X$ in $V$ and retain only the
boundary arc parametrized by $Y(x)$. The density of harmonic
measure at $\zeta_i$ on that arc is $a_i(x)\dd x/(2\pi)$.
First integrate on compact subarcs and then use monotone
convergence. The total is at most $X(\zeta_i)=x_i$.

\subsection{Two estimates on the real axis}
\begin{lem}\label{pointwise}
	For $3/4\le L\le2$ we have
	\begin{equation}\label{cut:pointwise}
		\int_{-Lh}^{Lh} E(x)a_*(x)\dd x\le4\pi L\kappa X_r,\qquad
		E''\le (9/32)\mu^2 E.
	\end{equation}
\end{lem}
\begin{proof}
	\noindent\textbf{Step 1: Compare the values of $a_i$ on opposite sides of $x$.}\enspace
	The positive harmonic function $G_V(Y(w),\zeta_i)$ on $0<\Ima w<h$
	extends continuously by zero to the lower edge. Apply the representation theorem for positive
	harmonic functions
	in the upper half-plane (see~\cite[p.~158, Theorem~7.26]{ABR01})
	in the coordinate $\exp(dw)$. In this coordinate the lower edge
	corresponds to the positive real axis. For every
	compact interval $J_0\subset(0,\infty)$ the integral of the harmonic
	function along $J_0+iy$ therefore tends to zero as $y\downarrow0$. For any
	closed subinterval of the interior of $J_0$, the Poisson kernel
	centered at a point of the subinterval has integral over $J_0$
	tending uniformly to one. Positivity forces the representing
	measure to vanish on the subinterval. Hence the measure is
	supported on $(-\infty,0]$.
	At a fixed positive boundary point the normal derivative of
	the kernel with pole $s\le0$ is bounded locally by a constant
	times $(1+s^2)^{-1}$, which is integrable against the measure.
	We may thus differentiate under the integral. An atom at
	$-\exp(dt)$ contributes a positive multiple of
	$\cosh^{-2}(d(x-t)/2)$ to $a_i(x)$.
	An atom at zero and the linear term in the representation
	contribute multiples of $\exp(-dx)$ and $\exp(dx)$, respectively.
	Thus
	\begin{equation}\label{cut:geomean}
		\sqrt{a_i(x+y)a_i(x-y)}\ge a_i(x)\cosh^{-2}(dy/2).
	\end{equation}
	For a single translated kernel, \eqref{cut:geomean} follows
	from $\cosh(u+v)\cosh(u-v)=\cosh^2u+\sinh^2v$.
	The exponentials satisfy the same inequality. Cauchy's
	inequality passes \eqref{cut:geomean} to a positive mixture.
	
	\par\medskip
	\noindent\textbf{Step 2: Compare the corresponding values of $E$.}\enspace
	Put $s=h/\alpha=1-\xi$, $c=\cos\eta$, $t=dy/2$, $v=\cosh(ly)=\cosh(st)$
	and $z=\cosh(lx)$. For a translate of $B_h$ in \eqref{hand:split} the
	geometric mean at $x\pm y$ divided by its value at $x$ is at least
	$(1-c)/(v-c)$. For $e_h$ we use the more precise lower bound
	$(z+c)/(z+c+v-1)$. Indeed the square of the reciprocal of the ratio for
	$B_h$, with $z$ translated accordingly, is
	\begin{equation}\label{cut:Bratio}
		1+(v-1)(v+1-2cz)/(z-c)^2\le (1+(v-1)/(1-c))^2.
	\end{equation}
	The inequality in \eqref{cut:Bratio} follows from $z\ge1$
	and $0<c<1$. For $e_h$, replace $c$ by $-c$ and use
	$1+cz\le z+c$. Define
	\begin{equation}\label{cut:theta}
		\theta(x)=\frac{s^2}{1-c}(1-D(x)),\qquad
		D(x)=\frac{e_h(x)}{e_\alpha(x)}\left(1-\frac{1-c}{z+c}\right).
	\end{equation}
	In the mixture \eqref{hand:split}, $e_h$ has relative weight
	$e_h(x)/E(x)\ge e_h(x)/e_\alpha(x)$. Cauchy's inequality gives
	a weighted lower bound for the geometric mean. Apply convexity
	of $t\mapsto1/t$ to the two denominators in the bounds for
	$B_h$ and $e_h$, then use $v-1\le s^2(\cosh t-1)$. We obtain
	\begin{equation}\label{cut:Epair}
		\frac{\sqrt{E(x+y)E(x-y)}}{E(x)}
		\ge\frac{1}{1+\theta(x)(\cosh t-1)} .
	\end{equation}
	Since $1-\cos\eta\ge4\eta^2/\pi^2=s^2$, we have
	$0\le\theta(x)\le1$. Pair $E a_i$ at $x+y$ and $x-y$ in
	\eqref{hand:poisson} and use \eqref{cut:geomean} and
	\eqref{cut:Epair}. The integrals of $\cosh^{-3}t$ and
	$\cosh^{-4}t$ over $\R$ are $\pi/2$ and $4/3$, respectively,
	by substituting $\tanh t$. Jensen's inequality
	(see~\cite[p.~62, Theorem~3.3]{Rud87}) gives
	\begin{equation}\label{cut:pointcost}
		2\pi x_i\ge\frac{2E(x)a_i(x)}d
		\int_\R\frac{\cosh^{-3}t}{\theta(x)+(1-\theta(x))/\cosh t}\dd t
		\ge \frac{\pi E(x)a_i(x)}{d(\theta(x)+(1-\theta(x))8/(3\pi))}.
	\end{equation}
	
	\par\medskip
	\noindent\textbf{Step 3: Average over the central arc.}\enspace
	Taking the maximum over $i$ in \eqref{cut:pointcost} gives
	\begin{equation}\label{cut:maxpoint}
		E(x)a_*(x)\le2dX_r
		\left(\theta(x)+(1-\theta(x))\frac8{3\pi}\right)\le2dX_r ,
	\end{equation}
	since $\zeta_i\in V$ implies $q_i>r$. As $dh=\pi$, the first
	bound in \eqref{cut:pointwise} follows once we prove
	\begin{equation}\label{cut:thetaavg}
		\frac1{2Lh}\int_{-Lh}^{Lh}
		\left(\theta(x)+(1-\theta(x))\frac8{3\pi}\right)\dd x\le\kappa .
	\end{equation}
	To estimate $D(x)$ in \eqref{cut:theta}, write
	\begin{equation}\label{cut:AB}
		A_0=\frac{e_h(0)}{e_\alpha(0)}=l\cot(\alpha/2)\tan(\eta/2),
		\qquad B_0=\frac{2c}{1+c},\qquad b=1-1/l=\frac{1-s}{3-s}.
	\end{equation}
	For $u=l|x|\le L\eta\le\pi s$ let $w=\cosh((1-b)u)$. As $\cos\alpha\le c$, we have
	\begin{equation}\label{cut:Dlower}
		\frac{D(x)}{A_0}\ge \frac{w+c}{z+c}\frac{z-1+2c}{z+c}
		\ge e^{-bu}B_0 .
	\end{equation}
	Averaging \eqref{cut:Dlower} and using $e^{-bu}\ge1-bu$
	gives a lower bound of $0.84B_0$ for the mean of $D/A_0$,
	because $\pi s(1-s)/(2(3-s))<0.16$.
	For $s\ge0.70$ we can use $D(x)\ge A_0B_0$ pointwise.
	Indeed, for $u>0$,
	\begin{equation}\label{cut:zw}
		\frac{z-w}{z-1}\le bu\coth(u/2)
		\le\frac{\pi s(1-s)}{3-s}\coth(\pi s/2)<0.36<1-B_0 ,
	\end{equation}
	since $s(1-s)/(3-s)$ and $\coth(\pi s/2)$ decrease for
	$s\ge0.70$. By \eqref{cut:zw}, $w+c\ge B_0(z+c)+(1-B_0)(1+c)$.
	Equivalently, writing $p_0=(z-1)/(z+c)$, the product in
	\eqref{cut:Dlower} is at least
	$(1-(1-B_0)p_0)(B_0+(1-B_0)p_0)\ge B_0$.
	
	Table~\ref{cut:thetaTab} lists bounds for the factors in
	\eqref{cut:theta} and \eqref{cut:AB}. Take $A_0$ at the left
	endpoint and $s^2/(1-c)$ and $B_0$ at the right endpoint.
	\begin{table}[htbp]
		\centering
		\begin{estimates}
			\begin{array}{c|rrrrrrrrrr}
				s\text{ from}&0&0.1&0.2&0.3&0.4&0.55&0.65&0.70&0.75&0.80\\
				s\text{ to}&0.1&0.2&0.3&0.4&0.55&0.65&0.70&0.75&0.80&0.84\\
				A_0\ge &0&0.18&0.35&0.49&0.60&0.74&0.82&0.85&0.88&0.91\\
				s^2/(1-c)<&0.814&0.818&0.827&0.839&0.865&0.89&0.899&0.912&0.927&0.94\\
				B_0>&0.99&0.97&0.94&0.89&0.78&0.68&0.62&0.55&0.47&0.397
			\end{array}
		\end{estimates}
		\caption{Endpoint bounds for the average in \eqref{cut:thetaavg}.}
		\label{cut:thetaTab}
	\end{table}
	The ratio $s^2/(1-c)$ increases because $\sin u/u$ decreases,
	and $B_0$ decreases with $s$. Also
	\[
	\frac{\dd}{\dd s}\log A_0
	=\frac{\pi}{2\sin\eta}-\frac{1+\alpha/\sin\alpha}{3-s}>0 ,
	\]
	since $\alpha/\sin\alpha\le\pi/2$ and $3-s\ge2$.
	For each column of Table~\ref{cut:thetaTab}, bound the
	average of $\theta$ by $s^2(1-0.84 A_0B_0)/(1-c)$, replacing
	$0.84$ by $1$ for $s\ge0.70$. Substitution in
	\eqref{cut:thetaavg} gives the entries of \eqref{cut:kappa}.
	For $s>0.84$ use $\theta\le1$.
	
	\par\medskip
	\noindent\textbf{Step 4: Bound the second derivative of $E$.}\enspace
	For $z=\cosh(lx)$, completing the square gives
	\[
	\frac{B_h''(x)}{B_h(x)}
	=l^2\frac{z^2+cz-2}{(z-c)^2}
	\le l^2\left(1+\frac{9c^2}{8(1-c^2)}\right)
	\le\frac9{32}\mu^2,
	\]
	where $l/\mu=\sin\eta/2$. Changing $c$ to $-c$ gives the
	bound for $e_h''/e_h$. Differentiating \eqref{hand:split}
	twice proves the second inequality in \eqref{cut:pointwise}.
\end{proof}

\subsection{A comparison of normal derivatives}
Use $\Phi$ and $q=-2\mathfrak S\Phi$ from \sect{common:cut}.
Combining \eqref{potential} and \eqref{cut:onepole} gives
\begin{equation}\label{hand:potential}
	k^2+3a_*^2\le q\le\min\left\{d^2,k^2+a_{\Sigma}^2+
	2\sum_{\zeta_i\in V}a_i^2\right\}\le k^2+(a_{\Sigma}+a_*)^2 .
\end{equation}
The upper bound uses $\sum_{\zeta_i\in V}a_i^2\le a_* a_{\Sigma}$.

For a bounded continuous nonnegative potential $\widetilde q$ let
$Y_{\widetilde q}(s,t)$ solve $Y''=\widetilde qY/4$ in $s>t$ with
initial data $(0,1)$ at $t$, and extend symmetrically. The Wronskian
gives the same equation in the other variable. In particular
\begin{equation}\label{cut:Ykernel}
	Y_{\mu^2}(s,t)=\frac{2}{\mu}\sinh\frac{\mu|s-t|}{2},\qquad
	Y_q(s,t)=\frac{|\Phi(s)-\Phi(t)|}{\sqrt{\Phi'(s)\Phi'(t)}}
\end{equation}
by differentiation. Write
\begin{equation}\label{cut:jumpkernels}
	D(s,t)=\frac{Y_q(s,t)^{-2}-Y_{\mu^2}(s,t)^{-2}}{\pi},
	\qquad
	\Gamma(x)=\frac1{4\pi}\log\left(1+\frac{\sin^2(\lambda H)}{\sinh^2(\lambda x/2)}\right).
\end{equation}
For $s$ near $t$, the differential equation gives
$Y_q(s,t)=|s-t|+q(t)|s-t|^3/24+o(|s-t|^3)$.
Thus $D$ extends continuously to the diagonal with value
$(\mu^2-q(t))/(12\pi)$. Comparison with $Y_{k^2}$ and $Y_{d^2}$
in \eqref{cut:Ykernel} gives a uniform bound near the diagonal
and exponential decay as $|s-t|\to\infty$.

\begin{lem}\label{jump}
	With $D$ also denoting the integral operator with this kernel, we have
	\begin{equation}\label{cut:jump}
		E\ge e_H+\Gamma*(DE).
	\end{equation}
\end{lem}
\begin{proof}
	Keep $X\circ Y$ below the cut. On $0<\Ima w<H$ use the
	harmonic extension of $E$ with zero data at height $H$.
	The two functions agree along $\R$. The negative Laplacian
	of the resulting function is supported on $\R$, with density
	equal to the original upward derivative minus the new upward
	derivative.
	
	In $V$, extend the data of $X$ on the lifted cut by zero on
	the rest of $\partial V$ and take the harmonic extension.
	It is bounded above by $X$ and agrees with $X$ on the arc,
	so its inward derivative gives a lower bound for the original
	upward derivative after pullback. In the $\Phi$ coordinate
	this extension is a half-plane Poisson integral
	is a half-plane Poisson integral
	(see~\cite[p.~153, Theorem~7.17(b)]{ABR01}).
	The new extension has the same representation with
	$\psi(w)=e^{\mu w}$ in place of $\Phi(w)$. For either map,
	the Poisson integral at $w$ has kernel
	$\pi^{-1}\Ima(\psi'(t)/(\psi(t)-\psi(w)))$.
	Subtract the two kernels before taking the upward derivative.
	The term
	$\psi'(t)/(\psi(t)-\psi(w))-1/(t-w)$
	is regular at $t=w$ and real for $t,w\in\R$.
	Thus the common singular part cancels. Off the diagonal the
	derivative of each kernel is
	$\psi'(s)\psi'(t)/(\pi(\psi(t)-\psi(s))^2)$.
	On the complement of any neighborhood of $s$ the derivative
	is dominated locally in $w$ by a constant times the boundary
	kernel. By \eqref{cut:Ykernel} and \eqref{cut:jumpkernels},
	the difference of the derivatives is therefore
	$(DE)(s)=\int_\R D(s,t)E(t)\dd t$.
	
	The Green function of $\alpha-\pi<\Ima w<H$, restricted to
	two points on the cut and divided by $2\pi$, is $\Gamma$ in
	\eqref{cut:jumpkernels}. Subtract from the piecewise harmonic
	function the contribution of the bottom pole and the Green
	potential of $DE$. The difference is superharmonic, has zero
	boundary values after the pole cancels, and tends to zero at
	both ends by \eqref{hand:split} and the decay of $D$.
	The minimum principle, restricted to the real axis after
	the comparison, proves \eqref{cut:jump}.
\end{proof}

\section{Comparison with a strip of constant width}\label{sec:strip}

The choice of $H$ in \eqref{cut:height} gives the identity
\begin{equation}\label{cut:heightid}
	Q(0)=k\cot\eta,\qquad
	\mu^2=k^2+Q(0)^2,\qquad \frac d\mu=\frac Hh\le\frac\pi2 .
\end{equation}
The negative part of the correction in \eqref{cut:jump} can
arise only through the part of $q$ above $\mu^2$. We bound
its contribution by the difference between the two sides of
the Poisson comparison in \eqref{hand:poisson}.

\subsection{The cost of increasing the potential}
Write $Y_0=Y_{\mu^2}$. For $s<x<t$ put
\begin{equation}\label{cut:K}
	K(s,x,t)=\frac{Y_0(s,x)Y_0(x,t)}{2\pi Y_0(s,t)^3}.
\end{equation}
Extend $K$ by symmetry in $s,t$ and set $K=0$ if $x$ is
outside the interval between $s$ and $t$. For $u=(q-\mu^2)_+$
we claim
\begin{equation}\label{var}
	D(s,t)\ge-\int_\R K(s,x,t)u(x)\dd x,\qquad
	\int_\R K(s,x,t)\dd t=\frac{\exp(-\mu|s-x|)}{4\pi}\quad(s\ne x).
\end{equation}
For the first inequality increase $q$ to $\mu^2+u$, which increases
$Y_q$. Along $\widetilde q=\mu^2+\tau u$, variation of constants gives
\begin{equation}\label{cut:variation}
	\partial_\tau\log Y_{\widetilde q}(s,t)=\frac14\int_s^t
	\frac{Y_{\widetilde q}(s,x)Y_{\widetilde q}(x,t)}{Y_{\widetilde q}(s,t)}u(x)\dd x\qquad (s<t).
\end{equation}
The quotient in \eqref{cut:variation} is the diagonal Green
function of $-\partial_x^2+\widetilde q/4$ on $(s,t)$ with
zero boundary values. The maximum principle shows that it
decreases as $\widetilde q$ increases. Since
$\partial_\tau Y_{\widetilde q}^{-2}
=-2Y_{\widetilde q}^{-2}\partial_\tau\log Y_{\widetilde q}$,
the derivative is bounded below by its value at $\tau=0$.
Integration over $0\le\tau\le1$ gives the first inequality
in \eqref{var}, with $K$ as in \eqref{cut:K}.

For $s<x<b_1$, differentiation with respect to $b_1$ gives
\begin{equation}\label{cut:primitive}
	\int_x^{b_1}K(s,x,t)\dd t
	=\frac{Y_0(x,b_1)^2}{4\pi Y_0(s,b_1)^2}.
\end{equation}
Let $b_1\to\infty$ in \eqref{cut:primitive} and use
\eqref{cut:Ykernel}. Symmetry gives the case $x<s$.

We keep the maximum $a_*$ only on the central arc. Put
\begin{equation}\label{cut:N}
	\chi=\mathbf 1_{[-Lh,Lh]},\qquad
	m_1=\tfrac12(1+\chi)Q,\qquad
	N=a_{\Sigma}+\chi a_*-m_1,\qquad 3/4\le L\le2.
\end{equation}
On the arc, $N=a_{\Sigma}+a_*-Q\ge0$ by \eqref{hand:poisson}.
Outside the arc, $N=a_{\Sigma}-Q/2\ge0$ since $a_*\le a_{\Sigma}$.
We claim that
\begin{equation}\label{excess}
	u\le 3\mu N .
\end{equation}
Write $X_1=\sqrt{q-k^2}$. By \eqref{cut:heightid} we need
only treat $X_1>Q(0)$, when $u=X_1^2-Q(0)^2$.

\noindent\textbf{Case I: $|x|\le Lh$.}\enspace
By \eqref{hand:potential} and \eqref{cut:N},
$N\ge X_1-Q(0)$. Since $X_1+Q(0)\le d+\mu<3\mu$,
factoring the difference of squares proves \eqref{excess}.

\noindent\textbf{Case II: $|x|>Lh$.}\enspace
The formula for $Q$ in \eqref{cut:Q} gives
\begin{equation}\label{cut:Qdecay}
	\frac{Q(x)}{Q(0)}\le\frac1{1+(x/h)^2}
	\le\frac{1}{1+L^2}\le\frac{16}{25},
\end{equation}
because $\cosh(kx)-1\ge (x/h)^2(1-\cos(kh))$.
Also $X_1^2\le3a_{\Sigma}^2$ by \eqref{hand:potential}. Hence
$N\ge X_1/\sqrt3-8Q(0)/25$. Completing the square gives
\[
1-t^2\le1.9(1/\sqrt3-8t/25)\qquad(0\le t\le1).
\]
Taking $t=Q(0)/X_1$ gives $u\le1.9X_1N\le1.9dN<3\mu N$
when $N>0$, as required.

\subsection{Absorbing the error}
Set $v=\Gamma*m_1$. Since $m_1\le Q$ and both $\Gamma$ and
$Q$ are even and decreasing on $(0,\infty)$, the convolution
is bounded by $(\Gamma*Q)(0)$. One can see this by writing
both kernels as integrals of indicators of centered intervals.
We use
\begin{equation}\label{cut:majorants}
	\Gamma(x)\le\frac1{4\pi}\log(1+4H^2/x^2),\qquad
	Q(x)\le\frac{2h}{h^2+x^2}.
\end{equation}
For $\Gamma$ use $\sin(\lambda H)\le\lambda H$ and
$\sinh t\ge t$ for $t\ge0$. For $Q$ use
$\cosh(kx)\ge1+k^2x^2/2$, $\sin(kh)\le kh$ and
$kh\cot(kh/2)\le2$. To integrate \eqref{cut:majorants} we use
\begin{equation}\label{poisson:log}
	\int_{\R}\frac{y}{\pi(t^2+y^2)}
	\log\frac{t^2+v_2^2}{t^2+v_1^2}\dd t
	=2\log\frac{y+v_2}{y+v_1}\qquad (y>0,\ 0\le v_1<v_2).
\end{equation}
For $v_1>0$, apply the half-plane Poisson formula
(see~\cite[p.~148, Theorem~7.5]{ABR01}) at $iy$ to the bounded
harmonic function $2\log|(z+iv_2)/(z+iv_1)|$. Monotone convergence
gives the case $v_1=0$. Taking $y=h$, $v_1=0$ and $v_2=2H$ in
\eqref{poisson:log}, we obtain
\begin{equation}\label{cut:vmax}
	\|v\|_\infty\le\log(1+2H/h)\le\log(1+\pi).
\end{equation}

For the convolution with $E$, the second inequality in
\eqref{cut:pointwise} gives
\begin{equation}\label{cut:expE}
	\int_\R\exp(-\mu|s-x|)E(s)\dd s\le \frac{64}{23\mu}E(x).
\end{equation}
Indeed, integrate $E''(s)e^{-\mu|s-x|}$ twice by parts
on either side of $x$. The jump in the derivative of the
exponential contributes $-2\mu E(x)$, so
\[
\left(\mu^2-\frac9{32}\mu^2\right)
\int_\R e^{-\mu|s-x|}E(s)\dd s\le2\mu E(x).
\]
The end terms vanish by \eqref{hand:split} and
$|B_h'|\le(l/\sin\eta)B_h$. Now apply \eqref{var},
\eqref{excess}, \eqref{cut:vmax} and \eqref{cut:expE}
in that order. Symmetry of $K$ gives
\begin{equation}\label{cut:DEcost}
	-\int_\R v\,DE
	\le \frac{3\mu\log(1+\pi)}{4\pi}
	\int_\R N(x)\int_\R\exp(-\mu|s-x|)E(s)\dd s\,\dd x
	\le \int_\R EN,
\end{equation}
since $48\log(1+\pi)<23\pi$. Multiply \eqref{cut:jump} by
$m_1$ and integrate. The identity
$\int_\R m_1(\Gamma*DE)=\int_\R v\,DE$ and \eqref{cut:DEcost}
give
\begin{equation}\label{absorb}
	\int_\R m_1 e_H\le \int_\R E(a_{\Sigma}+\chi a_*)\le 2\pi(S(r)+2L\kappa X_r).
\end{equation}
Here we used $m_1+N=a_{\Sigma}+\chi a_*$ from \eqref{cut:N}, then
\eqref{hand:poisson} for the sum and \eqref{cut:pointwise}
for the maximum. If $\chi\equiv1$, only Case~I of the proof
of \eqref{excess} is needed. With $m_1=Q$ and $a_*\le a_{\Sigma}$,
\eqref{cut:DEcost} gives
\begin{equation}\label{cut:whole}
	\int_\R Q e_H\le2\int_\R Ea_{\Sigma}\le4\pi S(r).
\end{equation}

\subsection{The lower bound for the mass outside the cut}
\begin{proof}[Proof of Proposition~\ref{circle}]
	\noindent\textbf{Step 1: Evaluate the Poisson integrals.}\enspace
	Substituting $\tanh(kx/2)$ in \eqref{cut:Q} and using \eqref{cut:Phi} gives
	\begin{equation}\label{cut:Qmass}
		\int_\R Q=2\pi\xi,\qquad
		\int_{-Lh}^{Lh}Q=2\pi\xi\Phi_L,\qquad
		\int_\R Qe_\alpha=2\pi .
	\end{equation}
	The third equality follows from the lower-edge version of
	\eqref{strip:kernel}. The function $\Rea(2/Z-1)$ has trace
	$e_\alpha$ on the cut, vanishes on the upper edge and takes
	the value one at $ih$.
	
	On the strip $\alpha-\pi<\Ima w<H$ the two Poisson kernels
	whose traces are $e_\alpha$ and $e_H$ have the same bottom
	pole. Their difference has zero lower data and upper data
	\[
	\frac{2a\sin(\alpha-H)}{\cosh x+\cos(\alpha-H)} .
	\]
	The upper data and the strip kernel are even and decreasing
	in $|x|$. Thus the difference on the cut is largest at $0$.
	By \eqref{cut:ev} and \eqref{cut:Qmass},
	\begin{equation}\label{cut:massI}
		\frac1{2\pi}\int_\R Qe_H
		\ge 1-\xi\big(e_\alpha(0)-e_H(0)\big)=I(r).
	\end{equation}
	The fraction of $Qe_H$ on the central arc is at least the
	fraction $\Phi_L$ of $Q$ there, since $e_H$ decreases with
	$|x|$. Combining \eqref{cut:massI} with \eqref{absorb} and
	\eqref{cut:whole} proves \eqref{hand:cutbound}.
	Alternatively, on $|x|>Lh$ we have $e_H(x)\le e_H(Lh)$.
	Thus $\int_\R m_1e_H$ differs from $\int_\R Qe_H$ by at
	most $\pi\xi(1-\Phi_L)e_H(Lh)$, proving \eqref{weightedcut}.
	
	\par\medskip
	\noindent\textbf{Step 2: Bound $1-I(r)$ by the first term of a partial fraction expansion.}\enspace
	Put $x=\xi$, $c=\cos(\pi x/2)=H/\alpha$, $v=\alpha/2$,
	$B=\lambda^2c$, $s=(2+x)^{-2}$ and $t=c^2/(1+x+c)^2$.
	By \eqref{cut:s1} and \eqref{cut:height},
	$\lambda=(2+x)/(1+x+c)$, $t\le s$ and
	\begin{equation}\label{cut:Bdiff}
		1-B=\frac{(1-c)((1+x)^2-c)}{(1+x+c)^2}\ge0 .
	\end{equation}
	As $\tan\alpha=\cot(vx)$, the partial fractions of the tangent give
	\begin{equation}\label{cut:tangent}
		1-I=\frac{f(v)-B f(\lambda cv)}{f(vx)},\qquad
		f(y)=\frac{\tan y}{y}=\frac8{\pi^2}\sum_{j=0}^{\infty}\frac1{(2j+1)^2-4y^2/\pi^2}.
	\end{equation}
	By \eqref{cut:tangent}, $1-I$ is the weighted mean, over
	$a=(2j+1)^2$ with $j\ge0$, of
	\begin{equation}\label{cut:Ra}
		R_a=(a-x^2s)\left(\frac1{a-s}-\frac B{a-t}\right)
		=1-B+\frac{(1-B)(1-x^2)s}{a-s}
		+\frac{B(s-t)(a-x^2s)}{(a-s)(a-t)}
	\end{equation}
	with weights proportional to $(a-x^2s)^{-1}$. In
	\eqref{cut:Ra}, expand $(a-x^2s)/(a-s)=1+(1-x^2)s/(a-s)$.
	It follows that $R_a-(1-B)$ has a power series in $1/a$
	with nonnegative coefficients and zero constant term.
	For $a\ge9$ we therefore have
	$R_a\le1-B+(R_1-1+B)/9$. The normalized weight at $a=1$
	is at most $(9/8)/(9/8+\pi^2/8-1)<0.83$ since $x^2s\le1/9$.
	As $0.83+0.17/9<0.85$, we conclude that
	\begin{equation}\label{cut:Rfirst}
		1-I\le 0.85R_1+0.15(1-B),\qquad
		R_1=\frac{4(1+x)(1-c)}{(3+x)(1+x+2c)} .
	\end{equation}
	
	\par\medskip
	\noindent\textbf{Step 3: Retain the remainder in the polynomial bound.}\enspace
	For fixed $x$, both $R_1$ in \eqref{cut:Rfirst} and $1-B$
	in \eqref{cut:Bdiff} decrease with $c$. By Euler's product
	for the cosine, $(1-x^2)/c$ has a power series in $x^2$ with
	nonnegative coefficients. Its linear coefficient is
	$\pi^2/8-1<0.234$. The coefficients from the quadratic term
	onward sum to $4/\pi-\pi^2/8<0.040$. Thus
	$c\ge(1-x^2)/(1+ax^2)$ with $a=0.234+0.040x^2$, and also
	with $a=0.28$. Use the first choice for $R_1$ and the
	second for $1-B$ to obtain
	\begin{equation}\label{cut:rational}
		\begin{aligned}
			R_1/x^2&\le\frac{4(1+a)}{(3+x)(3-2x+ax^2)}
			\le 0.55+0.17x+0.28x^2,\\
			(1-B)/x^3&\le\frac{1.28(2+0.28x(1+x))}{(1+x)(2-x+0.28x^2)^2}
			\le 0.64+0.36x.
		\end{aligned}
	\end{equation}
	For each row of \eqref{cut:rational}, multiply the polynomial
	on the right by the denominator of the fraction and subtract
	the numerator. In the first row the difference divided by $1-x$
	has coefficients, in ascending order,
	\[
	0.014,\quad -0.106,\quad 1.0301,\quad 0.09814,\quad -0.15952,\quad -0.0516,\quad -0.0112 ,
	\]
	so it is at least $0.014-0.106x+0.905x^2>0$. In the second
	row the difference divided by $x(1-x)$ has coefficients
	$1.0816,-0.48,-0.1584,0.094976,-0.028224$ and is at least
	$1.08-0.64x$. The first and second denominators in
	\eqref{cut:rational} are at most $9-3x$ and $4$, respectively.
	Substituting the two remainders into \eqref{cut:Rfirst}
	and cancelling $x^2(1-x)$ reduces \eqref{profile} to
	\begin{equation}\label{cut:remainder}
		0.0025+0.002x+0.85\frac{0.014-0.106x+0.905x^2}{9-3x}
		+0.15x^2\frac{1.08-0.64x}{4}\ge0.12x^2 .
	\end{equation}
	Multiplying the left side minus the right side of
	\eqref{cut:remainder} by $9-3x$ gives
	$0.0344-0.0796x+0.04775x^2+0.0225x^3+0.072x^4$, positive since the
	quadratic part has negative discriminant.
\end{proof}

\subsection{Allowing an error near the middle of the cut}
In \eqref{cut:heightid} the constant $Q(0)^2$ bounds $Q(x)^2$
on the whole line. Replacing it by $\theta Q(0)^2$ with
$0<\theta<1$ increases the comparison height. We then need
a separate term only where $Q(x)^2>\theta Q(0)^2$.
In this subsection put $x=\xi$ and
\begin{equation}\label{cut:widerpars}
	a=\cos\eta,\qquad v=\frac{\sin\eta}{1-x}\sqrt{x(2-x)},\qquad
	b=\sqrt{1-(1-\theta)a^2},\qquad H'=H/b
	\qquad (0<\theta<1).
\end{equation}
Here $a=Q(0)/\mu$, $v=\sqrt{d^2-k^2}/\mu$ and $k^2+\theta
Q(0)^2=b^2\mu^2$. Write $\lambda'=\pi/(\pi-\alpha+H')$, $I'$ for $I$ in
\eqref{profile} with $H',\lambda'$ in place of $H,\lambda$, and
\begin{equation}\label{cut:Vwide}
	V=a\log\left(1+\frac{\pi}{b}\frac{\sin(\lambda'H')}{\lambda'H'}\right).
\end{equation}
Assume $b^2>9/32$ and choose $C$ such that
\begin{equation}\label{widercost}
	\frac C{\sqrt3}-1\ge\frac{C^2}{16\theta(1+L^2)^2},\qquad
	\max(v+a,Cv)V\le2\pi b\left(1-\frac9{32b^2}\right).
\end{equation}
Under \eqref{widercost}, the comparison \eqref{absorb} becomes
\begin{equation}\label{cut:widebound}
	\frac1{2\pi}\int_\R m_1e_{H'}\le S(r)+2L\kappa X_r+R ,
\end{equation}
where
\begin{equation}\label{wider}
	R=\frac{(2/r-1) V a^2}{2\pi^2 b}
	\left(\arctan t+\frac t{1+t^2}-2\theta t\right),\qquad
	t=\sqrt{\theta^{-1/2}-1}.
\end{equation}
Consequently \eqref{hand:cutbound} and \eqref{weightedcut}
hold with $I'$ and $e_{H'}$ in place of $I$ and $e_H$ and
with $R$ subtracted from the two lower bounds involving $L$.
Taking $\chi\equiv1$ gives $S(r)\ge(I'-R)/2$.

\begin{proof}[Proof of \eqref{cut:widebound}]
	Since $h<H'<\alpha$ by \eqref{cut:widerpars}, we may use
	\eqref{cut:jump} and \eqref{var} with $H',b\mu$ in place
	of $H,\mu$. Denote the resulting Green kernel by $\Gamma_{H'}$.
	To prove $\|\Gamma_{H'}*m_1\|_\infty\le V$ with $V$ from
	\eqref{cut:Vwide}, use
	\[
	\Gamma_{H'}(s)\le \frac1{4\pi}\log\left(1+
	\frac{4\sin^2(\lambda'H')}{(\lambda' s)^2}\right),\qquad
	Q(s)\le \frac{Q(0)}{1+\mu^2s^2/4},
	\]
	and apply \eqref{poisson:log} with $y=2/\mu$, $v_1=0$ and
	$v_2=2\sin(\lambda'H')/\lambda'$. We have the pointwise estimate
	\begin{equation}\label{cut:wideP}
		(q-b^2\mu^2)_+\le \mu\max(v+a,Cv)N+(Q^2-\theta Q(0)^2)_+ .
	\end{equation}
	For $|x|\le Lh$, use $\sqrt{q-k^2}\le Q+N$ from
	\eqref{hand:potential} and \eqref{cut:N}. Factoring the
	difference $q-k^2-Q^2$ gives the coefficient $\mu(v+a)$.
	For $|x|>Lh$, write $X=\sqrt{q-k^2}$. By \eqref{cut:Qdecay},
	$N\ge X/\sqrt3-Q(0)/(2(1+L^2))$. The first condition in
	\eqref{widercost} makes the quadratic
	\[
	(C/\sqrt3-1)X^2-\frac{CQ(0)}{2(1+L^2)}X+\theta Q(0)^2
	\]
	nonnegative. Hence $X^2-\theta Q(0)^2\le CXN\le Cv\mu N$,
	which proves \eqref{cut:wideP}.
	
	The integration by parts in \eqref{cut:expE}, now with
	exponential rate $b\mu$, gives
	\[
	\int_\R e^{-b\mu|s-x|}E(s)\dd s
	\le\frac{2E(x)}{b\mu(1-9/(32b^2))}.
	\]
	Thus the $N$ term of \eqref{cut:wideP} contributes at most
	\begin{equation}\label{cut:wideerror}
		\frac{\max(v+a,Cv)V}{2\pi b(1-9/(32b^2))}\int_\R EN
		\le\int_\R EN
	\end{equation}
	by the second condition of \eqref{widercost}. For the remaining
	term, use $E\le e_\alpha(0)=2/r-1$ in \eqref{var}. After division
	by $2\pi$, its contribution is at most
	\[
	\frac{(2/r-1)V}{4\pi^2 b\mu}\int_\R(Q^2-\theta Q(0)^2)_+
	\le \frac{(2/r-1)V a^2}{2\pi^2 b}
	\int_{-t}^{t}\big((1+w^2)^{-2}-\theta\big)\dd w=R
	\]
	by the substitution $w=\mu s/2$. This proves \eqref{cut:widebound}.
\end{proof}

\subsection{An estimate using the curvature of the Poisson kernels}
The pointwise estimate \eqref{cut:maxpoint} used the full
strip rate $d$. We can use the smaller rate $\mu$ if we
retain a term involving $N$. Keep $a,v,b$ from
\eqref{cut:widerpars} and $V$ from \eqref{cut:Vwide}.
Assume $0<\theta\le3/4$ and $b^2>9/32$. Put
\begin{equation}\label{cut:kappa1}
	D_1=d/\mu,\qquad
	\kappa_1=\frac{8}{3\pi D_1}
	+D_1\left(\kappa-\frac8{3\pi}\right).
\end{equation}
We have $\kappa_1\le\kappa$ because $1\le D_1\le\pi/2$
and $\kappa\le1$. For a constant $C$ satisfying the first
condition in \eqref{widercost}, put
\begin{equation}\label{cut:C12}
	C_1=\max\{2v/\sqrt3+a,\ 4Cv/3\},\qquad
	C_2=\frac{\max(v+a,Cv)V}{2\pi b(1-9/(32b^2))}.
\end{equation}
In particular $C\ge\sqrt3$, and $C_2$ is the coefficient of
$\int_\R EN$ in \eqref{cut:wideerror}.
\begin{lem}\label{ricci}
	Suppose $J$ satisfies
	\begin{equation}\label{cut:Jbound}
		\int_{-Lh}^{Lh}e^{-\mu|x-y|}\dd x\le\frac{2J}{\mu e_h(0)}e_h(y)\qquad(y\in\R).
	\end{equation}
	Suppose $X_r\le X$ and
	\begin{equation}\label{cut:budget}
		C_2+C_1D_1XJ/e_h(0)\le1 .
	\end{equation}
	Then \eqref{cut:widebound} holds with $\kappa X_r$ replaced by
	$\kappa_1 X$.
\end{lem}
\begin{proof}
	\par\medskip
	\noindent\textbf{Step 1: Control the curvature by the Poisson excess.}\enspace
	Put $P=(q+a_*^2-\mu^2)_+$. We claim that
	\begin{equation}\label{cut:curvature}
		P\le C_1\mu N .
	\end{equation}
	Write $X_1=\sqrt{q-k^2}$ and $Y=\sqrt{X_1^2+a_*^2}$.
	By \eqref{hand:potential},
	\begin{equation}\label{cut:Ybound}
		3a_*^2\le X_1^2,\qquad Y\le a_{\Sigma}+a_*,\qquad Y\le2v\mu/\sqrt3 .
	\end{equation}
	Indeed, $Y^2\le a_{\Sigma}^2+2a_*a_{\Sigma}+a_*^2$, and the first inequality
	in \eqref{cut:Ybound} gives $Y^2\le4X_1^2/3\le4v^2\mu^2/3$.
	Since $P=(Y^2-Q(0)^2)_+$, assume $Y>Q(0)$. For $|x|\le Lh$,
	$Y-Q(0)\le N$ and $Y+Q(0)\le(2v/\sqrt3+a)\mu$.
	Outside the arc, \eqref{cut:Qdecay} and $Y\le2a_{\Sigma}$ imply
	$N\ge Y/2-Q(0)/(2(1+L^2))$. Put $s=Q(0)/Y<1$. Then
	\begin{equation}\label{cut:outsideP}
		1-s^2\le\frac C{\sqrt3}\left(1-\frac{s}{1+L^2}\right)
	\end{equation}
	by completing the square and using $16\theta\le12$ in
	\eqref{widercost}. Multiplying \eqref{cut:outsideP} by $Y^2$
	gives $P\le2CYN/\sqrt3\le(4Cv/3)\mu N$.
	This proves \eqref{cut:curvature} with $C_1$ from \eqref{cut:C12}.
	
	\par\medskip
	\noindent\textbf{Step 2: Compare $a_i$ with a translated strip kernel.}\enspace
	Let $\Phi_i$ be the upper half-plane coordinate of $\zeta_i$
	under the map defining $\Phi$. Since
	$a_i(x)=2\Phi'(x)\Ima\Phi_i/|\Phi(x)-\Phi_i|^2$, we have
	\begin{equation}\label{cut:loga}
		(\log a_i)''=\tfrac12\big((\log a_i)'^2-q-a_i^2\big).
	\end{equation}
	Indeed, a primitive of $a_i$ is twice the argument of
	$\Phi-\Phi_i$. The tangent of half the primitive is a fractional
	linear function of $\Phi$. The Schwarzian chain rule~\cite[formula~(1.13.21)]{NIS26}
therefore gives \eqref{cut:loga}. For fixed $x$, put
	\[
	f(t)=\tfrac12\log\frac{a_i(x+t)a_i(x-t)}{a_i(x)^2},\qquad
	f_0(t)=-2\log\cosh(\mu t/2).
	\]
	Write $u=f-f_0$. Averaging \eqref{cut:loga} at $x+t$ and $x-t$
	and using the quadratic mean inequality gives
	$f''\ge (f'^2-\mu^2)/2-(P(x+t)+P(x-t))/4$.
	Since $f_0''=(f_0'^2-\mu^2)/2$, we have $u(0)=u'(0)=0$ and
	\[
	u''\ge f_0'u'-\tfrac14(P(x+t)+P(x-t)).
	\]
	Multiply by $\cosh^2(\mu t/2)$ and integrate twice. For $t>0$ this gives
	\begin{equation}\label{cut:ucompare}
		u(t)\ge-\frac1{2\mu}\int_{-t}^{t}P(x+s)\cosh^2(\mu s/2)
		\big(\tanh(\mu t/2)-\tanh(\mu |s|/2)\big)\dd s .
	\end{equation}
	
	Write $\theta_x=\theta(x)$ from \eqref{cut:theta}. Repeat the
	geometric mean comparison \eqref{cut:Bratio}--\eqref{cut:Epair}
	with $z=\mu t/2$. Since $2l/\mu=\sin\eta\le1$,
	$\cosh(lt)-1\le(2l/\mu)^2(\cosh z-1)$. Hence
	\begin{equation}\label{cut:W}
		\sqrt{E(x+t)E(x-t)}\ge E(x)W(z),\qquad
		W(z)=\frac{1}{1+D_1^2\theta_x(\cosh z-1)} .
	\end{equation}
	Set $I=\int_0^\infty W(z)\cosh^{-2}z\dd z$.
	Using the probability density $4\cosh^{-3}z/\pi$ on $[0,\infty)$
	in Jensen's inequality as in \eqref{cut:pointcost} gives
	\begin{equation}\label{cut:I}
		I\ge\frac{\pi/4}{8/(3\pi)+(1-8/(3\pi))D_1^2\theta_x}.
	\end{equation}
	For $w\ge0$ we also have
	\begin{equation}\label{cut:WI}
		\cosh^2w\int_w^\infty W(z)\frac{\tanh z-\tanh w}{\cosh^2z}\dd z
		\le \tfrac12e^{-2w}I.
	\end{equation}
	To prove \eqref{cut:WI}, substitute
	$\tanh z=\tanh w+(1-\tanh w)s$. The left side becomes
	$e^{-2w}\int_0^1 sW(z(s))\dd s$. Since $z(s)\ge\arctanh s$,
	we may replace $W(z(s))$ by $W(\arctanh s)$. The functions
	$s$ and $W(\arctanh s)$ have opposite monotonicity.
	The integral of their product is therefore at most the product
	of their integrals, namely $I/2$.
	
	\par\medskip
	\noindent\textbf{Step 3: Integrate the error.}\enspace
	Pair $Ea_i$ at $x\pm t$ in \eqref{hand:poisson}, use
	\eqref{cut:W} and bound $e^{u(t)}$ below by $1+u(t)$.
	Insert \eqref{cut:ucompare} and interchange the integrals
	in its nonnegative error term. With $w=\mu|s|/2$,
	\eqref{cut:WI} gives
	\begin{equation}\label{cut:Eacost}
		2\pi X\ge \frac{4I}{\mu}E(x)a_i(x)
		\left(1-\frac1{4\mu}\int_\R e^{-\mu|s|}P(x+s)\dd s\right).
	\end{equation}
	At each $x$ choose an index with $a_i(x)=a_*(x)$.
	Apply $E(x)a_*(x)\le2dX$ from \eqref{cut:maxpoint} only
	in the error term of \eqref{cut:Eacost}. Rearranging gives
	\begin{equation}\label{cut:Earearrange}
		E(x)a_*(x)\le \frac{\pi\mu X}{2I}+
		\frac{d X}{2\mu}\int_\R e^{-\mu|s|}P(x+s)\dd s
	\end{equation}
	For the first term in \eqref{cut:Earearrange}, use
	\eqref{cut:I} and \eqref{cut:thetaavg}. Since $\mu h=\pi/D_1$,
	its integral over $[-Lh,Lh]$ is at most $4\pi L\kappa_1X$.
	For the second, apply \eqref{cut:curvature}, interchange
	the integrals and use \eqref{cut:Jbound} and $e_h\le E$.
	Together they give
	\begin{equation}\label{cut:riccicost}
		\int_{-Lh}^{Lh}Ea_*\le4\pi L\kappa_1 X
		+\frac{C_1D_1 XJ}{e_h(0)}\int_\R EN .
	\end{equation}
	By \eqref{cut:budget}, the sum of the coefficients of
	$\int_\R EN$ in \eqref{cut:riccicost} and \eqref{cut:wideerror}
	is at most one. Substitution in the proof of
	\eqref{cut:widebound} completes the proof.
\end{proof}

To choose $J$ in \eqref{cut:Jbound}, put $z=\mu|y|$,
$z_0=L\pi/D_1$ and $c=\cos\eta$. For $0\le z\le z_0$,
integrating the exponential shows that it suffices to
bound
\[
(1-e^{-z_0}\cosh z)\left(1+\tfrac14(1-c)(\cosh z-1)\right).
\]
Indeed, $\cosh(ly)-1\le(\sin^2\eta/4)(\cosh z-1)$.
For $z\ge z_0$ the integral in \eqref{cut:Jbound} is proportional
to $e^{-z}$, so its ratio to $e_h(y)$ decreases. Put
$\chi_0=(1-c)/4$ and $s=e^{-z_0}$. Maximizing the quadratic
$(1-s-su)(1+\chi_0 u)$ over $u=\cosh z-1\ge0$ gives
\begin{equation}\label{riccij}
	J=1-s+\frac{(\chi_0(1-s)-s)_+^2}{4\chi_0 s}.
\end{equation}

\subsection{Comparison using the angle at the pole}\label{anglecut}

The estimates \eqref{cut:widebound} and \eqref{cut:riccicost}
compare $q$ with a constant. To retain the variation of $Q$,
we now compare $q$ with $k^2+Q^2$. Write
\begin{equation}\label{cut:anglepars}
	B=\pi\xi,\qquad v(t)=\frac12\log\frac{\cosh t+\cos\alpha}{\cosh t-\cos h},
	\qquad
	R_0=\frac1{B^2}\log\frac{B}{\sin B}\log\frac{k\sin b}{\sin B},
\end{equation}
where $b=\pi-2\alpha$. In particular $v(0)=-\log(1-r)$,
since $1-\cos h=(1+\cos\alpha)(1-r)^2$.
Let $\Gamma_\alpha$ be the kernel in \eqref{cut:jumpkernels}
with $H=\alpha$ and $\lambda=1$. Then
\begin{equation}\label{avv}
	\Gamma_\alpha*Q=v,\qquad
	\frac1{2\pi}\int_\R Qv=\log\frac{k\sin b}{\sin B}.
\end{equation}
To prove the first identity in \eqref{avv}, take the Green
function of $\alpha-\pi<\Ima w<\alpha$ with pole at $0$.
Its trace on the cut is $2\pi\Gamma_\alpha$, and its value at
$t+ih$ is $v(t)$ by the exponential map. The Poisson formula
on $0<\Ima w<\alpha$ gives the convolution. To justify the
formula at the logarithmic singularity, move the pole just below
the cut and pass to the limit by dominated convergence.

By symmetry, $v$ is also the trace of the full-strip Green
function with pole $ih$. Its harmonic extension above the cut
is the full-strip Green function minus the Green function of
the upper strip with the same pole. The logarithmic singularities
cancel at $ih$. The conformal radii there are $2\sin b$ and
$2\sin(kh)/k$, respectively. Taking the logarithm of their
ratio gives the second identity in \eqref{avv}.

Set $\widetilde q=k^2+Q^2$ and let $D_\alpha$ be $D$ with $\mu=k$. Write
$D^0$ for this kernel with $q$ changed to $\widetilde q$. Introduce the
angle
\begin{equation}\label{cut:angle}
	\Theta(t)=\int_0^t Q(s)\dd s,\qquad -B<\Theta(t)<B .
\end{equation}
Up to an additive constant, $\Theta$ is the argument of the
Blaschke factor of $e^{kt}$ with zero $e^{ikh}$ in the upper
half-plane. Equivalently, integrating \eqref{cut:Q} gives
\begin{equation}\label{cut:Qangle}
	\Theta(t)=2\arctan\big(\cot\eta\,\tanh(kt/2)\big),\qquad
	Q(t)=k\,\frac{\cos\Theta(t)-\cos B}{\sin B}.
\end{equation}
The Schwarzian chain rule~\cite[formula~(1.13.21)]{NIS26} gives
$-2\mathfrak S\Theta=k^2+Q^2=\widetilde q$.
Using \eqref{cut:Ykernel} with $\Phi$ replaced by $\Theta$
gives
\begin{equation}\label{cut:Dzero}
	Y_{\widetilde q}(s,t)=\frac{|\Theta(t)-\Theta(s)|}{\sqrt{Q(s)Q(t)}},\qquad
	-D^0(s,t)=\frac{Q(s)Q(t)}{4\pi}
	g(\Theta(s)-\Theta(t)),\quad
	g(u)=\csc^2(u/2)-4/u^2.
\end{equation}
For $Y_{k^2}$, use $\tan(\Theta/2)$ instead of $\Theta$.
The numerator in \eqref{cut:Dzero} then becomes
$2|\sin((\Theta(t)-\Theta(s))/2)|$. The singularity of $g$
at zero is removable, with $g(0)=1/3$. The partial fraction
expansion of $\csc^2$ gives
\[
g(u)=4\sum_{j=1}^{\infty}
\left(\frac1{(2\pi j-u)^2}+\frac1{(2\pi j+u)^2}\right),
\]
so $g$ is even, positive and convex for $|u|<2\pi$.

We have
\begin{equation}\label{angerr}
	-\frac1{2\pi}\int_\R vD^0 E\le R_0 .
\end{equation}
Since $-D^0\ge0$ by \eqref{cut:Dzero}, first increase $E$
to $e_\alpha$. Change variables by $u=\Theta(s)$ and
$w=\Theta(t)$. Integrating $g(u-w)$ against either of the
even weights $v$ and $e_\alpha$ gives an even convex function
of the other variable. It increases with the absolute value
of that variable, whereas the remaining weight decreases.
Replacing the remaining weight by its mean therefore increases
the upper bound. Apply the argument once for each weight.
By \eqref{avv} and \eqref{cut:Qmass}, their means in angle
coordinates are $(\pi/B)\log(k\sin b/\sin B)$ and $\pi/B$,
respectively. Finally,
\[
\int_{-B}^B\int_{-B}^B g(u-w)\dd u\dd w=8\log(B/\sin B)
\]
as follows by integrating $g(u)=4(\log(u/(2\sin(u/2))))''$
twice. Substitution gives \eqref{angerr} with $R_0$ as
in \eqref{cut:anglepars}.

\par\medskip
\noindent\textbf{Step 1: Estimate the variation from $k^2+Q^2$.}\enspace
Define $K_{\widetilde q}$ by \eqref{cut:K} with $Y_{\widetilde q}$
in place of $Y_0$. Applying \eqref{cut:variation} with
initial potential $\widetilde q$ yields
\begin{equation}\label{cut:change}
	D_\alpha(s,t)\ge D^0(s,t)-\int_\R K_{\widetilde q}(s,x,t)(q(x)-\widetilde q(x))_+\dd x .
\end{equation}
The diagonal Green function comparison used in
\eqref{cut:variation} gives $K_{\widetilde q}\le K_{k^2}$,
since $\widetilde q\ge k^2$. Retain $N$ from \eqref{cut:N}
and define
\begin{equation}\label{cut:calR}
	\mathcal R(x)=\frac{2\pi k}{v(0)E(x)}
	\iint_{\R^2}v(s)E(t)K_{\widetilde q}(s,x,t)\dd s\dd t .
\end{equation}
Suppose $(q-\widetilde q)_+\le \mu C(x)N$. Integrating
the error in \eqref{cut:change} against $v(s)E(t)$ and
using \eqref{cut:calR} bounds the contribution by
\begin{equation}\label{cut:angcost}
	\int_\R C_2(x)EN,\qquad
	C_2(x)=\frac{v(0)C(x)}{2\pi\sin\eta}\,\mathcal R(x).
\end{equation}
If $C_2(x)\le1$ on $\R$, we obtain
\begin{equation}\label{anglebound}
	S(r)+2L\kappa X_r\ge
	1-R_0-\frac1{4\pi}\int_{|t|>Lh} Q(t)e_\alpha(t)\dd t .
\end{equation}
Indeed, Lemma~\ref{jump} also holds for $H=\alpha$ by the
same proof. Integrate it against $m_1$. Since
$0\le\Gamma_\alpha*m_1\le v$ and $D^0\le0$, the bounds
\eqref{angerr}, \eqref{cut:change} and \eqref{cut:angcost} give
\begin{equation}\label{cut:angpre}
	\int_\R m_1e_\alpha
	\le\int_\R E(a_{\Sigma}+\chi a_*)+2\pi R_0
	-\int_\R(1-C_2)EN .
\end{equation}
Use \eqref{cut:Qmass} for the left side, \eqref{hand:poisson}
for $\int_\R Ea_{\Sigma}$ and \eqref{cut:pointwise} for the central arc.
This proves \eqref{anglebound}.

If $C_2\le1-\epsilon$ everywhere and $X_r\le X$, we may use
\eqref{cut:riccicost} with any weight $\rho\in[0,1]$ satisfying
\begin{equation}\label{cut:blend}
	\rho C_1D_1 X J/e_h(0)\le\epsilon .
\end{equation}
In fact, bound $\int_{-Lh}^{Lh}Ea_*$ in \eqref{cut:angpre}
by the convex combination of \eqref{cut:pointwise} and
\eqref{cut:riccicost} with weights $1-\rho$ and $\rho$.
Condition \eqref{cut:blend} permits the replacement of
$\kappa X_r$ in \eqref{anglebound} by
$((1-\rho)\kappa+\rho\kappa_1)X$. The proof of
\eqref{cut:curvature} uses only the first condition in
\eqref{widercost} with $\theta=3/4$.

For $|x|\le Lh$, we may take $C(x)=v_1+Q(x)/\mu\le v_1+a$,
where
\begin{equation}\label{cut:v1}
	v_1=(d^2-k^2)^{1/2}/\mu,\qquad a=\cos\eta .
\end{equation}
Outside this interval we can take
\begin{equation}\label{angC}
	C=\frac{v_1^2-z^2}{v_1/\sqrt3-z/2},
	\qquad z=\min\left(\frac{a}{1+L^2+L^4\sin^2\eta/3},\frac{v_1}{\sqrt3}\right).
\end{equation}
To verify both choices, write $U=\sqrt{q-k^2}/\mu$ and
$Z=Q(x)/\mu$. It suffices to consider $U>Z$, with $U\le v_1$.
On the central arc $N/\mu\ge U-Z$. Outside the arc,
\eqref{hand:potential} and the terms through order four in
the series for $\cosh$ give
\begin{equation}\label{cut:outside}
	\frac N\mu\ge\frac{U}{\sqrt3}-\frac Z2,\qquad
	Z\le\frac{a}{1+L^2+L^4\sin^2\eta/3}.
\end{equation}
For fixed $Z$, the quotient
$(U^2-Z^2)/(U/\sqrt3-Z/2)$ increases for $U\ge Z$.
At $U=v_1$ the maximum over $0\le Z\le v_1$ occurs at
$Z=v_1/\sqrt3$. This proves \eqref{angC}.

\par\medskip
\noindent\textbf{Step 2: Bound the convolution uniformly.}\enspace
We give the convolution estimate for all three ranges of $\xi$
needed in the angular comparison. If $\xi$ does not exceed
the entry in the first column of \eqref{cut:super}, use the
corresponding constant $M$ in
\begin{equation}\label{cut:conv}
	\frac{k}{2}\int_\R e^{-k|x-t|}E(t)\dd t\le M E(x),
	\qquad \mathcal R(x)\le M.
\end{equation}
The second inequality follows from the first by \eqref{var}
with $\mu=k$, since $v\le v(0)$ and $K_{\widetilde q}\le K_{k^2}$.
For the first, rescale \eqref{hand:split} by $l=k/2$.
The two kernels to be considered are translates of positive
multiples of $(z-c)^{-1}$, where $z=\cosh u$ and $c=\pm a$.
The convolution kernel becomes $e^{-2|u|}$, the fundamental
solution of $1-\partial_u^2/4$.

For $c\le c_0$, take $M/(z-c)$ as a supersolution. Indeed,
the ratio of the second derivative of $(z-c)^{-1}$ to the
function is at most one for $c\le0$, and for $0\le c\le c_0$
it is at most $1+9c_0^2/(8(1-c_0^2))$ by the calculation in
Step~4 of Lemma~\ref{pointwise}. In each row below, the bound
is less than $4(1-1/M)$.
\begin{equation}\label{cut:super}
	\begin{array}{c|ccc|rrrr}
		\xi\le&M&c_0&c_{\max}&1&w&w^2&w^3\\ \hline
		0.54&1.81&0.40&0.751&0.0554076&0.454056&-1.50393&1.43\\
		0.60&2&0.46&0.81&0.018576&0.6204&-1.62&2\\
		2/3&2.35&0.55&0.867&0.029313&0.8591775&-1.99485&3.05
	\end{array}
\end{equation}
For $c_0\le c\le c_{\max}$ use $M/(z-c_0)$ instead.
The supersolution inequality reduces to
\[
M(z-c_{\max})(3z^2-9c_0z+4c_0^2+2)-4(z-c_0)^3>0.
\]
The last four columns of \eqref{cut:super} give the coefficients
in $w=z-1\ge0$. In each row the constant is positive, and
the remaining polynomial is $w$ times a quadratic with positive
leading coefficient and negative discriminant. The maximum
principle and the positive mixture in \eqref{hand:split}
now give \eqref{cut:conv}.

\par\medskip
\noindent\textbf{Step 3: Improve the bound away from the pole.}\enspace
We work with $x\ge0$. Reflection gives the bound for $x<0$
by applying the argument to $E(-t)$, without any symmetry
assumption on $E$. Define
\begin{equation}\label{cut:Tx}
	T(x)=\int_0^\infty 2e^{-u}(1-e^{-u})v((x-u/k)_+)\dd u/v(0).
\end{equation}
In $K_{k^2}(s,x,t)$ with $s>x$ use $v(s)\le v(x)$. If $s<x<t$ and $t$ is
fixed, the fraction of the integral in $s$ lying between $x-\delta$ and
$x$ is
\begin{equation}\label{cut:Kcdf}
	e^{k(t-x)}
	\left(\frac{\sinh(k\delta/2)}{\sinh(k(t-x+\delta)/2)}\right)^2
	\ge(1-e^{-k\delta})^2
\end{equation}
by \eqref{cut:primitive} with $\mu=k$. The function
$(1-e^{-u})^2$ is the distribution function of the density
$2e^{-u}(1-e^{-u})$ in \eqref{cut:Tx}. Since
$v(s)\le v((x-|s-x|)_+)$ for $s<x$, \eqref{cut:Kcdf}
bounds the conditional mean of $v(s)$ on that side by $v(0)T(x)$.
On $s>x$ we use $v(s)\le v(x)$. Also
$|(\log E)'|\le l/\sin\eta$ by \eqref{hand:split}, whence
\begin{equation}\label{cut:leftE}
	\frac{k}{2}\int_{-\infty}^xe^{-k(x-t)}E(t)\dd t/E(x)
	\ge\frac1{2+1/\sin\eta}.
\end{equation}
The portion in \eqref{cut:leftE} is paired with $s>x$.
Since $v(x)/v(0)\le T(x)$, separating the two sides in
\eqref{cut:calR} and applying \eqref{cut:conv} gives
\begin{equation}\label{cut:outerR}
	\mathcal R(x)\le(M-\beta)T(x)+\beta\,v(x)/v(0),
	\qquad 0\le\beta\le\frac1{2+1/\sin\eta} .
\end{equation}
Both terms decrease in $x$. For $0<\xi\le0.54$, for instance,
we may take $M=1.81$ and $\beta=0.284$.

We can bound $T(x)$ using only finitely many values of $v$.
Suppose $0<t_1<\cdots<t_j$ and
$1=b_0\ge b_1\ge\cdots\ge b_j$ with $v(t_i)/v(0)\le b_i$.
Integrating the resulting step function in \eqref{cut:Tx} gives
\begin{equation}\label{cut:drops}
	T(x)\le1-\sum_{i=1}^j(b_{i-1}-b_i)
	(1-e^{-k(x-t_i)_+})^2 .
\end{equation}
Indeed, the bound $b_i$ applies when $0\le u\le k(x-t_i)$.

\par\medskip
\noindent\textbf{Step 4: Verify the coefficients for $0<\xi\le0.54$.}\enspace
Take $L=1.5$. For $0.45\le\xi\le0.54$ we have $kh>1.44$ and $(1-\cos
h)/(1+\cos\alpha)<0.187$. Consequently
\begin{equation}\label{cut:dropv}
	v(0)-v(th)\ge\frac12\log\frac{1+t^2}{1+0.187t^2}
\end{equation}
since $\cosh(th)-1\ge t^2(1-\cos h)$. Evaluating
\eqref{cut:dropv} at five points gives
\[
\begin{array}{c|ccccc}
	t&0.50&0.75&1&1.25&1.5\\ \midrule
	v(0)-v(th)>&0.088&0.172&0.260&0.341&0.413
\end{array}
\]
Applying \eqref{cut:drops} at $x=1.5h$ gives
\begin{equation}\label{cut:dropT}
	v(0)(1-T(1.5h))\ge
	0.088(1-e^{-1.44})^2+0.084(1-e^{-1.08})^2+
	0.088(1-e^{-0.72})^2+0.081(1-e^{-0.36})^2>0.118 .
\end{equation}
Table~\ref{cut:angles} uses successive intervals of $\xi$
starting at zero. The columns for $z$, $C$ and
$\mathcal R_{\rm out}$ apply on $|x|>1.5h$. The column
for $C_2$ applies on all of $\R$.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|rrrrrrrr}
			\xi\le &v(0)<&\sin\eta>&v_1<& a<& z<& C<&\mathcal R_{\rm out}\le&C_2<\\ \midrule
			0.45&0.845&0.760&1.156&0.650&0.155&2.23&1.81&0.718\\
			0.50&0.963&0.707&1.225&0.708&0.174&2.38&1.504&0.779\\
			0.54&1.068&0.661&1.283&0.751&0.189&2.50&1.533&0.986
		\end{array}
	\end{estimates}
	\caption{Upper bounds for $C_2$ in \eqref{cut:angcost} when $L=1.5$.}
	\label{cut:angles}
\end{table}
For the first four bounds use the right endpoint of each
interval in \eqref{cut:anglepars} and \eqref{cut:v1}.
In particular, $v_1^2=(d/\mu)^2-\sin^2\eta$ increases
because $d/\mu=(\pi/2)\sin\eta/\eta$ increases with $\xi$.
The bounds on $z$ and $C$ follow from \eqref{angC}.
In the last two rows, \eqref{cut:outerR} and \eqref{cut:dropT}
give
\[
\mathcal R_{\rm out}\le
1.81-\frac{1.526\cdot0.118+0.284\cdot0.413}{v(0)} .
\]
For the last column of Table~\ref{cut:angles}, substitute
$\max\{1.81(v_1+a),C\mathcal R_{\rm out}\}$ for
$C(x)\mathcal R(x)$ in \eqref{cut:angcost}. The result is
less than one in each row, proving \eqref{anglebound} for
$L=1.5$ and $0<\xi\le0.54$.
For $\xi(0.40)\le\xi\le0.50$ and $X_r\le0.068$, we can
take $\rho=1$ in \eqref{cut:blend}. To see this, take
$\theta=3/4$ and $C=1.85$ in \eqref{cut:C12}. Then
$C_1=4\cdot1.85v_1/3$. For successive intervals beginning
at $\xi(0.40)$, \eqref{cut:v1}, \eqref{cut:kappa1},
\eqref{riccij} and \eqref{cut:ev} give
\begin{equation}\label{cut:fullgain}
	\begin{array}{c|cccc}
		\xi\le &0.40&0.45&0.48&0.50\\ \midrule
		v_1<&1.080&1.156&1.20&1.225\\
		D_1<&1.35&1.384&1.404&1.415\\
		J<&2&1.39&1.22&1.13\\
		e_h(0)>&2.27&1.88&1.70&1.593
	\end{array}
\end{equation}
Use the left endpoint for $J$ and the right endpoint for
the other entries. Indeed, as $\xi$ increases, both $z_0$ and
$\chi_0$ decrease, so the maximum defining $J$ decreases.
Each column of \eqref{cut:fullgain} gives
$C_1D_1J/e_h(0)<3.20$. By Table~\ref{cut:angles},
$C_2+0.068\cdot3.20<0.779+0.068\cdot3.20<1$, as required.

\subsection{Two refinements of the angle estimate}\label{hand:feedback}

The inequality $E\le e_\alpha$ used in \eqref{angerr} discards
a nonnegative term. We first recover part of that term and
then estimate $\mathcal R(x)$ pointwise. With $B$, $v$ and
$R_0$ as in \eqref{cut:anglepars}, put
\begin{equation}\label{cut:ell}
	\ell=\tfrac16\log\frac{k\sin b}{\sin B}.
\end{equation}
We will use that $\ell$ increases with $\xi$. Indeed,
$6\ell=\log(B/\sin B)-\log(b/\sin b)$, where $B=\pi\xi$
and $b=B/(2+\xi)$. The function $\log(t/\sin t)$ has positive,
increasing derivative $1/t-\cot t$ on $(0,\pi)$. Since
$B>b$ and $\dd B/\dd\xi>\dd b/\dd\xi>0$, the assertion follows.
In \eqref{anglebound} we may replace $R_0$ by $R_0/(1+\ell)$
and the coefficient $C_2$ in the absorption condition by
$C_2/(1+\ell)$. Indeed, let $I_0=(2\pi)^{-1}\int_\R QE$.
Since $g\ge1/3$ in \eqref{cut:Dzero}, \eqref{avv} and
\eqref{cut:Qmass} give
\[
-\frac1{2\pi}\int_\R vD^0(e_\alpha-E)
\ge \frac1{24\pi^2}\int_\R Qv\int_\R Q(e_\alpha-E)
=\ell(1-I_0).
\]
Integrating \eqref{cut:jump} against the full $Q$ and using
\eqref{angerr} and \eqref{cut:angcost}, we obtain
\begin{equation}\label{cut:feedback}
	I_0\ge1-R_0+\ell(1-I_0)-\frac1{2\pi}\int_\R C_2 EN.
\end{equation}
Solving \eqref{cut:feedback} for $I_0$ gives
\begin{equation}\label{cut:allQ}
	\int_\R QE\ge2\pi\left(1-\frac{R_0}{1+\ell}\right)
	-\int_\R\frac{C_2(x)}{1+\ell}\,EN .
\end{equation}
Now $\int_\R m_1E=\int_\R QE-\tfrac12\int_{|t|>Lh} QE$.
On the tail we may increase $E$ to $e_\alpha$. Using
\eqref{cut:N}, \eqref{hand:poisson} and \eqref{cut:pointwise}
therefore gives
\begin{equation}\label{cut:improved}
	S(r)+2L\kappa X_r\ge
	1-\frac{R_0}{1+\ell}
	-\frac1{4\pi}\int_{|t|>Lh}Q(t)e_\alpha(t)\dd t
\end{equation}
provided $C_2(x)\le1+\ell$ on $\R$.
The interpolation in \eqref{cut:blend} remains valid with
$C_2/(1+\ell)$ in place of $C_2$.

To bound $\mathcal R(x)$ pointwise for $x\ge0$, let
$\Theta=\Theta(x)$ as in \eqref{cut:angle} and put
\begin{equation}\label{cut:tau}
	\tau(x)=
	\frac{(B^2-\Theta^2)\sin B}{2B(\cos\Theta-\cos B)},\qquad
	A(x)=\frac{e_\alpha(0)}{2e_h(x)}
	\left(\frac{e_\alpha(x)}{e_\alpha(0)}+\frac{v(x)}{v(0)}\right).
\end{equation}
Then
\begin{equation}\label{avlocal}
	\mathcal R(x)\le \tau(x) A(x) .
\end{equation}
For $s<x<t$ we have $v(s)E(t)\le v(0)e_\alpha(x)$.
For $t<x<s$ the bound is $v(x)e_\alpha(0)$. In the first region
use $u=\Theta(x)-\Theta(s)$ and $w=\Theta(t)-\Theta(x)$.
By \eqref{cut:Dzero} and \eqref{cut:Qangle},
\begin{equation}\label{cut:massK}
	\iint_{s<x<t} K_{\widetilde q}(s,x,t)\dd s\dd t
	=\frac{1}{2\pi Q(x)}\int_0^{B+\Theta}\int_0^{B-\Theta}
	\frac{uw}{(u+w)^3}\dd w\dd u
	=\frac{\tau(x)}{4\pi k}.
\end{equation}
Interchanging $s,t$ gives the same mass for $t<x<s$.
Substitute the two product bounds and \eqref{cut:massK} into
\eqref{cut:calR}, and use $E(x)\ge e_h(x)$ to obtain \eqref{avlocal}.

For fixed $B$, $\tau$ increases to one as $\Theta$ increases
to $B$. For fixed $\Theta$, it decreases with $B$.
Indeed, \eqref{cut:tau} expresses $\tau$ as the ratio of
$\sin B/B$ to the average of $\sin\sqrt t/\sqrt t$ over
$[\Theta^2,B^2]$. The first assertion follows because the
integrand is decreasing. Its logarithm is concave in $t$
by Euler's product. Hence, for fixed $0\le s\le1$, the ratio
of the integrand at $\Theta^2+s(B^2-\Theta^2)$ to its value
at $B^2$ increases with $B$. Integrating in $s$ proves the
second assertion.

We also have
\begin{equation}\label{cut:Aends}
	\max_{u\le x\le w}A(x)=\max\{A(u),A(w)\}
	\qquad(0\le u<w).
\end{equation}
In the variable $z=\cosh x$, the factor $\cosh(lx)+\cos\eta$
is convex since $\sinh(lx)/\sinh x$ increases. The sum in
parentheses in \eqref{cut:tau} is a positive mixture of
$(z-c)^{-1}$ for $c<1$, using
$2v(x)=\int_{-\cos\alpha}^{\cos h}(z-c)^{-1}\dd c$.
Its reciprocal is concave by differentiation and Cauchy's
inequality. Hence $A$ is a quotient of a positive convex
function by a positive concave function. Bounding the numerator
by its chord and the denominator from below by its chord
proves \eqref{cut:Aends}.

\subsubsection{The range \texorpdfstring{$0.54\le\xi\le0.60$}{0.54 to 0.60}}
Take $L=1.5$ and suppose $X_r\le0.068$. We prove
\eqref{cut:improved} with $\kappa=0.93$. By \eqref{cut:angcost}
it suffices to show
\begin{equation}\label{cut:midgoal}
	C(x)\mathcal R(x)\le3.20<2\pi\sin\eta(1+\ell)/v(0).
\end{equation}
By \eqref{cut:anglepars} and \eqref{cut:ell},
$\sin\eta>0.5877$, $1.06<v(0)<1.238$ and $\ell>0.076$,
which prove the strict inequality in \eqref{cut:midgoal}.
For the other inequality we work on $x\ge0$ and use
\begin{equation}\label{cut:Amid}
	A(0)<1.65,\qquad A(0.724),\, A(1.40)<1.60.
\end{equation}
For \eqref{cut:Amid} use $e_h(0)/e_\alpha(0)>0.609$
at $\xi=0.60$, the minimum by the monotonicity of $A_0$
in \eqref{cut:AB}. At $x=0.724,1.40$ use
\[
A(x)\le\frac{1}{2\cdot0.609}
\left(1+\frac{\cosh(1.30x)-1}{1.75}\right)
\left(\frac{1.355}{\cosh x+0.355}+
\frac1{2.12}\log\frac{\cosh x+0.355}{\cosh x-0.886}\right).
\]
Here $a=\cos\eta<0.81$ and $v_1<1.35$ by \eqref{cut:v1}.

\noindent\textbf{Case I: $0\le x\le1.5h$.}\enspace
Use $C(x)=v_1+Q(x)/\mu$. On $[0,0.68h]$, \eqref{cut:Qangle}
gives $\Theta<1.20$, so $\tau<0.88$ since $B\ge0.54\pi$.
Hence $C\mathcal R\le2.16\cdot0.88\cdot1.65<3.20$ by
\eqref{avlocal}, \eqref{cut:Aends} and \eqref{cut:Amid}.
For $x\ge0.68h$, \eqref{cut:Qdecay} gives
$C\le1.35+0.81/(1+0.68^2)$, whose product with $1.65$
is less than $3.20$.

\noindent\textbf{Case II: $1.5h\le x\le1.40$.}\enspace
Since $1.5h>0.724$, \eqref{cut:Aends} and \eqref{cut:Amid}
give $\mathcal R\le1.60$. We show that $C=2$ suffices.
With $U=\sqrt{q-k^2}/\mu$ and $Z=Q(x)/\mu$, \eqref{cut:outside}
gives $Z<0.212$. By \eqref{cut:maxpoint},
\begin{equation}\label{cut:astar}
	a_*/\mu\le 2D_1X_r/e_h(x)<0.405
\end{equation}
because $D_1<1.47$, $e_h(0)>1.11$ and
$e_h(x)\ge1.75e_h(0)/(\cosh(1.82)+0.75)$.
For $U\le\sqrt3\cdot0.405$, maximize the quotient in
\eqref{angC} with $v_1=\sqrt3\cdot0.405$ to obtain
$C\le4\cdot0.405$. For larger $U$, solving
$U^2\le(a_{\Sigma}/\mu)^2+2(a_*/\mu)(a_{\Sigma}/\mu)$ from
\eqref{hand:potential} and using \eqref{cut:astar} gives
\begin{equation}\label{cut:Nsharp}
	N/\mu\ge \sqrt{U^2+0.405^2}-0.405-Z/2.
\end{equation}
To use $C=2$ in \eqref{cut:Nsharp},
it suffices to check
\[
U^2+0.212-0.212^2\le2(\sqrt{U^2+0.405^2}-0.405).
\]
Indeed $Z-Z^2$ increases up to $0.212$, and the left side
minus the right side is convex in $U^2$ and negative at
$U=\sqrt3\cdot0.405$ and $U=1.35$.

\noindent\textbf{Case III: $x\ge1.40$.}\enspace
Use \eqref{cut:outerR} with $M=2$ and $\beta=0.27$.
To evaluate $T$, note that
\begin{equation}\label{cut:vavg}
	\frac{v(t)}{v(0)}=
	\frac{\displaystyle\int_{1-\cos h}^{1+\cos\alpha}
		\frac{u}{\cosh t-1+u}\,\frac{\dd u}{u}}
	{\displaystyle\int_{1-\cos h}^{1+\cos\alpha}\frac{\dd u}{u}} .
\end{equation}
The integrand being averaged increases with $u$. Increasing
the endpoints to $0.16$ and $1.355$ gives
\begin{equation}\label{cut:vtab}
	\begin{array}{c|rrrrrrr}
		t&0.30&0.50&0.70&0.90&1.10&1.30&1.40\\ \midrule
		v(t)/v(0)<&0.92&0.79&0.65&0.53&0.43&0.35&0.32
	\end{array}
\end{equation}
At the first six arguments $t$ in \eqref{cut:vtab},
$(1-e^{-k(1.40-t)})^2$ exceeds $0.88,0.80,0.68,0.51,0.28,0.05$,
respectively. Hence \eqref{cut:drops} gives $T(1.40)<0.65$.
Now \eqref{cut:outerR} gives
$\mathcal R<1.73\cdot0.65+0.27\cdot0.32<1.22$.
Since $Q(x)/\mu<0.05$ by \eqref{cut:Q}, \eqref{angC} gives
$C<2.44$. Thus $C\mathcal R<3.20$, completing the proof
of \eqref{cut:midgoal}.

\subsection{Comparing the two parts of the Poisson integral}\label{bothparts}

The proof of \eqref{avlocal} bounds $E(t)$ and $E(x)$
separately. When $t$ is close to $x$, a direct bound on
$E(t)/E(x)$ is more useful. We derive one from the two
nonnegative functions $E-e_h$ and $e_\alpha-E$.
Assume $0.50\le\xi\le2/3$, so that $\sin\eta\ge1/2$.
For $x\ge0$ put
\begin{equation}\label{cut:ratios}
	R(x)=e_\alpha(x)/e_h(x),\qquad D(x)=\frac{v(x)e_h(0)}{v(0)e_h(x)} .
\end{equation}
With $T$ as in \eqref{cut:Tx} and $\tau$ as in \eqref{cut:tau},
we claim that, for every $R_*\ge\max\{R(x),1.88\}$,
\begin{equation}\label{bothest}
	\mathcal R(x)\le\frac{\tau(x)}2\big(T(x)+D(x)\big)
	\big(1+0.344(R_*-1)\big).
\end{equation}

\begin{proof}[Proof of \eqref{bothest}]
	\noindent\textbf{Step 1: Compare the values of $E$ at $t$ and $x$.}\enspace
	By \eqref{hand:split}, $E-e_h$ is the convolution of the
	strip kernel $B_h$ with nonnegative upper boundary data $F$.
	The Poisson kernel of the larger strip has the same pole
	and dominates the original kernel on the upper edge. Its
	trace gives \eqref{hand:split} with $e_\alpha$ in place of
	$E$ and upper data at least $F$. Subtracting the two
	representations expresses $e_\alpha-E$ as a convolution
	with the same kernel and nonnegative data.
	
	Set $z=\exp(-\mu|t-x|/2)$. The logarithmic derivative of the
	kernel in \eqref{hand:split} has modulus at most
	$l/\sin\eta=\mu/2$. Each nonzero convolution therefore changes
	by a factor between $z$ and $1/z$ from $x$ to $t$. Thus for
	\[
	\omega(t)=\frac{E(t)-e_h(t)}{e_\alpha(t)-E(t)}
	\]
	we have $\omega(t)\le\omega(x)/z^2$. If either convolution
	vanishes at one point, it vanishes identically and the same
	comparison for $E$ follows by setting $E=e_h$ or $E=e_\alpha$.
	
	Write $E(t)=(e_h(t)+\omega(t)e_\alpha(t))/(1+\omega(t))$.
	Since $R(x)\ge1$, the quotient
	$(1+uR(x))/(1+u)$ increases with $u\ge0$. Consequently,
	\begin{equation}\label{cut:ratioE}
		\begin{aligned}
			\frac{E(t)}{E(x)}
			&\le \max\left\{\frac{e_h(t)}{e_h(x)},\frac{e_\alpha(t)}{e_\alpha(x)}\right\}
			\frac{(z^2+\omega(x)R(x))(1+\omega(x))}
			{(z^2+\omega(x))(1+\omega(x)R(x))}\\
			&\le \max\left\{\frac{e_h(t)}{e_h(x)},\frac{e_\alpha(t)}{e_\alpha(x)}\right\}
			\left(\frac{\sqrt{R_*}+z}{1+\sqrt{R_*}z}\right)^2 .
		\end{aligned}
	\end{equation}
	For fixed $R(x)$ the fraction after the maximum in \eqref{cut:ratioE}
	is maximal at $\omega(x)=z/\sqrt{R(x)}$. The maximum increases with
	$R(x)$, which proves the second inequality.
	
	For $t\ge x$ the maximum in \eqref{cut:ratioE} is at most one by \eqref{cut:ev}.
	For $t<x$ we bound the maximum by $e_h(0)/e_h(x)$. Indeed, $R$ in
	\eqref{cut:ratios} is increasing on $[0,\infty)$. Up to a
	positive factor it is the quotient of $\cosh(lx)+\cos\eta$
	by $\cosh x+\cos\alpha$. In the variable $\cosh x$, the
	numerator is convex and the denominator is affine. The
	derivative of the quotient at $\cosh x=1$ is nonnegative
	because $l^2(1+\cos\alpha)\ge1+\cos\eta$. Thus
	$e_\alpha(0)/e_\alpha(x)\le e_h(0)/e_h(x)$, as needed.
	
	\par\medskip
	\noindent\textbf{Step 2: Average over the two sides of $x$.}\enspace
	Normalize $K_{\widetilde q}(s,x,t)\dd s\dd t$ to have
	mass one on each of $s<x<t$ and $t<x<s$ separately.
	By \eqref{cut:massK} the original mass on each region is
	$\tau(x)/(4\pi k)$. We compare the conditional distribution
	of $|s-x|$ for fixed $t$ and the marginal distribution of
	$|t-x|$ with their counterparts for $K_{k^2}$.
	
	Put $u=|\Theta(s)-\Theta(x)|$, $w=|\Theta(t)-\Theta(x)|$ and
	$\operatorname{sinc} y=\sin y/y$, with value one at zero.
	By \eqref{cut:K} and \eqref{cut:Dzero},
	\begin{equation}\label{cut:sinc}
		\frac{K_{\widetilde q}(s,x,t)}{K_{k^2}(s,x,t)}
		=\frac{\operatorname{sinc}^3((u+w)/2)}
		{\operatorname{sinc}(u/2)\operatorname{sinc}(w/2)} .
	\end{equation}
	The ratio in \eqref{cut:sinc} decreases with $u$ since
	$\log\operatorname{sinc}$ is decreasing and concave on
	$(0,\pi)$. Integrating in $s$ as in \eqref{cut:massK} gives,
	for $s<x<t$, the marginal ratio before normalization
	\[
	\frac{\operatorname{sinc}^2((B+\Theta(t))/2)}
	{\operatorname{sinc}^2((B+\Theta(x))/2)} .
	\]
	For $t<x<s$ replace $+\Theta$ by $-\Theta$ in both places.
	In either case the marginal ratio decreases with $|t-x|$.
	
	If the ratio of two probability densities decreases, their
	difference changes sign at most once, from positive to
	negative. The first density therefore gives a smaller mean
	for every increasing function of the distance. For $s<x<t$,
	apply this observation to $v((x-|s-x|)_+)/v(0)$ and use
	\eqref{cut:Kcdf}. The conditional mean of $v(s)/v(0)$ is
	at most $T(x)$. For $t<x<s$ we use $v(s)\le v(x)$.
	
	The squared factor in \eqref{cut:ratioE} increases with $|t-x|$.
	By \eqref{var} the normalized marginal density of $|t-x|$ for
	$K_{k^2}$ is $ke^{-ky}$, $y>0$. Since $\mu/2\le k$, replacing
	$z$ by $e^{-ky}$ increases the bound and makes $z$ uniform
	on $[0,1]$. Subtracting one from the squared factor in
	\eqref{cut:ratioE} leaves $(R_*-1)(1-z^2)/(1+\sqrt{R_*}z)^2$.
	We use
	\begin{equation}\label{cut:avgfactor}
		\int_0^1\frac{1-z^2}{(1+\sqrt{R_*}z)^2}\dd z
		\le 2\log 2-1-2(1-1/\sqrt{1.88})(3\log 2-2)<0.344 .
	\end{equation}
	Indeed, for $0\le z\le1$, clearing denominators gives
	\[
	\left(\frac{1+z}{1+\sqrt{1.88}\,z}\right)^2
	\le 1-2(1-1/\sqrt{1.88})\frac{z}{1+z}.
	\]
	Multiply by $(1-z)/(1+z)$ and integrate to obtain
	\eqref{cut:avgfactor}. In \eqref{cut:calR}, the region
	$s<x<t$ contributes at most
	$\tau(x)T(x)(1+0.344(R_*-1))/2$. On $t<x<s$ the product
	of $v(x)/v(0)$ and $e_h(0)/e_h(x)$ is $D(x)$ by
	\eqref{cut:ratios}. Adding the two contributions proves
	\eqref{bothest}.
\end{proof}

\subsubsection{The range \texorpdfstring{$0.60\le\xi\le2/3$}{0.60 to 2/3}}
Take $L=1.5$ and $X_r\le0.067$. To prove \eqref{cut:improved}
with $\kappa=0.93$, it suffices by \eqref{cut:angcost} to verify
\begin{equation}\label{cut:outergoal}
	C(x)\mathcal R(x)<2.41< 2\pi\sin\eta(1+\ell)/v(0).
\end{equation}
For the second inequality in \eqref{cut:outergoal}, split
the interval at $\xi=0.64$. By \eqref{cut:anglepars} and
\eqref{cut:ell} we have $v(0)<1.38$, $\ell>0.098$ on the
first part and $v(0)<1.451$, $\ell>0.116$ on the second.
Use $\sin\eta>0.535$ on the first part and $\sin\eta\ge1/2$
on the second. For the first inequality in \eqref{cut:outergoal},
we use the bounds
\begin{equation}\label{cut:outerparams}
	D_1\le1.50,\quad v_1<1.415,\quad
	a=\cos\eta<0.867,\quad e_h(0)>0.862,\quad R(0)<1.88.
\end{equation}
All five bounds in \eqref{cut:outerparams} follow by taking
$\xi=2/3$ in \eqref{cut:kappa1}, \eqref{cut:v1},
\eqref{cut:ev} and \eqref{cut:ratios}. By reflection we may
assume $x\ge0$. Put
\begin{equation}\label{cut:HV}
	H_1(x)=1+\frac{\cosh(4x/3)-1}{1.809},\qquad
	V(x)=\frac{\log((\cosh x+0.383)/(\cosh x-0.885))}{\log(1.383/0.115)} .
\end{equation}
In \eqref{cut:vavg} we may increase the two endpoints
to $0.115$ and $1.383$, giving $v(x)/v(0)\le V(x)$.
Also $l\le4/3$ and $\cos\eta>0.809$, so
$e_h(0)/e_h(x)\le H_1(x)$. By \eqref{cut:ratios} and
\eqref{cut:outerparams},
\begin{equation}\label{cut:RD}
	R(x)\le 1.88 H_1(x)\frac{1.383}{\cosh x+0.383},\qquad
	D(x)\le H_1(x)V(x).
\end{equation}
The chord argument in the proof of \eqref{cut:Aends} applies
to both right sides in \eqref{cut:RD}. On a compact interval
it therefore suffices to evaluate each right side at the two
endpoints.

\noindent\textbf{Case I: $0\le x\le1.5h$.}\enspace
Use $C(x)=v_1+Q(x)/\mu$ and $T(x)\le1$. By \eqref{cut:RD},
$D(x)\le1$. For the remaining factors in \eqref{bothest}
use the first column of Table~\ref{cut:innerTab} that applies
to $x/h$.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|ccc}
			x/h\le &0.60&1&1.50\\ \midrule
			\Theta<&1&1.48&1.71\\
			\tau<&0.76&0.87&0.94\\
			C<&2.282&2.053&1.849\\
			R_*&1.92&1.95&2.04
		\end{array}
	\end{estimates}
	\caption{Bounds in \eqref{bothest} on the central arc for $0.60\le\xi\le2/3$.}
	\label{cut:innerTab}
\end{table}
In \eqref{cut:Qangle} put $kt/2=\eta t/h$ and use
$\eta=\pi/6$ at the upper endpoint of each range of $x/h$.
Indeed, $\eta\cot\eta$ and $\tanh y/y$ both decrease on the
intervals in question. For $\tau$ use $B=0.60\pi$ in
\eqref{cut:tau}. For $C$ use \eqref{cut:Qdecay} at the lower
endpoints $0$, $0.60$ and $1$ of the three ranges. Finally,
$h<0.484$ in \eqref{cut:RD} gives the row for $R_*$. By
\eqref{bothest} the products $C\mathcal R$ are less than
$2.284$, $2.370$ and $2.360$, respectively.

\noindent\textbf{Case II: $1.5h<x\le1.95$.}\enspace
Table~\ref{cut:outerTab} gives the bounds on the four
subintervals. The last column follows by substituting the
bounds on $R_*,D,T$ and $C$ into \eqref{bothest} with
$\tau\le1$.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|rrrr|rrr}
			x& R_*& D\le&T<&Q(x)/\mu<& a_*/\mu<& C\le & C\mathcal R<\\ \midrule
			{(1.50h,0.90]}&2.09&0.80&0.961&0.237&0.34&1.97&2.40\\
			{[0.90,1.20]}&2.23&0.71&0.846&0.12&0.44&2.05&2.29\\
			{[1.20,1.55]}&2.45&0.66&0.695&0.052&0.63&2.26&2.31\\
			{[1.55,1.95]}&2.76&0.66&0.519&0.021&&2.50&2.38
		\end{array}
	\end{estimates}
	\caption{Bounds for the part of the cut with $1.5h<x\le1.95$.}
	\label{cut:outerTab}
\end{table}
For $R_*$ and $D$ use \eqref{cut:RD} and $1.5h>0.589$.
For $T$, the formula for $V$ in \eqref{cut:HV} gives
\begin{equation}\label{cut:outerV}
	\begin{array}{c|rrrrrrrrr}
		t&0.20&0.40&0.60&0.80&1&1.20&1.40&1.60&1.80\\ \midrule
		V(t)<&0.943&0.810&0.666&0.538&0.433&0.349&0.280&0.226&0.183
	\end{array}
\end{equation}
Substitute \eqref{cut:outerV} into \eqref{cut:drops} with
$k\ge2.60$ and take $x$ at the left endpoint of each row.
For $Z=Q(x)/\mu$ use \eqref{cut:outside} in the first row.
In the other rows, \eqref{cut:Q} gives
$Z\le0.56/(\cosh(2.60x)-0.50)$. For $a_*/\mu$ use
\eqref{cut:maxpoint} and \eqref{cut:outerparams} to obtain
$a_*/\mu\le0.201H_1(x)/0.862$.

To check the column for $C$ in Table~\ref{cut:outerTab},
let $w$ and $Z_0$ be the bounds on $a_*/\mu$ and $Z$ in
one of the first three rows. Write $U=\sqrt{q-k^2}/\mu$.
For $U\le\sqrt3\,w$ use the quotient in \eqref{angC}
with $v_1=\sqrt3\,w$ and $z=\min\{w,Z_0\}$. For larger
$U$, the argument giving \eqref{cut:Nsharp} yields
$N/\mu\ge\sqrt{U^2+w^2}-w-Z/2$. Since $Z_0<C/4$, the
function $CZ/2-Z^2$ increases on $[0,Z_0]$. It remains to check
\begin{equation}\label{cut:Ctest}
	U^2-Z_0^2\le C(\sqrt{U^2+w^2}-w-Z_0/2)
\end{equation}
for $\sqrt3\,w\le U\le1.415$. The left side of
\eqref{cut:Ctest} minus the right side is convex in $U^2$.
At both endpoints the right side exceeds the left side by
more than $0.017$ in each of the first three rows. In the
last row the quotient in \eqref{angC} with $v_1=1.415$
and $z=0.021$ is less than $2.50$.

\noindent\textbf{Case III: $x>1.95$.}\enspace
The bound $C=2.50$ remains valid since $Q$ decreases.
Equations \eqref{cut:drops} and \eqref{cut:outerV} give
$T(1.95)<0.36$. Taking $M=2.35$ and $\beta=0$ in
\eqref{cut:outerR} gives
$C\mathcal R\le2.50\cdot2.35\cdot0.36<2.41$.
This completes the proof of \eqref{cut:outergoal}.

\subsubsection{Reducing the coefficient of \texorpdfstring{$X_r$}{Xr}
	for \texorpdfstring{$0.50\le\xi\le0.60$}{0.50 to 0.60}}
For $L=1.5$ and $X_r\le0.067$ we can reduce $\kappa$ in
\eqref{cut:improved} from $0.93$ to $0.77$ on $[0.50,0.54]$
and to $0.862$ on $[0.54,0.60]$. We use \eqref{cut:blend}
with $X=X_r$, $\theta=3/4$ and $C=1.85$ in \eqref{cut:C12}.
Table~\ref{cut:gainTab} lists the bounds needed for the
interpolation.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|cc}
			& [0.50,0.54]&[0.54,0.60]\\ \midrule
			\kappa_1<&0.716&0.712\\
			C_1D_1J/e_h(0)<&3.75&5.02\\
			C_2/(1+\ell)<&0.81&0.883\\
			\rho&0.75&0.32
		\end{array}
	\end{estimates}
	\caption{Weights for the interpolation in \eqref{cut:blend}.}
	\label{cut:gainTab}
\end{table}
For the first two rows of Table~\ref{cut:gainTab} use
\eqref{cut:kappa1}, \eqref{cut:C12} and \eqref{riccij}.
On both intervals $J<1.13$. On the first interval,
$1.414<D_1<1.438$, $v_1<1.283$ and $e_h(0)>1.38$.
On the second, $1.43<D_1<1.47$, $v_1<1.35$ and $e_h(0)>1.11$.
We verify the third row separately on each interval.

\noindent\textbf{Case I: $0.50\le\xi\le0.54$.}\enspace
By \eqref{cut:anglepars} and \eqref{cut:ell},
$2\pi\sin\eta(1+\ell)/v(0)>4.12$. For $0\le x\le1.40$,
we have $A(x)<1.50$ by \eqref{cut:Aends}. In fact,
$A(0)=e_\alpha(0)/e_h(0)<1.50$. To check the other endpoint,
increase the limits in \eqref{cut:vavg} to $0.192$ and
$1.33$, obtaining $v(1.40)/v(0)<0.35$. Substitution in
\eqref{cut:tau} with $l\le1.27$ and $a>0.707$ gives
$A(1.40)<1.50$.

On $[0,1.5h]$ take $C=v_1+Q/\mu<2.04$.
On $(1.5h,1.40]$, \eqref{cut:maxpoint} and \eqref{cut:outside}
give $a_*/\mu\le2D_1X_r/e_h(1.40)<0.32$ and $Z<0.19$.
The test \eqref{cut:Ctest} with $w=0.32$, $Z_0=0.19$
and upper endpoint $U=1.283$ permits $C=2$.
Thus \eqref{avlocal} gives $C\mathcal R<2.04\cdot1.50$
up to $x=1.40$.

For $x>1.40$, \eqref{cut:Q} gives $Z<0.06$, so \eqref{angC}
permits $C=2.36$. Since $1.40>2.22h$ and $kh>1.44$, the
drops in \eqref{cut:dropv} at $0.75h,h,1.5h$ give
\[
v(0)(1-T(1.40))\ge
0.172(1-e^{-1.44\cdot1.47})^2+
0.088(1-e^{-1.44\cdot1.22})^2+
0.153(1-e^{-1.44\cdot0.72})^2
\]
by \eqref{cut:drops}. As $v(0)<1.068$, we get $T(1.40)<0.77$.
By \eqref{cut:outerR}, $C\mathcal R\le2.36\cdot1.81\cdot0.77$.
Dividing by $4.12$ in \eqref{cut:angcost} proves
$C_2/(1+\ell)<0.81$ throughout Case~I.

\noindent\textbf{Case II: $0.54\le\xi\le0.60$.}\enspace
The denominator $2\pi\sin\eta(1+\ell)/v(0)$ exceeds $3.20$
by \eqref{cut:midgoal}. To estimate $R$ and $D$ use
\begin{equation}\label{cut:midHV}
	H_1(x)=1+\frac{\cosh(1.30x)-1}{1.75},\qquad
	V(x)=\frac{\log((\cosh x+0.355)/(\cosh x-0.84))}
	{\log(1.355/0.16)} .
\end{equation}
In fact $R(0)<1.65$ and $1.5h<0.854$. Equations
\eqref{cut:ratios}, \eqref{cut:vavg} and \eqref{cut:midHV}
give $D(x)\le H_1(x)V(x)$ and
$R(x)\le1.65H_1(x)\cdot1.355/(\cosh x+0.355)$.
Evaluating at the endpoints as in \eqref{cut:Aends}
and using the choices of $C$ in the proof of
\eqref{cut:midgoal} gives
\begin{equation}\label{cut:midparts}
	\begin{array}{c|cccc}
		x&C\le &R_*&D\le&T\le\\ \midrule
		{[0,1.5h]}&2.16&1.88&1&1\\
		(1.5h,1.40]&2&2.02&0.81&1\\
		(1.40,1.70]&2.44&2.17&0.81&0.65
	\end{array}
\end{equation}
The last entry follows from \eqref{cut:drops} and
\eqref{cut:vtab}. In each row of \eqref{cut:midparts},
\eqref{bothest} gives $C\mathcal R<2.82$.
For $x>1.70$, \eqref{cut:drops} and \eqref{cut:vtab}
give $T(x)<0.52$, so \eqref{cut:outerR} yields
$C\mathcal R\le2.44\cdot2\cdot0.52<2.82$. Hence
$C_2/(1+\ell)<2.82/3.20<0.883$.

Finally, the two columns of Table~\ref{cut:gainTab} give
\[
0.81+0.75\cdot3.75\cdot0.067<1,\qquad
0.883+0.32\cdot5.02\cdot0.067<1 .
\]
Thus \eqref{cut:blend} applies with the stated weights.
The corresponding values of $(1-\rho)0.93+\rho\kappa_1$
are less than $0.7695$ and $0.86024$, respectively. This proves
\eqref{cut:improved} with the claimed coefficients.

\subsection{Choosing a single point on the cut}\label{avgangle}
Assume $L=1.5$ and $0<\xi\le0.50$. In \eqref{hand:poisson}
the index that realizes $a_*(x)$ may vary with $x$. If we
could use one index $j$ along the entire cut, the integral of
$Ea_j$ would cost at most $2\pi X_r$. We choose $j$ at the
mean angle of the cut and bound the error by a multiple of
$\int_\R EN$. With $a,v_1$ as in \eqref{cut:v1} and
$B=\pi\xi$, put
\begin{equation}\label{cut:c3}
	c_3=\frac{B^2}4\left(1+\frac{v_1}a\right)\frac{e_\alpha(0)}{e_h(0)}.
\end{equation}
We claim that
\begin{equation}\label{onepoint}
	\int_\R QE\le 2\pi(S(r)+X_r)+c_3\int_\R EN .
\end{equation}

\begin{proof}[Proof of \eqref{onepoint}]
	\noindent\textbf{Step 1: Bound the curvature of each $a_i$.}\enspace
	The strip representation in Step~1 of Lemma~\ref{pointwise}
	gives
	\begin{equation}\label{cut:loglower}
		(\log a_i)''\ge\tfrac12\big((\log a_i)'^2-d^2\big).
	\end{equation}
	Indeed, each translate of $\cosh^{-2}(dx/2)$ and each of
	$e^{dx},e^{-dx}$ satisfies \eqref{cut:loglower} with equality.
	For a positive mixture, the second logarithmic derivative is
	the weighted mean of the second logarithmic derivatives plus
	the variance of the first logarithmic derivatives. The weights
	are proportional to the contributions at $x$. Cauchy's
	inequality therefore gives \eqref{cut:loglower}.
	Comparing \eqref{cut:loglower} with \eqref{cut:loga} and
	maximizing over $i$ yields
	\begin{equation}\label{cut:qstar}
		q+a_*^2\le d^2 .
	\end{equation}
	
	\noindent\textbf{Step 2: Choose the index at the mean angle.}\enspace
	The map $\theta=\Theta(x)$ takes $\R$ onto $(-B,B)$ and
	$\dd\theta=Q(x)\dd x$ by \eqref{cut:angle}. Set
	\begin{equation}\label{cut:meanangle}
		\theta_0=\frac{\int_\R\Theta(x)E(x)Q(x)\dd x}{\int_\R E(x)Q(x)\dd x},
		\qquad x_0=\Theta^{-1}(\theta_0).
	\end{equation}
	Choose $j$ with $a_j(x_0)=a_*(x_0)$ and keep $j$ fixed.
	With the sum in \eqref{cut:normal}, define
	\[
	f(\theta)=\log\frac{a_{\Sigma}(x)+a_j(x)}{Q(x)},\qquad x=\Theta^{-1}(\theta).
	\]
	Then $f(\theta_0)\ge0$ by \eqref{hand:poisson}. Using
	$\dd/\dd\theta=Q^{-1}\dd/\dd x$ in \eqref{cut:loga} and
	$-2\mathfrak S\Theta=k^2+Q^2$ gives
	\begin{equation}\label{cut:angleloga}
		\frac{\dd^2}{\dd\theta^2}\log(a_i/Q)
		=\tfrac12\left(\frac{\dd}{\dd\theta}\log(a_i/Q)\right)^2+
		\frac{k^2+Q^2-q-a_i^2}{2Q^2}.
	\end{equation}
	Apply the logarithmic derivative formula from Step~1 to
	the sum of the ratios $a_i/Q$, counting the term $a_j/Q$
	twice. Dropping the nonnegative variance and the square
	in \eqref{cut:angleloga} gives
	\begin{equation}\label{cut:curvtheta}
		f''(\theta)\ge-\frac{P(x)}{2Q(x)^2},\qquad
		P(x)=\big(q(x)+a_*(x)^2-k^2-Q(x)^2\big)_+ .
	\end{equation}
	
	\noindent\textbf{Step 3: Estimate the integrated Taylor remainder.}\enspace
	Integrate Taylor's formula about $\theta_0$ against
	$E(\Theta^{-1}(\theta))\dd\theta$. The constant term is
	nonnegative, and the linear term integrates to zero by
	\eqref{cut:meanangle}. On the right of $\theta_0$,
	\eqref{cut:curvtheta} and a change in the order of integration
	bound the loss by the integral over $\theta_0<\theta<B$ of
	\[
	\frac{P(x)}{2Q(x)^2}
	\int_{\theta}^{B} (u-\theta) E(\Theta^{-1}(u))\dd u
	\]
	with respect to $\theta$. On the left of $\theta_0$ the
	inner integral is $\int_{-B}^{\theta}(\theta-u)E(\Theta^{-1}(u))\dd u$.
	The right integral minus the left one equals
	$(\theta_0-\theta)\int_\R EQ$ by \eqref{cut:meanangle}.
	Thus the integral that occurs on either side is the smaller
	of the two. We may bound it by integrating toward $B$ when
	$\theta\ge0$ and toward $-B$ when $\theta<0$. Along either
	path, $|\Theta^{-1}(u)|\ge|x|$, so \eqref{hand:split} and
	\eqref{cut:ev} give $E(\Theta^{-1}(u))\le e_\alpha(x)$.
	The inner integral is therefore at most
	$e_\alpha(x)(B-|\theta|)^2/2$. Returning to $x$ gives
	\begin{equation}\label{cut:tayerr}
		\int_\R f(\Theta(x))EQ\dd x
		\ge -\frac{B^2}{4}\int_\R
		\frac{P(x)e_\alpha(x)}{Q(x)}(1-z)^2\dd x,
		\qquad z=\frac{|\Theta(x)|}{B}.
	\end{equation}
	
	Since $B\le\pi/2$, convexity of $1-\cos\theta$ on $[0,B]$
	and \eqref{cut:Qangle} imply
	\begin{equation}\label{cut:Qratio}
		\frac{Q(x)}{Q(0)}=1-\frac{1-\cos\theta}{1-\cos B}\ge1-z
	\end{equation}
	Also $\cosh(lx)=\cos(\theta/2)\sqrt{Q(0)/Q(x)}$ by
	\eqref{cut:Qangle}. Using $E\ge e_h$, \eqref{cut:ev}
	and \eqref{cut:Qratio} gives
	\begin{equation}\label{cut:Eratio}
		\frac{e_\alpha(x)}{E(x)}
		\le\frac{e_\alpha(0)}{e_h(0)}
		\frac{\cosh(lx)+a}{1+a}
		\le\frac{e_\alpha(0)}{e_h(0)\sqrt{1-z}}.
	\end{equation}
	By \eqref{cut:qstar} and \eqref{cut:Ybound},
	$\sqrt{q+a_*^2-k^2}\le\min\{\mu v_1,a_{\Sigma}+a_*\}$.
	Factor the difference of squares in \eqref{cut:curvtheta}.
	On $|x|\le Lh$ the smaller factor is at most $N$.
	On $|x|>Lh$ it is at most $2a_{\Sigma}-Q=2N$ by \eqref{cut:N}.
	Thus
	\begin{equation}\label{cut:Pfinal}
		P\le(\mu v_1+Q)(1+\mathbf 1_{\{|x|>Lh\}})N.
	\end{equation}
	Since $Q(0)=\mu a$, substituting \eqref{cut:Qratio},
	\eqref{cut:Eratio} and \eqref{cut:Pfinal} into
	\eqref{cut:tayerr} bounds the loss per unit length by
	\[
	\frac{B^2P e_\alpha}{4Q}(1-z)^2
	\le c_3\sqrt{1-z}\big(1+\mathbf 1_{\{|x|>Lh\}}\big)EN .
	\]
	For $|x|>Lh$, \eqref{cut:Qangle} and \eqref{cut:Phi} give
	\[
	z>\Phi_L\ge\tanh(L\eta)\ge\tanh(3\pi/8)>3/4 .
	\]
	The middle bound follows from concavity of $\arctan$ on
	$[0,\infty)$. Hence $2\sqrt{1-z}\le1$ on the tails, and
	\eqref{cut:tayerr} gives $\int_\R f(\Theta(x))EQ\dd x\ge-c_3\int_\R EN$.
	Finally $e^f\ge1+f$ and \eqref{hand:poisson} yield
	\[
	\int_\R QE-c_3\int_\R EN
	\le\int_\R E(a_{\Sigma}+a_j)
	\le2\pi\big(S(r)+x_j\big)
	\le2\pi\big(S(r)+X_r\big),
	\]
	which proves \eqref{onepoint}.
\end{proof}

\subsubsection{A weighted comparison}
We first sharpen the coefficient in \eqref{cut:riccicost}.
In place of $C_1$ in \eqref{cut:C12} we may use
\begin{equation}\label{cut:C1sharp}
	C_1=\max\{v_1+a,\ 2(v_1^2-a^2)/(v_1-a/(1+L^2))\}.
\end{equation}
To verify \eqref{cut:C1sharp}, recall that
$Y=\sqrt{q+a_*^2-k^2}$ in the proof of Lemma~\ref{ricci}.
Now $Y\le\mu v_1$ by \eqref{cut:qstar}. On the central arc,
$N\ge Y-Q(0)$ and $Y+Q(0)\le\mu(v_1+a)$.
Outside the arc, $2N\ge Y-Q(0)/(1+L^2)$.
For $Y\ge Q(0)$ the quotient
\[
\frac{Y^2-Q(0)^2}{Y-Q(0)/(1+L^2)}
\]
increases with $Y$. Evaluating at $\mu v_1$ gives the
second term in \eqref{cut:C1sharp} after multiplication
by $2/\mu$.

Let $C_2$ be a uniform upper bound for $C_2(x)/(1+\ell)$
in \eqref{cut:allQ}. Suppose $X_r\le X$ and choose
$0\le\rho\le1$ so that
\begin{equation}\label{cut:joint}
	C_2+(1-\rho)C_1 D_1 X J/e_h(0)+\rho(1+c_3)\le1 .
\end{equation}
Then
\begin{equation}\label{jengain}
	S(r)+\big(\rho+(1-\rho)2L\kappa_1\big)X
	\ge 1-\frac{R_0}{1+\ell}
	-\frac{1-\rho}{4\pi}\int_{|t|>Lh} Q(t)e_\alpha(t)\dd t .
\end{equation}
Indeed, solving \eqref{cut:N} for $Q$ gives
$Q=a_{\Sigma}+\chi a_*-N+(1-\chi)Q/2$. Multiply by $E$ and integrate.
By \eqref{hand:poisson}, \eqref{cut:riccicost} and $E\le e_\alpha$,
\begin{equation}\label{cut:secondQ}
    \int_\R QE
    \le2\pi S(r)+4\pi L\kappa_1 X
    +\frac12\int_{|t|>Lh} Q(t)e_\alpha(t)\dd t
    +\left(\frac{C_1D_1XJ}{e_h(0)}-1\right)\int_\R EN .
\end{equation}
Give \eqref{onepoint} weight $\rho$ and \eqref{cut:secondQ}
weight $1-\rho$. Comparing the resulting upper bound with
\eqref{cut:allQ} leaves the coefficient
\[
C_2+(1-\rho)\frac{C_1D_1 XJ}{e_h(0)}+\rho(1+c_3)-1
\]
on $\int_\R EN$. It is nonpositive by \eqref{cut:joint}.
Dropping the term and dividing by $2\pi$ proves \eqref{jengain}.

We apply \eqref{jengain} with $L=1.5$ and $X_r\le X\le0.067$.
The first three rows of Table~\ref{cut:jointTab} correspond
to $r=0.20,0.30,0.40$, respectively. The last four rows
cover successive intervals in $\xi$ starting at $\xi(0.40)$,
with right endpoints in the first column.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|ccccc|cccc}
			\xi\le &v(0)<&a<&v_1<& C_1<&J\le&e_h(0)>&C_2<&c_3<&\rho\\ \midrule
			0.137&0.230&0.214&0.575&1.17&3.7&8.30&0.080&0.20&0.75\\
			0.213&0.360&0.329&0.744&1.45&2.7&5.10&0.160&0.42&0.57\\
			0.295&0.516&0.448&0.902&1.63&2&3.40&0.290&0.77&0.36\\
			0.35&0.630&0.523&1.001&1.89&2&2.70&0.412&1.13&0.225\\
			0.40&0.730&0.589&1.080&1.96&1.62&2.27&0.550&1.47&0.13\\
			0.45&0.845&0.650&1.156&2.04&1.39&1.88&0.718&1.91&0.045\\
			0.50&0.963&0.708&1.225&2.12&1.22&1.593&0.779&2.46&0.018
		\end{array}
	\end{estimates}
	\caption{Bounds and weights for \eqref{cut:joint} when $L=1.5$ and $X\le0.067$.}
	\label{cut:jointTab}
\end{table}

Use the right endpoint for $v(0),a,v_1,D_1$ and
$e_\alpha(0)/e_h(0)$, and the left endpoint for $J$ in
\eqref{riccij}. In the first three rows, lower bounds for
$\xi$ are $0.136,0.212,0.293$. To estimate $c_3$ in
\eqref{cut:c3}, use the left endpoint for $v_1/a$. In fact,
for $s=1-\xi$ we have
\[
\frac{v_1}{a}=\tan(\pi s/2)\frac{\sqrt{1-s^2}}s,\qquad
\frac{\dd}{\dd s}\log\frac{v_1}{a}
=\frac{\pi}{\sin(\pi s)}-\frac1{s(1-s^2)}\ge0,
\]
where the inequality follows from Euler's product for
$\sin(\pi s)$. For the quotient in \eqref{cut:C1sharp},
take the upper bound for $v_1$ and the lower bound for $a$.
For $C_2$ up to $\xi=0.40$ use \eqref{cut:angcost} with
$\mathcal R\le1.81$ from \eqref{cut:conv}, $C\le v_1+a$
on the central arc and \eqref{angC} outside. The last two
bounds on $C_2$ follow from Table~\ref{cut:angles}.

For a direct check, insert the entries of Table~\ref{cut:jointTab}
and $X=0.067$ into the left side of \eqref{cut:joint}.
In row order the results are less than
\[
0.990,\quad0.996,\quad0.980,\quad0.987,\quad
0.982,\quad0.983,\quad0.993 .
\]

For the coefficient of $X$ in \eqref{jengain} use
\eqref{cut:kappa} and \eqref{cut:kappa1} at the left
endpoint of each interval. For the first three rows use the
actual values of $\xi(r)$. The resulting upper bounds for
$\rho+3(1-\rho)\kappa_1$ are, in row order,
\begin{equation}\label{cut:finalX}
	1.45,\quad1.63,\quad1.85,\quad2.03,\quad2.154,
	\quad2.17,\quad2.202 .
\end{equation}
For the first three rows we can also evaluate the right
side of \eqref{jengain} directly. Since $e_\alpha$ is even
and decreasing on $[0,\infty)$, \eqref{cut:Qmass} gives
\begin{equation}\label{cut:taildirect}
	\frac1{4\pi}\int_{|t|>Lh} Q(t)e_\alpha(t)\dd t
	\le \frac{\xi}{2}(1-\Phi_L)e_\alpha(Lh).
\end{equation}
Substitution in \eqref{cut:anglepars}, \eqref{cut:ell},
\eqref{cut:Phi} and \eqref{cut:ev} gives
\begin{equation}\label{cut:threeR}
	\begin{array}{c|ccc}
		r&0.20&0.30&0.40\\ \midrule
		R_0/(1+\ell)<&0.0041&0.0101&0.0201\\
		\xi(1-\Phi_L)e_\alpha(Lh)/2<&0.0063&0.0106&0.0176
	\end{array}
\end{equation}
Combining \eqref{jengain} with \eqref{cut:finalX},
\eqref{cut:taildirect} and \eqref{cut:threeR}, we obtain
\[
\begin{aligned}
	S(0.20)+1.45X&\ge1-0.0041-0.25\cdot0.0063>0.993,\\
	S(0.30)+1.63X&\ge1-0.0101-0.43\cdot0.0106>0.984,\\
	S(0.40)+1.85X&\ge1-0.0201-0.64\cdot0.0176>0.967 .
\end{aligned}
\]
Each inequality holds whenever $X_r\le X\le0.067$ for the
corresponding radius $r$.

\section{An integral in the radius}\label{sec:mean}

We now prove Lemma~\ref{intro:cut}. Our aim is to integrate the lower
bounds for $S(r)$ without replacing the maximum $X_r$ by a constant.
Recall from \eqref{cut:tailmass} that both $S(r)$ and $X_r$ involve
only the indices with $q_i>r$. By \eqref{intro:layers},
\begin{equation}\label{rad:layers}
	Z=\sum_{i=1}^{n-1}q_i^2x_i=\frac1n\sum_{i=1}^{n-1}t_i
	\ge\int_0^1 S(r)\dd(r^2).
\end{equation}
In this section write $x=\xi(r)$. Solving \eqref{cut:s1} for $r$
gives the change of variables
\begin{equation}\label{rad:change}
	r(x)=2\sin\frac{\pi x}{2(2+x)},\qquad y(x)=r(x)^2,\qquad
	0\le x\le1 .
\end{equation}
We use two polynomial lower bounds from \eqref{profile},
\begin{equation}\label{rad:profile}
	I(r(x))\ge J_1(x)=J(x)+0.12x^4(1-x),\qquad
	J(x)=1-x^2(0.47+0.24x+0.29x^2).
\end{equation}
We first integrate $J$ and then estimate how much the cut
and the change of strip width affect the integral.

\begin{lem}\label{radius}
	For each $L>0$, $\Phi_L(x)$ in \eqref{cut:Phi} decreases to
	$(2/\pi)\arctan L$ as $x\uparrow1$. Moreover,
	\begin{equation}\label{rad:basic}
		\int_0^1 J(x)y'(x)\dd x>0.6646,\qquad
		y'(x)<1.32\qquad(0.40\le x\le1).
	\end{equation}
\end{lem}
\begin{proof}
	After the substitution $t\mapsto ht$ in \eqref{cut:Qmass},
	$\Phi_L$ is the probability of $[-L,L]$ under the density
	proportional to $(\cosh(ut)-\cos u)^{-1}$, where $u=kh=\pi(1-x)$.
	For $0<u_1<u_2<\pi$ the quotient
	\[
	\frac{\cosh(u_2t)-\cos u_2}{\cosh(u_1t)-\cos u_1}
	\]
	increases with $|t|$. Indeed, in the series in $t^2$ the ratio of
	the constant coefficients is at most $(u_2/u_1)^2$, since
	$\sin v/v$ decreases for $0<v<\pi/2$. For $j\ge1$ the ratio of
	the coefficients of $t^{2j}$ is $(u_2/u_1)^{2j}$. On differentiating
	the quotient and pairing the terms with indices $(i,j)$ and
	$(j,i)$, each pair has nonnegative numerator. Thus the normalized
	density for $u_2$ exceeds the one for $u_1$ near zero and falls
	below it after their unique crossing on $(0,\infty)$. This proves
	monotonicity in $x$. The limit follows from \eqref{cut:Phi} since
	$\tan(\pi x/2)\tanh(L\eta)=\cot\eta\,\tanh(L\eta)\to L$.
	
	For the integral in \eqref{rad:basic}, put $v=\pi x/(2+x)$.
	As $0\le v\le\pi/3$, the alternating series for the cosine gives
	\[
	y=2-2\cos v\ge v^2-\frac{v^4}{12}
	+v^6\left(\frac1{360}-\frac{v^2}{20160}\right)
	\ge v^2-\frac{v^4}{12}+\frac{v^6}{370}.
	\]
	Since $J(1)=y(0)=0$, integration by parts gives
	\begin{equation}\label{rad:moment}
		\int_0^1 Jy'\dd x
		\ge\int_0^1(-J'(x))\left(v^2-\frac{v^4}{12}
		+\frac{\pi^6x^6}{370\cdot3^6}\right)\dd x .
	\end{equation}
	To evaluate the first two terms, substitute $t=2+x$, expand
	$-J'(t-2)$ and integrate powers of $t$ on $[2,3]$. This gives
	\[
	\begin{aligned}
		\int_0^1(-J'(x))\frac{x^2}{(2+x)^2}\dd x
		&=\frac{2026}{25}\log\frac32-\frac{2459}{75}>0.07222569,\\
		\int_0^1(-J'(x))\frac{x^4}{(2+x)^4}\dd x
		&=572\log\frac32-\frac{5798}{25}<0.00604184 .
	\end{aligned}
	\]
	Here $0.4054651081081<\log(3/2)<0.4054651081082$ follows by
	summing $2\sum_{j=0}^\infty 5^{-2j-1}/(2j+1)$ through $j=9$
	and bounding the remainder by a geometric series.
	Since $\int_0^1(-J'(x))x^6\dd x=0.3135$, the right side of
	\eqref{rad:moment} exceeds
	\[
	0.07222569\pi^2-0.00604184\frac{\pi^4}{12}
	+\frac{0.3135\pi^6}{370\cdot3^6}>0.6646.
	\]
	Differentiating \eqref{rad:change} gives
	\begin{equation}\label{rad:slope}
		y'(x)=\frac{4\pi\sin v}{(2+x)^2}
		=\frac{4\pi^2x}{(2+x)^3}\frac{\sin v}{v} .
	\end{equation}
	In \eqref{rad:slope}, $x/(2+x)^3$ increases and $\sin v/v$
	decreases. Split $[0.40,1]$ at $1/2$ and $2/3$. Use the
	right endpoint for the first factor and the bounds $1$,
	$\sin(\pi/5)/(\pi/5)$ and $\sin(\pi/4)/(\pi/4)$, respectively,
	for the second. The three products are less than $1.32$.
\end{proof}

\noindent\textit{Numerical bounds.}\enspace
We give details on how to reproduce the decimal bounds in the
tables. Machin's formula gives $3.1415926<\pi<3.1415927$.
For $\alpha=\pi/2-\arcsin(r/2)$, truncate the series for
$\arcsin$ after the term in $(r/2)^{17}$. The error is at most
$(r/2)^{19}/(19(1-r^2/4))$. Reduce angles to $[0,\pi/4]$
and use the alternating series for the sine and cosine through
the terms in $v^{11}$ and $v^{10}$, respectively. Bounds on an
arctangent can be checked by taking tangents. For $0\le v\le1$,
the error in $\sum_{j=0}^{10}v^j/j!$ as an approximation to
$e^v$ is at most $3/11!$. For $1\le v\le2$, put
$z=(v-1)/(v+1)$ and use
\[
0\le \log v-2\sum_{j=0}^5\frac{z^{2j+1}}{2j+1}
\le\frac{2z^{13}}{13(1-z^2)} .
\]
For other arguments use repeated halving for the exponential
and multiplication by powers of two for the logarithm.
Bounds on square roots can be checked by squaring.

Two monotonicity properties will be useful. First, $J_1$ is
concave as a function of $y$. Indeed, \eqref{rad:profile}
and \eqref{rad:slope} give
\begin{equation}\label{rad:decrease}
	-\frac{\dd J_1}{\dd y}
	=\frac{(0.94+0.72x+0.68x^2+0.60x^3)(2+x)^3}{4\pi^2}\frac v{\sin v},
	\qquad v=\frac{\pi x}{2+x},
\end{equation}
and both factors on the right of \eqref{rad:decrease} increase
with $x$. Second, $x(2/r(x)-1)$ decreases on $(0,1]$. To see
this, write the function as $x(\csc(v/2)-1)$. Euler's product
for the sine gives nonnegative coefficients for the positive
powers in the Laurent expansion of the cosecant. The pole
contributes an affine function after multiplication by $x$,
and $x(x/(2+x))^j$ is convex for each $j\ge1$. The derivative
at $x=1$ is $1-2\sqrt3\,\pi/9<0$, proving the assertion.

\subsection{Integrating the bound for \texorpdfstring{$S(r)$}{S(r)}}
Take $L=1.5$ and let $x_0=\xi(0.40)$, so that
$0.293<x_0<0.295$ and $y(x_0)=0.16$. For $0<r<0.40$
we use $S(r)\ge S(0.40)$. We will prove the more precise
form of \eqref{intro:tail}
\begin{equation}\label{initialcost}
	Z>0.635+\frac{0.16-C}{n},\qquad
	C=0.48\cdot0.93\,nX_{0.40}+\int_{0.40}^1 3\kappa nX_r\dd(r^2).
\end{equation}

\begin{proof}[Proof of \eqref{initialcost}]
	\par\medskip
	\noindent\textbf{Step 1: Increase the strip width.}\enspace
	For $x_0\le x\le0.80$ we use \eqref{cut:widebound}.
	The choices in Table~\ref{rad:strip} work for $1.5\le L\le2$.
	Here $a,v,b,H'$ and $V$ are given by \eqref{cut:widerpars}
	and \eqref{cut:Vwide}. The column headed $C$ refers to
	\eqref{widercost} only. For $x>0.80$ we use \eqref{hand:cutbound}.
	\begin{table}[htbp]
		\centering
		\begin{estimates}
			\begin{array}{c|cc|cccc}
				x\le&\theta&C& b>& v<&a<& V/a<\\ \midrule
				0.54&1/3&1.85&0.790&1.283&0.751&1.46\\
				0.60&1/2&1.81&0.820&1.348&0.810&1.45\\
				0.70&0.70&1.79&0.872&1.445&0.892&1.46\\
				0.80&0.81&1.78&0.910&1.515&0.952&1.462
			\end{array}
		\end{estimates}
		\caption{Parameters in \eqref{widercost}. Use the first row with upper
			endpoint at least $x$.}
		\label{rad:strip}
	\end{table}
	For fixed $\theta$, $a$ and $v$ increase with $x$, whereas
	$b$ and $\lambda'H'$ decrease. Thus $V/a$ increases by
	\eqref{cut:Vwide}. Check the first inequality of
	\eqref{widercost} at $L=1.5$ and the second at the right
	endpoint of each row of Table~\ref{rad:strip}.
	
	Write $\chi_L=(1+\Phi_L)/2$. By Lemma~\ref{radius},
	$\chi_L>0.812$ for $L\ge1.5$. With $I'$ and $R$ as in
	\eqref{cut:widebound} and \eqref{wider}, we claim
	\begin{equation}\label{rad:gain}
		\begin{aligned}
			I'-R-J_1&\ge
			\begin{cases}
				0.15x^2,&x_0\le x\le0.54,\\
				0.12x^2,&0.54<x\le0.60,
			\end{cases}\\
			\chi_L(I'-J_1)-R&\ge
			\begin{cases}
				0.045x^2,&0.60<x\le0.70,\\
				0.018x^2,&0.70<x\le0.80.
			\end{cases}
		\end{aligned}
	\end{equation}
	Put $c=\cos(\pi x/2)=H/\alpha$ and $c'=c/b=H'/\alpha$.
	Replacing $c$ by $c'$ in \eqref{cut:Rfirst} multiplies
	$R_1$ by
	\begin{equation}\label{rad:omega}
		\omega=\frac{1-c'}{1-c}\frac{1+x+2c}{1+x+2c'}
		=\frac{\theta(1+c)}{b(b+c)}\left(1-\frac{2(c'-c)}{1+x+2c'}\right).
	\end{equation}
	For $1-B$ in \eqref{cut:Bdiff} the multiplier is at most
	$\omega$, since $(1+x)^2-c'\le(1+x)^2-c$ and
	\[
	\frac{(1+x+c)^2}{(1+x+c')^2}\le\frac{1+x+2c}{1+x+2c'} .
	\]
	The polynomial comparison \eqref{cut:rational}--\eqref{cut:remainder}
	therefore gives
	\begin{equation}\label{rad:gaincheck}
		1-I'\le\omega(1-J_1),\qquad
		\frac{I'-J_1}{x^2}\ge (1-\omega)\frac{1-J_1}{x^2}.
	\end{equation}
	We evaluate \eqref{rad:gaincheck} using Table~\ref{rad:width}.
	\begin{table}[htbp]
		\centering
		\begin{estimates}
			\begin{array}{c|cccccc}
				{[u,w]}&(1-J_1)/x^2>&\omega<&x(2/r-1)<&a/x<&V/a<&R/x^2<\\ \midrule
				{[0.293,0.35]}&0.557&0.376&1.18&1.516&1.29&0.192\\
				{[0.35,0.4]}&0.579&0.389&1.164&1.494&1.318&0.192\\
				{[0.4,0.45]}&0.600&0.404&1.146&1.47&1.37&0.192\\
				{[0.45,0.5]}&0.623&0.424&1.132&1.444&1.41&0.192\\
				{[0.5,0.54]}&0.647&0.442&1.119&1.415&1.46&0.192\\
				{[0.54,0.6]}&0.668&0.645&1.11&1.390&1.45&0.105\\
				{[0.6,0.7]}&0.701&0.849&1.10&1.349&1.46&0.040\\
				{[0.7,0.8]}&0.762&0.942&1.07&1.273&1.47&0.016
			\end{array}
		\end{estimates}
		\caption{Bounds for the two terms in the strip comparison \eqref{rad:gain}.}
		\label{rad:width}
	\end{table}
	For each interval $[u,w]$ use $(1-J_1(u))/u^2$ in the
	first numerical column. In the second expression in
	\eqref{rad:omega}, evaluate the first factor at $w$.
	In the second factor use $1+x+2c'\le3+w$ and the smaller
	endpoint value of $c'-c$. This is valid because
	$c/\sqrt{\theta+(1-\theta)c^2}-c$ is concave in $c$.
	Both $x(2/r-1)$ and $a/x=\sin(\pi x/2)/x$ decrease.
	For the last column of Table~\ref{rad:width} use
	\begin{equation}\label{rad:Rscaled}
		\frac{R}{x^2}
		=\frac{x(2/r-1)}{b}\left(\frac ax\right)^3
		\frac Va\,\frac{\arctan t+t/(1+t^2)-2\theta t}{2\pi^2},
		\qquad t=\sqrt{\theta^{-1}-1}.
	\end{equation}
	The final factor in \eqref{rad:Rscaled} is less than
	$0.0321,0.0195,0.0087,0.0043$ in the four rows of
	Table~\ref{rad:strip}, respectively. For example, the
	first row of Table~\ref{rad:width} gives
	$(1-0.376)0.557-0.192>0.15$. For the last two rows
	multiply the lower bound in \eqref{rad:gaincheck} by
	$0.812$ before subtracting $R/x^2$. This proves \eqref{rad:gain}.
	
	\par\medskip
	\noindent\textbf{Step 2: Estimate the tails for $x_0\le x\le0.60$.}\enspace
	We return to $L=1.5$. The proof of \eqref{weightedcut}
	bounds $e_{H'}$ on the tail by its value at $Lh$. We can
	improve the bound by integrating the exponential decay of
	$e_{H'}$ against $Q$. Put
	\begin{equation}\label{rad:decay}
		g=\begin{cases}k&x\le0.5,\\k/\sin(\pi x)&x>0.5,\end{cases}
		\qquad
		\beta=\frac{\lambda'\sinh(\lambda' Lh)}{\cosh(\lambda' Lh)+\cos(\lambda' H')}.
	\end{equation}
	Differentiating \eqref{cut:Q} and \eqref{cut:ev} gives
	$-(\log Q)'(t)\le g$ and $-(\log e_{H'})'(t)\ge\beta$ for
	$t\ge Lh$. In fact, $-(\log Q)'(t)$ equals
	$k\sinh(kt)/(\cosh(kt)+\cos(\pi x))$. Its supremum on
	$t\ge0$ is $g$. Moreover, $-(\log e_{H'})'(t)$ increases because $\cos(\lambda'H')\ge0$.
	
	Normalize $Q(Lh+t)$ to a probability density on $t\ge0$.
	Its ratio to $ge^{-gt}$ increases, so the two densities
	cross once. Integrating the decreasing function $e^{-\beta t}$
	against the first density gives at most $g/(g+\beta)$.
	Using $e_{H'}(Lh+t)\le e_{H'}(Lh)e^{-\beta t}$ on both
	tails of the integral in \eqref{cut:widebound} and evaluating
	their $Q$-mass by \eqref{cut:Qmass}, we obtain
	\begin{equation}\label{rad:tail}
		S(r)+3\kappa X_r\ge I'-R-\tfrac12(1-\Phi_L(x))f(x),
		\qquad f(x)=x e_{H'}(Lh)\,\frac{g}{g+\beta}.
	\end{equation}
	Table~\ref{rad:tails} gives the bounds for \eqref{rad:tail}.
	The last column gives lower bounds on $\Phi_L$ up to
	$x=0.35,0.45,0.55$, respectively.
	\begin{table}[htbp]
		\centering
		\begin{estimates}
			\begin{array}{c|ccccc}
				x&x e_{H'}(Lh)<&g/(g+\beta)<& f(x)<&\Phi_L(x)>&
				\Phi_L\text{ on the first part}>\\ \midrule
				x_0 &0.57&0.75&0.43&0.935&\\
				{[x_0,0.4]}&0.735&0.77&0.57&0.910&0.924\\
				{[0.4,0.5]}&0.84&0.805&0.68&0.875&0.895\\
				{[0.5,0.6]}&0.85&0.85&0.73&0.838&0.857
			\end{array}
		\end{estimates}
		\caption{Bounds for the loss in \eqref{rad:tail} with $L=1.5$.}
		\label{rad:tails}
	\end{table}
	The last two columns of Table~\ref{rad:tails} follow from \eqref{cut:Phi} and
	Lemma~\ref{radius}. For the first two columns split
	$[0.50,0.60]$ at $0.54$, where the choice of $\theta$ changes.
	On each subinterval use $\lambda'=(2+x)/(1+x+c')$ and
	\begin{equation}\label{rad:etail}
		x e_{H'}(Lh)=
		\frac{x\tan\alpha\,\lambda'\sin(\lambda'H')}
		{\cosh(\lambda'Lh)+\cos(\lambda'H')}.
	\end{equation}
	In \eqref{rad:etail} take $x\tan\alpha,\lambda'$ and
	$\cosh(\lambda'Lh)$ at the right endpoint, and the sine and
	cosine at the left endpoint. In \eqref{rad:decay} take $g$
	at the right endpoint. To bound $\beta$ from below, take
	the factor $\lambda'$ at the left endpoint and both angles
	$\lambda'Lh,\lambda'H'$ at the right.
	
	For the endpoint choices, $x\tan\alpha$ increases because
	$\sin(\pi x/(2+x))\ge2\pi x/(2+x)^2$ by $\sin v\ge v-v^3/6$.
	The function $c'$ is concave in $x$ and $c'(0)=1$, so
	$\lambda'$ increases. Also $\lambda'H'=\pi c'/(1+x+c')$
	decreases. Differentiating $\lambda'h=\pi(1-x)/(1+x+c')$
	and using $|\dd c'/\dd x|\le\pi/(2\sqrt\theta)$ on
	$[x_0,0.60]$ shows that $\lambda'h$ decreases as well.
	
	Using the upper bounds for $f$ in Table~\ref{rad:tails}
	makes the loss in \eqref{rad:tail} nondecreasing. On $r<0.40$
	use the loss at $x_0$, which is below $0.014$. By
	\eqref{rad:change}, the other three intervals have lengths
	at most $0.108,0.115,0.122$ in $y$, and their first parts have
	lengths at least $0.054,0.055,0.059$. Thus the integrated
	loss up to $x=0.60$ is less than
	\begin{multline}\label{rad:tailloss}
		0.16\cdot0.014+0.285(0.108\cdot0.090-0.054\cdot0.014)\\
		{}+0.34(0.115\cdot0.125-0.055\cdot0.020)
		+0.365(0.122\cdot0.162-0.059\cdot0.019)<0.0162 .
	\end{multline}
	
	\par\medskip
	\noindent\textbf{Step 3: Estimate the loss for $0.60\le x\le1$.}\enspace
	On $(0.60,0.80]$ use \eqref{cut:widebound} and
	\eqref{rad:gain}, and on $(0.80,1]$ use \eqref{hand:cutbound}.
	In both cases the term involving $J_1$ is $\chi_L J_1$.
	To estimate the loss $(1-\Phi_L)J/2$, differentiate
	\eqref{cut:Phi} with $L=1.5$ to obtain
	\begin{equation}\label{rad:phislope}
		(x\Phi_L)'=\frac{\sinh(Lz)-L\sin z}{\cosh(Lz)-\cos z}\le z/2,\qquad z=\pi(1-x).
	\end{equation}
	To verify the inequality in \eqref{rad:phislope}, multiply
	the denominator by $z/2$ and subtract the numerator.
	The coefficient of $z^{2j+1}$ in the difference is
	$(j-1)(L^{2j}-(-1)^j)/(2j+1)!\ge0$ for every $j\ge0$.
	With $s=1-x$, integration up to $1$ yields
	\begin{equation}\label{rad:phi}
		\Phi_L(x)\ge\frac{0.625-\pi s^2/4}{1-s}
		\ge0.625+0.518s+0.267s(0.40-s).
	\end{equation}
	Here $\Phi_L(1)=(2/\pi)\arctan(1.5)>0.625$. For the second
	inequality multiply by $1-s$ and check the resulting concave
	quadratic after cancelling $s$ on $[0,0.40]$.
	
	Using \eqref{rad:slope} on four successive intervals of
	length $0.10$, with $\sin v/v$ at the left endpoint and
	$x/(2+x)^3$ at the right, gives $y'<1.29$. Since
	$J(1-s)=2.82s-2.93s^2+1.40s^3-0.29s^4$, \eqref{rad:phi}
	gives
	\begin{equation}\label{rad:outerloss}
		\int_{0.60}^1\frac{1-\Phi_L}{2}Jy'\dd x
		\le0.645\int_0^{0.40}
		(0.375-0.518s-0.267s(0.40-s))J(1-s)\dd s<0.026 .
	\end{equation}
	
	\par\medskip
	\noindent\textbf{Step 4: Integrate the polynomial lower bounds.}\enspace
	Replacing $J(x)$ by $J(x_0)$ for $r<0.40$ costs at most
	\begin{equation}\label{rad:firstloss}
		0.16(1-J(0.295))-\frac{4\cdot0.47}{\pi^2}
		\int_0^{0.16}y\dd y<0.0055,
	\end{equation}
	since \eqref{rad:change} gives $x\ge2r/\pi$. By
	\eqref{rad:slope}, $y''$ has the sign of
	$\pi\cot(\pi x/(2+x))-(2+x)$, a decreasing function.
	Thus $y'$ takes its minimum on each interval at an endpoint.
	In particular,
	\begin{equation}\label{rad:slopemin}
		\begin{array}{c|ccc}
			x &[0.293,0.40]&[0.40,0.54]&[0.54,1]\\ \midrule
			y'(x)>&0.93&1.09&1.20
		\end{array}
	\end{equation}
	On $[0.40,1]$ in the $x$ variable, \eqref{rad:profile} and
	\eqref{rad:slopemin} show that the contribution of
	$\chi_L(J_1-J)$ exceeds
	\begin{equation}\label{rad:polyadd}
		0.812\cdot0.12\left(1.09\int_{0.4}^{0.54}+1.20\int_{0.54}^1\right)x^4(1-x)\dd x>0.00365 .
	\end{equation}
	By \eqref{rad:gain} and \eqref{rad:slopemin}, the increase
	due to the wider strip exceeds
	\begin{equation}\label{rad:stripadd}
		\begin{aligned}
			&0.15\left(0.16\cdot0.293^2+0.93\int_{0.295}^{0.4}x^2\dd x+
			1.09\int_{0.4}^{0.54}x^2\dd x\right)\\
			&\quad +1.20\left(0.12\int_{0.54}^{0.6}+0.045\int_{0.6}^{0.7}
			+0.018\int_{0.7}^{0.8}\right)x^2\dd x>0.0152 .
		\end{aligned}
	\end{equation}
	Combining \eqref{rad:basic}, \eqref{rad:tailloss},
	\eqref{rad:outerloss} and \eqref{rad:firstloss} with
	\eqref{rad:polyadd} and \eqref{rad:stripadd}, we get
	\begin{equation}\label{rad:sum}
		\int_0^1 S(r)\dd(r^2)+\frac Cn>
		0.6646-0.0055-0.0162-0.026+0.00365+0.0152>0.6357 .
	\end{equation}
	
	\par\medskip
	\noindent\textbf{Step 5: Use the intervals between jumps of $S$.}\enspace
	On $[x_0,0.60]$ the lower bound for $S+3\kappa X_r$ in
	\eqref{rad:gain} and \eqref{rad:tail} decreases at rate at
	least $0.28$ with respect to $y$. Indeed, the loss from
	Table~\ref{rad:tails} is nondecreasing, and the smallest
	possible rate for $J_1+0.15x^2$ is bounded below by the
	right side of \eqref{rad:decrease} at $x=0.293$ with
	$0.94$ replaced by $0.64$. On $[0.60,1]$ the rate is at
	least $0.64$. Use the derivative of $0.812J_1+0.045x^2$
	at $x=0.60$ and the monotonicity of $\Phi_L$. The
	coefficients of $x^2$ in \eqref{rad:gain} change only
	by downward jumps.
	
	Split $[0.16,1]$ at $y(0.60)$ and at the jumps of $S(\sqrt y)$.
	There are at most $n$ pieces, since $q_*=1$ leaves at most
	$n-2$ interior jumps. On each piece $S$ and $X_r$ are constant
	and $\kappa$ is nondecreasing by \eqref{cut:kappa}. If the
	piece has length $l$ and the lower bound decreases at rate
	at least $v$, its integral underestimates the integral of
	$S+3\kappa X_r$ by at least $\int_0^l vt\dd t=vl^2/2$.
	The two ranges have lengths greater than $0.342$ and
	$0.497$ in $y$. Cauchy's inequality gives a total gain of at least
	\begin{equation}\label{rad:jumps}
		\frac{(0.342\sqrt{0.28}+0.497\sqrt{0.64})^2}{2n}>\frac{0.16}n.
	\end{equation}
	Adding \eqref{rad:jumps} to the numerical lower bound in
	\eqref{rad:sum} and using \eqref{rad:layers} proves \eqref{initialcost}.
\end{proof}
\begin{proof}[Conclusion of the proof of Lemma~\ref{intro:cut}]
	The function $s\mapsto X_s$ is nonincreasing. Since $\kappa\le1$,
	the error in \eqref{initialcost} satisfies
	\[
	\frac Cn\le 0.48X_{0.4}+3\int_{0.4}^1 X_s\dd(s^2)
	\le 3\int_0^1 X_s\dd(s^2),
	\]
	where $0.48=3(0.4)^2$. Substitution gives \eqref{intro:tail}.
\end{proof}

\subsection{An initial bound for \texorpdfstring{$n\ge35$}{n >= 35}}
We begin the proof of Proposition~\ref{intro:concentration}(ii)
for $n\ge35$ by estimating the mean of the $t_i$. Write
\begin{equation}\label{initial}
	a_0=\frac1{n-1}\sum_{i=1}^{n-1}t_i=\frac{nZ}{n-1},
	\qquad D=-\log a_0 .
\end{equation}
If $n\max_{1\le i\le n-1} x_i\le H$, $H\ge 1$, then \eqref{initialcost} gives
\begin{equation}\label{initialH}
	(n-1)a_0>0.635n+0.16-2.79(1+\log H)-0.039 .
\end{equation}
By \eqref{weight}, $nX_r\le\min\{H,r^{-2}\}$.
For $0<y\le0.16$ the value of the minimum at $0.16$
does not exceed its value at $y$. The contribution to $C$
from the constant coefficient $3\cdot0.93$ is therefore at most
\[
2.79\int_0^1\min\{H,1/y\}\dd y=2.79(1+\log H).
\]
By \eqref{cut:kappa}, $3\kappa$ increases by $0.03$, $0.06$
and $0.045$ at $x=0.70,0.80,0.90$, respectively. Since
$y(0.70)>0.62$, $y(0.80)>0.75$ and $y(0.90)>0.877$, the
additional contribution is at most
\[
0.03\log(1/0.62)+0.06\log(1/0.75)+0.045\log(1/0.877)<0.039 .
\]
Substitute in \eqref{initialcost} to obtain \eqref{initialH}.

\noindent\textbf{Case I: $n\ge36$.}\enspace
For $q_i^2\le0.417$ we have $x_i\le0.0663$ by
\eqref{smallcap}. Otherwise $nx_i\le1/0.417<2.4$ by
\eqref{weight}. Take $H=\max\{0.0663n,2.4\}$ in
\eqref{initialH}. At $n=36$ the right side exceeds
$35e^{-0.68}$ by more than $0.016$. Its derivative on
either side of the change in $H$ is at least
$0.635-2.79/36>e^{-0.68}$. Hence $a_0>e^{-0.68}$,
or equivalently $D<0.68$.

\subsection{An improvement for small radii}
Suppose $X_{0.40}\le0.068$. We claim that we may replace
$\kappa=0.93$ by $0.775$ on $[x_0,0.50]$ in \eqref{initialcost}.
Apply Lemma~\ref{ricci} with $L=1.5$, $\theta=1/3$ and $C=1.85$
in \eqref{cut:C12}. Table~\ref{rad:ricci} verifies
\eqref{cut:budget}.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|ccccc|ccc}
			x&D_1<&a<&v<&b>&e_h(0)>&J<& C_2<& C_1D_1 J/e_h(0)<\\ \midrule
			{[x_0,0.4]}&1.350&0.589&1.080&0.877&2.27&2&0.50&3.2\\
			{[0.4,0.45]}&1.384&0.650&1.156&0.847&1.88&1.39&0.64&3.0\\
			{[0.45,0.48]}&1.404&0.685&1.200&0.829&1.70&1.22&0.726&3.0\\
			{[0.48,0.50]}&1.415&0.7072&1.225&0.8164&1.593&1.13&0.791&3.04
		\end{array}
	\end{estimates}
	\caption{Bounds for the two terms in \eqref{cut:budget} when $\theta=1/3$.}
	\label{rad:ricci}
\end{table}
For the first five numerical columns use the right endpoint
in \eqref{cut:widerpars}, \eqref{cut:ev} and \eqref{cut:kappa1}.
For $J$ use the left endpoint in \eqref{riccij}, with $0.293$
in place of $x_0$. The endpoint choices follow from the
monotonicity used in \eqref{cut:fullgain}. For $C_1,C_2$
use \eqref{cut:C12} with $V/a<1.46$. In particular, even
in the last row of Table~\ref{rad:ricci} we have
$0.791+0.068\cdot3.04<1$. Since $D_1>1.265$,
\eqref{cut:kappa1} gives $\kappa_1<0.775$. The new coefficient
is still nondecreasing, so the gain in \eqref{rad:jumps}
is unchanged.

Consequently, if $nX_r\le\min\{H,r^{-2}\}$, we may add
\begin{equation}\label{riccigain}
	0.177\min(H,2.60)
\end{equation}
to the right side of \eqref{initialH}. In fact,
$0.381<y(0.50)<1/2.60$ by \eqref{rad:change}. The decrease
in the upper bound for $C$ is therefore at least
$3(0.93-0.775)\cdot0.381\min\{H,2.60\}$, which exceeds
\eqref{riccigain}.

\noindent\textbf{Case II: $n=35$.}\enspace
The split at $q_i^2=0.417$ still permits $H=2.4$.
To check $X_{0.40}\le0.068$ we split instead at $0.435$.
For $q_i^2\le0.435$ the parameter $t$ in \eqref{cut:capB}
satisfies $t<0.243$, and $x_i\le B(0.435)<0.0677$.
For $q_i^2>0.435$ use $x_i<1/(35\cdot0.435)<0.068$.
Thus \eqref{initialH} and \eqref{riccigain} give
\[
34a_0>0.635\cdot35+0.16-2.79(1+\log2.4)-0.039
+0.177\cdot2.4>34e^{-0.68}.
\]
We have proved $D<0.68$ for every $n\ge35$.

\section{Centering all critical points in the component}\label{hand:sec:center}

Take $I=\{i:\zeta_i\in\Omega\}$ and $m_0=n-1$ in
\eqref{cut:weights}. As $t_i=0$ outside $I$, the sum $Z$
is exactly \eqref{rad:layers} and $a=a_0=e^{-D}$ by
\eqref{initial}. In particular,
\begin{equation}\label{rad:weights}
	\lambda_i=\frac{t_i}{(n-1)a_0}\quad(i\in I),\qquad
	\bar d\le D,\qquad \av\beta=0 .
\end{equation}
We use the center $b$ and the map $\varphi$ in \eqref{cut:centered}.
All averages in the rest of the proof use \eqref{rad:weights}.
We need two consequences of centering. The first controls each
$|\beta_i|$ separately. The second controls the product of the
disk distances from an arbitrary point to the $\beta_i$.

\subsection{The distance of a critical point from the center}
Recall the definitions of $d_0,T_i,u,G,\delta,d_c$ in
\eqref{cut:xcenter}--\eqref{cut:moments}. By \eqref{cut:centerbounds},
$\sqrt{d_0}\le\sqrt{d_c}+\sqrt G$ and $\sqrt G\le\delta/\sqrt2$.
Also $\sqrt{T_i}=\|K_{\beta_i}\|_{\mathcal D}$, so the triangle
inequality and \eqref{dist} give
\begin{equation}\label{hand:simple}
	\sqrt{d_0}\le\sqrt {d_c}+\delta/\sqrt2,\qquad
	T_i\le(\sqrt{d_i}+\sqrt{d_0})^2 .
\end{equation}
For $\bar d\le1/2$, the function
$\sqrt t+(\bar d-t)/\sqrt2$ increases on $[0,\bar d]$.
As $\delta=\bar d-d_c$, \eqref{hand:simple} gives $d_0\le\bar d$.

A better estimate is available if we separate the linear
coefficient of $K_{\beta_i}$. Write $s(t)=1-e^{-t}$. We claim
\begin{equation}\label{hand:radial}
	d_i\ge\left(\sqrt{J(T_i,G)}-\sqrt {d_c}\right)_+^2,\qquad
	J(t,G)=s(t)+\left(\sqrt{t-s(t)}-\sqrt G\right)_+^2 .
\end{equation}
Indeed, $\bar K$ has zero linear coefficient by \eqref{rad:weights}.
The linear term of $K_{\beta_i}$ has squared norm
$|\beta_i|^2=s(T_i)$, and the remaining terms have squared
norm $T_i-s(T_i)$. Orthogonality and the reverse triangle
inequality give $\|K_{\beta_i}-\bar K\|_{\mathcal D}^2\ge J(T_i,G)$.
Applying the triangle inequality to $K_{\beta_i}-F$ and using
\eqref{dist} and \eqref{cut:centerbounds} proves \eqref{hand:radial}.

We will also use a sharper bound on $G$. The right side
of \eqref{cut:entropy} has derivative $\delta-\arctanh u$
with respect to $u$. Its maximum occurs at $u=\tanh\delta$,
so $G\le\log\cosh\delta$. Jensen's inequality gives
$-\log(1-u)\le\av T=\delta+G$. Hence
\begin{equation}\label{rad:entropy}
	u\le\tanh\delta,\qquad G+\log(1+u)\le\delta .
\end{equation}
Indeed, $1-u\ge e^{-\delta}/\cosh\delta=1-\tanh\delta$,
and $(1+\tanh\delta)\cosh\delta=e^\delta$.
For $D\le d$ put $\tau=\tanh(d-d_c)$. Since
$\delta=\bar d-d_c\le d-d_c$, we have
\begin{equation}\label{hand:ratio}
	u\le\tau,\qquad C_0:=a_0\exp(d_c-G)\ge1-\tau .
\end{equation}
For the second inequality in \eqref{hand:ratio} use
$C_0=e^{-D+d_c-G}\ge e^{-(d-d_c)}/\cosh(d-d_c)$.

\subsection{A product of disk distances}
For $|z|=r<1$ we claim that
\begin{equation}\label{hand:mass}
	\prod_{i\in I}\left|\frac{z-\beta_i}{1-\bar\beta_i z}\right|
	\le\left(\frac{r^2+u}{1+ur^2}\right)^{(n-1) C_0/(2(1-u))}.
\end{equation}
If $z=\beta_i$ for some $i\in I$, the product vanishes.
Otherwise, integrate the logarithmic derivative of an affine
function to obtain
\begin{equation}\label{rad:logfactor}
	-\log\left|\frac{z-\beta_i}{1-\bar\beta_i z}\right|^2=
	\int_{r^2}^1\frac{1-|\beta_i|^2}
	{v+(1+r^2-v)|\beta_i|^2-2\Rea(\bar\beta_i z)}\dd v.
\end{equation}
The denominator in \eqref{rad:logfactor} has endpoint values
$|z-\beta_i|^2$ and $|1-\bar\beta_i z|^2$. Both are positive.
Writing the denominator as $D_i(v)$, the sum of the integrands
is, by \eqref{rad:weights},
\begin{equation}\label{rad:productmean}
	\begin{aligned}
		(n-1)a_0\av\frac{e^{d_i-T_i}}{D_i(v)}
		&\ge\frac{(n-1)a_0\exp(\bar d-\av T)}
		{\exp(\av\log D_i(v))}\\
		&\ge\frac{(n-1)a_0\exp(\bar d-\av T)}{\av D_i(v)}
		=\frac{(n-1)C_0}{v+(1+r^2-v)u}.
	\end{aligned}
\end{equation}
The two inequalities are the weighted arithmetic--geometric
mean inequality. In the equality we used $\av\beta=0$ and
$\bar d-\av T=d_c-G$. Integrating \eqref{rad:productmean}
from $r^2$ to $1$ yields
\[
-\log\prod_{i\in I}\left|\frac{z-\beta_i}{1-\bar\beta_i z}\right|^2
\ge \frac{(n-1)C_0}{1-u}\log\frac{1+ur^2}{r^2+u},
\]
which proves \eqref{hand:mass}.

\section{A sharper estimate for the critical values}\label{hand:sec:power}

Use the centered map $\varphi$ from \eqref{cut:centered} with
all indices $i\in I$. Recall from \eqref{cut:blaschke} that
$v_0=p(b)$, $Q=|v_0|$ and $Y$ is the finite Blaschke product
fixing $0$ and $1$ with critical points $\beta_i$, $i\in I$.
Our first task is to bound $|Y|$ on a disk centered at $0$.
The resulting bound on the outer annulus will give a lower
bound for $T_i$ when $q_i$ is small.

\subsection{A power bound for \texorpdfstring{$n\ge36$}{n >= 36}}
Combining Lemma~\ref{productder} and \eqref{hand:mass}, we obtain
\begin{equation}\label{rad:der}
	\frac{(1-|z|^2)|Y'(z)|}{1-|Y(z)|^2}
	\le n V_0(r^2)^{(n-1)/2},\qquad
	V_0(s)=\left(\frac{s+u}{1+us}\right)^{C_0/(1-u)},
\end{equation}
where $r=|z|$. By \eqref{cut:moments} and \eqref{rad:weights},
$C_0=\exp(-D+\bar d-\av T)\le e^{-\av T}\le1-u$.
Thus $V_0$ is concave, being the composition of the increasing
concave power $t^{C_0/(1-u)}$ with the concave function
$(s+u)/(1+us)$.

Suppose $n\ge36$ and $D\le d\le0.68$. In
Table~\ref{rad:coeff} choose the smallest $\hat d\ge d$
and take $b_2,B_0$ from that row. Write $R=-\log b_2$
and $\sigma_0=b_2^2$. With $\tau$ from \eqref{hand:ratio}, set
\begin{equation}\label{rad:powerpars}
	v=V_0(\sigma_0),\qquad
	\ell=\frac{(1-\tau^2)\sigma_0}{(\sigma_0+\tau)(1+\tau\sigma_0)},\qquad
	U_0=\frac{B_0 n b_2}{(n-1)\ell(1-\sigma_0)}.
\end{equation}
Differentiating $V_0$ and using \eqref{hand:ratio} gives
\begin{equation}\label{rad:slopeV}
	\frac{\sigma_0 V_0'(\sigma_0)}{v}
	=\frac{C_0(1+u)\sigma_0}{(\sigma_0+u)(1+u\sigma_0)}\ge\ell
\end{equation}
since the fraction in \eqref{rad:slopeV} decreases with
$u$ for fixed $C_0$. The tangent at $\sigma_0$ now gives
\begin{equation}\label{rad:Vline}
	V_0(\sigma_0t^2)\le v(1-\ell+\ell t^2),\qquad 0\le t\le1.
\end{equation}

\par\medskip
\noindent\textbf{Step 1: Integrate the derivative on a radius.}\enspace
Set $s=(n-1)\ell/2$, $\kappa=\sigma_0/(1-\sigma_0)$ and $z=1-t^2$. We claim that
\begin{equation}\label{integrate}
	\int_0^1(1-\ell z)^{(n-1)/2}\frac{\dd t}{1+\kappa z}
	\le \frac{B_0}{2s}.
\end{equation}
In Table~\ref{rad:coeff} the lower bound on $\ell$ follows
from \eqref{rad:powerpars} at $\tau=\tanh\hat d$. The bound
on $s$ uses $n-1\ge35$. We will use the last two columns to
estimate the exponent in Step~2.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|ccccc|cc}
			\hat d&b_2&\ell>&s\ge&a&B_0&U_*&c_0\\ \midrule
			0.15 &0.70&0.697&12.19&0.70 &1    &2.03&31.55\\
			0.22 &0.70&0.595&10.41&0.70 &1    &2.38&30.3\\
			0.32 &0.60&0.436& 7.63&0.56 &1.004&2.23&29.8\\
			0.40 &0.60&0.365& 6.38&0.56 &1.004&2.66&28.4\\
			0.50 &0.56&0.277& 4.84&0.45 &1.039&3.16&26.5\\
			0.55 &0.52&0.231& 4.04&0.37 &1.081&3.44&25.4\\
			0.58 &0.49&0.203& 3.55&0.315&1.123&3.68&24.55\\
			0.60 &0.49&0.194& 3.39&0.315&1.132&3.88&24.0\\
			0.62 &0.49&0.186& 3.25&0.315&1.141&4.08&23.5\\
			0.645&0.49&0.176& 3.08&0.315&1.154&4.36&22.8\\
			0.68 &0.49&0.164& 2.87&0.315&1.171&4.75&21.77
		\end{array}
	\end{estimates}
	\caption{Parameters for \eqref{integrate} and \eqref{degree}.
		The column $U_*$ gives an upper bound for $U_0$.}
	\label{rad:coeff}
\end{table}
Put $c=s\ell/2$. In each row of Table~\ref{rad:coeff},
$a\le\kappa$, $a\kappa\le c$ and $(1-a)(1+\kappa)(1+c)\ge1$.
For $0\le z\le1$ it follows that
\begin{equation}\label{rad:integrand}
	\frac{(1-\ell z)^{(n-1)/2}}{1+\kappa z}
	\le\frac{\exp(-sz)}{(1+\kappa z)(1+c z^2)}
	\le(1-az)\exp(-sz).
\end{equation}
For the first inequality in \eqref{rad:integrand} use
$\log(1-\ell z)\le-\ell z-\ell^2z^2/2$ and $e^{cz^2}\ge1+cz^2$.
For the second, expand $(1-az)(1+\kappa z)(1+cz^2)-1$.
Only the coefficient of $z^4$ can be negative, so nonnegativity
at $z=1$ suffices.

To integrate the majorant in \eqref{rad:integrand}, define
\begin{equation}\label{rad:Jode}
	\mathcal J(s)=2s\int_0^1e^{-s(1-t^2)}\dd t,\qquad
	\mathcal J'(s)=1-\left(1-\frac1{2s}\right)\mathcal J(s).
\end{equation}
The differential equation follows by integrating the derivative
of $t e^{-s(1-t^2)}$. We claim that
\begin{equation}\label{rad:Jbound}
	\mathcal J(s)<H(s):=1+\frac{1}{2s}+\frac{3}{2s^2}\qquad(s>0).
\end{equation}
Indeed $H'+(1-1/(2s))H-1=3(s-5)/(4s^3)$.
By \eqref{rad:Jode}, $e^s(H-\mathcal J)/\sqrt s$ takes its
minimum at $s=5$. The series for the exponential gives
\begin{equation}\label{rad:Jfive}
	\mathcal J(5)=10\exp(-5)\sum_{j=0}^\infty\frac{5^j}{(2j+1)j!}
	<10\exp(-5)\cdot17.19<1.16 .
\end{equation}
For \eqref{rad:Jfive}, sum through $j=14$ and bound the
tail starting at $j=15$ by a geometric series with ratio
$5/16$. Since $H(5)=1.16$, this proves \eqref{rad:Jbound}.
Integrating \eqref{rad:integrand} and multiplying by $2s$
gives $a+(1-a-a/(2s))\mathcal J(s)$ as an upper bound.
The coefficient of $\mathcal J(s)$ is positive, so it remains
to verify
\begin{equation}\label{rad:B0}
	a+\left(1-a-\frac{a}{2s}\right)H(s)
	=1+\frac{0.5-a}{s}+\frac{1.5-1.75a}{s^2}-\frac{0.75a}{s^3}\le B_0 .
\end{equation}
For $a\le0.45$ the polynomial in $1/s$ in \eqref{rad:B0}
increases on the indicated range, so take the tabulated lower
bound on $s$. For $a=0.56$, omit the negative cubic term and
check both endpoints in $1/s$. For $a=0.70$, the polynomial
is at most one for $s\ge10.41$. This proves \eqref{integrate}.

Since $Y(0)=0$, radial integration of \eqref{rad:der}
with \eqref{rad:Vline} gives, for $|z|\le b_2$,
\[
|Y(z)|\le \frac{nb_2v^{(n-1)/2}}{1-\sigma_0}
\int_0^1\frac{(1-\ell(1-t^2))^{(n-1)/2}}
{1+\kappa(1-t^2)}\dd t
\le U_0v^{(n-1)/2}
\]
by \eqref{integrate} and \eqref{rad:powerpars}. Apply the
maximum principle to $\log|Y(z)|-\gamma\log|z|$ on
$b_2<|z|<1$ to obtain
\begin{equation}\label{hand:power}
	|Y(z)|\le\max(b_2,|z|)^\gamma,\qquad
	\gamma=\frac{-((n-1)/2)\log v-\log U_0}{R}.
\end{equation}

\par\medskip
\noindent\textbf{Step 2: Bound the exponent $\gamma$.}\enspace
The identity
\begin{equation}\label{rad:arct}
	-\tfrac12\log v=\frac{C_0}{1-u}\arctanh\left(\frac{1-u}{1+u}\tanh R\right)
	\ge \frac{C_0}{1+u}\tanh R
\end{equation}
keeps track of the second moment $u$. For $c_0$ in
Table~\ref{rad:coeff} put $g=c_0e^{-2d}$ and $g_1=c_0e^{-d}$.
We prove
\begin{equation}\label{degree}
	\gamma\ge \frac n{36}g_1\frac{\exp(d_c-G)}{1+u}\ge\frac n{36}g\exp(2d_c).
\end{equation}
The second inequality in \eqref{degree} follows from
$G+\log(1+u)\le\delta\le d-d_c$ in \eqref{rad:entropy}.
For the first one, put
\begin{equation}\label{rad:B}
	B=\frac{e^{-d+d_c-G}}{1+u}\ge e^{-2d+2d_c}.
\end{equation}
In \eqref{rad:arct}, use $C_0/(1+u)\ge B$ and retain the cubic
term of $\arctanh$. Since $(1-u)/(1+u)\ge e^{-2\hat d}$,
\eqref{hand:power} yields
\[
\gamma R\ge(n-1)B\tanh R
\left(1+\tfrac13e^{-4\hat d}\tanh^2R\right)-\log U_* .
\]
Here $U_0\le U_*$ by \eqref{rad:powerpars} and $n/(n-1)\le36/35$.
Divide by $nB$ and use $B\ge e^{-2\hat d}$ and $U_*>1$.
It suffices to check
\begin{equation}\label{rad:c0}
	c_0 R\le35\tanh R\left(1+\tfrac13\exp(-4\hat d)\tanh^2 R\right)-\exp(2\hat d)\log U_* .
\end{equation}
Substitution of the eleven rows of Table~\ref{rad:coeff}
into \eqref{rad:c0} gives a difference greater than $0.020$
between the right and left sides in every row. In particular,
\eqref{degree} gives the following lower bounds for $W=\gamma R$,
using $n\ge36$ and $d_c\ge0$.
\begin{equation}\label{rad:W}
	\begin{array}{c|rrrrrr}
		d\le&0.68&0.645&0.62&0.60&0.58&0.55\\ \midrule
		W>&3.98&4.47&4.84&5.15&5.48&5.52
	\end{array}
\end{equation}

\subsection{Using the exact slope at the inner radius}
We can improve \eqref{degree} by using the exact slope in
\eqref{rad:slopeV}. In \eqref{rad:powerpars} and \eqref{integrate}
replace $\ell$ by
\begin{equation}\label{rad:exact}
	\ell=\frac{C_0(1+u)\sigma_0}{(\sigma_0+u)(1+u\sigma_0)}.
\end{equation}
The proof of \eqref{integrate} uses only lower bounds on
$\ell$, so \eqref{rad:exact} preserves \eqref{hand:power}
and \eqref{degree}. Let $B$ be as in \eqref{rad:B} and put
\begin{equation}\label{rad:logB}
	x=2\hat d+\log B=2\hat d-d+d_c-G-\log(1+u).
\end{equation}
Since $d_c\le d$ and $G+\log(1+u)\le\delta$ by
\eqref{rad:entropy}, we have
$2\hat d\ge x\ge\hat d+d_c-\delta\ge2d_c$.
The function
\[
\frac{(1+u)^2}{(\sigma_0+u)(1+u\sigma_0)}
\]
decreases on $[0,1]$ by differentiation. Since
$C_0/(1+u)\ge B$, evaluating the quotient at $u=\tanh\hat d$
in \eqref{rad:exact} improves the lower bound on $\ell$
in Table~\ref{rad:coeff} by the factor $e^x$. Thus
$U_0\le U_*e^{-x}$. As $U_*e^{-2\hat d}>1$ in each row,
we may again take $n=36$ after division by $nB$ in the proof
of \eqref{rad:c0}. Subtracting \eqref{rad:c0} and using
$1/B=e^{2\hat d-x}$ gives
\begin{equation}\label{rad:extraterm}
	\frac{36\gamma}{c_0 n B}\ge1+
	\frac{\exp(2\hat d)}{c_0R}\big((1-e^{-x})\log U_*+xe^{-x}\big).
\end{equation}
The right side of \eqref{rad:extraterm} is increasing and
concave on $[0,2\hat d]$, since $\log U_*>2\hat d$.
It equals one at zero. To bound it below by $e^{\rho x}$
up to $\hat d$, it suffices to check $x=\hat d$ by convexity
of the exponential. Substitution gives
\begin{equation}\label{retain0}
	\begin{gathered}
		\gamma\ge\frac{c_0 n B}{36}\exp(\rho\min(x,\hat d)),\\
		\begin{array}{c|cccccccc}
			\hat d&0.22&0.32&0.40&0.50&0.55,0.58&0.60&0.62&0.645,0.68\\ \midrule
			\rho&0.20&0.16&0.20&0.24&0.25&0.27&0.29&0.32
		\end{array}
	\end{gathered}
\end{equation}
For $\hat d=0.15$ use $\rho=0$. We also need a bound that
depends only on $d$ and $d_c$,
\begin{equation}\label{retain2}
	\gamma\ge g\exp(\omega d_c),\qquad
	\begin{array}{c|ccc}
		\hat d&0.55,0.58&0.60,0.62&0.645,0.68\\ \midrule
		\omega&2.32&2.36&2.40
	\end{array}
\end{equation}
To verify \eqref{retain2}, take the coefficients of
$1-e^{-x}$ and $xe^{-x}$ in \eqref{rad:extraterm} to be
$(0.222,0.180)$, $(0.262,0.193)$ and $(0.328,0.223)$
as lower bounds in the three columns, respectively.
The resulting functions are concave. Compare each with
$\exp((\omega/2-1)x)$ at zero and at $1.16,1.24,1.36$,
respectively. Since $x\ge2d_c$, \eqref{rad:B} gives
\eqref{retain2}.

\subsection{The gain at a critical point}
In this subsection we need only \eqref{hand:power} with
$\gamma>0$ and $W=\gamma R$. In particular the argument will
also apply for $29\le n\le35$. By \eqref{cut:multiplier},
$M=Y'(1)=\sigma/(Q^2x_0)\ge\gamma$, where
$\sigma=1-|v_0-1|^2$. The upper bound \eqref{gain} and
the disk distance in \eqref{cut:B} give
\begin{equation}\label{rad:squeeze}
	\frac{|q_i-Q|}{q_i+Q-q_iQ}\le |Y(\beta_i)|\le E_W(y),
	\qquad 0\le y\le\min\{W,-\gamma\log|\beta_i|\}.
\end{equation}
As in \eqref{gain}, a smaller $W$ may be used on the
correspondingly shorter interval.

We will use \eqref{rad:squeeze} in the reverse direction.
Fix $0<Q_*\le\min\{Q,1\}$. For $0<q<Q_*$ put
\begin{equation}\label{rad:V}
	\mathcal U(q)=\log\frac{Q_*+q(1-Q_*)}{Q_*-q},\qquad
	V(q)=\mathcal U(q)(1+c\mathcal U(q)).
\end{equation}
Suppose $q_i=q<Q_*$ and $V(q)\le W$. We may take $c=0.12$
if $W>3.98$. For $c=0.10$ we require either $W\ge5.25$ or
both $W>4.47$ and $\mathcal U(q)\le3$. Equation~\eqref{rad:W}
gives the required lower bounds on $W$. In each case,
\begin{equation}\label{hand:small}
	T_i\ge\log(\gamma/V(q)).
\end{equation}
Indeed, \eqref{rad:squeeze} gives
$|Y(\beta_i)|\ge\exp(-\mathcal U(q))$, since the lower
bound increases with $Q$ for $Q>q$. Put $u=\mathcal U(q)$
temporarily and take $y=V(q)/2$. Pairing opposite poles in
the partial fractions of $\csc^2 z$ shows that
$\csc^2 z-z^{-2}$ increases to $1-4/\pi^2<0.60$
on $(0,\pi/2]$. As $y\le W/2$,
\begin{equation}\label{rad:sin}
	\left(\frac W\pi\sin\frac{\pi y}W\right)^{-2}
	\le y^{-2}+0.60(\pi/W)^2 .
\end{equation}
Differentiation gives $\arsinh t\ge t/\sqrt{1+t^2/3}$
for $t\ge0$. Substituting \eqref{rad:sin} in \eqref{gain} yields
\[
-\log E_W(y)\ge y+\frac{y}{\sqrt{1+Ay^2}},
\qquad A\ge\frac13+0.60(\pi/W)^2 .
\]
Use $A=0.55,0.631,0.71$ for $W\ge5.25$, $4.47<W<5.25$
and $3.98<W\le4.47$, respectively. We need the right side
to exceed $u$. This is automatic if $b=cu\ge1$.
Otherwise, substituting $y=u(1+b)/2$ and squaring reduces
the assertion to
\begin{equation}\label{invV}
	A u^2(1-b^2)^2<16b\qquad (0<b<1).
\end{equation}
After dividing \eqref{invV} by $u$, maximize
$u(1-c^2u^2)^2$ at $1/(\sqrt5\,c)$, or at $3$ if the
constraint $u\le3$ intervenes. For $c=0.10$, the left side
after division is at most $1.575$ when $A=0.55$ and at most
$1.568$ when $A=0.631$. Both are below $16c=1.60$.
For $c=0.12$, even $A=0.71$ gives less than $1.694<16c$.
Hence $E_W(y)<|Y(\beta_i)|$. By \eqref{rad:squeeze},
$-\gamma\log|\beta_i|<y$. It follows that
\begin{equation}\label{rad:inverse}
	T_i>L(V(q)/\gamma)\ge\log(\gamma/V(q)),\qquad
	L(v)=-\log(1-e^{-v})\quad(v>0),
\end{equation}
which proves \eqref{hand:small}.

For the upper tail suppose $Q<b<1$, $0<y\le W$ and
$E_W(y)<b-Q$. Then
\begin{equation}\label{upper}
	q_i>b\quad\Longrightarrow\quad T_i>\log(\gamma/(2y)).
\end{equation}
Indeed, $(q-Q)/(q+Q-qQ)$ increases with $q>Q$ and its
denominator at $q=b$ is at most one. Thus $q_i>b$ gives
$|Y(\beta_i)|>E_W(y)$ by \eqref{rad:squeeze}. We obtain
$T_i>L(2y/\gamma)$, which implies \eqref{upper}.

\subsection{An estimate using the first Fourier coefficient}\label{fourier35}

To treat $n=35$ we retain two terms discarded in the proof
of \eqref{rad:der}. One comes from the first Fourier coefficient
of the boundary derivative. The other measures the loss in
the arithmetic--geometric mean inequality in \eqref{rad:productmean}.
Both refinements hold for arbitrary $n$.

\par\medskip
\noindent\textbf{Step 1: Retain the first Fourier coefficient.}\enspace
Let $B$ be a finite Blaschke product with $2\le N=\deg B\le n$
and critical points $\beta_1,\ldots,\beta_{N-1}$ in $\D$,
counted with multiplicity. We claim
\begin{equation}\label{fourier}
	|B'(0)|\le \left(n-\frac{|\sum_{i=1}^{N-1}\beta_i|^2}{n-1}\right)
	\prod_{i=1}^{N-1}|\beta_i|.
\end{equation}
Let $B_1$ be a Blaschke product with zeros $\beta_i$.
Since $B'/B_1$ is zero-free in a neighborhood of $\overline\D$,
we can write $B'=N f^2B_1$, choosing the phase so that
$f_0=f(0)>0$. By \eqref{iv:blaschke-circle}, the mean of
$|B'|$ on the unit circle is $N$. Since $|B'|=N|f|^2$ there,
Parseval's identity (see~\cite[p.~211, Theorem~10.22]{Rud87})
gives $\sum_{j=0}^\infty |f_j|^2=1$ for
$f(z)=\sum_{j=0}^\infty f_jz^j$. Differentiating the boundary
argument of $B(e^{it})$ gives
\begin{equation}\label{rad:fourierid}
	|B'|-1=\Rea(zB''/B')=2\Rea(z f'/f)+\sum_{i=1}^{N-1}\frac{1-|\beta_i|^2}{|z-\beta_i|^2}
	\qquad(|z|=1).
\end{equation}
Equating the first Fourier coefficients in \eqref{rad:fourierid}
and using $|B'|=N|f|^2$, we find
\[
\sum_{i=1}^{N-1}\bar\beta_i
=N\sum_{j=0}^{\infty}f_{j+1}\bar f_j-f_1/f_0 .
\]
Apply Cauchy's inequality to the vectors
$(f_1,f_2,\ldots)$ and $(Nf_0-1/f_0,Nf_1,\ldots)$.
If $f_0^2\ge1/N$, the squared modulus is at most
\[
(1-f_0^2)(N^2-2N+1/f_0^2)\le(1-f_0^2)N(N-1).
\]
If $f_0^2<1/N$, then $(N-1)^2\le(1-f_0^2)N(N-1)$,
so the triangle inequality gives the same conclusion.
Thus $Nf_0^2\le N-|\sum_{i=1}^{N-1}\beta_i|^2/(N-1)$.
Use $|B'(0)|=Nf_0^2\prod_{i=1}^{N-1}|\beta_i|$ and increase
$N$ to $n$ in the prefactor to prove \eqref{fourier}.

\par\medskip
\noindent\textbf{Step 2: Retain the loss in the disk product.}\enspace
Rotate the disk so that the evaluation point is $r\in(0,1)$,
rotating all $\beta_i$ by the same angle. We may assume
$Y'(r)\ne0$, since the derivative bound is immediate otherwise.
For $i\in I$ let $h_i=(r-\beta_i)/(1-r\beta_i)$ and set
$h_i=0$ for $i\notin I$. Write $v=(n-1)^{-1}
\sum_{i=1}^{n-1}\Rea h_i$. Recall $D_i$ from
\eqref{rad:logfactor}. Put
\begin{equation}\label{rad:TD}
	T=D-\bar d,\quad L=-\tfrac12 (n-1)\log V_0(r^2),\qquad
	D(t)=\av D_i(t)=t+(1+r^2-t)u .
\end{equation}
For $r^2\le t\le1$ let $\nu_i(t)=\lambda_i D_i(t)/D(t)$
on $I$, and extend $\lambda$ and $\nu(t)$ by zero off $I$.
Let $M(r)$ be the mean of $\sum_{i\in I}\nu_i(t)\Rea h_i$
with respect to $\dd t/D(t)$ normalized to mass one.
We claim that
\begin{equation}\label{bonus35}
	\frac{(1-r^2)|Y'(r)|}{1-|Y(r)|^2}\le
	n\exp\left(-L-\frac{(M(r)-\sqrt{2T})_+^2}{n/(n-1)+2/L}\right).
\end{equation}
For probability vectors $p,q$ on $\{1,\ldots,n-1\}$, put
\[
 K(p,q)=\sum_{\substack{1\le i\le n-1\\p_i>0}}p_i\log(p_i/q_i),
\]
with $K(p,q)=+\infty$ if $p_i>0=q_i$ for some $i$.
With natural logarithms, Pinsker's inequality~\cite{FHT03} gives
\begin{equation}\label{rad:variation}
	\sum_{i=1}^{n-1}|p_i-q_i|\le\sqrt{2K(p,q)} .
\end{equation}

Let $K$ denote the mean of $K(\lambda,\nu(t))$ under the
measure defining $M(r)$. Since
$K(\lambda,\nu(t))=\log D(t)-\av\log D_i(t)$, the first
line of \eqref{rad:productmean} improves the second by the
factor $\exp K(\lambda,\nu(t))$. By $e^s\ge1+s$, integration
gives
\[
-\log\prod_{i\in I}|h_i|\ge L(1+K).
\]
By \eqref{rad:weights} the relative entropy of $\lambda$
with respect to the uniform distribution on $n-1$ indices
is $T$. Apply \eqref{rad:variation} first to $(\lambda,\nu(t))$ and then to $\lambda$
and the uniform distribution. Since $|\Rea h_i|\le1$,
averaging and using Cauchy's inequality gives
\[
M(r)\le v+\sqrt{2T}+\sqrt{2K}.
\]
Move $r$ and $Y(r)$ to zero by disk automorphisms. The
critical points in the source are now $h_i$, $i\in I$.
By \eqref{fourier} the prefactor is at most
$n\exp(-(n-1)v^2/n)$. A final application of Cauchy's
inequality gives
\[
\frac{n-1}{n}v^2+LK\ge
\frac{(M(r)-\sqrt{2T})_+^2}{n/(n-1)+2/L}.
\]
Together with the product bound this proves \eqref{bonus35}.

\par\medskip
\noindent\textbf{Step 3: Bound $M(r)$ from below.}\enspace
Fix $0\le u_0\le u$. For $0<z\le1$ define
\begin{equation}\label{rad:gfun}
	a(z)=\frac{\sqrt z(1+u_0)}{1+zu_0},\quad
	g(z)=a(z)-\frac{(1-z)^3(\sqrt{1+z}-\sqrt z)^2}
	{2(1+zu_0)^2\big(\sqrt{(z+u_0)/(1+zu_0)}+a(z)\big)} .
\end{equation}
We show that $M(r)\ge g(r^2)$ and that $g$ is concave.
In \eqref{rad:gfun}, $a$ is increasing and concave by
differentiation. The subtracted term is a product of positive
decreasing convex functions. In particular,
$(\sqrt{1+z}-\sqrt z)^2=(\sqrt{1+z}+\sqrt z)^{-2}$, and
the reciprocal of the positive concave sum in the denominator
is convex. Hence $g$ is concave.

To estimate $M(r)$ put $s=r(1+u)/(1+r^2u)$ and
$v_*^2=(r^2+u)/(1+r^2u)$. At $t=1$ the mean of $\Rea h_i$
under $\nu(t)$ equals $s$ because
$D_i(1)\Rea h_i=r(1+|\beta_i|^2)-(1+r^2)\Rea\beta_i$
and $\av\beta=0$. We also have
\begin{equation}\label{rad:bmean}
	b=\frac{\av((1-|\beta_i|^2)\Rea h_i)}{1-u}\le v_* .
\end{equation}
In fact $1-|h_i|^2=(1-r^2)(1-|\beta_i|^2)/D_i(1)$.
Cauchy's inequality gives
$\av((1-|\beta_i|^2)^2/D_i(1))\ge(1-u)^2/D(1)$.
Hence the mean of $|h_i|^2$ with the weights in
\eqref{rad:bmean} is at most $v_*^2$, proving that inequality.
Now
\[
D(t)\sum_{i\in I}\nu_i(t)\Rea h_i=D(1)s-(1-t)(1-u)b.
\]
Integrating with respect to $\dd t/D(t)^2$ and normalizing gives
\begin{equation}\label{rad:Mmean}
	M(r)=s-(b-s)\left(\frac{1-v_*^2}{v_*^2\log(1/v_*^2)}-1\right)
	\ge s-(v_*-s)\frac{1-v_*^2}{2v_*^2}.
\end{equation}
In \eqref{rad:Mmean} we used $b\le v_*$ and
$\log(1/v_*^2)\ge2(1-v_*^2)/(1+v_*^2)$. Since
$v_*^2-s^2=u(1-r^2)^2/(1+r^2u)^2$, the subtracted term
in the lower bound is
\[
\frac{(1-r^2)^3}{2(1+r^2u)^2(v_*+s)}
\frac{u(1-u)}{r^2+u}.
\]
The last fraction is at most $(\sqrt{1+r^2}-r)^2$, its
value at $u=r\sqrt{1+r^2}-r^2$. Both $s$ and $v_*$ increase
with $u$. Replacing $u$ by $u_0$ in the first factor and
in $s$ now gives $M(r)\ge g(r^2)$ by \eqref{rad:gfun}.

\subsection{The power estimate for \texorpdfstring{$n=35$}{n=35}}\label{degree35}

Let $n=35$. Choose the smallest $\hat d\ge d\ge D$ in
Table~\ref{rad:coeff} and use the corresponding $b_2,R,\sigma_0,c_0$.
With $x$ from \eqref{rad:logB} and $T=D-\bar d$ from
\eqref{rad:TD}, put
\begin{equation}\label{rad:xy}
	C=e^{-2\hat d},\quad w=c_0 CR,\quad
	y=\hat d-G-\log(1+u),\quad x=y+\hat d-d+d_c .
\end{equation}
By \eqref{rad:entropy}, $G+\log(1+u)\le\delta=D-T-d_c$.
Consequently
\begin{equation}\label{rad:xybounds}
	d_c+T\le y\le\hat d,\qquad
	y\le x\le2y,\qquad x\ge2(\hat d-d)+2d_c+T .
\end{equation}
Use $\rho$ from \eqref{retain0}, with $\rho=0$ at $\hat d=0.15$.
Let $\alpha=\rho$ for $\hat d>0.40$ and $\alpha=0$ otherwise.
Take $b=0.08$ for $\hat d>0.62$, $b=0.07$ for
$0.55<\hat d\le0.62$, and $b=0$ for $\hat d\le0.55$.
We prove \eqref{hand:power} with an exponent satisfying both
\begin{align}
	\gamma R&\ge (35/36)w\exp(x+\rho y),\label{w35a}\\
	\gamma R&\ge w\exp(x+\alpha y+bd_c-(1+\alpha)uT).\label{w35b}
\end{align}
In particular, \eqref{w35b} and \eqref{rad:xybounds} give
\begin{equation}\label{rad:gamma35}
	\gamma\ge c_0\exp(-2d+(2+\alpha+b)d_c),
\end{equation}
since the coefficient of $T$ in the exponent after substitution
is $(1+\alpha)(1-u)\ge0$. This recovers \eqref{retain2} at
$\hat d=0.58,0.62,0.645,0.68$. At $\hat d=0.55,0.60$
use $\omega=2.25,2.34$, respectively.

\par\medskip
\noindent\textbf{Step 1: Integrate the improved derivative bound.}\enspace
Abbreviate $\sigma=\sigma_0$, $\kappa=\sigma/(1-\sigma)$, $h=\tanh R$,
$k=(1-u)/(1+u)$. Then
\begin{equation}\label{rad:k}
	k\ge C\exp(y+T),\qquad k\ge2\exp(y-\hat d)-1.
\end{equation}
For the first inequality in \eqref{rad:k}, combine
$-\log(1-u)\le\delta+G$ with $\delta\le\hat d-T$.
The second follows from $k=2/(1+u)-1$ and $G\ge0$. Put
\begin{equation}\label{rad:AC}
	A=(n-1)\arctanh(Ch),\quad c=(n-1)Ch/3,\quad K=h^2(k^2-C^2),\quad H=n/(n-1)+2/A.
\end{equation}
For $r=b_2\sqrt{1-z}$ with $0\le z\le1$, we estimate $L$
from \eqref{rad:TD}. Using \eqref{rad:arct} at radius $r$
and $C_0/(1+u)\ge Ce^x$, we obtain
\begin{equation}\label{rad:L35}
    L \ge \frac{(n-1)Ce^x}k\arctanh\left(k\frac{1-r^2}{1+r^2}\right)
    \ge e^x(A+cK)+\frac{s z}{1-\sigma z/(1+\sigma)} ,
\end{equation}
where
\begin{equation}\label{rad:s35}
	s_0=\frac{2(n-1)C\sigma}{(1+\sigma)^2(1-C^2 h^2)},\qquad
	s=s_0e^x\frac{1-C^2h^2}{1-k^2 h^2}.
\end{equation}
For the second inequality in \eqref{rad:L35}, use
\[
\frac{1-r^2}{1+r^2}-h
=\frac{2\sigma z}{(1+\sigma)^2(1-\sigma z/(1+\sigma))}
\]
and the tangent to $\arctanh$ at $kh$. Since $k\ge C$,
the series for $\arctanh$ gives
$\arctanh(kh)/k-\arctanh(Ch)/C\ge h^3(k^2-C^2)/3$.
This accounts for $cK$ in \eqref{rad:L35}.

Use $g$ from \sect{fourier35}, defined in \eqref{rad:gfun} with $0\le u_0\le u$.
Choose $0<z_1<\sigma$ and $0\le A_1\le0.75$ with
$g(z_1)\ge0$ and $g(\sigma)\ge A_1$. Concavity on $[z_1,\sigma]$
and the trivial bound $M(r)_+\ge0$ outside that interval give
\begin{equation}\label{rad:chord35}
	M(r)_+\ge A_1\left(1-\frac z{1-z_1/\sigma}\right)_+ .
\end{equation}
If no improvement is needed, use the zero lower bound.
In the radial integral set $v=z/(1+\sigma-\sigma z)$ and put
\begin{equation}\label{rad:integral35}
	\begin{gathered}
		\ell=(1+\sigma)s,\quad \ell_0=(1+\sigma)s_0,\quad
		a=2\kappa+\sigma/2,\quad U=\frac{n b_2}{2s_0(1-\sigma)},\\
		I(\ell)=\ell\int_0^1\frac{e^{-\ell v}\dd v}{(1+a v)\sqrt{1-v}} .
	\end{gathered}
\end{equation}
Let $Z_1$ bound the mean of $z=(1+\sigma)v/(1+\sigma v)$
under the normalized integrand of $I(\ell)$. Set
\begin{equation}\label{rad:M1}
	M_1=A_1\left(1-\frac{Z_1}{1-z_1/\sigma}\right)_+ .
\end{equation}
We claim that \eqref{hand:power} holds with
\begin{equation}\label{rad35}
	\gamma R=e^x(A+cK)+\log(s/s_0)-\log U-\log I(\ell)
	+(M_1-\sqrt{2T})_+^2/H .
\end{equation}
To prove \eqref{rad35}, use \eqref{rad:L35} in \eqref{bonus35}.
In the denominator of the correction term we may replace $L$
by $A$ because $L\ge A$. The substitution in \eqref{rad:integral35}
gives
\[
\frac{|\dd r|}{1-r^2}
=\frac{b_2(1+\sigma)}{2(1-\sigma)}
\frac{\dd v}{(1+2\kappa v)\sqrt{1+\sigma v}\sqrt{1-v}},
\qquad
\frac{sz}{1-\sigma z/(1+\sigma)}=\ell v .
\]
Squaring gives $(1+2\kappa v)\sqrt{1+\sigma v}\ge1+av$.
The resulting integral without the Fourier correction is at
most $e^{-e^x(A+cK)}U(s_0/s)I(\ell)$.

The correction multiplies the integrand by at most
$\exp(-(t-\sqrt{2T})_+^2/H)$, where $t$ is the right side of
\eqref{rad:chord35}. This function of $t$ is decreasing and
concave on $[0,0.75]$ because $H\ge2(0.75)^2$ by \eqref{rad:AC}
and Table~\ref{rad:coeff}. The mean of $t$ is at least $M_1$
by convexity of the positive part. Jensen's inequality therefore
bounds the mean correction by $\exp(-(M_1-\sqrt{2T})_+^2/H)$.
Taking negative logarithms gives \eqref{rad35}. The maximum
principle on $b_2<|z|<1$ gives \eqref{hand:power}.

\par\medskip
\noindent\textbf{Step 2: Bound the radial integral and its first moment.}\enspace
The two quantities needed in \eqref{rad35} are a lower bound
\begin{equation}\label{rad:Icost}
	\log(s/s_0)-\log I(\ell)\ge r_0(x+K)+B_0
\end{equation}
and an upper bound $Z_1$ for the mean in \eqref{rad:M1}.
Table~\ref{rad:intTab} gives the parameters for both bounds.
In the first five rows set $r_0=1$, with $B_0=-0.018$ for
the first four and $B_0=-0.014$ for the fifth. In the last
six rows set
\[
r_0=1-\frac{\theta}{\ell_0-\theta},\qquad
B_0=-\log(1-\theta/\ell_0).
\]
To compare the exponents, we use the
upper bounds for $E$ and lower bounds for $c'$ in Table~\ref{rad:intTab}, where
\begin{equation}\label{rad:E}
	E=w+\log U-A-B_0,\qquad c'=2C^2h^2(r_0+c).
\end{equation}
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\begin{array}{c|rrrr|rr}
			\hat d&\ell_0>&a>&\theta&Z_1&E<&c' >\\ \midrule
			0.68 &3.45&0.75& &0.357&0.012&0.136\\
			0.645&3.72&0.75& &0.335&0.030&0.163\\
			0.62 &3.93&0.75& &0.320&0.048&0.188\\
			0.60 &4.10&0.75& &0.310&0.056&0.209\\
			0.58 &4.28&0.75& &0.294&0.075&0.233\\
			0.55 &4.99&0.876&0.055&0.259&0.094&0.228\\
			0.50 &6.19&1.070&0.24&0.214&0.106&0.231\\
			0.40 &8.45&1.304&0.47&0.161&0.134&0.297\\
			0.32 &10.10&1.304&0.52&0.136&0.153&0.460\\
			0.22 &15.10&2.16&1.20&0.099&0.126&0.329\\
			0.15 &17.68&2.16&1.25&0.086&0.159&0.480
		\end{array}
	\end{estimates}
	\caption{Parameters in \eqref{rad:M1}, \eqref{rad:Icost} and \eqref{rad:E} for $n=35$.}
	\label{rad:intTab}
\end{table}
\noindent\textit{The integral.}\enspace
With $v=1-t^2$ in \eqref{rad:Jode} we have
$\mathcal J(\ell)=\ell\int_0^1e^{-\ell v}\dd v/\sqrt{1-v}$.
Differentiation of \eqref{rad:integral35} gives
\begin{equation}\label{rad:Iode}
	I'=(1/\ell+1/a)I-\mathcal J(\ell)/a .
\end{equation}
For a bounded differentiable function $K_0$, the condition
\begin{equation}\label{rad:major}
	(1+a/\ell)K_0(\ell)-aK_0'(\ell)\ge\mathcal J(\ell)
	\qquad(\ell\ge\ell_0)
\end{equation}
implies $I(\ell)\le K_0(\ell)$ on the same interval.
Indeed, \eqref{rad:Iode} makes
$e^{-\ell/a}(K_0-I)/\ell$ nonincreasing with limit zero,
since $I\le\mathcal J$ and \eqref{rad:Jbound} bounds
$\mathcal J$ at infinity.

For the last six rows of Table~\ref{rad:intTab} take
$K_0(\ell)=1-\theta/\ell$. Substitution of \eqref{rad:Jbound}
in \eqref{rad:major} reduces the check to
\[
\theta(\ell_0+2a)\le(a-0.5)\ell_0-1.5 .
\]
The lower bounds for $\ell_0$ and $a$ in the table suffice.
For the first four rows take $K_0=1.018$, and for the
fifth take $K_0=1.014$. Since $a>0.75$, it suffices to
compare $\mathcal J(t)$ with $K_0(1+0.75/t)$. Substituting
the proposed upper bound into the differential equation
\eqref{rad:Jode} and multiplying the residual by $t^2$ gives
\begin{equation}\label{rad:residual}
	(K_0-1)t^2+0.25 K_0t-1.125 K_0 .
\end{equation}
For $K_0=1.018$ the positive zero of \eqref{rad:residual}
lies in $[3.58,3.60]$. By \eqref{rad:Jode}, the difference
$K_0(1+0.75/t)-\mathcal J(t)$ multiplied by $e^t/\sqrt t$
takes its minimum at that zero. The series in \eqref{rad:Jfive},
with $5$ replaced by $3.58$ or $4.28$ and the sum extended
through $j=15$, gives
\[
\mathcal J(3.58)<1.230,\qquad \mathcal J(4.28)<1.191 .
\]
On $[3.58,3.60]$, the constant $1.230$ is an upper solution
of \eqref{rad:Jode}, whereas $1.018(1+0.75/3.60)>1.230$.
For $K_0=1.014$ the positive zero lies below $4.28$ and
$1.014(1+0.75/4.28)>1.191$. This proves \eqref{rad:major}
in all rows.

By \eqref{rad:s35}, $\log(s/s_0)\ge x+K$, since
$\log((1-C^2h^2)/(1-k^2h^2))\ge h^2(k^2-C^2)$.
For constant $K_0$, use $\log K_0\le K_0-1$.
For $K_0(\ell)=1-\theta/\ell$, the derivative of
$\log(s/s_0)-\log K_0(\ell)$ with respect to $\log s$
is $1-\theta/(\ell-\theta)\ge r_0$. Integration from
$s_0$ to $s$ proves \eqref{rad:Icost}.

The minimum argument for $K_0=1.018$ applies on all of
$(0,\infty)$. In particular, \eqref{rad:major} gives
\begin{equation}\label{int:extend}
	I(\ell)\le1.018\qquad (a=0.75,\ \ell>0).
\end{equation}
\noindent\textit{The first moment.}\enspace
For $Z_1$ take $\ell$ and $a$ equal to the lower bounds for
$\ell_0$ and $a$ in Table~\ref{rad:intTab}. Increasing either
parameter makes the ratio of the new density to the old one
decreasing in $v$, so it can only decrease the mean of $v$.
Let $\mathcal J_j$ denote the integral for $\mathcal J$
with the additional factor $v^j$. Integration by parts gives
\begin{equation}\label{rad:moments}
	\mathcal J_1=(1+1/(2\ell))\mathcal J-1,\qquad
	\mathcal J_2=(1+3/(2\ell))\mathcal J_1-\mathcal J/\ell .
\end{equation}
Put $b_1=Z_1/(1+\sigma-\sigma Z_1)$ and $q=a/(1+a+a b_1)$.
Using \eqref{rad:moments} and the upper bounds for $\mathcal J$
from \eqref{rad:Jbound} or \eqref{rad:major}, each row gives
\begin{equation}\label{rad:Zcheck}
	\mathcal J_1-q\mathcal J_2\le b_1(\mathcal J-q\mathcal J_1).
\end{equation}
To see why \eqref{rad:Zcheck} suffices, clear denominators in
\[
\frac{v-b_1}{1+av}\le
\frac{(v-b_1)(1+a+a b_1-av)}{(1+a)(1+a b_1)}.
\]
The difference after multiplication by the positive denominators
is $a^2(v-b_1)^2(1-v)$.
Integration and \eqref{rad:Zcheck} give a mean of $v$ at most
$b_1$. Concavity of $v\mapsto(1+\sigma)v/(1+\sigma v)$ then
bounds the mean of $z$ by $Z_1$.

\par\medskip
\noindent\textbf{Step 3: Compare the exponents.}\enspace
The two inequalities \eqref{w35a} and \eqref{w35b} have
a common part. For \eqref{w35a} take
$(w_1,\alpha_1,b_1)=(35w/36,\rho,0)$ and for \eqref{w35b}
take $(w_1,\alpha_1,b_1)=(w,\alpha,b)$. By \eqref{rad:k}
and \eqref{rad:AC},
\begin{equation}\label{rad:Ky}
	K\ge K_y:=h^2\max\{C^2(e^{2y}-1),(2e^{y-\hat d}-1)^2-C^2\},
	\qquad K\ge2h^2C^2(y+T).
\end{equation}
We first show that
\begin{equation}\label{rad:compare}
	e^x(A+cK)+r_0(x+K)-w_1\exp(x+\alpha_1 y+b_1d_c)
	\ge A-w_1+\eta y+\xi T .
\end{equation}
For \eqref{w35a} take $\eta=\xi=0$. For \eqref{w35b}
take $\eta=0.40$, $\xi=0$ if $\hat d>0.40$.
For the remaining rows of \eqref{w35b} use
\begin{equation}\label{rad:eta}
	\begin{array}{c|rrrr}
		\hat d&0.40&0.32&0.22&0.15\\ \midrule
		\eta&1.60&1.45&1.36&1.33\\
		\xi&c'+0.40&c'+0.50&c'+0.50&c'+0.50
	\end{array}
\end{equation}
When $\hat d\le0.40$ in \eqref{w35b}, both $\alpha$ and
$b$ vanish. We have $A>w$ by \eqref{rad:AC} and
\eqref{rad:xy}. Subtracting $A-w$ from the left side of
\eqref{rad:compare} and using $e^x-1\ge x\ge y$ and the
second inequality in \eqref{rad:Ky} gives at least
\[
(A-w+r_0+c')y+c'T .
\]
This is at least $\eta y+\xi T$ because $y\ge T$ and
$A-w+r_0+c'\ge\eta+\xi-c'$ by \eqref{rad:eta} and
\eqref{rad:E}.

For all other comparisons, first replace $K$ by $K_y$.
Since $d_c\le x-y$ by \eqref{rad:xy}, increasing $d_c$ to
$x-y$ can only decrease the left side of \eqref{rad:compare}.
After this substitution the left side is nondecreasing in $x$
on $[y,2y]$ provided
\begin{equation}\label{rad:diff}
	A+cK_y+r_0e^{-2y}\ge(1+b_1)w_1\exp((\alpha_1+b_1)y).
\end{equation}
Indeed, differentiate in $x$, divide by $e^x$ and use
$x\le2y$. To verify \eqref{rad:diff} put $t=e^y-1$ and use
\begin{equation}\label{rad:quad}
	\begin{aligned}
		K_y&\ge h^2\big((2e^{-\hat d}(1+t)-1)^2-C^2\big),\\
		(1+t)^{-2}&\ge(2.8-2t)/1.6^3,\qquad
		(1+t)^{\alpha_1+b_1}\le1+(\alpha_1+b_1)t.
	\end{aligned}
\end{equation}
The second line consists of the tangents at $0.60$ and $0$,
respectively. After substitution the difference in
\eqref{rad:diff} is bounded below by a quadratic in $t$.
At $0$, $e^{\hat d}-1$ and the vertex when it lies in the
interval, the quadratic exceeds $0.10$ in every applicable
row of Table~\ref{rad:intTab}.

We may therefore take $x=y$ and $d_c=0$ in \eqref{rad:compare}.
Since $r_0\ge\eta$, use $\log(1+t)\ge t-t^2/2$ and the
quadratic Taylor upper bound for $(1+t)^{1+\alpha_1}$.
It remains to show
\begin{equation}\label{rad:cubic}
    (A-w_1(1+\alpha_1))t+(r_0-\eta)(t-t^2/2)
    -w_1\alpha_1(1+\alpha_1)t^2/2+(r_0+c+ct)K_y\ge0.
\end{equation}
For $\hat d\le0.40$ in \eqref{w35a}, omit the nonnegative
term containing $K_y$. After factoring out $t$, the remaining
affine expression is decreasing and exceeds $0.030$ at
$t=e^{\hat d}-1$. For $\hat d>0.40$, taking $w_1=w$,
$\alpha_1=\rho$ and $\eta=0.40$ gives a lower bound for
both cases. For $0\le t\le0.20$ use $K_y\ge2h^2C^2t$.
After factoring out $t$, the affine expression exceeds
$0.20$ at both endpoints. For $t\ge0.20$ use the first
line of \eqref{rad:quad}. Expanding the resulting cubic
in powers of $t-0.20$ gives coefficients greater than
$0.035,0.64,0.36,0.68$, respectively, in ascending order.
Here the constants are obtained from \eqref{rad:xy},
\eqref{rad:AC} and Table~\ref{rad:intTab}. This verifies
\eqref{rad:cubic} and hence \eqref{rad:compare}.

Combining \eqref{rad35}, \eqref{rad:Icost}, \eqref{rad:E}
and \eqref{rad:compare} gives
\begin{equation}\label{rad:both}
	\gamma R-w_1 e^{x+\alpha_1 y+b_1d_c}
	\ge w-w_1-E+\eta y+\xi T+\frac{(M_1-\sqrt{2T})_+^2}{H}.
\end{equation}
For $w_1=35w/36$ we have $w-w_1=w/36>E$ by
Table~\ref{rad:intTab}. This proves \eqref{w35a}.

\par\medskip
\noindent\textbf{Step 4: Prove \eqref{w35b}.}\enspace
In \eqref{rad:both} take $w_1=w$. Both exponents
$x+\alpha y+bd_c$ and $x+\alpha y+bd_c-(1+\alpha)uT$
are nonnegative by \eqref{rad:xybounds}. Replacing the first
by the second in the subtracted term adds at least
$(1+\alpha)wuT$ to the left side. For $u\ge u_0$,
minimizing
\[
\big(\xi+(1+\alpha)wu_0\big)T+
\frac{(M_1-\sqrt{2T})_+^2}{H}
\]
over $\sqrt{2T}\ge0$ reduces \eqref{w35b} to
\begin{equation}\label{end35}
	\eta y+\frac{M_1^2}{H+2/(\xi+(1+\alpha)w u_0)}\ge E.
\end{equation}
In Table~\ref{rad:endTab} the entries of the second column
are successive upper endpoints in $y$, starting at zero.
Across each row take $u_0,z_1,A_1$ in the same order as
the endpoints.
\begin{table}[htbp]
	\centering
	\begin{estimates}
		\setlength{\arraycolsep}{3.5pt}
		\begin{array}{c|l|l|l|l}
			\hat d&y\le&u_0& z_1&A_1\\ \midrule
			0.60\text{--}0.68&0.05,0.14&0.45,0.35&0.045,0.055&0.592,0.556\\
			0.58&0.015,0.045,0.10,0.19&0.49,0.45,0.39,0.29&0.044,0.045,0.052,0.061&0.605,0.592,0.570,0.532\\
			0.55&0.03,0.07,0.14,0.24&0.45,0.40,0.32,0.23&0.045,0.049,0.060,0.070&0.633,0.615,0.586,0.551\\
			0.50&0.055,0.13,0.23,0.27&0.38,0.30,0.20,0.15&0.052,0.060,0.070,0.080&0.659,0.631,0.594,0.574\\
			0.40&0.060,0.09&0.29,0.22&0.061,0.072&0.676,0.651\\
			0.32&0.045,0.11&0.25,0.17&0.065,0.075&0.662,0.633\\
			0.22&0.10&0.10&0.090&0.721\\
			0.15&0.04,0.12&0.10,0&0.090,0.101&0.721,0.686
		\end{array}
	\end{estimates}
	\caption{Parameters in \eqref{rad:chord35} and \eqref{end35}.}
	\label{rad:endTab}
\end{table}
The lower bound $u\ge u_0$ follows from \eqref{cut:centerbounds}
and \eqref{rad:xy}, since
\[
\hat d-y=G+\log(1+u)\le\log(1+u)+\hat d u-u^2/2 .
\]
The right side increases for $0\le u\le\tanh\hat d$.
Use the right endpoint of each interval to check $u\ge u_0$,
then substitute $u_0$ in \eqref{rad:gfun} to verify
$g(z_1)\ge0$ and $g(\sigma)\ge A_1$.

For \eqref{end35} use the left endpoint in $y$ and compute
$M_1$ from \eqref{rad:M1} and Tables~\ref{rad:intTab}
and~\ref{rad:endTab}. For example, on $[0,0.015]$ at
$\hat d=0.58$ we have
\[
M_1=0.605\left(1-\frac{0.294}{1-0.044/0.49^2}\right)>0.387,
\qquad H<1.334,\qquad w>5.48 .
\]
Thus the fraction in \eqref{end35} exceeds
$0.387^2/(1.334+2/(1.25\cdot5.48\cdot0.49))>0.077$,
whereas $E<0.075$. The minimum difference between the
left side of \eqref{end35} and the tabulated upper bound
on $E$ over all the listed intervals exceeds $0.002$.
Beyond the last endpoint in each row of Table~\ref{rad:endTab}, $\eta y\ge E$
alone suffices. This proves \eqref{w35b}.

\subsection{The power estimate for \texorpdfstring{$29\le n\le34$}{29 <= n <= 34}}\label{degree34}

To use the estimates for $n=35$ we now assume $D+\epsilon\le d$
with $\epsilon$ chosen according to $n$.
\begin{equation}\label{rad:eps}
	\begin{array}{c|rrrrrr}
		n&29&30&31&32&33&34\\ \midrule
		\epsilon&0.0972&0.0796&0.0626&0.0463&0.0304&0.015
	\end{array}
\end{equation}
Choose $\hat d\ge d$ in Table~\ref{rad:coeff} and keep
$C,w,\rho,\alpha,b$ from \sect{degree35}. Put
\begin{equation}\label{rad:shift}
	x'=2\hat d-d+d_c-G-\log(1+u)-\epsilon,\qquad
	y'=\hat d-G-\log(1+u)-\epsilon .
\end{equation}
We claim that \eqref{w35a} and \eqref{w35b} hold with
$x',y'$ in place of $x,y$. The quantity $T=D-\bar d$ is
unchanged. In fact, \eqref{rad:entropy} gives
$G+\log(1+u)\le d-\epsilon-T-d_c$, so
\begin{equation}\label{rad:shiftbounds}
	y'\ge d_c+T,\qquad x'\ge 2(\hat d-d)+2d_c+T,\qquad
	y'\le x'\le 2y'.
\end{equation}

To adapt the radial integral, set $C'=Ce^{2\epsilon}$.
The choices in \eqref{rad:eps} give $(n-1)C'>34C$, and
$C_0/(1+u)\ge C'e^{x'}$. In place of \eqref{rad:k} we have
\begin{equation}\label{rad:shiftk}
	k\ge C'\exp(y'+T),\qquad k\ge 2\exp(y'-\hat d+\epsilon)-1 .
\end{equation}
Expand $\arctanh(kh)/k$ at $k=C$ in \eqref{rad:L35}.
Since $(n-1)C'>34C$, we can use $A,c,s_0$ evaluated
at $n=35$, with $K=h^2(k^2-C^2)$ and $x'$ replacing $x$
in \eqref{rad:s35}. By \eqref{rad:shiftbounds} and
\eqref{rad:shiftk}, the proof of \eqref{rad:compare}
applies to $x',y'$ without changing the constants.
Two factors in \eqref{rad35} depend explicitly on $n$.
The factor $U$ in \eqref{rad:integral35} is multiplied by
$n/35$, while $H$ in \eqref{rad:AC} increases by
$1/(n-1)-1/34$. The change in $U$ adds $\log(35/n)$
to the lower bound. Since $M_1\le1$ and $H>1$, the loss
from increasing $H$ is at most $1/(n-1)-1/34$.

To choose $u_0$ in Table~\ref{rad:endTab} use $y'+\epsilon$,
because $\hat d-y'-\epsilon=G+\log(1+u)$. The change from
$\eta(y'+\epsilon)$ to $\eta y'$ in \eqref{end35} costs at
most $1.60\epsilon$. For every column of \eqref{rad:eps},
\[
1.60\epsilon+\frac1{n-1}-\frac1{34}<\log(35/n).
\]
Thus \eqref{rad:both} proves \eqref{w35a} and \eqref{w35b}
with the substitutions in \eqref{rad:shift}.

Finally, \eqref{rad:shiftbounds} gives
$x'+\alpha y'-(1+\alpha)uT\ge2(\hat d-d)+(2+\alpha)d_c$.
Thus \eqref{rad:gamma35} holds for $29\le n\le34$
with the same exponent $\omega=2+\alpha+b$ as for $n=35$.

\section{Using the distribution of the critical values}\label{hand:sec:sum}

Assume $n\ge29$ and $D\le d\le0.68$, with the stronger
hypothesis $D+\epsilon\le d$ from \eqref{rad:eps} when
$29\le n\le34$. We first bound each $nx_i$ in terms of $q_i$.
To estimate $Z$ we will then sum a different inequality, in
which the error at $\zeta_i$ is weighted by $t_i$. All
pointwise estimates involving $T_i$ or $d_i$ are for $i\in I$.
The remaining indices have $x_i=t_i=0$.

\subsection{Bounds on individual terms}
Write $g=c_0e^{-2d}$ as in \eqref{degree}. Suppose
$\gamma\ge ge^{\omega d_c}$. We may take $\omega=2$
throughout, and $\omega=2.32$ for $0.55<d\le0.68$
by \eqref{retain2} and \eqref{rad:gamma35}.
Let $0<r<h<Q_*\le\min\{Q,1\}$. Choose $V$ as in
\eqref{rad:V}, subject to the hypotheses of \eqref{hand:small}
and $V(h)\le W$. For $r\le q_i=q\le h$ put
\begin{equation}\label{rad:tT}
	t=\log(g/V(q)),\qquad T=t+\omega d_c .
\end{equation}
Then $T_i\ge T$ by \eqref{hand:small}. The argument also
applies to any sharper choice of $V$ for which
\eqref{hand:small} holds. We will use the elementary inequality
\begin{equation}\label{rad:young}
	(\sqrt a-\sqrt b)_+^2\ge\nu a-\frac{\nu b}{1-\nu}
	\qquad(a,b\ge0,\ 0<\nu<1).
\end{equation}
For $a\ge b$ the difference is a square, and for $a<b$
the right side is negative.

\noindent\textit{A bound using only the distance to the center.}\enspace
For $0<\nu<1$ let
\begin{equation}\label{rad:fc}
	f(t)=\big(\sqrt t+(d-t)/\sqrt2\big)^2,\qquad
	b_0\ge\max_{0\le t\le d}\left\{\frac{f(t)}{1-\nu}-\omega t\right\}.
\end{equation}
Since $\delta\le d-d_c$, \eqref{hand:simple} gives
$d_0\le f(d_c)$ and $d_i\ge(\sqrt{T_i}-\sqrt{d_0})_+^2$.
Thus \eqref{rad:young}, \eqref{rad:tT} and \eqref{rad:fc}
give $d_i\ge\nu(t-b_0)$. As $t_i=e^{-d_i}=nq^2x_i$,
\begin{equation}\label{hand:cap}
	n x_i\le q^{-2}\big(e^{b_0}V(q)/g\big)^\nu .
\end{equation}
To bound the maximum in \eqref{rad:fc} replace $f$ by its
tangent at $t_0\in(0,d]$. With $z=\sqrt{2t_0}$ the value
and slope are
\[
f(t_0)=\tfrac12(d+z-z^2/2)^2,\qquad
f'(t_0)=(1-z)(d+z-z^2/2)/z .
\]
This gives an upper bound because
$f''(t)=1-3/(2\sqrt{2t})-d/(2t)^{3/2}<0$ for $0<t\le d\le0.68$.

\noindent\textit{A bound retaining the linear coefficient.}\enspace
Put $P_1(t)=t-1+e^{-t}$ for $t\ge0$. With $t,T$ from
\eqref{rad:tT}, suppose $b,c\ge0$ satisfy
\begin{equation}\label{rad:P1line}
	\sqrt{2P_1(T)}\le b+cT,\qquad b+ct\ge d,\qquad t\ge0,\quad cd<1 .
\end{equation}
The choice $b=0.465$, $c=0.528$ gives the first inequality
in \eqref{rad:P1line} for all $T\ge0$. In fact,
$\sqrt{2P_1(T)}$ is concave by $2T\le e^T-e^{-T}$, and the
intercept and slope of its tangent at $2.4$ are less than
$0.465$ and $0.528$, respectively. We claim that
\begin{equation}\label{rad:Jloss}
	J(T_i,G)\ge J(T,G)\ge T-(d-d_c)(b+cT)+(d-d_c)^2/2.
\end{equation}
The first inequality in \eqref{rad:Jloss} follows from
monotonicity in \eqref{hand:radial}. For the second,
$T-J(T,G)=P_1(T)-(\sqrt{P_1(T)}-\sqrt G)_+^2$ increases
with both $P_1(T)$ and $G$. Substitute the bounds
$\sqrt{2P_1(T)}\le b+cT$ and $\sqrt{2G}\le d-d_c$ from
\eqref{rad:P1line} and \eqref{cut:centerbounds}. Because
$b+cT\ge d-d_c$, expanding the square gives \eqref{rad:Jloss}.
Apply \eqref{rad:young} to \eqref{hand:radial}, substitute
$T=t+\omega d_c$ and minimize over $d_c\ge0$ to obtain
\begin{align}
	d_i&\ge\nu\left(A+Bd_c+C d_c^2\right)
	\ge \nu\left(A-\frac{(-B)_+^2}{4C}\right),\label{cap2}\\
	A&=(1-cd)t-bd+d^2/2,\quad
	B=(1-cd)\omega+b+ct-d-\frac1{1-\nu},\qquad C=c\omega+\tfrac12 .\notag
\end{align}

\noindent\textit{Reduction to the endpoints.}\enspace
For \eqref{hand:cap} and \eqref{cap2} it suffices to bound
$nx_i$ or $qnx_i$ at $r$ and $h$. Indeed, the coefficient
of $q^j$ in $\mathcal U$ in \eqref{rad:V} is
$(1-(-(1-Q_*))^j)/(jQ_*^j)\ge0$, so $V$ has nonnegative
Taylor coefficients. H\"older's inequality makes $\log V$
convex in $\log q$. Thus $t$ in \eqref{rad:tT} is concave
in $\log q$. For each fixed $d_c\ge0$ the first lower bound
in \eqref{cap2} is affine in $t$, with positive slope
$\nu(1-cd+cd_c)$. Its infimum over $d_c\ge0$ is therefore
concave in $\log q$. Since $\log(nx_i)=-2\log q-d_i$,
both \eqref{hand:cap} and \eqref{cap2} give convex upper
bounds in $\log q$. Adding $\log q$ preserves convexity.
For $q_i>h$ use $nx_i\le h^{-2}$ by \eqref{weight}.

\subsection{The cost of a small critical value}
To use the information in $\bar d\le D$ when summing over
$i$, we keep the remainder in the exponential inequality.
Define
\begin{equation}\label{rad:Bi}
	\psi(y)=e^y-1-y,\qquad
	B_i=P_1(T_i)+\psi(d_i-D),\qquad b_d=d-d_c-u+G.
\end{equation}
With the weights in \eqref{rad:weights} we have
\begin{equation}\label{budget}
	\av B_i\le b_D\le b_d .
\end{equation}
Indeed, $\av e^{d_i-D}=|I|/(n-1)\le1$, so
$\av\psi(d_i-D)\le D-\bar d$. Also,
$\av P_1(T_i)=\av T-u=\delta+G-u$. Adding the two inequalities
and using $d_c=\bar d-\delta$ gives \eqref{budget}.

If $b_d=0$, then every $B_i$ vanishes because the weights
on $I$ are positive. Thus $T_i=0$ for all $i\in I$, and all
critical points in $\Omega$ coincide with $\zeta_*$.
In particular $q_i=1$ on $I$. By \eqref{weight} and
\eqref{hand:base}, $1\le(|I|+1)/n$, so $|I|=n-1$ and
$x_i=1/n$ for every $i$. Hence $D=0$. We assume $b_d>0$
from now on.

Fix $0<\nu,\theta<1$. For $t\ge0$ define
\begin{equation}\label{rad:F}
    b(t)=\nu\left(\theta t+(1-\theta)(1-e^{-t})-
    \frac{\theta G}{1-\theta}-\frac {d_c}{1-\nu}\right)-d,
    \qquad F(t)=P_1(t)+\psi(b(t)_+).
\end{equation}
Both $b$ and $F$ increase. In \eqref{hand:radial} apply
\eqref{rad:young} with parameter $\theta$ to the square
inside $J$, then with parameter $\nu$ to the outer square.
This gives $d_i-D\ge b(T_i)$, since $D\le d$. As $\psi$
is nonnegative and increases on $[0,\infty)$,
\begin{equation}\label{rad:Fbound}
	B_i\ge F(T_i).
\end{equation}
We will use two scalar tests to bound $F(t)$ from below when
\begin{equation}\label{ktest}
	t=l+d_c-G-\log(1+u),\qquad l>d.
\end{equation}
For $n\ge36$, \eqref{degree} and \eqref{hand:small} give
$T_i\ge t$ at $q_i=r$ if $l\le\log(g_1/V(r))$.
For $q_i>b>Q$ use \eqref{upper} instead, with
$E_W(y)<b-Q$ and $l\le\log(g_1/(2y))$.
We give the modifications for $29\le n\le35$ after the
two tests.

\begin{lem}\label{scalarlemma}
	Suppose $d\le0.645$ and let $k>0$. For $s\ge0$, $0<\nu,\theta<1$ put
	\begin{equation}\label{rad:scalarpars}
		A=1+s\nu\theta,\quad H=A+k+\frac{A-1}{1-\theta},\quad
		E=s\nu(1-\theta)-1,\quad C(s)=(1+s)\log(1+s)-s .
	\end{equation}
	Then $F(t)\ge k b_d$ at \eqref{ktest} provided
	\begin{equation}\label{tangent}
		\frac{s\nu}{1-\nu}\le A+k,\qquad
		A l+E-E_+e^{d-l}+(-E)_+e^{-l-d}-(k+s)d-C(s)
		\ge\frac{(Hd+A-k)_+^2}{2(H+2A/3)} .
	\end{equation}
	For $(a,c)=(0.45,0.122),(0.55,0.191),(0.65,0.283)$ or $(0.75,0.404)$ a
	second sufficient test is
	\begin{equation}\label{cheap}
		al-c-kd\ge \frac{((a+k)d+a-k)_+^2}{2(5a/3+k)} .
	\end{equation}
\end{lem}
\begin{proof}
	For $s\ge0$, the tangent to $\psi$ at $\log(1+s)$
	gives $\psi(y_+)\ge sy-C(s)$ with $C(s)$ from
	\eqref{rad:scalarpars}. Substituting $b(t)$ from \eqref{rad:F}
	gives
	\begin{equation}\label{rad:Ft}
		F(t)\ge At+E(1-e^{-t})-\frac{A-1}{1-\theta}G
		-\frac{s\nu}{1-\nu}d_c-sd-C(s).
	\end{equation}
	By \eqref{rad:entropy}, $l-d\le t\le l+d$ in \eqref{ktest}.
	Thus $E(1-e^{-t})\ge E-E_+e^{d-l}+(-E)_+e^{-l-d}$.
	Substitute \eqref{ktest} into $At$ in \eqref{rad:Ft}
	and subtract $k b_d$. The coefficient of $d_c$ is
	$A+k-s\nu/(1-\nu)\ge0$ by \eqref{tangent}.
	The terms that can decrease the lower bound are
	$-HG-A\log(1+u)+ku$. By \eqref{cut:centerbounds},
	$G\le du-u^2/2$, and $\log(1+u)\le u-u^2/3$ for
	$0\le u\le\tanh(0.645)<0.57$. Hence the loss is at most
	the maximum over $u\ge0$ of
	\[
	(Hd+A-k)u-(H/2+A/3)u^2 .
	\]
	Completing the square gives the right side of \eqref{tangent}.
	For \eqref{cheap} use $F(t)\ge P_1(t)\ge at-c$.
	The tangent to $P_1$ at $-\log(1-a)$ has intercept
	$-a-(1-a)\log(1-a)$, which is at least $-c$ in each of
	the four cases. Substituting $A=a$ and $H=a+k$ in the
	quadratic maximization gives \eqref{cheap}.
\end{proof}

\subsection{A strengthened comparison}
We can improve \eqref{hand:small} by using $L(V/\gamma)$
from \eqref{rad:inverse} without first replacing it by
$\log(\gamma/V)$. For $v>0$ we have
\begin{equation}\label{tangL}
	L(v)\ge a\log(1/v)+c,\quad
	(a,c)=(0.94,0.185),\quad(0.86,0.310),\quad(0.75,0.410).
\end{equation}
To verify \eqref{tangL}, compare the series for
$\sinh t/t$ and $e^{t^2/6}$ to obtain
\[
L(v)+\log v=\frac v2-\log\frac{\sinh(v/2)}{v/2}
\ge \frac v2-\frac{v^2}{24}.
\]
The right side is at least $0.49v$ on $(0,0.20]$ and at least
$0.475v$ on $(0,0.60]$. For $a=0.94$, minimize
$0.49v-(1-a)\log v$. For $a=0.86,0.75$ use $0.475$ in
place of $0.49$. Beyond the respective endpoints $0.20$ and
$0.60$, $L(v)+a\log v$ increases because
$-vL'(v)=v/(e^v-1)$ decreases and is then less than $a$.

For $n\ge36$ take $\rho$ from \eqref{retain0} or any
smaller nonnegative number, with $\rho=0$ when
$\hat d=0.15$. Since $\min\{x,\hat d\}\ge\hat d-G-\log(1+u)$
by \eqref{rad:logB}, \eqref{retain0} yields
\begin{equation}\label{rad:loggamma}
	\log\gamma\ge\log c_0-d+\rho\hat d+d_c-(1+\rho)(G+\log(1+u)).
\end{equation}
If $T_i\ge L(V/\gamma)$, combine \eqref{rad:loggamma}
with the choice $a=0.94$ in \eqref{tangL}. Then $T_i\ge t$ for
\begin{equation}\label{secondt}
	t=l+0.94d_c-\sigma(G+\log(1+u)),\qquad
	l\le 0.94(\log(c_0/V)-d+\rho\hat d)+0.185,\quad
	\sigma\ge0.94(1+\rho).
\end{equation}
Suppose $E=s\nu(1-\theta)-1<0$. Choose
$(\mu,c)=(0.10,0.670)$ or $(0.16,0.547)$ and set
\[
A=1+s\nu\theta+\mu E,\qquad
H=\sigma A+k+\frac{s\nu\theta}{1-\theta}.
\]
For $d\le0.645$ and $t\ge0$ in \eqref{secondt},
a sufficient condition for $F(t)\ge k b_d$ is
\begin{equation}\label{secondtangent}
	\frac{s\nu}{1-\nu}\le 0.94A+k,\qquad
	A l+c E-(k+s)d-C(s)\ge
	\frac{(Hd+\sigma A-k)_+^2}{2(H+0.72\sigma A)} .
\end{equation}
Indeed, $1-e^{-t}\le c+\mu t$ by the tangent at $-\log\mu$.
Since $E<0$, substitution in \eqref{rad:Ft} gives a lower
bound with coefficient $A$ on $t$ and constant term $cE$.
After substituting \eqref{secondt}, the first inequality
of \eqref{secondtangent} makes the coefficient of $d_c$
nonnegative. On $[0,0.57]$ we have $\log(1+u)\le u-0.36u^2$,
as follows by differentiation and comparison at the endpoints.
The maximum loss is now
\[
\max_{u\ge0}\big((Hd+\sigma A-k)u-(H/2+0.36\sigma A)u^2\big),
\]
which gives the second inequality of \eqref{secondtangent}.

The choice $a=0.75$ in \eqref{tangL} also permits the
test \eqref{cheap} with
\begin{equation}\label{rad:cheapL}
	l\le 0.75(\log(c_0/V)-d+\rho\hat d)+0.410.
\end{equation}
Indeed, $0.75(1+\rho)\le1$, and the coefficient of $d_c$
after subtracting $kb_d$ is nonnegative. Thus \eqref{rad:cheapL}
leads to the same quadratic maximization as \eqref{cheap}.

\par\medskip
\noindent\textbf{Case I: $n=35$.}\enspace
In the lower bounds for $\log\gamma$ only, set
$G_1=G+u(D-\bar d)$. Substituting \eqref{rad:xy} in
\eqref{w35b} gives
\begin{equation}\label{rad:log35}
	\log\gamma\ge\log c_0-d+d_c-G_1-\log(1+u)
	+\alpha(\hat d-G_1-\log(1+u)).
\end{equation}
Here $\alpha=\rho$ for $\hat d>0.40$ and $\alpha=0$
otherwise. By \eqref{cut:centerbounds} and \eqref{rad:entropy},
\[
G_1\le u(\delta+D-\bar d)-u^2/2\le ud-u^2/2,\qquad
G_1+\log(1+u)\le D-d_c .
\]
Thus we may use \eqref{rad:log35} with $G_1$ in \eqref{ktest}
and \eqref{secondt}. Increasing $G$ to $G_1$ decreases
$F(t)$ in \eqref{rad:F} and increases $b_d$ in \eqref{rad:Bi}.
Proving $F(t)\ge kb_d$ with $G_1$ on both sides therefore
suffices for the original inequality. The applications of
\eqref{secondt} and \eqref{rad:cheapL} use only $\hat d>0.40$.

\par\medskip
\noindent\textbf{Case II: $29\le n\le34$.}\enspace
Use $D\le d-\epsilon$ with $\epsilon$ from \eqref{rad:eps}.
By \eqref{rad:shift} and \eqref{w35b}, subtract
$(1+\alpha)\epsilon$ from the right side of \eqref{rad:log35}.
For the upper bound in \eqref{budget}, the constant in $b(t)$
and the estimate $G_1\le(d-\epsilon)u-u^2/2$, replace $d$
by $d-\epsilon$. The following comparisons give sufficient
conditions for the scalar tests to remain valid.

\begin{itemize}
	\item In \eqref{secondtangent} replace $l$ by $l-\sigma\epsilon$.
	The left side of the second inequality increases by
	$(k+s-\sigma A)\epsilon$ and its right side cannot increase.
	Thus $k+s\ge\sigma A$ suffices.
	\item In \eqref{tangent} for $\hat d\le0.40$, replace $l$ by
	$l-\epsilon$. When $E<0$, discard the nonnegative term
	$(-E)_+e^{-l-d}$ in both tests. The change on the left is
	$(k+s-A)\epsilon$, so it suffices that $k+s\ge A$.
	\item For \eqref{cheap} with \eqref{rad:cheapL}, the loss in $l$
	is at most $0.75(1+\rho)\epsilon\le0.99\epsilon$.
	Thus $k\ge0.99a$ suffices. For \eqref{cheap} with
	\eqref{ktest} and $\hat d\le0.40$, use $k\ge a$.
\end{itemize}
It suffices to check each condition
at the smallest $k$ used on the interval. If the condition fails,
one must check the shifted scalar inequality directly.

\subsection{Interpolation in the reciprocal square of the modulus}

The function $F$ in \eqref{rad:F} was chosen so that a lower
bound at a single radius extends to an interval by concavity.
We now prove this property. Keep $\nu,\theta$ fixed throughout
the interval and recall $B_i\ge F(T_i)$ from \eqref{rad:Fbound}.
The endpoint estimates will come from Lemma~\ref{scalarlemma}
or \eqref{secondtangent}.

Let $0<Q_*\le\min\{Q,1\}$, $W_0=\min\{W,6.95\}$ and
$0<h<Q_*$ with $Q_*-h\ge e^{-W_0}$. For $0<q\le h$ define $y$
by inverting the exact exponent in \eqref{gain},
\begin{equation}\label{stripinverse}
	\exp(-f(y))=\frac{Q_*-q}{Q_*+(1-Q_*)q},\quad
	f(y)=y+\arsinh(B\sin(y/B)),\quad B=W_0/\pi,\quad 0<y\le W_0.
\end{equation}
The quotient in \eqref{stripinverse} is at least $Q_*-h$.
Since $f(0)=0$, $f(W_0)=W_0$ and $f'>0$ on $(0,W_0)$,
the solution is unique. In this subsection we use
\begin{equation}\label{rad:exactV}
	V(q)=2y,\qquad
	q_i=q\ \Longrightarrow\ T_i\ge L(V(q)/\gamma).
\end{equation}
Indeed, if $-\gamma\log|\beta_i|>y$ and $y<W_0$, take a
slightly larger argument in \eqref{rad:squeeze} with $W_0$
in place of $W$. The upper bound would then be strictly less
than $e^{-f(y)}$, contrary to the lower bound in
\eqref{rad:squeeze}. If $y=W_0$, use the maximum principle
on $|z|\le e^{-W_0/\gamma}$ and \eqref{hand:power} to
get the same contradiction at an interior point.

\begin{lem}\label{interp}
	Suppose $d\le0.645$. For $0<\nu,\theta<1$ in \eqref{rad:F},
	assume
	\[
	\begin{array}{c|cc}
		d&\nu\le&\theta\le\\ \midrule
		0.55<d\le0.645&0.855&0.75\\
		0.32<d\le0.55&0.86&1\\
		d\le0.32&0.94&1
	\end{array}
	\]
	Then, for $y$ defined by \eqref{stripinverse},
	\[
	F(L(2y/\gamma))\quad\text{is concave in }q^{-2}.
	\]
\end{lem}
\begin{proof}
	Write $z=y/B$, $H=\sqrt{1+B^2\sin^2 z}$ and
	$w=\cos z/H$. Differentiation gives
	\begin{equation}\label{rad:fprime}
		f'=1+w,\qquad -\frac{yf''}{f'}=\frac{z(1-w)}{H\sin z},\qquad
		q=Q_*\frac{e^f-1}{e^f+1-Q_*}.
	\end{equation}
	Both $q^{-2}$ and $F(L(2y/\gamma))$ decrease with $y$.
	Concavity in $q^{-2}$ is therefore equivalent to the ratio
	of their derivatives, with $(q^{-2})'$ in the denominator,
	being nondecreasing in $y$. We will prove the sufficient
	inequality
	\begin{equation}\label{curvature}
		\underbrace{y(1+w)\left(1+\frac3{\exp f-1}\right)+
			\frac{z(1-w)}{H\sin z}}_{A}
		\ \ge\ \frac{v}{1-e^{-v}}+\frac{v}{e^v-1}\frac{F''(t)}{F'(t)},
		\qquad v=2y/\gamma,\quad t=L(v).
	\end{equation}
	To see the sufficiency, take $-y\,\dd/\dd y$ of the logarithm
	of the absolute value of each derivative. For $(q^{-2})'$,
	\eqref{rad:fprime} gives
	\[
	A+y(1+w)\frac{1-Q_*}{e^f+1-Q_*}\ge A .
	\]
	For the derivative of $F(L(v))$ the result is the right side
	of \eqref{curvature}, since $L'(v)=-1/(e^v-1)$.
	Thus \eqref{curvature} implies the required monotonicity.
	The derivative of $F$ is continuous at $b(t)=0$, since
	$\psi'(0)=0$, so we may work separately on the two sides.
	All derivatives are taken for $0<y<W_0$, and the conclusion
	at an endpoint follows by continuity.
	
	\par\medskip
	\noindent\textbf{Step 1: Bound the right side of \eqref{curvature}.}\enspace
	If $b(t)>0$, put $a=b'(t)=\nu(1-(1-\theta)e^{-v})$.
	If $b(t)<0$, put $a=0$. Since $b$ is concave,
	$P_1'(t)=e^{-v}$ and $\psi''=1+\psi'$, we have
	\begin{equation}\label{rad:Fratio}
		\frac{F''(t)}{F'(t)}
		\le\max\{(1+a^2)e^v-1,a\}.
	\end{equation}
	Indeed, when $b(t)>0$ the numerator is at most
	$1-e^{-v}+a^2+a^2\psi'(b(t))$, and the denominator is
	$e^{-v}+a\psi'(b(t))$. Compare the constant terms and the
	coefficients of $\psi'(b(t))$ separately. For $b(t)<0$
	the quotient is $e^v-1$. Substituting \eqref{rad:Fratio}
	in \eqref{curvature} and using $\coth x\le1/x+x/3$, we
	bound the right side of \eqref{curvature} by the larger of
	\begin{equation}\label{rad:polyv}
		v+(1+a^2)(1+v/2+v^2/12),\qquad
		v+(1+a)(1-v/2+v^2/12),
	\end{equation}
	where the inequality for $\coth x$ follows by multiplying
	by $\sinh x$ and comparing power series. As $v\le2R<1.43$
	and $a\le0.94$, the second expression in \eqref{rad:polyv}
	is less than $2.32$.
	For the first expression in \eqref{rad:polyv} we use
	Table~\ref{rad:curvTab}. The last two columns give separate
	upper bounds in $y$ and $z$.
	\begin{table}[htbp]
		\centering
		\begin{estimates}
			\begin{array}{c|ccc|ll}
				&a^2\le&v/y<&v/z<&\text{in }y&\text{in }z\\ \midrule
				0.55<d\le0.645&0.57&0.32&0.455&1.57+0.572y+0.0135y^2&1.57+0.813z+0.028z^2\\
				0.32<d\le0.55&0.74&0.237&0.417&1.74+0.444y+0.0082y^2&1.74+0.781z+0.026z^2\\
				d\le0.32&0.884&0.128&0.326&1.884+0.249y+0.0026y^2&1.884+0.634z+0.017z^2
			\end{array}
		\end{estimates}
		\caption{Upper bounds for the first expression in \eqref{rad:polyv}.}
		\label{rad:curvTab}
	\end{table}
	Indeed $v/z\le2R/\pi$, and $v/y=2/\gamma$ is bounded
	using \eqref{degree}, \eqref{rad:gamma35} and
	Table~\ref{rad:coeff}. In the last two rows $a\le\nu$
	suffices. In the first row, if $v\ge0.73$ then
	\[
	\nu\big(L(v)-(1-\theta)P_1(L(v))\big)
	\le0.855\big(L(0.73)-0.25P_1(L(0.73))\big)<0.55 .
	\]
	Thus $b(t)<0$ by \eqref{rad:F}. If $v<0.73$ use
	$a\le0.855(1-e^{-0.73}/4)<\sqrt{0.57}$.
	
	The first row also applies if the constant subtracted in
	$b(t)$ is reduced to any value at least $0.3404$, provided
	$\theta\le0.65$. In that case split at $v=1.08$, using
	\[
	0.855\big(L(1.08)-0.35P_1(L(1.08))\big)<0.3404,\qquad
	0.855(1-0.35e^{-1.08})<\sqrt{0.57}.
	\]
	
	\par\medskip
	\noindent\textbf{Step 2: Treat $0<z\le\pi/2$.}\enspace
	Here $w\ge0$. Since $B\sin z\le y$, we have
	$f(y)\le y+\arsinh y$ and $H\le J:=\sqrt{1+y^2}$.
	Put $\eta=y(1+3/(e^{y+\arsinh y}-1))$. By \eqref{curvature},
	\begin{equation}\label{rad:Afirst}
		A\ge (1+w)\eta+(1-w)/J .
	\end{equation}
	For $0<y\le1.20$, the inequality $\arsinh y\le y$ gives
	\begin{equation}\label{rad:etasmall}
		\eta\ge1.5y\coth y-0.5y
		\ge1.5-0.5y+0.5y^2-y^4/30>1.36 .
	\end{equation}
	For the second inequality in \eqref{rad:etasmall}, multiply
	by $\sinh y$ and compare the coefficients of the two power
	series. For the strict lower bound, use $y^4\le1.44y^2$
	to obtain $1.5-0.5y+0.452y^2\ge1.5-0.25/(4\cdot0.452)>1.36$. For
	$y\ge1.20$ put $p=y+\arsinh y$.
	Then $\eta$ increases, since
	$3yp'e^{-p}/(1-e^{-p})^2<1$ at $y=1.20$ and the expression
	decreases thereafter. Indeed $ye^{-p}$ and $p'$ decrease
	and $1-e^{-p}$ increases. For $y\ge1.45$ we also have
	\begin{equation}\label{rad:etaline}
		\eta\ge0.80y+0.59 .
	\end{equation}
	In fact $y/(e^p-1)$ is convex on this interval, since
	$p'\ge2/y$ and $p''\le0$. The tangent at $2$, where
	$\eta(2)>2.197$ and $0.80<\eta'(2)<0.805$, lies above the
	line in \eqref{rad:etaline} for $y\ge1.45$.
	
	By \eqref{rad:W}, \eqref{rad:gamma35} and $W_0\le6.95$,
	$1.42<B<2.22$. For the first two rows of Table~\ref{rad:first}
	use $w\ge\cos(y/1.42)/J$. For the third row use
	$w^{-2}=\sec^2 z+y^2(\tan z/z)^2$, which increases with
	$z$ for fixed $y$. Take $z=y/1.42$ to obtain the stated
	lower bound on $w$. The last column follows from
	\eqref{rad:Afirst}.
	\begin{table}[htbp]
		\centering
		\begin{estimates}
			\begin{array}{c|ccc|c}
				y&w>&1/J>&\eta\ge&A>\\ \midrule
				(0,1.2]&0.42&0.64&1.36&2.30\\
				{[1.2,1.45]}&0.29&0.567&1.62&2.49\\
				{[1.45,1.8]}&0.17&0.485&0.80y+0.59&0.936y+1.092
			\end{array}
		\end{estimates}
		\caption{Lower bounds for $A$ when $0<z\le\pi/2$ and $y\le1.80$.}
		\label{rad:first}
	\end{table}
	Compare the last column of Table~\ref{rad:first} with the
	polynomials in $y$ in Table~\ref{rad:curvTab}. For the first
	two rows take the right endpoints $1.20,1.45$, respectively.
	For the third row the lower bound has larger slope than any
	of the three polynomials on $[1.45,1.80]$, so use $y=1.45$.
	The second term of \eqref{rad:polyv} is below $2$ in the
	first row because $v<0.384$, and below $2.32$ elsewhere.
	
	For $y\ge1.80$ split at $z=1.25$. If $z\le1.25$ then
	$w\ge0.315/J$. If $z>1.25$ then $\sin z/z<0.76$, so
	$z/(H\sin z)\ge1.31/\sqrt{1+0.58y^2}$. The first case
	uses \eqref{rad:Afirst} and the second uses $w\ge0$ and
	$\eta\ge0.80y+0.59>1.31$. Hence
	\begin{equation}\label{rad:Asecond}
		A\ge 0.80y+0.59+\min\left\{
		\frac{1+0.315(0.80y+0.59-1/J)}J,\ \frac{1.31}{\sqrt{1+0.58y^2}}\right\}.
	\end{equation}
	On $[1.80,2.24]$ the minimum in \eqref{rad:Asecond}
	exceeds $0.627$. In the first term use $1/J>0.407$,
	$y/J>0.874$ and $1/J^2<0.236$, and in the second use
	$y=2.24$. The line $0.80y+0.59+0.627$ dominates the three
	polynomials in $y$ by comparison at $1.80$ and comparison
	of derivatives. For $y\ge2.24$ both alternatives in
	\eqref{rad:Asecond}, after adding $0.80y+0.59$, are
	increasing by differentiation. Their values at $2.24$
	exceed $3.04$, whereas all three polynomials in $z$ in
	Table~\ref{rad:curvTab} are less than $3.04$ at $\pi/2$.
	
	\par\medskip
	\noindent\textbf{Step 3: Treat $\pi/2\le z<\pi$.}\enspace
	On this interval the polynomial $1.74+0.781z+0.026z^2$
	dominates the other two polynomials in the last column of
	Table~\ref{rad:curvTab} as well as $2.32$. By \eqref{curvature},
	\begin{equation}\label{rad:Az}
		A/z\ge B(1+w)+(1-w)/(\sin z\sqrt{1+B^2\sin^2 z}).
	\end{equation}
	For $\pi/2\le z\le3\pi/4$ we have $w\ge-0.50$.
	Replacing $\sin z$ by $1$ in \eqref{rad:Az} decreases the
	right side. For fixed $w\ge-0.50$ the resulting expression
	increases with $B\ge1.42$ by differentiation. Take $B=1.42$
	and use $w\ge-0.707(z-\pi/2)$ to obtain
	\[
	A/z\ge1.994-0.60(z-\pi/2).
	\]
	After multiplication by $z$, the difference from the target
	polynomial is concave and positive at $\pi/2$ and $2.10$.
	
	For $2.10\le z\le3\pi/4$ use $\sin z\le0.864$ in
	\eqref{rad:Az} and again minimize at $B=1.42$. This gives
	$A/z>1.80$. On $[3\pi/4,2.50]$ use $w>-0.81$ and
	$\sin z<0.708$. With $1.42<B<2.22$ we get
	\[
	A/z\ge1.42(1+w)+
	\frac{1-w}{0.708\sqrt{1+2.22^2\cdot0.708^2}}>1.63.
	\]
	For $z\ge2.50$ replace $0.708$ by $0.60$ and use $w\ge-1$
	to get $A/z>1.99$. Since $1.74/z+0.781+0.026z$ decreases
	on $[\pi/2,\pi]$, comparison at the left endpoint of each
	interval proves \eqref{curvature}.
\end{proof}

\subsubsection{The endpoint rule for the exact inverse}
For $V(q)=2y$ in \eqref{rad:exactV}, $\log V$ is convex
in $\log q$. Consequently the endpoint rule for \eqref{cap2}
also applies with
\begin{equation}\label{rad:replace}
	t=a\log(g/V)+c,\qquad \omega\ \text{replaced by }a\omega
\end{equation}
for any pair $(a,c)$ in \eqref{tangL}. In fact
\eqref{rad:exactV} and \eqref{tangL} give the corresponding
lower bound $T_i\ge t+a\omega d_c$ in \eqref{rad:replace}.
To prove convexity, note that the derivative of $\log V$
with respect to $\log q$ is $1/(y(\log q)')$. We need
$y(\log q)'$ to decrease with $y$. Logarithmic differentiation
using \eqref{rad:fprime} reduces the claim to
\begin{equation}\label{rad:logconv}
	y(1+w)\left(\frac1{1-e^{-f}}-\frac{1-Q_*}{e^f+1-Q_*}\right)
	+\frac{z(1-w)}{H\sin z}\ge1 .
\end{equation}
The parenthesis in \eqref{rad:logconv} is at least
$\coth(f/2)-1/\sinh f=\coth f$, by replacing $1-Q_*$
by $1$. Hence it is at least both $1$ and $1/f$.
For $y\le1$ use $f\le2y$, $H\le\sqrt2$ and $z/\sin z\ge1$.
The left side is at least $(1+w)/2+(1-w)/\sqrt2\ge1$.
If $y\ge1$ and $w\ge0$, the first term suffices.
If $w<0$, then $z>\pi/2$ and $y>2$. The first term
still suffices for $w\ge-1/2$. For $w<-1/2$ use $H<2$
and $z>\pi/2$ in the second term.

\subsubsection{The chord inequality}
Let $0<r<h$ and $U=h^{-2}$. Suppose the parameters in
Lemma~\ref{interp} give $F(L(V(r)/\gamma))\ge kb_d$
for some $k>0$. At $h$ the same function is nonnegative.
By concavity in $q^{-2}$, its value at $q\in[r,h]$
is at least $kb_d(q^{-2}-U)/(r^{-2}-U)$. Using
\eqref{rad:exactV} and \eqref{rad:Fbound} gives
\begin{equation}\label{hand:major}
	b_d(q_i^{-2}-U)\le M B_i\quad(r\le q_i\le h),\qquad
	M\ge (r^{-2}-U)/k .
\end{equation}
For $q_i\le r$, $V(q_i)\le V(r)$ by \eqref{stripinverse}.
Since $L$ decreases and $F$ increases,
\begin{equation}\label{rad:smallF}
	B_i\ge k b_d\qquad(q_i\le r).
\end{equation}

\subsection{Summing the comparison}
We can now eliminate $b_d$ from the sum. Since
$t_i/n=Z\lambda_i$ by \eqref{rad:weights}, \eqref{budget} gives
\begin{equation}\label{rad:sumBi}
	\sum_{i\in I}\frac{t_i}{n}\left(U+M\frac{B_i}{b_d}\right)
	= Z\left(U+M\frac{\av B_i}{b_d}\right)\le (U+M)Z .
\end{equation}
For $r\le q_i\le h$, multiply \eqref{hand:major} by
$t_i/(nb_d)$ and use $t_i/n=q_i^2x_i$. The $i$th summand
in \eqref{rad:sumBi} is then at least $x_i$. For $q_i>h$
the term $Ut_i/n$ alone is at least $x_i$. Thus
\begin{equation}\label{update}
	(U+M)Z\ge S(r).
\end{equation}
Suppose $b>h$ and $B_i\ge k_1 b_d$ for $q_i>b$, with
$k_1\ge0$. Retaining the excess over $x_i$ on that tail gives
\begin{equation}\label{bonus}
	(U+M)Z\ge S(r)+\big((U+M k_1)b^2-1\big)S(b).
\end{equation}
Indeed, for $q_i>b$ the $i$th summand in \eqref{rad:sumBi}
is at least $(U+Mk_1)q_i^2x_i\ge(U+Mk_1)b^2x_i$.

\noindent\textit{Several upper tails.}\enspace
Let $h<b_1<\cdots<b_j$ and $0\le k_1\le\cdots\le k_j$.
Suppose $B_i\ge k_\ell b_d$ whenever $q_i>b_\ell$.
In \eqref{bonus} the term added to $S(r)$ can be replaced by
\begin{equation}\label{highsum}
	\sum_{\ell=1}^j (w_\ell-w_{\ell-1})S(b_\ell),
	\qquad w_\ell=(U+M k_\ell)b_\ell^2,\quad w_0=1 .
\end{equation}
For $q_i>b_1$ the increments in \eqref{highsum} telescope
up to the largest $\ell$ with $b_\ell<q_i$. Including
the unit weight from $S(r)$ gives $w_\ell$, which is at
most $(U+MB_i/b_d)q_i^2$.

\noindent\textit{Several lower tails.}\enspace
For $q_i\le r$ use \eqref{rad:smallF} and
$U+Mk\ge r^{-2}$ in \eqref{hand:major}. Then
\begin{equation}\label{rad:lowpoint}
	(U+M B_i/b_d)t_i/n\ge(q_i/r)^2 x_i .
\end{equation}
Consequently we may replace $S(r)$ in \eqref{update}
or \eqref{bonus} by
\begin{equation}\label{lowsum}
	\sum_{\ell=1}^j\frac{r_\ell^2-r_{\ell-1}^2}{r^2}S(r_\ell),
	\qquad 0=r_0<r_1<\cdots<r_j=r .
\end{equation}
Indeed, the sum of the coefficients in \eqref{lowsum}
over $\ell$ with $r_\ell<q_i$ is at most
$\min\{1,q_i^2/r^2\}$, including when $q_i$ is a cut
radius. This is exactly the weight allowed by
\eqref{hand:major} and \eqref{rad:lowpoint}.
The lower and upper refinements may be used together,
since \eqref{lowsum} assigns unit weight to every $q_i>r$.

\subsection{Extra weight at the smallest moduli}
Let $0<r_1<\cdots<r_j=r$ and choose weights
$0\le v_1\le\cdots\le v_j=1$. At each $r_\ell$ use
Lemma~\ref{interp} with parameters $\nu,\theta$ chosen for
that radius. Suppose the lower bound at $r_\ell$ is
$k_\ell b_d$, with
\begin{equation}\label{wtest}
	k_\ell\ge (v_\ell/r_\ell^2-U)/M.
\end{equation}
The affine function $v_\ell q^{-2}-U$ is nonpositive
at $h$ and at most $Mk_\ell$ at $r_\ell$. The chord argument
in \eqref{hand:major} therefore gives
\begin{equation}\label{rad:vweight}
	q_i^2(U+MB_i/b_d)\ge v_\ell\qquad(q_i\ge r_\ell),
\end{equation}
where $q_i>h$ follows directly from $U=h^{-2}$.
The tests in \eqref{wtest} may use different $\nu,\theta$
because $B_i$ itself is independent of both parameters.

We next give positive weight to the indices with $q_i\le r_1$.
Suppose $x_i\le A q_i$ and $P_1(T_i)\ge k_0b_d$ for such
indices in $I$. For $0<\alpha<1$, minimizing
$\psi(y)-\alpha e^y$ gives $\psi(y)\ge\alpha e^y+\log(1-\alpha)$.
Since $b_d\le d$ by \eqref{cut:centerbounds} and $\psi\ge0$,
we may use $\psi(d_i-D)/b_d\ge\psi(d_i-D)/d$. Also
$e^{d_i-D}=e^{-D}/(nq_i^2x_i)\ge e^{-d}/(nAq_i^3)$.
Writing $N=36/n$, we obtain
\begin{equation}\label{rad:minweight}
	\begin{aligned}
		q_i^2(U+M B_i/b_d)&\ge
		q_i^2\left(U+M k_0+\frac M d\log(1-\alpha)\right)
		+\frac{\alpha M\exp(-d)}{dnAq_i}\\
		&\ge z N^{2/3},\quad
		z^3=27\left(U+M k_0+\frac M d\log(1-\alpha)\right)
		\left(\frac{\alpha M\exp(-d)}{72dA}\right)^2 ,
	\end{aligned}
\end{equation}
provided the coefficient of $q_i^2$ is positive.
For the second inequality in \eqref{rad:minweight} we used
$\min_{q>0}(a q^2+b/q)^3=27ab^2/4$ for $a,b>0$.
Choose $0\le v_0\le\min\{v_1,zN^{2/3}\}$.
Combining \eqref{rad:vweight} and \eqref{rad:minweight}
gives weight at least $v_0$ to every index in $I$.
The increments telescope as in \eqref{lowsum}, and
$\sum_{i\in I}x_i\ge1-\max_{1\le i\le n-1} x_i$ by \eqref{hand:base}.
We may therefore replace \eqref{lowsum} by
\begin{equation}\label{lowbase}
	v_0(1-\max_{1\le i\le n-1} x_i)+\sum_{\ell=1}^j(v_\ell-v_{\ell-1})S(r_\ell).
\end{equation}
The additional term \eqref{highsum} remains valid because
\eqref{lowbase} uses at most unit weight for $q_i>h$.

\section{The lower bound for the sum when \texorpdfstring{$n\ge35$}{n >= 35}}\label{sec:steps}
We continue the proof of Proposition~\ref{intro:concentration}(ii).
For $n\ge35$, \eqref{initialH} and \eqref{riccigain} give $D<0.68$.
We will reduce this bound to $D<0.06$. The identity
\begin{equation}\label{sum:mass}
	\frac{n-1}{n}e^{-D}=Z=\sum_{i=1}^{n-1} q_i^2x_i
\end{equation}
explains why we need information about the distribution of the $q_i$.
The lower bound $\sum_{i=1}^{n-1}x_i\ge1-\max_{1\le i\le n-1} x_i$ in
\eqref{hand:base} does not by itself give a useful lower bound
for $Z$. If $q_i$ is small, even a large $x_i$ contributes
little to \eqref{sum:mass}.

We first use the boundary Schwarz lemma to bound $Q$ from below.
The larger $Q$ is, the more \eqref{rad:squeeze} tells us about a
critical point with small $q_i$. We use that information twice,
first to bound $x_i$ and then to give the term $q_i^2x_i$ a larger
weight in \eqref{rad:sumBi}. The resulting lower bound for $Z$
improves the upper bound for $D$, so we can repeat the argument.
Table~\ref{sum:guide} indicates where we obtain the bounds needed
for Proposition~\ref{intro:concentration}.
\begin{table}[htbp]
	\centering
	\begin{tabular}{@{}lll@{}}
		\toprule
		$n$ & Proof & Bound obtained\\
		\midrule
		$n\ge35$ & \sect{sec:steps} & $D<0.06$\\
		$29\le n\le34$ & \sect{manual:thirties} & $D<0.06$\\
		$24\le n\le28$ & \sect{manual:twenties} & $D<0.06$\\
		$20\le n\le23$ & \sect{manual:lower} & $D<0.06$\\
		$n=19$ & \sect{manual:nineteen} & $E<2/5$\\
		$n=18$ & \sect{manual:eighteen} & $E<2/5$\\
		\bottomrule
	\end{tabular}
	\caption{Bounds used in the proof of Proposition~\ref{intro:concentration}.}
	\label{sum:guide}
\end{table}

\subsection{A first lower bound for \texorpdfstring{$Q$}{Q}}
We first show that $Q\ge0.60$. We need lower bounds for the mass
$S(r)$ near $r=1$. Write $x=\xi(r)$ and let $A$ be the average
of $xe_H$ over $[-Lh,Lh]$. The kernel $Q$ of \eqref{cut:Q}
and the function $e_H$ are even and decrease on $[0,Lh]$.
Their mean product on $[-Lh,Lh]$ is therefore at least the
product of their means. Indeed, the integral of
$(Q(v)-Q(w))(e_H(v)-e_H(w))$ over the square is nonnegative.
By \eqref{absorb} and \eqref{cut:Qmass},
\begin{equation}\label{sum:cut}
	S(r)\ge (I+\Phi_L A)/2-2L\kappa X_r,\qquad
	A\ge\big(I+x(2/r-1)-1\big)
	\left(1-\frac{\lambda^2 L^2h^2}{6(1+\cos(\lambda H))}\right).
\end{equation}
For the second inequality in \eqref{sum:cut} use
$xe_H(0)=I+x(2/r-1)-1$ from \eqref{profile} and integrate
\[
\frac{e_H(v)}{e_H(0)}\ge
1-\frac{\lambda^2v^2}{2(1+\cos(\lambda H))}.
\]
The pointwise inequality follows from
$(\cosh t-1)/(\cosh t+1)=\tanh^2(t/2)\le t^2/4$.
In \eqref{sum:cut} take $L=1$ at $r=0.80$ and $L=3/4$ for
$0.88\le r\le0.95$. For $r\ge0.96$, \eqref{cut:whole} gives
$S(r)\ge I(r)/2$. Substituting $X_r\le1/(nr^2)$ and $n\ge35$
gives the bounds
\begin{equation}\label{locations}
	\begin{array}{c|rrrrrrrrrrr}
		r&0.80&0.88&0.90&0.91&0.92&0.93&0.94&0.95&0.96&0.97&0.98\\ \midrule
		I(r)>&0.61&0.438&0.382&0.349&0.319&0.286&0.25&0.216&0.176&0.136&0.092\\
		\Phi_L>&0.635&0.47&0.465&0.46&0.45&0.45&0.44&0.44&&&\\
		A>&0.65&0.47&0.40&0.373&0.34&0.310&0.266&0.230&&&\\
		S(r)>&0.427&0.270&0.233&0.210&0.185&0.165&0.135&0.112&0.088&0.068&0.046
	\end{array}
\end{equation}
For instance $S(0.90)>(0.382+0.465\cdot0.40)/2-1.44/(35\cdot0.90^2)>0.233$.
Suppose, to the contrary, that $Q<0.60$. At $d=0.68$ we have
$W>3.98$ and $\gamma\ge g>5.58$ by \eqref{degree},
\eqref{rad:W} and \eqref{rad:gamma35}. We claim that
\begin{equation}\label{sum:twoT}
	q_i>0.80\ \Longrightarrow\ T_i>1.30,\qquad
	q_i>0.90\ \Longrightarrow\ T_i>1.56 .
\end{equation}
In fact $E_{3.98}(0.88)<0.20$ and $E_{3.98}(0.65)<0.30$.
For each pair $(q_i,y)$ in \eqref{sum:twoT}, with $y=0.88$ or $0.65$,
\eqref{rad:squeeze} forces $-\gamma\log|\beta_i|<y$.
Thus $T_i>L(2y/g)$ by \eqref{rad:inverse}. On the other hand,
$\av T=\delta+G\le D+\log\cosh D$ by \eqref{cut:centerbounds}.
The function $e^{-s}(s+\log\cosh s)$ increases on $[0,0.68]$.
Since $Z\av T=\sum_{i\in I}q_i^2x_iT_i$ by \eqref{rad:weights},
splitting the sum at $0.80$ and $0.90$ gives
\begin{equation}\label{sum:seed}
	0.454>e^{-0.68}(0.68+\log\cosh(0.68))\ge Z\av T
	\ge 1.30\cdot0.80^2(S(0.80)-S(0.90))+1.56\cdot0.90^2 S(0.90)>0.454 ,
\end{equation}
where the final inequality follows from \eqref{locations}.
Indeed, the coefficients of $S(0.80)$ and $S(0.90)$ in \eqref{sum:seed}
are $0.832$ and $1.56\cdot0.90^2-0.832>0$, respectively.
The contradiction proves $Q\ge0.60$.

\subsection{Localizing the center by the boundary Schwarz lemma}
Assume $D\le d\le0.68$. We need only consider $Q<1$.
Our aim is to show that if $Q$ is too small, the inverse branch
at zero reaches a critical point inside $\{|p|<1\}$.
In this subsection $M=Y'(1)$ as in \eqref{cut:multiplier}.
We return to the multiplier $M$ of \eqref{hand:major} when
we sum over the critical points. Set $a=\gamma\sigma/M$.

\par\medskip
\noindent\textbf{Step 1: Bound the contribution of a single critical point.}\enspace
For $x=|\beta_i|^2$ put $e=|Y(\beta_i)|$. Given $Q\ge1-\lambda$, the disk
distance estimate yields
\begin{equation}\label{eq:boundary-terms}
	q_i/Q\le (1+e)/(1-\lambda e),\qquad
	(q_i/Q)^2\le1+c(e)e,\qquad c(e)=\frac{2+2\lambda+(1-\lambda^2)e}{(1-\lambda e)^2}.
\end{equation}
We shall prove
\begin{equation}\label{sum:individual}
	(1-x)c(e)e\le j+Cx/g .
\end{equation}
In \eqref{sum:constants} choose the first row for which $d$ is at most the
entry
in the first column and $Q\ge1-\lambda$. The bounds on $g$ and
$W$ follow from \eqref{degree}, \eqref{rad:W} and
\eqref{rad:gamma35}.
\begin{equation}\label{sum:constants}
	\begin{array}{c|c|cc|cccc}
		d\le&\lambda&j&C& g>&W>& a_1&a_2\\ \midrule
		0.62&0.20&0.002&2.01&6.79&4.84&0.83&0.74\\
		0.68&0.20&0.006&2.17&5.58&3.98&0.79&0.63\\
		0.68&0.40&0.006&3&5.58&3.98&0.79&0.63
	\end{array}
\end{equation}
For $x\le b_2^2$, apply Schwarz's lemma to $Y(b_2z)\exp W$. Since $c$ is
increasing, we obtain
\begin{equation}\label{sum:inside}
	c(e)e\le c(e^{-W})e^{-W}\sqrt x/b_2
	\le Cx/g+\frac{g c(e^{-W})^2e^{-2W}}{4Cb_2^2}.
\end{equation}
The constant term in \eqref{sum:inside} is at most $j$.
Indeed $g\le W/R$, $Rb_2^2>0.17$, and $We^{-2W}$ decreases
for $W>1/2$. This proves \eqref{sum:individual} for $x\le b_2^2$.

For $x>b_2^2$ let $y=-\frac12\gamma\log x$. By \eqref{gain},
\begin{equation}\label{sum:outside}
	\frac{1-x}x e\le\frac{2y}{g}\exp(-a_1y)
	\begin{cases}
		(1+a_2y)^{-1}&y\le2,\\
		1&y>2 .
	\end{cases}
\end{equation}
To establish \eqref{sum:outside}, note that $(W/\pi)\sin(\pi y/W)\ge a_2y$
for $y\le2$. For $v=2y/\gamma\le 2R<1.43$ use $(\exp
v-1)/v\le\exp(v/2+v^2/24)\le\exp(0.56v)$ by the power series of
$\sinh(v/2)$. Here $1-1.12/g\ge a_1$. For $y>2$ use $e\le E_W(2)<0.057$ and
$4\exp(-2a_1)c(0.057)<C$. Up to $y=2$ put
\[
U=1+(1+a_2)y+(0.5+a_2)y^2,\quad
V=1+(a_1+a_2)y+(a_1^2/2+a_1a_2)y^2 .
\]
We have $e\le1/U$ and $e^{a_1 y}(1+a_2y)\ge V$.
Substitution in \eqref{sum:outside} reduces \eqref{sum:individual} to
\begin{equation}\label{sum:poly}
	C V(U-\lambda)^2-2yU((2+2\lambda)U+1-\lambda^2)\ge0 .
\end{equation}
With $V$ rounded down in its quadratic coefficient to $0.95,0.80,0.80$ in
the three rows of \eqref{sum:constants}, respectively, all seven
coefficients of the polynomial in \eqref{sum:poly} are positive. For
example, the coefficient of $y^2$ exceeds $0.020,0.050,0.23$, respectively.

\par\medskip
\noindent\textbf{Step 2: Use the second moment to bound $a$ from below.}\enspace
Set $A=(1-C/g)/(1+j)$ and
$u'=(n-1)^{-1}\sum_{i\in I}|\beta_i|^2$. Multiplying
\eqref{eq:boundary-terms} by $1-x$ and using
\eqref{sum:individual} gives
\[
(1-x)(q_i/Q)^2\le 1+j-(1-C/g)x=(1+j)(1-Ax).
\]
Since $\av\beta=0$, we have $\av|1-\beta|^2=1+u$.
Summing over $i\in I$ and using \eqref{cut:multiplier}
and $|I|\le n-1$ yields
\begin{equation}\label{jmean}
	\frac{M}{n\sigma}=
	\frac{\sum_{i\in I}(1-|\beta_i|^2)(q_i/Q)^2}{(n-1)a_0(1+u)}
	\le\frac{(1+j)(1-Au')}{a_0(1+u)}.
\end{equation}
The inequality $t_i\le1$ implies $u'\ge a_0u$. We will also use
\begin{equation}\label{sum:moment}
	u'=a_0\av\!\left[\exp(d_i)(1-\exp(-T_i))\right]
	\ge\exp(-d-d_0)(\delta+G).
\end{equation}
For \eqref{sum:moment} use $\lambda_i=e^{-d_i}/((n-1)a_0)$,
$d_i\ge T_i/2-d_0$ from \eqref{hand:simple}, and
$e^{T_i/2}(1-e^{-T_i})=2\sinh(T_i/2)\ge T_i$.
The result follows since $a_0\ge e^{-d}$ and $\av T=\delta+G$.

By \eqref{degree}, \eqref{retain0} and \eqref{jmean},
\begin{equation}\label{abound}
	\log(36a/g)\ge -j+d_c-G-\log(1-Au')+\rho(\hat d-\delta)
\end{equation}
where $\rho=0$ if $\hat d<0.22$. For $d\le0.15$ \eqref{abound} gives
$\log(36a/g)\ge-j$, since $G\le du\le Ae^{-d}u$. For $d>0.15$ use
$-\log(1-z)\ge b z-c$, taking $(b,c)=(1.25,0.027)$ when $d>0.55$ and $(1,0)$
otherwise. Also $\exp(-d_0)\ge\exp(-0.32)(1.32-d_0)$ and $d_0\le3d_c+1.5G$
by \eqref{hand:simple}. The following lower bounds $B$ for $bA\exp(-\hat
d-0.32)$ satisfy $3B(\hat d+\hat d^2/2)\le1$.
\begin{equation}\label{sum:logtab}
	\begin{array}{c|rrrrrrrrrr}
		\hat d&0.22&0.32&0.40&0.50&0.55&0.58&0.60&0.62&0.645&0.68\\ \midrule
		B&0.51&0.45&0.40&0.348&0.317&0.374&0.358&0.343&0.309&0.278\\
		\log(36a/g)>&0.041&0.049&0.077&0.116&0.088&0.100&0.083&0.064&0.023&-0.019
	\end{array}
\end{equation}
We used $\lambda=0.20$ in \eqref{sum:logtab}. For $\hat d=0.68$,
$\lambda=0.40$ we take $B=0.210$ and obtain $\log(36a/g)>-0.079$. To obtain
the lower bounds for $\log(36a/g)$ in \eqref{sum:logtab}, substitute
\eqref{sum:moment} in \eqref{abound}. The coefficient of $d_c$ is at least
$1-3B(\hat d+\hat d^2/2)$. Dropping the term in $d_c$ leaves
\begin{equation}\label{sum:endpoint}
	-j-c+\rho(\hat d-\delta)+B(\delta+G)(1.32-1.5G)-G.
\end{equation}
The derivative of \eqref{sum:endpoint} with respect to $G$ is
$B(1.32-1.5\delta-3G)-1<0$. Substituting $G=\delta^2/2$
gives a concave function of $\delta$, since its second derivative is
$1.32B-1-4.5B\delta-4.5B\delta^2<0$. It suffices to evaluate
\eqref{sum:endpoint} at $\delta=0$ and $\delta=\hat d$.

For $n=35$ use \eqref{w35a} for \eqref{abound} and \eqref{w35b} for the
lower bounds on $g$ and $W$ in \eqref{sum:constants}. In particular
$y\ge\hat d-\delta$ in \eqref{w35a}, and \eqref{w35b} gives $\gamma\ge g$
without a factor $35/36$.

\par\medskip
\noindent\textbf{Step 3: Construct a path from the marked point.}\enspace
For $G_1(t)=\exp(\gamma t)Y(\exp(-t))$ we have $G_1(0)=1$,
$G_1'(0)=\gamma-M$. The function $G_1$ is nonconstant since $Q<1$. By
\eqref{hand:power}, $|G_1|\le1$ on $0<\Rea t<R$. Map this strip to the right
half-plane by $\tan(\pi t/(2R))$. Applying Lemma~\ref{lem:julia} in disk
coordinates gives $M>\gamma$ and, for $0<t<R$ real,
\begin{equation}\label{eq:boundary-path}
	\Rea\frac{1+G_1(t)}{1-G_1(t)}
	\ge\frac{\pi}{(M-\gamma)R}\cot\frac{\pi t}{2R}.
\end{equation}
To interpret \eqref{eq:boundary-path} as a disk condition, put
$y=\gamma t$, $b=\exp(-y)$ and
\begin{equation}\label{sum:julia}
	s=(M/\gamma-1)(W/\pi)\tan(\pi y/(2W)).
\end{equation}
With $s$ given by \eqref{sum:julia}, completing the square in
\eqref{eq:boundary-path} shows that the point $Y(b^{1/\gamma})$ lies in the
disk of center $b/(1+s)$ and radius $sb/(1+s)$. By \eqref{dcond}, if
$|p(\varphi(b^{1/\gamma}))|\ge1$, then
\begin{equation}\label{sum:disk}
	1-Q^2\le
	\frac{\sigma b\big(s(2-b)-1+b-\sigma/Q^2\big)}
	{(1-b)(1-b+s(1+b))}.
\end{equation}
Suppose $Q<Q_*<1$ and let $0<a_*\le a$. Replace $Q$ by $Q_*$ and increase
$s$ to $(\sigma/a_*-1)(W/\pi)\tan(\pi y/(2W))$. The right side of
\eqref{sum:disk} increases under both substitutions whenever its numerator
is positive. Now replace $\sigma$ by $\sigma_*=Q_*(2-Q_*)$ as in
Lemma~\ref{thedisk}. As in the proof of Lemma~\ref{abscap} we get
\begin{equation}\label{sum:barrier}
	b>1-Q_*,\qquad
	(\sigma_*/a_*-1)(W/\pi)\tan(\pi y/(2W))
	\ge\frac{b+1-Q_*}{b-1+Q_*}.
\end{equation}
By \eqref{sum:barrier}, a point where $|p|\ge1$ must satisfy
$y<-\log(1-Q_*)$. Suppose $y_*=-\log(1-Q_*)<W$. Choose $K\ge\pi/(2W)$ with
$K y_*<\pi/2$. By monotonicity of $\tan v/v$ we would need, for $z=\exp y$,
\begin{equation}\label{jtest}
	f_1(z):=\frac{\sigma_*/a_*-1}{2K}\tan(K\log z)
	\ge \frac{1+(1-Q_*)z}{1-(1-Q_*)z},\qquad 1<z<\exp y_* .
\end{equation}
If $2K\tan(K y_*)\le1$ then $f_1$ is concave by differentiation. To exclude
\eqref{jtest} it suffices to find $1\le z_0\le\exp y_*$ with
\begin{equation}\label{line}
	1+C-f_1(z_0)>\left(\sqrt{C/((1-Q_*)z_0)}-\sqrt2\right)^2,
	\qquad C=z_0 f_1'(z_0).
\end{equation}
Indeed, use the tangent $f_1(z_0)+C(z/z_0-1)$ and minimize the difference
between the right side of \eqref{jtest} and the tangent. With
$v=1-(1-Q_*)z>0$, the only variable terms in the difference are
$2/v+Cv/((1-Q_*)z_0)$, whose minimum is $2\sqrt{2C/((1-Q_*)z_0)}$.
Alternatively, if $f_1(z)\le k\log z$ we can bound the right side below by
$1+\epsilon(z-1)$ for $\epsilon=1-Q_*^2$ and minimize $1+\epsilon(z-1)-k\log
z$.

If \eqref{line} rules out \eqref{jtest}, the entire radius up to $y_*$ has
$|p(\varphi)|<1$. The disk $|z|\le\exp(-y_*/\gamma)$ also lies in
$\{|p\circ\varphi|<1\}$, since $|p(\varphi(z))|\ge1$ would give
$|Y(z)|\ge1-Q>\exp(-y_*)$ in contradiction to \eqref{hand:power}. When
$\exp(-2y_*/\gamma)>u$ this disk contains a critical point. Joining the
critical point to the center inside the disk and adjoining the radius gives
a path from $0$ to a critical point in $\{|p|<1\}$ in the original plane.
But $f(\D)$ is both open and relatively closed in that set, by $p\circ
f=\mathrm{id}$, and contains no critical point.

The critical point need not lie in the smaller disk. By extending a radius a
short distance, we may replace $\exp(-2y_*/\gamma)>u$ by the conditions
\begin{equation}\label{sum:extend}
	\exp(-y_*/\gamma)>0.73,\quad
	\sqrt u<0.77,\quad
	1-Q_*\ge0.13,\qquad \gamma>5.58,\quad W>3.98 .
\end{equation}
Under \eqref{sum:extend} choose $i\in I$ with $|\beta_i|\le\sqrt u$, which
is possible because $u=\av|\beta|^2$. If $\beta_i$ lies outside the smaller
disk, then $-\gamma\log|\beta_i|>1.45$ and hence $|Y(\beta_i)|\le
E_{3.98}(1.45)<0.10$. Every point $z$ on the radial segment from the smaller
disk to $\beta_i$ has $\rho(z,\beta_i)\le(0.77-0.73)/(1-0.73\cdot0.77)<0.1$.
Since $Y'(\beta_i)=0$, Schwarz's lemma after disk automorphisms gives
$\rho(Y(z),Y(\beta_i))\le\rho(z,\beta_i)^2$. Thus $|Y(z)|<0.11<1-Q$ along
the segment, as required.

\par\medskip
\noindent\textbf{Step 4: Deduce lower bounds for $Q$.}\enspace
Each group of four entries in \eqref{eq:boundary-table} gives $Q\ge Q_*$
when $D\le d$ and $Q\ge1-\lambda$. First use $\lambda=0.40$ in the first row
at $0.68$, then $\lambda=0.20$ throughout. Apply \eqref{abound},
\eqref{jtest} and \eqref{line}, with $W\ge gR$. In every row
$2K\tan(Ky_*)<1$. For $d\ge0.62$ use \eqref{sum:extend}, and in the
remaining rows $\exp(-2y_*/g)>\tanh d$.
\begin{equation}\label{eq:boundary-table}
	\begin{array}{c|cccc@{\qquad}c|cccc}
		d&a_*&Q_*&K&z_0&d&a_*&Q_*&K&z_0\\ \midrule
		0.68&0.143&0.80&0.395&2.40&0.40&0.382&0.96&0.242&7\\
		0.68&0.152&0.82&0.395&2.58&0.35&0.422&0.97&0.219&8\\
		0.645&0.178&0.848&0.352&2.90&0.32&0.456&0.975&0.196&9\\
		0.62&0.201&0.87&0.325&3.20&0.28&0.495&0.982&0.181&12\\
		0.60&0.218&0.88&0.306&3.28&0.24&0.537&0.988&0.167&17\\
		0.58&0.236&0.89&0.287&3.53&0.22&0.563&0.990&0.226&20\\
		0.55&0.256&0.905&0.285&3.80&0.18&0.610&0.994&0.209&27\\
		0.53&0.266&0.91&0.274&4.10&0.15&0.647&0.996&0.189&35\\
		0.50&0.303&0.93&0.278&4.50&0.12&0.687&0.998&0.178&55\\
		0.48&0.315&0.935&0.268&4.90&0.08&0.744&0.999&0.164&95\\
		0.45&0.335&0.945&0.252&5.45\\
		0.425&0.352&0.95&0.240&6.20
	\end{array}
\end{equation}
For example, at $d=0.68$, $\lambda=0.20$ one has $g>5.58$ and $a\ge
g\exp(-0.019)/36>0.152$. Here $3.09<C<3.11$, $f_1(z_0)<2.68$ and
$(1-Q_*)z_0=0.4644$, so the right side of \eqref{line} is less than $1.39$.

\subsection{Reducing the bound on \texorpdfstring{$D$}{D} to 0.645}
By \eqref{eq:boundary-table} we may take $d=0.68$ and $Q_*=0.82$. For
$0.565\le q\le0.73$ use $V=\mathcal U(q)(1+0.045\mathcal U(q)^2)$,
admissible by \eqref{invV} and $V(0.73)<3$. Thus $T_i\ge L(V/\gamma)$ at
$q_i=q$. By \eqref{retain2} and \eqref{tangL} we may use \eqref{cap2} with
\begin{equation}\label{sum:initcap}
	t=0.86\log(5.58/V)+0.310,\qquad
	\omega=0.86\cdot2.40,\qquad \nu=0.60,\quad b=0.465,\quad c=0.528 .
\end{equation}
At $q=0.565,0.73$, substitution in \eqref{sum:initcap} gives $t>1.507,0.84$,
respectively. It follows from \eqref{cap2} that $d_i>0.494$ at $0.565$ and
$d_i>0.18$ at $0.73$. Hence $nx_i\le1.916$ on the whole interval by the
endpoint rule. For $q_i>0.73$ use $nx_i\le0.73^{-2}<1.916$ by
\eqref{weight}. For $q_i<0.565$ use \eqref{smallcap}. Thus \eqref{initialH}
applies with $H=\max(1.916,0.0531n)$. For $n\ge36$, subtract
$(n-1)e^{-0.645}$ from the right side of \eqref{initialH}. The difference is
positive at $36$ and its derivative is at least $0.635-2.79/36-e^{-0.645}>0$
wherever it exists. Thus $D<0.645$.

For $n=35$ take $H=1.916$. Since $1.916/35<0.068$,
\eqref{riccigain} applies. The right side of \eqref{initialH}
plus $0.177\cdot1.916$ exceeds $34e^{-0.645}$, so $D<0.645$
also holds for $n=35$.

\subsection{The contributions at three lower radii}

For the rest of the section, the \emph{lower sum} means
the expression in \eqref{lowbase}, and the \emph{upper sum}
means the additional contribution in \eqref{highsum}, taken
to be zero if no upper radius is used. Combining
\eqref{sum:mass} and \eqref{rad:sumBi} gives
\begin{equation}\label{sum:comparison}
	\frac{n-1}{n}(U+M)e^{-D}
	\ge \text{lower sum}+\text{upper sum}.
\end{equation}
We will disprove \eqref{sum:comparison} on successive intervals
of values of $D$. A bound $D\le d$ determines the admissible
$Q_*$ by \eqref{eq:boundary-table}. We then take $h$ slightly
below $Q_*$ and put $U=h^{-2}$. The choice of $M$ must satisfy
\eqref{wtest} at each lower radius.
Put $N=36/n$. For $n\ge36$ and $D\le0.645$ we shall use
\begin{equation}\label{X36}
	\max_{1\le i\le n-1}x_i\le0.0495,\quad X_{0.45}\le0.0495 N^{2/3},\quad
	nX_{0.55}\le1.74,\quad nX_{0.65}\le1.49.
\end{equation}
Take $d=0.645$, $Q_*=0.848$. Use the exact inverse $V=2y$ in
\eqref{stripinverse}. By \eqref{degree}, \eqref{retain2} and \eqref{tangL}
we can apply \eqref{cap2} with $\omega=0.94\cdot2.40$, $b=0.465$, $c=0.528$,
\begin{equation}\label{sum:ep}
	t=0.94\log(6.27/(N V))+0.185 .
\end{equation}
To check \eqref{sum:V3} set $N=1$ in \eqref{sum:ep} and $W_0=4.47$ in
\eqref{stripinverse}. For a proposed upper bound $V_*$,
it suffices to check $E_{4.47}(V_*/2)<(Q_*-q)/(Q_*+q(1-Q_*))$
by \eqref{rad:squeeze}.
\begin{equation}\label{sum:V3}
	\begin{array}{c|cccccc}
		q&0.45&0.54&0.55&0.65&0.79&0.82\\ \midrule
		V<&0.86&1.16&1.19&1.68&3.60&4.84\\
		t>&2.05&1.77&1.744&1.42&0.70&0.42
	\end{array}
\end{equation}
With $\nu=0.65$ apply \eqref{rad:replace} with the data in \eqref{sum:V3} on
$[0.45,0.54]$, $[0.54,0.79]$ and $[0.55,0.79]$. For $N=1$ the first two
endpoints $0.45,0.54$ give $nx_i<2.24,1.78$, respectively, and the bound on
$[0.55,0.79]$ is $1.74$. Since $1.78(0.54/0.45)^{1.32}>2.24$, the first
interval gives
\begin{equation}\label{sum:q45}
	nx_i\le 1.78(0.54/q_i)^{1.32}N^{0.40},
\end{equation}
where the exponent in \eqref{sum:q45} is allowed because
$\nu(1-cd)\cdot0.94>0.40$. On this interval $x_i\le0.0494(q_i/0.54)^{1.30}$.
Indeed $B(0.54^2)\le0.0494$ in Lemma~\ref{abscap}, and its maximizing
expression $B(q^2)$ is valid also below $q^2=0.28$. Its logarithmic
derivative with respect to $q$ is $(2-t)/((2-3t)(1-t))>1.30$ since the
maximizing $t$ exceeds $0.13$.
Divide \eqref{sum:q45} by $n=36/N$. Raise the resulting bound to the
power $1.30/2.62$ and the bound from Lemma~\ref{abscap}
to the power $1.32/2.62$. Multiplying cancels $q_i$ and gives
\[
x_i\le (1.78/36)^{1.30/2.62}0.0494^{1.32/2.62}
N^{1.40\cdot1.30/2.62}\le0.0495N^{2/3}.
\]
On $[0.54,0.79]$ use $nx_i\le1.78N^{0.40}$.
For $q_i<0.45$ use \eqref{xlin}, and for $q_i\ge0.79$ use $nx_i\le
q_i^{-2}$. Finally, for the last bound in \eqref{X36} use $\nu=0.60$ on
$[0.65,0.82]$, then $nx_i\le0.82^{-2}$.

For the cut estimates take $L=1.33$, $\kappa=0.93$, $\theta=1/3$ and
$C=1.90$ in \eqref{widercost}, and estimate the two tails by
\eqref{rad:tail}, with $3\kappa$ replaced by $2L\kappa=2.4738$. Only the
third numerical row of \eqref{sum:four} uses the decay rates $g,\beta$ of
\eqref{rad:decay}.
\begin{equation}\label{sum:four}
	\begin{array}{c|cccc}
		r&0.35&0.45&0.55&0.65\\ \midrule
		I'-R>&0.976&0.956&0.923&0.870\\
		\Phi_L>&0.92&0.897&0.865&0.828\\
		\xi e_{H'}(Lh)g/(g+\beta)<&0.46&0.53&0.62&0.69\\
		S(r)+2.474X_r>&0.957&0.928&0.881&0.810
	\end{array}
\end{equation}
Suppose that \eqref{wtest} and \eqref{rad:minweight} allow
$v_0=0.415N^{2/3}$ and $(v_1,v_2,v_3)=(0.60,0.77,1)$ at
$(r_1,r_2,r_3)=(0.45,0.55,0.65)$. We claim that
\begin{equation}\label{sum:858}
	\text{lower sum}>0.858(n-1)/n .
\end{equation}
Indeed, put $x=N^{1/3}$. By \eqref{X36} and \eqref{sum:four},
lower bounds for $1-\max_{1\le i\le n-1} x_i$, $S(0.45)$, $S(0.55)$ and
$S(0.65)$, in that order, are
\begin{equation}\label{sum:fourN}
	0.950,\quad 0.928-0.123x^2,\quad 0.881-0.120x^3,\quad 0.810-0.103x^3 .
\end{equation}
Multiply the entries in \eqref{sum:fourN} by $v_0$, $v_1-v_0$, $v_2-v_1$ and
$1-v_2$, respectively, and sum. Subtract $0.858(1-x^3/36)$ and use $2x^3\le
x^2+x^4$. The resulting quadratic in $x^2$ is positive by its discriminant.

For $n=35$ use the endpoint bounds from \eqref{sum:V3} at $N=1$ and divide
by $35$. For example, on $[0.45,0.54]$ the upper bounds
$0.0494(q/0.54)^{1.30}$ and $(1.78/35)(0.54/q)^{1.32}$ give $x_i\le1.78/35$.
Thus \eqref{X36} holds with $0.0509$ in place of both $0.0495$ and
$0.0495N^{2/3}$ when $n=35$. For the lower sum keep the factor $N^{2/3}$
with $N=36/35$ in \eqref{lowbase}. For the first radius $0.45$ we may in
addition use $A=0.0831$ in place of $0.084$ by
$(1-0.14)/(4-6\cdot0.14+3\cdot0.14^2)^2<0.0831$ in \eqref{xlin}. Thus use
$v_0=1.026 z$, which is allowed since
$(36\cdot0.084/(35\cdot0.0831))^{2/3}>1.026$. The four lower bounds are now
\begin{equation}\label{sum:four35}
	1-X,\quad 0.928-2.474X,\quad 0.881-2.474\,a/35,\quad 0.810-2.474\,b/35
\end{equation}
with $(X,a,b)=(0.0509,1.74,1.49)$. Using \eqref{sum:four35} in
\eqref{lowbase} with $v_0=1.026\cdot0.415$ gives \eqref{sum:858} for $n=35$.

\subsection{\texorpdfstring{$0.62<D\le0.645$}{0.62 < D <= 0.645}}\label{sum:645}
Suppose $0.62<D\le0.645$, take $d=D$, and set
\begin{equation}\label{sum:choice}
	t=0.645-d,\quad M=\frac{0.505}{1+3.8t},\qquad h=Q_*-0.012,\qquad U=h^{-2}.
\end{equation}
Choose the largest $Q_*$ in \eqref{sum:V65} with $Q_*\le Q$.
The first entry is admissible by \eqref{eq:boundary-table}. The gap
$Q_*-h=0.012$ in \eqref{sum:choice} exceeds $e^{-4.47}$.
Thus \eqref{stripinverse} applies with $W_0=4.47$.
The entries in the rows headed $V$ give upper bounds for $V(0.65)$.
\begin{equation}\label{sum:V65}
	\begin{array}{c|rrrrrr}
		Q_*&0.848&0.86&0.87&0.88&0.89&0.90\\
		V<&1.68&1.616&1.566&1.518&1.470&1.426\\ \midrule
		Q_*&0.91&0.92&0.93&0.94&0.95&0.96\\
		V<&1.386&1.348&1.310&1.272&1.238&1.206
	\end{array}
\end{equation}

\par\medskip
\noindent\textbf{Step 1: Determine the weights at $0.45$, $0.55$ and $0.65$.}\enspace
We use \eqref{secondtangent} with $\nu=0.855$, $\rho=0.32$, $\sigma=1.241$,
$k=(1+3.8t)k_*$ and $l=l_*+0.94t$. In \eqref{sum:test65} select the first or
second entry in each pair at $0.45,0.55$ according as $Q_*<0.90$ or
$Q_*\ge0.90$, respectively. At $0.65$ take $k_*=(0.65^{-2}-U)/0.505$.
\begin{equation}\label{sum:test65}
	\begin{array}{c|cc|ccc|c}
		r_\ell& V<&l_*&s&\theta&\mu& k_*\\ \midrule
		0.45&0.86,\ 0.768&2.851,\ 2.957&0.70&0.64&0.10&3.36,\ 3.67\\
		0.55&1.19,\ 1.048&2.546,\ 2.666&0.40&0.58&0.10&2.54,\ 2.84\\
		0.65& &2.219+0.955(1.43-U)&0.30&0.55&0.16&
	\end{array}
\end{equation}
To check the bound on $l$ use $c_0=22.8$ in \eqref{secondt}. The choices of
$k$ from \eqref{sum:test65} satisfy \eqref{wtest} for $v_1=0.60$,
$v_2=0.77$, $v_3=1$ since $U>1.268$ in the first range and $U>1.112$
throughout.

To verify \eqref{secondtangent}, use $d=0.645-t$ and $k=(1+3.8t)k_*$. On the
left replace $kd$ by the upper bound $k_*(0.645+1.451t)$. On the right keep
the denominator as written and bound $Hd=kd+(H-k)d$ in the numerator by
$k_*(0.645+1.451t)+(H-k)d$. Both comparisons now suffice at $t=0,0.025$
since a squared positive part divided by a positive affine function is
convex in the affine arguments. For $r_\ell=0.65$ one can also take just
$U=1.112,1.431$ by convexity in $U$. For example, at $r_\ell=0.65$ we have
$0.9995<A<0.9996$ and $1.5538<H-k<1.5540$. At $U=1.112$, $t=0.025$ the
modified left side exceeds $0.140$ and the modified right side is below
$0.136$.

For the smallest moduli we use $k_0=(2.25+0.75^2)\cdot0.645/d-0.75^2$ in
\eqref{lowbase}. Indeed $P_1(T_i)\ge k_0 b_d$ for $q_i\le0.45$ by the proof
of \eqref{cheap} with $a=0.75$, $l=2.537+0.75t$. In \eqref{cheap} the left
side stays constant while the right side decreases with $t$. Taking
$\alpha=0.73$ and $A=0.084$ by \eqref{xlin} gives $z\ge0.415$, since
$M/d>0.738$ and $dk_0\ge0.645\cdot2.25$. This verifies the hypotheses of
\eqref{sum:858}.

\par\medskip
\noindent\textbf{Step 2: Add the contribution from $q_i>h$.}\enspace
If $Q_*=0.96$ we use only \eqref{sum:858}.
Otherwise let $\Delta$ be the difference between $b$ and
the entry immediately to the right of $Q_*$ in the ordered
list in \eqref{sum:V65}. Use every radius $b$ in \eqref{locations}
with $\Delta\ge0.02$. The first such $b$ is $0.88$ for
$Q_*=0.848$, $0.90$ for $Q_*=0.86,0.87$, and $Q_*+0.03$
for $0.88\le Q_*<0.96$. Put
\begin{equation}\label{sum:kb}
	k_b=(k_*+0.75a)\cdot 0.645/d-0.75a ,
\end{equation}
using $a=0.45$ at $\Delta=0.02,0.03$, $a=0.55$ at $\Delta=0.04,0.05$ and
$a=0.65$ thereafter.
\begin{equation}\label{sum:delta}
	\begin{array}{c|rrrrrrrrrrr}
		\Delta&0.02&0.03&0.04&0.05&0.06&0.07&0.08&0.09&0.10&0.11&0.12\\ \midrule
		y&2.86&2.38&2.09&1.88&1.72&1.60&1.50&1.41&1.34&1.265&1.205\\
		l_*&1.117&1.254&1.352&1.431&1.498&1.552&1.601&1.647&1.685&1.728&1.764\\
		k_*&0.30&0.49&0.63&0.73&0.83&0.91&0.98&1.04&1.10&1.15&1.20
	\end{array}
\end{equation}
For each column of \eqref{sum:delta}, $E_{4.47}(y)<\Delta$. For $q_i>b$ use
$T_i>L(2y/\gamma)$ and the tangent with slope $0.75$ in \eqref{tangL}. Here
$l_*\le 0.75(\log(11.4/y)-0.645+0.206)+0.410$.
In the proof of \eqref{cheap} keep the coefficient $0.75(1+\rho)=0.99$ and
use $\log(1+u)\le u-0.36u^2$. The check for $B_i\ge k_b b_d$ thus reads
\begin{equation}\label{sum:kbtest}
	a(l_*+0.75t)-c-k_bd\ge
	\frac{(0.99a(1+d)-(1-d)k_b)_+^2}{2(1.72\cdot0.99a+k_b)} ,
\end{equation}
where $c$ is as in \eqref{cheap}. By \eqref{sum:kb} the left side of
\eqref{sum:kbtest} is independent of $t$. As $t$ increases, $d$ decreases
and $k_b$ increases, so the right side is largest at $t=0$.

Use \eqref{highsum} with $v_b=(U+0.479 k_*+0.006)b^2$, since $M k_b$
decreases in $t$ and is at least $0.479 k_*+0.006$ at $0.025$. Write $w'$
for the result of substituting the weights $v_b$ and the bounds in
\eqref{locations} into \eqref{highsum}. To bound $(U+M)e^{-d}$ in
\eqref{sum:upper65} use $t=0,0.025$, since $e^t/(1+3.8t)$ is convex.
\begin{equation}\label{sum:upper65}
	\begin{array}{c|rrrrrr}
		Q_*&0.848&0.86&0.87&0.88&0.89&0.90\\
		w'\ge&0.168&0.145&0.130&0.110&0.092&0.075\\
		(U+M)e^{-d}<&1.019&0.997&0.980&0.963&0.947&0.932\\ \midrule
		Q_*&0.91&0.92&0.93&0.94&0.95&0.96\\
		w'\ge&0.059&0.0445&0.031&0.020&0.010&0\\
		(U+M)e^{-d}<&0.916&0.902&0.888&0.875&0.862&0.850
	\end{array}
\end{equation}
For example, at $Q_*=0.91$ the bound on $w'$ in \eqref{sum:upper65} follows
from
\[
0.023v_{0.94}+0.024v_{0.95}+0.020v_{0.96}+0.022v_{0.97}+0.046v_{0.98}-0.135>0.059 .
\]
On the other hand, \eqref{sum:comparison} and \eqref{sum:858} imply
\begin{equation}\label{sum:necessary}
	(U+M)e^{-D}\ge 0.858+\frac{n}{n-1}w'\ge 0.858+w',
\end{equation}
whereas every column of \eqref{sum:upper65} gives $(U+M)e^{-D}<0.858+w'$.
This contradicts \eqref{sum:necessary} and proves $D\le0.62$.

\subsection{\texorpdfstring{$0.50<D\le0.62$}{0.50 < D <= 0.62}}\label{sum:62}
Assume $0.50<D\le0.62$ and put $d=D$. Choose $Q_*$ from \eqref{sum:V65} and
take $h=Q_*-0.012$, $U=h^{-2}$. Write $1/M$ as a continuous piecewise linear
function with the following values.
\begin{equation}\label{sum:inverseM}
	\begin{array}{c|rrrrrr}
		d&0.62&0.60&0.58&0.55&0.53&0.50\\ \midrule
		1/M&2.24&2.43&2.72&3.18&3.56&4.22
	\end{array}
\end{equation}

\par\medskip
\noindent\textbf{Step 1: Estimate the sum over the lower radii.}\enspace
We keep the radii $0.45,0.55,0.65$ but use the weights $81/169$, $121/169$,
$1$, so by \eqref{lowsum} we need a scalar test only at $0.65$. Take
$k=(0.65^{-2}-U)/M$ and
\begin{equation}\label{sum:l}
	l=2.219+0.955(1.43-U)+0.94(0.645-d)+c_1 .
\end{equation}
Interpolate $1/M$ in \eqref{sum:inverseM} and use \eqref{sum:l} with the
parameters in \eqref{sum:pars} on the intervals ending at $d_+$, including
their upper but excluding their lower endpoints. The bounds on $Q_*$ follow
from \eqref{eq:boundary-table}.
\begin{equation}\label{sum:pars}
	\begin{array}{c|cc|cc|cccc}
		d_+&Q_*\ge& U\le& c_1&\sigma&s&\nu&\theta&\mu\\ \midrule
		0.62&0.87&1.359&0.003&1.213&0.425&0.855&0.58&0.16\\
		0.60&0.88&1.328&0.006&1.194&0.540&0.850&0.615&0.16\\
		0.58&0.89&1.298&0.011&1.175&0.70&0.85&0.65&0.10\\
		0.55&0.90&1.269&0.035&1.175&0.90&0.84&0.684&0.10\\
		0.53&0.91&1.241&0.035&1.175&1.10&0.83&0.702&0.10
	\end{array}
\end{equation}
To see \eqref{secondt} use \eqref{sum:V65} at $0.65$ and note that
$c_1\le0.94(\log(c_0/22.8)+\rho\hat d-0.2064)$ by \eqref{retain0}.

For each application of \eqref{secondtangent} check just $U=1.112$ and the
upper bound in \eqref{sum:pars}, by convexity in $U$. In each resulting
comparison $k$ is affine in $d$, so $kd$ is bounded above by its chord plus
\begin{equation}\label{sum:chord}
	\tfrac14(d_+-d_-)(k(d_-)-k(d_+)),
\end{equation}
where $d_-$ denotes the lower endpoint. Indeed, if $k$ is affine and
decreasing, the excess over the chord is
\[
\frac{k(d_-)-k(d_+)}{d_+-d_-}(d-d_-)(d_+-d).
\]
Its maximum is \eqref{sum:chord}. Replace $kd$ on both sides of
\eqref{secondtangent} by the chord plus \eqref{sum:chord}. The left side
is now affine and the right side is convex in $d$, so it
suffices to check $d_-$ and $d_+$. For example, on $(0.60,0.62]$ at
$U=1.112$, the correction is below $0.0012$, $1.075<A<1.076$ and
$1.805<H-k<1.807$. At $0.60$ the left side exceeds $0.129$ and the right
side is below $0.121$.

We refine \eqref{X36} twice. In the first row of \eqref{sum:xcap} use
$g>6.79$, $\omega=0.94\cdot2.36$ in \eqref{cap2}, and in the second use
$g>7.69$, $\omega=0.94\cdot2.32$. The five radii in each row are
$0.45,q_0,0.55,0.65,h_0$. Use $\nu=0.65$ except that $\nu=0.60$ is used on
$[0.65,h_0]$ when estimating $nX_{0.65}$.
\begin{equation}\label{sum:xcap}
	\begin{array}{c|ccc|ccccc|ccc}
		d\le&Q_*&q_0&h_0&\multicolumn{5}{c|}{V<}&X&nX_{0.55}\le&nX_{0.65}\le\\ \midrule
		0.62&0.87&0.53&0.84&0.86&1.13&1.19&1.68&4.60&0.048&1.65&1.42\\
		0.58&0.89&0.51&0.86&0.80&0.952&1.08&1.47&4.50&0.045&1.46&1.36
	\end{array}
\end{equation}
Here $X$ bounds both $\max_{1\le i\le n-1}x_i$ and $X_{0.45}/N^{2/3}$. Repeat the proof of
\eqref{X36} with $0.54$ replaced by $q_0$. In particular $B(q_0^2)\le X$ in
Lemma~\ref{abscap}, using $t<0.165$ at $0.51$, and the endpoint bounds for
$nx_i$ at $0.45,q_0$ are $36X(q_0/0.45)^{1.32}$ and $36X$ before taking the
factor in $N$.

Continue to take $\alpha=0.73$ and $k_0=(2.25+0.75^2)\cdot0.645/d-0.75^2$.
The bound $c_1>0$ in \eqref{sum:pars} permits the choice
$l=2.537+0.75(0.645-d)$ in \eqref{cheap}. We obtain the values of $z$ and
$w$ in \eqref{sum:weights}, where \eqref{lowbase} exceeds $w(n-1)/n$.
\begin{equation}\label{sum:weights}
	\begin{array}{c|ccccc}
		d_+&0.62&0.60&0.58&0.55&0.53\\ \midrule
		z\ge&0.385&0.385&0.36&0.35&0.331\\
		w&0.850&0.850&0.852&0.851&0.848
	\end{array}
\end{equation}
For $z$ take the minimum of $M/d$ at $d_-$ and the minima of $\exp(-d)$ and
$dk_0$ at $d_+$. For $w$ use $x=N^{1/3}$ and replace \eqref{sum:fourN} by
\begin{equation}\label{sum:w2}
	\begin{array}{llll}
		0.952,&0.928-0.119 x^2,&0.881-0.114x^3,&0.810-0.098x^3\qquad(d\le0.62),\\
		0.955,&0.928-0.112 x^2,&0.881-0.101x^3,&0.810-0.094x^3\qquad(d\le0.58).
	\end{array}
\end{equation}
After subtracting $w(1-x^3/36)$ the expression obtained from \eqref{sum:w2}
and \eqref{lowbase} is decreasing in $x$ on $[0,1]$. This follows by
differentiation, as the derivative divided by $x$ is convex and negative at
both endpoints. It therefore suffices to substitute $x=1$.

For $n=35$ use \eqref{lowbase} with $v_0=1.026z$ and \eqref{sum:four35}.
Take $(X,a,b)=(0.04938,1.65,1.42)$ up to $0.62$ and $(0.04629,1.46,1.36)$ up
to $0.58$. Both triples follow from \eqref{sum:xcap} by dividing the bounds
for $nx_i$ by $35$. For example, at $z=0.385$ the lower sum is greater than
$0.8258>0.850\cdot34/35$.

\par\medskip
\noindent\textbf{Step 2: Estimate the sum over the upper radii.}\enspace
Use \eqref{sum:kb} and \eqref{sum:delta} for the upper radii. The inequality
$c_1>0$ in \eqref{sum:pars} permits the use of \eqref{sum:kbtest} throughout
the interval. We evaluate \eqref{highsum} by collecting the coefficients of
each weight. Let $\mathcal B$ be the set of upper radii selected in the case
under consideration. For $b\in\mathcal B$, let $e_b$ be $b^2$ times the drop from the
lower bound for $S(b)$ in \eqref{locations} to that at the next radius,
using zero after $0.98$. Put
\begin{equation}\label{sum:drops}
	A_1=\sum_{b\in\mathcal B} e_b,\qquad A_2=\sum_{b\in\mathcal B} e_b k_*,\qquad A_3=\sum_{b\in\mathcal B} e_b\cdot0.75a,
\end{equation}
where $k_*,a$ are determined by $\Delta$ in \eqref{sum:delta}. Let $S_1$ be the
lower bound at the first upper radius, or zero if none is used. Then
\eqref{highsum} gives the necessary condition
\begin{equation}\label{sum:upper}
	w\le U(e^{-d}-A_1)+S_1+M J,\qquad
	J=e^{-d}-0.645(A_2+A_3)/d+A_3 .
\end{equation}
Indeed the upper sum is nonnegative, so we may drop its factor $n/(n-1)$.
The right side of \eqref{sum:upper} is convex on each interval. In fact
$A_2<0.171$, $A_3<0.094$ by summation, so $J>0.28$, $J'>-0.607$, $J''>-2.8$.
Put $b=M'/M>3.9$. Then $(MJ)''/M=2b^2J+2bJ'+J''>0$.

The first two sums in \eqref{sum:drops} have the lower bounds in
\eqref{sum:A12}. For the third sum use $A_3=0.3375 A_1+0.075(A_1'+A_1'')$,
where the primes here indicate the entries two and four columns farther to
the right, with a missing entry interpreted as zero.
\begin{equation}\label{sum:A12}
	\begin{array}{c|rrrrrrrrrr}
		Q_*&0.87&0.88&0.89&0.90&0.91&0.92&0.93&0.94&0.95&0.96\\ \midrule
		A_1\ge&0.20750&0.18887&0.16816&0.15124&0.12529&0.10497&0.08331&0.06487&0.04417&0\\
		A_2\ge&0.1700&0.1466&0.1237&0.1022&0.0800&0.0608&0.0435&0.0278&0.0132&0
	\end{array}
\end{equation}
Substitution at $d_+,d_-$ with \eqref{sum:A12} gives the following strict
upper bounds for the right side of \eqref{sum:upper}.
\begin{equation}\label{sum:d50}
	\begin{array}{c|ccccc}
		d_+&0.62&0.60&0.58&0.55&0.53\\ \midrule
		Q_*\ge&0.87&0.88&0.89&0.90&0.91\\
		\text{upper bound}&0.8497&0.8497&0.849&0.848&0.8479
	\end{array}
\end{equation}
For instance, in the column $d_+=0.53$ of \eqref{sum:d50} at $0.50$,
$Q_*=0.91$, we have $U<1.24009$, $S_1=0.135$, $A_3>0.0517$ and $J<0.489$.
Each upper bound in \eqref{sum:d50} is smaller than the corresponding $w$ in
\eqref{sum:weights}, contradicting \eqref{sum:upper}. This proves
$D\le0.50$.

\subsection{\texorpdfstring{$0.40<D\le0.50$}{0.40 < D <= 0.50}}\label{sum:50}
Suppose $0.40<D\le0.50$. Take $d=D$, let $Q_*$ be the largest of
$0.93,0.94,0.95$ not exceeding $Q$, and put $h=Q_*-0.004$, $U=h^{-2}$. Here
$W>5.64$. At the three radii $0.35,0.45,0.55$ we have respectively
\begin{equation}\label{sum:X50}
	V<0.51,0.714,0.96,\qquad nX_r\le1.98,1.45,1.27 .
\end{equation}
For the bounds on $nX_r$ in \eqref{sum:X50} apply \eqref{cap2} and
\eqref{rad:replace} with $d=0.50$, $Q_*=0.93$, $g>9.74$,
$\omega=0.94\cdot2$, $\nu=0.72,0.70,0.68$, respectively, using
$V(0.89)<3.95$ for the other endpoint. Also $\max_{1\le i\le n-1}x_i<0.041$ for $n\ge36$ by
\eqref{xlin} and the bound on $nX_{0.45}$ in \eqref{sum:X50}.

Apply \eqref{lowsum} and \eqref{lowbase} at $0.35,0.45,0.55$ with the
weights $49/121,81/121,1$. Use $k$ at $0.55$ from \eqref{sum:k50} and
$M=(0.55^{-2}-U)/k$. At $0.35$ the test \eqref{cheap} with $a=0.75$,
$l=3.08$ allows $k_0=1.88/d$. We have $M/d>0.445$, so $\alpha=0.73$ and
$A=0.080$ give $z\ge0.34$. Hence the lower sum exceeds $0.884(n-1)/n$. To
verify the lower sum, use $x=N^{1/3}$ and the four lower bounds
\begin{equation}\label{sum:four50}
	0.959,\quad 0.957-0.137x^3,\quad 0.928-0.100x^3,\quad 0.881-0.088x^3 .
\end{equation}
After subtracting $0.884(1-x^3/36)$ from the weighted sum of
\eqref{sum:four50}, the minimum occurs at an endpoint, since the derivative
divided by $x$ is convex and negative at $1$.

Take $k$ piecewise linear with values at the five endpoints as shown. In the
last three rows use the parameters on the interval with the indicated upper
endpoint.
\begin{equation}\label{sum:k50}
	\begin{array}{c|ccccc}
		d&0.50&0.48&0.45&0.425&0.40\\ \midrule
		k&6.80&7.50&8.55&9.75&11\\
		s&1.74&2&2.2&2.5\\
		\nu&0.83&0.82&0.82&0.82\\
		\theta&0.755&0.765&0.78&0.79
	\end{array}
\end{equation}
Use \eqref{secondtangent} with $\sigma=1.166$, $\mu=0.10$ and
$l=2.945+0.94(0.50-d)$, applying the correction \eqref{sum:chord} to the
chord of $kd$. Here $kd\le4.4$, which justifies $M/d>0.445$.

For $n=35$, \eqref{xlin} gives $\max_{1\le i\le34}x_i\le1.45/35$.
The lower bounds $0.9585$, $0.8545$, $0.8255$ and $0.7912$ with $v_0=0.346$ give a lower sum
greater than $0.884\cdot34/35$.

For $Q_*<0.95$ use the radii determined by \eqref{sum:V65} and the
coefficients $k_b$ in \eqref{sum:kb}. At $\Delta=0.02,0.03,0.04$ use
$Mk_b>0.107,0.162,0.207$, respectively, by $M/d>0.445$. The upper sum is
therefore greater than $0.023$ at $Q_*=0.93$ and $0.015$ at $0.94$. But at
$Q_*=0.93,0.94,0.95$, respectively, $(U+M)\exp(-d)$ is below
$0.905,0.893,0.883$. To bound $(U+M)e^{-d}$ use the convexity in $d$ on each
interval and $d>0.45$ at $0.93$, $d>0.425$ at $0.94$, by
\eqref{eq:boundary-table}. Since $0.905<0.884+0.023$, $0.893<0.884+0.015$
and the third upper bound is below $0.884$, we contradict
\eqref{sum:comparison}, proving $D\le0.40$.

\subsection{\texorpdfstring{$0.18<D\le0.40$}{0.18 < D <= 0.40}}\label{sum:40}
For $0.18<D\le0.40$ set $d=D$ and take $h=Q_*-0.002$, $U=h^{-2}$. The use of
\eqref{stripinverse} is valid since $W_0>6.49$. At $d=0.40$, $Q_*=0.96$ the
radii $0.35,0.45,0.93$ give $V<0.48,0.665,4.4$, respectively. By
\eqref{cap2} with $g>12.75$, $\omega=0.94\cdot2$, $\nu=0.74,0.70$ on the two
intervals ending at $0.93$, respectively, we have
\begin{equation}\label{sum:X40}
	nX_{0.35}\le1.38,\qquad nX_{0.45}\le1.16 .
\end{equation}
In particular $\max_{1\le i\le n-1}x_i<0.039$ by \eqref{sum:X40} and \eqref{xlin}.

Take $k$ piecewise linear between the following entries and put
$M=(0.45^{-2}-U)/k$. Use the last four rows on the intervals with the
indicated upper endpoint, so each $Q_*$ is justified by
\eqref{eq:boundary-table}.
\begin{equation}\label{sum:k40}
	\begin{array}{c|rrrrrrrr}
		d&0.40&0.35&0.32&0.28&0.24&0.22&0.20&0.18\\ \midrule
		k&14.75&19.5&22&28.5&34&41&49&60\\
		Q_*&0.96&0.97&0.975&0.982&0.988&0.99&0.99\\
		s&4&5&5.75&7&8&9.7&11\\
		\nu&0.82&0.82&0.827&0.83&0.83&0.835&0.84\\
		\theta&0.85&0.867&0.884&0.90&0.90&0.92&0.93
	\end{array}
\end{equation}
Apply \eqref{tangent} at $0.45$ with $l=3.75-d$ since
$\log(28.4/0.665)>3.75$. Here $E<0$ throughout, and we may discard the
positive term $(-E)_+\exp(-l-d)$ in the test. Applying \eqref{sum:chord} to
the entries of \eqref{sum:k40} reduces each comparison to its endpoints. For
example, on $(0.35,0.40]$ we have $A=3.788$, $E=-0.508$, $H-k<22.38$ and the
correction is below $0.060$. At $0.35$ the left side exceeds $0.039$ and the
right side vanishes.

Now $kd\le10.8$ by \eqref{sum:chord}, using differentiation on the interval
with left endpoint $0.18$. Hence $M/d>0.356$. Use \eqref{lowbase} at
$0.35,0.45$ with weights $49/81,1$. Take $k_0=1.95/d$ by \eqref{cheap} with
$a=0.75$, $l=3.16$. Again $A=0.080$, $\alpha=0.73$ give $z\ge0.310$. The
lower bounds $0.961,0.957-0.095x^3,0.928-0.080x^3$ from \eqref{sum:four} and
\eqref{sum:X40} give a lower sum greater than $0.912(n-1)/n$, by
differentiating the weighted sum minus $0.912(1-x^3/36)$ as for
\eqref{sum:four50}. At $n=35$ use $\max_{1\le i\le n-1}x_i\le0.0378$ by \eqref{xlin},
giving $0.9622,0.8634,0.846$ with $v_0=0.315$. But $(U+M)\exp(-d)<0.912$ by
comparison at the endpoints of each interval. This proves $D\le0.18$.

\subsection{\texorpdfstring{$D\le0.18$}{D <= 0.18}}
Throughout this subsection $D\le0.18$ and $W>7.5$. We take $h=Q_*-0.001$.
The simple expression $\mathcal U(q)(1+0.10\mathcal U(q))$ from
\eqref{hand:small} may be used as an upper bound for $2y$ in
\eqref{stripinverse} whenever this expression is at most $W_0$. This follows
from \eqref{invV} at $W_0$.

\par\medskip
\noindent\textbf{Case I: $35\le n\le51$.}\enspace
We use the two rows of \eqref{sum:final35} in succession. Write $U=h^{-2}$.
\begin{equation}\label{sum:final35}
	\begin{array}{c|cc|cccccc}
		d&Q_*&r&g>&V(r)<&\nu&\omega&b_0&\kappa\\ \midrule
		0.18&0.994&0.232&21.13&0.276&0.82&2.20&0.604&0.88\\
		0.12&0.998&0.210&24.8&0.246&0.85&2&0.56&0.78
	\end{array}
\end{equation}
We verify that $nx_i\le\kappa$ for $q_i\le h$. First, for $q_i<r$ the proof
of \eqref{xlin} gives $x_i\le 0.072q_i$, since the maximizing $t$ is below
$0.065$. On $[r,0.65]$ use \eqref{hand:cap} and $V(0.65)<1.19$. We can use
$\omega=2.20$ in the first row since $\min(x,\hat d)\ge d_c$ in
\eqref{retain0}. The function $f(d_c)/(1-\nu)-\omega d_c$ in
\eqref{hand:cap} increases up to $d$, giving the indicated $b_0$. On
$[0.65,h]$ use \eqref{tangL} with $a=0.75$, $V(h)\le13.9$, and
\eqref{hand:cap} with $\nu=0.60$ and $\omega$ replaced by $0.75\omega$. Thus
the upper bound is
\begin{equation}\label{sum:endpoint35}
	q^{-2}\exp\left(-0.60\big(0.75\log(g/V(q))+0.410-b_0\big)\right).
\end{equation}
In \eqref{sum:endpoint35} take $b_0=0.311,0.30$, respectively. In the first
row use $f(d_c)\le d_c+0.69(d-d_c)$ and in the second use $f(d_c)\le d$. The
endpoint rule \eqref{rad:replace} now gives the two values of $\kappa$ in
\eqref{sum:final35}.

For $n=35$ only, change $r$ in the first row to $0.25$, take $V(0.25)<0.301$
and replace $21.13$ by $20.54$. This is allowed by \eqref{w35a} with $y\ge
d_c$ and $x\ge 2d_c+2(\hat d-d)$. Below $0.25$ use $x_i\le0.080 q_i$.
Applying \eqref{rad:replace} gives $\kappa=0.88$. In the second row use
\eqref{w35b} without any changes.

Therefore $nx_i\le\kappa+(U-\kappa)t_i$ at every index, using $nx_i\le U
t_i$ above $h$. Let $j$ maximize $x_i$.
Since $t_j\le1$, summing the affine bound over $i$ and
including the term with $i=j$ once more gives, by \eqref{hand:base},
\[
n\le n\left(\sum_{i=1}^{n-1}x_i+x_j\right)
\le n\kappa+(U-\kappa)\big((n-1)e^{-D}+1\big).
\]
Rearranging gives
\begin{equation}\label{sum:count}
	1-e^{-D}\le\frac{n(U-1)}{(n-1)(U-\kappa)}.
\end{equation}
Substituting \eqref{sum:final35} into \eqref{sum:count} gives $D<0.12$ and
$D<0.03$. We can now use $Q_*=0.999$ in the second row because $D<0.08$ in
\eqref{eq:boundary-table}. As every $nx_i$ is at most $0.998^{-2}<1.00402$,
each is at least $1-50\cdot0.00402=0.799$ by \eqref{hand:base}. Thus all
critical points lie in $\Omega$, with $q_i>0.998$ and $t_i>0.795$. By
\eqref{hand:simple}, $T_i<0.43$ and $|\beta_i|<0.60$.

\par\medskip
\noindent\textbf{Case II: $n\ge52$.}\enspace
Here \eqref{degree} gives $\gamma\ge43.7\exp(-d+d_c-G)/(1+u)$, hence also
$\gamma\ge43.7\exp(-2d+2d_c)$. We apply the rows of \eqref{sum:final52} in
succession. Each gives $D<d'$ from $D\le d$. Use $U=h^{-2}$ and
$M=(r^{-2}-U)/k$.
\begin{equation}\label{sum:final52}
	\begin{array}{c|cccccccc|c}
		d&Q_*&r&l&k&s&\nu&\theta&w&d'\\ \midrule
		0.18&0.994&0.18&5.17&370&50&0.885&0.973&0.949&0.145\\
		0.145&0.996&0.18&5.20&510&62&0.90&0.980&0.949&0.12\\
		0.12&0.998&0.12&5.68&1150&105&0.92&0.986&0.976&0.09\\
		0.09&0.998&0.12&5.71&1850&150&0.928&0.992&0.976&0.068\\
		0.068&0.999&0.12&5.73&2320&185&0.93&0.994&0.976&0.06
	\end{array}
\end{equation}
For \eqref{tangent} use $V(0.18)<0.206$ in the first two rows and
$V(0.12)<0.131$ in the last three. Thus $l\le\log(43.7/V(r))-d$. For
$r=0.18$ and $0.12$ respectively, $nX_r\le1.030,1.015$ by \eqref{hand:cap}
with
\begin{equation}\label{sum:x52}
	(d,\nu,b_0,\text{cutoff})=(0.18,0.81,0.588,0.986),\quad(0.12,0.85,0.56,0.993).
\end{equation}
Indeed $f(d_c)/(1-\nu)-2d_c$ increases up to $d$. For \eqref{sum:x52} use
the original $V$ in \eqref{hand:small}, which is below $7.2,8.2$ at the two
cutoffs, respectively. Lemma~\ref{hand:semicircle} with $B=2/r-1$ now gives
$n S(r)/(n-1)>w$, using $n=52$ for the lower bound. But $(U+M)\exp(-d')<w$
in every row of \eqref{sum:final52}. Thus \eqref{update} forces $D<d'$ in
each row. The fifth row gives $D<0.06$, completing the reduction for
$n\ge35$.

\section{\texorpdfstring{$29\le n\le34$}{29 <= n <= 34}}\label{manual:thirties}

For $29\le n\le34$ we apply the power estimate with $D+\epsilon\le d$, where
$\epsilon$ is given by \eqref{rad:eps}. In comparing the two sides of
\eqref{sum:comparison} we set $d=D+\epsilon$, so that the left side becomes
$\frac{n-1}{n}e^\epsilon(U+M)e^{-d}$. The factor $e^\epsilon$ accounts for
the change in the power estimate. The right side will improve because we can
use $b_{d-\epsilon}$ in \eqref{budget}.

\subsection{Verification for \texorpdfstring{$n=34$}{n=34}}\label{steps34}
Take $\epsilon=0.015$. We first reduce the bound on $D+\epsilon$ to $0.645$.
We then verify the scalar inequalities at the radii used in
\sect{sec:steps}, keeping the smaller value of $D$ in the estimates for the
individual terms.

\par\medskip
\noindent\textbf{Step 1: The first estimates.}\enspace
At $y=0.435$ the maximizing parameter of Lemma~\ref{abscap} satisfies
$t<0.243$, giving $34B(y)<2.302$. For $y>0.435$ use \eqref{weight}. Hence we
can take $H=2.302$ in \eqref{initialH} and use the gain \eqref{riccigain}.
The resulting comparison
\begin{equation}\label{sum:e522}
	33e^{-D}>0.635\cdot34+0.16-2.79(1+\log H)-0.039+0.177H
\end{equation}
gives $D+\epsilon<0.68$. The bounds in the last line of \eqref{locations}
still hold. To see the rounding in the closest comparisons, use the
following lower bounds in \eqref{sum:cut}, with $\kappa=0.975$ at the last
two radii.
\begin{equation}\label{sum:e526}
	\begin{array}{c|rrrrrr}
		r&0.80&0.90&0.91&0.93&0.94&0.95\\ \midrule
		I>&0.615&0.382&0.352&0.288&0.250&0.217\\
		\Phi_L>&0.635&0.465&0.460&0.453&0.440&0.441\\
		A>&0.655&0.410&0.378&0.310&0.269&0.233
	\end{array}
\end{equation}
Substituting \eqref{sum:e526} into \eqref{sum:cut} gives \eqref{locations}
at the indicated radii. The contradiction in \eqref{sum:seed} gives
$Q\ge0.60$. In the boundary comparison use \eqref{w35a} with $x',y'$ for
\eqref{abound}. Relative to the estimate for $n=35$, the loss $\epsilon$ in
$x'$ is offset by $\exp D\le\exp(d-\epsilon)$ in \eqref{jmean}. The loss
$\rho\epsilon$ in the exponent from $y'$ is smaller than $\log(35/34)$.
Hence all entries of \eqref{eq:boundary-table} remain valid.

Using $Q_*=0.82$ and \eqref{sum:initcap}, replace $2.302$ by $1.916$ in the
bound \eqref{sum:e522}, including the term \eqref{riccigain}. We obtain
$D+\epsilon<0.655$. Repeat with $d=0.655$, $Q_*=0.82$, $g=5.58\exp(0.05)$
and $\nu=0.62$ in \eqref{cap2}. Use the exact inverse in
\eqref{stripinverse} at $W_0=3.98$. At $0.573,0.75$ we have $V<1.41,3.30$
and thus $t>1.533,0.80$, respectively, in \eqref{cap2}. This gives
$d_i>0.522,0.10$. Below $0.573$ the maximizing parameter of
Lemma~\ref{abscap} is less than $0.1945$. Thus \eqref{initialH} and
\eqref{riccigain} apply with $H=1.810$, giving $D+\epsilon<0.645$.

\par\medskip
\noindent\textbf{Step 2: The sums at the lower radii.}\enspace
For $0.18<d\le0.645$ the scalar tests in \sect{hand:sec:sum} apply with the
shift in \eqref{rad:shift}. For \eqref{secondtangent} use $l-\sigma\epsilon$
and for \eqref{tangent} use $l-\epsilon$. The conditions $k+s\ge\sigma A$
and $k+s\ge A$, respectively, follow from \eqref{sum:test65},
\eqref{sum:pars}, \eqref{sum:k50} and \eqref{sum:k40}. Thus $k,M,z$ need no
adjustment. In \eqref{lowbase} keep $d$ as the upper bound when estimating
$\psi$ at the smallest moduli. Take $v_0=1.045z$ if the first radius is
$0.45$, using $0.0831$ as at $n=35$, and $v_0=1.038z$ if it is $0.35$, since
$(36/34)^{2/3}>1.038$. In both cases $v_0\le v_1$ as required by
\eqref{lowbase}.

To estimate $S(r)$ for $X_r\le0.053$, apply Lemma~\ref{ricci} with $L=1.33$.
In \eqref{sum:e542} take $\theta=1/3,C=1.90$ in the first three columns and
$\theta=0.45,C=1.86$ in the last.
\begin{equation}\label{sum:e542}
	\begin{array}{c|rrrr}
		r&0.35&0.45&0.55&0.65\\ \midrule
		\kappa_1<&0.793&0.763&0.736&0.714\\
		C_2<&0.40&0.50&0.65&0.81\\
		C_1D_1J/e_h(0)<&3&3&3&3.4\\ \midrule
		S(r)>&0.957-2.11X_r&0.928-2.03X_r&0.881-1.96X_r&0.807-1.90X_r
	\end{array}
\end{equation}
At $r=0.65$ in \eqref{sum:e542} $I'-R>0.8655$, $\Phi_L>0.828$ and $\xi
e_{H'}(Lh)g/(g+\beta)<0.67$, with $g,\beta$ defined in \eqref{rad:decay}.

In \eqref{sum:e555} $H_0$ bounds $34\max_{1\le i\le n-1}x_i$, and $H_r$ bounds $34X_r$. Use
the bounds for $nx_i$ in \eqref{X36}, \eqref{sum:xcap}, \eqref{sum:X50} and
\eqref{sum:X40} before dividing by $n$. For $d\le0.40$ we can take
$H_0=1.20$. Indeed, up to $q=0.42$ use \eqref{xlin}. At $0.42$ we have
$V<0.604$ for $Q_*=0.96$ and $W_0=6.49$. Use \eqref{cap2} with $\nu=0.72$,
$\omega=0.94\cdot2$, $g>12.75$ on $[0.42,0.93]$, then \eqref{weight}.

\begin{equation}\label{sum:e555}
	\begin{array}{c|ccccc|cc|cc}
		d_+ & H_0&H_{0.35}&H_{0.45}&H_{0.55}&H_{0.65}&z&w&
		\text{lower sum}>&0.9853w<\\ \midrule
		0.645&1.78&&1.78&1.74&1.49&0.415&0.858&0.8460&0.8454\\
		0.62,0.60&1.728&&1.728&1.65&1.42&0.385&0.850&0.8378&0.8376\\
		0.58&1.62&&1.62&1.46&1.36&0.36&0.852&0.8400&0.8395\\
		0.55&1.62&&1.62&1.46&1.36&0.35&0.851&0.8387&0.8385\\
		0.53&1.62&&1.62&1.46&1.36&0.331&0.848&0.8362&0.8356\\
		0.50&1.45&1.45&1.45&1.27&&0.34&0.884&0.8720&0.8711\\
		0.40&1.20&1.20&1.16&&&0.31&0.912&0.8993&0.8986
	\end{array}
\end{equation}
Each column $H_r$ of \eqref{sum:e555} bounds $34X_r$ on the interval ending
at $d_+$. For example, in the second row of \eqref{sum:e555}, with
$v_0=1.045\cdot0.385$, the lower sum exceeds
\[
v_0\cdot0.9491+(81/169-v_0)\cdot0.8248
+(40/169)\cdot0.7858+(48/169)\cdot0.7276>0.8378 .
\]

\par\medskip
\noindent\textbf{Step 3: The upper radii and the final reduction.}\enspace
The remaining scalar check concerns $k_b$ for $\Delta=0.02$ when
$k_b<0.99a$, $a=0.45$. In \eqref{sum:kbtest} we decrease the bound on $d$ by
$\epsilon$ and decrease $l_*+0.75t$ by $0.99\epsilon$. The loss on the left
is at most $(0.99a-0.30)\epsilon$. The decrease of the right side is at
least
\begin{equation}\label{sum:e576}
	\frac{(0.99a+0.30)(0.99a(1+0.385)-0.615\cdot0.99a)}
	{1.72\cdot0.99a+0.99a}\epsilon>0.20\epsilon .
\end{equation}
Since $0.99a-0.30<0.20$, \eqref{sum:e576} offsets the loss on the left of
\eqref{sum:kbtest}. We may therefore retain the weights in \eqref{highsum}.
Since $(33/34)\exp(\epsilon)<0.9853$, the lower sum exceeds
$(33/34)\exp(\epsilon)w$ in each row of \eqref{sum:e555}. If $B$ denotes the
nonnegative contribution of the upper radii, the sum comparison now reads
\begin{equation}\label{sum:e581}
	\frac{33}{34}e^\epsilon (U+M)e^{-d}
	\ge \text{lower sum}+B
	>\frac{33}{34}e^\epsilon(w+B).
\end{equation}
Dividing \eqref{sum:e581} by $(33/34)e^\epsilon$ gives $(U+M)e^{-d}>w+B$.
For $d>0.62$ this contradicts \eqref{sum:upper65}. For $0.50<d\le0.62$ it
contradicts \eqref{sum:upper} and \eqref{sum:d50}. For $0.18<d\le0.50$ the
contradictions are the endpoint comparisons in \sect{sum:50} and
\sect{sum:40}. We conclude that $D+\epsilon\le0.18$.

We can now apply \eqref{sum:final35}. In the first we may take
$\kappa=0.84$, since in \eqref{hand:cap} we can use $D\le0.165$ to take
$b_0=0.554$ up to $0.65$, with $r=0.25$. Above $0.65$ use $b_0=0.311$ in
\eqref{sum:endpoint35}. Substitution in \eqref{sum:count} gives $D<0.09$, so
the second row applies and gives $D<0.03$. Thus $D+\epsilon<0.08$ and we may
use $Q_*=0.999$ by \eqref{eq:boundary-table}. Counting the maximum twice in
\eqref{hand:base} gives $nx_i\ge1-33(0.998^{-2}-1)>0.78$ at every index. All
critical points are in $\Omega$ and $|\beta_i|<0.60$.

\subsection{Verification for \texorpdfstring{$n=33$}{n=33}}\label{steps33}
Take $n=33$ and $\epsilon=0.0304$. As in \sect{steps34}, $d$ bounds
$D+\epsilon$, and in the sum comparisons we use $d=D+\epsilon$. We first
improve the integral estimate and then use the decrease in the budget from
$b_d$ to $b_{d-\epsilon}$.

\par\medskip
\noindent\textbf{Step 1: The end of the integral.}\enspace
For $1.76\le H\le2.31$ with $33\max_{1\le i\le n-1}x_i\le H$, we have
\begin{equation}\label{u33}
	32e^{-D}>0.6357\cdot33+0.16-2.79(1+\log H)-0.039+0.17 .
\end{equation}
We can add $0.177H$ when $H\le2.12$. To prove \eqref{u33} retain $0.6357$
from \eqref{rad:sum}. At $y=r^2\ge0.88$ we have $x=\xi>0.90$. On this
interval use $S\ge J_1/2$ by \eqref{cut:whole} and \eqref{rad:profile},
saving $2.925\log(1/0.88)$ in the integrated cost in \eqref{initialH}.
Indeed all three increases in the coefficient have occurred by $0.88$ in the
majorant for the cost. The gain between jumps still exceeds $0.16$ after
multiplication by $33$. There are at most $34$ pieces and $-\dd J_1/\dd
y>1.28$ in this last interval, so apply Cauchy's inequality as in
\eqref{rad:jumps} with denominator $2\cdot34$. Since $\Phi_{1.5}(0.90)<0.69$
and $J_1\le 2.94(1-x)\le 2.45(1-y)$, the net gain is at least
\begin{equation}\label{sum:e599}
	2.925\log(1/0.88)-33\cdot0.345\cdot2.45\cdot0.12^2/2>0.17 .
\end{equation}
For the additional term $0.177H$ in \eqref{u33} use \eqref{riccigain} since
$2.12/33<0.068$.

\par\medskip
\noindent\textbf{Step 2: An interior value in the boundary Schwarz lemma.}\enspace
First take $H=2.31$ by applying \eqref{cut:capB} for $q_i^2\le0.435$ and
\eqref{weight} for $q_i^2>0.435$. Suppose $33x_i>2.12$. Then \eqref{weight}
and \eqref{smallcap} give $0.633<Q=q_i<0.687$. Thus $d_i<0.165$ and, by
\eqref{u33}, the arithmetic mean of $t_j$ over $j\ne i$ exceeds
$\exp(-0.72)$.

Take the disk coordinate of Lemma~\ref{abscap} centered at $\zeta_i$, so
$Y(z)=z^2G(z)$ with $G$ a nonconstant finite Blaschke product. Write
$\beta_j$ for the other critical points in this coordinate system. Set
$|\beta_j|=1$ for $\zeta_j$ outside $\Omega$. By \eqref{dist},
\begin{equation}\label{sum:pair}
	-\log(1-|\beta_j|^2)\le(\sqrt{d_i}+\sqrt{d_j})^2
	\le(1+s)d_i+(1+1/s)d_j
\end{equation}
for the interior points and every $s>0$. Hence the arithmetic mean of
$1-|\beta_j|^2$ is at least $\exp(-0.165(1+s)-0.72(1+1/s))$ by Jensen's
inequality for $t^{1+1/s}$. Take $s=\sqrt{0.72/0.165}$ in the mean bound
obtained from \eqref{sum:pair} and use the arithmetic--geometric mean
inequality. Applying Jensen's formula to $Y'/z$ as in the proof of
Lemma~\ref{productder} gives
\begin{equation}\label{sum:e613}
	|G(0)|\le \tfrac{33}2\prod_{\substack{1\le j\le 32\\j\ne i}}|\beta_j|
	\le\tfrac{33}2\left[1-\exp(-(\sqrt{0.165}+\sqrt{0.72})^2)\right]^{31/2}<0.465 .
\end{equation}
Put $a=\sigma/Q^2$ in Lemma~\ref{thedisk} and $X=(1+r)/(1-r)$. The function
\[
\Rea\frac{1+G(z)}{1-G(z)}
-\frac{x_i}{a-2x_i}\Rea\frac{1+z}{1-z}
\]
is nonnegative and harmonic by Lemma~\ref{lem:julia}. Harnack's inequality
(see~\cite[p.~47, Theorem~3.4]{ABR01}) and \eqref{sum:e613} give
\begin{equation}\label{sum:e624}
	X\Rea\frac{1+G(r)}{1-G(r)}
	\ge\frac{x_i}{a-2x_i}(X^2-1)+0.36 .
\end{equation}

\par\medskip
\noindent\textbf{Step 3: The radial obstruction.}\enspace
Choose $r$ on the marked radius with $|p(\varphi(r))|\ge1$, as in
Lemma~\ref{abscap}. Set $u=r^2$, $\eta=1-Q$, $A=(2-Q)/Q$ and
\begin{equation}\label{sum:e631}
	V=\frac{(1-u^2)\eta}{uQ^2},\qquad
	W=\frac{(1-u)^2\eta}{uQ^2},\qquad
	T(a)=\frac{2-u-(1+Q)V/a}{a+1-u+(1+Q)W/a}.
\end{equation}
Lemma~\ref{thedisk}, with its parameter $b=u$ and
$1/s=\Rea((1+G(r))/(1-G(r)))$, gives
\begin{equation}\label{sum:e637}
	0<\Rea\frac{1+G(r)}{1-G(r)}\le T(a).
\end{equation}
By \eqref{sum:e631} and \eqref{sum:e637} we have $a\le A$ and
$T(A)=(u-\eta)/(u+\eta)$, so $u>\eta>0.313$. Put $x_0=0.06422<x_i$.
Combining \eqref{sum:e624} and \eqref{sum:e637} gives
\begin{equation}\label{sum:e641}
	x_0(X^2-1)<(a-2x_0)(XT(a)-0.36)\le(A-2x_0)(XT(A)-0.36).
\end{equation}
For the second inequality in \eqref{sum:e641}, note that
$(a-2x_0)/(a+1-u+(1+Q)W/a)$ increases in $a$. Hence the increase in
$X(a-2x_0)T(a)$ upon replacing $a$ by $A$ is at least
\begin{equation}\label{sum:radial}
	(A-a)\frac{(1-2x_0/A)XV/A}{(A+1-u)/(1+Q)+W/A}
	\ge(A-a)\frac{(1-2x_0/A)XV/A}{A+1-u+W/A}.
\end{equation}
The last fraction in \eqref{sum:radial} exceeds $0.36$ since $A<2.17$,
$W/A<0.53$ and
\begin{equation}\label{sum:e650}
	XV/A=\frac{(1+\sqrt u)^2(1+u)}u\frac{\eta}{1-\eta^2}>2.77.
\end{equation}
We may now decrease $\eta$ to $0.313$. Indeed $u=r^2<1-2x_0$ by
$x_0<(1-r)/(2-3(1-r))$ from Lemma~\ref{abscap}. The logarithmic derivative
in $\eta$ of $(A-2x_0)(u-\eta)/(u+\eta)$ is
\[
\frac{2}{(1-\eta^2)(1-2x_0/A)}-\frac{2u}{u^2-\eta^2}<0,
\]
and $A$ increases in $\eta$. At $\eta=0.313$ we have $x_0/(A-2x_0)>0.036$.
Thus
\begin{equation}\label{sum:e658}
	0.036(X^2-1)+0.36<
	X\frac{0.687(X^2+1)-2.626X}{1.313(X^2+1)-1.374X},\qquad X>3 .
\end{equation}
After clearing the denominator in \eqref{sum:e658} the difference, left
minus right, is
\begin{equation}\label{sum:e663}
	X^2(0.047268X^2-0.736464X+3.09868)-1.132176X+0.425412.
\end{equation}
The polynomial in \eqref{sum:e663} is positive since the quadratic in
parentheses exceeds $0.59$ through $X=5$ and $0.22$ everywhere. This proves
$33\max_{1\le i\le n-1}x_i\le 2.12$. Thus \eqref{u33} with $0.177H$ yields $D+0.0304<0.68$.

\par\medskip
\noindent\textbf{Step 4: The first bounds for the central value.}\enspace
We verify the row for $S(r)$ in \eqref{locations} with $n=33$. At
$0.80,0.90,0.92$ take $A>0.660,0.414,0.344$, respectively, with the bounds
on $I$ and $\Phi_L$ from \eqref{locations} and \eqref{sum:e526}. At
$0.93,0.94,0.95$ use \eqref{sum:e526}, increasing the integral bound $I$ by
$0.0026$ in the first occurrence in $(I+\Phi_L A)/2$. Indeed the difference
$e_\alpha-e_H$ decreases on the positive half-line by the proof of
Proposition~\ref{circle}. If $J$ denotes its drop between $0$ and $0.60$, we
may add $J\xi(1-\Phi_{0.60/h})$ to $I$ in the integral of $Qe_H/(2\pi)$. We
use only the mass formula \eqref{cut:Qmass} for $\Phi_L$, valid for all
$L>0$. At $r=0.93,0.94,0.95$, respectively, the data for the correction are
\begin{equation}\label{sum:e670}
	J>0.070,0.074,0.081,\qquad
	\xi(1-\Phi_{0.60/h})>0.043,0.038,0.0324 .
\end{equation}
Using \eqref{sum:e670} in \eqref{sum:cut} we recover \eqref{locations}, so
\eqref{sum:seed} gives $Q\ge0.60$. The shift \eqref{rad:shift} preserves
\eqref{abound} since $\rho\epsilon<\log(35/33)$. In particular $Q\ge0.82$.

We refine the bound on $H$ twice. Use \eqref{cap2} with $b=0.465$,
$c=0.528$, $\omega=0.86\cdot2.40$, $t=0.86\log(g/V)+0.310$ and use
$d-\epsilon$ in place of $d$ on the right of \eqref{cap2}. The following
endpoint estimates use $\nu=0.60$ and the inverse \eqref{stripinverse} with
$W_0=3.98$. The final interval $[0.80,0.81]$ uses $\nu=0.50$ at both ends.
\begin{equation}\label{sum:e677}
	\begin{array}{c|cc|cccc}
		d& 0.68&0.68 &0.658&0.658&0.658&0.658\\
		Q_*&0.82&0.82&0.835&0.835&0.835&0.835\\
		g&5.58&5.58&5.83&5.83&5.83&5.83\\ \midrule
		q&0.58&0.75&0.572&0.62&0.65&0.80\\
		V<&1.46&3.30&1.334&1.60&1.80&4.64\\
		t>&1.462&0.76&1.577&1.421&1.32&0.505\\
		d_i>&0.492&0.15&0.555&0.484&0.438&0.046
	\end{array}
\end{equation}
For the right endpoint $0.81$ in \eqref{sum:e677} take $V<5.68$, $t>0.33$,
$d_i>0.03$. Below the two left endpoints use $B$ of Lemma~\ref{abscap} with
maximizing parameters less than $0.198,0.194$, respectively. Above the right
endpoints use \eqref{weight}.

At $d=0.68$ \eqref{sum:e677} permits $H=1.82$, giving $D+\epsilon<0.658$ by
\eqref{u33} with the term $0.177H$. To justify the columns for $d=0.658$ in
\eqref{sum:e677} note that $5.58\exp(0.044)>5.83$, and use
\begin{equation}\label{sum:e691}
	a\ge (5.83/33)(35/36)\exp(-0.019-0.32\epsilon)>0.1665.
\end{equation}
Thus \eqref{sum:e691} and \eqref{line} with $K=0.38$, $z_0=2.76$,
$a_*=0.1665$ gives $Q\ge0.835$. We obtain
\begin{equation}\label{sum:e695}
	H=1.76,\qquad 33X_{0.62}\le1.61,\qquad 33X_{0.65}\le1.54.
\end{equation}
Using \eqref{sum:e695} in place of $H$ to integrate $nX_r$ on the
corresponding subintervals in \eqref{u33}, we can therefore add, besides
$0.177H$, at least
\begin{equation}\label{sum:e699}
	2.79\big(0.15(0.65^2-0.62^2)+0.22(0.568-0.65^2)
	+\log(0.64/0.569)-1.54(0.64-0.569)\big).
\end{equation}
To evaluate \eqref{sum:e699} we used $1/1.76\in(0.568,0.569)$ and retained
the old cost coefficient above $y(0.50)$. It follows that
$D+\epsilon<0.645$.

\par\medskip
\noindent\textbf{Step 5: The smaller budget.}\enspace
For $0.18<d\le0.645$ keep the choices of $U$ and $k$ in
\sect{sum:645}--\ref{sum:40}. Write $d'=d-\epsilon$ and use the budget
$b_{d'}$. In the sums replace $M$ by
\begin{equation}\label{sum:e707}
	M'=0.96 M\quad(d>0.40),\qquad M'=M d'/d\quad(d\le0.40).
\end{equation}
We verify that $B_i\ge(kM/M')b_{d'}$ at the largest lower radius in each
interval. This is precisely the improvement needed to compensate for the
change from $M$ to $M'$ in \eqref{sum:e707}. For $0.62<d\le0.645$ we also
check the rows $r_\ell=0.45,0.55$ in \eqref{sum:test65}.

For $d\le0.40$, the test \eqref{tangent} after discarding its positive
exponential term allows $k$ to be replaced by $kM/M'$. We decrease $l$ by
$\epsilon$ and $(kM/M')d'=kd$ by \eqref{sum:e707}. The remaining change on
the left is $(s-A)\epsilon\ge0$. On the right the denominator increases and
the numerator decreases.

For $d>0.40$, we decrease $l$ by $\sigma\epsilon$ in \eqref{secondtangent}.
With $k$ still unchanged, the gain from the decrease on the right is at
least $\epsilon J$ where
\begin{equation}\label{sum:e715}
	J=\frac{H(Hd'+\sigma A-k)_+}{H+0.72\sigma A}.
\end{equation}
The right side only decreases further if $k$ is then increased. By
\eqref{sum:e707} the new coefficient is $25k/24$. Subtracting the old left
side from the new one and adding the gain $\epsilon J$ from
\eqref{sum:e715}, we obtain the sufficient condition
\begin{equation}\label{raise33}
	s-\sigma A+J+k\left(1-\frac{d'}{24\epsilon}\right)\ge0 .
\end{equation}
For $d\le0.55$ we may omit $J$. For $0.55<d\le0.645$ we have $J>0.69$. Use
the three rows of \eqref{sum:test65} and the rows with $d_+=0.62,0.60,0.58$
of \eqref{sum:pars}. Substitution gives $H>3.39$, $\sigma A<1.63$ and
\begin{equation}\label{sum:e723}
	(H-k)(d_--\epsilon)+\sigma A-(1-d_-+\epsilon)\max k>0.95 ,
\end{equation}
where in \eqref{sum:e723} we take $k$ at the lower endpoint $d_-$ and use
the smallest allowed $U$ in each row. This proves \eqref{raise33} by
substitution, with the least $k$ on each interval and the upper endpoint for
$d'$.

\par\medskip
\noindent\textbf{Step 6: Inserting intermediate radii.}\enspace
Let $r$ be the last lower radius in each comparison. For $r_\ell<r$, we may
take
\begin{equation}\label{insert33}
	v_\ell=(r_\ell/r)^2+
	\lambda r_\ell^2\log\frac{-\log(1-r)}{-\log(1-r_\ell)},
	\qquad
	\begin{array}{c|ccc}
		r&0.65&0.55&0.45\\ \midrule
		\lambda&0.68&0.84&1.34
	\end{array}
\end{equation}
or any smaller positive weights, still in increasing order and at most one.
Start with \eqref{raise33} for $d>0.40$ and \eqref{tangent} for $d\le0.40$.
On moving to $r_\ell$ the left side in \eqref{secondtangent} gains
$0.94A\log(V(r)/V(r_\ell))$. As $b_{d'}\le d'$, the coefficient of $b_{d'}$
at $r_\ell$ may therefore be increased by $0.94A\log(V(r)/V(r_\ell))/d'$. In
\eqref{tangent} the factor $0.94$ becomes one. For the three ranges in order
we have $0.94A M'/d'\ge0.68,0.84$ and $A M'/d'\ge1.34$, respectively. For
the first range use the upper bound for $d/M$ on each interval, attained at
its lower endpoint. For the other two use $M/d>0.445,0.356$ respectively.

It remains to justify the logarithmic factor in \eqref{insert33}. We claim
that $V(q)/(-\log(1-q))$ increases with $q$. In \eqref{stripinverse},
$y/f(y)$ increases by concavity. In the expansion of $f(y)$ as a function of
$q$ the ratios of the coefficients to the corresponding coefficients of
$-\log(1-q)$ are $(1-(-a)^j)/Q_*^j$ with $a=1-Q_*$. The coefficient ratios
increase with $j$ since $a+(-a)^j\ge0$, proving the claim by cross
multiplication after differentiation. This proves \eqref{insert33} by
\eqref{wtest} and Lemma~\ref{interp}.

\par\medskip
\noindent\textbf{Step 7: The weight below the first radius.}\enspace
Use \eqref{lowbase} with $\alpha=0.73$ and with $d',M'$ in place of $d,M$.
For the three choices of $r$ in \eqref{insert33} we may use the following
numbers, with $l$ already reduced for the shift.
\begin{equation}\label{sum:e745}
	\begin{array}{c|cc|cccc}
		r&r_1&A\text{ in \eqref{lowbase}}&l&a&c&d' k_0\\ \midrule
		0.65&0.45&0.0831&2.813&0.86&0.586&1.78\\
		0.55&0.35&0.080&3.049&0.95&0.801&2.09\\
		0.45&0.35&0.080&3.129&0.95&0.801&2.17
	\end{array}
\end{equation}
Indeed $P_1(t)\ge at-c$ since $c\ge a+(1-a)\log(1-a)$. In the first row of
\eqref{sum:e745} use \eqref{secondt} at $0.45$ and the proof of
\eqref{cheap} with $\sigma=1.241$. The check is
\begin{equation}\label{sum:e754}
	al-c-d'k_0\ge
	\frac{(\sigma a(1+d')-(1-d')k_0)_+^2}{2(1.72\sigma a+k_0)},
\end{equation}
where $d'=0.6146$ suffices. Here $0.94a+k_0>0$ permits dropping the term in
$d_c$. In the last two rows the bounds for $l$ at $0.35$ follow from
\eqref{sum:X50} and \eqref{sum:X40} with the slopes in \eqref{tangL}, and
the right side of \eqref{cheap} vanishes. We can use $U>1.112,1.117,1.024$
respectively. For example, in the first row at $d_+=0.645$ we have $M'/d'\ge
M/d>0.738$, so the cube of the allowed $v_0$ is at least
\[
27(1.112+0.738(1.78+\log(0.27)))
\left(\frac{0.73\cdot0.738\cdot0.540}{66\cdot0.0831}\right)^2>0.479^3 .
\]

\par\medskip
\noindent\textbf{Step 8: The lower sums.}\enspace
To the four radii in \eqref{sum:e542} we add $0.40,0.50,0.60$. Take
$L=1.33$, $\theta=1/3$, $C=1.90$, $X_r\le0.053$. The third row below the
heading in \eqref{sum:e766} gives the factor $f(x)$ in \eqref{rad:tail}.
\begin{equation}\label{sum:e766}
	\begin{array}{c|rrr}
		r&0.40&0.50&0.60\\ \midrule
		I'-R>&0.966&0.941&0.898\\
		\Phi_L>&0.909&0.882&0.846\\
		\xi e_{H'}(Lh)g/(g+\beta)<&0.50&0.58&0.66\\
		C_2<&0.50&0.60&0.74\\
		C_1D_1J/e_h(0)<&3&3&3.4\\
		2L\kappa_1<&2.08&2&1.93\\ \midrule
		S(r)>&0.942-2.08X_r&0.906-2X_r&0.846-1.93X_r
	\end{array}
\end{equation}
Take the following weights at intervals of $0.05$, starting at $r_1$ and
ending at $r$.
\begin{equation}\label{sum:e779}
	\begin{array}{c|c|c|l}
		d_+&r_1&r& v_1,\ldots,v_j\\ \midrule
		0.645&0.45&0.65&0.60,\ 0.66,\ 0.77,\ 0.88,\ 1\\
		0.62,0.60,0.58,0.55,0.53&0.45&0.65&0.55,\ 0.66,\ 0.77,\ 0.88,\ 1\\
		0.50&0.35&0.55&0.46,\ 0.58,\ 0.71,\ 0.85,\ 1\\
		0.40&0.35&0.45&0.65,\ 0.82,\ 1
	\end{array}
\end{equation}
The entries of \eqref{sum:e779} follow from \eqref{insert33} except the
first $0.60$, for which we used \eqref{sum:test65} and \eqref{raise33} at
$0.45$.

In \eqref{sum:e791} $H_0$ bounds $33\max_{1\le i\le n-1}x_i$, and $H_{0.55},H_{0.65}$
improve it for $33X_r$ for $r\ge0.55$ and $r\ge0.65$, respectively. For
$v_0$ use the minimum of $M/d$ on each interval and the upper endpoint in
the exponential.
\begin{equation}\label{sum:e791}
	\begin{array}{c|ccc|c|cc}
		d_+& H_0&H_{0.55}&H_{0.65}&v_0&\text{lower sum}>&w\\ \midrule
		0.645&1.71&1.71&1.49&0.479&0.8555&0.858\\
		0.62&1.728&1.65&1.42&0.460&0.853&0.850\\
		0.60&1.728&1.65&1.42&0.440&0.8505&0.850\\
		0.58&1.62&1.46&1.36&0.414&0.853&0.852\\
		0.55&1.62&1.46&1.36&0.396&0.8512&0.851\\
		0.53&1.62&1.46&1.36&0.373&0.8483&0.848\\
		0.50&1.39&1.27&&0.386&0.8815&0.884\\
		0.40&1.11&&&0.344&0.906&0.912
	\end{array}
\end{equation}

To verify the bounds for $33x_i$ in \eqref{sum:e791}, retain the entries of
\eqref{sum:e555} in the middle five rows. In the first row apply the
estimate at $0.55$ in the proof of \eqref{X36} with $0.6146$ in place of
$0.645$ in \eqref{cap2}. This gives $d_i>0.66$ at that endpoint. Below
$0.55$ use $B$ of Lemma~\ref{abscap} with maximizing parameter below
$0.184$. In the penultimate row use \eqref{sum:X50} at $0.45$, with $0.4696$
in \eqref{cap2}, giving $d_i>1.275$ at $0.45$. Below $0.45$ use
\eqref{xlin}. At larger moduli in both rows apply \eqref{rad:replace} with
the right endpoints $0.79$ and $0.89$, respectively.

In the last row use $x_i\le0.081q_i$ up to $0.41$ by the proof of
\eqref{xlin}, with maximizing parameter below $0.125$. At $0.41,0.65,0.95$
we have $V<0.59,1.22,6.55$ respectively with $Q_*=0.96$ and $W_0=6.49$. Use
\eqref{cap2} with $0.3696$, $g=12.75$, $\omega=0.94\cdot2$,
$t=0.94\log(g/V)+0.185$ and $\nu=0.72,0.55$ on the two successive intervals.
The left endpoint gives $d_i>1.69$ and the other two give $d_i>0.98,0.28$
respectively. Above $0.95$ use \eqref{weight}.

\par\medskip
\noindent\textbf{Step 9: The upper sums.}\enspace
Take $k_b$ from \eqref{sum:kb}. For the check at $\Delta=0.02$ in
\eqref{sum:e576}, replace $0.385,0.615$ by $0.369,0.631$. The coefficient
still exceeds $0.20$. Write $B$ for the lower bound on the upper sum used
before the change of $M$, expressed by the increments in \eqref{highsum}
using the row for $S(r)$ in \eqref{locations}. Replacing $M$ by $M'$ reduces
$B$ by at most
\begin{equation}\label{sum:e811}
	(M-M')\sum_{b\in\mathcal B} e_b k_b ,
\end{equation}
where $\mathcal B$ consists of the upper radii used in the given row
and $e_b$ is $b^2$ times the difference of consecutive bounds for $S(b)$
in \eqref{locations}, with zero after $0.98$. For $0.40<d\le0.50$
\eqref{sum:e811} applies also to the rounded bounds for $Mk_b$, using just
the radii with $\Delta\le0.04$. Since $(32/33)\exp(\epsilon)<1$, the
necessary condition becomes
\begin{equation}\label{sum:e815}
	(U+M)e^{-d}\ge\text{lower sum}+B+
	(M-M')\left(e^{-d}-\sum_{b\in\mathcal B} e_b k_b\right).
\end{equation}
We check the sign and size of the correction $(M-M')(e^{-d}-\sum_{b\in\mathcal B} e_b k_b)$
in \eqref{sum:e815} using \eqref{sum:e791}. For $0.50<d\le0.645$ we have
$\sum_{b\in\mathcal B} e_b\le0.270$ and $k_b<1.70$. In the first row $k_b<1.27$ and $M>0.46$,
so this term exceeds $0.04\cdot0.46(0.524-0.270\cdot1.27)>0.0033$. In the
penultimate row $\sum_{b\in\mathcal B} e_b\le0.135$ and $k_b<1.27$, so it exceeds
$0.04\cdot0.178(0.606-0.135\cdot1.27)>0.003$. In the last row there is no
upper sum and the gain exceeds $0.0304\cdot0.356\cdot0.67>0.0072$. Thus the
right side exceeds $w+B$ throughout, contradicting \eqref{sum:upper65},
\eqref{sum:d50} and the endpoint comparisons in \sect{sum:50} and
\sect{sum:40}.

We have proved $D+\epsilon\le0.18$. Apply \eqref{sum:final35} and
\eqref{sum:count} as for $n=34$, with $\kappa=0.84$ in the first step. It
gives $D<0.089$, then $D<0.03$ and $D+\epsilon<0.08$. Hence all the critical
points lie in $\Omega$ and $|\beta_i|<0.60$.

\subsection{Verification for \texorpdfstring{$n=32$}{n=32}}\label{steps32}
Set $n=32$ and $\epsilon=0.0463$. Our first goal is $D+\epsilon<0.645$. The
main change in the integral is to use the angle at the pole in
\eqref{anglebound}.

\par\medskip
\noindent\textbf{Step 1: An integral estimate using the angle.}\enspace
Suppose $1.70\le H\le2.31$ and $32\max_{1\le i\le n-1}x_i\le H$. Then
\begin{equation}\label{u32}
	31e^{-D}>0.6457\cdot32+0.16-2.79(1+\log H)-0.039+0.17 .
\end{equation}
We may add $0.188H$ if $H\le2.12$.

To prove \eqref{u32}, use \eqref{anglebound} from $x_0=\xi(0.4)$ through
$x=\xi=0.54$. Write $f(t)=t^{-2}\log(t/\sin t)$. Then
\begin{equation}\label{sum:e834}
	R_0/x^2=\pi^2 f(\pi x)(f(\pi x)-k^{-2}f(\pi x/k))
\end{equation}
increases by the power series of $f$ with positive coefficients from Euler's
product, since $k=2+x$. At $0.295,0.40,0.50,0.54$ the right side of
\eqref{sum:e834} is below $0.241,0.260,0.284,0.297$, respectively. Thus
instead of the gain $0.15x^2$ over $J_1$ in \eqref{rad:gain} we can use
\begin{equation}\label{sum:e838}
	\begin{array}{c|cccc}
		&x_0&[x_0,0.40]&[0.40,0.50]&[0.50,0.54]\\ \midrule
		(1-R_0-J_1)/x^2>&0.315&0.295&0.315&0.348
	\end{array}
\end{equation}
by checking $(1-J_1)/x^2$ at the left endpoints. For the tails in
\eqref{anglebound} apply \eqref{rad:decay} and \eqref{rad:tail} with
$H'=\alpha,\lambda'=1$. The upper bounds $0.43,0.57,0.68,0.73$ on $f(x)$ in
the four rows of Table~\ref{rad:tails} still apply. In fact for the part up
to $0.54$ the expression to be bounded is
\begin{equation}\label{sum:e845}
	\frac{x\tan\alpha\sin\alpha}
	{\cosh(Lh)+\cos\alpha+\sinh(Lh)/g}.
\end{equation}
In \eqref{sum:e845} use the fact that $x\tan\alpha$ and $g$ increase, and
that $\sin\alpha$ and $h$ decrease. Split the two middle ranges at
$0.35,0.45$, respectively. On $0.54<x\le0.60$ use the bound $f(x)<0.73$ in
Table~\ref{rad:tails}.

Integrating the difference between \eqref{sum:e838} and \eqref{rad:gain}, we
find that the integral increases by at least
\[
0.165\cdot0.16\cdot0.293^2+
\left(0.145\cdot0.93\int_{0.295}^{0.4}
+0.165\cdot1.09\int_{0.4}^{0.5}+0.198\cdot1.17\int_{0.5}^{0.54}\right)x^2\dd x>0.010 .
\]
Above $y=0.88$ use $S\ge J_1/2$ as in the calculation of \eqref{sum:e599}.
For the gain between jumps split also at $x=0.4,\allowbreak 0.5,\allowbreak
0.54,\allowbreak 0.6,\allowbreak 0.7,\allowbreak 0.8$ and at $y=0.88$. Using
\eqref{rad:decrease} gives the following lower bounds on the lengths in $y$
and rates of decrease on the eight intervals.
\begin{equation}\label{sum:e858}
	\begin{array}{c|rrrrrrrr}
		\text{length}&0.107&0.114&0.047&0.072&0.123&0.125&0.126&0.120\\
		\text{rate}&0.18&0.26&0.35&0.60&0.64&0.85&1.06&0.90
	\end{array}
\end{equation}
At most $38$ pieces result after splitting at the jumps, so Cauchy's
inequality applied to \eqref{sum:e858} as in \eqref{rad:jumps} gives more
than $0.16$ upon multiplication by $32$. Finally for $H\le2.12$ we have
$X_{0.4}\le0.068$ and \eqref{cut:angcost} and Table~\ref{cut:angles} give
$\kappa_1<0.775$ through $x=0.50$, with $\kappa_1<0.741$ from $0.40$ to
$0.50$ since $D_1>1.348$ there. Thus we gain at least
$(0.177+3\cdot0.034\cdot0.114)H>0.188H$ in \eqref{u32}.

We can start with $H=2.31$ by splitting at $0.435$. If $32x_i>2.12$, then
$0.645<q_i<0.687$ by \eqref{weight} and \eqref{smallcap}. Thus $d_i<0.13$,
and \eqref{u32} gives an arithmetic mean greater than $\exp(-0.72)$ for
$t_j$ over $j\ne i$. G(0)|G(0)|In \eqref{sum:e613} we now have
\[
|G(0)|\le 16\left[1-\exp(-(\sqrt{0.13}+\sqrt{0.72})^2)\right]^{15}<0.465 .
\]
As $x_i>0.06422$, \eqref{sum:e624}--\eqref{sum:e663} exclude the existence
of the radius in Lemma~\ref{abscap}. Therefore $H=2.12$ is allowed and
\eqref{u32} with $0.188H$ gives $D+\epsilon<0.68$.

\par\medskip
\noindent\textbf{Step 2: The upper radii.}\enspace
We use the last row of \eqref{locations} from $0.88$ onwards. We justify the
extra precision needed at $0.90$ through $0.95$. The bound on the integral
of $Qe_H/(2\pi)$ may be increased from $I$ by
\begin{equation}\label{sum:e874}
	\frac1{2\pi}\int_\R Q(t)\big(e_\alpha(0)-e_\alpha(t)-e_H(0)+e_H(t)\big)\dd t .
\end{equation}
Write $w=t^2$. The expression in parentheses in \eqref{sum:e874} is at least
\begin{equation}\label{sum:e878}
	\frac{w}{1+0.345w}\frac{e_\alpha(0)}{2+r}
	-
	\frac{w}{1+0.308w}\frac{\lambda^2e_H(0)}{2(1+\cos(\lambda H))}.
\end{equation}
For \eqref{sum:e878} use $\cosh t-1\ge t^2/2$ in the first difference. In
the second use
$\sinh^{-2}v\ge v^{-2}-1/3$, obtained for instance by comparing the
coefficients in $(1-v^2/3)\sinh^2v\le v^2$, at $v=\lambda |t|/2$. This gives
the coefficient $\lambda^2(5-\cos(\lambda H))/(12(1+\cos(\lambda
H)))\ge0.308$ using $\lambda>1.36$.

From $0.90$ through $0.92$ the two coefficients multiplying the fractions
are respectively greater than $0.400$ and less than $0.250$, and from $0.93$
through $0.95$ the corresponding bounds are $0.373$ and $0.192$. Indeed
$\lambda$ increases and $e_H(0)$ decreases in $r$ on $[0.90,0.92]$ and
$[0.93,0.95]$, by the formula for $\lambda^2 H$ and the decrease of $\lambda
H$. Use $\lambda<1.39,1.44$ and $e_H(0)<0.496,0.36$ in the two intervals,
respectively. By cross multiplication we thus obtain a lower bound $a
w/(1+0.45w)$ with $a=0.15,0.181$.

For $M_j=\int_\R t^j Q(t)\dd t/(2\pi)$ we have
\begin{equation}\label{sum:e889}
	M_2=\alpha^2\xi(1-\xi^2)/3,\qquad
	M_4/M_2=\alpha^2(7-3\xi^2)/5.
\end{equation}
To derive \eqref{sum:e889}, expand the Fourier transform at zero through
order four. The transform of $Q/(2\pi)$ is
$\sinh(\alpha\xi s)/\sinh(\alpha s)$. Apply the lower-edge
version of \eqref{strip:kernel} to the harmonic extension of
$\exp(isx)$ with zero upper data in the strip of width $\alpha$,
and evaluate at $ih$. By \eqref{sum:e878} and \eqref{sum:e889}, the increase
in $I$ is at least $aM_2/(1+0.45 M_4/M_2)$ by Cauchy's inequality. Use
$M_2>0.077,0.053$ and $M_4/M_2<1.20,1.13$ on the two intervals. The increase
exceeds $0.0062$ in both. Substituting $I+0.0062$ for the first occurrence
of $I$ in \eqref{sum:cut}, with $A$ from \eqref{sum:e526} and the
refinements in \sect{steps33}, gives the claimed bounds for $S(r)$. For
instance
\[
S(0.95)>(0.217+0.0062+0.441\cdot0.233)/2-1.4625/(32\cdot0.95^2)>0.112 .
\]

At $0.80$ we need only $S(0.80)>0.42$, from $I>0.615$, $A>0.660$. In the
proof that $Q\ge0.60$ we can use $D<0.634$, so the upper bound on $Z\av T$
becomes $0.44$, whereas the lower bound is more than
$0.42\cdot0.80^2\cdot1.30+0.233(0.90^2\cdot1.56-0.80^2\cdot1.30)>0.449$.
As $\rho\epsilon<\log(35/32)$ the shift in \eqref{rad:shift} preserves
\eqref{eq:boundary-table}.

Use \eqref{sum:e677} at $d=0.68,0.658$ in turn, with $Q_*$ and $\nu$ chosen
as in \eqref{sum:e677}. The bounds for $d_i$ are unchanged since decreasing
$d-\epsilon$ improves \eqref{hand:radial}. First $H=1.82$ gives
$D+\epsilon<0.658$ by \eqref{u32}. Next
$a\ge(5.83/32)(35/36)\exp(-0.019-0.32\epsilon)>0.1665$, so $Q\ge0.835$. We
obtain $H=1.76$, $32X_{0.62}\le1.61$ and $32X_{0.65}\le1.54$. Integrating
over $0.62\le r\le0.65$ and $0.65\le r\le1/\sqrt{1.76}$ as in
\eqref{sum:e699}, we can add
\[
2.79\big(0.15(0.65^2-0.62^2)+0.22(0.568-0.65^2)
+\log(0.64/0.569)-1.54(0.64-0.569)\big)
\]
to \eqref{u32} besides $0.188H$, obtaining $D+\epsilon<0.645$.

\par\medskip
\noindent\textbf{Step 3: The lower radii.}\enspace
We use \eqref{anglebound} at the first six radii below with $L=1.30$, and at
$0.65$ with $L=1.50$. We assume $X_r\le0.053$ and $X_{0.65}\le0.047$. In
\eqref{sum:e915}, $f$ denotes the tail factor in \eqref{sum:e845}, evaluated
at the indicated $L$. The last two rows give $S(r)>a-bX_r$.
\begin{equation}\label{sum:e915}
	\begin{array}{c|rrrrrrr}
		r&0.35&0.40&0.45&0.50&0.55&0.60&0.65\\ \midrule
		R_0<&0.0154&0.021&0.0285&0.038&0.050&0.065&0.085\\
		\Phi_L>&0.914&0.902&0.889&0.873&0.856&0.838&0.856\\
		f<&0.46&0.51&0.56&0.61&0.66&0.71&0.71\\
		2L\kappa_1<&2.07&2.04&1.99&1.96&1.92&1.89&2.19\\ \midrule
		a&0.964&0.954&0.940&0.923&0.902&0.877&0.863\\
		b&2.07&2.04&1.99&1.96&1.92&1.89&2.67
	\end{array}
\end{equation}
We verify \eqref{cut:angcost} at the seven radii in \eqref{sum:e915}. Use
$\theta=3/4,C=1.85$ for the estimate involving $C_1$. The expression
$C_1D_1J/e_h(0)$ is less than $3.4$ at the first six radii by
\eqref{riccij}, and below $3.65$ at the last. For the first five columns use
the row $\xi\le0.45$ of Table~\ref{cut:angles}, with $z<0.209$, $C<2.35$ in
\eqref{angC} owing to the change in $L$. This gives $C_2<0.76$. At $0.60$ we
have
\begin{equation}\label{sum:e927}
	v(0)<0.92,\quad \sin\eta>0.726,\quad v_1<1.203,\quad a<0.687,\quad
	z<0.216,\quad C<2.41 .
\end{equation}
In \eqref{sum:e927} $a$ denotes $\cos\eta$. In the outer part take
$T(1.3h)<0.941$ and $v(1.3h)/v(0)<0.62$ since $kh>1.62$ and
$v(0)-v(0.75h)>0.16$, giving a reduction of at least
$0.16(1-\exp(-0.55\cdot1.62))^2/0.92$ in $T$. Hence $C_2<0.80$. We may
therefore use $\kappa_1$ at the first six radii. At $0.65$ use $v(0)<1.052$,
$\sin\eta>0.667$, $v_1<1.275$, $a<0.746$, $z<0.187$ and $C<2.48$. We can
take $\rho=0.20$ in \sect{anglecut}, since $C_2<0.958$ and
$0.20\cdot3.65\cdot0.047<0.042$.

\par\medskip
\noindent\textbf{Step 4: The budget and the weights.}\enspace
Take $0.22<d=D+\epsilon\le0.645$, write $d'=d-\epsilon$ and use $U,M,k$ from
\sect{sum:645}, \sect{sum:62}, \sect{sum:50} and \sect{sum:40}. We take
\begin{equation}\label{sum:e935}
	M'=0.94 M\quad(d>0.40),\qquad M'=M d'/d\quad(d\le0.40).
\end{equation}
The scalar tests give the multiple $kM/M'$ of $b_{d'}$ at $r=0.65,0.55,0.45$
on the respective ranges of \eqref{insert33}, and at $0.45,0.55$ if
$d>0.62$. For $d\le0.40$ the identity $(kM/M')d'=kd$ follows from
\eqref{sum:e935}. For $d>0.40$ in \eqref{raise33} replace $24$ by $47/3$.
For $0.55<d\le0.645$ use $J>0.64$ since in \eqref{sum:test65} and the first
three rows of \eqref{sum:pars} $H>3.39$, $\sigma A<1.63$ and
\begin{equation}\label{sum:e939}
	(H-k)(d_--\epsilon)+\sigma A-(1-d_-+\epsilon)\max k>0.87 .
\end{equation}
Use \eqref{sum:e939} in \eqref{sum:e715} for $d>0.55$, and drop $J$ for
$d\le0.55$. Taking the smallest $k$ and the largest $d'$ on each interval
verifies \eqref{raise33} with $47/3$ in place of $24$.

The weights in \eqref{sum:e779} at intervals of $0.05$ still apply by
\eqref{insert33}. To check the weight $v_0$ in \eqref{lowbase}, keep
$\alpha=0.73$ and $A,a,c$ from \eqref{sum:e745}. For the three values of $r$
the choices of $l$ and $d'k_0$ in \eqref{sum:e945} are admissible
\begin{equation}\label{sum:e945}
	\begin{array}{c|ccc}
		r&0.65&0.55&0.45\\ \midrule
		l&2.793&3.033&3.113\\
		d' k_0&1.78&2.08&2.15
	\end{array}
\end{equation}
by \eqref{sum:e754} and \eqref{cheap}, using $d'\le0.5987,0.4537,0.3537$
respectively. When $d\le0.40$, the restriction $d>0.22$ gives $kd\le9.02$ by
differentiation on the intervals used to define $k$. Thus $M/d>0.425$. In
all rows we may use the lower bounds for $M'/d'$ in \eqref{sum:e956}, by
taking the lower endpoint in $d$ for the first six rows and using
$M/d>0.445$ for the seventh.

\par\medskip
\noindent\textbf{Step 5: The sums.}\enspace
Here $H_0,H_r$ bound $32\max_{1\le i\le n-1}x_i,32 X_r$ respectively, with blank entries
using $H_0$. The lower sum is the expression in \eqref{lowbase}. The first
upper endpoint $0.645$ uses $v_1=0.60$, the next five $v_1=0.55$, as in
\eqref{sum:e779}.
\begin{equation}\label{sum:e956}
	\begin{array}{c|ccc|cc|cc}
		d_+&H_0&H_{0.55}&H_{0.65}&M'/d'>&v_0&\text{lower sum}>&w\\ \midrule
		0.645&1.67&1.67&1.49&0.755&0.503&0.869&0.858\\
		0.62&1.61&1.60&1.42&0.698&0.483&0.869&0.850\\
		0.60&1.61&1.60&1.42&0.647&0.462&0.866&0.850\\
		0.58&1.54&1.46&1.36&0.586&0.435&0.868&0.852\\
		0.55&1.54&1.46&1.36&0.545&0.421&0.866&0.851\\
		0.53&1.54&1.46&1.36&0.490&0.395&0.864&0.848\\
		0.50&1.30&1.27&&0.460&0.408&0.895&0.884\\
		0.40&1.11&&&0.425&0.404&0.916&0.912
	\end{array}
\end{equation}
For example, the first lower sum in \eqref{sum:e956}, computed from
\eqref{sum:e915} and \eqref{lowbase}, exceeds
\[
0.503\cdot0.9478+0.097\cdot0.836+0.06\cdot0.8206+
0.11\cdot0.8017+0.11\cdot0.7783+0.12\cdot0.7386>0.869 .
\]

For $32x_i$ start with the bounds on $nx_i$ in \eqref{sum:e791}. We refine
three entries of \eqref{sum:e956}. Use \eqref{cap2} with $d_+-\epsilon$ and
$t=0.94\log(g/V)+0.185$. At $0.55$ in the first, second and fourth rows take
$\nu=0.65$ with the respective parameters used in the proof of \eqref{X36}
and \eqref{sum:xcap}. Thus
\begin{equation}\label{sum:e976}
	\begin{array}{c|rrr}
		d_+&0.645&0.62&0.58\\ \midrule
		g>&6.27&6.79&7.69\\
		V(0.55)<&1.19&1.19&1.08\\
		d_i>&0.6835&0.737&0.86
	\end{array}
\end{equation}
To complement \eqref{sum:e976} at the other endpoints $0.79,0.84,0.86$ use
\eqref{sum:V3} and \eqref{sum:xcap}. Below $0.55$ for the first two bounds
use $B$ of Lemma~\ref{abscap} with maximizing parameter below $0.184$. For
the fourth row use $B$ through $0.53$ as in \eqref{sum:xcap}, and $d_i>0.86$
from $0.53$ to $0.55$ by monotonicity of the lower bound. In the seventh row
use $B$ through $0.475$ with parameter below $0.15$, then $\nu=0.70$,
$\omega=0.94\cdot2$, $g=9.74$ and $V(0.475)<0.79$ for $Q_*=0.93$, giving
$d_i>1.24$ at $0.475$. For the right endpoint $0.89$ use $V(0.89)<3.95$ as
in \sect{sum:50}. For $d_+=0.40$ retain the last row of \eqref{sum:e791}.

For the upper sum take $k_b$ from \eqref{sum:kb}. In the check for
$\Delta=0.02$ in \eqref{sum:e576} use $0.353,0.647$ in place of
$0.385,0.615$, so the coefficient exceeds $0.19>0.99\cdot0.45-0.30$. Write
$B$ for the lower bound on the upper sum before the loss \eqref{sum:e811}.
Since $(31/32)\exp(\epsilon)<1.0148$, we obtain
\begin{equation}\label{sum:e987}
	(U+M)e^{-d}>\text{lower sum}+B+
	(M-M')\left(e^{-d}-\sum_{b\in\mathcal B} e_b k_b\right)-0.0148(U+M)e^{-d}.
\end{equation}
In the first row of \eqref{sum:e956} $\sum_{b\in\mathcal B} e_b k_b<0.30$. Indeed through
$0.93$ we have $k_b<0.97$, and from $0.94$ onwards $k_b<1.27$, so use
$0.98^2\cdot0.135(0.97+1.27)$. Also $M>0.46$, $(U+M)e^{-d}<1.019$. For the
next five rows $\sum_{b\in\mathcal B} e_b k_b<0.270\cdot1.70$ and $(U+M)e^{-d}<1$ by the
endpoint bounds on $U,M,d$. In the seventh row $\sum_{b\in\mathcal B} e_b
k_b<0.135\cdot1.27$, $M>0.178$ and $(U+M)e^{-d}<0.905$. In the last row
there is no upper sum, $M-M'>0.425\epsilon$ and $(U+M)e^{-d}<0.912$. Thus in
every case the right side of \eqref{sum:e987} exceeds $w+B$. For instance in
the first row
\[
0.869+0.06\cdot0.46(0.524-0.30)-0.0148\cdot1.019>0.858 .
\]
The resulting inequality contradicts \eqref{sum:upper65}, \eqref{sum:d50}
and the endpoint comparisons in \sect{sum:50} and \sect{sum:40}, proving
$D+\epsilon\le0.22$.

\par\medskip
\noindent\textbf{Step 6: The last reduction.}\enspace
For $d=0.22$ and then $0.18$, apply \eqref{sum:count}, with $h=Q_*-0.001$.
The following entries give $32x_i\le\kappa$ through $q_i=h$.
\begin{equation}\label{sum:e999}
	\begin{array}{c|cc|cccccc}
		d& Q_*&r&g>&V(r)<&\nu&b_0&b_1&\kappa\\ \midrule
		0.22&0.990&0.31&19.50&0.394&0.81&0.568&0.262&0.81\\
		0.18&0.994&0.25&21.13&0.301&0.82&0.477&0.202&0.80
	\end{array}
\end{equation}
Indeed $W>6.95$, so take $W_0=6.95$. Below $r$ use \eqref{xlin}. On
$[r,0.65]$ take $\omega=2$, $V(0.65)<1.20$ and $\nu,b_0$ from
\eqref{sum:e999} in \eqref{hand:cap}. For $[0.65,h]$ use
\eqref{sum:endpoint35} with $\nu=0.60$, the tangent of slope $0.75$ in
\eqref{tangL}, $V(h)\le13.9$ and $b_1$ in place of $b_0$. To verify both
constants use $d'=d-\epsilon$ and
\[
\big(\sqrt {d_c}+(d'-d_c)/\sqrt2\big)^2\le d_c+0.60(d'-d_c)
\]
since $\sqrt{2d'}<0.60$. Thus $b_0\ge d'((1-\nu)^{-1}-2)$ and $b_1\ge1.5d'$
suffice. Applying \eqref{sum:count} twice gives $D<0.12$ and then $D<0.072$,
so $D+\epsilon<0.12$. The row for $0.12$ in \eqref{sum:final35} now gives
$D<0.03$, hence $D+\epsilon<0.08$. By \eqref{hand:base} and the second row
of \eqref{sum:final35} with $Q_*=0.999$, all critical points are in $\Omega$
and $|\beta_i|<0.60$.

\subsection{Verification for \texorpdfstring{$n=31$}{n=31}}\label{steps31}
Take $n=31$, $\epsilon=0.0626$. To improve \eqref{sum:e613} we first bound
the leading coefficient of a finite Blaschke product with a zero of
arbitrary multiplicity.

\par\medskip
\noindent\textbf{Step 1: An interior derivative estimate.}\enspace
Suppose $B=z^k C$ is a finite Blaschke product with $\deg B=N>k\ge1$,
$a=|C(0)|$ and $P$ is the product of the moduli of the critical points, with
$k-1$ zeros at the origin omitted. Then
\begin{equation}\label{doublezero}
	a(1+P^2)+(N/k-2)a^2P\le (N/k)P .
\end{equation}
\eqref{doublezero} holds with equality for $C(z)=(a+z^{N-k})/(1+az^{N-k})$.

The case $a=0$ is immediate. Otherwise rotate the target so $C(0)=a$ and
write $C=(a+H)/(1+aH)$. On the circle
\[
|B'|=k+|H'|\frac{1-a^2}{|1+aH|^2}.
\]
The pushforward by $H$ of normalized arc length is normalized arc length, by
the mean-value property for harmonic functions
(see~\cite[p.~5, Theorem~1.4]{ABR01}) and $H(0)=0$. With weight $|H'|$ the
pushforward is $N-k$ times the same measure by change of variables. Thus on
each fibre the weighted average of $|H'|$, with weights $1/|H'|$ summing to
one, is $N-k$. The mean of $\log|B'|$ is $\log(ka/P)$ by Jensen's formula
for $B'/z^{k-1}$ (see~\cite[p.~307, Theorem~15.18]{Rud87}). By concavity of
the logarithm on each fibre we obtain
\begin{equation}\label{sum:e1028}
	\log(ka/P)\le\int_0^{2\pi}
	\log\big(N-(N-2k)a^2+2ka\cos t\big)\frac{\dd t}{2\pi}=\log R ,
\end{equation}
where $R>ka$ satisfies $R+(ka)^2/R=N-(N-2k)a^2$. Indeed $\log|1+ae^{i t}|$
has zero mean, and the expression inside the logarithm in the integral in
\eqref{sum:e1028} is $R|1+(ka/R)e^{i t}|^2$. By \eqref{sum:e1028}, $ka\le
ka/P\le R$. The function $v+(ka)^2/v$ increases for $v\ge ka$, so
$ka/P+kaP\le N-(N-2k)a^2$. Multiplication by $P/k$ gives \eqref{doublezero}.
For the stated examples $|H'|$ is constant on the fibres.

\par\medskip
\noindent\textbf{Step 2: Bounding the largest Poisson derivative.}\enspace
We apply the proof of \eqref{u32} in \sect{steps32} with $31,30$ in place of
$32,31$, without its additional term. Indeed the gain beyond $y=0.88$ is
larger, and the bound between jumps uses $37$ pieces in place of $38$, which
still gives $0.16$. Taking $H=2.31$ by \eqref{cut:capB} and \eqref{weight}
at $q_i^2=0.435$ shows that the mean of $t_j$ over $j\ne i$ exceeds
$\exp(-0.72)$ for every $i$. Suppose $31x_i>2.05$. Then $0.644<Q=q_i<0.699$
by \eqref{smallcap} and \eqref{weight}, so $d_i<0.164$. Applying
\eqref{sum:pair} with the new constants, for the double zero at $\zeta_i$ we
have
\begin{equation}\label{sum:e1036}
	P\le\left[1-\exp(-(\sqrt{0.164}+\sqrt{0.72})^2)\right]^{29/2}<0.035 .
\end{equation}
Thus $|G(0)|<0.465$ by \eqref{doublezero} with $k=2$, using $N\le31$. We may
take $0.36$ in \eqref{sum:e624}.

In \eqref{sum:e641}--\eqref{sum:e658} use $x_0=0.066$, $\eta>0.301$,
$A<2.11$ and $W/A<0.54$. The comparison replacing $a$ by $A$ holds since
$XV/A>2.64$, and at $\eta=0.301$ we have $x_0/(A-2x_0)>0.038$. Thus the
polynomial obtained by clearing denominators is
\begin{equation}\label{sum:e1042}
	X^2(0.049438X^2-0.752124X+3.07036)-1.149156X+0.418922 .
\end{equation}
The polynomial in \eqref{sum:e1042} is positive for $X>3$ since the
quadratic exceeds $0.42$ through $X=5.5$ and $0.209$ everywhere. Hence
$31\max_{1\le i\le n-1}x_i\le2.05$.

\par\medskip
\noindent\textbf{Step 3: The integral with the improved angle estimate.}\enspace
If $1.69\le H\le2.05$ and $31\max_{1\le i\le n-1}x_i\le H$, we claim
\begin{equation}\label{u31}
	30e^{-D}>0.655\cdot31+0.16-2.79(1+\log H)-0.039+0.185+0.188H .
\end{equation}
Use \sect{hand:feedback} up to $x=\xi=0.60$. The coefficient of $x^2$ gained
over $J_1$ before subtracting the tails and the cost is
\begin{equation}\label{sum:profile}
	0.47+0.24x+0.17x^2+0.12x^3-
	\frac{UV}{\pi^2(1+x^2V/6)},\quad
	U=x^{-2}\log(\pi x/\sin(\pi x)),\quad V=U(x)-U(x/k)/k^2 .
\end{equation}
The coefficient in \eqref{sum:profile} increases on $[0.293,0.60]$. Indeed
the first four terms of the series for $U$ have coefficients $\zeta(2j)/j$
for $1\le j\le4$ by Euler's product. An upper bound, also valid after
differentiation, is
\begin{equation}\label{sum:e1059}
	U\le 1.644935+0.541162x^2+0.33912x^4+0.25102x^6+0.2005x^8/(1-x^2).
\end{equation}
Here one can use $\zeta(10)<1.0025$ by the integral test. As $V'\le
U'+2U(x/k)/k^3$, we get
\begin{equation}\label{sum:e1063}
	\begin{array}{c|rrrr|r}
		x&U<&V<&U'<&V'<&(U'V+UV')/\pi^2<\\ \midrule
		{[0.293,0.48]}&1.80&1.55&0.76&1.05&0.312\\
		{[0.48,0.60]}&1.91&1.67&1.15&1.40&0.466
	\end{array}
\end{equation}
and the derivative of the polynomial part of \eqref{sum:profile} exceeds the
last column of \eqref{sum:e1063} on both intervals. At
$0.293,0.40,0.50,0.54$ the fraction is below $0.234,0.249,0.266,0.276$,
respectively. We may therefore use gains
$0.322x^2,0.350x^2,0.381x^2,0.392x^2$ on the four intervals ending at
$0.40,0.50,0.54,0.60$, taking the first gain also at $x_0=\xi(0.4)$ for
$r<0.4$.

For the tails in \eqref{rad:tail} take $L=1.5$ and
\begin{equation}\label{sum:e1074}
	f=\frac{x\tan\alpha\sin\alpha}
	{\cosh(Lh)+\cos\alpha+\sinh(Lh)/g}.
\end{equation}
The function $f$ in \eqref{sum:e1074} increases on $[x_0,0.60]$. Indeed the
denominator decreases by differentiation, as $h'=-3\pi/(2+x)^2$ and $g$
increases. For the numerator put $v=\pi x/(4+2x)\le0.363$ and use
$\sin v\cos v\ge v-2v^3/3\ge v(1-2v/\pi)(1+\sin^2v)$.
Also $x\Phi_L$ is concave. Differentiating \eqref{rad:phislope} with respect
to $z=\pi(1-x)$ gives a fraction with numerator
\begin{equation}\label{sum:e1081}
	2L(1-\cos z\cosh(Lz))+(L^2-1)\sinh(Lz)\sin z .
\end{equation}
The derivative of \eqref{sum:e1081} is $(1+L^2)(L\cosh(Lz)\sin
z-\sinh(Lz)\cos z)\ge0$ since $\tanh(Lz)\le Lz$, and the numerator vanishes
at zero.

Use the following endpoint estimates, with the last two rows pertaining to
the interval ending in that column.
\begin{equation}\label{sum:e1087}
	\begin{array}{c|rrrrrrr}
		x& x_0&0.35&0.40&0.45&0.50&0.54&0.60\\ \midrule
		f<&0.425&0.489&0.546&0.604&0.660&0.708&0.776\\
		\Phi_L>&0.936&0.924&0.910&0.895&0.875&0.859&0.838\\
		\Delta y<&&0.056&0.054&0.057&0.059&0.049&0.074\\
		y'>&&0.93&1&1.09&1.13&1.17&1.20
	\end{array}
\end{equation}
On each interval $[a,b]$ take the chord for $x\Phi_L$ using the lower bounds
in \eqref{sum:e1087} $\phi_a,\phi_b$ for $\Phi_L$. Hence the integral of the
loss is at most
\begin{equation}\label{sum:e1097}
	\frac{f(b)}2\left((1-\phi_b)\Delta y-
	(\phi_a-\phi_b)\min y'\frac{a(b-a)}{2b}\right).
\end{equation}
Including $0.16\cdot0.425\cdot0.064/2$ below $x_0$ in the sum of
\eqref{sum:e1097} gives a total less than $0.0151$. The integrated gain over
$J_1$ before the loss exceeds
\begin{equation}\label{sum:e1102}
	\begin{aligned}
		&0.322\cdot0.16\cdot0.293^2+
		\left(0.322\cdot0.93\int_{0.295}^{0.40}
		+0.350\cdot1.09\int_{0.40}^{0.50}
		+0.381\cdot1.17\int_{0.50}^{0.54}\right)x^2\dd x\\
		&\quad +1.20\left(0.392\int_{0.54}^{0.60}
		+0.045\int_{0.60}^{0.70}+0.018\int_{0.70}^{0.80}\right)x^2\dd x>0.03345 .
	\end{aligned}
\end{equation}
Substitution of \eqref{sum:e1102} and the integrated loss in \eqref{rad:sum}
gives $0.6646-0.0055-0.0151-0.026+0.00365+0.03345>0.655$. In the estimate
between jumps use the actual increasing tail loss and the lengths in
\eqref{sum:e858}, replacing the first four rates by $0.18,0.24,0.32,0.36$.
At most $37$ pieces occur, so the gain exceeds $0.16$ upon multiplication by
$31$. The saving above $y=0.88$ is at least
$2.925\log(1/0.88)-31\cdot0.345\cdot2.45\cdot0.12^2/2>0.185$. Finally retain
$0.188H$ by the bound on $\kappa_1$ used for \eqref{u32}. This proves
\eqref{u31}, giving $D+\epsilon<0.68$ at $H=2.05$.

\par\medskip
\noindent\textbf{Step 4: The upper radii.}\enspace
The estimates for $S$ in \eqref{locations} still apply from $0.88$ onwards.
Apply \eqref{sum:e874} to the first occurrence of $I$ in \eqref{sum:cut}. If
$w=t^2$, bound the difference in \eqref{sum:e874} below by $a w/(1+c w)$.
The last row is a lower bound for $a M_2/(1+c M_4/M_2)$.
\begin{equation}\label{sum:e1114}
	\begin{array}{c|ccccc}
		r&0.88&0.90\text{--}0.92&0.93&0.94&0.95\\ \midrule
		a&0.10&0.15&0.207&0.222&0.240\\
		c&0.50&0.45&0.40&0.40&0.40\\
		M_2>&0.090&0.077&0.072&0.062&0.054\\
		M_4/M_2<&1.26&1.20&1.12&1.10&1.06\\
		\text{increase}>&0.005&0.0074&0.0102&0.0095&0.0090
	\end{array}
\end{equation}
To verify \eqref{sum:e1114} at $0.88$ take $0.348,0.294$ in place of
$0.345,0.308$, using $1.33<\lambda<1.36$, $e_H(0)<0.61$ and $\cos(\lambda
H)>0.90$. For $r=0.93,0.94,0.95$ substitute the entries of \eqref{sum:e1125}
\begin{equation}\label{sum:e1125}
	\begin{array}{c|ccc}
		&0.93&0.94&0.95\\ \midrule
		\lambda<&1.405&1.42&1.43\\
		e_H(0)<&0.36&0.31&0.256\\
		\cos(\lambda H)>&0.963&0.972&0.981
	\end{array}
\end{equation}
in the cross multiplication for \eqref{sum:e878}. With $A$ from
\eqref{sum:e526} and the refinements in \sect{steps33}, we obtain the
required bounds. For example
$S(0.95)>(0.217+0.009+0.441\cdot0.233)/2-1.4625/(31\cdot0.95^2)>0.112$. At
$0.80$ we have $S(0.80)>0.42$ by \eqref{sum:cut}. Thus $Q\ge0.60$, then
$Q\ge0.82$ by \eqref{sum:seed} and \eqref{eq:boundary-table} since
$\rho\epsilon<\log(35/31)$.

\par\medskip
\noindent\textbf{Step 5: Reducing the bound on the central deficit.}\enspace
Use the procedure of \eqref{sum:e677}, with $d-\epsilon$ in \eqref{cap2}.
Here $W_0=3.98$, $\nu=0.60$ except on $[0.80,0.82]$ where we take $0.50$ at
both ends.
\begin{equation}\label{sum:e1137}
	\begin{array}{c|cc|ccccc}
		d& 0.68&0.68&0.658&0.658&0.658&0.658&0.658\\
		Q_*&0.82&0.82&0.845&0.845&0.845&0.845&0.845\\
		g&5.58&5.58&5.83&5.83&5.83&5.83&5.83\\ \midrule
		q&0.59&0.76&0.58&0.62&0.65&0.80&0.82\\
		V<&1.50&3.60&1.334&1.56&1.75&4.64&5.55\\
		t>&1.439&0.686&1.577&1.442&1.343&0.505&0.352\\
		d_i>&0.499&0.10&0.574&0.512&0.467&0.063&0.048
	\end{array}
\end{equation}
Below the first endpoint in each block the maximizing parameter of
Lemma~\ref{abscap} is less than $0.204,0.198$, respectively. Above the last
endpoint use \eqref{weight}. The first two columns of \eqref{sum:e1137} give
$H=1.75$ for the first block, whence $D+\epsilon<0.658$. Now $a\ge
(5.83/31)(35/36)\exp(-0.019-0.32\epsilon)>0.1755$. Hence \eqref{line} with
$K=0.38$, $z_0=2.76$, $a_*=0.1755$ gives the new bound $0.845$ on $Q$. In
the extension of the path in \eqref{sum:extend} use $\exp(-y_*/\gamma)>0.72$
and $\sqrt u\le\sqrt{\tanh(0.5954)}<0.74$. The disk distance on the
additional segment is at most $0.02/(1-0.72\cdot0.74)<0.05$, so the Schwarz
lemma at the critical point bounds the disk distance of the images by the
square of this quantity. The second block allows $H=1.69$,
$31X_{0.62}\le1.57$, $31X_{0.65}\le1.49$. Thus we may add
\begin{equation}\label{sum:e1149}
	2.79\big(0.12(0.65^2-0.62^2)+0.20(0.591-0.65^2)
	+\log(0.64/0.592)-1.49(0.64-0.592)\big)
\end{equation}
to \eqref{u31}, obtaining $D+\epsilon<0.645$.

\par\medskip
\noindent\textbf{Step 6: The lower radii.}\enspace
At $X_r\le0.053$ and $X_{0.65}\le0.049$ the following estimates are
available, with $L=1.30$ throughout. We use \sect{hand:feedback} and the
absorption test \eqref{cut:angcost}, with $S(r)>a-bX_r$ in
\eqref{sum:e1157}.
\begin{equation}\label{sum:e1157}
	\begin{array}{c|rrrrrrr}
		r&0.35&0.40&0.45&0.50&0.55&0.60&0.65\\ \midrule
		\ell>&0.014&0.019&0.025&0.033&0.043&0.054&0.070\\
		a&0.964&0.954&0.941&0.924&0.904&0.880&0.852\\
		b&2.07&2.04&1.99&1.96&1.92&1.89&1.86
	\end{array}
\end{equation}
At $0.65$ use $\Phi_L>0.820$, $f<0.760$ and $R_0<0.085$. The bound
$C_1D_1J/e_h(0)<3.65$ is still valid as $L$ decreases, and
$2L\kappa_1<1.86$. To see why we can use $\kappa_1$, we check $C_2<0.81$
even before dividing by $1+\ell$.

Here $v(0)<1.052$, $\sin\eta>0.667$, $v_1<1.275$ and $\cos\eta<0.746$. By
\eqref{avlocal}, $\mathcal R(x)<1.50$ through $|x|=1.40$, using
$A(0),A(1.40)<1.50$. The central coefficient $C$ of \sect{anglecut} is below
$2.03$. For $1.30h\le|x|\le1.40$ we can take $C=2$ by the calculation in
\sect{hand:feedback}, replacing $0.405,0.212$ by $0.26,0.242$, respectively.
Indeed $e_h(0)>1.39$, $D_1<1.44$ and
$e_h(1.40)>1.39\cdot1.74/(\cosh(1.78)+0.74)$.
Beyond $1.40$ we have $Q(x)/\mu<0.05$, so $C<2.36$ by \eqref{angC}. Also
$T(1.40)<0.80$ since $1.40>2.4h$, by using just the drop at $1.5h$ in
\sect{anglecut}. Thus $\mathcal R\le1.526\cdot0.80+0.284\cdot0.33$ for
$x\ge1.40$, using $v(1.40)/v(0)<0.33$. Substitution in \eqref{cut:angcost}
gives $C_2<0.81$ as claimed.

For $d\le0.645$ we can use $Q\ge0.86$. Indeed $a\ge
0.178(35/31)\exp(-0.32\epsilon)>0.196$ so take $K=0.352$, $z_0=3$ in
\eqref{line}, using \eqref{sum:extend}. We can now take
\begin{equation}\label{sum:e1172}
	31\max_{1\le i\le n-1}x_i\le1.64,\qquad 31X_{0.65}\le1.49.
\end{equation}
To prove \eqref{sum:e1172} use \eqref{rad:replace} with
$d-\epsilon\le0.5824$ and $Q_*=0.86$. At $0.55$ we have $V<1.17$ and
$t>1.761$ giving $d_i>0.703$ by \eqref{cap2}. At $0.79$ we have $V<3.60$ and
\eqref{sum:V3} applies. For $X_{0.65}$ use the comparison for \eqref{X36}.
Below $0.55$ use $t<0.184$ in Lemma~\ref{abscap}. For smaller $d$ we use the
bounds on $nx_i$ from \eqref{sum:e956}.

\par\medskip
\noindent\textbf{Step 7: Changing the point of tangency.}\enspace
Write $d=D+\epsilon$, $d'=d-\epsilon$ and take $d>0.24$. For $\eta>0$ put
\begin{equation}\label{sum:e1179}
	D_1'=d'+\psi(\eta),\quad B_i'=P_1(T_i)+\psi(d_i-d'+\eta),\qquad
	b'=D_1'-d_c-u+G.
\end{equation}
Then $\av B_i'\le b'$ by the proof of \eqref{budget}, since
$\av\exp(d_i-d')\le1$. In particular $0<b'\le D_1'$. Use the following
parameters, keeping $M,U,k$ from \sect{sum:645}--\ref{sum:40}.
\begin{equation}\label{sum:e1184}
	\begin{array}{c|rrrr}
		d&(0.55,0.645]&(0.50,0.55]&(0.40,0.50]&(0.24,0.40]\\ \midrule
		\eta&0.10&0.10&0.14&0.13\\
		\psi(\eta)<&0.00518&0.00518&0.0103&0.00884\\
		M'/M&0.91&0.89&0.85&d'/d
	\end{array}
\end{equation}
The cost $B_i'$ uses $d'-\eta$ inside $\psi$ in the scalar tests, whereas
the upper bound on $G_1$ still uses $d'$ by \eqref{rad:log35}.
Lemma~\ref{interp} applies with this change. In particular for $d>0.55$ the
subtracted constant in $b(t)$ is at least $0.3874$, and we use
$\theta\le0.65$ throughout. Thus $b(t)<0$ if $v\ge0.99$ since
$0.855(L(0.99)-0.35P_1(L(0.99)))<0.3874$. For $v<0.99$ use
$0.855(1-0.35\exp(-0.99))<\sqrt{0.57}$. The other two rows in
Table~\ref{rad:curvTab} are independent of this constant.

We claim that the tests \eqref{tangent} and \eqref{secondtangent} at the
last lower radius, and at the radii $0.45,0.55$ in the first range
$0.62<d\le0.645$, give the larger multiple $kM/M'$ of $b'$. Put
$\lambda=M/M'$. For $d>0.40$, the comparison in \eqref{raise33} now reads
\begin{equation}\label{raise31}
	\epsilon(s-\sigma A+J)+s\eta
	\ \ge\ k\big(\lambda\psi(\eta)+(\lambda-1)d'-\epsilon\big).
\end{equation}
In \eqref{raise31} we have added the gain $\epsilon J$ from \eqref{sum:e715}
to the change in the left side of \eqref{secondtangent}. The first condition
of \eqref{secondtangent} is preserved since $k$ increases.

We verify \eqref{raise31} in three ranges.
\begin{itemize}
	\item Above $0.55$, we have $k<4.1$ and $J>0.57$. Also $s-\sigma A>-0.95$
	except in the test at $0.55$ with $s=0.40$, where it exceeds $-0.99$.
	Indeed, in \eqref{sum:test65} and the first three rows of \eqref{sum:pars},
	$H>3.39$, $\sigma A<1.63$ and
	\[
	(H-k)(d_--\epsilon)+\sigma A-(1-d_-+\epsilon)\max k>0.775 .
	\]
	Thus the left side in \eqref{raise31} exceeds $0.006$, while the right side
	is below $0.0031$.
	\item On $(0.50,0.55]$ use $s-\sigma A>-0.82$ and $k<5.4$. The left side
	exceeds $0.038$ and the right side is below $0.020$ without $J$.
	\item On $(0.40,0.50]$ use $s-\sigma A>-0.64$. At the four successive values
	$0.50,0.48,0.45,0.425$ of $d_+$ take $k\le7.50,8.55,9.75,11$, respectively.
	The right side is below $0.202$ in each case, and the left side exceeds
	$0.203$ without $J$.
\end{itemize}
For $d\le0.40$ we again discard the positive exponential term in
\eqref{tangent}. Here $s\ge A$ and $s\eta\ge0.52>34\cdot1.36\cdot0.00884$,
so the increased right side of the budget bound is covered.

\par\medskip
\noindent\textbf{Step 8: The lower weights.}\enspace
Take the weights at intervals of $0.05$ from \eqref{sum:e779}. In
\eqref{insert33} replace $M'/d'$ by $M'/D_1'$. Indeed $b'\le D_1'$ and
$V(q)/(-\log(1-q))$ is increasing. For the weight $v_0$ in \eqref{lowbase}
keep $\alpha=0.73$ and $A,a,c$ from \eqref{sum:e745}. In order of decreasing
last radius $r$ the following entries suffice.
\begin{equation}\label{sum:e1215}
	\begin{array}{c|ccc}
		r&0.65&0.55&0.45\\ \midrule
		l&2.772&3.016&3.096\\
		D_1' k_0&1.77&2.05&2.12
	\end{array}
\end{equation}
To verify \eqref{sum:e1215} use \eqref{sum:e754} and \eqref{cheap} with
$D_1' k_0$ in place of $d' k_0$ on the left but still $d'$ on the right,
taking $d'\le 0.5824,0.4374,0.3374$, respectively. In the first row for
example the right side is less than $0.020$, with
$k_0\ge1.77/(0.5824+0.00518)$. Thus $P_1(T_i)\ge k_0 b'$ below the first
radius. For $v_0$ we can now use any lower bound for the cube root of
\begin{equation}\label{sum:e1223}
	27\left(U+\frac{M'}{D_1'}(D_1' k_0+\log(0.27))\right)
	\left(\frac{0.73 M'\exp(-d'+\eta)}{62 D_1'A}\right)^2
\end{equation}
up to the first weight. Formula \eqref{sum:e1223} follows by minimizing
$aq^2+b/q$ as in \eqref{rad:minweight}.

In \eqref{sum:e1230} we use $H_0,H_r$ bounding $31\max_{1\le i\le n-1}x_i,31X_r$ as in
\eqref{sum:e956}. The last column gives the number $w$ in the comparison
$(U+M)e^{-d}<w+B$ for the indicated interval. The entries in the last row
apply only above $0.24$.
\begin{equation}\label{sum:e1230}
	\begin{array}{c|ccc|cc|cc}
		d_+&H_0&H_{0.55}&H_{0.65}&M'/D_1'>&v_0&\text{lower sum}>&w\\ \midrule
		0.645&1.64&1.64&1.49&0.745&0.550&0.876&0.858\\
		0.62&1.61&1.60&1.42&0.689&0.523&0.874&0.850\\
		0.60&1.61&1.60&1.42&0.639&0.502&0.872&0.850\\
		0.58&1.54&1.46&1.36&0.580&0.473&0.873&0.852\\
		0.55&1.54&1.46&1.36&0.528&0.451&0.871&0.851\\
		0.53&1.54&1.46&1.36&0.476&0.424&0.868&0.848\\
		0.50&1.30&1.27&&0.461&0.460&0.898&0.884\\
		0.40&1.11&&&0.447&0.490&0.9208&0.912
	\end{array}
\end{equation}
For the ratio $M'/D_1'$ take the lower endpoint in $d$ for each of the first
six rows. For the seventh row use $kd\le4.4$, $U<1.167$ so $M/d>0.486$. In
the last row we have $kd\le8.17$ by differentiation, hence $M/d>0.470$. For
$v_0$ in this row split at $0.32$. Below that point $\exp(-d'+\eta)>0.880$
and above it $kd\le7.05$ so $M'/D_1'>0.527$. For example, the seventh lower
sum is greater than
\[
0.46\cdot0.958+0.12\cdot0.8684+0.13\cdot0.8575+0.14\cdot0.8418+0.15\cdot0.8253 .
\]

\par\medskip
\noindent\textbf{Step 9: The upper weights.}\enspace
At the upper radii we can use $\lambda_1 k_b$ as multiples of $b'$, with
$\lambda_1=1.05$ for $d>0.50$ and $1.025$ for $0.40<d\le0.50$. To verify the
claim take $a$ from \eqref{sum:kb} and \eqref{sum:delta}, put $w_0=0.99a$
and write $k=k_b$. When $d$ decreases to $d'$, the decrease in the right
side of \eqref{sum:kbtest}, even before increasing $k$, is at least
$\epsilon J$ with
\[
J=\frac{(w_0+k)(w_0(1+d')-(1-d')k)_+}{1.72w_0+k} .
\]
We have $w_0-J\le(1-d')k$. Indeed after dropping the positive part this
follows from $0.72-d'\le(0.72+0.28d')k/w_0$, since $k/w_0\ge2/3$ and
$d'>0.3374$. Now
\[
\lambda_1\psi(\eta)+(\lambda_1-1)d'\le\epsilon d'
\]
in both cases by \eqref{sum:e1184}, using $d'>0.4374$ in the first. Thus
\begin{equation}\label{sum:e1258}
	\epsilon(k-w_0+J)\ge k(\lambda_1\psi(\eta)+(\lambda_1-1)d'),
\end{equation}
as required.

Let $B$ be the lower bound for \eqref{highsum} before changing $M$ and
$k_b$, as in \eqref{sum:e815}. The change of $M$ and $k_b$ decreases it by
at most $(M-\lambda_1 M')\sum_{b\in\mathcal B} e_b k_b$. The factor multiplying $\exp(-d)$ in
$Z$ is $(30/31)\exp(\epsilon)<1.0303$. Thus we must have
\begin{equation}\label{sum:e1264}
	(U+M)e^{-d}>\text{lower sum}+B+G_0-0.0303(U+M)e^{-d},
	\qquad G_0=(M-M')e^{-d}-(M-\lambda_1 M')\sum_{b\in\mathcal B} e_b k_b .
\end{equation}
For \eqref{sum:e1264} we use \eqref{sum:e1269}. The row $d_+=0.58$ also
covers the intervals ending at $0.60$ and $0.62$. The row $d_+=0.53$ also
covers the interval ending at $0.55$.
\begin{equation}\label{sum:e1269}
	\begin{array}{c|cc|ccc}
		d_+&M>&M<&\sum_{b\in\mathcal B} e_b k_b\le&(U+M)e^{-d}<&G_0>\\ \midrule
		0.645&0.46&0.506&0.343&0.997&0.0139\\
		0.58&0.314&0.447&0.218&1&0.0107\\
		0.53&0.236&0.315&0.161&1&0.0115\\
		0.50&0.194&0.322&0.088&0.905&0.0139\\
		0.40&&&0&0.912&0.0197
	\end{array}
\end{equation}
In the first row we used $Q\ge0.86$ and $k_b<1.27$. In the second use
$A_2<0.171$, $A_3<0.094$ in the calculation for $0.50<d\le0.62$. In the
third $Q_*\ge0.90$, so $A_2<0.103$ by \eqref{sum:drops}. In the fourth use
$Q_*\ge0.93$, $d>0.425$ whenever the upper sum is present, and $A_2<0.0436$,
$A_3<0.032$. The last row uses $M/d>0.470$. For example, in the fourth row
the right side of \eqref{sum:e1264} is greater than
\[
0.898+B+0.0139-0.0303\cdot0.905>0.884+B .
\]
In every row of \eqref{sum:e1269} the right side of \eqref{sum:e1264}
exceeds $w+B$, contradicting \eqref{sum:upper65}, \eqref{sum:d50} and the
endpoint comparisons in \sect{sum:50} and \sect{sum:40}. Thus
$D+\epsilon\le0.24$.

\par\medskip
\noindent\textbf{Step 10: The last reduction.}\enspace
For $d=0.24$ use $Q_*=0.990$. In fact
$a\ge0.537(35/31)\exp(-0.20\epsilon)>0.591$, so the test at $0.22$ for
\eqref{line} still applies. Take the first row of \eqref{sum:e999} with the
changes
\begin{equation}\label{sum:e1287}
	g=18.4,\qquad b_0=0.580,\qquad b_1=0.267,\qquad \kappa=0.84 .
\end{equation}
Indeed $d'\le0.1774$ and $\sqrt{2d'}<0.60$. Thus $D<0.137$, giving
$D+\epsilon<0.22$. Use both rows of \eqref{sum:e999} without changes, with
the factor $31/30$ instead of $32/31$ when counting terms. The successive
bounds are $D<0.116$ and $D<0.072$. At $d=0.15$ and $Q_*=0.996$ the second
row still applies with $h=0.995$. It gives $D<0.052$, hence
$D+\epsilon<0.12$.

Finally we may take $Q_*=0.999$ at $d=0.12$. Indeed $g>24.8$,
$a\ge0.687(35/31)\exp(-0.20\epsilon)>0.76$ and we may use $K=0.1777$,
$z_0=95$ in \eqref{line}. Here $2K\tan(K y_*)<1$ and $\exp(-2y_*/g)>0.57$.
The row at $0.12$ in \eqref{sum:final35} first gives $D<0.03$ with
$Q_*=0.998$. Taking $Q_*=0.999$ in \eqref{sum:final35} and using
\eqref{hand:base} gives that all critical points lie in $\Omega$ and
$|\beta_i|<0.60$.

\subsection{Verification for \texorpdfstring{$n=30$}{n=30}}\label{steps30}
Here $n=30$ and $\epsilon=0.0796$. The extension to $\xi=2/3$ in
\sect{bothparts} will be used in the initial comparison.

\par\medskip
\noindent\textbf{Step 1: The first cap.}\enspace
Start with \eqref{u32} without its additional term, taking $H=2.31$ and
$30,29$ in place of $32,31$. The mean of $t_j$ over $j\ne i$ exceeds
$\exp(-0.73)$. If $x_i>0.067$ then $0.649<q_i<0.706$, so $d_i<0.167$.
Applying \eqref{sum:pair} as in the derivation of \eqref{sum:e1036} gives
\begin{equation}\label{sum:e1299}
	P\le[1-\exp(-(\sqrt{0.167}+\sqrt{0.73})^2)]^{14}<0.0422.
\end{equation}
By \eqref{sum:e1299}, $|G(0)|<0.50$ by \eqref{doublezero}. Use the Harnack
constant $0.33$ and take $x_0=0.067$. In \eqref{sum:e641} and
\eqref{sum:radial} $XV/A>2.56$, $A<2.09$ and $W/A<0.55$, which suffice for
replacing $a$ by $A$. At $\eta=0.294$ we have $x_0/(A-2x_0)>0.0394$. The
polynomial obtained by clearing denominators is bounded below for $X>3$ by
\begin{equation}\label{sum:e1303}
	X^2(0.05098X^2-0.76164X+3.015)-1.117X+0.376 .
\end{equation}
The lower bound \eqref{sum:e1303} is positive for $X>3$. The quadratic in
parentheses exceeds $0.36$ through $5.5$, $0.207$ through $6.6$, and $0.170$
everywhere. Thus $30\max_{1\le i\le n-1}x_i\le2.01$.

\par\medskip
\noindent\textbf{Step 2: An integral estimate.}\enspace
For $1.69\le H\le2.01$ and $30\max_{1\le i\le n-1}x_i\le H$ we have
\begin{equation}\label{u30}
	29\exp(-D)>0.655\cdot30+0.350-2.79(1+\log H)-0.039+0.297+0.225H .
\end{equation}
Start with the integral in \eqref{u31}, replacing $31$ by $30$. On
$[0.60,2/3]$ in $x=\xi$ replace $(1+\Phi_L)J_1/2+0.045x^2$ by the improved
bound from \sect{bothparts}, with $L=1.5$. Before the cost involving $X_r$,
the difference is
\begin{equation}\label{sum:e1314}
	x^2\left(\frac{1-J_1}{x^2}-0.045-\frac{R_0}{x^2(1+\ell)}\right)
	-\tfrac12(1-\Phi_L)(f-J_1).
\end{equation}
Here $f$ is given by \eqref{sum:e1074}. The derivative test for
\eqref{sum:e1074} extends to $2/3$, using $\pi/8$ as the upper bound on $v$.
The expression in \eqref{sum:e1314} exceeds $0.121$ by the bounds in
\eqref{sum:e1319}.
\begin{equation}\label{sum:e1319}
	\begin{array}{c|ccc}
		x&[0.60,0.62]&[0.62,0.64]&[0.64,2/3]\\ \midrule
		(1-J_1)/x^2>&0.701&0.712&0.724\\
		R_0/(x^2(1+\ell))<&0.300&0.308&0.318\\
		\Phi_L>&0.828&0.818&0.808\\
		f<&0.800&0.823&0.860\\
		J_1>&0.725&0.702&0.670
	\end{array}
\end{equation}
For the second row of \eqref{sum:e1319} use the numerator $UV$ at the upper
endpoint and the denominator at the lower endpoint as in \eqref{sum:e1063}.
Retain just the constant improvement $0.121$, worth more than $0.297$ upon
integration and multiplication by $30$, since $y(2/3)=2-\sqrt2$ and
$y(0.60)<0.5035$. Splitting also at $2/3$ gives at most $37$ pieces, so we
obtain $0.159$ between the jumps and $0.191$ at the end of the integral. The
lower costs in \sect{bothparts} allow us to increase $0.188H$ by
\begin{equation}\label{sum:e1330}
	3(0.16\cdot0.047+0.068\cdot0.072)H>0.037H .
\end{equation}
In evaluating \eqref{sum:e1330} note that $y(0.60)>0.50$ but
$y(0.60)<0.504$, so for $H>1/0.504$ the last part uses $1/0.504$ in place of
$H$ if necessary. Even with this change the saving exceeds $0.037H$ since
$(2.01\cdot0.504)^{-1}>0.987$. This proves \eqref{u30} and gives
$D+\epsilon<0.68$.

\par\medskip
\noindent\textbf{Step 3: The upper radii.}\enspace
At $0.80$ we have $S(0.80)>0.419$. From $0.88$ onwards we retain the last
line of \eqref{locations}. At $0.88$ keep $0.0055$ in place of $0.005$ in
\eqref{sum:e1114}. At $0.90$ through $0.95$ take $\theta=0.95$, $C=1.914$ in
\eqref{widercost} with $L=0.75$. Here $a=\cos\eta$ satisfies
$0.970<a<0.993$, $v<1.563$, $b>0.9746$, $V<1.432$ and $R<0.001$ in
\eqref{wider}. Thus \eqref{widercost} holds. In the bound for the integral
of $m_1 e_{H'}$ we can use
\begin{equation}\label{sum:e1337}
	e_{H'}(t)\ge K e_H(t),\qquad
	K=\frac{\lambda'\sin(\lambda'H')}{\lambda\sin(\lambda H)}
	>\begin{cases}
		1.016&(0.90\le r\le0.92),\\
		1.019&(0.93\le r\le0.95).
	\end{cases}
\end{equation}
To verify \eqref{sum:e1337}, note that $\lambda'<\lambda$ and
$\lambda'H'>\lambda H$. Put $u=1/b-1$, $z=\lambda H$. Then
$\lambda'/\lambda=1/(1+uz/\pi)$ and
\[
K\ge(1+u)(\lambda'/\lambda)^2
\left(1-\frac{((1+u)^2-1)z^2}{6-z^2}\right)
\]
since $\sin z/z$ decreases at rate at most $1/6$ in $z^2$. Use
$0.0243<u<0.026$ and $z<0.37$, with $u>0.025$ and $z<0.27$ in the second
range. Thus use \eqref{sum:e1114}, multiply the integral by the factor in
\eqref{sum:e1337} and subtract $0.001$ in addition to the cost for $X_r$.
For example,
\[
S(0.95)>1.019(0.217+0.009+0.441\cdot0.233)/2-0.001-
1.4625/(30\cdot0.95^2)>0.112 .
\]

The contradiction in \eqref{sum:seed} gives $Q\ge0.60$, since $D\le0.6004$
and $0.419\cdot0.832+0.233\cdot0.4316>0.449$. The factor
$(35/30)e^{-\rho\epsilon}$ in \eqref{abound} is at least the factor for
$n=31$, so \eqref{line} gives the bounds on $Q$ used in \eqref{sum:e1137}.
In particular we may take $Q_*=0.82,0.845$ at $d=0.68,0.658$. With $H=1.75$
from the first block of \eqref{sum:e1137}, \eqref{u30} gives
$D+\epsilon<0.658$. The second block allows $H=1.69$ and the bounds in
\eqref{sum:e1137} for $30X_{0.62},30X_{0.65}$. In \eqref{sum:e1149} use
$2.58$ in place of $2.79$, since we used $3\cdot0.862$ from $x=0.54$ to
$x=0.60$ and at least this much beyond. Between $r=0.62$ and $r(0.54)$ we
may instead use $3\cdot0.77$. Thus we may add
\begin{multline*}
	2.31\cdot0.12(0.65^2-0.62^2)+2.31\cdot0.20(0.430-0.65^2)\\
	{}+2.58\big(0.20(0.591-0.430)+\log(0.64/0.592)-1.49(0.64-0.592)\big)
\end{multline*}
to \eqref{u30} since $y(0.54)<0.430$. This gives $D+\epsilon<0.645$.

\par\medskip
\noindent\textbf{Step 4: Individual terms.}\enspace
We improve the bounds on $Q$ as follows, using the factor
$(35/30)\exp(-\rho\epsilon)$ in \eqref{eq:boundary-table}. In
\eqref{sum:e1365} $\rho\le0.32$. At $0.50$ we use $\rho=0.24$.
\begin{equation}\label{sum:e1365}
	\begin{array}{c|rrrrrrrrr}
		d&0.645&0.62&0.60&0.58&0.55&0.53&0.50&0.425&0.28\\ \midrule
		a_*&0.202&0.228&0.247&0.268&0.291&0.302&0.346&0.400&0.56\\
		Q_*&0.87&0.88&0.89&0.90&0.91&0.92&0.95&0.96&0.985\\
		K&0.352&0.325&0.306&0.287&0.285&0.274&0.278&0.240&0.181\\
		z_0&3.10&3.28&3.53&3.80&4.10&4.40&6.20&7&14
	\end{array}
\end{equation}
For each column of \eqref{sum:e1365} use \eqref{line} and
$\exp(-2y_*/g)>\tanh(d-\epsilon)$. For example, at $0.50$ we have
$1.23<C<1.234$, $f_1(6.20)<1.884$ and the right side is below $0.342$.

In \eqref{cap2} take $d_+-\epsilon$ for $d$, $\nu=0.65$,
$t=0.94\log(g/V)+0.185$ and $\omega$ equal to $0.94$ times the coefficient
$2+\alpha+b$ in \eqref{rad:gamma35}, using the row for $0.55$ also at
$0.53$. We use $W_0=4.47$ for the inverse \eqref{stripinverse}. The first
endpoint $q_0$ in each row gives the following estimates.
\begin{equation}\label{sum:e1377}
	\begin{array}{c|ccccc|rrr}
		d_+&g>&q_0&V<&t>&d_i>&H_0&H_{0.55}&H_{0.65}\\ \midrule
		0.645&6.27&0.56&1.16&1.769&0.720&1.56&1.56&1.42\\
		0.62&6.79&0.55&1.11&1.886&0.793&1.51&1.51&1.39\\
		0.60&7.22&0.537&1.04&2.005&0.865&1.47&1.43&1.36\\
		0.58&7.69&0.53&1.00&2.100&0.927&1.43&1.35&1.35\\
		0.55&8.45&0.51&0.91&2.277&1.036&1.37&1.30&1.30\\
		0.53&8.79&0.505&0.87&2.357&1.091&1.33&1.27&1.27
	\end{array}
\end{equation}
In \eqref{sum:e1377} $H_0,H_r$ bound $30\max_{1\le i\le n-1}x_i,30 X_r$ respectively. Below
$q_0$ use Lemma~\ref{abscap} with maximizing parameter below
$0.189,0.184,0.1785,0.174,0.165,0.163$, respectively. At $0.55$ in the last
four rows take $V<1.08,1.048,1.02,1.00$ giving $d_i>0.845,0.90,0.98,1.02$.
At $0.65$ in the first three take $V<1.566,1.518,1.470$, respectively, so
$d_i>0.56$. Use the common right endpoint $Q_*-0.03$ in each row. In
\eqref{sum:e1377} $V<4.80$ and we may use the trivial bound $30x_i\le
q_i^{-2}$ both at this endpoint and above it.

For $0.40<d\le0.50$ use $H_0=1.30$, $H_{0.55}=1.27$ by the endpoint test for
\eqref{sum:e956}, and for $d\le0.40$ use $H_0=1.11$ by the last row of
\eqref{sum:e791}. Thus all bounds at the radii in \eqref{sum:e1157} apply.

\par\medskip
\noindent\textbf{Step 5: The budget.}\enspace
Take $0.24<d=D+\epsilon\le0.645$. For $d>0.50$ keep $U,M,k$ from
\eqref{sum:choice}, \eqref{sum:test65}, \eqref{sum:inverseM} and
\eqref{sum:pars}, using the better bounds on $Q$. For $0.40<d\le0.50$ take
$Q_*=0.95$, increased to $0.96$ at and below $0.425$. For $d\le0.40$ use
\eqref{sum:k40}, except that we take $Q_*=0.985$ instead of $0.982$. In both
ranges we keep $k$ unchanged and compute $h,U,M$ as in \sect{sum:50} and
\sect{sum:40} with the new $Q_*$. The tests for $k$ still apply since $V$
decreases. Use $d',D_1',b'$ and the change of tangent in \eqref{sum:e1179}
with
\begin{equation}\label{sum:e1394}
	\begin{array}{c|rrrr}
		d&(0.55,0.645]&(0.50,0.55]&(0.40,0.50]&(0.24,0.40]\\ \midrule
		\eta&0.13&0.13&0.16&0.13\\
		\psi(\eta)<&0.00884&0.00884&0.0136&0.00884\\
		M'/M&0.89&0.86&0.82&d'/d
	\end{array}
\end{equation}
To increase the coefficient in the lower tests from $k$ to $kM/M'$, we
verify \eqref{raise31} with the data in \eqref{sum:e1394}.
\begin{itemize}
	\item Above $0.55$, the three rows of \eqref{sum:test65} and the first three
	of \eqref{sum:pars} give $H>3.39$, $\sigma A<1.63$ and
	\begin{equation}\label{sum:e1405}
		(H-k)(d_--\epsilon)+\sigma A-(1-d_-+\epsilon)\max k>0.66 ,
	\end{equation}
	so \eqref{sum:e715} and \eqref{sum:e1405} give $J>0.49$. For example at
	$d_+=0.58$ use $H-k>2.641$, $\sigma A>1.536$ and $\max k<3.991$. Using
	\eqref{sum:test65} and \eqref{sum:pars}, $s-\sigma A>-0.95$ except in the
	test at $0.55$ with $s=0.40$, where it exceeds $-0.99$. Hence the left side
	exceeds $0.0023$ while the right side is below $0.001$ by $k<4.1$.
	\item On $(0.50,0.55]$ the sides are respectively greater than $0.051$ and
	less than $0.040$ by $s-\sigma A>-0.82$ and $k<5.4$.
	\item On $(0.40,0.50]$ use $s-\sigma A>-0.64$ and the four upper bounds on
	$k$ in \sect{steps31}. The sides are respectively greater than $0.227$ and
	less than $0.220$.
\end{itemize}
For $d\le0.40$ use $s\eta\ge0.52>34\cdot1.50\cdot0.00884$ to absorb the
increase in $kD_1'$ after omitting the positive exponential term in
\eqref{tangent}.

\par\medskip
\noindent\textbf{Step 6: The lower weights.}\enspace
Take the weights in \eqref{sum:e779}. Substitution in \eqref{sum:e754} and
\eqref{cheap} gives the following entries for the weight below the first
radius.
\begin{equation}\label{sum:e1416}
	\begin{array}{c|ccc}
		r&0.65&0.55&0.45\\ \midrule
		l&2.751&2.999&3.079\\
		D_1'k_0&1.75&2.04&2.11
	\end{array}
\end{equation}
In \eqref{sum:e1416} use $d'\le 0.5654,0.4204,0.3204$ respectively. In the
first row the right side is below $0.019$ since
$k_0\ge1.75/(0.5654+0.00884)$, and in the other two rows it vanishes. Use
\eqref{sum:e1223} with $60$ in place of $62$. The estimates are
\begin{equation}\label{sum:e1424}
	\begin{array}{c|rrrrrrrr}
		d_+&0.645&0.62&0.60&0.58&0.55&0.53&0.50&0.40\\ \midrule
		M'/D_1'>&0.747&0.691&0.642&0.583&0.525&0.474&0.469&0.445\\
		v_0&0.575&0.550&0.532&0.503&0.475&0.447&0.46&0.49\\
		\text{lower sum}>&0.881&0.879&0.880&0.879&0.879&0.878&0.895&0.919
	\end{array}
\end{equation}
In the first six columns of \eqref{sum:e1424} take the lower endpoint in $d$
for the ratio, and in the last two use $M/d>0.497,0.470$ respectively, by
$kd\le4.4,8.17$. The lower bounds for the ratio in \eqref{sum:e1424} also
justify the slopes in \eqref{insert33}, since for instance $0.94A
M'/D_1'>0.69$ in the first six columns. Use $U>1.112,1.09,1.034$
respectively in the three ranges and split at $0.32$ in the last column as
in \sect{steps31}. For example the first lower sum exceeds
\[
0.575\cdot0.948+0.025\cdot0.837+0.06\cdot0.822+0.11\cdot0.804+
0.11\cdot0.781+0.12\cdot0.763 .
\]

For $0.24<d\le0.50$ \eqref{sum:e1424} gives a contradiction since
$(29/30)\exp(\epsilon)<1.0468$ and
\begin{equation}\label{sum:e1439}
	1.0468(U+M')e^{-d}<
	\begin{cases}
		0.893 &(0.40<d\le0.50),\\
		0.917 &(0.24<d\le0.40).
	\end{cases}
\end{equation}
Use the endpoints in \eqref{sum:k50} and \eqref{sum:k40}. The left side of
\eqref{sum:e1439} is convex on each interval. For the factor
$(1-\epsilon/d)\exp(-d)/k$ in the second range write $k=a-bd$. Dividing its
second derivative by the factor itself gives
\begin{equation}\label{sum:e1447}
	(b/k)^2-\frac{\epsilon(2d-\epsilon)}{d^2(d-\epsilon)^2}
	+\left(b/k-1+\frac{\epsilon}{d(d-\epsilon)}\right)^2>0,
\end{equation}
because in \eqref{sum:e1447} we have $b/k>3.78$ and the subtracted term is
at most $21.6$. For instance on the interval ending at $0.40$ the comparison
at $0.35$ uses $U=0.958^{-2}$ and $M=(0.45^{-2}-U)/19.5$.

\par\medskip
\noindent\textbf{Step 7: The upper weights.}\enspace
For $d>0.50$ apply \eqref{sum:e1258} and \eqref{sum:e1264} with
$\lambda_1=1.055$ since $1.055\cdot0.00884<(\epsilon-0.055)\cdot0.4204$.
Thus the lower sum cannot exceed
\begin{equation}\label{sum:e1455}
	w+0.0468(U+M)e^{-d}-G_0,
	\qquad G_0=(M-M')e^{-d}-(M-1.055 M')\sum_{b\in\mathcal B} e_b k_b ,
\end{equation}
where $w$ is an upper bound for $(U+M)e^{-d}-B$ and $B$ is the upper sum
before the change of weights in \eqref{sum:e1264}. In \eqref{sum:e1460}
we split the first row according as $Q_*<0.90$ or $Q_*\ge0.90$
and combine the two intervals ending at $0.53$ and $0.55$.
\begin{equation}\label{sum:e1460}
	\begin{array}{c|cc|ccc|c}
		d_+&Q_*\ge&M>&\sum_{b\in\mathcal B} e_b k_b\le&(U+M)e^{-d}<&G_0>&w\\ \midrule
		0.645&0.87&0.460&0.182&0.980&0.0213&0.855\\
		0.645&0.90&0.460&0.182&0.932&0.0213&0.8575\\
		0.62&0.88&0.411&0.166&0.975&0.0200&0.8497\\
		0.60&0.89&0.367&0.150&0.958&0.0187&0.8497\\
		0.58&0.90&0.314&0.138&0.945&0.0166&0.849\\
		0.55&0.91&0.236&0.125&0.917&0.0162&0.848
	\end{array}
\end{equation}
For $0.62<d\le0.645$ subtract the bound on $w'$ from the bound on
$(U+M)e^{-d}$ in each column of \eqref{sum:upper65}. For $0.50<d\le0.62$ use
\eqref{sum:upper}. In the fourth column of \eqref{sum:e1460} use $\sum_{b\in\mathcal B} e_b
k_b=A_2+(0.645/d-1)(A_2+A_3)$ and $A_3<0.094$. At
$0.87,0.88,0.89,0.90,0.91,0.92$ the sums for $A_2$ give upper bounds
$0.171,0.147,0.124,0.103,0.081,0.062$ respectively. For instance in the
first row
\[
G_0>0.46(0.11\cdot0.524-0.06105\cdot0.182)>0.0213 .
\]
In every row the upper bound from \eqref{sum:e1455} and \eqref{sum:e1460} is
smaller than the lower sum in \eqref{sum:e1424}. This proves
$D+\epsilon\le0.24$.

\par\medskip
\noindent\textbf{Step 8: The last reduction.}\enspace
Use \eqref{sum:count} with $n/(n-1)=30/29$. The successive upper bounds on
$D$ are as follows.
\begin{equation}\label{sum:e1479}
	\begin{array}{c|ccccc|c}
		d& a_*&Q_*&K&z_0&\kappa&D<\\ \midrule
		0.24&0.610&0.990&0.167&20&0.84&0.137\\
		0.22&0.643&0.993&0.226&20&0.81&0.085\\
		0.18&0.690&0.996&0.209&27&0.80&0.052\\
		0.15&0.739&0.998&0.189&50&0.80&0.032\\
		0.12&0.76&0.999&0.1777&95&0.78&0.030
	\end{array}
\end{equation}
For $Q_*$ apply \eqref{line} with the entries in \eqref{sum:e1479}, using
$\rho\le0.20$ for the factor in $a_*$ and $2K\tan(K y_*)<1$ throughout. For
$\kappa$ use $h=Q_*-0.001$ and the tests in \eqref{sum:e999} and
\eqref{sum:e1287}, keeping $V(h)\le13.9$. In the last row use the row
$d=0.12$ in \eqref{sum:final35}. For example the second row gives
\[
1-e^{-D}\le\frac{30(0.992^{-2}-1)}{29(0.992^{-2}-0.81)}<0.0813.
\]
At the last step every $30 x_i$ is at least $1-29\cdot0.00402>0.78$ by
\eqref{hand:base}. Thus all critical points lie in $\Omega$ and
$|\beta_i|<0.60$ by \eqref{hand:simple}.

\subsection{Verification for \texorpdfstring{$n=29$}{n=29}}\label{steps29}

Here $n=29$ and $\epsilon=0.0972$. We use \sect{avgangle} to lower the cost
of the maximum at the first few radii.

\par\medskip
\noindent\textbf{Step 1: The first cap.}\enspace
Splitting at $q_i^2=0.435$ in \eqref{cut:capB} and \eqref{weight} gives
$H=2.31$. Using \eqref{u32} without its additional term, with $29,28,0.15$
in place of $32,31,0.16$, shows that the mean of $t_j$ over $j\ne i$ exceeds
$\exp(-0.75)$. Suppose $x_i>0.067$. Then $0.649<q_i<0.718$ by
\eqref{smallcap} and \eqref{weight}. For \eqref{doublezero} with $k=2$ take
\begin{equation}\label{sum:e1501}
	P\le [1-\exp(-(\sqrt{d_i}+\sqrt{0.75})^2)]^{27/2}
\end{equation}
by \eqref{sum:pair} and the arithmetic--geometric mean inequality. We list
upper bounds at the first applicable endpoint $Q_0$, using
\eqref{doublezero} with $k=2$. Write $x_0=0.067$ and let $h$ denote a lower
bound for the Harnack constant $(1-|G(0)|)/(1+|G(0)|)$. Here
$m_0<x_0/(2/Q_0-1-2x_0)$.
\begin{equation}\label{sum:e1505}
	\begin{array}{c|ccccc}
		Q_0&d_i<&P<&|G(0)|<&h&m_0\\ \midrule
		0.68&0.202&0.073&0.68&0.18&0.037\\
		0.70&0.108&0.026&0.36&0.46&0.0388\\
		0.718&0.051&0.010&0.15&0.61&0.0404
	\end{array}
\end{equation}
In \eqref{sum:e641}--\eqref{sum:e650} with the data of \eqref{sum:e1505}
$A<2.09$, $XV/A>2.44$ and $W/A<0.561$, so we may replace $a$ by $A$ in each
row. Then increase $Q$ to $Q_0$. With $a_0'=2-Q_0$, the resulting polynomial
after clearing denominators and dividing by $X^2$ is at least
\begin{equation}\label{sum:obstruction}
	a_0'm_0 X^2-Q_0(1+2m_0)X+a_0'(2+h)-Q_0(1+2h-2m_0)/X .
\end{equation}
The expression \eqref{sum:obstruction} is positive for $X>3$. In the first
row the quadratic part exceeds $0.44$ through $5$, $0.25$ through $6$ and
$0.147$ everywhere. In the other two rows it exceeds $0.90$ through $4$ and
$0.37,0.43$ respectively everywhere. This proves $29\max_{1\le i\le n-1}x_i\le1.943$.

\par\medskip
\noindent\textbf{Step 2: The integral.}\enspace
If $1.59\le H\le1.943$ and $29\max_{1\le i\le n-1}x_i\le H$, then
\begin{equation}\label{u29}
	28e^{-D}>19.657-2.79(1+\log H)+0.356H .
\end{equation}
In \eqref{u30} with $n=29$ take $0.153$ between jumps, $0.197$ at the upper
end and $0.287$ on $[0.60,2/3]$ in $x=\xi$. Indeed there are at most $37$
pieces in the first estimate, and the sum of the lengths weighted by the
square roots of the rates exceeds $0.628$.

For $r<0.4$ the lower bound from \eqref{sum:profile} and \eqref{sum:e1074},
before the cost involving $X_r$, was
$J_1(x_0)+0.322x_0^2-0.425\cdot0.064/2<0.967$, where $x_0=\xi(0.4)$. On the
intervals ending at $r=0.2,0.3,0.4$ use the right endpoints in
\eqref{jengain}. This increases the integral after multiplication by $29$ by
at least
\begin{equation}\label{sum:e1527}
	29\left(0.04\cdot0.026+0.05\cdot0.017+0.07\cdot0.36\cdot0.425\cdot0.064/2\right)>0.064 .
\end{equation}
Above $0.4$ use \eqref{sum:e1097}. For the cost in $H$, use the coefficients
of $X_r$ in \eqref{cut:finalX} on the three initial intervals and then
through $x=0.50$. The lengths in $y$ of the last four intervals exceed
$0.054,0.052,0.055,0.057$ respectively. The coefficients are nondecreasing,
so the estimate between jumps still applies. Compared with $2.325$ in the
first five intervals and $2.223$ in the last two we save at least
\begin{multline}\label{sum:e1531}
	H\big(0.04\cdot0.875+0.05\cdot0.695+0.07\cdot0.475\\
	{}+0.054\cdot0.295+0.052\cdot0.171+0.055\cdot0.053+0.057\cdot0.021\big)>0.131H .
\end{multline}
Adding \eqref{sum:e1527} and \eqref{sum:e1531} to the integral bound gives
\eqref{u29} and gives $D+\epsilon<0.68$.

\par\medskip
\noindent\textbf{Step 3: The first two bounds for the central value.}\enspace
By \eqref{sum:e1337} and \eqref{sum:e1114} we have $S(0.80)>0.415$ and may
use \eqref{locations} from $0.88$ onwards with $0.0022$ subtracted in the
last line through $0.95$. Indeed the extra cost is at most
$1.4625/(29\cdot30\cdot0.88^2)$. Hence \eqref{sum:seed} again forces
$Q\ge0.60$, since
\begin{equation}\label{sum:e1539}
	(28/29)e^{-D}(D+\log\cosh D)<0.41
	<0.415\cdot0.832+0.230\cdot0.4316 .
\end{equation}
This gives $Q\ge0.82$ by \eqref{abound} with the shift \eqref{rad:shift}.
Now use \eqref{line} with the following parameters, taking $a_*\le
(g/29)(35/36)\exp(-0.019-0.32\epsilon)$. The second row will be used after
the first reduction of $D$.
\begin{equation}\label{sum:e1544}
	\begin{array}{c|ccccc}
		d&g&a_*&Q_*&K&z_0\\ \midrule
		0.68&5.58&0.1777&0.845&0.395&2.90\\
		0.654&5.87&0.187&0.855&0.38&3
	\end{array}
\end{equation}
For the second column of \eqref{sum:e1544}, $5.58\exp(0.052)>5.87$. In the
extension of \eqref{sum:extend} take $\exp(-y_*/\gamma)>0.71$ and $\sqrt
u\le\sqrt{\tanh(0.5828)}<0.73$.

In \eqref{cap2} take $d-\epsilon$ in place of $d$, $\omega=2.40a$,
$t=a\log(g/V)+c$ with $(a,c)$ from \eqref{tangL}, and $V$ from
\eqref{stripinverse} for $W_0=3.98$. Here are the endpoint estimates. Take
$\nu=0.65$ and $a=0.94$ except in the last two columns, where $\nu=0.45$,
$a=0.75$.
\begin{equation}\label{sum:e1554}
	\begin{array}{c|cc|cccc|cc}
		d&0.68&0.68&0.654&0.654&0.654&0.654&0.654&0.654\\
		q&0.59&0.78&0.58&0.62&0.65&0.80&0.80&0.834\\ \midrule
		V<&1.38&3.45&1.31&1.50&1.66&3.70&3.70&6.40\\
		t>&1.497&0.636&1.594&1.466&1.371&0.618&0.755&0.344\\
		d_i>&0.565&0.09&0.635&0.570&0.513&0.108&0.14&0.04
	\end{array}
\end{equation}
Below the first endpoint in each block of \eqref{sum:e1554} use the
maximizing parameter of Lemma~\ref{abscap}, less than $0.204,0.198$
respectively. Above the last endpoint use \eqref{weight}. This gives
$H=1.65$ in the first block, whence $D+\epsilon<0.654$ by \eqref{u29}. In
the second block we get $H=1.59$, $29 X_{0.62}\le1.49$ and $29
X_{0.65}\le1.44$. Hence we may add
\[
2.31\left(0.10(0.65^2-0.62^2)+0.15(0.628-0.65^2)\right)
\]
to \eqref{u29}, since $y(0.50)<0.62^2$ and $0.628<1/1.59$. This gives
$D+\epsilon<0.645$.

\par\medskip
\noindent\textbf{Step 4: The smaller radii and the center.}\enspace
Take $0.24<d=D+\epsilon\le0.645$. The bounds for $Q$ in \eqref{sum:e1365}
remain valid. The factor $(35/29)\exp(-\rho\epsilon)$ exceeds
$(35/30)\exp(-0.0796\rho)$. In \eqref{line} we use the parameters
in \eqref{sum:e1571}, including the bounds for the final reduction.
\begin{equation}\label{sum:e1571}
	\begin{array}{c|ccccc|ccc}
		d&0.40&0.35&0.32&0.28&0.24&0.22&0.18&0.15\\ \midrule
		a_*&0.445&0.49&0.53&0.57&0.62&0.643&0.690&0.739\\
		Q_*&0.97&0.98&0.985&0.992&0.994&0.993&0.996&0.998\\
		K&0.242&0.219&0.196&0.181&0.167&0.226&0.209&0.189\\
		z_0&8&11&14&24&28&20&27&50
	\end{array}
\end{equation}
Use $\rho\le0.32$ and $\exp(-2y_*/g)>\tanh(d-\epsilon)$ throughout. We keep
the bounds for $H_0,H_{0.55},H_{0.65}$ in \eqref{sum:e1377}, now before
division by $29$, improving the first $H_0,H_{0.55}$ to $1.537$. Indeed at
$0.56$ use $d-\epsilon\le0.5478$ in \eqref{cap2}, giving $d_i>0.732$. At the
common right endpoint in \eqref{sum:e1377}, even the first row with $V<4.80$
gives a positive lower bound in \eqref{cap2}. Thus the estimates
$S(r)>a-bX_r$ in \eqref{sum:e1157} apply.

\par\medskip
\noindent\textbf{Step 5: Choosing the tangent in the budget estimate.}\enspace
Use \eqref{sum:e1179}, with
\begin{equation}\label{sum:e1584}
	d'=D,\quad D_1'=d'+\psi(\eta),\quad
	\begin{array}{c|ccc}
		d&(0.50,0.645]&(0.40,0.50]&(0.24,0.40]\\ \midrule
		\eta&0.23&0.23&0.13\\
		\psi(\eta)<&0.02861&0.02861&0.00884\\
		M'/M&0.74&0.70&d'/d
	\end{array}
\end{equation}
Compute $U,M$ as for \eqref{sum:e1394}, using the four bounds in
\eqref{sum:e1571} for $Q_*$ at $0.40,0.35,0.32,0.28$ for the last range.
Above $0.50$ we continue to use the grid of center values ending at $0.96$.
For $d\le0.40$ the comparison \eqref{tangent} at $0.45$ still gives $kM/M'$
times the new budget, since $s\ge A$ and
$s\eta\ge0.52>34\cdot1.69\cdot0.00884$.

For $d>0.40$ we give the full scalar test with the new parameters. Take
$r=0.65$ above $0.50$, $r=0.55$ otherwise, and put $k=(r^{-2}-U)/M'$. In the
notation of \eqref{secondtangent} use $\mu=0.10$, $c=0.670$, and the entries
in \eqref{sum:e1596}. Each row refers to the interval ending at $d_+$. The
two rows ending at $0.45,0.50$ also use the existing subdivisions at
$0.425,0.48$ respectively.
\begin{equation}\label{sum:e1596}
	\begin{array}{c|cccc|cc}
		d_+&s&\nu&\theta&\sigma& U\le& c_1\\ \midrule
		0.645&0.80&0.82&0.65&1.241&1.360&0\\
		0.62&0.80&0.82&0.65&1.213&1.328&0.003\\
		0.60&1&0.82&0.65&1.194&1.298&0.006\\
		0.58&1.20&0.81&0.65&1.175&1.269&0.011\\
		0.55&1.46&0.81&0.72&1.175&1.241&0.035\\
		0.53&1.46&0.81&0.72&1.175&1.213&0.035\\
		0.50&2.40&0.83&0.815&1.166&&\\
		0.45&2.90&0.825&0.81&1.166&&
	\end{array}
\end{equation}
All choices are allowed in Lemma~\ref{interp} with the shifted argument of
$\psi$. Indeed for $d>0.55$ the quantity $a$ in its proof is at most
$0.82(1-0.35\exp(-1.43))<\sqrt{0.57}$ if positive.

Put
\begin{equation}\label{sum:e1612}
	l=\begin{cases}
		2.219+0.955(1.43-U)+0.94(0.645-d)+c_1-\sigma\epsilon&r=0.65,\\
		2.945+0.94(0.50-d)-\sigma\epsilon&r=0.55 .
	\end{cases}
\end{equation}
Substitution of the bounds on $V$ in \eqref{sum:V65} and \eqref{sum:X50}
into \eqref{secondt}, with the shift $\sigma\epsilon$, permits the
intercepts in \eqref{sum:e1612}. To obtain $F(t)\ge kb'$ with the modified
argument of $\psi$, we check
\begin{equation}\label{sum:e1619}
    \frac{s\nu}{1-\nu} \le 0.94A+k,
    \qquad A l+c E-s(d'-\eta)-C(s)-kD_1'
    \ge\frac{(Hd'+\sigma A-k)_+^2}{2(H+0.72\sigma A)} .
\end{equation}
We reduce \eqref{sum:e1619} to endpoint checks. When $r=0.65$ use $U=1.112$
and the upper bound in \eqref{sum:e1596}. When $r=0.55$, $k$ is the
piecewise linear function in \eqref{sum:k50} divided by $0.70$. In either
case $k$ is affine in $d$ on each interval, so use the chord for $kd'$ plus
$(d_+-d_-)(k(d_-)-k(d_+))/4$ on both sides. The left side is then affine and
the right side convex in each variable separately. For instance at
$d=0.645$, $U=1.360$, we have
\[
2.694<k<2.695,\quad A=1.34936,\qquad 2.892<H-k<2.894 .
\]
The correction is below $0.0017$, the modified left side exceeds $0.335$ and
the modified right side is below $0.311$. At $d=0.50$ in the row ending at
$0.53$ take $U=1.112$, giving $k<7.16$ and a correction below $0.0085$. The
left side exceeds $0.049$ and the right side is zero. This verifies
\eqref{sum:e1619}.

\par\medskip
\noindent\textbf{Step 6: Summing the lower weights.}\enspace
For the weight below the first radius use \eqref{sum:e754} with the
parameters in \eqref{sum:e1632}. In \eqref{sum:e1223} replace $62$ by
$2n=58$.
\begin{equation}\label{sum:e1632}
	\begin{array}{c|ccc}
		r&0.65&0.55&0.45\\ \midrule
		l&2.729&2.981&3.061\\
		D_1'k_0&1.73&2.02&2.09
	\end{array}
\end{equation}
Here the test at $0.45$ in the first column has right side below $0.010$ by
$d'\le0.5478$, and in the remaining columns the right side is zero.

Take the weights starting at $0.45$ for $r=0.65$ to be
$0.55,0.66,0.77,0.88,1$ at the successive radii, and for $r=0.55,0.45$
retain the weights in \eqref{sum:e779}. The following bounds for $M'/D_1'$
justify \eqref{insert33} in view of the new values of $A$. For example, in
the column ending at $0.53$ we have $0.94A\cdot0.406>0.68$. We give the
resulting lowest weights and estimates for the lower sum.
\begin{equation}\label{sum:e1642}
	\begin{array}{c|rrrrrrrr}
		d_+&0.645&0.62&0.60&0.58&0.55&0.53&0.50&0.40\\ \midrule
		M'/D_1'>&0.618&0.572&0.531&0.483&0.450&0.406&0.420&0.442\\
		v_0&0.55&0.53&0.51&0.48&0.465&0.435&0.46&0.49\\
		\text{lower sum}>&0.872&0.872&0.872&0.872&0.872&0.872&0.893&0.917
	\end{array}
\end{equation}
Use the lower endpoint in $d$ for the ratio in the first six columns of
\eqref{sum:e1642}. In the seventh use $U<1.118$, $kD_1'<5.21$ for the new
$k$, and in the eighth use $M/d>0.470$. In the cube estimate use
$U>1.112,1.09,1.018$ for the three ranges in order. For example, the last
lower sum exceeds
\[
0.49\cdot0.9617+0.16\cdot0.8847+0.17\cdot0.8759+0.18\cdot0.8648 .
\]

\par\medskip
\noindent\textbf{Step 7: The upper comparison.}\enspace
Set $C=1.0643e^{-d}>Z$, since $(28/29)\exp(\epsilon)<1.0643$. Through $0.50$
we get the contradiction directly. At the endpoints used in defining $k$,
and hence throughout the intervals,
\begin{equation}\label{sum:e1657}
	C(U+M')<
	\begin{cases}
		0.889&(0.40<d\le0.50),\\
		0.914&(0.24<d\le0.40).
	\end{cases}
\end{equation}
To prove convexity of the left side in \eqref{sum:e1657}, apply
\eqref{sum:e1447}. In that formula the negative term has modulus below $32$
up to $0.28$ and below $18$ thereafter. In the first interval
$\epsilon/(d(d-\epsilon))>1.89$, and $b/k>3.78$ throughout.

Above $0.50$ use $1.02 k_b$ by \eqref{sum:e1258}, since
$1.02\cdot0.02861<(\epsilon-0.02)\cdot0.4028$. Write $A_1,A_2,A_3,S_1$ as in
\eqref{sum:drops} and \eqref{sum:upper}, computed with \eqref{locations}
before the subtraction of $0.0022$. By \eqref{highsum} an upper bound on the
lower sum is
\begin{equation}\label{sum:e1667}
	U(C-A_1)+S_1+M'J+0.0022,\qquad
	J=C-1.02\left(A_2+(0.645/d-1)(A_2+A_3)\right).
\end{equation}
Indeed the total increments of the upper weights through $0.95$ are less
than one, using $M'<0.374$, $k_b<1.70$, $U<1.36$.

The expression $U(C-A_1)+S_1+M'J$ in \eqref{sum:e1667} is convex on each
interval, since $J>0.30$, $J'>-0.646$, $J''>-2.25$ and the logarithmic
derivative of $M'$ exceeds $3.46$. At either endpoint it is less than
$0.868$. For the endpoint substitutions use \eqref{sum:e1674}, with
$A_1,A_2$ from \eqref{sum:A12} and $A_3$ computed by \eqref{sum:drops}. Take
the two entries for $0.62$ in the higher and lower intervals respectively.
\begin{equation}\label{sum:e1674}
	\begin{array}{c|rrrrrrrr}
		d&0.645&0.62&0.62&0.60&0.58&0.55&0.53&0.50\\ \midrule
		Q_*\ge&0.87&0.87&0.88&0.88&0.89&0.90&0.91&0.92\\
		C<&0.5585&0.5726&0.5726&0.5842&0.5960&0.6141&0.6265&0.6456\\
		M'<&0.3738&0.3414&0.3304&0.3046&0.2721&0.2328&0.2079&0.1754
	\end{array}
\end{equation}
For instance at $0.50$, $Q_*=0.92$, the expression is at most
\[
1.213(0.6456-0.10497)+0.112+
0.1754\big(0.6456-1.02(0.0608+0.29\cdot0.1010)\big)<0.866 .
\]
The upper bounds in \eqref{sum:e1657} and \eqref{sum:e1667} are strictly
smaller than the corresponding lower sums in \eqref{sum:e1642}, and
$D+\epsilon\le0.24$.

\par\medskip
\noindent\textbf{Step 8: The last reduction.}\enspace
Take $h=Q_*-0.001$ with the last four columns of \eqref{sum:e1571}. Apply
the corresponding bounds $\kappa=0.84,0.81,0.80,0.80$ in \eqref{sum:e1479}.
In the first column the larger $Q_*$ is admissible because $V(h)\le13.9$.
Applying \eqref{sum:count} with the factor $29/28$ gives
$D<0.089,0.085,0.052,0.033$, respectively. Finally $h=0.997$, so every
$29x_i$ is at least $1-28\cdot0.00603>0.80$. Hence $q_i>h$ for all $i$, and
all the critical points are in $\Omega$. Since $t_i>0.825$,
\eqref{hand:simple} gives $|\beta_i|<0.60$.

\section{\texorpdfstring{$24\le n\le28$}{24 <= n <= 28}}\label{manual:twenties}

We keep the weighted mean $\bar d$ in the power estimate. The difference
$T=D-\bar d$ is the relative entropy in \eqref{rad:TD}. Keeping track of $T$
will strengthen the bound for the exponent $\gamma$. We will also use this
refinement for $18\le n\le23$.

\subsection{Verification for \texorpdfstring{$n=28$}{n=28}}\label{steps28}

We keep the center fixed and estimate both $D$ and $D_0=(D+\bar d)/2$. This
uses the entropy of the critical weights before applying the power estimate.

\par\medskip
\noindent\textbf{Step 1: The first cap.}\enspace
By \eqref{u32} with the numerical adjustment used for \eqref{sum:e1501}, the
mean of the $t_j$ over $j\ne i$ exceeds $\exp(-0.76)$, using $0.145$ in
place of $0.15$ in the preliminary bound. If $x_i>0.067$ we have
$0.649<q_i<0.731$. For the radial obstruction with $x_0=0.067$ use the
following bounds, now with exponent $13$ on the bracket in
\eqref{sum:e1501}.
\begin{equation}\label{sum:e1702}
	\begin{array}{c|ccccc}
		Q_0&d_i<&P<&|G(0)|<&h&m_0\\ \midrule
		0.67&0.237&0.109&0.767&0.13&0.0361\\
		0.685&0.173&0.066&0.63&0.22&0.0374\\
		0.705&0.129&0.041&0.47&0.35&0.0393\\
		0.731&0.073&0.017&0.25&0.59&0.0418
	\end{array}
\end{equation}
Here $XV/A>2.31$, $W/A<0.577$, $A<2.09$. The quadratic parts in
\eqref{sum:obstruction} for the parameters in \eqref{sum:e1702} exceed
$0.14,0.16,0.20,0.31$, respectively. On the first three rows compare also at
$5,6$ and use the minimum on each of the intervals with endpoints $5$ and
$6$, and in the last row split at $5$. In each case \eqref{sum:obstruction}
is positive. Thus $H=1.876$ is allowed as a bound for $28\max_{1\le i\le n-1}x_i$.

\par\medskip
\noindent\textbf{Step 2: Two integral bounds.}\enspace
Whenever $1.30\le H\le1.876$ and $28\max_{1\le i\le n-1}x_i\le H$, put
\[
F(H)=18.991-2.79(1+\log H)+0.356H .
\]
Then
\begin{equation}\label{u28}
	27e^{-D}>F(H),\qquad 27e^{-D_0}>F(H)+0.154+0.215H .
\end{equation}
For the first inequality take $0.148,0.203,0.277,0.062$ in place of
$0.153,0.197,0.287,0.064$ in the proof of \eqref{u29}. In particular
$D<0.581$ and $a_0>0.559$.

For the second inequality in \eqref{u28} use
\begin{equation}\label{sum:entropy}
	27e^{-D_0}\ge 27a_0(1+(D-\bar d)/2)
	=\sum_{i=1}^{27} f(t_i),\qquad
	f(t)=\tfrac12\big(t+t\log(t/a_0)+a_0\big)
\end{equation}
with $f(0)=a_0/2$. The tangents to $f$ in \eqref{sum:entropy} with slopes
$1$ and $0.60$ give
\begin{equation}\label{sum:e1731}
	f(t)\ge\max\{t,0.60t+0.1539\}.
\end{equation}
By \eqref{sum:e1731}, $f(t_i)\ge28x_i\max(q_i^2,0.26)$. Indeed for
$q_i\le0.41$ we have $x_i\le0.081q_i$ by \eqref{xlin} with $t<0.125$, so
minimize $0.60q^2+0.1539/(28\cdot0.081q)$. Up to $0.45$ use $0.084$ in place
of $0.081$ and compare at $0.41$. For $0.45\le q_i\le\sqrt{0.26}$ use
\eqref{cap:extend}. The arithmetic--geometric mean inequality again
suffices.

Thus in estimating $27e^{-D_0}$ we can use $28(1-\max_{1\le i\le n-1}x_i)$ throughout $0\le
y\le0.26$ by \eqref{hand:base}. Compared with the first estimate in
\eqref{u28}, the coefficient of $H$ saved is at least
\begin{equation}\label{sum:e1737}
	0.04\cdot0.45+0.05\cdot0.63+0.07\cdot0.85+0.054\cdot1.03+0.045\cdot1.154>0.215 .
\end{equation}
Here $0.214<y(0.35)<0.215$. Before subtracting the costs, the five
successive baseline values or upper bounds in \eqref{sum:e1737} are
$0.993,0.984,0.972,0.968,0.955$. Use the gain $0.322x^2$ from
\eqref{sum:profile} with the increasing tail loss \eqref{sum:e1074}. Thus
the saving in the constant term exceeds
\begin{equation}\label{sum:e1741}
	28(0.04\cdot0.007+0.05\cdot0.016+0.07\cdot0.028+0.054\cdot0.032+0.045\cdot0.045)>0.19 .
\end{equation}
In \eqref{sum:e1741} one can use the actual losses at the left endpoints.
Indeed $f(x_0)>0.41$, $f(0.35)>0.47$, and $\Phi_L(x_0)<0.94$,
$\Phi_L(0.35)<0.93$, which suffice for the last two baseline bounds. The sum
of lengths weighted by square roots of the rates is still greater than
$0.58$ since we removed only $0.10$ at rate $0.18$. Hence the gain between
jumps is still more than $0.125$. This proves \eqref{u28}. In particular
$D_0<0.546$.

\par\medskip
\noindent\textbf{Step 3: The exponent with the entropy term.}\enspace
In the power estimate take $b_2=0.49$, $R=-\log b_2$, $h=\tanh R$. Whenever
$D_0\le e$, write
\begin{equation}\label{sum:e1748}
	\begin{aligned}
		C&=\exp(-2e), & A&=27\arctanh(Ch),\\
		x&=2e-D+d_c-G-\log(1+u), & J&=\left[\log(1.092(C^{-1}-0.375C))\right]_+ .
	\end{aligned}
\end{equation}
With \eqref{sum:e1748}, \eqref{hand:power} holds with
\begin{equation}\label{entropyexp}
	\gamma R=A\exp x+x-J,\qquad 2d_c\le x\le2e .
\end{equation}
Indeed, $G+\log(1+u)\le\delta$ gives the lower bound on $x$ and
$(1-u)/(1+u)\ge\exp(-2\bar d)\ge C$. Thus the radial integration for
\eqref{rad35} applies with $n=28$, $A_1=0$. Use $I(\ell)\le1.018$ for all
$\ell>0$ by \eqref{int:extend}, $s/s_0\ge\exp x$ and $\log(1.018U)\le J$ by
substitution. For $D\le e$ we also have $x\ge e-D+d_c$.

Suppose $gR\le A-J$. Then $\gamma\ge g\exp x$, and
we may use $\gamma\ge g\exp(\omega d_c)$ if
\begin{equation}\label{sum:e1761}
	J(1-e^{-2e})+2ee^{-2e}\ge gR(\exp((\omega-2)e)-1) .
\end{equation}
Indeed, divide \eqref{entropyexp} by $\exp x$. The gain over $A-J$ is
$J(1-e^{-x})+xe^{-x}$, with second derivative $(x-2-J)e^{-x}\le0$ on
$[0,2e]$. The function $gR(\exp((\omega-2)x/2)-1)$ is convex in $x$ and
vanishes at zero. At $x=2e$ it is no larger than the gain by
\eqref{sum:e1761}. Concavity of the difference gives the comparison
throughout $[0,2e]$. Hence $\gamma\ge g\exp(\omega x/2)\ge g\exp(\omega
d_c)$. Second, when $D\le e$, the comparison at the center in
\sect{sec:steps} gives
\begin{equation}\label{ac28}
	a\ge (g/28)\exp\big(-j-\tfrac12(e-A_0e^{-e})_+^2\big),
	\qquad A_0=(1-C_1/g)/(1+j).
\end{equation}
Here $C_1$ denotes the coefficient $C$ in \eqref{sum:individual} and
\eqref{sum:constants}. Indeed in \eqref{jmean} use $u'\ge e^{-e}u$, $G\le
eu-u^2/2$ and $\gamma\ge g\exp x$.

\par\medskip
\noindent\textbf{Step 4: Two applications.}\enspace
At $0.80$ we have $S(0.80)>0.410$, and through $0.95$ the bounds on $S(r)$
used in \eqref{sum:e1539} remain valid if $0.0022$ is replaced by $0.0046$.
The change comes from the coefficient $2L\kappa/(nr^2)$ in \eqref{sum:cut},
with $2/(28\cdot30)$ in place of $1/(29\cdot30)$. Thus $Q\ge0.60$ by
\eqref{sum:seed}. In the following comparisons take $j=0.006$ with $C_1=3$
in the first column and $C_1=2.17$ in the second.
\begin{equation}\label{sum:e1773}
	\begin{array}{c|cc}
		D\le e&0.581&0.555\\
		g&5.60&6.10\\
		a_*&0.1777&0.210\\
		Q_*&0.845&0.87\\
		K&0.395&0.362\\
		z_0&2.90&3.10\\ \midrule
		D_0\le e&0.546&0.524\\
		g&6.27&6.69\\
		\omega&2.40&2.36
	\end{array}
\end{equation}
Apply \eqref{ac28} and \eqref{line} to the upper rows of \eqref{sum:e1773},
using the extension of \eqref{sum:extend} for $n=29$ in the first column. In
the second $\exp(-y_*/g)>\sqrt{\tanh(0.555)}$. Then take the exponent in the
lower rows of \eqref{sum:e1773} to apply \eqref{cap2}, with $\bar d\le
D_0\le e$ in the bound for $G$. In particular use $e$ in place of $d$ in
that test.

Use the choices $(a,c)$ of \eqref{tangL} with $t=a\log(g/V)+c$ and with the
displayed $\omega$ multiplied by $a$. The endpoint checks are as follows. In
the first row $W_0=4.47$, thereafter $W_0=4.75$.
\begin{equation}\label{sum:e1789}
	\begin{array}{c|cc|cccc}
		e&\nu&a&q&V<&t>&d_i>\\ \midrule
		0.546&0.65&0.94&0.575,\ 0.815&1.32,\ 4.80&1.649,\ 0.435&0.670,\ 0.01\\
		0.524&0.69&0.94&0.56,\ 0.80&1.16,\ 3.50&1.831,\ 0.793&0.785,\ 0.15\\
		0.524&0.65&0.94&0.65,\ 0.80&1.566,\ 3.50&1.549,\ 0.793&0.62,\ 0.21\\
		0.524&0.50&0.75&0.80,\ 0.855&3.50,\ 6.50&0.895,\ 0.431&0.24,\ 0.06
	\end{array}
\end{equation}
Below $0.575,0.56$ take the maximizing parameter of Lemma~\ref{abscap} less
than $0.196,0.189$ respectively. Above the right endpoints use
\eqref{weight}. This gives $H=1.56$ in the first comparison, whence
$D<0.555$ and $D_0<0.524$ by \eqref{u28}, justifying the second column of
\eqref{sum:e1773}. We now have $H=1.46$, $28 X_{0.65}\le1.37$. In particular
$D<0.545$.

\par\medskip
\noindent\textbf{Step 5: The remaining bounds for the exponent and the center.}\enspace
In this subsection only, let $d=D+0.10$. We bound the exponent by
\eqref{entropyexp} and then apply the test \eqref{line} for the center. If
$D\le e$, put $y=e-G-\log(1+u)$, so $x=e-D+d_c+y$. In \eqref{sum:e1806}
$gR\le A-J$ and
\begin{equation}\label{ret28}
	\log\gamma\ge\log g+x+\rho y .
\end{equation}
Indeed $0\le y\le\min(x,e)$, and $J(1-e^{-x})+xe^{-x}$ increases on $[0,2e]$
and is concave. Thus by \eqref{entropyexp} check just
$J(1-e^{-e})+ee^{-e}\ge gR(\exp(\rho e)-1)$.
\begin{equation}\label{sum:e1806}
	\begin{array}{c|rrrrrrr}
		e&0.545&0.52&0.50&0.48&0.45&0.43&0.40\\ \midrule
		g&6.29&6.80&7.22&7.64&8.32&8.78&9.54\\
		\rho&0.29&0.27&0.25&0.23&0.215&0.203&0.16\\
		\omega&2.38&2.35&2.34&2.32&2.30&2.28&2\\ \midrule
		a_*&0.219&0.237&0.253&0.269&0.294&0.310&0.340\\
		Q_*&0.88&0.89&0.90&0.91&0.92&0.93&0.95\\
		K&0.352&0.325&0.306&0.289&0.266&0.252&0.232\\
		z_0&3.28&3.53&3.80&4.10&4.40&5.20&6.20
	\end{array}
\end{equation}
The row for $\omega$ in \eqref{sum:e1806} gives $\gamma\ge g\exp(\omega
d_c)$. Use \eqref{ac28} with $j=0.006$ and $C_1=2.17$ in the first column
and $0.002,2.01$ thereafter. For \eqref{line} we have $\exp(-2y_*/g)>\tanh
e$ in every column. For example in the last column $1.16<C<1.17$ in that
test, $1+C-f_1(z_0)>0.28$ and the right side is below $0.28$.

At $e=0.325$ take $g=11.60$, $a_*=0.410$, $Q_*=0.96$, $K=0.20$, $z_0=7$.
For the remaining values of $e$ use the pairs $(e,g)$ in \eqref{sum:e1822}.
\begin{equation}\label{sum:e1822}
	\begin{array}{c|rrrrrrrr}
		e&0.30&0.25&0.22&0.18&0.14&0.12&0.08&0.05\\ \midrule
		g&12.42&14&15&16.8&18.4&19.5&21.13&21.13
	\end{array}
\end{equation}
We can take the entries for $Q_*$ in \eqref{sum:e1571} corresponding to
$d=e+0.10$. In the first four columns of \eqref{sum:e1571} take
$a_*=0.44,0.49,0.53,0.57$ respectively, and keep the remaining entries. In
the last column use $a_*=0.739$ as in \eqref{sum:e1571}.

\par\medskip
\noindent\textbf{Step 6: The individual terms.}\enspace
Take the following bounds on $28\max_{1\le i\le n-1}x_i$, $28X_{0.55}$ and $28X_{0.65}$.
The first two columns use \eqref{sum:e1789} and \eqref{u28}.
\begin{equation}\label{sum:e1832}
	\begin{array}{c|rrrrrrrr}
		d_+&0.645&0.62&0.60&0.58&0.55&0.53&0.50&0.40\\ \midrule
		H_0&1.46&1.46&1.46&1.41&1.36&1.32&1.27&1.11\\
		H_{0.55}&1.46&1.46&1.43&1.35&1.30&1.27&1.27&1.11\\
		H_{0.65}&1.37&1.37&1.36&1.35&1.30&1.27&&
	\end{array}
\end{equation}
For the four columns from $0.60$ through $0.53$ use the endpoint test of
\eqref{sum:e1377} with $e=d_+-0.10$ in \eqref{cap2}. The following upper
bounds at $W_0=4.47$ suffice.
\begin{equation}\label{sum:e1841}
	\begin{array}{c|rrrr}
		q_0&0.537&0.53&0.51&0.505\\
		V(q_0)<&1.04&0.98&0.89&0.86\\
		V(0.55)<&1.05&1.02&1&0.99\\
		d_i\text{ at } q_0>&0.875&0.94&1.05&1.11
	\end{array}
\end{equation}
At $q=0.65$ in the first column of \eqref{sum:e1841} use $V<1.426$. At the
common right endpoint $Q_*-0.03$ use $V<4.80$ as in \eqref{sum:e1377}.

For $d_+=0.50$ in \eqref{sum:e1832} use $Q_*=0.95$, $g=9.54$, $W_0=6.49$,
$e=0.40$, $\nu=0.72$, $t=0.94\log(g/V)+0.185$, $\omega=0.94\cdot 2$ in
\eqref{cap2}. At $0.45,0.90$ take $V<0.692,4.80$ respectively, giving
$d_i>1.36,0.08$. Below $0.45$ use \eqref{xlin}. For $d_+=0.40$ use
\eqref{cap2} with $Q_*=0.97$, $g=12.42$, $e=0.30$ and the endpoints
$0.41,0.65,0.95$ as in \sect{steps33}, with $\nu=0.55$ on the second
interval. Use the bounds on $V$ for $d_+=0.40$ in the proof of
\eqref{sum:e791}, with $d_i>1.74,1,0.20$ respectively, taking the weaker
bound at the shared endpoint.

\par\medskip
\noindent\textbf{Step 7: The budget comparisons.}\enspace
For $0.24<d\le0.645$ keep the choices of $\eta,M'/M,s,\nu,\theta,\mu$ and
the rule for $U$ in \eqref{sum:e1584} and \eqref{sum:e1596}, with
$d'=D=d-0.10$. Use $W_0=4.47,6.10,6.49$ in \eqref{stripinverse} for the
three ranges ending at $r=0.65,0.55,0.45$ respectively. For
Lemma~\ref{interp} the first row of Table~\ref{rad:curvTab} applies at
$0.65$ throughout. Indeed for $0.50<d\le0.55$ we have $v<1.08$, so
$0.81(1-0.28\exp(-1.08))<\sqrt{0.57}$. At $0.55,0.45$ use the second
curvature row since $v/y\le2/9.54$, $v/z<0.41$ and $\nu\le0.86$.

At $0.65$ put
\begin{equation}\label{sum:e1857}
	l=2.219+0.955(1.43-U)+0.94(0.645-d)-\Delta .
\end{equation}
Use the entries of \eqref{sum:e1861} in the two inequalities of
\eqref{sum:e1619}.
\begin{equation}\label{sum:e1861}
	\begin{array}{c|rrrrrr}
		d_+&0.645&0.62&0.60&0.58&0.55&0.53\\ \midrule
		\sigma&1.213&1.194&1.175&1.157&1.143&1.131\\
		\Delta&0.139&0.129&0.125&0.123&0.112&0.108\\
		U\le&1.328&1.298&1.269&1.241&1.213&1.187
	\end{array}
\end{equation}
Indeed $\sigma\ge0.94(1+\rho)$, and for $e=d_+-0.10$ we have
\begin{equation}\label{sum:e1870}
	0.94\big(\log(g/22.8)+(1+\rho)e+0.4386-(0.645-d_+)\big)\ge-\Delta .
\end{equation}
Combining \eqref{sum:e1870} with \eqref{ret28} and the bounds for $V(0.65)$
in \eqref{sum:V65} gives \eqref{sum:e1857}. At $0.55$ put $\sigma=1.091$,
$l=2.817+0.94(0.50-d)$ by $V(0.55)<0.92$. For both tests in
\eqref{sum:e1619} apply the chord correction \eqref{sum:chord}. For example
in the column ending at $0.53$, at $d=0.50$, $U=1.112$, we have $l>2.550$,
$k<7.16$ and $H-k<5.07$. The modified left side exceeds $0.020$ and the
modified right side is zero. At $0.45$ use \eqref{tangent} as for $d\le0.40$
in \sect{steps29}, since $\log(12.42/0.648)+0.30>3.25$ and $V(0.45)<0.648$.
Thus $l=3.75-d-0.10$ is allowed in \eqref{tangent}. Here $d/d'<1.72$ and
$34\cdot1.72\cdot0.00884<0.52$.

\par\medskip
\noindent\textbf{Step 8: The sums.}\enspace
For $v_0$ the lower bounds for $l$ and $D_1'k_0$ in \eqref{sum:e1632} still
apply. In the first range use $V(0.45)<0.81$ and in the two others
$V(0.35)<0.50$. The bounds on $M'/D_1'$ in \eqref{sum:e1642} remain valid
since $\eta$ is unchanged and $d'$ is smaller, using $M/d>0.470$ for the
last column. Take $56$ in place of $58$ in the cube in \eqref{sum:e1223}.
Thus we can retain the weights used for \eqref{sum:e1642}, increasing only
the last $v_0$ from $0.49$ to $0.50$. In particular the lower sums exceed
$0.871,0.892,0.916$ in the three ranges respectively. For instance in the
last column use
\[
0.50\cdot0.9603+0.15\cdot0.8819+0.17\cdot0.8731+0.18\cdot0.8621 .
\]
But $Z<C=1.066\exp(-d)$. Up to $0.50$ we get the contradiction immediately,
by multiplying the upper bounds in \eqref{sum:e1657} $0.914,0.889$ by
$1.066/1.0643$.

For $d>0.50$ use $k_b$ without the factor $1.02$. In fact the loss in $l$ in
the upper test compared to the unshifted one is at most $0.75\Delta/0.94$ by
\eqref{sum:e1870}, with $0.4386$ replaced by $0.439$. Also
$0.75(1+\rho)<0.99$. Thus by \eqref{sum:e1258}, with $w_0=0.99a$ and
$k=k_b$, it suffices to check
\[
(0.75\Delta/0.94-0.10)_+ w_0/k+\psi(0.23)<0.10d' .
\]
Use $w_0/k\le1.5$ and $d'>0.52$ for the first column and $d'>0.40$
thereafter.

Consequently, in \eqref{sum:e1667} take $1$ in place of $1.02$, and use the
new $C$. The expression $U(C-A_1)+S_1+M'J$ is less than $0.866$. Indeed, the
convexity argument for \eqref{sum:e1667} applies with $J'>-0.647$ and
$J>0.30$ and $J''>-2.25$. For the endpoint check in \eqref{sum:e1674}
increase each lower bound for $Q_*$ by $0.01$ and each upper bound for $C$
by $0.0011$. For example at $0.62$ with $Q_*=0.88$ we get at most
\[
1.328(0.5737-0.18887)+0.210+
0.3414(0.5737-0.1466-0.040\cdot0.229)<0.865 .
\]
The increase in the right side of \eqref{sum:e1667} is less than $0.004$
from using the lower bounds on $S$ reduced by $0.0046$, since the total
increment of the weights through $0.95$ is below $0.8$ by $U<1.328$,
$k_b<1.70$ and $M'<0.374$. This proves $D\le0.14$.

\par\medskip
\noindent\textbf{Step 9: The last reduction.}\enspace
For $e=0.14,0.12,0.08,0.05$, take $Q_*=0.994,0.994,0.997,0.998$
respectively. For $e=0.12$ retain $Q_*=0.994$, and for $0.997$ in the third
use \eqref{line} with $a_*=0.74$, $K=0.15$, $z_0=40$. Use \eqref{sum:count}
with the four choices of $Q_*$ and $h=Q_*-0.001$. The bounds for $\kappa$ in
\eqref{sum:e1479} apply since $V(h)\le13.9$ with $W_0=6.95$. Counting terms
with $28/27$ gives $D<0.089,0.076,0.043,0.033$, respectively. The count
using \eqref{hand:base} gives $|\beta_i|<0.60$ and all the critical points
lie in $\Omega$.

\subsection{Two estimates for \texorpdfstring{$24\le n\le27$}{24 <= n <= 27}}\label{steps24a}

For $24\le n\le27$ put $D_0=(D+\bar d)/2$ as in \sect{steps28}. We first
give a common bound for $D_0$, then show how the centering condition also
gives a better estimate for $M$.

\par\medskip
\noindent\textbf{Step 1: An absolute cap.}\enspace
We have $x_i\le0.075$. Indeed, take $H=2.31$ in \eqref{u32} without its
additional term, using $n,n-1,0.125$ in place of $32,31,0.16$. Thus the mean
of the $t_j$ over $j\ne i$ exceeds $\exp(-0.83)$ by comparison at $n=24$.
Suppose $x_i>0.075$. Then $0.693<q_i<0.746$ by \eqref{smallcap} and
\eqref{weight}. Apply the polynomial test \eqref{sum:obstruction}, with
$x_0=0.075$. Here are bounds at the first applicable endpoint, using
\begin{equation}\label{sum:e1904}
	P\le(1-\exp(-(\sqrt{d_i}+\sqrt{0.83})^2))^{11}
\end{equation}
and \eqref{doublezero} with $N\le27$.
\begin{equation}\label{sum:e1908}
	\begin{array}{c|ccccc}
		Q_0&d_i<&P<&|G(0)|<&h&m_0\\ \midrule
		0.712&0.146&0.103&0.75&0.14&0.0452\\
		0.730&0.092&0.059&0.58&0.26&0.0471\\
		0.746&0.042&0.026&0.34&0.45&0.0489
	\end{array}
\end{equation}
Here $XV/A>2.16$, $W/A<0.60$, $A<1.89$, so the replacement of $a$ by $A$ is
allowed. With the entries of \eqref{sum:e1908} the minima of the quadratic
parts in \eqref{sum:obstruction} exceed $0.165,0.198,0.32$ respectively.
Each full expression is positive by splitting at $5,6$ and using the minima
of both parts separately on the three intervals.

\par\medskip
\noindent\textbf{Step 2: Allowing the larger cap in the comparison on the cut.}\enspace
For $\xi\le0.50$ change only the last row of Table~\ref{cut:jointTab},
taking $\rho=0.013$. In \eqref{cut:finalX} replace $2.202$ by $2.208$. In
the seven rows of Table~\ref{cut:jointTab}, $D_1$ is at most
$1.16,1.21,1.27,1.32,1.35,1.384,1.415$, respectively, so the absorption
condition holds for $X\le0.075$. For $0.50\le\xi\le0.60$ use
$\rho=0.67,0.302$ on the two intervals in \sect{bothparts}, giving
$\kappa=0.787,0.865$. Above $0.60$ through $2/3$ take $\kappa=0.93$ by
\eqref{bothest}.

We detail why the bounds for $C$ in \sect{bothparts} still work. With
$U=\sqrt{q-k^2}/\mu$, $Z=Q(x)/\mu$ and $t=a_*/\mu$, we have
\begin{equation}\label{sum:e1922}
	t\le U/\sqrt3,\qquad U^2+t^2\le v_1^2,\qquad
	N/\mu\ge \sqrt{U^2+t^2}-t-Z/2
\end{equation}
in \eqref{sum:e1922} on the outer intervals, by the proof of
\eqref{onepoint} and \eqref{hand:potential}. Suppose $Z\le Z_0<C/4$, $v_1\le
V$ and $t\le A<V/2$. It suffices to check
\begin{equation}\label{sum:outer}
	\frac{3A^2-z^2}{A-z/2}\le C,\qquad
	V^2-A^2-Z_0^2\le C(V-A-Z_0/2),\qquad z=\min(Z_0,A).
\end{equation}
Indeed up to $U=\sqrt3 A$ use \eqref{angC} to check \eqref{sum:outer}. Above
this point take $Z=Z_0$ when comparing $U^2-Z^2$ with
$C(\sqrt{U^2+t^2}-t-Z/2)$. With $t=A$ we need only check the endpoints of
$3A^2\le U^2\le V^2-A^2$ by convexity. For still larger $U$ use
$t=\sqrt{V^2-U^2}$, since $t\le A<C/2$ makes $Ct-t^2$ increasing.
\begin{equation}\label{sum:e1932}
	\begin{array}{c|c|ccc}
		V& Z_0&A&C&\text{range of }\xi\\ \midrule
		1.283&0.19&0.36&2&{[0.50,0.54]}\\
		1.35&0.212&0.445&2&{[0.54,0.60]}\\
		1.415&0.237&0.38&1.97&{[0.60,2/3]}\\
		1.415&0.12&0.49&2.05&{[0.60,2/3]}\\
		1.415&0.052&0.70&2.26&{[0.60,2/3]}
	\end{array}
\end{equation}
The bounds on $A$ follow from $2D_1X/e_h(x)$ with $X=0.075$. The last three
rows of \eqref{sum:e1932} refer to the first three outer intervals in
Table~\ref{cut:outerTab}. In the remaining outer intervals the bounds for
$C$ are independent of $X$.

\par\medskip
\noindent\textbf{Step 3: The two integrals.}\enspace
For $1.30\le H\le0.075n$ with $n\max_{1\le i\le n-1}x_i\le H$ put
\begin{equation}\label{sum:e1946}
	F_n(H)=0.667n+0.307-2.79(1+\log H)+0.35H .
\end{equation}
With $F_n$ as in \eqref{sum:e1946} we have
\begin{equation}\label{u24}
	(n-1)\exp(-D)>F_n(H),\qquad (n-1)\exp(-D_0)>F_n(H)+0.14+0.215H .
\end{equation}
For the first inequality in \eqref{u24} use the integral leading to
\eqref{u29}, with the coefficients verified in \eqref{sum:e1932} and the
modified final entry of \eqref{cut:finalX}. The two gains proportional to
$n$ on $[0.60,2/3]$ in $\xi$ and below $0.4$ in $r$ total more than
$0.012n$. The gain between jumps exceeds $0.14$ since we have $0.628^2
n/(2(n+9))>0.14$. At the upper end we save more than $0.208$ by
\eqref{sum:e599} with $n\le27$ in place of $33$. The saving in the
coefficient of $H$ is at least
\begin{equation}\label{sum:e1954}
	0.188+0.130+3(0.143\cdot0.047+0.065\cdot0.072)/(2.025\cdot0.504)>0.35
\end{equation}
by the calculation in \eqref{sum:e1330}. Substituting \eqref{sum:e1954}
gives $a_0>0.54$ at $H=0.075n$ by checking $n=24$ and differentiating. Thus
the proof of the second bound in \eqref{u28} applies, since
$0.54(1-\exp(-0.8))/(2\cdot27)>0.1539/28$. The gain in the constant term is
greater than $0.00679n$, with a loss of at most $0.018$ when the gain
between jumps is reduced to $0.122$. This proves \eqref{u24}. At $n=26,27$
taking $H=0.075n$ gives $D<0.605$, $D_0<0.564$.

\par\medskip
\noindent\textbf{Step 4: A lower bound for the unweighted second moment.}\enspace
In \eqref{jmean}, for any $n$, one can take
\begin{equation}\label{uprime}
	u'\ge u\exp(u-D).
\end{equation}
In fact put $f=F'(0)$. Keeping just the linear term in \eqref{dist} and
using $\av\beta=0$ gives
\[
\av(|\beta_i|^2d_i)\ge \av|\beta_i(f-\bar\beta_i)|^2
\ge |\av(\beta_i(f-\bar\beta_i))|^2=u^2 .
\]
Apply Jensen's inequality to $u'=e^{-D}\av(|\beta_i|^2\exp d_i)$ with
weights $\lambda_i|\beta_i|^2/u$ if $u>0$.

Here is a direct maximization for the test of \eqref{jtest}. Take
$K\ge\pi/(2W)$ with $Ky_*<\pi/2$ and let $B=Q_*(2-Q_*)/a_*-1>4K^2$. If
\begin{equation}\label{critQ}
	\frac{s-1}{s+1}\exp\left(-\frac{\arctan(2Ks/B)}K\right)<1-Q_*,
	\qquad s=\sqrt{\frac{1+B}{1-4K^2/B}},
\end{equation}
then the test excludes a crossing along the radius. In fact if \eqref{jtest}
holds, substitute $s'=f_1(z)>1$. Then the left side in \eqref{critQ} with
$s'$ in place of $s$ is at least $1-Q_*$. Its maximum on $s'>1$ occurs at
$s$, as follows by equating $2/((s')^2-1)$ and $2B/(B^2+4K^2(s')^2)$.

\subsection{Verification for \texorpdfstring{$n=26,27$}{n=26, 27}}\label{steps26}

Assume $n=26,27$. We give the data for the larger intervals of the
comparison, retaining the gains in both \eqref{u24} and \eqref{uprime}.

\par\medskip
\noindent\textbf{Step 1: The exponent.}\enspace
Take $D_0\le e\le d\le0.605$, $D\le d$, $b=2e-d\ge0$. Use $b_2,R,h,C,x$ from
\eqref{sum:e1748} with
\begin{equation}\label{sum:e1984}
	A=25\arctanh(Ch),\qquad J=[\log(1.095(C^{-1}-0.375C))]_+ .
\end{equation}
Then $\gamma R\ge(n/26)(A\exp x+x-J)$ by the radial integral \eqref{rad35}
with the constants in \eqref{sum:e1984}. For the factor $n/26$ note that
$x-J\le\arctanh(Ch)$, using $x\le2e$ for $e\le0.2$ and $2e-J<0.10$ for
$e\ge0.2$. Thus whenever $gR\le A-J$ we may use \eqref{sum:e1761} and we
have
\begin{equation}\label{sum:e1988}
	\log(26\gamma/(ng))\ge x+\rho\min(e,x)
\end{equation}
if $\rho\ge0$ satisfies the endpoint test for \eqref{ret28}. We will only
use this with $J+1\ge2e$.

By $G\le\bar d u-u^2/2$ and $\bar d\le 2e-D$, both $x$ and $e$ are at least
\[
b(1-u)+u^2/2-\log(1+u).
\]
In particular to obtain $a\ge a_*$ from \eqref{jmean} it suffices that, with
$B\le(1-C_1/g)\exp(-d)/(1+j)$ positive and $L=B/2+B^2+B^3/3$,
\begin{equation}\label{uprimea}
    \log(26 a_*/g) \le (1+\rho)b-d-j-0.054L
    -\frac{((1+\rho)b+\rho-B-0.27L)_+^2}
    {4(0.5+0.86\rho+B+B^2/2)} .
\end{equation}
Here $C_1$ is the constant denoted by $C$ in \eqref{jmean}. Indeed use
$\log(1+u)\le u-0.36u^2$ and
\begin{equation}\label{sum:e2004}
	-\log(1-Bu\exp u)\ge Bu+(B+B^2/2)u^2+Lu^3,
	\qquad u^3\ge0.27u-0.054 ,
\end{equation}
by \eqref{uprime}. Substitution of \eqref{sum:e2004} gives a quadratic lower
bound for $\log(26a/g)$, which we minimize.

When $g\ge5.37$, $W\ge3.83$ we may take $j=0.009$, $C_1=3.2,2.30$ for
$\lambda=0.40,0.20$ respectively. In the estimate leading to
\eqref{eq:boundary-terms}, take $a_1=0.79$, $a_2=0.60$, round the quadratic
coefficient of $V$ down to $0.78$, and use $E_W(2)<0.057$. All the
coefficients in the polynomial comparison remain positive. At $g\ge5.58$,
$W\ge3.98$ and at $g\ge6.79$, $W\ge4.84$ we revert to the original bounds.

\par\medskip
\noindent\textbf{Step 2: The first comparisons.}\enspace
We have $S(0.80)>0.403$, and from $0.88$ through $0.95$ we have
\eqref{locations} after a subtraction of $0.010$. Use \eqref{sum:cut} and
\eqref{sum:e1337}, with an extra cost at most $1.95(1/26-1/30)/0.8^2$ at
$0.80$ and $1.4625(1/26-1/30)/0.88^2$ in the other comparisons. For
$g=5.37$, $W\ge3.83$ we get $Q\ge0.60$ as in \sect{sec:steps}. Indeed if
$Q<0.60$, then at $q_i>0.80,0.90$ respectively, $T_i>1.25,1.53$ by
\eqref{gain} with $y=0.88,0.65$. But
\[
Z\av T<0.411<0.403\cdot0.80+0.223(0.81\cdot1.53-0.80).
\]
At $r=0.96,0.97,0.98$ we always use $S(r)\ge I(r)/2$ by \eqref{cut:whole}.
Thus the last three entries of \eqref{locations} need no correction.

Use the following three comparisons in order, applying \eqref{uprimea} and
\eqref{critQ}.
\begin{equation}\label{sum:e2020}
	\begin{array}{c|cc|ccc|cc|ccc}
		&d&e&g&\rho&\omega&B&a_*&Q_*&K&\text{left in \eqref{critQ}}<\\ \midrule
		1&0.605&0.564&5.37&0.34&2.44&0.218&0.190&0.84&0.411&0.145\\
		2&0.605&0.564&5.37&0.34&2.44&0.309&0.200&0.86&0.411&0.136\\
		3&0.574&0.540&5.81&0.31&2.40&0.350&0.223&0.88&0.380&0.118
	\end{array}
\end{equation}
In \eqref{sum:e2020} the column $B$ refers to \eqref{uprimea}. To complete
the path in the first two comparisons take $\sqrt u\le\sqrt{\tanh e}<0.716$
and $\exp(-y_*/\gamma)>0.69$. For the third comparison the upper bound on
$\sqrt u$ and the lower bound on $\exp(-y_*/\gamma)$ are $0.703,0.694$
respectively. In all three the additional radial segment has
pseudohyperbolic length, measured by the distance between its endpoints,
below $0.053$ and $E_{3.83}(1.78)<0.07$.

To justify the last row of \eqref{sum:e2020} use \eqref{cap2} after the
second comparison, and then use it once again with the third. Set
$t=a\log(g/V)+c$ as in \eqref{tangL}, using $a\omega$ in the test. Use $e$
in the bound for $G$ and take $W_0=3.83,4.14$ in the two applications,
respectively.

\begin{equation}\label{sum:e2032}
	\begin{array}{c|cc|cccc}
		Q_*&a&\nu&q&V<&t>&d_i>\\ \midrule
		0.86&0.94&0.65&0.59,\ 0.80&1.334,\ 3.60&1.493,\ 0.560&0.58,\ 0.07\\
		0.88&0.94&0.665&0.577,\ 0.65,\ 0.82&1.20,\ 1.56,\ 3.60&1.666,\ 1.419,\ 0.633&0.685,\ 0.55,\ 0.10\\
		0.88&0.75&0.50&0.82,\ 0.85&3.60,\ 5&0.768,\ 0.522&0.19,\ 0.10
	\end{array}
\end{equation}
Below the first endpoints in \eqref{sum:e2032} use Lemma~\ref{abscap} with
maximizing parameters below $0.204,0.197$ respectively, and above
$0.80,0.85$ just use \eqref{weight}. This gives $H=1.61$ and then $H=1.52$,
with $n X_{0.65}\le1.39$ in the second case. Thus after the first comparison
\eqref{u24} gives $D<0.574$ and $D_0<0.540$. After the second add
\begin{equation}\label{sum:e2041}
	2.31\cdot0.13(0.657-0.65^2)
\end{equation}
to both right sides of \eqref{u24} by integrating the improved bound on
$nX_r$ in \eqref{sum:e2041} on $[0.65^2,0.657]$ in $y$. This proves
$D<0.560$ and $D_0<0.528$.

\par\medskip
\noindent\textbf{Step 3: Further bounds on the individual terms.}\enspace
With $d=0.560,e=0.528$, take $g=6.03$, $\rho=0.30$, $\omega=2.40$, $B=0.363$
in \eqref{uprimea}. Thus $a\ge0.233$. Apply \eqref{critQ} with $Q_*=0.89$,
$K=0.366$. Here $\sqrt u<0.696$, $\exp(-y_*/\gamma)>0.693$ and the path
comparison still applies. Take $W_0=4.30$ in \eqref{cap2}, with the
parameters in \eqref{sum:e2048}.
\begin{equation}\label{sum:e2048}
	\begin{array}{c|c|cccc}
		a&\nu&q&V<&t>&d_i>\\ \midrule
		0.94&0.685&0.575,\ 0.65,\ 0.82&1.16,\ 1.50,\ 3.36&1.733,\ 1.492,\ 0.734&0.732,\ 0.59,\ 0.134\\
		0.75&0.50&0.82,\ 0.862&3.36,\ 5.40&0.847,\ 0.492&0.20,\ 0.10
	\end{array}
\end{equation}
Below $0.575$ take the maximizing parameter less than $0.196$. Thus $n\max_{1\le i\le n-1}x_i\le1.46$, $nX_{0.65}\le1.35$. Adding $2.31\cdot0.11(0.684-0.65^2)$ to
\eqref{u24} gives $D<0.554$ and $D_0<0.522$.

\par\medskip
\noindent\textbf{Step 4: The range $0.41<D\le0.555$.}\enspace
Take the entries of \eqref{sum:e2059} on the intervals ending at $d$, always
with the left endpoint excluded. The first bound on $Q$ is already known.
The five others follow by \eqref{uprimea} and \eqref{critQ}. For instance in
the last column the right side of \eqref{uprimea} exceeds $0.062$, and the
left side in \eqref{critQ} is below $0.0595$. The path comparison uses
$\exp(-y_*/\gamma)>0.68$, $\sqrt u<0.694$ and $E_{4.36}(2.23)<0.04$.
\begin{equation}\label{sum:e2059}
	\begin{array}{c|rrrrrr}
		d&0.555&0.53&0.51&0.49&0.465&0.44\\ \midrule
		e&0.522&0.522&0.51&0.49&0.465&0.44\\
		g&6.15&6.15&6.38&6.77&7.26&7.82\\
		\rho&0.30&0.30&0.28&0.26&0.235&0.217\\
		B&&0.378&0.393&0.413&0.453&0.477\\
		a_*&&0.250&0.264&0.280&0.299&0.320\\
		K&&0.359&0.346&0.326&0.304&0.282\\
		Q\ge&0.89&0.90&0.91&0.92&0.93&0.94
	\end{array}
\end{equation}

In the budget comparisons, $Q_*$ is the largest of $0.89,0.90,\ldots,0.96$
not exceeding $Q$. Take $h=Q_*-0.013$, $U=h^{-2}$ and $W_0=4.36$. We use
$B_i'$ and $b'$ from \eqref{sum:e1179} with $d'=D$, $\eta=0.23$. We write
$M$ for the multiplier of $B_i'/b'$ and interpolate $1/M$ linearly in $D$
between the knots in \eqref{sum:e2073}. The second row lists $M$.
\begin{equation}\label{sum:e2073}
	\begin{array}{c|rrrrrrr}
		D&0.555&0.53&0.51&0.49&0.465&0.44&0.41\\ \midrule
		M&0.398&0.362&0.324&0.295&0.262&0.230&0.200
	\end{array}
\end{equation}

\par\medskip
\noindent\textbf{Step 5: Interpolation.}\enspace
We adapt the first row of Table~\ref{rad:curvTab} to $W_0=4.36$. We have
$v/y<0.326$, $v/z<0.455$. In \eqref{sum:e2091}, either $\theta\le0.65$ and
$\nu\le0.822$ or $\nu\le0.81$ and $\theta\le0.70$, with $v\le8.72/6.77$ when
$\nu\le0.81$ and $\theta\le0.70$. In both ranges $a^2\le0.57$, using
$v\le8.72/7.26$ if $\theta=0.70$. For $y\le2.24$ we even have $a^2\le0.50$,
since $v<0.731$. Use $1.50+0.571y+0.0134y^2$ and $2$ as the two upper bounds
in this range. With $B=4.36/\pi>1.38$ the three lower bounds for $w$ in the
first half can now be taken to be $0.43,0.30,0.15$ by the exact formula.
Thus the bounds for $A$ are $2.30,2.50,0.92y+1.09$ through $y=1.8$. For
larger $y$ in the first half use \eqref{rad:Asecond}. In the second half up
to $3\pi/4$ take $w>-0.51$, $w\ge-0.72(z-\pi/2)$ and replace $1.42$ by
$1.38$. Compare $1.96-0.58(z-\pi/2)$ with $1.57/z+0.813+0.028z$ through
$z=2.1$, then use $A/z>1.77$ up to $3\pi/4$. For $z\ge3\pi/4$ use
\eqref{rad:Az} with $\sin z<0.708$ up to $2.50$ and $\sin z<0.60$
thereafter.

For the logarithmic convexity test \eqref{rad:logconv}, used also in the
first two comparisons, $W_0\ge3.83$ suffices. For $w<0$ we have $y>1.91$. If
$w\ge-1/2$, the second term is at least $\pi/(2\sqrt{1+2.22^2})$ in addition
to the first, which exceeds $0.955$.

\par\medskip
\noindent\textbf{Step 6: The scalar tests.}\enspace
Use $r=0.65$, $k=(r^{-2}-U)/M$ and the two scalar inequalities
\eqref{sum:e1619}. Put
\begin{equation}\label{sum:e2087}
	l=l_0+0.94(d-D)+0.94(1.300-U),\qquad \mu=0.10,\quad c=0.670 .
\end{equation}
Use \eqref{sum:e2087} with the data in \eqref{sum:e2091}. In the first
column only, replace $HD$ in the numerator on the right of \eqref{sum:e1619}
by $H(1.044-D)$, since $G\le(1.044-D)u-u^2/2$. In \eqref{sum:e2091} the
parameter $s$ denotes the slope of the tangent to $\psi$ in \eqref{rad:Ft}.
\begin{equation}\label{sum:e2091}
	\begin{array}{c|rrrrrr}
		d&0.555&0.53&0.51&0.49&0.465&0.44\\ \midrule
		U\le&1.301&1.272&1.244&1.216&1.190&1.165\\
		l_0&2.121&2.151&2.170&2.194&2.220&2.252\\
		\sigma&1.222&1.222&1.204&1.185&1.161&1.145\\
		s&0.80&0.86&1&1.22&1.40&1.62\\
		\nu&0.82&0.822&0.82&0.805&0.81&0.80\\
		\theta&0.65&0.65&0.65&0.66&0.70&0.70
	\end{array}
\end{equation}
To see the choice of $l$ use the upper bounds for $V(0.65)$ in the range
from $0.645$ to $0.62$ increased by $0.005$ at $W_0=4.36$. Indeed
\begin{equation}\label{sum:e2103}
	l_0+0.94(1.300-U)\le 0.94\big(\log(g/V(0.65))+(1+\rho)b\big)+0.185
\end{equation}
by substitution, and $\min(e,x)\ge b-G-\log(1+u)$ in the exponent bound.

For the tests take $1.11$ and the upper bound as endpoints for $U$, and
check the endpoints of the intervals for $D$, using the chord correction for
$kD$ given by \eqref{sum:chord}. For $H(1.044-D)$ use just the chord as this
expression is convex in $D$. For example, in the second column at $D=0.51$
and $U=1.11$, $k<3.880$ and the correction is below $0.0021$. The modified
left side exceeds $0.116$ and the modified right side is below $0.111$.

\par\medskip
\noindent\textbf{Step 7: The lower sum.}\enspace
We verify that \eqref{sum:e1157} applies. At the first six radii the proof
works since $0.80+3.4\cdot1.46/26<1$. At $0.65$, $0.81+3.65\cdot1.35/26<1$.
Up to $1.40$ on the outer interval, use \eqref{sum:outer} with $A=0.30$,
$V=1.275$, $Z_0=0.242$, $C=2$. This gives the required absorption since here
$2D_1X_{0.65}/e_h(1.40)<0.30$.

Since $M/(D+\psi(\eta))$ is bounded below by the ratio at the smaller
endpoint of each interval, \eqref{insert33} gives weights
$0.55,0.66,0.77,0.88,1$ at the five radii from $0.45$ through $0.65$. Indeed
$0.94AM/(D+\psi(\eta))>0.68$. At $0.45$ we have $V<0.80$, hence may take
$l=2.69$ in the test for $P_1$ with $a=0.86,c=0.586$ in \eqref{sum:e754}.
This gives $(D+\psi(\eta))k_0=1.67$, using $\sigma\le1.222$. Use
\eqref{sum:e1223} with $54$ in place of $62$, and with $U>1.11$. We obtain
\begin{equation}\label{sum:e2114}
	\begin{array}{c|rrrrrr}
		d&0.555&0.53&0.51&0.49&0.465&0.44\\ \midrule
		M/(D+\psi(\eta))>&0.647&0.601&0.568&0.530&0.490&0.455\\
		v_0&0.55&0.55&0.55&0.53&0.50&0.48\\
		\text{lower sum}>&0.871&0.871&0.871&0.869&0.865&0.862
	\end{array}
\end{equation}
For example, the first lower sum exceeds
\[
0.55\cdot0.9438+0.11(0.8139+0.7961+0.7738)+0.12\cdot0.7554 .
\]

\par\medskip
\noindent\textbf{Step 8: The upper sum.}\enspace
Take the choice of upper radii from \sect{sum:645} and the coefficients
$k_*$ in \eqref{sum:delta}. Use only $\Delta=0.02,\ldots,0.07$. We may take
$k_b=k_*$ except that at $0.02$ we use $0.26$. Indeed at $W_0=4.36$ replace
the first $y$ by $2.93$ and increase the others by a factor $1.01$, so
$E_{W_0}(y)<\Delta$. In the proof of \eqref{cheap}, take $w=0.975a$ in place
of $0.99a$. With $l_*$ from that table use
\begin{equation}\label{sum:e2129}
	l=l_*-\Delta_1+0.75(0.555-\max(0.53,D)),\qquad
	\Delta_1=0.200 \text{ at } 0.02,\quad 0.185 \text{ otherwise}.
\end{equation}
For \eqref{sum:e2129} use the lower bound on $\log\gamma$ in
\eqref{sum:e1988} as in \eqref{sum:e2103} and the tangent of slope $0.75$ in
\eqref{tangL}. With $d_0=1.044-D$ above $0.53$, and $d_0=0.522$ otherwise,
the tests reduce to
\begin{equation}\label{sum:e2134}
	al-c-k_b(D+0.02861)\ge
	\frac{(w(1+d_0)-(1-d_0)k_b)_+^2}{2(1.72w+k_b)} .
\end{equation}
Check \eqref{sum:e2134} at $0.555,0.53$, taking both values of $d_0$ at
$0.53$. For example at $0.555$ and $\Delta=0.02$ the left side exceeds
$0.138$ and the right side is below $0.134$.

Set $C=(26/27)\exp(-D)\ge Z$. Each lower sum must be at most
\begin{equation}\label{sum:e2141}
	C(U+M)-P-MT .
\end{equation}
For \eqref{sum:e2141} we use the following lower bounds on the contribution
$P+MT$ of the upper radii.
\begin{equation}\label{sum:e2145}
	\begin{array}{c|rrrrrrrr}
		Q_*&0.89&0.90&0.91&0.92&0.93&0.94&0.95&0.96\\ \midrule
		U\le&1.3003&1.2711&1.2430&1.2157&1.1893&1.1638&1.1391&1.1152\\
		P\ge&0.0318&0.0257&0.0194&0.0145&0.0110&0.0074&0.0042&0\\
		T\ge&0.1163&0.0954&0.0747&0.0575&0.0427&0.0269&0.0114&0
	\end{array}
\end{equation}

Indeed, use the lower bounds for $A_1,A_2$ in \eqref{sum:A12}. Take
$P=UA_1-S_1$, $T=A_2-0.04e_1$ where $e_1$ is the term $e_b$ of the first
upper radius. If $Q_*\le0.92$, subtract also
\begin{equation}\label{sum:e2155}
	0.010\big((U+M k_{0.95})\cdot0.95^2-1\big)
\end{equation}
from $P+MT$ for the loss in $S$ through $0.95$. Applying \eqref{highsum}
with the correction \eqref{sum:e2155} gives \eqref{sum:e2145}.

On inserting \eqref{sum:e2145} into \eqref{sum:e2141} the upper bound
decreases from column to column since $C>0.552$, $M\le0.398$. It is convex
in $D$ between the given endpoints. Indeed for $\lambda=M'/M$ with the prime
here indicating differentiation, the second derivative of $M(C-T)$ divided
by $M$ is $2\lambda^2(C-T)-2\lambda C+C>0$, since $\lambda>3$. At the seven
endpoints in decreasing order take
\[
C<0.553,\ 0.567,\ 0.5784,\ 0.5901,\ 0.6051,\ 0.6203,\ 0.6392 .
\]
The six resulting upper bounds on the successive intervals are
$0.869,0.867,0.867,0.866,0.861,0.860$. Each upper bound is smaller than the
corresponding lower sum in \eqref{sum:e2114}, proving $D\le0.41$.

\par\medskip
\noindent\textbf{Step 9: The smaller values of $D$.}\enspace
For $D\le d$ use $e=d$. In \eqref{uprimea} omit the cubic term, so that one
can use $L=0$ throughout, and take $B=0.50$, $j=0.002$. Here are sufficient
entries for that comparison and \eqref{critQ}.
\begin{equation}\label{sum:e2168}
	\begin{array}{c|rrrrrrrr}
		d&0.41&0.37&0.34&0.30&0.255&0.21&0.15&0.08\\ \midrule
		g&8.50&9.48&10.25&11.44&12.80&14.40&16.80&20\\
		\rho&0.20&0.16&0.14&0.12&0.10&0.08&0&0\\
		a_*&0.350&0.384&0.410&0.455&0.500&0.56&0.644&0.76\\
		K&0.260&0.233&0.215&0.193&0.173&0.154&0.132&0.111\\
		Q_*&0.95&0.96&0.97&0.98&0.986&0.992&0.996&0.998
	\end{array}
\end{equation}
In each case $\exp(-2y_*/g)>\tanh d$. For instance at $0.30$ the right side
of \eqref{uprimea} is $0.034$ and the left side in \eqref{critQ} is below
$0.0199$.

For $0.21<D\le0.41$ it suffices to check \eqref{sum:e1619} at $r=0.55$. Take
$h=Q_*-0.003$, $U=h^{-2}$, $W_0=5.90$, keeping $\eta=0.23$. We have $n\max_{1\le i\le n-1}x_i\le1.24$. Indeed use \eqref{cap2} with $\nu=0.68$, $g=8.50$, $d=0.41$,
$\omega=0.94\cdot2$, $t=0.94\log(g/V)+0.185$. At $0.49,0.90$ use
$V<0.77,4.80$ and $d_i>1.216,0.12$, respectively. Below $0.49$ take the
maximizing parameter of Lemma~\ref{abscap} below $0.158$. Above $0.90$ use
\eqref{weight}.

Use $M=(0.55^{-2}-U)/k$ with $k$ linear between the entries of
\eqref{sum:e2183}. The remaining rows apply on the interval with the
indicated upper endpoint, using $l=l_0+0.94(d-D)$.
\begin{equation}\label{sum:e2183}
	\begin{array}{c|rrrrrr}
		d&0.41&0.37&0.34&0.30&0.255&0.21\\ \midrule
		k&8.86&10.85&12.5&14.75&17.75&23.50\\
		l_0&2.737&2.780&2.810&2.860&2.920\\
		\sigma&1.128&1.091&1.072&1.053&1.034\\
		s&2.2&2.60&2.95&3.45&4\\
		\theta&0.81&0.81&0.82&0.84&0.85
	\end{array}
\end{equation}

Here $\nu=0.83$, $\mu=0.10$, $c=0.670$, and we have $V(0.55)<0.92$. Check
\eqref{sum:e1619} at both endpoints of each interval with the correction
\eqref{sum:chord}. For example, in the first interval at $0.37$ the
correction is $0.0199$, the left side in the second test exceeds $0.080$ and
the right side is zero. For Lemma~\ref{interp} we may use the second row of
Table~\ref{rad:curvTab}. Indeed $v/y<0.237$, $v/z<0.443$ and
$a^2\le0.83^2(1-0.15\exp(-1.43))^2<0.65$. This gives the bound
$1.65+0.809z+0.027z^2$, which is smaller than the second bound in $z$ in
Table~\ref{rad:curvTab} through $z=2.5$. Thereafter $A/z>1.99$ suffices.

Throughout we have $M/(D+\psi(\eta))>0.40$ by comparison at the endpoints.
Hence $0.94AM/(D+\psi(\eta))>0.84$ in the scalar tests. For \eqref{lowbase}
take $V(0.35)<0.51$, $l=3.21$, $a=0.95$, $c=0.801$ in \eqref{sum:e754},
giving $(D+\psi(\eta))k_0=1.95$. With $U>1.03$, $\exp(-D+\eta)>0.83$
\eqref{sum:e1223} applies with $54$ in place of $62$. Thus use $v_0=0.46$
and the weights in \eqref{sum:e779} for $r=0.55$, obtaining the lower bound
\[
0.46\cdot0.9523+0.12\cdot0.8566+0.13\cdot0.8460
+0.14\cdot0.8303+0.15\cdot0.8124>0.887 .
\]
On the other hand $(26/27)\exp(-D)(U+M)<0.885$ by checking the endpoints, by
the convexity of the left side in each interval of \eqref{sum:e2183}. This
proves $D\le0.21$.

\par\medskip
\noindent\textbf{Step 10: The last reduction.}\enspace
For $d=0.21,0.15,0.08$ use the entries for $g,Q_*$ in \eqref{sum:e2168} with
$h=Q_*-0.001$, $W_0=6.95$. We obtain $nx_i\le\kappa$ through $q_i=h$ with
$\kappa=0.88,0.81,0.76$, respectively. Below $0.35$ use \eqref{xlin}. Use
\eqref{cap2} from $0.35$ to $0.65$ with $(a,\nu)=(0.94,0.77)$ and from
$0.65$ to $h$ with $(a,\nu)=(0.75,0.55)$, always with $t=a\log(g/V)+c$ as in
\eqref{tangL} and with $\omega=2a$ in the test. The upper bounds
$0.447,1.20,13.9$ on $V$ at $0.35,0.65,h$ respectively give the stated
results. For instance at $h$ we get $d_i>0.154,0.240,0.338$, respectively.

Using $n/(n-1)\le26/25$ in \eqref{sum:count} and multiplying numerator and
denominator by $h^2$ gives
\begin{equation}\label{sum:e2207}
	1-\exp(-D)\le \frac{26(1-h^2)}{25(1-\kappa h^2)} .
\end{equation}
Substitution in \eqref{sum:e2207} gives $D<0.15,0.08,0.026$ in succession.
Now every $nx_i$ is at least $1-26\cdot0.00603>0.84$. Thus all the critical
points lie in $\Omega$, with $q_i>0.997$, $t_i>0.83$ and $|\beta_i|<0.60$ by
\eqref{hand:simple}.

\subsection{Excluding critical points near the marked end of the radius}\label{nocrit}

The test \eqref{critQ} uses only the derivative at the marked
boundary point. We can strengthen the test by excluding critical
points from a disk tangent to the unit circle at that point.
It is convenient to map the disk to a half-plane. Write
$\HH=\{u:\Rea u>0\}$.

\begin{lem}\label{cone}
	Let $J$ be holomorphic in $\HH$ with $\Rea J(u)\ge A\Rea u$ for some $A>0$,
	and let $K>0$. Suppose
	\begin{equation}\label{sum:e2218}
		J^2+2(u^2+K^2)J'-1
	\end{equation}
	has no zeros for $\Rea u>c$, where $c>0$. Given $s_0,\Delta>0$ put
	\begin{equation}\label{sum:e2222}
		q(t)=\Delta\left(1+t+(1-t/4)s_0^2/c^2\right).
	\end{equation}
	If for $0\le t\le4$ we have
	\begin{equation}\label{conetest}
		(1-2AK^2)(1-t/4)/c^2+2At-A(A+2)
		>q(t)^2+2q(t)\left(A+1+t+K^2(1-t/4)/c^2\right),
	\end{equation}
	then $\Rea J(s)>(A+\Delta)s$ for $0<s\le s_0$.
\end{lem}
\begin{proof}
	Suppose $\Rea H(s)\le\Delta s$ at one such point for $H(u)=J(u)-Au$. Write
	$u=X+i Y$, $h=\Rea H(u)$. By Schwarz--Pick,
	\begin{equation}\label{sum:e2234}
		|H'(u)|\le h/X,\qquad
		|H(u)-i\Ima H(s)|\le\frac{|u|^2+s^2}{sX}\Rea H(s).
	\end{equation}
	The second bound in \eqref{sum:e2234} follows by mapping the half-plane to
	the disk at $s$, using $(1+r)/(1-r)\le2(1+r^2)/(1-r^2)$ at
	$r=|(u-s)/(u+s)|$. Both bounds include imaginary constants.
	
	Deform $J$ from $Au$ to $Au+H$ by using $J_\lambda=Au+\lambda H$,
	$0\le\lambda\le1$. On the curve $X^2=c^2+Y^2/4$, put $t=Y^2/X^2$. Since
	$1/X^2=(1-t/4)/c^2$, the second inequality in \eqref{sum:e2234} gives
	$\lambda h/X\le q(t)$ by \eqref{sum:e2222}, so
	\begin{equation}\label{sum:e2241}
		\Rea\!\left(J_\lambda^2+2(u^2+K^2)J_\lambda'-1\right)
		\le X^2(A+q(t))^2+2A(X^2-Y^2+K^2)
		+2(|u|^2+K^2)q(t)-1<0
	\end{equation}
	by \eqref{conetest}. In the region $X^2\ge c^2+Y^2/4$, as $|u|\to\infty$
	\eqref{sum:e2234} and $X\ge \lvert u\rvert/\sqrt5$ give
	\begin{equation}\label{sum:e2247}
		|H(u)|/|u|\le\sqrt5\Delta+o(1),\qquad
		|H'(u)|\le5\Delta+o(1).
	\end{equation}
	By \eqref{sum:e2247} the change in \eqref{sum:e2218} along the deformation,
	divided by $u^2$ has modulus at most $5\Delta^2+(2\sqrt5 A+10)\Delta+o(1)$.
	This is less than $A(A+2)$ since \eqref{conetest} at $4$ implies
	$50\Delta<6A$.
	It follows that for all sufficiently large $R$ the function
	\[
	J_\lambda^2+2(u^2+K^2)J_\lambda'-1
	\]
	does not vanish on the part of $|u|=R$ with $X^2\ge c^2+Y^2/4$.
	Indeed, for $\lambda=0$ the quotient by $u^2$ tends to $A(A+2)$,
	and the error bound from \eqref{sum:e2247} is uniform in $\lambda$.
	On the other part of the boundary, $X^2=c^2+Y^2/4$, nonvanishing
	follows from \eqref{sum:e2241}. By the argument principle the number of
	zeros
	in the bounded region between the two curves is independent of
	$\lambda$. At $\lambda=0$ the function is
	$A(A+2)u^2+2AK^2-1$ and has a positive zero at
	\[
	\sqrt{(1-2AK^2)/(A(A+2))}>c
	\]
	by \eqref{conetest} at $t=0$. Hence there is also a zero
	with $\Rea u>c$ at $\lambda=1$, contrary to the hypothesis
	on \eqref{sum:e2218}.
\end{proof}

\par\medskip
\noindent\textbf{Step 1: Application to the boundary derivative.}\enspace
Keep the assumptions for \eqref{critQ}, with $K\ge\pi/(2W)$. Suppose also
\begin{equation}\label{horocone}
	\max_{1\le i\le n-1}x_i <2c\gamma x_0 .
\end{equation}
Put
\[
a=\gamma\sigma/M,\qquad \sigma_*=Q_*(2-Q_*),\qquad
A_0=\frac{2a_*}{\sigma_*-a_*},\qquad 0<a_*\le a.
\]
We are testing the possibility $Q<Q_*<1$, in which case
$a<\sigma\le\sigma_*$. Take
\begin{equation}\label{sum:e2270}
	A_1=A_0+(1+2/A_0)\Delta,\qquad \Delta\le A_0^2/2,
\end{equation}
and suppose \eqref{conetest} holds for $A_0\le A\le A_1$. The left side of
\eqref{conetest} minus its right side is concave in $A$, so it suffices to
check the endpoints $A_0,A_1$ in \eqref{sum:e2270}. Then the test
\eqref{critQ} may be used with $B=2/(A_0+\Delta)$ if $B>4K^2$, provided
\begin{equation}\label{shorttest}
	2A_0s_0^2\ge 1-A_0^2s_0^2,\qquad
	\frac{1-A_0s_0}{1+A_0s_0}
	\exp\big(-\arctan(K/s_0)/K\big)<1-Q_* .
\end{equation}

Indeed, on $0<\Rea t<\pi/(2K)$ use the right half-plane coordinate
$u=K\cot(Kt)$. Write
\begin{equation}\label{sum:e2281}
	G(t)=\exp(t)Y(\exp(-t/\gamma)),\qquad J(u)=(1+G(t))/(1-G(t)).
\end{equation}
By Lemma~\ref{lem:julia}, as in the derivation of \eqref{eq:boundary-path},
$\Rea J(u)\ge A\Rea u$ with $A=2a_*/(\sigma-a_*)$. Differentiating
\eqref{sum:e2281} shows that a zero of \eqref{sum:e2218} would imply
$G'(t)=G(t)$, hence $\exp(-t/\gamma)=\beta_i$ for some $i$. But
\begin{equation}\label{sum:e2285}
	\Rea\frac{1+\exp(-t/\gamma)}{1-\exp(-t/\gamma)}
	\ge2\gamma\Rea(1/t)\ge2\gamma\Rea u .
\end{equation}
For the first inequality of \eqref{sum:e2285} use the partial fractions of
$\coth$, whose other terms have positive real part. For the second use the
formula for the real part of $\cot$, with $v\sin v\le2(1-\cos v)$ on
$0<v<\pi$ and $\cosh w-1\ge w^2/2$ for real $w$. Thus \eqref{horocone}
excludes zeros for $\Rea u>c$.

On the real radius put $y=t$ and $s=K\cot(Ky)$. For $s\le s_0$ it follows
that
\begin{equation}\label{sum:e2292}
	\Rea J(s)\ge s(A_0+\Delta)\sigma_*/\sigma .
\end{equation}
For $A\le A_1$ use Lemma~\ref{cone} and the increase of $(A+\Delta)(1+2/A)$
for $A\ge A_0$. For $A\ge A_1$ use the original bound $As$ and
$A+2\ge(A_0+\Delta)(1+2/A_0)$.

In \eqref{dcond} put $b=\exp(-y)$ and replace its parameter $s$ by
$\sigma/(s(A_0+\Delta)\sigma_*)$. Increase $Q,\sigma$ to $Q_*,\sigma_*$ as
in the passage from \eqref{sum:disk} to \eqref{sum:barrier}, using the last
assertion of Lemma~\ref{thedisk} by a limit as its subtracted constant
decreases to zero. By \eqref{sum:e2292} this gives \eqref{critQ} with
$B=2/(A_0+\Delta)$. For $s\ge s_0$ use just the original bound. The quantity
\[
\frac{1-A_0s}{1+A_0s}\exp(-\arctan(K/s)/K)
\]
decreases wherever it is positive on $[s_0,\infty)$ by \eqref{shorttest}.
Thus no crossing is possible for $s\ge s_0$.

\subsection{The initial integral for \texorpdfstring{$n=24,25$}{n=24, 25}}\label{integral24}

Suppose $n=24,25$. We claim that for $1.45\le H\le0.075n$, $n\max_{1\le i\le n-1}x_i\le H$,
we may add $0.14$ to both right sides in \eqref{u24}.

\par\medskip
\noindent\textbf{Step 1: Shortening the arc.}\enspace
Use $L=1$ on $2/3\le x=\xi\le\xi(\sqrt{0.88})<0.905$. We first estimate the
fraction of the saving in Lemma~\ref{ricci} that we may retain. Work with
the original strip, so $\theta=b=1$ in the notation of \eqref{widercost}.
For the coefficient of $\int EN$ from the strip comparison we may use
\[
C_2=\frac{(v+a)V}{2\pi(1-9/32)} .
\]
Indeed, put $t=a_*/\mu$, $Y=\sqrt{q-k^2+a_*^2}/\mu$. As in \sect{avgangle},
$2t\le Y\le v$. On the central interval take the difference of squares.
Outside it $N/\mu\ge Y-t-a/4$. For $a\le Y\le v$ we have
\begin{equation}\label{sum:e2313}
	Y^2-t^2-a^2\le(v+a)(Y-t-a/4).
\end{equation}
To verify \eqref{sum:e2313}, increase $t$ to $Y/2$, then use convexity at
$Y=a,v$, since $v^2-av-3a^2<0$. The coefficient $C_1$ of Lemma~\ref{ricci}
can be taken from \sect{avgangle}, using $L=1$, since the proof of that
bound for $P$ is independent of $\theta$.

\begin{equation}\label{sum:e2318}
	\begin{array}{c|rrrrr}
		x\text{ up to}&0.70&0.75&0.80&0.85&0.905\\ \midrule
		v<&1.445&1.484&1.515&1.541&1.56\\
		a<&0.892&0.924&0.952&0.973&0.990\\
		e_h(0)>&0.74&0.585&0.450&0.317&0.194\\
		X_r\le&0.0712&0.0665&0.0605&0.0555&0.0515\\
		C_2<&0.660&0.704&0.743&0.774&0.800\\
		\rho&0.85&0.62&0.46&0.30&0.175\\
		2\rho(\kappa-\kappa_1)>&0.39&0.28&0.21&0.13&0.073
	\end{array}
\end{equation}
In \eqref{sum:e2318} use the upper endpoints in the first three numerical
rows, and $1/(24y)$ on the left for the fourth row. In the expression for
$C_1$ use the bounds for $v$ and the left endpoint values for $a$ in the
quotient, giving $C_1<2.85$. Since $1.5\le D_1<\pi/2$, \eqref{riccij} gives
$J<0.89$, so $C_1D_1J<4$. The rows show $C_2+4\rho X_r/e_h(0)<1$. Thus,
using $S(r)\ge(I+\Phi_1 A)/2-2\kappa X_r$ by \eqref{sum:cut}, we may reduce
the cost by $2\rho(\kappa-\kappa_1)X_r$. Here $A$ denotes the mean of $\xi
e_H$ over $[-h,h]$.

\par\medskip
\noindent\textbf{Step 2: Comparing the two integrals.}\enspace
We have $\Phi_{1.5}-\Phi_1<0.154$ here. In fact the tangent of $\pi
x(\Phi_{1.5}-\Phi_1)/2$ is
\[
\frac{\sin(2\eta)\sinh(\eta/2)}
{\cosh(5\eta/2)-\cos(2\eta)\cosh(\eta/2)}
\le \frac{1-0.59\eta^2}{5+1.18\eta^2}\le 0.20(1-0.76\eta^2)
\]
for $0<\eta\le\pi/6$. For the numerator use
$\sin(2\eta)/(2\eta)\le1-2\eta^2/3+2\eta^4/15$ and
$\sinh(\eta/2)/(\eta/2)\le1+0.043\eta^2$. For the denominator retain terms
through degree four in the first $\cosh$, and use $1-2\eta^2+2\eta^4/3$ and
$1+\eta^2/8+0.003\eta^4$ as upper bounds for the two factors. Now
$0.20(1-0.76\eta^2)<0.154(\pi/2-\eta)$ by completing the square.

Use the five intervals of \eqref{sum:e2318}, ending the last at $y=0.88$.
Let $B$ denote the gain in \eqref{rad:gain} over $(1+\Phi_{1.5})J_1/2$,
equal to $0.045x^2$ through $0.70$, then $0.018x^2$ through $0.80$, then
zero.
\begin{equation}\label{sum:e2342}
	\begin{array}{c|rrrrr}
		x\text{ up to}&0.70&0.75&0.80&0.85&0.905\\ \midrule
		J_1<&0.671&0.627&0.553&0.468&0.372\\
		A-J_1>&0.048&0.041&0.034&0.027&0.016\\
		\Phi_1>&0.64&0.62&0.59&0.57&0.54\\
		\min(H,1/y)\ge&1.45&1.445&1.327&1.225&1.136\\
		\Delta y>&0.041&0.062&0.062&0.062&0.063\\
		\text{net rate}>&0.44&0.59&0.41&0.61&0.55
	\end{array}
\end{equation}

Use the left endpoint for $J_1$, the right endpoint for $x(2/r-1)-1$ and the
left endpoint for both $\lambda h$ and $\lambda H$ in \eqref{sum:cut}. The
last row of \eqref{sum:e2342} is a lower bound for
\begin{equation}\label{sum:e2355}
	\big(\kappa+2\rho(\kappa-\kappa_1)\big)\min(H,1/y)
	-25\left(0.077J_1+B-\Phi_1(A-J_1)/2\right),
\end{equation}
using just the entries of \eqref{sum:e2342} in the parentheses in
\eqref{sum:e2355} and the right endpoint for $B$. Indeed, keep
$(1+\Phi_{1.5})J_1/2+B$ on each interval, subtract the constant upper bound
on this parenthesis and use the new coefficient of $X_r$. This preserves the
rates of decrease for the gain between jumps. In the integrated estimate of
the cost, compare the two coefficients using $n X_r\le\min(H,1/y)$.

The last two rows of \eqref{sum:e2342} give a gain greater than $0.152$. We
have at most $n+14$ pieces in the calculation between jumps, so $0.123$ and
$0.105$ suffice in place of $0.14$ and $0.122$, respectively. Beyond
$y=0.88$ the gain exceeds $0.221$ by \eqref{sum:e599} with $n\le25$. Thus
the net improvement is at least $0.14$ as claimed.

\subsection{Verification for \texorpdfstring{$n=24,25$}{n=24, 25}}\label{steps24}

We first prove
\begin{equation}\label{small24}
	D\le0.561,\qquad D_0\le0.527,\qquad Q\ge0.89,
	\qquad n\max_{1\le i\le n-1}x_i\le1.48,\qquad n X_{0.65}\le1.39 .
\end{equation}
Use the exponent and \eqref{uprimea} of \sect{steps26}, with $24,23$
replacing $26,25$ and $1.098$ replacing $1.095$ in $J$. We start with
$H=0.075n$ in \sect{integral24}, giving $D<0.598$, $D_0<0.557$. Apply the
first row of \eqref{sum:e2371} with $D<0.598$ and $D_0<0.557$. We pass to
the second row once we have integrated the improved bound for $X_r$.
\begin{equation}\label{sum:e2371}
	\begin{array}{c|cc|ccccc|cc}
		&d&e&g&\rho&\omega&K&W\ge&j&C_1\\ \midrule
		1&0.598&0.557&4.93&0.366&2.49&0.447&3.51&0.013&3.25,\ 2.34\\
		2&0.572&0.536&5.29&0.34&2.45&0.417&3.77&0.009&2.27
	\end{array}
\end{equation}
For \eqref{jmean} use first $\lambda=0.40$, then $\lambda=0.20$ throughout.
To check the first row of \eqref{sum:e2371} by \eqref{sum:poly} take
$a_1=0.77$, $a_2=0.54$, rounding the coefficient of $y^2$ in $V$ down to
$0.71$. In the second row take $0.78,0.59,0.76$ respectively. In both rows
$E_W(2)<0.054$ and the coefficients in \eqref{sum:poly} remain positive.

\par\medskip
\noindent\textbf{Step 1: The bound for $Q$.}\enspace
By \eqref{hand:cutbound} at $0.70$, use $\xi<0.60$, $L=1$, $I>0.74$,
$\Phi_1>0.69$ and $X_r\le0.075$. At $0.80,0.90,0.95$ use \eqref{sum:cut} and
\eqref{sum:e1337}, subtracting at most $1.95(1/24-1/30)/0.80^2$ at the first
point and $1.4625(1/24-1/30)/r^2$ at the other two. Thus
\begin{equation}\label{sum:e2382}
	\begin{array}{c|rrrr}
		r&0.70&0.80&0.90&0.95\\ \midrule
		S(r)>&0.48&0.393&0.217&0.098\\
		y&1.4&0.90&0.65&0.55\\
		T_i>&0.80&1.15&1.42&1.56
	\end{array}
\end{equation}
The last row of \eqref{sum:e2382} would hold for $q_i>r$ if $Q<0.60$, by
\eqref{gain} with $W_0=3.51$ and the indicated $y$. Combining that row with
\eqref{rad:weights} gives the contradiction
\[
Z\av T<0.41<
0.087\cdot0.49\cdot0.80+0.176\cdot0.64\cdot1.15
+0.119\cdot0.81\cdot1.42+0.098\cdot0.95^2\cdot1.56 .
\]
Thus we can use \eqref{uprimea} and \eqref{critQ} in the following order.
The first column of \eqref{sum:e2398} specifies the row of \eqref{sum:e2371}
to use. The first comparison uses \eqref{critQ} directly, while in the last
two we apply \sect{nocrit} with $c=0.34$.

\begin{equation}\label{sum:e2398}
	\begin{array}{c|ccc|ccc|c}
		&B &a_*&Q_*&s_0&\Delta&[A_0,A_1]\text{ contained in}
		&\text{left in \eqref{critQ}}<\\ \midrule
		1&0.184&0.187&0.84&&&&0.146\\
		1&0.284&0.198&0.87&1.06&0.044&[0.504,0.724]&0.127\\
		2&0.316&0.218&0.89&1&0.052&[0.566,0.804]&0.1098
	\end{array}
\end{equation}
For \eqref{horocone} use $nx_0\ge\exp(-d)/((1+j)Q_*^2)>0.68$ by
\eqref{jmean} and $n\max_{1\le i\le n-1}x_i\le1.875$. In \eqref{conetest} the quadratic
given by subtracting the right side from the left has positive Bernstein
coefficients on $[0,4]$ at both ends of each displayed interval for $A$. For
example, at $A=0.804$ in the last row of \eqref{sum:e2398} the three
coefficients exceed $0.38,0.15,1$. For the last inequality of
\eqref{shorttest} the two left sides are below $0.126,0.109$, respectively.
To complete the path in all three tests we have $\exp(-y_*/\gamma)>0.65$,
$\sqrt u<0.712$ and $E_{3.51}(1.65)<0.075$. The additional segment has
pseudohyperbolic length between its endpoints less than $0.116$.

\par\medskip
\noindent\textbf{Step 2: The individual terms.}\enspace
For the two values $Q_*=0.87,0.89$ in \eqref{sum:e2398}, use \eqref{cap2} as
in \sect{steps26}, with $e$ in the bound for $G$ and the lower bounds for
$W$ in \eqref{sum:e2371} as $W_0$. The logarithmic convexity test
\eqref{rad:logconv} still holds for $W_0\ge3.51$ in both rows. In its proof,
when $w<0$ we have $y>1.75$. For $w\ge-1/2$ use $y(1+w)>0.875$ and
$z(1-w)/(H\sin z)\ge\pi/(2\sqrt{1+1.21^2})$, and for $w<-1/2$ the second
term alone suffices.
\begin{equation}\label{sum:e2411}
	\begin{array}{c|cc|cccc}
		&a&\nu&q&V<&t>&d_i>\\ \midrule
		1&0.94&0.65&0.62,\ 0.65,\ 0.80&1.44,\ 1.60,\ 3.36&1.340,\ 1.241,\ 0.544&0.512,\ 0.461,\ 0.083\\
		1&0.75&0.50&0.80,\ 0.82&3.36,\ 4.10&0.697,\ 0.547&0.177,\ 0.118\\
		2&0.94&0.665&0.61,\ 0.65,\ 0.82&1.30,\ 1.50,\ 3.30&1.503,\ 1.369,\ 0.627&0.604,\ 0.536,\ 0.112\\
		2&0.75&0.50&0.82,\ 0.85&3.30,\ 4.50&0.762,\ 0.530&0.19,\ 0.115
	\end{array}
\end{equation}

Below the first endpoints in \eqref{sum:e2411} use Lemma~\ref{abscap} with
maximizing parameters below $0.220,0.214$ respectively. Above the last
endpoints use \eqref{weight}. This gives $n\max_{1\le i\le n-1}x_i\le1.57$,
$nX_{0.65}\le1.50$ in the first case, and the bounds of \eqref{small24} in
the second. Accordingly, in \sect{integral24} we may add, respectively,
\begin{equation}\label{sum:e2422}
	0.07(2.31(0.585-0.65^2)+1.4(0.636-0.586)),\qquad
	0.09(2.31(0.585-0.65^2)+1.4(0.675-0.586))
\end{equation}
to the two right sides, with $H=1.57,1.48$. Indeed we have used a cost
coefficient at least $2.31$ from $y=0.65^2$ to $0.585$, and at least $1.4$
from $0.586$ to $0.675$. The correction \eqref{sum:e2422} first proves the
bounds in the second row of \eqref{sum:e2371}, and then \eqref{small24}.

\par\medskip
\noindent\textbf{Step 3: A correction depending on the second moment.}\enspace
We give a refinement valid for $D_0\le e\le d\le0.561$, $D\le d$, $0.40\le
e\le0.527$. The letter $K$ will still be used in the test at the boundary
point. Write
\[
k=(1-u)/(1+u),\qquad V=h^2(k^2-C^2),\qquad
c'=23Ch/3,\qquad h=\tanh R .
\]
Then \eqref{rad35} gives
\begin{equation}\label{sum:e2435}
	\frac{24\gamma R}{n}\ge (A+c'V)\exp x+x+V-J .
\end{equation}
For $n=25$ the extra term $V$ does not obstruct the factor $n/24$. Indeed
$J\ge2e$, $V<0.34$ and $A\exp x/23\ge h\exp(x-2e)>0.34+x-2e$. Thus if
\begin{equation}\label{sum:e2439}
	J(1-e^{-e})+ee^{-e}\ge gR(\exp(\rho e)-1),\qquad
	gR\le A-J,
\end{equation}
we have
\begin{equation}\label{add24}
	\log(24\gamma/(ng))\ge x+\rho\min(e,x)+\lambda V
\end{equation}
whenever
\begin{equation}\label{sum:e2448}
	(c'+e^{-e})/(gRe^{\rho e})\ge \frac{\exp(0.34\lambda)-1}{0.34}.
\end{equation}
After division by $\exp x$, the right side of \eqref{sum:e2435} increases in
$x$ up to $2e$, since $J\ge2e$ and $V<0.34$. For the term $\rho\min(e,x)$
use \eqref{sum:e2439} and concavity on $[0,e]$ as in \eqref{ret28}. For the
term $\lambda V$ use \eqref{sum:e2448} and the chord of $\exp(\lambda V)$ on
$[0,0.34]$.

In applying \eqref{add24} use $\lambda V\ge P-Nu$, where
\begin{equation}\label{sum:e2454}
	P\le\lambda h^2(0.729-C^2),\qquad N\ge1.48\lambda h^2 ,
\end{equation}
by convexity and the tangent to $k^2$ at $u=0.26$. Thus in \eqref{uprimea}
with $24$ in place of $26$ we may add $P$ to the right if we add $N$ inside
the positive part in the numerator.

First take $d=0.561$, $e=0.527$, $g=5.44$, $\rho=0.33$, $\lambda=0.44$,
$P=0.100$, $N=0.245$. Here $W>3.88$, and in \eqref{jmean} we can take
$j=0.007$, $C_1=2.24$, by \eqref{sum:poly} with $0.78,0.59,0.76$. Hence
$B=0.333$ is allowed and the modified \eqref{uprimea} gives $a\ge0.233$.
Apply \sect{nocrit} with
\begin{equation}\label{sum:e2460}
	Q_*=0.90,\quad K=0.405,\quad c=0.34,\quad s_0=0.96,\quad \Delta=0.056 .
\end{equation}
Then $0.615<A_0<A_1<0.855$. With the parameters in \eqref{sum:e2460} the
difference of the two sides of \eqref{conetest} has positive Bernstein
coefficients on $[0,4]$ after subtraction, and the left sides in the last
inequality of \eqref{shorttest} and in \eqref{critQ} are below
$0.097,0.0998$, respectively. For the path one can use the bounds used for
the last row of \eqref{sum:e2398}. Thus $Q\ge0.90$.

Apply \eqref{cap2} again with $W_0=3.88$, $\omega=2.45$ and $e$ in the upper
bound for $G$ as in \eqref{sum:e2411}. The following entries suffice.
\begin{equation}\label{sum:e2466}
	\begin{array}{cc|cccc}
		a&\nu&q&V<&t>&d_i>\\ \midrule
		0.94&0.67&0.60,\ 0.65,\ 0.84&1.225,\ 1.45,\ 3.60&1.585,\ 1.427,\ 0.572&0.660,\ 0.573,\ 0.077\\
		0.75&0.50&0.84,\ 0.87&3.60,\ 5.20&0.719,\ 0.443&0.17,\ 0.08
	\end{array}
\end{equation}
For the left endpoint of \eqref{sum:e2466}, below $0.60$ take the maximizing
parameter less than $0.21$. Above $0.87$ use \eqref{weight}. This gives
$n\max_{1\le i\le n-1}x_i\le1.45$ and $n X_{0.65}\le1.34$. Thus in the strengthened version
of \eqref{u24} from \sect{integral24}, set $H=1.45$ and add
$0.11(2.31(0.585-0.65^2)+1.4(0.689-0.586))$. We obtain
\begin{equation}\label{dnew24}
	D<0.556,\qquad D_0<0.523 .
\end{equation}

\par\medskip
\noindent\textbf{Step 4: The range $0.41<D\le0.556$.}\enspace
Here and in the scalar tests below, the entries refer to intervals with
their upper endpoints given and the lower ones excluded. With \eqref{dnew24}
now established, take $\lambda=0.425$ and $N=0.237$ in \eqref{add24}. Use
the following data for the power and the center. For $B$ take
$(j,C_1)=(0.007,2.24)$ in the first two columns, $(0.006,2.17)$ in the
intermediate columns and $(0.002,2.01)$ in the last column.
\begin{equation}\label{sum:e2480}
	\begin{array}{c|rrrrrr}
		d&0.556&0.525&0.505&0.483&0.46&0.435\\ \midrule
		e&0.523&0.523&0.505&0.483&0.46&0.435\\
		g&5.51&5.51&5.83&6.23&6.69&7.20\\
		\rho&0.32&0.32&0.30&0.27&0.25&0.22\\
		P&0.096&0.096&0.095&0.093&0.090&0.088\\
		B&&0.348&0.376&0.398&0.420&0.462\\
		a_*&&0.252&0.270&0.290&0.312&0.336\\
		K&&0.400&0.379&0.354&0.330&0.306\\
		Q\ge&0.90&0.91&0.92&0.93&0.94&0.95\\
		c&&0.32&0.29&0.27&0.25&0.235\\
		s_0&&0.875&0.82&0.77&0.705&0.66\\
		\Delta&&0.057&0.061&0.065&0.071&0.076
	\end{array}
\end{equation}

For \eqref{sum:e2480} use \eqref{uprimea} with the correction
\eqref{sum:e2454}, followed by \eqref{conetest} at $A=A_0,A_1$ with
Bernstein coefficients in $t$, \eqref{shorttest} and \eqref{critQ}. For
instance, at $0.525$ the lower bound for $\log(24a/g)$ exceeds $0.094$, and
with $a_*=0.252$ we have $0.681<A_0<A_1<0.907$. The left side of
\eqref{critQ} is below $0.0895$. Throughout, \eqref{horocone} follows from
$nx_0>0.60$ and $n\max_{1\le i\le n-1}x_i\le1.45$. For $0.91,0.92,0.93$ use $\sqrt
u<0.694$, $\exp(-y_*/\gamma)>0.64$ and $E_{3.88}(1.99)<0.051$ in the path
test. For $0.94,0.95$ we have $\exp(-2y_*/\gamma)>\tanh e$.

\par\medskip
\noindent\textbf{Step 5: Interpolation.}\enspace
Take $W_0=3.92$. Let $Q_*$ be the largest of $0.90,0.91,\ldots,0.96$ not
exceeding $Q$. We shall use $U=(Q_*-0.010)^{-2}$, but stop the interpolation
at $q_0=Q_*-0.020$. In particular $\exp(-W_0)<Q_*-q_0$. Use $B_i'$ and $b'$
from \eqref{sum:e1179} with $d'=D$, $\eta=0.23$. Write $M$ for the
multiplier of $B_i'/b'$, with $1/M$ interpolated linearly between
consecutive values of $D$ in \eqref{sum:e2501}.
\begin{equation}\label{sum:e2501}
	\begin{array}{c|rrrrrrr}
		D&0.556&0.525&0.505&0.483&0.46&0.435&0.41\\ \midrule
		M&0.408&0.368&0.334&0.304&0.274&0.242&0.215
	\end{array}
\end{equation}

We give the changes for Lemma~\ref{interp} with $\nu\le0.84$,
$\theta\le0.70$. In its notation $1.247<B<1.248$, $H<1.60$, $v/z<0.455$. For
$z\le\pi/2$ we have $a^2\le0.52$, and throughout the interval $a^2\le0.61$,
using $a\le0.84(1-0.30\exp(-v))$. Thus the first upper bound in
\eqref{curvature} is at most
\begin{equation}\label{sum:e2509}
	1.52+0.801z+0.027z^2\quad (z\le\pi/2),\qquad
	1.61+0.822z+0.028z^2\quad (z\ge\pi/2).
\end{equation}
For the second upper bound we may use $2$ through $\pi/2$, and $2.32$
thereafter, since $a\le0.72$ on the first half.

In the first half use $A\ge(1+w)\eta+(1-w)z/(H\sin z)$, where $\eta$ is now
the function of $y$ in that proof. Use the entries in order up to each
endpoint.
\begin{equation}\label{sum:e2516}
	\begin{array}{c|rrrr}
		z\le&0.85&0.97&1.17&\pi/2\\ \midrule
		w\ge&0.41&0.35&0.24&0\\
		z/(H\sin z)\ge&0.625&0.70&0.72&0.78\\
		\eta\ge&1.36&1.48&1.62&0.997z+0.59
	\end{array}
\end{equation}
For the middle row of \eqref{sum:e2516} use the left endpoint in $z/\sin z$.
In the second column use the polynomial lower bound for $\eta$ up to $1.2$
and monotonicity thereafter. Substitution in \eqref{rad:Afirst} gives the
required comparison with \eqref{sum:e2509}.

From $\pi/2$ to $2.1$ we have $w\ge-0.74(z-\pi/2)$ and $f<3.68$, so
\[
A/z\ge1.872-0.462(z-\pi/2)+0.056.
\]
Use $B\ge1.247$ in $B(1+w)$, $1/(H\sin z)\ge0.625$ and retain the
contribution $3B(1+w)/(\exp f-1)$. Compare the linear bound with
$1.61/z+0.822+0.028z$ at the endpoints. From $2.1$ to $3\pi/4$ use
$w>-0.54$, $1/(H\sin z)>0.78$, giving $A/z>1.77$. Thereafter $1/(H\sin
z)>1.05$ suffices. This proves \eqref{curvature}.

\par\medskip
\noindent\textbf{Step 6: The right endpoint.}\enspace
Put $z=\exp(-7.84/\gamma)$. We claim
\begin{equation}\label{inner24}
	M z^2/b'>0.054 .
\end{equation}
Using \eqref{sum:e2501}, for $u\ge0.30$ use $b'\le D+0.02861-0.188$, since
$G\le 0.523u-u^2/2$. Then $M/b'>0.96$ above $0.505$ and $M/b'>0.85$ below,
which suffice using $g\ge5.51,5.83$, respectively. For $u<0.30$ use
$x\ge0.70b+0.045-\log(1.30)$ in \eqref{add24}. Thus for $D>0.505$,
$0.46<D\le0.505$, $D\le0.46$, respectively, we have
\begin{equation}\label{sum:e2538}
	\gamma>6.48,\ 6.77,\ 7.40,\qquad
	M/(D+0.02861)>0.625,\ 0.560,\ 0.49 .
\end{equation}
The three bounds in \eqref{sum:e2538} imply \eqref{inner24}. For the ratios
with $M$ it suffices to check endpoints since $1/M$ decreases linearly on
each interval and the ratios are increasing there by differentiation.

Take $q_i\in[q_0,Q_*]$ and $t=(Q_*-q_i)/0.020$. Then
\begin{equation}\label{sum:innerdisk}
	|\beta_i|^2\ge zt .
\end{equation}
Indeed, in the disk of radius $\sqrt z$ the bound for $|Y|$ is $\exp(-W_0)$.
At a critical point inside it, $|Y(\beta_i)|\le\exp(-W_0)|\beta_i|^2/z$. To
see this, for a disk self-map $f$ fixing zero apply Schwarz--Pick to
$f(w)/w$ at a critical point $w\ne0$. Writing $a=|f(w)/w|$ gives
$a/(1-a^2)\le|w|/(1-|w|^2)$, as desired. Now $|Y(\beta_i)|\ge Q_*-q_i$ by
\sect{hand:sec:power}. Outside the smaller disk, \eqref{sum:innerdisk}
follows from $t\le1$.

Since $z>0.24$, \eqref{sum:innerdisk} and \eqref{inner24} give
\begin{equation}\label{sum:e2551}
	\frac M{b'}P_1(T_i)\ge 0.027t^2(1+0.16t)
	\ge 0.0588(t-0.5)_+\ge (q_i^{-2}-U)_+ .
\end{equation}
For the first inequality in \eqref{sum:e2551} use the first two nonzero
terms of $-\log(1-zt)-zt$. In the second comparison use $t^2\ge2.45(t-0.5)$
through $0.70$ and $t^2\ge2(t-0.5)$ thereafter. At $q=q_0$ \eqref{sum:e2551}
holds with $T_i$ replaced by $L(V(q_0)/\gamma)$, since $V(q_0)\le7.84$. Thus
\eqref{sum:e2551} supplies the right endpoint value needed to interpolate up
to $q_0$. Above $Q_*$ we have $q_i^{-2}<U$.

\par\medskip
\noindent\textbf{Step 7: The upper sum.}\enspace
Use the following lower bounds for $S$ from \sect{steps30}, subtracting at
most $1.4625/(120r^2)$ through $0.95$. Above $\Delta=r-Q_*-0.01=0$ we may
also add the tabulated coefficients $k_r$ in \eqref{highsum}, using zero at
$0.01$.
\begin{equation}\label{sum:e2559}
	\begin{array}{c|rrrrrrrr}
		r&0.91&0.92&0.93&0.94&0.95&0.96&0.97&0.98\\ \midrule
		S(r)>&0.195&0.170&0.150&0.121&0.098&0.088&0.068&0.046
	\end{array}
\end{equation}
\begin{equation}\label{sum:e2565}
	\begin{array}{c|rrrrrr}
		\Delta&0.02&0.03&0.04&0.05&0.06&0.07\\ \midrule
		k_r&0.07&0.28&0.45&0.56&0.66&0.75\\
		y&&2.56&2.20&1.96&1.78&1.65\\
		l&&0.948&1.063&1.150&1.222&1.279\\
		a&&0.40&0.50&0.55&0.60&0.60\\
		c&&0.094&0.154&0.191&0.234&0.234
	\end{array}
\end{equation}
If $Q_*=0.96$ use zero for every $k_r$ in \eqref{sum:e2565}. Otherwise
$q_i>r$ implies $|Y(\beta_i)|>\Delta$. At $0.02$ use $|\beta_i|^2\ge z$ by
\eqref{sum:innerdisk}, giving $MB_i'/b'\ge 0.027(1+0.16)>0.07 M$. For the
other columns $E_{3.92}(y)<\Delta$, and take
\[
l\le 0.75(\log(5.51/(2y))+1.32\cdot0.49)+0.410 ,
\]
using \eqref{add24} and the fact that $\log g+(1+\rho)b$ is smallest in the
first column of \eqref{sum:e2480}.

Use the argument of \eqref{cheap} with $P_1(t)\ge at-c$ and $w=0.99a$. By
substitution we have
\[
al-c-0.585 k_r>
\frac{(1.523w-0.477 k_r)_+^2}{2(1.72w+k_r)}.
\]
Thus $B_i'\ge k_r b'$ as required.

With $C=0.96\exp(-D)\ge Z$ the upper bound for the lower sum is now
$C(U+M)-P_0-MT_0$, with $P_0,T_0$ as in \eqref{sum:e2589}.
\begin{equation}\label{sum:e2589}
	\begin{array}{c|rrrrrrr}
		Q_*&0.90&0.91&0.92&0.93&0.94&0.95&0.96\\ \midrule
		U<&1.2625&1.2346&1.2076&1.1815&1.1563&1.1318&1.1081\\
		P_0&0.0263&0.0214&0.0167&0.0126&0.0091&0.0064&0.0042\\
		T_0&0.0685&0.0529&0.0398&0.0269&0.0138&0.0030&0
	\end{array}
\end{equation}
Indeed the successive drops of the lower bounds on $S$, including the last
drop to zero, give masses $\mu_r$ at $r=0.91,0.92,\ldots,0.98$. Use $\sum_{r:\,\mu_r>0}\mu_r(Ur^2-1)_+$ and $\sum_{r:\,\mu_r>0}\mu_r
r^2 k_r$ for the two savings, as follows from \eqref{highsum}. The upper
bound $C(U+M)-P_0-MT_0$ decreases from column to column since $C>0.54$,
$M\le0.408$.

\par\medskip
\noindent\textbf{Step 8: The scalar tests at $0.65$.}\enspace
The following are upper bounds for $V(0.65)$ of \eqref{stripinverse}, in
order of increasing $Q_*$ from $0.90$ to $0.96$.
\[
1.436,\quad 1.396,\quad 1.356,\quad 1.316,\quad
1.280,\quad 1.246,\quad 1.214 .
\]
Thus $\log(1.436/V(0.65))\ge1.262-U$. Use $\mu=0.16$, $c=0.547$,
$k=(0.65^{-2}-U)/M$ in the test of \sect{steps29}, with the following
choices.
\begin{equation}\label{sum:e2606}
	\begin{array}{c|rrrrrr}
		d&0.556&0.525&0.505&0.483&0.46&0.435\\ \midrule
		U\le&1.263&1.235&1.208&1.182&1.157&1.132\\
		l_0&2.056&2.093&2.117&2.140&2.170&2.198\\
		s&0.75&0.85&0.98&1.12&1.36&1.60\\
		\nu&0.836&0.833&0.825&0.82&0.81&0.806\\
		\theta&0.65&0.65&0.65&0.68&0.70&0.70
	\end{array}
\end{equation}
Set $\sigma=0.94(1+\rho)$, using $\rho$ from \eqref{sum:e2480}, and take
\[
l=l_0+0.94(P+1.262-U)+b_1(d-D),
\]
where $b_1=\sigma$ in the first column of \eqref{sum:e2606} and $0.94$
elsewhere. Indeed $l_0\le0.94(\log(g/1.436)+(1+\rho)b)+0.185$. Also
$\min(e,x)\ge b-G-\log(1+u)$, with $2e-D$ in place of $b$ in the first
column of \eqref{sum:e2606}.

With $E,A,H$ as in \eqref{secondtangent} the required tests are
\begin{equation}\label{sum:e2623}
	\frac{s\nu}{1-\nu}\le 0.94 A+k,\qquad
	Al+cE-s(D-0.23)-C(s)-k(D+0.02861)
	\ge\frac{(Hd_0+(\sigma+0.94N)A-k)_+^2}{2(H+0.72\sigma A)},
\end{equation}
where $d_0=1.046-D$ in the first column and $D$ elsewhere. This notation for
$d_0$ is local to this test. Indeed $G\le d_0u-u^2/2$, and the extra linear
term $0.94NAu$ comes from \eqref{add24}.

Check the endpoints for $D$ and for $U$, using $1.108$ as the lower
endpoint. By \eqref{sum:chord} add $(d-d_-)(k(d_-)-k(d))/4$ to the chord for
$kD$, where $d_-$ is the lower endpoint in $D$. In the first column do this
only on the left and use the chord for $Hd_0$ on the right, since this
product is convex. For example, in the first column with $U=1.263$ we have
$A=1.282662$, $2.755<H-k<2.757$, and the correction is below $0.0023$. At
$D=0.525$ the modified left side exceeds $0.259$ and the right side is below
$0.257$. In the next column with $D=0.525$, $U=1.235$ the modified left side
exceeds $0.302$ and the modified right side is below $0.297$.

\par\medskip
\noindent\textbf{Step 9: Comparison of the sums.}\enspace
Use \eqref{sum:e1157} to get
\begin{equation}\label{sum:e2634}
	\begin{array}{c|rrrr}
		r&0.50&0.55&0.60&0.65\\ \midrule
		S(r)>&0.8055&0.788&0.7658&0.7481
	\end{array}
\end{equation}
The absorption conditions for \eqref{sum:e2634} follow from
\[
0.80/1.033+3.4\cdot1.45/24<1,\qquad
0.81/1.070+3.65\cdot1.34/24<1 .
\]
At $0.65$ the estimate $2D_1 X_{0.65}/e_h(1.40)<0.26$ still holds.

In \eqref{insert33} we may use $\lambda=0.786$, since
$0.94AM/(D+0.02861)>0.786$ by \eqref{sum:e2606} and \eqref{sum:e2650}. We
may therefore take weights $0.672,0.78,0.89,1$ at the four radii. For
\eqref{lowbase}, take $\alpha=0.73$ and $x_i\le0.087q_i$ up to $0.50$, by
the maximizing parameter below $0.161$. Use $V(0.50)<0.89$ and $l=2.505$ in
the test \eqref{sum:e754} for $P_1$. With $a=0.88$, $c=0.626$ this gives
$(D+0.02861)k_0=1.55$. Indeed in \eqref{cheap} the modified left side
exceeds $0.028$, and the right side is below $0.018$ using $d_0\le0.523$ and
$1.092$ in place of $a$ on that side.

Here are the resulting bounds. Use \eqref{sum:e1223} with $50$ in place of
$62$, and $U>1.108$. In the first column use $U>1.234$ for $Q_*\le0.91$. The
parenthesized entries in the first column apply to $Q_*\ge0.92$.
\begin{equation}\label{sum:e2650}
	\begin{array}{c|rrrrrr}
		d&0.556&0.525&0.505&0.483&0.46&0.435\\ \midrule
		M/(D+0.02861)>&0.664&0.625&0.594&0.560&0.521&0.490\\
		v_0&0.62\ (0.60)&0.59&0.575&0.56&0.54&0.525\\
		\text{lower sum}>&0.8758\ (0.873)&0.8718&0.8698&0.8678&0.865&0.863\\
		\text{upper bound}<&0.875\ (0.865)&0.871&0.868&0.864&0.858&0.853
	\end{array}
\end{equation}
For the lower sum take
\[
0.9395v_0+0.8055(0.672-v_0)+0.788\cdot0.108+0.11(0.7658+0.7481).
\]
For the upper bound use the smallest allowed $Q_*$ and check the endpoints
of the interval for $D$, by the convexity calculation for \eqref{sum:e2141}.
For instance, in the first column at $0.525$ with $Q_*=0.90$ the bound is at
most
\[
0.568(1.2625+0.368)-0.0263-0.368\cdot0.0685<0.875 .
\]
This proves $D\le0.41$.

\par\medskip
\noindent\textbf{Step 10: The smaller values of $D$.}\enspace
As in \sect{steps26}, take $e=d$, $L=0$, $B=0.488$, $j=0.002$ in
\eqref{uprimea}, replacing $26$ by $24$. Here the correction in
\eqref{add24} is unnecessary. Each column refers to the interval ending at
the indicated $d$, as in \eqref{sum:e2168}.
\begin{equation}\label{sum:e2671}
	\begin{array}{c|rrrrrrrr}
		d&0.41&0.37&0.34&0.30&0.255&0.21&0.15&0.08\\ \midrule
		g&7.73&8.65&9.39&10.46&11.79&13.27&15.53&18.60\\
		\rho&0.20&0.17&0.17&0.145&0.11&0.09&0&0\\
		a_*&&0.381&0.413&0.454&0.504&0.561&0.645&0.77\\
		K&&0.255&0.235&0.211&0.188&0.167&0.142&0.119\\
		Q_*&0.95&0.96&0.97&0.979&0.986&0.993&0.997&0.999
	\end{array}
\end{equation}
For the first column of \eqref{sum:e2671} use \eqref{sum:e2480}. For the
other seven columns apply \eqref{critQ}, since $\exp(-2y_*/g)>\tanh d$.

For $0.21<D\le0.41$ take $h=Q_*-0.0041$, $U=h^{-2}$, $W_0=5.50$. Then $n\max_{1\le i\le n-1}x_i\le1.24$. In fact use \eqref{cap2} with the parameters used for
\eqref{sum:e2183} with $g=7.73$ instead. At $0.525,0.90$ use $V<0.865,4$ and
$d_i>1.10,0.19$, respectively. Below $0.525$ take the maximizing parameter
less than $0.174$ and above $0.90$ use \eqref{weight}.

Use $M=(0.55^{-2}-U)/k$ with $k$ linear in $D$ between the entries below.
Use \eqref{sum:e1619} at $r=0.55$ as for \eqref{sum:e2183}, with
$\eta=0.23$, $\nu=0.825$, $\mu=0.10$, $c=0.670$, $l=l_0+0.94(d-D)$.
\begin{equation}\label{sum:e2686}
	\begin{array}{c|rrrrrr}
		d&0.41&0.37&0.34&0.30&0.255&0.21\\ \midrule
		k&8.20&10.05&11.50&13.50&16.45&22\\
		l_0&2.64&2.69&2.73&2.78&2.83\\
		\sigma&1.128&1.100&1.100&1.077&1.044\\
		s&2.2&2.60&2.95&3.45&4\\
		\theta&0.81&0.81&0.82&0.84&0.85
	\end{array}
\end{equation}
Here $V(0.55)<0.92$. Verify \eqref{sum:e1619} at the endpoints of
\eqref{sum:e2686} with the correction \eqref{sum:chord} for $kD$. In
Lemma~\ref{interp} we may use the second row of Table~\ref{rad:curvTab} in
the first half, since $v/y<0.259$, $a^2<0.64$ and $1.64+0.472y+0.0092y^2$ is
smaller than the second bound in $y$ through $2.75$. In the second half use
$1.64+0.829z+0.029z^2$ since $v/z<0.455$. Compare $1.994-0.60(z-\pi/2)$ and
$1.64/z+0.829+0.029z$ through $2.1$ at the endpoints by concavity after
multiplication by $z$. Thereafter the bounds from \eqref{rad:Az} suffice.

We have $M/(D+0.02861)>0.48$ above $0.30$ and $>0.42$ throughout, by taking
the upper bound on $k(D+0.02861)$ at the lower endpoint in $D$ of each
interval. Thus $0.94AM/(D+0.02861)>1$ in the scalar test. Use
\eqref{insert33} from $0.40$ through $0.55$. For \eqref{lowbase} take
$V(0.40)<0.60$, $l=3.04$, $a=0.95$, $c=0.801$, giving $(D+0.02861)k_0=1.90$.
Use $U>1.03$, $x_i\le0.081q_i$ up to $0.40$, $\alpha=0.73$ and
\[
\frac{M\exp(-D+0.23)}{D+0.02861}>\min(0.48\cdot0.835,0.42\cdot0.932).
\]
The cube bound allows $v_0=0.54$. Taking this same weight at $0.40$ and
$0.73,0.86,1$ at $0.45,0.50,0.55$, respectively, gives the lower bound
\[
0.54\cdot0.9483+0.19\cdot0.838+0.13\cdot0.8227+0.14\cdot0.8047>0.890 .
\]
On the other hand $0.96\exp(-D)(U+M)<0.889$ by checking the endpoints of
each interval. This proves $D\le0.21$.

\par\medskip
\noindent\textbf{Step 11: The last reduction.}\enspace
For $d=0.21,0.15,0.08$ use the endpoint test leading to \eqref{sum:e2207},
with $h=Q_*-0.001$, $W_0=6.95$ and $\kappa=0.88,0.81,0.76$, respectively.
Start at $0.37$, using $x_i\le0.081q_i$ below it. Use $\nu=0.54$ on the
second interval and keep $\nu=0.77$ on the first. The upper bounds on $V$ at
$0.37,0.65,h$ are $0.475,1.20,12.8$, since $E_{6.95}(6.4)<0.001$. In
particular the three lower bounds on $d_i$ at $h$ exceed $0.153,0.23,0.33$,
respectively. The count with a maximizing term taken twice gives
\[
1-\exp(-D)\le \frac{25(1-h^2)}{24(1-\kappa h^2)} .
\]
Thus $D<0.15,0.08,0.018$ in succession. Now all
$nx_i\ge1-25(0.998^{-2}-1)>0.89$, so the three conclusions at the end of
\sect{steps26} hold here as well.

\section{\texorpdfstring{$20\le n\le23$}{20 <= n <= 23}}\label{manual:lower}

For $20\le n\le23$ the size of the error in the strip comparison
matters even on the short interval $2/3\le\xi\le0.905$. We first
recover a positive term that was discarded in \eqref{var}. We then
treat $n=22,23$ and $n=20,21$ separately. Both pairs use the
center defined by \eqref{rad:weights}.

\subsection{A positive term in the strip comparison}\label{signed22}

Take $L=1$ and $2/3\le\xi\le0.905$. Under the absorption condition
of \sect{integral24} we will improve \eqref{sum:cut}, including the
reduction
$2\rho(\kappa-\kappa_1)X_r$ from \eqref{sum:e2318}, by a further $0.016$.
This additional term is independent of $n$.

\par\medskip
\noindent\textbf{Step 1: Signed variation.}\enspace
In \eqref{var} we used $u=(q-\mu^2)_+$. To keep the contribution
from points where $q<\mu^2$, we now take $u=q-\mu^2$. The potential
$\mu^2+\tau u$ is nonnegative for $0\le\tau\le1$. For $s<t$ let
$G_\tau$ be the Dirichlet Green kernel of
$-\partial_x^2+(\mu^2+\tau u)/4$ on $(s,t)$. Differentiating the Green
equation gives
\begin{equation}\label{sum:e2725}
	\partial_\tau G_\tau(x,x)=-\tfrac14\int G_\tau(x,y)^2 u(y)\dd y .
\end{equation}
Substitution of \eqref{sum:e2725} into \eqref{cut:variation} gives
\begin{equation}\label{sum:signed}
	\partial_\tau^2\log Y_{\mu^2+\tau u}(s,t)=
	-\frac1{16}\int_s^t\!\!\int_s^t
	G_\tau(x,y)^2u(x)u(y)\dd x\dd y\le0 .
\end{equation}
Indeed, integration by parts shows that $G_\tau$ is positive
semidefinite. On any finite set the matrix with entries
$G_\tau(x,y)^2$ is a Gram matrix of tensor squares of the original
Gram vectors. Passing to Riemann sums proves the sign in
\eqref{sum:signed}, even when $u$ changes sign. It follows that
$Y_{\mu^2+\tau u}(s,t)^{-2}$ is convex in $\tau$. Its tangent
at zero gives \eqref{var} with $u=q-\mu^2$.

For $a=\cos\eta$ and $v=\sqrt{d^2-k^2}/\mu$ we have
\begin{equation}\label{sum:e2731}
	q-\mu^2\le(v+a)\mu N-0.65(Q(0)^2-Q^2).
\end{equation}
On $|x|\le h$, factor $q-k^2-Q(x)^2$ and use
$\sqrt{q-k^2}-Q(x)\le N$ and $\sqrt{q-k^2}+Q(x)\le(v+a)\mu$ by
\eqref{hand:potential}, \eqref{cut:N} and \eqref{cut:v1}. Since
$\mu^2=k^2+Q(0)^2$, we obtain \eqref{sum:e2731} even with $1$ in place of
$0.65$. For $|x|>h$, put $Z=Q(x)/\mu\le a/2$ and use $Y,t$ from
\sect{integral24}. For $Y\le Z$ the result holds directly. Otherwise it
suffices to show
\begin{equation}\label{sum:e2735}
	Y^2-t^2-0.35a^2-0.65Z^2\le (v+a)(Y-t-Z/2).
\end{equation}
In \eqref{sum:e2735} increase $t$ to $Y/2$, then use convexity at $Y=Z,v$.
At $v$ take $Z=a/2$ since the difference increases with $Z$. The inequality
reduces to $(v/a)^2-v/a\le1.05$, which follows from $1\le v/a\le\sqrt{8/3}$
by \sect{avgangle}.

\par\medskip
\noindent\textbf{Step 2: The second moment of the kernel.}\enspace
Write $\chi_1=(1+\Phi_1)/2$, $b=(\pi-\alpha)/(\pi-\alpha+H)$ and
$V_0=\Gamma*m_1$. Normalize the density
\begin{equation}\label{sum:e2742}
	V_0(s)K(s,x,t)\dd s\dd x\dd t
\end{equation}
to mass one, writing $\mathbb E$ for the resulting expectation. The mass of
\eqref{sum:e2742} before normalization is $\xi \chi_1 H b/\mu$. Indeed, by
\eqref{var}, integrating out $t$ gives the factor $\exp(-\mu|s-x|)/(4\pi)$,
and
\begin{equation}\label{sum:e2746}
	\int m_1=2\pi\xi \chi_1,\qquad
	\int\Gamma=Hb,\qquad
	\frac{\int s^2\Gamma(s)\dd s}{\int\Gamma}=\frac{2H(\pi-\alpha)}3.
\end{equation}
For the last two identities in \eqref{sum:e2746}, Fourier transformation of
the Green equation in the strip gives the transform
\begin{equation}\label{sum:e2752}
	\frac{\sinh((\pi-\alpha)z)\sinh(Hz)}{z\sinh((\pi-\alpha+H)z)}
\end{equation}
in \eqref{sum:e2752} by matching the value and the jump of the derivative at
height zero. The normalized second moment of $m_1$ is at most that of $Q$,
namely $\alpha^2(1-\xi^2)/3$ by \eqref{sum:e889}, since the factor
multiplying $Q$ is larger on $[-h,h]$ than outside. Given $s$, both $x-s$
and $t-x$ have density $\mu\exp(-\mu|w|)/2$, by \eqref{var}, symmetry and
translation invariance. Consequently
\begin{equation}\label{sum:e2756}
	\mathbb E t^2\le\frac{\alpha^2(1-\xi^2)+2H(\pi-\alpha)}3+\frac8{\mu^2}.
\end{equation}
Indeed, conditional on $s$, the two increments $x-s$ and $t-x$
are centered and each has second moment $2/\mu^2$. The inequality
$(t-s)^2\le2(t-x)^2+2(x-s)^2$ gives the bound $8/\mu^2$.

\par\medskip
\noindent\textbf{Step 3: The resulting gain.}\enspace
Set $W(x)=1-(Q(x)/Q(0))^2$. We claim that
\begin{equation}\label{gain:weight}
	\mathbb E W\ge w:=1-\frac{1.25a}{2\pi\xi\chi_1 b}.
\end{equation}
In fact, $1-W(x)\le(1+\mu^2x^2/4)^{-2}$. The marginal density
of $x$ is the convolution of $V_0/\int_\R V_0$ with the density
$\mu\exp(-\mu|x|)/2$. Both $V_0$ and the majorant for $1-W$ are
even and decreasing on the positive half-line. Their convolution
is therefore largest at zero, as one sees by writing each
function as a superposition of indicators of centered intervals.
Averaging against the translation density therefore gives at most the value
of the convolution at zero.

Put $z=\mu s/2$ and $B=1+\pi$. Majorizing $\Gamma(s)$ by
$\log(1+4H^2/s^2)/(4\pi)$ and $m_1(s)$ by $a\mu/(1+z^2)$
in $V_0=\Gamma*m_1$ gives
\begin{equation}\label{gain:convolution}
	V_0(s)\le \frac a2\log\frac{B^2+z^2}{1+z^2}.
\end{equation}
Indeed, after scaling, the convolution is bounded by the
Poisson integral of $\frac a2\log(1+\pi^2/t^2)$ at $z+i$.
For $0<\varepsilon<\pi$ the function
$\log|(w+i\pi)/(w+i\varepsilon)|$ is nonnegative, bounded and
harmonic in the upper half-plane and continuous on its closure.
Apply the half-plane Poisson formula
(see~\cite[p.~148, Theorem~7.5]{ABR01}) and let
$\varepsilon\downarrow0$ by monotone convergence, as in
\eqref{poisson:log}.

To integrate \eqref{gain:convolution}, note that
\[
\left.(1-\partial_y)\frac{y}{\pi(z^2+y^2)}\right|_{y=1}
=\frac{2}{\pi(1+z^2)^2}.
\]
Apply $1-\partial_y$ to \eqref{poisson:log} with $v_1=1$ and
$v_2=B$, and set $y=1$. Differentiation under the integral is
justified by an integrable majorant for $1/2\le y\le3/2$. We get
\begin{equation}\label{gain:average}
	\int_\R\frac{2}{\pi(1+z^2)^2}\,\frac a2
	\log\frac{B^2+z^2}{1+z^2}\dd z
	=a\left(\log\frac{B+1}{2}+\frac12-\frac1{B+1}\right)<1.25a .
\end{equation}
Since $\pi/\mu=H$ and $\int_\R V_0=2\pi\xi\chi_1 Hb$,
\eqref{gain:convolution} and \eqref{gain:average} give
\eqref{gain:weight}.

The second derivative of $\log(\cosh(lt)+a)$ is largest at
$t=0$. Hence $E(t)\ge e_h(t)\ge e_h(0)\exp(-l^2t^2/(2(1+a)))$.
Use Jensen's inequality (see~\cite[p.~62, Theorem~3.3]{Rud87})
with probability weight $W/\mathbb E W$. Since $0\le W\le1$,
the weighted second moment of $t$ is at most $\mathbb E t^2/w$.
Thus the positive term from the signed variation, after division
by $2\pi$, satisfies
\begin{equation}\label{gain:positive}
	\frac{0.65}{2}a^2\xi\chi_1 b\,\mathbb E(W(x)E(t))
	\ge 0.325a^2\xi\chi_1 b\,e_h(0)w\exp(-j/w),
\end{equation}
where \eqref{sum:e2756} gives
\begin{equation}\label{sum:e2818}
	j=\frac{\pi^2}{8(1+a)}\left(
	\frac{1-\xi^2+2(1+\xi)\sin\eta}3+\frac8{\pi^2}\sin^2\eta\right).
\end{equation}
The first term on the right of \eqref{sum:e2731} gives the error involving
$EN$ in \eqref{absorb}. The second gives \eqref{gain:positive}, with $j$ as
in \eqref{sum:e2818}.

We bound the right-hand side of \eqref{gain:positive} on seven
intervals starting at
$\xi=2/3$. Recall that $\eta=\pi(1-\xi)/2$ and $\alpha=\pi/(2+\xi)$.
As $\xi$ increases, $a=\cos\eta$ and
$b=(1+\xi)/(1+\xi+\sin\eta)$ increase, while $j$ and
$e_h(0)=\pi\tan\alpha\,\tan(\eta/2)/(2\alpha)$ decrease.
For $j$, use the fact that $(1+\xi)\sin\eta$ decreases on
$[2/3,0.905]$. To bound $\chi_1$ from below, observe that
\[
-\frac{\dd}{\dd\eta}\arctan(\cot\eta\,\tanh\eta)
=\frac{\sinh(2\eta)-\sin(2\eta)}{\cosh(2\eta)-\cos(2\eta)}
\le\frac{2\eta}{3}.
\]
The inequality follows by comparing coefficients of the power
series. Integrating from $0$ to $\eta$ gives
\[
\chi_1\ge\frac12+\frac{\pi/4-\eta^2/3}{\pi-2\eta}.
\]
The right-hand side increases with $\eta$ on $[0,\pi/6]$.
Thus we use the right endpoint of each interval for the lower
bounds on $\chi_1$ and $e_h(0)$ and the upper bound on $a$.
The left endpoint gives the lower bounds on $a$, $\xi$ and $b$
and the upper bound on $j$.
\begin{equation}\label{sum:e2847}
	\begin{array}{c|rrrrrrr}
		\xi\text{ up to}&0.68&0.70&0.73&0.77&0.82&0.87&0.905\\ \midrule
		a>&0.866&0.876&0.891&0.911&0.935&0.960&0.979\\
		a<&0.877&0.892&0.912&0.936&0.961&0.980&0.989\\
		b>&0.769&0.777&0.789&0.807&0.833&0.867&0.902\\
		\chi_1>&0.828&0.823&0.816&0.806&0.794&0.782&0.773\\
		e_h(0)>&0.817&0.751&0.658&0.541&0.408&0.285&0.203\\
		j<&0.624&0.597&0.556&0.496&0.417&0.322&0.229\\
		w>&0.588&0.591&0.597&0.607&0.624&0.649&0.675
	\end{array}
\end{equation}
The last row of \eqref{sum:e2847} follows from \eqref{gain:weight} using the
upper
bound on $a$. Substitution of the lower bound on $a$ into
\eqref{gain:positive} gives, in order, lower bounds
\begin{equation}\label{sum:e2862}
	0.0171,\quad 0.0175,\quad 0.0179,\quad 0.0185,\quad
	0.0188,\quad 0.0187,\quad 0.0184 .
\end{equation}
The rational bounds can be checked as in \sect{sec:arithmetic}.
In particular, each entry of \eqref{sum:e2862} exceeds $0.016$ throughout
the required range.

\subsection{The initial integral for \texorpdfstring{$n=22,23$}{n=22, 23}}\label{integral22}
Suppose $n=22,23$. We first give a bound for the largest Poisson derivative,
then use \sect{signed22} to improve the two integrals.

\par\medskip
\noindent\textbf{Step 1: An absolute cap.}\enspace
We have $x_i\le0.080$. Indeed \eqref{u32} without the additional term, with
$n,n-1,0.12$ in place of $32,31,0.16$ and $H=2.31$, gives a mean greater
than $\exp(-0.88)$ over the other $t_j$. Suppose $x_i>0.080$. Then
$0.503<q_i^2$ and $q_i<0.754$. Apply \eqref{sum:e1904} and
\eqref{sum:obstruction} with $\sqrt{0.88}$ in place of $\sqrt{0.83}$ and the
exponent $10$ in place of $11$. Take $x_0=0.080$, with $N\le23$ in
\eqref{doublezero}. For each $Q$ use the first column entry $Q_0$ with $Q\le
Q_0$.
\begin{equation}\label{sum:e2874}
	\begin{array}{c|ccccc}
		Q_0&d_i<&P<&|G(0)|<&h&m_0\\ \midrule
		0.725&0.123&0.124&0.76&0.12&0.0500\\
		0.744&0.079&0.079&0.64&0.20&0.0523\\
		0.754&0.027&0.032&0.35&0.40&0.0535
	\end{array}
\end{equation}
For the replacement by $A$, use $XV/A>2.09$, $W/A<0.61$ and $A<1.83$, in
\eqref{sum:radial}. We have $X>2.96$. In \eqref{sum:obstruction} with
\eqref{sum:e2874}, the quadratic parts exceed $0.208,0.191,0.37$
respectively. For the first and third rows split at $X=4$, and for the
middle row at $4,5,5.25$. On each interval the separate lower bounds for the
two parts suffice. This proves the cap.

\par\medskip
\noindent\textbf{Step 2: The coefficients on the cut.}\enspace
For $\xi\le0.50$ use \sect{avgangle} with the bounds on $D_1$ used for
\eqref{sum:e1932}. Take
\begin{equation}\label{sum:e2886}
	\rho=0.75,\ 0.565,\ 0.36,\ 0.221,\ 0.128,\ 0.041,\ 0.010
\end{equation}
in the order of Table~\ref{cut:jointTab}. The choices in \eqref{sum:e2886}
give the required absorption for $X\le0.080$, and we may use the
coefficients of \eqref{cut:finalX} with $2.208$ in place of $2.202$, adding
$0.007$ to each of the seven entries. On the two intervals in
\sect{bothparts} through $\xi=0.60$, take $\rho=0.63,0.29$ giving
$\kappa=0.796,0.867$. Above $0.60$ through $2/3$ take $\kappa=0.93$.

The table \eqref{sum:e1932} for $C$ is still valid. Indeed where the bound
on $a_*/\mu$ is needed we can replace $0.080$ by $0.075$ in $2D_1 X/e_h(x)$.
In the notation of \sect{bothparts} we have $R(x)\le 2.45$ for $0\le
x\le1.55$ on $[0.60,2/3]$ in $\xi$, and for $0\le x\le1.40$ on
$[0.50,0.60]$. For $0.50\le\xi\le0.60$ use the bounds in the last step of
\sect{bothparts}, or for $[0.50,0.54]$ use \eqref{avlocal} and the endpoint
comparison for $R$ with $R(0)<1.50$. Thus in Lemma~\ref{pointwise},
\begin{equation}\label{sum:e2892}
	\theta(x)\le 0.855(1-0.828/2.45),\qquad
	\theta(x)+(1-\theta(x))8/(3\pi)<0.9375 ,
\end{equation}
which verifies the condition in \eqref{sum:e2892}.

\par\medskip
\noindent\textbf{Step 3: The two integrals.}\enspace
For $1.40\le H\le0.080n$ and $n\max_{1\le i\le n-1}x_i\le H$, write
\begin{equation}\label{sum:e2900}
	F_n(H)=0.667n+0.575-2.79(1+\log H)+0.345H .
\end{equation}
Then
\begin{equation}\label{u22}
	(n-1)\exp(-D)>F_n(H),\qquad (n-1)\exp(-D_0)>F_n(H)+0.154+0.249H .
\end{equation}
For the first inequality in \eqref{u22} start with the proof of \eqref{u24}.
The changes in the first seven coefficients and the two values of $\kappa$
cost at most
\[
(0.007\cdot0.382+3(0.009\cdot0.050+0.002\cdot0.075))H<0.005H .
\]
For $\xi\ge2/3$ through $y=0.88$, take $11/12$ of the values of $\rho$ in
\eqref{sum:e2318}, since the bounds on $X_r$ increase by at most $12/11$.
The five lower bounds for \eqref{sum:e2355} can be taken to be
\begin{equation}\label{sum:e2912}
	0.45,\quad 0.61,\quad 0.48,\quad 0.66,\quad 0.59 ,
\end{equation}
using $23$ in place of $25$ and $1.40$ in place of the first two lower
bounds for $\min(H,1/y)$. Integrating the bounds in \eqref{sum:e2912} gives
a saving of more than $0.16$. Add $0.016\cdot 0.29n>0.102$ by
\eqref{sum:e2862}. The term between jumps exceeds $0.120$ since
$0.628^2\cdot22/72>0.120$, and the saving beyond $y=0.88$ is at least
$0.233$ by \eqref{sum:e599}. Thus the constant term exceeds
$0.16+0.102+0.120+0.233-0.039=0.576$.

At $H=0.080n$ \eqref{sum:e2900} and \eqref{u22} give $D<0.604$ and
$a_0>0.546$. In the proof of \eqref{u28} take
\begin{equation}\label{sum:e2918}
	f(t)\ge\max(t,0.63t+0.1426)
\end{equation}
by taking tangents at $a_0$ and $a_0\exp(-0.74)$. It follows from
\eqref{sum:e2918} that $f(t_i)\ge n x_i\max(q_i^2,0.29)$. Indeed up to
$q_i=0.41$ minimize $0.63q^2+0.1426/(23\cdot0.081q)$. From $0.41$ through
$0.45$ use $0.084$ in place of $0.081$ and compare at $0.45$. Above $0.45$
through $\sqrt{0.29}$ use
\[
0.63y+0.1426/(23(0.0105+0.135y))>0.29
\]
by the arithmetic--geometric mean inequality. The bound for $x_i$ here
follows as in \sect{steps28} and \eqref{smallcap}.

We can now use \eqref{hand:base} up to $y=0.29$. Above $0.26$ use the bound
$0.955$ for the fifth interval in the calculation of \eqref{sum:e1741},
since the new gain $0.35x^2$ from $x=0.40$ still gives a value below $0.955$
after the tail loss. We save at least
\begin{equation}\label{sum:e2928}
	(0.00679+0.030\cdot0.045)n+(0.215+0.030\cdot1.154)H.
\end{equation}
The sum of the lengths weighted by square roots of the rates is still
greater than $0.570$, by subtracting $0.108\sqrt{0.18}+0.023\sqrt{0.24}$
from $0.628$. Thus in the lower bound between jumps we may use $0.098$ in
place of $0.120$. Combining \eqref{sum:e2928} with the change in the gain
between jumps proves \eqref{u22}. Taking $H=0.080n$ we obtain $D_0<0.555$.

\subsection{The power and the center for \texorpdfstring{$n=22,23$}{n=22, 23}}\label{steps22}
We take $n=22,23$ and use a smaller inner circle for the maximum principle.
We will also use the extra vanishing of the derivative at each $\beta_i$
when estimating the derivative at the boundary point.

\par\medskip
\noindent\textbf{Step 1: The inner circle.}\enspace
Use the definitions of \sect{steps26} and \eqref{add24} with $22,21$
replacing $24,23$, respectively, and
\begin{equation}\label{sum:e2938}
	b_2=0.44,\quad R=-\log b_2,\quad h=\tanh R,\quad
	A=21\arctanh(Ch),\qquad
	J=\big[\log(1.140(C^{-1}-0.456C))\big]_+ .
\end{equation}
With the parameters in \eqref{sum:e2938}, \eqref{entropyexp} holds with
$22\gamma/n$ in place of $\gamma$. To see this, note that
$\sigma_0=0.1936$ and $a>0.577$ in \eqref{rad:integral35}.
At $a=0.75$ use \eqref{int:extend}. At $a=0$ we have
$I(\ell)=\mathcal J(\ell)$ in \eqref{rad:Jode}. We claim
$\mathcal J(\ell)<1.295$ for all $\ell>0$. In the series
\[
\mathcal J(2.2)=4.4e^{-2.2}
\sum_{j=0}^{\infty}\frac{2.2^j}{(2j+1)j!},
\]
sum through $j=10$ and bound the tail by a geometric series
with ratio $2.2/12$. This gives $\mathcal J(2.2)<1.29$, so
$\mathcal J'(2.2)>0$ by \eqref{rad:Jode}. At any stationary
point $\mathcal J''(\ell)=-\mathcal J(\ell)/(2\ell^2)<0$.
Hence $\mathcal J$ increases on $(0,2.2]$. For $\ell\ge2.2$
the derivative is negative whenever $\mathcal J=1.295$,
which proves the claim. The integral \eqref{rad:integral35}
decreases with $a$ and is convex in $a$. Therefore
\[
I(\ell)\le\left(1-\frac{0.577}{0.75}\right)1.295
+\frac{0.577}{0.75}\,1.018<1.082.
\]
Consequently
\begin{equation}\label{sum:e2945}
	1.082\frac{22}{21}\frac{(1+\sigma_0)^2}{4 b_2(1-\sigma_0)}<1.140,
	\qquad h^2>0.456 .
\end{equation}
Substitution of \eqref{sum:e2945} gives the required bound on $\log U+\log
I(\ell)$ in \eqref{rad35}. The factor $n/22$ is allowed by the comparison
used for \eqref{sum:e1988}, since $x-J\le\arctanh(Ch)$ for $0\le e\le0.555$.

Here use $x\le0.40$ up to $e=0.20$ and $2e-J<0.10$ thereafter. On $0.40\le
e\le0.555$ we can use the stronger estimate \eqref{add24} with $0.41$
replacing $0.34$ in \eqref{sum:e2448}. Indeed $V\le h^2(1-C^2)<0.41$,
$J\ge2e$ and $h\exp(x-2e)>0.41+x-2e$. Use \eqref{sum:e1761} for $\omega$ and
the endpoint test for \eqref{ret28} for $\rho$.

\par\medskip
\noindent\textbf{Step 2: The boundary derivative.}\enspace
Whenever $g\ge4.33$, $W=\gamma R\ge gR$, we may take $j=0$ in \eqref{jmean}
and
\begin{equation}\label{sum:e2955}
	\begin{array}{c|ccc}
		1-Q\le\lambda&0.40&0.20&0.14\\ \midrule
		C_1&2.86&1.84&1.65
	\end{array}
\end{equation}
where $C_1$ replaces $C$ in \eqref{sum:individual}. To verify
\eqref{sum:e2955} take $x=|\beta_i|^2$, $e=|Y(\beta_i)|$ and $c(e)$ from
\eqref{eq:boundary-terms}. For $x\le b_2^2$ use $e\le\exp(-W)x/b_2^2$ by the
Schwarz--Pick argument for \eqref{sum:innerdisk}. It suffices to check
$gc(\exp(-gR))\exp(-gR)/b_2^2<C_1$ at $g=4.33$.

Otherwise let $y=-\gamma\log(x)/2$. Applying \eqref{gain} as in
\eqref{sum:outside} gives
\begin{equation}\label{sum:e2964}
	g(1-x)e/x\le\frac{2y\exp(-0.735y)}
	{1+(W/\pi)\sin(\pi y/W)} ,
\end{equation}
using $(\exp v-1)/v\le\exp(0.57v)$ for $v\le2R$. Since $W>3.5$, for $1\le
y\le2$ use $e<0.17$ and the denominator $1+0.54 y$, giving an upper bound
$0.624$ by comparison at one. For $2\le y\le3.5$ use the denominator
$1+0.636(3.5-y)$, and above $3.5$ use one. The bound is below $0.56$ by
differentiation, and $e<0.057$. Multiplication by $c(e)$ gives the required
bound in \eqref{sum:e2964} for $y\ge1$.

For $0\le y\le1$ use $(W/\pi)\sin(\pi y/W)\ge0.87 y$, and do the polynomial
comparison of \eqref{jmean} with
\begin{equation}\label{sum:e2971}
	U=1+1.87y+1.37y^2+0.60y^3,\quad
	V=1+1.605y+0.909y^2+0.30y^3 .
\end{equation}
The polynomials $U,V$ in \eqref{sum:e2971} are lower bounds on
$(1+0.87y)\exp(y)$ and $(1+0.87y)\exp(0.735y)$ by expansion. The
coefficients of
\begin{equation}\label{sum:e2976}
	C_1 V(U-\lambda)^2-2yU((2+2\lambda)U+1-\lambda^2)
\end{equation}
are positive for all powers $y^j$ with $j\ge4$. For $0\le j\le3$ the
coefficients are positive in the first column of \eqref{sum:e2955}. In the
last two columns the cubic truncations of \eqref{sum:e2976} are bounded
below by
\begin{equation}\label{sum:e2980}
	1.17+0.66y-1.20y^2,\qquad
	1.22+0.73y-1.46y^2-0.30y^3
\end{equation}
respectively. Both polynomials in \eqref{sum:e2980} are positive on the
interval in question, which proves \eqref{sum:e2955}.

\par\medskip
\noindent\textbf{Step 3: First bounds on the center.}\enspace
Starting with \eqref{u22} of \sect{integral22}, we use two rows, passing to
the second after improving the largest Poisson derivative. In the first row
$gR>3.55$. To see that $Q\ge0.60$, use the four radii and values of $y$ in
\eqref{sum:e2382}. With $n\ge22$ and $\max_{1\le i\le n-1}x_i\le0.080$, the four lower
bounds for $S(r)$ become $0.47,0.382,0.210,0.092$. If $Q<0.60$, the
corresponding lower bounds for $T_i$ are $0.73,1.07,1.34,1.48$ by
\eqref{gain}. Consequently
\[
Z\av T>0.088\cdot0.49\cdot0.73+0.172\cdot0.64\cdot1.07
+0.118\cdot0.81\cdot1.34+0.092\cdot0.95^2\cdot1.48>0.39,
\]
contradicting $Z\av T\le(22/23)\exp(-\bar d)(\bar d+\log\cosh\bar d)<0.39$
since $\bar d\le0.555$.

Here are the two rows for the exponent. The headers $d,e$ denote bounds for
$D,D_0$. Use $\lambda=0.435$ and $N=0.295$ in the correction to
\eqref{uprimea} from \eqref{sum:e2454}.
\begin{equation}\label{sum:e2995}
	\begin{array}{c|cc|cccccc}
		&d&e&g&\rho&\omega&P&K&W_0\\ \midrule
		1&0.604&0.555&4.33&0.37&2.49&0.123&0.442&3.55\\
		2&0.582&0.537&4.60&0.35&2.45&0.121&0.416&3.77
	\end{array}
\end{equation}
For the two rows of \eqref{sum:e2995} we check \eqref{uprimea},
\eqref{conetest}, \eqref{shorttest} and \eqref{critQ}. In the first line we
omit the improvement from \sect{nocrit}. In the others use the two endpoints
of the indicated intervals for $A$ and the three Bernstein coefficients in
\eqref{conetest}.
\begin{equation}\label{sum:e3003}
	\begin{array}{c|ccc|ccc|c|c}
		& B&a_*&Q_*&c&s_0&\Delta&[A_0,A_1]\text{ contained in}
		&\text{left in \eqref{critQ}}<\\ \midrule
		1&0.185&0.175&0.84&&&&&0.156\\
		1&0.314&0.196&0.87&0.34&1.07&0.043&[0.498,0.715]&0.128\\
		2&0.358&0.2158&0.888&0.30&0.99&0.0515&[0.559,0.796]&0.1115
	\end{array}
\end{equation}

For \eqref{sum:e3003}, \eqref{horocone} follows from
$nx_0\ge\exp(-d)/Q_*^2>0.69$ and $n\max_{1\le i\le n-1}x_i\le1.84$. For the short tests the
left sides in the last inequality of \eqref{shorttest} are below
$0.127,0.1115$. In extending the path, take $\sqrt u<0.711,0.701$,
respectively, and $\exp(-y_*/\gamma)>0.623,0.620$. The upper bounds
$E_{3.55}(1.47)<0.092$, $E_{3.77}(1.60)<0.076$ allow for the remaining
segment since its endpoint distance in the disk is less than $0.16$.

\par\medskip
\noindent\textbf{Step 4: Two applications of the individual estimates.}\enspace
Use \eqref{cap2}. For $3.55\le W_0\le3.98$ the verification of
\eqref{rad:logconv} for \eqref{sum:e2411} applies. The following entries are
for $Q_*=0.87,0.888$ in order. By \eqref{rad:replace}, multiply $\omega$ by
$a$ in the test.
\begin{equation}\label{sum:e3017}
	\begin{array}{c|cc|ccc}
		&a&\nu&q&V<&t>\\ \midrule
		1&0.94&0.65&0.66,\ 0.80&1.65,\ 3.36&1.091,\ 0.423\\
		1&0.75&0.50&0.80,\ 0.82&3.36,\ 4.10&0.599,\ 0.450\\
		2&0.94&0.65&0.645,\ 0.70,\ 0.80&1.47,\ 1.81,\ 2.92&1.257,\ 1.061,\ 0.612\\
		2&0.75&0.50&0.80,\ 0.85&2.92,\ 4.80&0.750,\ 0.377
	\end{array}
\end{equation}

Below the first endpoints in \eqref{sum:e3017} use Lemma~\ref{abscap} with
maximizing parameters below $0.243,0.234$, respectively. Above the last
endpoints use \eqref{weight}. For the first row the bounds on $d_i$ at
$0.66,0.80$ exceed $0.384,0.018$ by the first line. Thus we get $n\max_{1\le i\le n-1}x_i\le1.57$, justifying the second row of \eqref{sum:e2995} by \eqref{u22}.
In the second row we have $d_i>0.479,0.375,0.128$ in the third line. This
gives
\begin{equation}\label{sum:e3028}
	n\max_{1\le i\le n-1}x_i\le1.50,\qquad nX_{0.70}\le1.41.
\end{equation}
By \eqref{sum:e3028} we may use \eqref{u22} with $H=1.50$ and add
\begin{equation}\label{sum:e3032}
	0.09(2.31(0.585-0.49)+1.4(0.666-0.586))
\end{equation}
as in \eqref{sum:e2422}, integrating the reduction of $nX_r$ from $1.50$ to
$1.41$ in \eqref{sum:e3032}. We obtain $D<0.571$ and $D_0<0.527$.

\par\medskip
\noindent\textbf{Step 5: Using small critical values in the derivative estimate.}\enspace
The secants with $q_i<Q$ can be used to reduce the upper bound for $M$.
Suppose that $Q_1\le Q<Q_*$ and $n\max_{1\le i\le n-1}x_i\le H$. Let $B_0$ be an upper
bound for
\begin{equation}\label{sum:quadratic}
	n x_i(1-q_i^2/Q_*^2).
\end{equation}
Choose $\Lambda$ with $\Lambda H\le1$ and $C_1/g\le\Lambda B_0<1$. Then with
$A=1-\Lambda B_0$ we have
\begin{equation}\label{sum:e3043}
	(1-|\beta_i|^2)(q_i/Q)^2\le
	1-A|\beta_i|^2-\Lambda n x_i(1-q_i^2/Q^2).
\end{equation}
When $q_i<Q$, the difference between the two sides of \eqref{sum:e3043}
is affine in $|\beta_i|^2$. At zero use $\Lambda nx_i\le1$,
and at one use $nx_i(1-q_i^2/Q^2)\le B_0$ by \eqref{sum:quadratic}.
When $q_i\ge Q$, the last term on the right of \eqref{sum:e3043} is
nonnegative, so \eqref{sum:individual} with $j=0$ and
$C_1/g\le\Lambda B_0$ suffices. Summing \eqref{sum:e3043} over $I$
and dividing by $n-1$, we can replace the numerator of the
upper bound in \eqref{jmean} by $1-z(D)-Au'$, where
\begin{equation}\label{sum:center}
	z(D)=\Lambda\left(\frac{n-H}{n-1}-\exp(-D)/Q_1^2\right),
\end{equation}
by \eqref{hand:base}, \eqref{sum:mass} and $Q\ge Q_1$. Accordingly, in
\eqref{uprimea} use $B\le A\exp(-d)/(1-z)$ and add $-\log(1-z)$ to the
right, with $0\le z\le z(d)$. This follows because $\exp(-D)/(1-z(D))$
decreases in $D$ when $\Lambda(n-H)\le n-1$. We can also replace $z(D)$ by
zero when it is negative.

For $Q_*\le0.92$ take $B_0=0.79$, using $x_i\le0.084q_i$ up to $0.45$,
$x_i\le 0.0105+0.135q_i^2$ up to $\sqrt{0.503}$ and $H=1.50$ thereafter. For
the middle interval maximize the resulting quadratic in $q_i^2$.

\par\medskip
\noindent\textbf{Step 6: Extending the path.}\enspace
In the notation of \eqref{gain}, put $y_0=-\gamma\log|\beta_i|$ for a
critical point with $y_0<y_*$. Suppose that
\begin{equation}\label{sum:e3057}
	b\le (W/\pi)\sin(\pi y/W)\qquad(y_0\le y\le y_*).
\end{equation}
Under \eqref{sum:e3057}, on the radius through this critical point the
modulus of $Y$ between $y_0$ and $y_*$ is at most $\exp(-y_0-\arsinh b)$.
Indeed for the strip function in the proof of \eqref{gain}, its modulus $f$
on this segment satisfies $f(y_0)\le v=\exp(-\arsinh b)$ and
$|f'|\le(1-f^2)/(2b)$ almost everywhere. Use $f(y)\le\tanh(\arctanh
v+(y-y_0)/(2b))$. The right side multiplied by $\exp(-y)$ is decreasing,
since $(1-v^2)/(2b)=v$. Thus we can extend the path whenever the resulting
bound is below $1-Q_*$.

\par\medskip
\noindent\textbf{Step 7: One further application.}\enspace
Take $d=0.571$, $e=0.527$, $g=4.75$, $\rho=0.34$, $\omega=2.40$, $K=0.403$,
$P=0.120$, with $\lambda,N$ as in the correction \eqref{sum:e2454} for
\eqref{sum:e2995}. Use $H=1.50$, $Q_1=0.888$, $\Lambda=0.66$. For
$Q_*=0.915$ we may take $z=0.170$, $B=0.325$, giving $a\ge0.263$. In
\sect{nocrit} take $c=0.30$, $s_0=0.82$, $\Delta=0.060$. The Bernstein
coefficient test for \eqref{conetest} applies with $0.720<A_0<A_1<0.948$,
and the two left sides in the last inequality of \eqref{shorttest} and in
\eqref{critQ} are below $0.0845$. For the path take $b=1.08$, since
$W>3.89$, $y_*<2.47$, and for a critical point nearest the center $y_0>1.70$
by $|\beta_i|\le\sqrt{\tanh e}$. Hence $Q\ge0.915$.

Here are data for \eqref{cap2}, with $W_0=3.89$ and even $Q_*=0.914$.
\begin{equation}\label{sum:e3066}
	\begin{array}{cc|cccc}
		a&\nu&q&V<&t>&d_i>\\ \midrule
		0.94&0.65&0.632,\ 0.65&1.303,\ 1.38&1.400,\ 1.346&0.557,\ 0.529\\
		0.94&0.65&0.70,\ 0.80&1.64,\ 2.55&1.183,\ 0.769&0.442,\ 0.211\\
		0.75&0.50&0.80,\ 0.88&2.55,\ 4.80&0.875,\ 0.402&0.25,\ 0.060
	\end{array}
\end{equation}
For \eqref{sum:e3066}, below $0.632$ take the maximizing parameter less than
$0.226$ and above $0.88$ use \eqref{weight}. This gives $n\max_{1\le i\le n-1}x_i\le1.44$,
$n X_{0.65}\le1.40$, $n X_{0.70}\le1.32$. Thus in \eqref{u22} take $H=1.44$
and add
\[
0.04\cdot2.31(0.49-0.65^2)+0.12(2.31(0.585-0.49)+1.4(0.694-0.586)).
\]
It follows that
\begin{equation}\label{dnew22}
	D<0.561,\qquad D_0<0.519 .
\end{equation}

\par\medskip
\noindent\textbf{Step 8: The center for $0.405<D\le0.561$.}\enspace
Under \eqref{dnew22}, combine \eqref{sum:e2454} and \eqref{sum:center} in
\eqref{uprimea}. Here $N=0.291$ in the correction to \eqref{uprimea}. We
list the data in order of use, with $Q_1$ taken to be $0.915$ in the first
column and the value of $Q_*$ from column $j-1$ in each column $j\ge2$. In
the first row $d$ is the upper endpoint of the interval. Use $H=1.44$.
\begin{equation}\label{sum:e3085}
	\begin{array}{c|rrrrrr}
		d&0.561&0.535&0.50&0.48&0.455&0.43\\ \midrule
		e&0.519&0.519&0.50&0.48&0.455&0.43\\
		g&4.88&4.88&5.19&5.51&5.95&6.40\\
		\rho&0.33&0.33&0.30&0.28&0.25&0.23\\
		\lambda&0.43&0.43&0.425&0.420&0.415&0.410\\
		P&0.118&0.118&0.114&0.111&0.106&0.102\\ \midrule
		B_0&0.795&0.80&0.815&0.825&0.835&0.85\\
		\Lambda&0.69&0.69&0.65&0.60&0.55&0.50\\
		z&0.205&0.202&0.180&0.166&0.147&0.128\\
		B&0.323&0.328&0.347&0.374&0.400&0.428\\ \midrule
		a_*&0.283&0.296&0.319&0.336&0.357&0.376\\
		K&0.393&0.393&0.369&0.348&0.322&0.299\\
		c&0.29&0.28&0.27&0.26&0.25&0.24\\
		s_0&0.75&0.72&0.665&0.625&0.58&0.54\\
		\Delta&0.066&0.069&0.075&0.080&0.085&0.089\\
		Q_*&0.925&0.93&0.94&0.945&0.95&0.96
	\end{array}
\end{equation}

For \eqref{sum:e3085}, substitute $x_i\le0.0105+0.135q_i^2$ into
\eqref{sum:quadratic} and maximize the resulting quadratic in $q_i^2$, whose
maximum is $23\cdot0.135(Q_*^2+0.0105/0.135)^2/(4Q_*^2)$. The bounds for $z$
use $(n-H)/(n-1)>0.979$. For example, in the first column $b=0.477$, and the
right side of the modified \eqref{uprimea} exceeds $0.245$. In the tests of
\sect{nocrit} we have $nx_0>0.66$, and can use successively the following
intervals for $A$ in the quadratic comparison.
\[
[0.795,1.029],\quad [0.846,1.080],\quad [0.941,1.178],\quad
[1.016,1.256],\quad [1.114,1.354],\quad [1.208,1.446].
\]
For both \eqref{critQ} and the last part of \eqref{shorttest}, upper bounds
for the left sides in the six columns of \eqref{sum:e3085} are
\[
0.0745,\quad 0.0695,\quad 0.0595,\quad 0.054,\quad 0.049,\quad 0.0395 .
\] To extend the path by \eqref{sum:e3057} use $b=1.08$. Indeed $W>4$,
$W-y_*>1.34$ and at a nearest critical point the lower bounds for $y_0$ are
respectively $1.79$, $1.79$, $1.99$, $2.19$, $2.50$ and $2.85$.

\subsection{The weighted comparison for \texorpdfstring{$n=22,23$}{n=22, 23}}\label{weighted22}
For $0.405<D\le0.561$ put $W_0=3.98$. In \eqref{stripinverse} use the
largest $Q_*$ not exceeding $Q$ from the list $0.925,0.930,\ldots,0.960$.
Put
\[
q_0=Q_*-0.019,\qquad U=(Q_*-0.011)^{-2}.
\]
Thus $\exp(-W_0)<Q_*-q_0$. Use \eqref{sum:e1179} with $d'=D$, $\eta=0.23$
for $B_i'$ and $b'$.

\par\medskip
\noindent\textbf{Step 1: Curvature.}\enspace
We verify \eqref{curvature} for $\nu\le0.87$, $\theta\le0.68$. In the
notation of Lemma~\ref{interp}, $1.266<B<1.267$, $H<1.615$, $v/z<0.52$ and
\begin{equation}\label{sum:e3125}
	a\le 0.87(1-0.32\exp(-0.52z)).
\end{equation}
The second expression in \eqref{rad:polyv} is at most $2.04$ through $\pi/2$
and $2.40$ throughout. For the first use
\begin{equation}\label{sum:e3129}
	1.56+0.926z+0.0354z^2\quad(z\le\pi/2)
\end{equation}
since \eqref{sum:e3125} gives $a^2\le0.56$. On this half $z/(H\sin
z)\ge0.72$, using $z/\sin z\ge 1+\sin^2 z/6$ and comparison at $\sin z=1$.

Write $\eta_1=y(1+3/(\exp(y+\arsinh y)-1))$. Up to $z=0.80$ take
$\eta_1\ge1.36$, $w\ge0.43$. Until $z=1.15$ use
$\eta_1\ge0.80y+0.59\ge1.01z+0.59$, with $w\ge0.33$ through $1$ and
$w\ge0.25$ thereafter. For the estimate on $\eta_1$ we extend the tangent
argument of Lemma~\ref{interp} down to $y=1.25$, where $1+1/\sqrt{1+y^2}\ge
2/y$ still holds. Between $1$ and $1.25$ use
\begin{equation}\label{sum:e3135}
	0.20y+3y/(\exp(2y-0.11)-1)>0.59
\end{equation}
by differentiation, since $y-\arsinh y>0.11$. Using \eqref{sum:e3135},
compare $(1+w)\eta_1+0.72(1-w)$ with \eqref{sum:e3129}.

From $1.15$ to $\pi/2$ use $H\sin z<1.615$ and $w\ge0.56(\pi/2-z)$. As
$\arsinh B<1.06$, we have $3y/(\exp f-1)>0.28$ by taking $y=1.99$ in
$3y/(\exp(y+1.06)-1)$. This gives
\[
A\ge 1.885z+0.28+0.56(\pi/2-z)(0.647z+0.28),
\]
which suffices by concavity and comparison at the endpoints.

Put $x=z-\pi/2$. For $0\le x\le0.70$ we have $w\ge-0.70x$, using $H\ge1.5$
up to $0.46$ and $\sin x/x<0.966$ thereafter with $H>1.39$. Also
\begin{equation}\label{sum:e3147}
	\frac1{H\sin z}\ge0.619+0.464x^2
\end{equation}
by $\sec x\ge1+x^2/2$ and $\sqrt{1+B^2}/H\ge1+0.307\sin^2 x$, since $\sin^2
x\ge0.82x^2$. The remaining term in $A/z$ satisfies
\begin{equation}\label{sum:e3151}
	\frac{3B(1+w)}{\exp f-1}
	\ge 0.178(1-0.70x)\exp(-1.27x)\ge 0.151-0.19x .
\end{equation}
For \eqref{sum:e3151} take the tangent at $0.35$. Thus
$A/z\ge2.036-0.645x+0.464x^2$. For the upper bound we have
$a^2\le0.56+0.12x$ by differentiation, so it suffices to check
\begin{equation}\label{sum:e3156}
	2.036-0.645x+0.464x^2\ge
	1.56/(1.57+x)+0.926+0.0354(1.571+x)+0.112x .
\end{equation}
After multiplying \eqref{sum:e3156} by $1.57+x$ the difference exceeds
$0.094-0.19x-0.065x^2+0.464x^3>0$ by minimization. Above $0.70$ use
$1/(H\sin z)>0.93$ giving $A/z>1.86$, whereas the upper bound divided by $z$
is below $1.80$ since $a^2<0.67$. This proves \eqref{curvature}.

\par\medskip
\noindent\textbf{Step 2: The multiplier and the right endpoint.}\enspace
Interpolate $1/M$ linearly in $D$ using
\begin{equation}\label{sum:e3164}
	\begin{array}{c|rrrrrrrr}
		D&0.561&0.535&0.519&0.50&0.48&0.455&0.43&0.405\\ \midrule
		M&0.462&0.417&0.390&0.355&0.318&0.282&0.247&0.215
	\end{array}
\end{equation}
With $M$ from \eqref{sum:e3164} we claim that with $z=\exp(-7.96/\gamma)$,
\[
M z^2/b'>0.039 .
\]
For $u\ge0.30$ use $b'\le D+0.02861-0.189$, since $G\le 0.519u-u^2/2$. For
$u<0.30$ use $x\ge0.70b+0.045-\log(1.30)$ in \eqref{add24} with the present
parameters. The following bounds suffice, with the two rows in each pair
giving lower bounds in the same order of cases.
\begin{equation}\label{sum:e3175}
	\begin{array}{c|rrrr}
		D\text{ up to}&0.455&0.48&0.50&0.561\\ \midrule
		\gamma\ge&5.95&5.51&5.19&4.88\\
		&6.40&6.40&6.25&5.85\\
		M/b'>&0.72&0.87&0.93&1.044\\
		&0.49&0.58&0.62&0.671
	\end{array}
\end{equation}
For the last column of \eqref{sum:e3175} check the ratios at the lower
endpoint in $D$, since differentiation shows that both ratios increase on
the interval. In the other columns check the lower endpoint for
$M/(D+0.02861)$ and just compare opposite endpoints for $u\ge0.30$.

For $q_0\le q_i\le Q_*$ put $t=(Q_*-q_i)/0.019$. Then $|\beta_i|^2\ge zt$ by
the argument for \eqref{sum:innerdisk}. Thus
\begin{equation}\label{sum:e3187}
	MP_1(T_i)/b'\ge 0.0195t^2(1+0.13t)
	\ge 0.0506(t-11/19)_+\ge (q_i^{-2}-U)_+ .
\end{equation}
Indeed $t^2/(t-11/19)$ decreases for $11/19<t\le1$. Split at $0.85$ in the
middle comparison and use convexity at the endpoints in the last one. At
$q_0$ the lower bound \eqref{sum:e3187} also applies to the interpolating
function, as in \eqref{sum:e2551}.

\par\medskip
\noindent\textbf{Step 3: Savings from larger critical values.}\enspace
Start with \eqref{sum:e2559}, decreasing the entries through $0.95$ by at
most $1.4625/(264 r^2)$.
\begin{equation}\label{sum:e3195}
	\begin{array}{c|rrrrrrr}
		r&0.92&0.93&0.94&0.95&0.96&0.97&0.98\\ \midrule
		S(r)>&0.163&0.143&0.114&0.091&0.088&0.068&0.046
	\end{array}
\end{equation}
For $Q_*<0.96$, put $\Delta=r-Q_*-0.005$. The following lower bounds on
$B_i'/b'$ apply if $q_i>r$. Use zero for $\Delta<0.01$ and for $Q_*=0.96$.
\begin{equation}\label{sum:e3202}
	\begin{array}{c|rrrrrrrrr}
		\Delta&0.01&0.015&0.02&0.025&0.03&0.035&0.04&0.045&0.05\\ \midrule
		k_r&0.009&0.021&0.09&0.157&0.20&0.24&0.28&0.31&0.345\\
		y&&&3.4&2.8&2.53&2.34&2.18&2.06&1.95
	\end{array}
\end{equation}
To verify \eqref{sum:e3202} use $|Y(\beta_i)|>\Delta$ as in \sect{steps24}.
For the first two columns use $|\beta_i|^2\ge 0.195\Delta/0.019$, and
otherwise use $E_{3.98}(y)<\Delta$. For $\Delta\ge0.02$ the cases $u\ge0.30$
and $u<0.30$ in \eqref{sum:e3175} give
\begin{equation}\label{sum:e3210}
	\frac{B_i'}{b'}\ge
	\min\left(\frac{P_1(L(2y/4.88))}{0.401},
	\frac{P_1(L(2y/5.85))}{0.590}\right).
\end{equation}
The function $L$ in \eqref{sum:e3210} is defined in \eqref{rad:inverse}.

With $C=(22/23)\exp(-D)$, use $C(U+M)-P_0-MT_0$ as the upper bound in the
comparison. To obtain \eqref{sum:e3218}, substitute \eqref{sum:e3202} into
\eqref{highsum} and collect differences of consecutive entries of
\eqref{sum:e3195}.
\begin{equation}\label{sum:e3218}
	\begin{array}{c|rrrrrrrr}
		Q_*&0.925&0.93&0.935&0.94&0.945&0.95&0.955&0.96\\ \midrule
		U<&1.1972&1.1842&1.1715&1.1589&1.1466&1.1344&1.1224&1.1105\\
		P_0&0.0144&0.0125&0.0108&0.0091&0.0077&0.0064&0.0053&0.0044\\
		T_0&0.0248&0.0211&0.0178&0.0139&0.0106&0.0072&0.0040&0
	\end{array}
\end{equation}
The bound with the displayed values decreases from column to column as
$C>0.54$, $M\le0.462$.

\par\medskip
\noindent\textbf{Step 4: The test at $0.65$.}\enspace
We have $V(0.65)\le1.335$ at $Q_*=0.925$ by \eqref{stripinverse}. Moreover
\[
\log(1.335/V(0.65))\ge 1.197-U .
\]
Indeed the derivative of $f(y)$ with respect to $U$ is
$0.43875(Q_*-0.011)^3/((0.65+0.35Q_*)(Q_*-0.65))>1.22$, by comparison at
$0.96$. On the other hand $yf'(y)\le1.2$, since $y\le0.6675$ and $w\le0.78$
in \eqref{curvature} for $y\ge0.60$.

Use \eqref{sum:e2623} with $k=(0.65^{-2}-U)/M$, $\sigma=0.94(1+\rho)$,
$\mu=0.16$, $c=0.547$, $N=0.291$. The column at $0.519$ uses the power
parameters from the column at $0.535$, with $d=e=0.519$. Write
$d_0=\min(D,1.038-D)$ in this test only.
\begin{equation}\label{sum:e3237}
	\begin{array}{c|rrrrrrr}
		d&0.561&0.535&0.519&0.50&0.48&0.455&0.43\\ \midrule
		U\le&1.1972&1.1842&1.1842&1.1589&1.1466&1.1344&1.1105\\
		l_0&2.110&2.142&2.162&2.179&2.199&2.223&2.250\\
		s&0.70&0.78&0.78&1.02&1.12&1.30&1.47\\
		\nu&0.857&0.857&0.857&0.84&0.84&0.83&0.826\\
		\theta&0.67&0.67&0.67&0.67&0.68&0.68&0.68
	\end{array}
\end{equation}
Put $l=l_0+0.94(1.197-U)+b_1(d-D)$ with $b_1=\sigma$ for the first two
columns of \eqref{sum:e3237} and $0.94$ elsewhere, since
\[
l_0\le0.94(\log(g/1.335)+(1+\rho)(2e-d)+P)+0.185 .
\]

Here we keep the product $d_cu$ in $G\le(d_0-d_c)u-u^2/2$. This gives the
following single sufficient comparison in place of the two inequalities in
\eqref{sum:e2623}, where $A,H,E$ are as in \eqref{secondtangent}. We require
\begin{equation}\label{sum:e3253}
	\begin{aligned}
		&Al+cE-s(D-0.23)-C(s)-k(D+0.02861)\\
		&\quad\ge \max\left\{
		\frac{(Hd_0+(\sigma+0.94N)A-k)_+^2}{2(H+0.72\sigma A)},
		\quad 0.519\left(\frac{s\nu}{1-\nu}-0.94A-k\right)_+\right\}.
	\end{aligned}
\end{equation}
Indeed, before maximizing over $u$ we have to bound
\begin{equation}\label{sum:e3260}
	(Hd_0+(\sigma+0.94N)A-k)u-(H/2+0.36\sigma A)u^2
	+\left(\frac{s\nu}{1-\nu}-0.94A-k-Hu\right)d_c .
\end{equation}
For fixed $u$, the expression in \eqref{sum:e3260} is affine in $d_c$.
At $d_c=0$ its maximum over $u\ge0$ is bounded by the first
entry of the maximum in \eqref{sum:e3253}. At $d_c=d_0-u$ the coefficient
of $u^2$ is $H/2-0.36\sigma A\ge0$. It suffices to check
$u=0$ and $u=d_0$. The endpoint $u=d_0$ was covered by
$d_c=0$, while $u=0$ gives the second entry of the maximum
because $d_0\le0.519$. This proves the sufficiency of \eqref{sum:e3253}.

To verify \eqref{sum:e3253} use the correction \eqref{sum:chord} for $kD$,
and the chord for $Hd_0$ in the first two columns only. Check both endpoints
in $D$ and in $U$, taking $1.110$ as the lower endpoint in $U$. For example,
at $D=0.535$ in the first column with $U=1.1972$, the modified left side
exceeds $0.290$ and the right side is below $0.286$. At $D=0.519$ in the
second column with $U=1.1842$ they are respectively above $0.316$ and below
$0.312$.

\par\medskip
\noindent\textbf{Step 5: The lower radii.}\enspace
At $0.55,0.60,0.65$ we have respectively
\[
S(r)>0.778,\quad 0.756,\quad 0.733
\]
by \eqref{sum:e1157}, using $H=1.44$ and $H_{0.65}=1.40$. Indeed
\begin{equation}\label{sum:e3274}
	0.80/1.033+3.4\cdot1.44/22<1,\qquad
	0.81/1.070+3.65\cdot1.40/22<1 .
\end{equation}
In the test at $0.65$ the upper bound $0.26$ for $a_*/\mu$ may be replaced
by $0.30$ since the comparison for $C=2$ holds at $V=1.275$, $Z_0=0.242$ and
$A=0.30$ in \sect{steps24a}. Use \eqref{insert33} with $\lambda=0.80$, since
$0.94AM/(D+0.02861)>0.80$ by the scalar data. This permits weights
$0.782,0.891,1$ at the three radii.

For the initial weight we use
\[
(D+0.02861)P_1(T_i)/b'\ge
\begin{cases}
	1.57 & q_i\le0.50,\\
	1.57-3.58(q_i^2-0.25)&0.50< q_i\le0.55.
\end{cases}
\]
To see this take $V(0.50)<0.84$, $V(0.55)<0.99$, which allow
$l=2.544,2.391$, respectively, in the scalar estimate including $P$. Indeed
use $g=4.88$, $(1+\rho)b+P=1.33\cdot0.477+0.118$ in the first column and
check that $\log g+(1+\rho)b+P$ is no smaller in the others. In the proof of
\eqref{cheap} use $a=0.88$, $c=0.626$. For $K=1.57,1.40$, respectively, with
$k=K/(D+0.02861)$ the check is
\begin{equation}\label{sum:e3289}
	0.88l-0.626-K\ge
	\frac{(1.101d_0+1.342-(1-d_0)k)_+^2}{2(1.72\cdot1.101+k)} .
\end{equation}
Use $(D,d_0)=(0.561,0.503),(0.535,0.519)$ as upper bounds for the first
column and the other columns. Since $-\log V$ is concave in $\log q$, we may
interpolate both $K$ and $l$ linearly in $\log q$ by convexity of the right
side in $k$. Use $\log(4q^2)\le4q^2-1$ to get the claimed result.

Here is the final comparison in this range. Put $\mu_0=M/(D+0.02861)$ and
$w=\mu_0\exp(-D+0.23)$. Up to $0.50$ we can use $x_i\le0.087q_i$, so in
\eqref{lowbase} take $\alpha=0.755$. From $0.50$ to $0.55$ put $y=q_i^2$ and
use $\alpha=0.63$ in the inequality $\psi(t)\ge\alpha e^t+\log(1-\alpha)$.
For $v_0$ use the smaller of the cube root of the first expression and the
minimum in the second expression in
\begin{equation}\label{sum:e3296}
	27(U+0.163\mu_0)\left(\frac{0.755w}{46\cdot0.087}\right)^2,\quad
	\min_{0.25\le y\le0.3025}
	\left\{y(U+\mu_0(0.575-3.58(y-0.25)))+
	\frac{0.63w}{23(0.0105+0.135y)}\right\}.
\end{equation}
In the second comparison in \eqref{sum:e3296} replace the reciprocal by its
tangent at $0.275$, and use the two endpoints by concavity. We use $U>1.184$
in the first three columns for $Q_*\le0.93$ and $U>1.110$ otherwise. For
$Q_*\ge0.935$ the entries in parentheses apply in the columns
$d=0.561,0.535,0.519$ of \eqref{sum:e3303}.
\begin{equation}\label{sum:e3303}
	\begin{array}{c|ccc|rrrr}
		d&0.561&0.535&0.519&0.50&0.48&0.455&0.43\\ \midrule
		\mu_0>&0.739&0.712&0.671&0.625&0.583&0.538&0.495\\
		w>&0.544&0.533&0.512&0.486&0.465&0.440&0.415\\
		v_0&0.710\ (0.69)&0.69\ (0.68)&0.68\ (0.66)&0.63&0.60&0.58&0.56\\
		\text{lower}>&0.881\ (0.878)&0.878\ (0.876)&0.876\ (0.873)&0.869&0.864&0.861&0.858\\
		\text{upper}<&0.881\ (0.875)&0.877\ (0.873)&0.876\ (0.873)&0.866&0.858&0.853&0.843
	\end{array}
\end{equation}

The ratios $\mu_0$ and $w$ in \eqref{sum:e3303} increase on each interval,
by differentiating their logarithms. For the lower row use
\[
(1-1.44/22)v_0+0.778(0.782-v_0)+0.109(0.756+0.733).
\]
For the upper row use the least allowed $Q_*$ and check the endpoints of the
interval for $D$, by the convexity argument for \eqref{sum:e2141}. For
instance, in the third column at $0.519$ the upper bound is at most
\[
(22/23)\exp(-0.519)(1.1842+0.390)-0.0125-0.390\cdot0.0211<0.876.
\]
We have proved $D\le0.405$.

\par\medskip
\noindent\textbf{Step 6: The smaller values of $D$.}\enspace
For $D\le d\le0.405$ use $e=d$. The following lower bounds on $Q$ after the
first column follow from \eqref{critQ} without the improvement in
\sect{nocrit}. Take $B_0=0.91$, $\Lambda=0.42$, $H=1.44$, and $Q_1$ equal to
the value of $Q_*$ in column $j-1$ for each column $j\ge2$. Maximizing the
quadratic in \eqref{sum:quadratic} with $Q_*=1$ gives $B_0\le0.91$. In
\eqref{uprimea} use $B=0.47$, $L=0$ and the correction $-\log(1-z)$ only.
\begin{equation}\label{sum:e3326}
	\begin{array}{c|rrrrrrrr}
		d&0.405&0.37&0.34&0.30&0.255&0.21&0.15&0.08\\ \midrule
		g&6.89&7.60&8.27&9.23&10.43&11.78&13.85&16.7\\
		\rho&0.20&0.18&0.16&0.13&0.11&0.09&0&0\\
		z&&0.096&0.091&0.083&0.073&0.062&0.044&0.020\\
		a_*&&0.405&0.434&0.474&0.523&0.580&0.645&0.76\\
		K&&0.252&0.232&0.208&0.184&0.164&0.139&0.116\\
		Q_*&0.96&0.967&0.974&0.982&0.989&0.994&0.997&0.999
	\end{array}
\end{equation}
Here $\exp(-2y_*/g)>\tanh d$ in columns 2--8 of \eqref{sum:e3326}.

For $0.21<D\le0.405$ take $h=Q_*-0.0041$, $U=h^{-2}$ and $W_0=5.50$. We have
$n\max_{1\le i\le n-1}x_i\le1.24$. For \eqref{cap2} take $d=0.405$, $g=6.89$, $\nu=0.69$
and use the first tangent of \eqref{tangL} with $\omega=2\cdot0.94$. At
$0.54,0.90$ use $V<0.88,3.8$, obtaining $d_i>1.03,0.12$, respectively. Below
$0.54$ use \eqref{smallcap}, and above $0.90$ use \eqref{weight}.

Use \eqref{sum:e1619} at $r=0.55$ with $\nu=0.82$, $\eta=0.23$, $\mu=0.10$,
$c=0.670$, $M=(0.55^{-2}-U)/k$ and $l=l_0+0.94(d-D)$. Interpolate $k$
linearly in $D$ and use the correction \eqref{sum:chord}. With
$V(0.55)<0.90$ we may use the entries in \eqref{sum:e3342}.
\begin{equation}\label{sum:e3342}
	\begin{array}{c|rrrrrr}
		d&0.405&0.37&0.34&0.30&0.255&0.21\\ \midrule
		k&7.80&9.30&10.60&13.10&16.50&22.20\\
		l_0&2.554&2.600&2.636&2.689&2.753\\
		\sigma&1.128&1.110&1.091&1.063&1.044\\
		s&2.10&2.40&2.75&3.20&3.85\\
		\theta&0.81&0.81&0.82&0.84&0.85
	\end{array}
\end{equation}

Here are the changes in the proof of \eqref{curvature}. We have
$1.750<B<1.751$, $v/z<0.509$, $v/y<0.291$, $a^2\le0.64$ and $a^2\le0.56$
through $y=1.8$. Thus the first upper bound is at most
$1.56+0.519y+0.0111y^2$ through $1.8$, and $1.64+0.531y+0.0116y^2$
throughout. For the second use $2.05$ in the first half of the strip and
$2.40$ in the second.

Up to $y=1.8$ use $A\ge(1+w)\eta_1+(1-w)/\sqrt{1+y^2}$ as in
Lemma~\ref{interp}, with the interval endpoints in the first row of the
following table.
\begin{equation}\label{sum:e3356}
	\begin{array}{c|ccc}
		y\le&1.2&1.45&1.8\\ \midrule
		\eta_1\ge&1.36&1.60&0.80y+0.59\\
		w\ge&0.49&0.38&0.25
	\end{array}
\end{equation}

Use \eqref{rad:Asecond} from $1.8$ through $2.24$, giving $A\ge
0.80y+0.59+0.627$. From $2.24$ to the end of the first half we have
$z>1.25$, so replace $0.627$ by $1.31/\sqrt{1+0.58\cdot2.75^2}>0.56$. Both
estimates suffice by comparison at the endpoints.

In the second half take $1.64+0.927z+0.0355z^2$ for the first upper bound.
Up to $3\pi/4$, with $x=z-\pi/2$, we have $w\ge-0.64x$ and $(H\sin
z)^{-1}\ge0.495+0.38x^2$ by the calculation for \eqref{sum:e3147}, using
$B^2/(2(1+B^2))>0.376$ and $\sin^2 x\ge0.81x^2$. Thus
\[
A/z\ge2.245-0.804x+0.38x^2\ge2.18-0.50x
\]
by minimizing the difference. Compare at the endpoints after dividing the
upper bound by $z$. From $3\pi/4$ to $2.5$ use $w\ge-0.60$, $(H\sin
z)^{-1}>0.88$, and thereafter use \eqref{rad:Az} with $\sin z<0.60$.

Finally $M/(D+0.02861)>0.48$ above $0.255$ and $>0.42$ throughout. This
gives $0.94AM/(D+0.02861)>1$ in the scalar test. In the estimate below
$0.40$ in \sect{steps24}, use $l=2.93$ with $V(0.40)<0.60$, $a=0.95$,
$c=0.801$, giving $(D+0.02861)k_0=1.88$. Formula \eqref{sum:e1223} with
$2n\le46$ allows $v_0=0.54$. Thus the lower sum exceeds
\[
0.54\cdot0.9436+0.19\cdot0.828+0.13\cdot0.813+0.14\cdot0.795>0.883 .
\]
Compare with $(22/23)\exp(-D)(U+M)<0.882$ at the endpoints. This proves
$D\le0.21$.

\par\medskip
\noindent\textbf{Step 7: The last reduction.}\enspace
For $d=0.21,0.15,0.08$ use the endpoint test for \eqref{sum:e2207}, taking
$h=Q_*-0.001$, $W_0=9.60$. The proof of \eqref{rad:logconv} applies, since
$w<0$ implies $y>4.8$. Use the first tangent with $\nu=0.77$ through $0.70$
and the third with $\nu=0.54$ above it, taking $\omega=2$ before
multiplication by the slope of the tangent. In the first row start at $0.43$
and in the others at $0.40$. The upper bounds for $V$ at $0.40,0.43,0.70,h$
are $0.54,0.59,1.30,10.4$, since $E_{9.60}(5.20)<0.001$. Below the starting
points use $x_i\le0.084q_i$ and $x_i\le0.081q_i$, respectively. This gives
\begin{equation}\label{sum:e3380}
	nx_i\le\kappa\quad(q_i\le h),\qquad \kappa=0.87,0.81,0.76
\end{equation}
in the three rows. Indeed at $h$ the bounds on $d_i$ exceed $0.18,0.26,0.36$
respectively. Substitution of \eqref{sum:e3380} in \eqref{sum:count} gives
\[
1-\exp(-D)\le \frac{23(1-h^2)}{22(1-\kappa h^2)}
\]
gives $D<0.15,0.08,0.018$ successively. Every $nx_i$ is now greater than
$0.90$ by $1-23(0.998^{-2}-1)>0.90$, so all critical points lie in $\Omega$
with $q_i>0.998$ and $t_i>0.896$. Thus $|\beta_i|<0.60$ by
\eqref{hand:simple}, as at the end of \sect{steps26}.

\subsection{Direct integration for \texorpdfstring{$n=20,21$}{n=20, 21}}\label{integral20}

For $n=20,21$ we integrate the lower bound for $S(\sqrt y)$ separately on
each interval where the coefficient of $X_{\sqrt y}$ is fixed. At
$y=2-\sqrt2$ we can switch from a uniform bound for $nX_{\sqrt y}$ to the
bound $1/y$. We keep both options in the estimate of the integral over
$[2-\sqrt2,1]$.

\par\medskip
\noindent\textbf{Step 1: Prove that $x_i\le0.086$.}\enspace
Apply the argument for \eqref{u32} with $n,n-1,0.14$ in place of
$32,31,0.16$, keeping $H=2.31$. In fact there are at most $n+6$ pieces, and
the gain at the upper end only increases. Thus for each $i$ the mean of
$t_j$ over $j\ne i$ exceeds $\exp(-0.95)$. If $x_i>0.086$, then
$0.741<Q=q_i<0.763$ by the calculation in Lemma~\ref{abscap} through
$t=0.30$, and by \eqref{weight}. For the lower bound on $Q$, the
maximization in \eqref{cut:capB} is valid up to $0.741<8/9$. Consequently
$d_i<0.0576$. Applying \eqref{sum:pair} to the double zero at $\zeta_i$ and
then using \eqref{doublezero}, we find
\begin{equation}\label{sum:e3395}
	P\le(1-\exp(-(0.24+0.975)^2))^9<0.098,\qquad |G(0)|<2/3.
\end{equation}
By \eqref{sum:e3395} the radial obstruction applies with Harnack constant
$0.20$ and $x_0=0.086$. In \eqref{sum:radial} we have $XV/A>2$, $A<1.70$ and
$W/A<0.62$, so we may replace $a$ by $A$. At $Q_0=0.763$ take $m_0=0.0592$
in \eqref{sum:obstruction}. For $X>2.9$ the quadratic part exceeds $0.23$
everywhere and $0.35$ through $4.5$, while the subtracted term is at most
$0.979/X$. For $2.9<X\le4.5$ we have $0.979/X<0.35$, and for $X>4.5$ we have
$0.979/X<0.23$. Thus \eqref{sum:obstruction} is positive in both ranges,
contradicting $x_i>0.086$.

\par\medskip
\noindent\textbf{Step 2: The coefficients of $X_r$.}\enspace
In \sect{avgangle} use the bounds for $D_1$ in Table~\ref{cut:jointTab} and
take
\begin{equation}\label{sum:e3402}
	\rho=0.74,\ 0.56,\ 0.35,\ 0.214,\ 0.119,\ 0.037,\ 0.006 .
\end{equation}
For $0.50\le\xi\le0.60$ use $\rho=0.58,0.26$ in \sect{bothparts}.
Substituting the two values of $\rho$ and the entries of \eqref{sum:e3402}
in the corresponding absorption tests gives the required inequalities for
$X\le0.086$. For $0.60\le\xi\le2/3$ take $\kappa=0.93$ in \eqref{bothest}.

For the convolution on the outer intervals, modify the first two rows of
\eqref{sum:e1932} as follows. Take $A=0.42,0.52$ and $C=2,2.09$,
respectively. To check $A$ and $C$, use $2D_1X/e_h(1.40)$ and the two
inequalities in \eqref{sum:outer}. On the second interval we obtain
$C\mathcal R<2.82$ since $2.09\cdot0.905(1+0.344\cdot1.02)<2.82$.

For the last three rows of \eqref{sum:e1932} we may replace $X$ by $0.9375X$
in $2D_1X/e_h(x)$ as in \sect{integral22}. In the notation of
\sect{bothparts} this gives
\begin{equation}\label{sum:e3410}
	a_*/\mu<0.281 H_1(x).
\end{equation}
Split the third line at $x=0.77$, taking
$(A,Z_0)=(0.38,0.237),(0.41,0.172)$, with $C=1.97$ in both parts. For the
fourth use $A=0.53$, $C=2.09$. For the fifth use $A=1.415/2$ by $q+a_*^2\le
d^2$ and $3a_*^2\le q-k^2$, keeping $C=2.26$. Substituting \eqref{sum:e3410}
into the endpoint tests \eqref{sum:outer} justifies the choices of $C$. Now
\eqref{bothest} gives $C\mathcal R<2.41$ on all three intervals.

\par\medskip
\noindent\textbf{Step 3: The lower sums.}\enspace
For $H\ge n\max_{1\le i\le n-1}x_i$, write $L_H=\min(0.702,0.168H+0.439)$. We obtain
\begin{align}
	(n-1)\exp(-D)&>0.6608n-1.292H-L_H+0.132,\label{u20}\\
	(n-1)\exp(-D_0)&>
	\begin{cases}
		0.6728n-1.011H-L_H+0.112& (n=20),\\
		0.6720n-1.023H-L_H+0.112& (n=21).
	\end{cases}\label{u20a}
\end{align}
To prove \eqref{u20}, use $x=\xi(r)$ and $y=r^2$ as in \eqref{rad:change}.
We use bounds $S(\sqrt y)\ge g(y)-c X_{\sqrt y}$ on successive intervals. In
\eqref{sum:lower20} and \eqref{sum:upper20} the first row gives the right
endpoint and the second a lower bound for its $y$ coordinate. The mean is a
lower bound for the average of $g$ on the actual interval. The rate is a
lower bound for $-g'$ on that interval. Use $x_0=\xi(0.4)$.
\begin{equation}\label{sum:lower20}
	\begin{array}{c|rrrrrrr}
		x&0.35&0.40&0.45&0.50&0.54&0.60&2/3\\ \midrule
		y\ge&0.2149&0.2679&0.3238&0.3819&0.4297&0.5029&0.5857\\
		b&0.242&0.250&0.258&0.267&0.277&0.294&0.317\\
		\text{mean}&0.956&0.941&0.922&0.900&0.877&0.844&0.794\\
		c&2.05&2.17&2.19&2.22&2.42&2.63&2.79\\
		\text{rate}&0.18&0.22&0.25&0.30&0.33&0.36&0.44
	\end{array}
\end{equation}
Before the first interval in \eqref{sum:lower20}, insert the three intervals
ending at $r=0.20,\allowbreak 0.30,\allowbreak 0.40$, with constant lower
bounds $0.993,\allowbreak 0.984,\allowbreak 0.967$ and coefficients
$1.48,\allowbreak 1.65,\allowbreak 1.87$ respectively, from \eqref{jengain}.

On an interval $[a,w]$ in $x$ use $R_0/(1+\ell)\le bx^2$ in
\sect{hand:feedback}. To choose $b$, evaluate $UV/(\pi^2(1+x^2V/6))$ from
\eqref{sum:profile} at $x=w$. Indeed $V'\ge U'$ and $V\le U<2$ on the
intervals, since $U'(x/k)<0.4$ for $k=2+x$ by the series in
\eqref{sum:e1059}. Hence
\begin{equation}\label{sum:e3439}
	U'/U+V'/V\ge 1.08x>xV/3 .
\end{equation}
By \eqref{sum:e3439} the quotient in \eqref{sum:profile} is increasing.
Also, \eqref{rad:slope} gives $\dd(x^2)/\dd y=(2+x)^3v/(2\pi^2\sin v)$,
which increases with $x$. Thus the chord of $x^2$ as a function of $y$ is an
upper bound. For the tail use the endpoint bounds for $f$ and $\Phi_L$ from
\eqref{sum:e1087} and \eqref{sum:e1319}, with $L=1.5$. Denote the lower
bounds for $\Phi_L$ by $\phi_a,\phi_w$. As $x\Phi_L$ is concave, we may take
\begin{equation}\label{sum:e3443}
	g(y)=1-b\,\operatorname{chord}(x^2)
	-\frac{f_w}2\left(1-\phi_w-(\phi_a-\phi_w)\frac{a(w-x)}{w(w-a)}\right),
\end{equation}
where $f_w$ is the upper bound at $w$. Averaging \eqref{sum:e3443} over the
interval in $y$ gives the following lower bounds for the coefficient of
$\phi_a-\phi_w$ inside the parentheses, taken with positive sign,
\begin{equation}\label{sum:e3448}
	\frac{a}{2w}\frac{\min y'}{1.32}
	\ge 0.28,\ 0.33,\ 0.36,\ 0.38,\ 0.40,\ 0.39,\ 0.40
\end{equation}
in the order of \eqref{sum:lower20}. In \eqref{sum:e3448} we used $y'<1.32$,
which follows from \eqref{rad:slope} also for $x_0\le x\le0.40$. For
example, for the last mean use $f_w=0.860$, $\phi_a=0.838$, $\phi_w=0.808$.
\begin{equation}\label{sum:upper20}
	\begin{array}{c|rrrrrr}
		x&0.70&0.75&0.80&0.85&\xi(\sqrt{0.88})&1\\ \midrule
		y\ge&0.6274&0.6902&0.7530&0.8154&0.8800&1\\
		J_1\ge&0.626&0.552&0.467&0.371&0.255&0\\
		\text{mean}&0.562&0.505&0.430&0.352&0.261&0.0635\\
		c&1.535&1.647&1.705&1.812&1.890&0\\
		\text{rate}&0.85&0.94&1.06&1.18&1.35&1.05
	\end{array}
\end{equation}
For \eqref{sum:upper20} start from $J_1\ge0.670$ at $x=2/3$ and take chords
in $y$ with the tabulated endpoint values. Multiply the values of $\rho$ in
\eqref{sum:e2318} by $5/6$ and use the gain in \eqref{sum:e2862}. Thus for
$g$ use the chord multiplied by $(1+\Phi_1)/2$, plus
$\Phi_1(A-J_1)/2+0.016$, with the lower bounds for $\Phi_1,A-J_1$ in
\eqref{sum:e2342}. Take just half the chord in the last column. For the
fifth coefficient use $1.950-0.073\cdot5/6<1.890$.

The means in \eqref{sum:lower20} and \eqref{sum:upper20} decrease from left
to right. In the sum of the means times the interval lengths, each interior
endpoint therefore has a nonnegative coefficient, namely the difference of
two consecutive means. Using the lower bounds for the endpoints gives
$0.6608406>0.6608$.

Up to $x=2/3$, the coefficients $c$ increase, so using lower bounds for the
interior endpoints now gives an upper bound for the cost. Including the
intervals ending at $r=0.20,0.30,0.40$ and taking the exact upper endpoint
$2-\sqrt2$ gives a cost of at most $1.292H$ after multiplication by $n$. On
the intervals in \eqref{sum:upper20} the bound $nX_{\sqrt y}\le1/y$ gives a
cost of at most $0.702$, of which less than $0.439$ comes from $x\ge0.75$.
Using $nX_{\sqrt y}\le H$ for $2/3\le x\le0.75$ gives the alternative upper
bound $0.168H+0.439$. Taking the smaller of the two bounds gives $L_H$ in
\eqref{u20}.

On $0.16\le y\le1$ the sum of lengths times the square roots of the rates
exceeds $0.65$. For example, each of the rounded $y$ endpoints in
\eqref{sum:lower20} and \eqref{sum:upper20} is within $0.0003$ of its actual
value. There are at most $n+11$ pieces after splitting also at the jumps of
$S$. By \eqref{rad:jumps} the contribution between jumps exceeds $0.132$,
since $0.65^2\cdot20/62>0.132$, proving \eqref{u20}.

\par\medskip
\noindent\textbf{Step 4: The entropy term.}\enspace
With $H=0.086n$, \eqref{u20} gives $D<0.602$, $a_0>0.548$. Using the
tangents in the proof of \eqref{sum:e2918}, we obtain
$f(t)\ge\max(t,0.63t+0.143)$ for the function in \eqref{sum:entropy}. This
gives $f(t_i)\ge n x_i\max(q_i^2,b)$ with $b=0.31,0.30$ for $n=20,21$
respectively. Up to $0.45$ use
\begin{equation}\label{sum:e3471}
	0.63q^2+\frac{0.143}{0.084nq}\ge b ,
\end{equation}
by minimizing in $q$, and up to $\sqrt b$ use
$0.63y+0.143/(n(0.0105+0.135y))\ge b$.

By \eqref{sum:e3471}, the bound for $0.45\le q_i\le\sqrt b$ and
\eqref{hand:base}, the contribution per unit length is at least $1-H/n$ for
$0\le y\le b$. On the rest of the interval ending at $x=0.45$ use the lower
bound $0.915$ for $g$ at that endpoint. Using \eqref{sum:lower20} and
\eqref{sum:upper20}, we obtain lower sums greater than $0.6728,0.6720$
before the cost. The costs up to $x=2/3$ are at most $1.011H,1.023H$,
respectively. Here the remaining sum of lengths times the square roots of
the rates exceeds $0.58$, and there are at most $n+9$ pieces. By
\eqref{rad:jumps} we may add $0.112$, since $0.58^2\cdot20/58>0.112$. This
proves \eqref{u20a}, giving $D_0<0.540$.

\subsection{The center for \texorpdfstring{$n=20,21$}{n=20, 21}}\label{steps20}

\par\medskip
\noindent\textbf{Step 1: The exponent and the boundary derivative.}\enspace
Use \eqref{sum:e2938} with $20,19,1.145$ replacing $22,21,1.140$
respectively. Indeed
\begin{equation}\label{sum:e3482}
	1.082\frac{20}{19}\frac{(1+\sigma_0)^2}{4 b_2(1-\sigma_0)}<1.145
\end{equation}
for $b_2=0.44$. With \eqref{sum:e3482} in place of the bound for $n=22,23$,
the tests \eqref{sum:e1761} and \eqref{sum:e2439} for
$g,\rho,\omega,\lambda$ apply to \eqref{entropyexp} and \eqref{add24}.

When $g\ge3.98$, use $j=0$ in \eqref{jmean} and take $C_1=2.86,1.94,1.82$
for $1-Q\le0.40,0.20,0.14$, respectively. We verify the three choices of
$C_1$ by splitting at $x=b_2^2$. Up to $x=b_2^2$ we have $e\le
\exp(-gR)x/b_2^2$. Thus $(1-x)c(e)\le c(0)$ by differentiation since
$e\le0.198x$. Use $g\exp(-gR)/b_2^2<0.785$. For $x>b_2^2$, the calculation
leading to \eqref{sum:e2964} gives
\begin{equation}\label{sum:e3488}
	g(1-x)e/x\le\frac{2y\exp(-0.71y)}{1+(W/\pi)\sin(\pi y/W)} .
\end{equation}
In \eqref{sum:e3488} we have $W>3.26$. On $[1,2]$ use $e<0.172$ and the
denominator $1+0.48y$, giving less than $0.665$. From $2$ to $3.26$ use the
denominator $1+0.636(3.26-y)$, and above $3.26$ use one. The bound is below
$0.65$ and $e<0.060$. On $[0,1]$ use $(W/\pi)\sin(\pi y/W)\ge0.85y$, with
the polynomials
\begin{equation}\label{sum:e3492}
	U=1+1.85y+1.35y^2+0.59y^3,\qquad
	V=1+1.56y+0.855y^2+0.27y^3 .
\end{equation}
After substituting \eqref{sum:e3492} in \eqref{sum:e2976}, all coefficients
are positive except possibly that of $y^2$ in the second column, where the
constant exceeds $1.24$ and the quadratic coefficient is greater than
$-0.50$. Since $0\le y\le1$, the constant term alone absorbs the possible
negative contribution.

\par\medskip
\noindent\textbf{Step 2: Extending a path to a critical point.}\enspace
We can avoid choosing a constant lower bound for the sine in
\eqref{sum:e3057}. For a critical point with $y_0<y_*$ it is sufficient that
\begin{equation}\label{sum:path20}
	E_W(y_0)<1-Q_* ,\qquad y_*<W .
\end{equation}
Let $f$ be the modulus of the strip function in the proof of \eqref{gain},
restricted to the radius through the critical point, and put
$b(y)=(W/\pi)\sin(\pi y/W)$. The Schwarz--Pick inequality gives
$|f'|\le(1-f^2)/(2b(y))$ wherever $f>0$. At $y_0$ we have $e^{-y_0}f(y_0)\le
E_W(y_0)<1-Q_*$ by \eqref{gain} and \eqref{sum:path20}. Suppose $e^{-y}f(y)$
first reaches $1-Q_*$ at some $y\in(y_0,y_*]$. Since $E_W$ decreases, we
have
\[
e^{-y}f(y)=1-Q_*>E_W(y)=e^{-y-\arsinh b(y)} .
\]
Thus $1-f(y)^2<2b(y)f(y)$, so $f'(y)<f(y)$. The derivative of $e^{-y}f(y)$
is then negative at the first contact from below, a contradiction.

\par\medskip
\noindent\textbf{Step 3: Three successive bounds.}\enspace
Start with $H=0.086n$ in \eqref{u20} and \eqref{u20a}. Each row of
\eqref{sum:rounds20} gives a smaller bound for $n\max_{1\le i\le n-1} x_i$, which
determines the input to the next row.
\begin{equation}\label{sum:rounds20}
	\begin{array}{c|cc|cccccccc}
		&d&e&g&\rho&\omega&\lambda&P&N&K&W_0\\ \midrule
		1&0.602&0.540&3.98&0.40&2.52&0.44&0.123&0.298&0.481&3.26\\
		2&0.583&0.522&4.23&0.36&2.46&0.435&0.119&0.295&0.453&3.47\\
		3&0.569&0.512&4.37&0.34&2.40&0.435&0.118&0.295&0.438&3.58
	\end{array}
\end{equation}

We first show that $Q\ge0.60$. At $0.70,0.80,0.90,0.95$ we have
$S(r)>0.60,0.38,0.20,0.08$ respectively. Use \eqref{sum:lower20} with
$x<0.60$ at $0.70$, and at $0.80$ use \eqref{locations} with
\eqref{sum:e2862} and the second entry in the row for $c$ in
\eqref{sum:upper20}. At $r=0.90,0.95$ apply \eqref{sum:e1337}. If $Q<0.60$,
then at $q_i>r$ take $y=1.43,0.90,0.65,0.55$ in \eqref{gain} with row 1 of
\eqref{sum:rounds20}. Summing over the four ranges gives
\[
Z\av T>0.22\cdot0.49\cdot0.66+0.18\cdot0.64+
0.12\cdot0.81\cdot1.27+0.08\cdot0.95^2\cdot1.41>0.40 ,
\]
whereas $(20/21)\exp(-\bar d)(\bar d+\log\cosh\bar d)<0.39$ since $\bar
d\le0.54$.

The first column of \eqref{sum:tests20} identifies the row of
\eqref{sum:rounds20} being tested. Start with $Q_1=0.60$. In row $j\ge2$ of
\eqref{sum:tests20} use the value of $Q_*$ in row $j-1$ for $Q_1$. For the
first two tests apply \eqref{uprimea} with the correction in \eqref{add24}.
For the remaining three tests incorporate \eqref{sum:center} as well. To
bound $B_0$, maximize the quadratic in \eqref{sum:quadratic} with $n\le21$
and use the elementary bounds outside the interval of maximization.
\begin{equation}\label{sum:tests20}
	\begin{array}{c|ccccc|ccc|ccc}
		& H&\Lambda&B_0& z&B&a_*&Q_*&c&s_0&\Delta&[A_0,A_1]\text{ in}\\ \midrule
		1&&&&&0.153&0.168&0.83&&&&\\
		1&&&&&0.280&0.189&0.86&0.34&1.12&0.040&[0.477,0.688]\\
		1&1.806&0.55&0.84&0.118&0.331&0.222&0.885&0.34&0.97&0.043&[0.580,0.775]\\
		2&1.57&0.635&0.72&0.163&0.360&0.253&0.905&0.30&0.84&0.053&[0.685,0.896]\\
		3&1.48&0.675&0.72&0.190&0.358&0.271&0.915&0.28&0.77&0.058&[0.750,0.966]
	\end{array}
\end{equation}
For each nonempty interval in the last column of \eqref{sum:tests20}, apply
\eqref{conetest} at both endpoints with the three Bernstein coefficients in
the variable $t$. Use $nx_0\ge \exp(-d)/Q_*^2$ for \eqref{horocone}. The
left sides in \eqref{critQ} are below $0.166,0.137,0.114,0.094,0.084$ in
order. In rows 2--5 of \eqref{sum:tests20} the last left-hand side in
\eqref{shorttest} is below $0.137,0.114,0.094,0.084$, respectively. For the
path extension in \eqref{sum:path20} we have $y_0>1.40,1.55,1.64$ for the
three rows at a nearest critical point by $u\le\tanh e$.

\par\medskip
\noindent\textbf{Step 4: The individual terms.}\enspace
Use $W_0$ from \eqref{sum:rounds20}. The proof of \eqref{rad:logconv}
applies, since for $w<0$ we have $y>1.63$ and $H<1.53$ in the proof of
convexity. The entries are for $Q_*=0.885,0.905,0.915$ in order. In
\eqref{cap2} use $d=e$ and replace $\omega$ by $a\omega$.
\begin{equation}\label{sum:e3538}
	\begin{array}{c|cc|cccc}
		&a&\nu&q&V<&t>&d_i>\\ \midrule
		1&0.94&0.65&0.68,\ 0.70,\ 0.80&1.74,\ 1.88,\ 3.14&0.961,\ 0.888,\ 0.407&0.326,\ 0.28,\ 0.016\\
		2&0.94&0.65&0.665,\ 0.70,\ 0.80&1.52,\ 1.71,\ 2.68&1.146,\ 1.035,\ 0.613&0.427,\ 0.36,\ 0.123\\
		2&0.75&0.50&0.80,\ 0.85&2.68,\ 4.00&0.750,\ 0.450&0.20,\ 0.06\\
		3&0.94&0.65&0.659,\ 0.70,\ 0.80&1.43,\ 1.65,\ 2.54&1.234,\ 1.100,\ 0.694&0.476,\ 0.405,\ 0.170\\
		3&0.75&0.50&0.80,\ 0.86&2.54,\ 3.90&0.815,\ 0.494&0.21,\ 0.08
	\end{array}
\end{equation}
Below the first endpoints in \eqref{sum:e3538} use Lemma~\ref{abscap} with
maximizing parameters below $0.256,0.247,0.243$ respectively. Above the last
endpoints use \eqref{weight}. Combining the three ranges gives
\begin{equation}\label{sum:caps20}
	n\max_{1\le i\le n-1}x_i\le1.57,\ 1.48,\ 1.44,\qquad
	nX_{0.70}\le 1.44,\ 1.37\quad\text{in rows 2 and 3}.
\end{equation}

By the first bound in \eqref{sum:caps20}, use $H=1.57$ in \eqref{u20} and
\eqref{u20a} to obtain the parameters for row 2 of \eqref{sum:rounds20}.
After row 2 use $H=1.48$ with the term $0.168H+0.439$ in $L_H$ and add
\begin{equation}\label{sum:e3555}
	0.04(2.42(0.585-0.49)+1.535(0.690-0.586))
\end{equation}
to the right sides of \eqref{u20} and \eqref{u20a}, since $1.48-1.44=0.04$
by \eqref{sum:caps20}. We obtain row 3 of \eqref{sum:rounds20}. Repeating
the substitution with $H=1.44$ and $1.44-1.37=0.07$ in place of $0.04$ in
\eqref{sum:e3555} gives
\begin{equation}\label{dnew20}
	D<0.563,\qquad D_0<0.507 .
\end{equation}

\par\medskip
\noindent\textbf{Step 5: The center when $0.405<D\le0.563$.}\enspace
Under \eqref{dnew20} use $H=1.44$, $N=0.295$ in \eqref{sum:center} and
\eqref{uprimea}. Start with $Q_1=0.915$. For column $j\ge2$ of
\eqref{sum:center20} set $Q_1$ equal to the value of $Q_*$ in column $j-1$.
\begin{equation}\label{sum:center20}
	\begin{array}{c|rrrrrr}
		d&0.563&0.535&0.507&0.480&0.455&0.430\\ \midrule
		e&0.507&0.507&0.507&0.480&0.455&0.430\\
		g&4.46&4.46&4.46&4.86&5.26&5.68\\
		\rho&0.35&0.35&0.35&0.30&0.27&0.25\\
		\lambda&0.435&0.435&0.435&0.43&0.43&0.42\\
		P&0.118&0.118&0.118&0.113&0.110&0.105\\ \midrule
		B_0&0.72&0.725&0.73&0.745&0.76&0.77\\
		\Lambda&0.69&0.69&0.69&0.65&0.60&0.55\\
		z&0.204&0.196&0.188&0.169&0.154&0.135\\
		B&0.357&0.36&0.365&0.382&0.407&0.43\\ \midrule
		a_*&0.282&0.295&0.308&0.330&0.352&0.371\\
		K&0.430&0.430&0.430&0.394&0.364&0.337\\
		c&0.26&0.26&0.25&0.24&0.235&0.225\\
		s_0&0.75&0.72&0.69&0.63&0.585&0.55\\
		\Delta&0.061&0.061&0.062&0.072&0.078&0.083\\
		Q_*&0.920&0.925&0.930&0.940&0.950&0.955
	\end{array}
\end{equation}
In \eqref{sum:center20} we have $(n-H)/(n-1)>0.97684$. For the tests of
\sect{nocrit} enclose $[A_0,A_1]$ in
\begin{equation}\label{sum:e3586}
	[0.792,1.010],\quad [0.843,1.052],\quad [0.896,1.10],\quad
	[0.990,1.211],\quad [1.090,1.316],\quad [1.183,1.41].
\end{equation}
With the enclosures in \eqref{sum:e3586}, the two left sides in the last
inequality of \eqref{shorttest} and in \eqref{critQ} are below
$0.079,\allowbreak 0.074,\allowbreak 0.069,\allowbreak 0.059,\allowbreak
0.0495,\allowbreak 0.044$ respectively. For the extension of the path use
$y_0>1.69,\allowbreak 1.69,\allowbreak 1.69,\allowbreak 1.95,\allowbreak
2.24,\allowbreak 2.55$ respectively at a critical point nearest the center.
Since $W\ge gR$, the six lower bounds for $y_0$ imply \eqref{sum:path20}.

\subsection{The weighted comparison for \texorpdfstring{$n=20,21$}{n=20, 21}}\label{weighted20}

Assume $0.405<D\le0.563$. We modify \eqref{rad:Bi} so that the contribution
of a critical point near the center still controls $|\beta_i|^2$. In place
of $P_1(t)=t-(1-e^{-t})$ we use
\begin{equation}\label{sum:chi}
	\chi(t)=t-0.80(1-e^{-t}),\qquad B_i'=\chi(T_i)+\psi(d_i-D+0.23),\qquad
	b'=D+0.02861-d_c-0.80u+G .
\end{equation}
By \eqref{rad:weights}, $\av e^{d_i-D}\le1$. Consequently,
\[
\av\psi(d_i-D+0.23)
\le D-\bar d+\psi(0.23)<D-\bar d+0.02861 .
\]
Since $1-e^{-T_i}=|\beta_i|^2$, \eqref{cut:moments} gives
$\av\chi(T_i)=\bar d-d_c+G-0.80u$. Adding the two bounds proves $\av B_i'\le
b'$ with $b'$ as in \eqref{sum:chi}. The pointwise gain is
\begin{equation}\label{sum:chigain}
	\chi(T_i)=-\log(1-|\beta_i|^2)-0.80|\beta_i|^2
	\ge 0.20|\beta_i|^2+\tfrac12|\beta_i|^4+\tfrac13|\beta_i|^6 .
\end{equation}

Take $W_0=3.66$ in \eqref{stripinverse}. Use the largest $Q_*$ not exceeding
$Q$ from the list $0.920,0.925,\ldots,0.955$. Put
\begin{equation}\label{sum:qzero20}
	q_0=Q_*-0.026,\qquad U=(Q_*-0.007)^{-2},\qquad V(q)=2y .
\end{equation}
The choice of $q_0$ in \eqref{sum:qzero20} is admissible since
$\exp(-W_0)<0.026$.

\par\medskip
\noindent\textbf{Step 1: Curvature.}\enspace
In Lemma~\ref{interp} replace $P_1$ by $\chi$ in $F$, and use $D-0.23$ in
place of $d$ in $b(t)$. We verify \eqref{curvature} for $\nu\le0.88$,
$\theta\le0.70$. In the notation of \eqref{curvature}, $1.165<B<1.166$,
$H<1.537$, $v/z<0.523$. The analogue of \eqref{rad:Fratio} is
\begin{equation}\label{sum:e3609}
	\frac{F''(t)}{F'(t)}\le\max\left\{\frac{1+a^2}{0.20+0.80\exp(-v)}-1,a\right\},
	\quad a\le 0.88(1-0.30\exp(-v)).
\end{equation}
To verify \eqref{sum:e3609}, note that $\chi'=0.20+0.80\exp(-v)$ at $t=L(v)$
and $\chi''=1-\chi'$. Thus the first upper bound for the right side of
\eqref{curvature} is at most $v+(1+a^2)(1+0.30v)$, by
\begin{equation}\label{sum:e3614}
	1+v/2+v^2/12\le(1+0.30v)(1+0.20(\exp v-1)).
\end{equation}
Substitution of \eqref{sum:e3614} and the bound on $a$ in \eqref{sum:e3609}
gives $1.586+0.773z$ through $z=\pi/2$ and $1.69+0.79z$ throughout. The
second expression in \eqref{rad:polyv} is below $2.05$ through $\pi/2$ and
$2.40$ throughout.

For $0<z\le\pi/2$ we have $z/(H\sin z)\ge0.75$. Recall that
$\eta_1=y(1+3/(\exp(y+\arsinh y)-1))$. Through $z=0.87$ use $\eta_1\ge1.36$
and $w\ge0.47$. From $0.87$ to $1.25$ take $\eta_1\ge0.931z+0.59$ and
$w\ge0.20$. Then $(1+w)\eta_1+0.75(1-w)$ suffices by comparison at $z=0.87$
on $[0.87,1.25]$. From $1.25$ to $\pi/2$ use $A\ge 0.931z+0.59+z/1.537$.

For $\pi/2\le z\le\pi$ put $x=z-\pi/2$. Through $3\pi/4$ we have
$w\ge-0.78x$ and $1/(H\sin z)\ge 0.650+0.325x^2$. Therefore
\begin{equation}\label{sum:e3622}
	A/z\ge1.815-0.403x+0.325x^2+\frac{3B(1+w)}{\exp f-1}.
\end{equation}
Up to $x=0.25$ the last summand in \eqref{sum:e3622} exceeds $0.10$.
Thereafter use the tangent to the quadratic at $0.40$ and compare with
$1.69/(1.57+x)+0.79$ at the endpoints. From $3\pi/4$ onwards both $B$ and
$1/(H\sin z)$ exceed one. This proves \eqref{curvature}.

\par\medskip
\noindent\textbf{Step 2: The multiplier and the right endpoint.}\enspace
Interpolate $1/M$ linearly in $D$ with the values
\begin{equation}\label{sum:e3629}
	\begin{array}{c|rrrrrrr}
		D&0.563&0.535&0.507&0.480&0.455&0.430&0.405\\ \midrule
		M&0.440&0.391&0.350&0.311&0.270&0.235&0.210
	\end{array}
\end{equation}
By the argument for \eqref{sum:innerdisk}, if $q_0\le q_i\le Q_*$ and
$t=(Q_*-q_i)/0.026$, then $|\beta_i|^2\ge zt$ with $z=\exp(-7.32/\gamma)$.
The following lower bounds suffice.
\begin{equation}\label{sum:e3636}
	\begin{array}{cc|ccc}
		D&u&\gamma&z&M/b'\\ \midrule
		>0.480&\ge0.34&4.46&0.1935&0.884\\
		>0.480&[0.28,0.34]&4.92&0.224&0.80\\
		>0.480&\le0.28&5.39&0.256&0.61\\
		(0.455,0.480]&\ge0.28&4.86&0.2215&0.74\\
		(0.405,0.455]&\ge0.28&5.26&0.248&0.67\\
		\le0.480&\le0.28&5.98&0.293&0.48
	\end{array}
\end{equation}
For $\gamma$ use \eqref{add24} and $x\ge(2e-d)(1-u)+u^2/2-\log(1+u)$ with
the data in \eqref{sum:center20}. For $M/b'$ use \eqref{sum:e3629} and the
bound $b'\le D+0.02861-0.293u-u^2/2$ and differentiate on each interval
between knots. For example, at $u\ge0.34$ use $b'\le D-0.1288$.

For $0\le t\le7/26$ we have $q_i\ge Q_*-0.007$, so $q_i^{-2}-U\le0$. For
$7/26\le t\le1$ each row of \eqref{sum:e3636} gives
\begin{equation}\label{sum:right20}
	\frac M{b'}\left(0.20zt+\frac{z^2t^2}2+\frac{z^3t^3}3\right)
	\ge 0.0707(t-7/26)\ge q_i^{-2}-U
\end{equation}
by the following two calculations. For the first inequality in
\eqref{sum:right20} use the tangent to $t^3$ at $0.9$ and minimize the
quadratic. For the second use convexity and the endpoint at $Q_*=0.920$. By
\eqref{sum:chigain} and \eqref{sum:right20}, $M\chi(T_i)/b'\ge q_i^{-2}-U$.
At $q_0$ the argument for \eqref{sum:innerdisk} also gives
\eqref{sum:right20}, with $T_i$ replaced by $L(V(q_0)/\gamma)$.

\par\medskip
\noindent\textbf{Step 3: Savings from larger critical values.}\enspace
In \eqref{sum:e3195} decrease the entries for $r\le0.94$ by at most
$1.4625/(220r^2)$ and omit $r=0.95$. We obtain
\begin{equation}\label{sum:e3658}
	\begin{array}{c|rrrrrr}
		r&0.92&0.93&0.94&0.96&0.97&0.98\\ \midrule
		S(r)>&0.155&0.135&0.106&0.088&0.068&0.046
	\end{array}
\end{equation}
For $Q_*<0.955$, put $\Delta=r-Q_*-0.005$. The following lower bounds on
$B_i'/b'$ apply if $q_i>r$. Use zero for $\Delta\le0$ and for $Q_*=0.955$.
\begin{equation}\label{sum:e3665}
	\begin{array}{c|rrrrrrrrrrr}
		\Delta&0.005&0.01&0.015&0.02&0.025&0.03&0.035&0.04&0.045&0.05&0.055\\ \midrule
		k_r&0.017&0.038&0.061&0.090&0.122&0.222&0.282&0.330&0.376&0.412&0.445\\
		y&&&&&&2.82&2.50&2.31&2.15&2.03&1.92
	\end{array}
\end{equation}
Indeed if $u\ge0.30$ use $b'<0.459$, $\gamma\ge4.46$. Otherwise $b'<0.592$,
$\gamma>5.23$ by the bounds used for \eqref{sum:e3636}. In both cases use
$\chi(T_i)/b'$ with $|\beta_i|^2\ge \exp(-7.32/\gamma)\Delta/0.026$ through
$\Delta=0.025$ and $|\beta_i|^2\ge \exp(-2y/\gamma)$ thereafter, since
$E_{3.66}(y)<\Delta$.

With $C=(20/21)\exp(-D)$, the upper bound in \eqref{highsum} becomes
$C(U+M)-P_0-MT_0$. To compute $P_0$ and $T_0$, take successive differences
of the bounds for $S$ in \eqref{sum:e3658} and use \eqref{sum:e3665}.
\begin{equation}\label{sum:e3675}
	\begin{array}{c|rrrrrrrr}
		Q_*&0.920&0.925&0.930&0.935&0.940&0.945&0.950&0.955\\ \midrule
		U<&1.200&1.187&1.174&1.162&1.149&1.137&1.125&1.113\\
		P_0&0.0143&0.0124&0.0107&0.0092&0.0079&0.0066&0.0055&0.0046\\
		T_0&0.0339&0.0294&0.0246&0.0205&0.0159&0.0121&0.0068&0
	\end{array}
\end{equation}
The upper bound $C(U+M)-P_0-MT_0$ in \eqref{sum:e3675} decreases from column
to column as $C>0.54$, $M\le0.44$.

\par\medskip
\noindent\textbf{Step 4: A quadratic estimate for the power.}\enspace
Use the six columns of \eqref{sum:center20} with $b=2e-d$. In this
calculation put
\begin{equation}\label{sum:e3687}
	d_0=\min(D,1.014-D),\qquad \sigma=0.94(1+\rho),\qquad
	b_1=\begin{cases}\sigma&d>0.507,\\ 0.94&d\le0.507 .\end{cases}
\end{equation}
With $d_0$ as in \eqref{sum:e3687}, we have $G\le(d_0-d_c)u-u^2/2$. For the
term $\lambda V$ in \eqref{add24} use the tangent to $((1-u)/(1+u))^2$ at
$0.35$, which is at least $0.601-1.057u$. Thus use $P'-0.211u$ with
\begin{equation}\label{sum:e3692}
	P'=0.093,\ 0.093,\ 0.093,\ 0.089,\ 0.085,\ 0.080 .
\end{equation}
To sharpen the lower bound for $\gamma$ in \eqref{add24} we may replace
$\rho x$ on $[0,e]$ by $\rho x+0.12x(e-x)$. For the endpoint test subtract
$gR(\exp(\rho x+0.12x(e-x))-1)$ from $J(1-\exp(-x))+x\exp(-x)$. The
difference remains concave since
\begin{equation}\label{sum:e3696}
	(J+2-x)\exp(-x)\ge(0.90+2-0.507)\exp(-0.507)>
	0.24\cdot4.67\exp(0.35\cdot0.507).
\end{equation}
By \eqref{sum:e3696} the endpoint comparison in \eqref{sum:e2439} suffices.
The test for $\lambda$ in the proof of \eqref{add24} is unchanged because
the new exponent increases and has the original value at $e$.

In the first two columns of \eqref{sum:center20} put $b_2'=2e-D$, and in the
remaining columns put $b_2'=e$. Set
\begin{equation}\label{sum:e3703}
	Y_0=b_2'-(d_0-d_c)u+u^2/2-\log(1+u).
\end{equation}
By \eqref{sum:e3703}, $Y_0\le e-u$ since $d_0-d_c\ge u$, and $x\ge
Y_0+d_c+2e-D-b_2'$. Use the improved exponent at $(Y_0)_+$, which gives at
least $\rho Y_0+(0.112/0.94)uY_0$. As $u<0.468$, we have $\log(1+u)\le
u-0.38u^2$ by differentiation. Consequently
\begin{equation}\label{sum:e3707}
	uY_0\ge (b+0.27)u-(1+b)u^2-0.06 ,
\end{equation}
where the constant in \eqref{sum:e3707} comes from $0.88u^3\ge0.27u-0.06$.

\par\medskip
\noindent\textbf{Step 5: Four radii.}\enspace
Here are data for the first tangent of \eqref{tangL}. The bounds on $V$ are
at $Q_*=0.920$. Put
\begin{equation}\label{sum:e3714}
	\begin{array}{c|rrrr}
		r&0.75&0.70&0.65&0.60\\ \midrule
		V(r)<&1.946&1.612&1.360&1.164\\
		L_r&0&0.176&0.336&0.482\\
		A_r&1.16&1.03&0.94&0.86
	\end{array}
\end{equation}
Then $0.94\log(1.946/V(r))\ge L_r+A_r(1.199-U)$. Indeed in
\eqref{stripinverse} the derivative of $f(y)$ with respect to $U$ is
\begin{equation}\label{sum:e3723}
	\frac{r(2-r)(Q_*-0.007)^3}{2(r+(1-r)Q_*)(Q_*-r)}.
\end{equation}
The expression in \eqref{sum:e3723} decreases through $Q_*=0.955$ by
differentiation, and $yf'(y)$ increases up to $0.973$ by \eqref{rad:fprime}.
Thus one can check the derivative bound using the respective upper bounds on
$y$ and taking $Q_*=0.955$ in the fraction. For the initial value use
$U>1.199$ at $0.920$ and the first row of \eqref{sum:e3714}.

With $l_0$ in order of decreasing $d$ take
\begin{equation}\label{sum:e3729}
	\begin{split}
		l_0&=1.616,\ 1.652,\ 1.688,\ 1.707,\ 1.735,\ 1.764,\\
		l&=l_0+L_r+A_r(1.199-U)+b_1(d-D),\\
		J_1&=\sigma+0.94\cdot0.211-0.112(b+0.27),\qquad
		J_2=0.76\sigma-0.224(1+b).
	\end{split}
\end{equation}
Indeed $l_0\le0.94(\log(g/1.946)+(1+\rho)b+P')+0.185-0.112\cdot0.06$.
Substituting \eqref{sum:e3692} and \eqref{sum:e3707} in the first tangent of
\eqref{tangL} and using \eqref{sum:e3729}, we obtain
\begin{equation}\label{sum:e3738}
	L(V(r)/\gamma)\ge
	l+0.94d_c-\sigma((d_0-d_c)u-u^2/2)-J_1u+J_2u^2/2 .
\end{equation}

To adapt \eqref{sum:e3253} to the function $\chi$, put
\begin{equation}\label{sum:e3744}
	E=s\nu(1-\theta)-0.80,\qquad A=1+s\nu\theta+\mu E,\qquad
	H=\sigma A+k+s\nu\theta/(1-\theta) .
\end{equation}
For $E<0$, substitution of \eqref{sum:e3738} and \eqref{sum:e3744} shows
that $F\ge k b'$ at $r$ provided
\begin{multline}\label{test20}
	Al+cE-s(D-0.23)-C(s)-k(D+0.02861)\\
	\ge\max\left\{\frac{(Hd_0+AJ_1-0.80k)_+^2}{2(H+AJ_2)},
	\ d_0\left(\frac{s\nu}{1-\nu}-0.94A-k\right)_+\right\}.
\end{multline}
In fact the loss before taking the maximum is
\begin{equation}\label{sum:loss20}
	(Hd_0+AJ_1-0.80k)u-(H+AJ_2)u^2/2+
	\left(\frac{s\nu}{1-\nu}-0.94A-k-Hu\right)d_c .
\end{equation}
The expression in \eqref{sum:loss20} is affine in $d_c$ on $[0,d_0-u]$. At
$d_c=0$ we maximize the concave quadratic over $u\ge0$, obtaining the first
term in the maximum in \eqref{test20}. At $d_c=d_0-u$ the coefficient of
$u^2$ is $(H-AJ_2)/2>0$. It suffices to check $u=0$ and $u=d_0$. The first
endpoint gives the second term in \eqref{test20}, and the second was already
covered by $d_c=0$.

Here are parameters for \eqref{test20}. In the order $0.75,0.70,0.65,0.60$
use
\begin{equation}\label{sum:e3762}
	(\mu,c)=(0.28,0.364),\ (0.24,0.418),\ (0.19,0.495),\ (0.16,0.547),
	\qquad k=(16/9+\epsilon_r-U)/M ,
\end{equation}
where $\epsilon_r=0,0.18,0.36,0.52$, respectively. The values of $c$ in
\eqref{sum:e3762} are upper roundings of $1-\mu+\mu\log\mu$.
\begin{equation}\label{sum:e3767}
	\begin{array}{c|c|rrrrrr}
		r&d&0.563&0.535&0.507&0.480&0.455&0.430\\ \midrule
		& U\le&1.200&1.187&1.174&1.149&1.125&1.113\\ \midrule
		0.75&s&0.35&0.35&0.42&0.52&0.63&0.75\\
		&\nu&0.88&0.88&0.88&0.87&0.86&0.85\\
		&\theta&0.50&0.50&0.52&0.54&0.56&0.57\\ \midrule
		0.70&s&0.475&0.475&0.55&0.64&0.80&0.94\\
		&\nu&0.875&0.875&0.87&0.86&0.84&0.83\\
		&\theta&0.57&0.57&0.58&0.60&0.61&0.63\\ \midrule
		0.65&s&0.65&0.75&0.80&0.95&1.10&1.25\\
		&\nu&0.85&0.857&0.85&0.84&0.83&0.83\\
		&\theta&0.63&0.63&0.64&0.65&0.66&0.66\\ \midrule
		0.60&s&0.88&0.90&0.93&1.10&1.30&1.50\\
		&\nu&0.84&0.846&0.85&0.84&0.83&0.82\\
		&\theta&0.67&0.67&0.67&0.67&0.68&0.69
	\end{array}
\end{equation}

We verify \eqref{test20} with the entries in \eqref{sum:e3767}. Use the two
endpoints in $U$, with lower endpoint $1.112$, since the square of a
positive part divided by a positive affine function is convex. For $D$
between $d_-$ and $d$ subtract
\begin{equation}\label{sum:e3787}
	(d-d_-)(k(d_-)-k(d))/4
\end{equation}
from the left side at both endpoints. In the first two columns use the chord
for $Hd_0$ on the right, and otherwise add \eqref{sum:e3787} to $Hd_0$ at
the endpoints. The chord calculation in \eqref{sum:chord} now gives an
affine upper bound for $Hd_0$. In the last term of the maximum replace the
outside factor $d_0$ by $e$. Thus endpoint verification suffices. For
example at $r=0.75$, $d=0.535$, $D=0.507$, $U=1.187$ one has $A=0.97312$,
$1.687<k<1.689$. The corrected left side is above $0.36$, and the right side
is below $0.354$.

It follows from \eqref{wtest} that we may take weights
\begin{equation}\label{sum:weights20}
	1,\quad 0.959,\quad 0.903,\quad 0.827
\end{equation}
at $r=0.75,0.70,0.65,0.60$, respectively. For each weight in
\eqref{sum:weights20} we can extend the chord to $q_0$ because the right
endpoint estimate \eqref{sum:right20} uses only $\chi$.

\par\medskip
\noindent\textbf{Step 6: The initial weight.}\enspace
For $q_i\le r$ we claim
\begin{equation}\label{sum:e3800}
	(D+0.02861)\chi(T_i)\ge K b'
\end{equation}
with the constants in \eqref{sum:e3804}. Here $l$ includes the correction
$P$ from \eqref{sum:center20} in \eqref{secondt}.
\begin{equation}\label{sum:e3804}
	\begin{array}{c|ccc|ccc}
		&\multicolumn{3}{c|}{l}&\multicolumn{3}{c}{K}\\
		d\backslash r&0.50&0.55&0.60&0.50&0.55&0.60\\ \midrule
		0.563&2.414&2.272&2.129&1.54&1.37&1.19\\
		0.535&2.449&2.307&2.164&1.55&1.38&1.20\\
		\le0.507&2.484&2.342&2.199&1.59&1.42&1.24
	\end{array}
\end{equation}
To prove \eqref{sum:e3800}, note that $V<0.86,1,1.164$, respectively, so use
$0.94(\log(g/V)+(1+\rho)b+P)+0.185$. As $\chi(t)\ge0.90t-0.493$, the
calculation of \eqref{cheap} reduces, with $k=K/(D+0.02861)$, to
\begin{equation}\label{sum:e3814}
	0.90l-0.493-K\ge
	\frac{((1.143+k)d_0+1.393-0.80k)_+^2}{2(1.964+k)} .
\end{equation}
In \eqref{sum:e3814} use $\sigma=1.269$ in the cost of $G+\log(1+u)$ and
$\log(1+u)\le u-0.36u^2$. Check with
$(D,d_0)=(0.563,0.479),(0.535,0.507),(0.507,0.507)$ as upper bounds for the
three rows.

As in \eqref{sum:e3289}, the right side of \eqref{sum:e3814} is convex in
$k$. Since $-\log V$ is concave in $\log q$, we may interpolate $K$ and $l$
linearly in $\log q$ between successive radii. Writing $y=q_i^2$, on the two
intervals in $y$ with endpoints $0.25,0.3025,0.36$, we may therefore take
\begin{equation}\label{sum:e3821}
	K(y)=K(0.50)-3.58(y-0.25),\qquad K(y)=K(0.55)-3.43(y-0.3025)
\end{equation}
respectively. To obtain \eqref{sum:e3821}, bound the logarithm by its
tangent at the left endpoint of each interval.

Put $\mu_0=M/(D+0.02861)$, $w=\mu_0\exp(-D+0.23)$. Up to $0.50$ take
$x_i\le0.087q_i$ and $\alpha=0.755$ in \eqref{lowbase}. Thus we may use an
initial weight $v_0$ satisfying
\begin{equation}\label{sum:e3827}
	v_0^3\le27(U+\mu_0(K(0.50)-1.407))
	\left(\frac{0.755w}{2n\cdot0.087}\right)^2 .
\end{equation}
On the next two intervals use $\alpha=0.63,0.49$, respectively, and require
\begin{equation}\label{sum:e3832}
	v_0\le y\big[U+\mu_0(K(y)+\log(1-\alpha))\big]
	+\frac{\alpha w}{n(0.0105+0.135y)} .
\end{equation}
In \eqref{sum:e3832} insert \eqref{sum:e3821}, replace the reciprocal by its
tangents at $0.275,0.33$ in order and compare at the endpoints by concavity.

The tests \eqref{sum:e3827} and \eqref{sum:e3832} allow the following
choices for $n=21$. For $n=20$ add $0.010$ to $v_0$. Use $U\ge1.17$ in the
first three columns if $Q_*\le0.930$, and $U\ge1.112$ otherwise. For
$Q_*\ge0.935$ decrease the first three entries of $v_0$ by $0.016$.
\begin{equation}\label{sum:initial20}
	\begin{array}{c|rrrrrr}
		d&0.563&0.535&0.507&0.480&0.455&0.430\\ \midrule
		\mu_0>&0.693&0.653&0.611&0.558&0.512&0.484\\
		w>&0.510&0.494&0.475&0.444&0.418&0.405\\
		v_0&0.715&0.704&0.690&0.645&0.618&0.607
	\end{array}
\end{equation}
The lower bounds for $\mu_0$ and $w$ in \eqref{sum:initial20} follow by
differentiating their logarithms between consecutive knots of
\eqref{sum:e3629}.

\par\medskip
\noindent\textbf{Step 7: Comparison of the sums.}\enspace
The chords in \eqref{sum:lower20} and \eqref{sum:upper20} give, at
$0.60,0.65,0.70,0.75$, respectively,
\begin{equation}\label{sum:e3851}
	S(r)>0.735,\ 0.695,\ 0.653,\ 0.592
\end{equation}
with an additional $0.007$ in each entry when $n=21$. For \eqref{sum:e3851}
use the full tail error at the right endpoints and
$nX_r\le1.44,1.44,1.37,1.37$ in order. Substitution of \eqref{sum:e3851} and
the weights \eqref{sum:weights20} in \eqref{lowbase} gives lower sums
greater than
\begin{equation}\label{sum:low20}
	0.7215+0.193v_0,\qquad 0.7272+0.189v_0
\end{equation}
for $n=20,21$ respectively.

For the upper bound use \eqref{sum:e3675} to evaluate $C(U+M)-P_0-MT_0$,
using the least allowed $Q_*$ and checking the endpoints in $D$ by the
convexity argument for \eqref{sum:e2141}.
\begin{equation}\label{sum:high20}
	\begin{array}{c|rrrrrr}
		d&0.563&0.535&0.507&0.480&0.455&0.430\\ \midrule
		\text{upper bound}&0.861&0.8595&0.857&0.848&0.837&0.837
	\end{array}
\end{equation}
For $Q_*\ge0.935$ in the first three columns we may instead take $0.853$.
For $n=20$ we can subtract $0.002$ throughout, since $C$ may be replaced by
$(19/20)\exp(-D)$. Substitution of \eqref{sum:initial20} in
\eqref{sum:low20} gives a strict contradiction to \eqref{sum:high20} in
every column. The smallest margin occurs for $n=21$, $d=0.507$ and
$Q_*\le0.930$, where the difference is
\[
0.7272+0.189\cdot0.690-0.857=0.00061 .
\]
Thus $D\le0.405$.

\par\medskip
\noindent\textbf{Step 8: The smaller values of $D$.}\enspace
For $D\le d\le0.405$ use $e=d$. In \eqref{sum:center} take $H=1.44$,
$B_0=0.83$, $\Lambda=0.44$, $B=0.47$, $L=0$. For column $j\ge2$ of
\eqref{sum:small20} take $Q_1$ equal to the value of $Q_*$ in column $j-1$.
With the correction $-\log(1-z)$ alone in \eqref{uprimea} we get the
following bounds from \eqref{critQ}.
\begin{equation}\label{sum:small20}
	\begin{array}{c|rrrrrrrr}
		d&0.405&0.37&0.34&0.30&0.255&0.21&0.15&0.08\\ \midrule
		g&6.12&6.78&7.38&8.26&9.34&10.57&12.48&15\\
		\rho&0.20&0.19&0.17&0.15&0.115&0.09&0&0\\
		z&&0.096&0.091&0.083&0.074&0.063&0.045&0.021\\
		a_*&&0.397&0.426&0.468&0.516&0.572&0.650&0.760\\
		K&&0.283&0.260&0.232&0.205&0.182&0.154&0.128\\
		Q_*&0.955&0.963&0.971&0.980&0.987&0.993&0.997&0.999
	\end{array}
\end{equation}
For the path extension we have $\exp(-2y_*/g)>\tanh d$ in columns 2--8 of
\eqref{sum:small20}.

For $0.21<D\le0.405$ take $W_0=5$. In \eqref{cap2} take $d=0.405$, $g=6.12$,
$\nu=0.69$ and the first tangent of \eqref{tangL} with $\omega=2\cdot0.94$.
At $0.56,0.90$ use $V<0.94,3.60$, respectively, obtaining $d_i>0.925,0.08$.
Below $0.56$ use \eqref{smallcap}, and above $0.90$ use \eqref{weight}. This
gives $n\max_{1\le i\le n-1}x_i\le1.28$.

Use $U=Q_*^{-2}$, $M=(0.65^{-2}-U)/k$ and $q_0=Q_*-0.0068$. Interpolate $k$
linearly in $D$ between the knots in \eqref{sum:e3887}. On each interval
take $d$ to be its larger endpoint and use the corresponding $Q_*$ from
\eqref{sum:small20}. The last column of \eqref{sum:e3887} supplies only the
endpoint value of $k$.
\begin{equation}\label{sum:e3887}
	\begin{array}{c|rrrrrr}
		d&0.405&0.37&0.34&0.30&0.255&0.21\\ \midrule
		k&5.15&6.20&7.25&8.85&11.50&15.60\\
		l_0&2.152&2.20&2.246&2.302&2.357\\
		\sigma&1.128&1.119&1.100&1.081&1.049\\
		s&1.33&1.48&1.70&2&2.50\\
		\theta&0.69&0.70&0.72&0.75&0.77\\
		M/(D+0.02861)>&0.513&0.48&0.448&0.405&0.359
	\end{array}
\end{equation}
For $q_i\ge q_0$ it suffices to retain the linear term in
\eqref{sum:chigain}. On each of the five intervals in \eqref{sum:e3887} we
have
\begin{equation}\label{sum:e3899}
	\frac{0.20M\exp(-10/g)}{D+0.02861}>\frac{2\cdot0.0068}{q_0^3}.
\end{equation}
If $q_0\le q_i\le Q_*$, the argument for \eqref{sum:innerdisk} with $W_0=5$
gives
\[
|\beta_i|^2\ge e^{-10/g}\frac{Q_*-q_i}{0.0068}.
\]
Since $b'\le D+0.02861$, \eqref{sum:chigain} and \eqref{sum:e3899} imply
\[
\frac{M\chi(T_i)}{b'}\ge \frac{2(Q_*-q_i)}{q_0^3}
\ge q_i^{-2}-U.
\]
The last inequality follows by integrating $2/q^3$ from $q_i$ to $Q_*$. For
$q_i\ge Q_*$ we already have $q_i^{-2}-U\le0$.

At $0.65$ take $\nu=0.83$, $\mu=0.16$, $c=0.547$, $l=l_0+0.94(d-D)$. Use
\eqref{test20} with $J_1=\sigma$, $J_2=0.72\sigma$, $d_0=D$, by the simpler
estimate $\log\gamma\ge\log g+x+\rho\min(e,x)$ and $\log(1+u)\le u-0.36u^2$.
The entries for $l_0$ use $V(0.65)<1.225$ and
\begin{equation}\label{sum:e3905}
	l_0\le0.94(\log(g/1.225)+(1+\rho)d)+0.185 .
\end{equation}
With $l_0$ from \eqref{sum:e3905}, apply the correction \eqref{sum:chord} to
$kD$ on both sides of \eqref{test20}. For instance in the first column with
$D=0.37$ the corrected left side of \eqref{test20} exceeds $0.12$ and the
right side is below $0.04$.

For \eqref{curvature} we have $1.591<B<1.592$, $v/z<0.521$, $v/y<0.327$. Use
the bound $v+(1+a^2)(1+0.30v)$ from \eqref{sum:e3614}. For $y\le1.8$ the
expression is at most $1.56+0.483y$ and throughout it is at most
$1.65+0.49y$ or $1.65+0.78z$. The second expression in \eqref{rad:polyv} is
below $2.05$ in the first half and $2.40$ throughout. On the first three
intervals ending at $y=1.2,1.45,1.8$ use $\eta_1\ge1.36,1.55,1.75$
respectively, by the calculation for \eqref{sum:e3356}, and
$w\ge0.48,0.37,0.18$. Thus $A\ge(1+w)\eta_1+(1-w)/\sqrt{1+y^2}$ suffices.
From $1.8$ to $2.5$ use $A\ge0.80y+0.59+z/1.88$.
In the second half up to $3\pi/4$ use $w\ge-0.67x$ and $(H\sin
z)^{-1}\ge0.531+0.265x^2$ for $x=z-\pi/2$. This gives
\begin{equation}\label{sum:e3912}
	A/z\ge2.122-0.712x+0.265x^2\ge2.05-0.46x .
\end{equation}
Compare the right side of \eqref{sum:e3912} with $1.65/(1.57+x)+0.78$ at the
endpoints. For $z\ge3\pi/4$ use $(H\sin z)^{-1}>0.93$.

Substitution of \eqref{sum:e3887} gives $0.94AM/(D+0.02861)>0.79$. In
\eqref{insert33} we may therefore take weights $0.672,0.78,0.89,1$ at
$0.50,0.55,0.60,0.65$, respectively. For $r=0.50,0.55,0.60,0.65$, in that
order, we have
\begin{equation}\label{sum:e3918}
	S(r)>0.798,\ 0.781,\ 0.759,\ 0.732
\end{equation}
by \eqref{sum:e1157} with the correction \eqref{sum:e3274}, since
$0.80/1.033+3.4\cdot0.064<1$ and $0.81/1.070+3.65\cdot0.064<1$.
At $0.50$ take $V<0.78$, $l=2.57$ and $K=1.80$ in the argument for
\eqref{sum:e3814} with $\sigma=1.128$ and without the term involving $N$.
The positive part is zero. Using $\mu_0>0.359$, $w>0.365$ by
differentiation, the cube bound \eqref{sum:e3827} with $\alpha=0.80$ gives
$v_0=0.56$. Substituting \eqref{sum:e3918} and $v_0=0.56$ gives a lower sum
greater than
\begin{equation}\label{sum:e3923}
	0.56\cdot0.936+0.112\cdot0.798+0.108\cdot0.781+0.11(0.759+0.732)>0.861 .
\end{equation}
On each interval in \eqref{sum:e3887}, $Q_*$ is fixed and $k$ is positive
and affine. Thus $e^{-D}(U+M)$ is convex in $D$. At both endpoints
$(20/21)e^{-D}(U+M)<0.860$, contradicting \eqref{sum:e3923}. Hence
$D\le0.21$.

\par\medskip
\noindent\textbf{Step 9: Show that every critical point lies in $\Omega$.}\enspace
For $d=0.21,0.15,0.08$ take $h=Q_*-0.001$, $W_0=8.50$. The proof of
\eqref{rad:logconv} applies since $w<0$ implies $y>4.25$. In \eqref{cap2}
take the first tangent of \eqref{tangL} with $\nu=0.77$ up to $0.70$, and
the third with $\nu=0.54$ above it. Use $\omega=2$ before multiplication by
the slope of the tangent. For $d=0.21,0.15,0.08$ start at $0.45,0.43,0.40$,
respectively. At $0.40,0.43,0.45,0.70,h$ use the upper bounds
$0.54,0.59,0.62,1.30,10.8$ for $V$, since $E_{8.50}(5.4)<0.001$. Below the
starting points use $x_i\le0.084q_i$. We get
\begin{equation}\label{sum:cap20}
	nx_i\le\kappa\quad(q_i\le h),\qquad \kappa=0.89,0.84,0.76
\end{equation}
respectively. For example at $h$ the three bounds for $d_i$ exceed
$0.13,0.21,0.31$, respectively. For $q_i>h$ we have $nx_i=t_i/q_i^2\le
h^{-2}t_i$, while \eqref{sum:cap20} covers $q_i\le h$. We may therefore
apply \eqref{sum:count} with $U=h^{-2}$. Since $n\ge20$, we obtain
\begin{equation}\label{sum:count20}
	1-\exp(-D)\le \frac{21(1-h^2)}{20(1-\kappa h^2)}.
\end{equation}
Starting with $D\le0.21$, take $Q_*$ from \eqref{sum:small20} and $\kappa$
from \eqref{sum:cap20}. Applying $-\log(1-t)$ to the right side of
\eqref{sum:count20} gives the bounds in the last column of
\eqref{sum:iterate20}.
\begin{equation}\label{sum:iterate20}
	\begin{array}{c|ccc|c}
		D\le & Q_* & h & \kappa & D<\\ \midrule
		0.21 & 0.993 & 0.992 & 0.89 & 0.15\\
		0.15 & 0.997 & 0.996 & 0.84 & 0.08\\
		0.08 & 0.999 & 0.998 & 0.76 & 0.018
	\end{array}
\end{equation}
The first row gives $D<0.15$, so the second row applies. Its conclusion
$D<0.08$ allows us to use the third row.

For every $j$ the last row of \eqref{sum:iterate20} gives
$nx_j\le0.998^{-2}$, by \eqref{sum:cap20} if $q_j\le0.998$ and by
\eqref{weight} otherwise. Fix $i$ and remove one occurrence of $nx_i$ from
$n(\sum_{j=1}^{n-1}x_j+\max_{1\le j\le n-1} x_j)$. The remaining $n-1$ terms are each at
most $0.998^{-2}$. Hence \eqref{hand:base} gives
\[
nx_i\ge n-(n-1)0.998^{-2}
\ge 1-20(0.998^{-2}-1)>0.91 .
\]
In particular $x_i>0$, so $\zeta_i\in\Omega$. Since $0.91>0.76$,
\eqref{sum:cap20} forces $q_i>0.998$. Thus $t_i=nx_iq_i^2>0.90$.

Finally, $d_i=-\log t_i<-\log 0.90$ and $\bar d\le D<0.018$. Returning to
the notation of \eqref{cut:xcenter}, we have $d_0\le\bar d$ by
\eqref{hand:simple} and $\bar d<1/2$. Consequently,
\[
-\log(1-|\beta_i|^2)=T_i
\le(\sqrt{d_i}+\sqrt{d_0})^2
<\big(\sqrt{-\log 0.90}+\sqrt{0.018}\big)^2
<0.211 .
\]
It follows that $|\beta_i|<0.60$ for every $1\le i\le n-1$.

\section{\texorpdfstring{$n=19$}{n=19}}\label{manual:nineteen}

\noindent\textit{Proof of Proposition~\ref{intro:concentration}(i) for $n=19$.}
We will prove $E<2/5$. By \eqref{intro:mean} and \eqref{sum:mass},
\begin{equation}\label{last:deficit}
 E\le(n-1)(1-e^{-D}).
\end{equation}
For $n=19$ it suffices to show that $D<0.022$. We bound the largest $x_i$ in
\sect{cap19} and then estimate $Q$ from below in \sect{steps19}. In
\sect{retain19} we retain one factor of the product in \eqref{hand:mass}.
The resulting quadratic bound for $|Y(\beta_i)|$ near the center lets us
complete the comparison in \sect{end19}. The estimate from \eqref{gain}
alone is too weak for our choice of weights.

\subsection{The Poisson derivatives for \texorpdfstring{$n=19$}{n=19}}\label{cap19}
We begin with a uniform bound that will allow us to use the integral
estimates for $n=20,21$. We claim that
\begin{equation}\label{cap19eq}
                     \max_{1\le i\le n-1} x_i\le 0.086 .
\end{equation}
We first obtain the weaker bound $19\max_{1\le i\le n-1} x_i<1.75$. For $Q=q_i\le 0.758$
the maximization in Lemma~\ref{abscap} applies since $Q<8/9$, with $t<0.316$
at the maximum. Hence $x_i\le
0.316(1-0.316)/(4-6\cdot0.316+3\cdot0.316^2)<0.09$. For $Q>0.758$,
\eqref{weight} gives $19x_i\le Q^{-2}<1.75$. The proof of \eqref{u32} with
$H=1.75$ gives
\begin{equation}\label{last:start19}
  18e^{-D}>0.6457\cdot19+0.14-2.79(1+\log1.75)-0.039+0.17>8.18 .
\end{equation}
In \eqref{last:start19} the gain between jumps is computed on at most $25$
pieces. The saving at the upper end is at least $0.17$ since $1/H<0.88$. For
each $i$, subtracting $t_i\le1$ from the sum in \eqref{rad:layers} gives
$\frac1{17}\sum_{1\le j\le 18,\, j\ne i}t_j>(8.18-1)/17>e^{-0.87}$.

Suppose now that $x_i>0.086$. The bound \eqref{cut:capB} with $t\le0.30$ and
\eqref{weight} give $0.741<Q<0.783$. Set $x_0=0.086$ in \eqref{sum:e641},
replacing $0.36$ by $h$. Each row of \eqref{last:radial19} gives the upper
endpoint $Q_0$ of a subinterval of $(0.741,0.783)$. The lower endpoints in
\eqref{last:radial19} are $0.741,0.750,0.760,0.770$, respectively.
\begin{equation}\label{last:radial19}
 \begin{array}{c|ccccc}
 Q_0&d_i<&P<&|G(0)|<&h&m_0\\ \midrule
 0.750&0.109&0.148&0.77&0.120&0.0575\\
 0.760&0.085&0.119&0.71&0.168&0.0589\\
 0.770&0.058&0.086&0.61&0.240&0.0602\\
 0.783&0.032&0.056&0.46&0.360&0.0621
 \end{array}
\end{equation}
For a row of \eqref{last:radial19} with lower endpoint $q$, the inequality
$t_i=19x_iQ^2>1.634q^2$ and the argument for \eqref{sum:pair} give
\begin{equation}\label{last:product19}
 d_i<-\log(1.634q^2),\qquad
 P\le\left[1-\exp\big(-(\sqrt{d_i}+\sqrt{0.87})^2\big)\right]^{17/2}.
\end{equation}
Use \eqref{last:product19} in \eqref{doublezero} with $N\le19$ and $k=2$ to
obtain the column for $|G(0)|$. In \eqref{sum:radial}, $1.55<A<1.70$,
$XV/A>1.82$ and $W/A<0.65$, which allow the replacement of $a$ by $A$ for
all four values of $h$. The monotonicity argument for \eqref{sum:e658}
allows us to increase $Q$ to $Q_0$. For $X>2.73$ we have
\begin{equation}\label{last:poly19}
 (2-Q_0)m_0X^2-Q_0(1+2m_0)X+(2-Q_0)(2+h)
 >\frac{Q_0(1+2h-2m_0)}X .
\end{equation}
To check \eqref{last:poly19} for the four rows of \eqref{last:radial19},
split at $X=4,4.4,4.4,4.2$, respectively. Up to the splitting point the left
side exceeds $0.45,0.36,0.392,0.50$, respectively, and globally it exceeds
$0.217,0.216,0.241,0.307$. Thus the expression in \eqref{sum:obstruction} is
positive. Its sign contradicts \eqref{sum:e641} and proves \eqref{cap19eq}.

\par\medskip
\noindent\textbf{Step 1: The first integral.}\enspace
For $H\ge 19\max_{1\le i\le n-1}x_i$ put $L_H=\min(0.705,0.1695H+0.439)$. We have
\begin{equation}\label{u19}
           18e^{-D}>0.6608\cdot19-1.292H-L_H+0.132 .
\end{equation}
The bound \eqref{cap19eq} permits the use of \eqref{sum:lower20}. In
\eqref{sum:upper20} we must adjust the five positive coefficients of $X_r$.
Multiply the values of $\rho$ in \eqref{sum:e2318} by $19/24$, since
$X_r\le1/(19r^2)$. This gives the coefficients
\begin{equation}\label{last:cost19}
           1.552,\quad1.659,\quad1.714,\quad1.818,\quad1.893.
\end{equation}
Since the coefficients in \eqref{last:cost19} increase, integrating $1/y$
with the lower bounds for the interior endpoints in \eqref{sum:upper20}
gives an upper bound for the cost. The five logarithms are below
$0.069,0.0955,0.0871,0.0797,0.0763$, respectively. The scalar product with
\eqref{last:cost19} is less than $0.705$. To obtain the other term in $L_H$,
use $H$ up to $x=0.75$, where $y<0.6905$. The gain between jumps still
exceeds $0.132$, since $0.65^2\cdot19/60>0.132$. This proves \eqref{u19}.

\par\medskip
\noindent\textbf{Step 2: Retaining the constant term in the radial obstruction.}\enspace
Taking $H=1.634$ in \eqref{u19} shows that the mean of $t_j$ over $j\ne i$
exceeds $\exp(-0.652)$. We claim that $x_i\le0.081$. If $x_i>0.081$, then
$0.720<Q<0.807$ by the maximization through $t=0.284$ and \eqref{weight}.
Take $x_0=0.081$ and now use the exact value $m_0=x_0 Q_0/(2-Q_0-2x_0 Q_0)$
in the radial obstruction. Starting at $0.720$, we obtain
\begin{equation}\label{last:radial19b}
 \begin{array}{c|cccc}
 Q_0&d_i<&P<&|G(0)|<&h\\ \midrule
 0.737&0.227&0.165&0.80&0.110\\
 0.747&0.180&0.124&0.71&0.165\\
 0.755&0.153&0.102&0.646&0.212\\
 0.762&0.132&0.084&0.585&0.260\\
 0.770&0.113&0.070&0.524&0.310\\
 0.780&0.092&0.055&0.444&0.380\\
 0.795&0.066&0.038&0.333&0.500\\
 0.807&0.029&0.018&0.180&0.600
 \end{array}
\end{equation}
For \eqref{last:radial19b} use $d_i<-\log(1.539q^2)$ and replace $0.87$ by
$0.652$ in \eqref{last:product19}. For the replacement by $A$, use the first
fraction in \eqref{sum:radial}, with $XV/A>1.60$, $1.47<A<1.78$,
$(A+1-u)/(1+Q)<1.51$ and $W/A<0.68$.

Set $B=Q_0(1+2h-2m_0)/(2-Q_0)$ and $X_*=1/(2x_0)$. After division by
$(2-Q_0)X^2$ the exact difference in the radial obstruction is
\begin{equation}\label{last:square19}
\begin{aligned}
 &m_0(X^2-2X_*X)+2+h-B/X+(h-m_0)/X^2\\
 &=m_0\left(X-X_*+\frac{Bx_0}{m_0 X}\right)^2
    +2+h-m_0 X_*^2-2Bx_0
    +\frac{h-m_0-B^2x_0^2/m_0}{X^2}.
\end{aligned}
\end{equation}
In every row of \eqref{last:radial19b} we have $m_0+ B^2x_0^2/m_0<h$ and
$m_0 X_*^2+2Bx_0<2+h$ by substitution. Thus the right side of
\eqref{last:square19} is positive, whereas \eqref{sum:e641} requires it to
be negative. We conclude that $x_i\le0.081$. Taking $H=1.539$ in \eqref{u19}
gives $a_0>0.555$ and $D<0.589$.

\par\medskip
\noindent\textbf{Step 3: The entropy term.}\enspace
For $H\ge19\max_{1\le i\le n-1}x_i$ we have
\begin{equation}\label{u19a}
          18e^{-D_0}>0.6745\cdot19-0.9824H-L_H+0.116 .
\end{equation}
For $f$ in \eqref{sum:entropy}, the tangent at $a_0e^{-0.88}$ gives
$f(t)\ge0.56t+0.1623$ since $0.555(1-\exp(-0.88))/2>0.1623$. Together with
$f(t)\ge t$, the tangent gives $f(t_i)\ge19x_i\max(q_i^2,0.332)$. Up to
$q=0.45$ minimize $0.56q^2+0.1623/(19\cdot0.084q)$, and from $0.45$ through
$\sqrt{0.332}$ use
\begin{equation}\label{last:tangent19}
 0.56y+\frac{0.1623}{19(0.0105+0.135y)}
 \ge 2\sqrt{\frac{0.56\cdot0.1623}{19\cdot0.135}}-\frac{0.56\cdot0.0105}{0.135}>0.332 .
\end{equation}
By \eqref{last:tangent19} and \eqref{hand:base}, we may use $1-H/19$ on
$[0,0.332]$. On the remainder of the interval ending at $x=0.50$ use the
mean $0.892$, since the removed portion had $g\le1-0.267\cdot0.45^2<0.946$.
The contribution of \eqref{sum:lower20} before subtracting the cost is
therefore at least
\begin{equation}\label{last:mean19}
 0.332+0.0499\cdot0.892+0.0478\cdot0.877+0.0732\cdot0.844+0.0828\cdot0.794 .
\end{equation}
For the intervals in \eqref{last:mean19} use $0.5858$ for the final endpoint
in bounding the cost. The remaining sum of lengths times square roots of
rates exceeds $0.578$, with at most $27$ pieces. Since
$19(0.578)^2/54>0.116$, the argument for \eqref{rad:jumps} proves
\eqref{u19a}. With $H=1.539$ we obtain $D_0<0.519$.

\subsection{The center for \texorpdfstring{$n=19$}{n=19}}\label{steps19}

\begin{lem}\label{innerpath}
If $D_0\le e$, the disk map in \sect{hand:sec:power} satisfies
\begin{equation}\label{last:Yprime}
                        |Y'(0)|\le n(\tanh e)^{(n-1)/2}.
\end{equation}
Whenever $Q<Q_*<1$ and the right side of \eqref{last:Yprime} is at most
$1-Q_*$, the center of the disk can be joined to a critical point by a path
on which $|p\circ\varphi|<1$.
\end{lem}
\begin{proof}
If $u=0$, all the $\beta_i$ with $i\in I$ vanish, so $Y'(0)=0$ and the
constant path suffices. Suppose $u>0$ and write $k=(1-u)/(1+u)$ and
$C=\exp(-2e)$. By \eqref{rad:entropy}, $u\le\tanh\bar d$ and $\bar d\le
D_0\le e$, so $k\ge C$. Also,
\[
 \log\frac{C_0}{1+u}=-D+d_c-G-\log(1+u)
 \ge -D+d_c-\delta\ge -D-\bar d\ge-2e.
\]
At $z=0$ the negative logarithm of the right side of \eqref{hand:mass} is
therefore at least
\begin{equation}\label{last:inner}
                (n-1) C\,\frac{\arctanh k}{k}\ge (n-1)\arctanh C .
\end{equation}
The inequality in \eqref{last:inner} follows from monotonicity of $\arctanh
k/k$. Applying \eqref{intro:derivative} at zero gives \eqref{last:Yprime}
because $\exp(-2\arctanh C)=\tanh e$.

Take the component containing zero of $\{|Y|<1-Q\}$. It maps properly onto
the disk of radius $1-Q$ since $Y$ is a finite Blaschke product. If it
contains no critical point, it maps conformally onto this disk by simple
connectivity of the target. Schwarz's lemma for the inverse fixing zero
(see~\cite[p.~254, Theorem~12.2]{Rud87}) would give $|Y'(0)|\ge1-Q$,
contrary to \eqref{last:Yprime} and $1-Q_*<1-Q$. Throughout the component
the disk distance inequality \eqref{cut:B} gives $|p\circ\varphi|<1$.
\end{proof}

For $n=19$, Lemma~\ref{innerpath} applies whenever $Q_*\le0.955$, since
$19(\tanh(0.519))^9<0.026$.

\par\medskip
\noindent\textbf{Step 1: Two refinements valid for all $n$.}\enspace
In applying \eqref{horocone} we may use the sufficient condition
\begin{equation}\label{last:cone}
                        H Q_*^2<2c n a_*,
\end{equation}
Indeed, $a=\gamma x_0 Q^2\ge a_*$ and $Q<Q_*$, so \eqref{last:cone} implies
$H/n<2c\gamma x_0$. We also relax the restriction $\Lambda H\le1$ used to
prove \eqref{sum:e3043}. Suppose $Q_1\le Q<Q_*$ and put $r_i=|\beta_i|^2$.
Suppose $0\le A<1$ and
\begin{equation}\label{last:error}
 (1-r_i)c(|Y(\beta_i)|)|Y(\beta_i)|\le C' r_i,\qquad C'\le 1-A,
\end{equation}
where $c$ is defined in \eqref{eq:boundary-terms} for $\lambda=1-Q_1$. It
suffices that for every $q_i<Q$,
\begin{equation}\label{flex19}
 \Lambda n x_i(1-q_i^2/Q_*^2)+C'(\Lambda n x_i-1)_+\le 1-A .
\end{equation}
Indeed, with $\delta_i=1-q_i^2/Q^2>0$ the lower bound
$q_i/Q\ge(1-|Y(\beta_i)|)/(1+\lambda |Y(\beta_i)|)$ gives
$(1-r_i)\delta_i\le C'r_i$. Thus
\begin{equation}\label{last:pointwise}
 (\Lambda n x_i-1+r_i)\delta_i
 =r_i\Lambda n x_i\delta_i+(1-r_i)(\Lambda n x_i-1)\delta_i
 \le (1-A)r_i .
\end{equation}
Rearranging \eqref{last:pointwise} gives \eqref{sum:e3043} for $q_i<Q$. If
$q_i\ge Q$, the last term on the right of \eqref{sum:e3043} is nonnegative,
so \eqref{eq:boundary-terms} and \eqref{last:error} suffice. We retain
$\Lambda(n-H)\le n-1$ when applying \eqref{sum:center}.

\par\medskip
\noindent\textbf{Step 2: The first four comparisons.}\enspace
By \eqref{u19} and \eqref{u19a} we can take $d=0.589$, $e=0.519$, $H=1.539$.
In \eqref{sum:e2938} take $19,18,1.148$ in place of $22,21,1.140$ and keep
$b_2=0.44$. The coefficient of $\arctanh(Ch)$ is now $18=n-1$. We may use
\begin{equation}\label{last:power19}
  g=3.98,\quad W_0=3.26,\quad K=0.481,\quad
  \rho=0.39,\quad \omega=2.52,\quad \lambda=0.44,\quad P=0.121,\quad N=0.298
\end{equation}
by \eqref{entropyexp} and \eqref{add24}, using the tests \eqref{sum:e1761}
and \eqref{sum:e2439} for \eqref{last:power19}. In fact $A>4.39$ and
$J<1.119$ in \eqref{entropyexp}.

We first prove $Q\ge0.60$. At $0.70,0.80,0.90,0.95$ we have
$S(r)>0.60,0.38,0.19,0.09$ respectively by \eqref{sum:lower20} and
\eqref{sum:upper20} with the costs in \eqref{last:cost19}. At $0.80,0.90$
use $J_1>0.609,0.372$ and at $0.95$ take half the chord. Hence $Q<0.60$
gives $Z\av T>0.40$ by the four-interval calculation in \sect{steps20},
whereas $(18/19)\exp(-\bar d)(\bar d+\log\cosh\bar d)<0.37$ since $\bar
d\le0.519$.

Use \eqref{uprimea} with the correction \eqref{sum:e2454}. We may use the
first three rows of \eqref{sum:tests20} for $a_*,Q_*$ and $B$, taking
$z=0,0,0.118$, respectively. Indeed $e^{-d}>0.5548$, $(19-H)/18>0.970$, and
the bound $B_0=0.84$ in the third line still holds. This gives $Q\ge0.885$.
Next take
\begin{equation}\label{last:four19}
 Q_1=0.885,\quad Q_*=0.900,\quad
 \Lambda=0.74,\quad A=0.50,\quad C'=0.458,\qquad z=0.192,\quad B=0.342 .
\end{equation}
To check \eqref{flex19} with \eqref{last:four19} use $0.084q_i$ up to
$0.45$, then $0.0105+0.135q_i^2$ up to $\sqrt{0.503}$, then $0.081$ for
$x_i$. In the middle interval maximize the two quadratics in $q_i^2$
separately, taking the maximum of the one with the added linear term at
$0.503$. For $q_i^2\ge0.503$ the left side of \eqref{flex19} is at most
$0.74\cdot1.539(1-0.503/0.81+0.458)-0.458<0.50$. The bound for $C'$ follows
from the bound for $C_1$ in \sect{steps20}, since $1.82/3.98<0.458$.

Substitution of \eqref{last:four19} into \eqref{uprimea} gives $a\ge 0.249$.
In \sect{nocrit} take $c=0.30$, $s_0=0.87$, $\Delta=0.040$. Here
$[A_0,A_1]\subset[0.672,0.832]$, and at either endpoint all three Bernstein
coefficients of the difference in \eqref{conetest} on $[0,4]$ are positive.
The two left sides in the last inequality of \eqref{shorttest} and in
\eqref{critQ} are below $0.094,0.099$, respectively. Thus $Q\ge0.90$ by
Lemma~\ref{innerpath}.

\par\medskip
\noindent\textbf{Step 3: A second bound on the largest Poisson derivative.}\enspace
In the proof of \eqref{cap2} the tangent at $1.6$ gives $b=0.262$,
$c=0.631$. In \eqref{cap2} take $d=0.519$. Here $V=2y$ in
\eqref{stripinverse}, $Q_*=0.90$, $W_0=3.26$ and $t=a\log(3.98/V)+c'$ with
$(a,c')$ from \eqref{tangL}. Use $a\omega$ in place of $\omega$ in
\eqref{cap2}. The following bounds suffice.
\begin{equation}\label{last:cap19}
 \begin{array}{cc|cccc}
 a&\nu&q&V<&t>&d_i>\\ \midrule
 0.86&0.63&0.695,\ 0.80&1.72,\ 2.80&1.031,\ 0.612&0.374,\ 0.150\\
 0.75&0.50&0.80,\ 0.84&2.80,\ 3.86&0.673,\ 0.432&0.20,\ 0.103
 \end{array}
\end{equation}
Use \eqref{rad:logconv} between the endpoints in \eqref{last:cap19}. Below
$0.695$ use \eqref{smallcap}, and above $0.84$ use \eqref{weight}. This
gives $19\max_{1\le i\le n-1}x_i\le1.43$. By \eqref{u19} and \eqref{u19a} we now have
\begin{equation}\label{last:first19}
                        D<0.573,\qquad D_0<0.507.
\end{equation}

\par\medskip
\noindent\textbf{Step 4: A fifth comparison.}\enspace
In view of \eqref{last:first19}, take $d=0.573$, $e=0.507$ and
\begin{equation}\label{last:power19b}
  g=4.15,\quad W_0=3.40,\quad K=0.462,\quad
  \rho=0.36,\quad \omega=2.44,\quad \lambda=0.435,\quad P=0.118,\quad N=0.295 .
\end{equation}
In \eqref{last:power19} and \eqref{last:power19b} use $W\ge gR$ for the
comparison with $K$. With $H=1.43$ take
\begin{equation}\label{last:five19}
 Q_1=0.900,\quad Q_*=0.915,\quad
 \Lambda=0.75,\quad A=0.50,\quad C'=0.439,\qquad z=0.209,\quad B=0.356 .
\end{equation}
To verify \eqref{flex19} with \eqref{last:five19}, split the middle interval
also at $q_i^2=(1.43-0.1995)/2.565$, using $19x_i\le1.43$ thereafter. The
quadratic with the added linear term attains its maximum at the splitting
point, where its value is less than $0.493$. Thus we get $a\ge0.274$. In
\sect{nocrit} take $c=0.28$, $s_0=0.77$, $\Delta=0.052$. The interval for
$A$ lies in $[0.762,0.952]$, and the three Bernstein coefficients in
\eqref{conetest} are positive at both endpoints. The two left sides in the
last inequality of \eqref{shorttest} and in \eqref{critQ} are below
$0.082,0.0846$ respectively. Lemma~\ref{innerpath} completes the proof that
$Q\ge0.915$.

\par\medskip
\noindent\textbf{Step 5: The resulting integral bounds.}\enspace
In \eqref{cap2} take $d=0.507$ and take $g,\omega,W_0,Q_*$ from
\eqref{last:power19b} and \eqref{last:five19}. Use $a\omega$ in the test.
Take $(b,c)=(0.262,0.631)$ in the first two lines and $(0.465,0.528)$ in the
third.
\begin{equation}\label{last:cap19b}
 \begin{array}{cc|cccc}
 a&\nu&q&V<&t>&d_i>\\ \midrule
 0.86&0.63&0.685,\ 0.70&1.57,\ 1.65&1.145,\ 1.102&0.432,\ 0.409\\
 0.86&0.63&0.75,\ 0.80&2.04,\ 2.54&0.920,\ 0.732&0.314,\ 0.213\\
 0.75&0.50&0.80,\ 0.871&2.54,\ 4.60&0.777,\ 0.332&0.220,\ 0.040
 \end{array}
\end{equation}
For $q_i<0.685$ the maximizing parameter of Lemma~\ref{abscap} is less than
$0.261$, and above $0.871$ use \eqref{weight}. Combining the two exterior
ranges with \eqref{last:cap19b} gives
\begin{equation}\label{last:three19}
  19\max_{1\le i\le n-1}x_i\le1.39,\qquad 19X_{0.70}\le1.36,\qquad 19X_{0.75}\le1.32.
\end{equation}
The three bounds in \eqref{last:three19} reduce the cost of the integral
first by $1.39-1.36=0.03$ for $r\ge0.70$, then by a further $1.36-1.32=0.04$
for $r\ge0.75$. We may therefore take $H=1.39$ in \eqref{u19} and
\eqref{u19a} and add
\begin{equation}\label{last:saving19}
 0.03(2.42(0.585-0.49)+1.55(0.690-0.586))
 +0.04(2.79(0.585-0.75^2)+1.55(0.690-0.586))
\end{equation}
to both right sides. With the correction \eqref{last:saving19} we obtain
\begin{equation}\label{dnew19}
                     D<0.565,\qquad D_0<0.501 .
\end{equation}

\par\medskip
\noindent\textbf{Step 6: The center for $0.405<D\le0.565$.}\enspace
In \eqref{sum:center} and \eqref{uprimea} take $H=1.39$ and $N=0.295$. In
\eqref{last:center19} the entries $d$ are the upper endpoints of the
intervals for $D$. Start with $Q_1=0.915$. For each column $j\ge2$ use $Q_1$
equal to the value of $Q_*$ in column $j-1$.
\begin{equation}\label{last:center19}
 \begin{array}{c|rrrrrr}
 d&0.565&0.535&0.501&0.480&0.455&0.430\\ \midrule
 e&0.501&0.501&0.501&0.480&0.455&0.430\\
 g&4.23&4.23&4.23&4.54&4.92&5.32\\
 \rho&0.35&0.35&0.35&0.30&0.27&0.25\\
 \lambda&0.435&0.435&0.435&0.43&0.43&0.42\\
 P&0.117&0.117&0.117&0.113&0.110&0.105\\ \midrule
 A&0.506&0.51&0.52&0.54&0.56&0.59\\
 \Lambda&0.75&0.74&0.72&0.68&0.64&0.59\\
 z&0.224&0.211&0.194&0.178&0.166&0.151\\
 B&0.370&0.378&0.390&0.406&0.425&0.451\\ \midrule
 a_*&0.287&0.300&0.316&0.332&0.355&0.376\\
 K&0.453&0.453&0.453&0.422&0.390&0.360\\
 c&0.27&0.27&0.26&0.24&0.235&0.225\\
 s_0&0.74&0.71&0.66&0.63&0.585&0.55\\
 \Delta&0.055&0.054&0.050&0.064&0.076&0.071\\
 Q_*&0.920&0.925&0.930&0.940&0.950&0.955
 \end{array}
\end{equation}
The entry $A$ in \eqref{last:center19} is the parameter in \eqref{flex19},
where we use $C'=1.82/g$. For the term without the positive part use the
quadratic maximum $(0.1995+2.565Q_*^2)^2/(4\cdot2.565Q_*^2)$ before
multiplication by $\Lambda$, comparing separately up to $0.45$. For the term
with the added linear function in the first three columns use
$q_i^2=(1.39-0.1995)/2.565$ as the point where $19(0.0105+0.135q_i^2)=1.39$.

In \sect{nocrit} enclose $[A_0,A_1]$ in the intervals
\begin{equation}\label{last:cone19}
 [0.812,1.004],\quad [0.864,1.045],\quad [0.930,1.090],\quad
 [0.999,1.193],\quad [1.105,1.320],\quad [1.209,1.399].
\end{equation}
The three Bernstein coefficients in \eqref{conetest} are positive at both
endpoints of each interval in \eqref{last:cone19}. Both left sides in the
last inequality of \eqref{shorttest} and in \eqref{critQ} are below
$0.079,0.074,0.069,0.0598,0.0498,0.044$, respectively. Apply
Lemma~\ref{innerpath} in each column. This proves the bounds $Q\ge Q_*$ in
\eqref{last:center19}.

\subsection{Retaining a critical point in the product}\label{retain19}

The proof of \eqref{hand:mass} averages over all critical points in
$\Omega$. To estimate $Y$ at a particular critical point we keep its factor
in the product and average only the other terms. The argument works for
every $n$. Write
\begin{equation}\label{last:logs}
  \ell_i(z)=-\log\left|\frac{z-\beta_i}{1-\bar\beta_i z}\right|,
  \qquad L(r)=\frac{(n-1) C_0}{2(1-u)}\log\frac{1+ur^2}{r^2+u}
       \quad(r=|z|).
\end{equation}
With the notation in \eqref{last:logs}, for each $j\in I$ we have
\begin{equation}\label{retainprod}
 \sum_{i\in I}\ell_i(z)\ge
 \ell_j(z)+L(r)\left[1-\lambda_j\left(2+\log\frac{1-|\beta_j|^2}
                                  {(n-1) C_0\lambda_j}\right)\right].
\end{equation}
Write $D_i$ for the denominator in \eqref{rad:logfactor}. Put
$X_i=(1-|\beta_i|^2)/((n-1) C_0\lambda_i)$ and $Z_i=D_i/\av D$. By
\eqref{rad:weights} and \eqref{cut:moments}, $\av\log X=0$ and $\av Z=1$.
The inequalities $t\ge1+\log t$ and $-\log t\ge1-t$ give
\begin{equation}\label{last:log}
                     X_i/Z_i\ge2+\log X_i-Z_i
\end{equation}
for positive $X_i,Z_i$. Applying \eqref{last:log} only to indices $i\ne j$
gives
\[
 \sum_{\substack{i\in I\\i\ne j}}\lambda_i\frac{X_i}{Z_i}
 \ge 1-\lambda_j(2+\log X_j)+\lambda_j Z_j
 \ge 1-\lambda_j(2+\log X_j).
\]
Multiply by $(n-1)C_0/(2\av D)$ and integrate over $r^2\le v\le1$ as in
\eqref{rad:productmean}. Adding $\ell_j(z)$ gives \eqref{retainprod}.

For $n=19$, combining \eqref{retainprod} with \eqref{dnew19} gives
\begin{equation}\label{smallcrit19}
              |Y(\beta_j)|<0.112|\beta_j|^2
                  \qquad(0<|\beta_j|^2\le0.234).
\end{equation}
To prove \eqref{smallcrit19}, set $x=|\beta_j|^2$ and $z=t\beta_j$, $0\le
t<1$. Since $G\le\log\cosh(0.501)<0.121$ and $e^D/18<0.098$, the bracket in
\eqref{retainprod} is at least $0.792+0.098x$. Indeed $t_j(2.121-x-\log
t_j)$ increases up to $t_j=1$. Applying the comparison in \eqref{last:inner}
at radius $r$,
\begin{equation}\label{last:tangent}
 L(r)\ge18\arctanh\left(0.367\,\frac{1-r^2}{1+r^2}\right)
      \ge4.17+2.14(1-r^2/0.234)
\end{equation}
by the tangent at $r^2=0.234$. Multiplying the right side of
\eqref{last:tangent} by $0.792+0.098x$ gives at least $3.397+1.59(1-t^2)$,
by concavity in $x$ and comparison at $0,0.234$. Lemma~\ref{productder} and
radial integration therefore give
\begin{equation}\label{last:integral}
 \frac{|Y(\beta_j)|}{x}\le19e^{-4.987}
     \int_0^1\frac{(1-t)\exp(1.59t^2)}{(1-0.234t)(1-0.234t^2)}\dd t<0.112 .
\end{equation}
To check the integral in \eqref{last:integral}, bound the reciprocal
denominator by $1+0.306t+0.40t^2$ using chords in $t,t^2$. With
$a_j=1/((j+1)(j+2))$ the integral is then bounded by
\begin{equation}\label{last:series}
 \sum_{k=0}^{\infty}\frac{1.59^k}{k!}(a_{2k}+0.306a_{2k+1}+0.40a_{2k+2})<0.85 .
\end{equation}
In \eqref{last:series} the ratio of successive terms is at most
$1.59/(k+1)$. Sum through $k=4$ and bound the tail by the term at $k=5$
divided by $1-1.59/6$. Since $19e^{-4.987}\cdot0.85<0.112$,
\eqref{last:integral} implies \eqref{smallcrit19}.

\subsection{The weighted comparison for \texorpdfstring{$n=19$}{n=19}}\label{weighted19}

For $0.405<D\le0.565$ use $\chi$, $B_i'$ and $b'$ from \eqref{sum:chi}. Take
$Q_*=\min(Q,0.955)$. Use \eqref{stripinverse} with
\begin{equation}\label{last:params19}
             W_0=3.47,\qquad q_0=Q_*-0.032,\qquad U=(Q_*-0.007)^{-2}.
\end{equation}
The choice of $q_0$ in \eqref{last:params19} is valid because
$e^{-W_0}<0.032$.

\par\medskip
\noindent\textbf{Step 1: Curvature.}\enspace
We verify \eqref{curvature} for $\nu\le0.89$, $\theta\le0.70$. Indeed
$1.104<B<1.105$, $H<1.491$, $v/z<0.523$. Using $a\le 0.89(1-0.30\exp(-v))$
in \eqref{sum:e3609} and \eqref{sum:e3614} gives $1.600+0.775z$ through
$z=\pi/2$ and $1.704+0.791z$ throughout. For the second expression in
\eqref{rad:polyv} one may use $2.09,2.44$ respectively.

For $z\le\pi/2$ take $z/(H\sin z)\ge0.77$. Write
$\eta_1=y(1+3/(\exp(y+\arsinh y)-1))$ as in \sect{weighted22}. Through
$0.91$ use $\eta_1\ge1.36$, $w\ge0.40$. Up to $1.25$ take
$\eta_1\ge0.883z+0.59$, $w\ge0.32$ through $1.10$ and $w\ge0.21$ thereafter.
Thus $(1+w)\eta_1+0.77(1-w)$ suffices. From $1.25$ onwards compare with
\begin{equation}\label{last:e286}
            (1+w)(0.883z+0.59)+0.670z(1-w),
\end{equation}
where in \eqref{last:e286} we take $w\ge0.10$ through $1.40$ and $w\ge0$
thereafter.

For $\pi/2\le z\le\pi$ put $x=z-\pi/2$. Through $3\pi/4$ use $w\ge-0.80x$
and $1/(H\sin z)\ge0.670+0.335x^2$. Thus
\begin{equation}\label{last:e292}
            A/z\ge1.774-0.348x+0.335x^2+\frac{3B(1+w)}{\exp f-1}.
\end{equation}
Through $x=0.33$ the final term of \eqref{last:e292} exceeds $0.11$ by
$f\le1.105(1.571+0.33)+0.955$. Compare with $1.704/(1.57+x)+0.791$ by
differentiation up to $0.33$, then use the tangent to the quadratic at
$0.40$ and compare at the two endpoints. Beyond $3\pi/4$ both $B$ and
$1/(H\sin z)$ exceed one.

\par\medskip
\noindent\textbf{Step 2: The multiplier and the right endpoint.}\enspace
Interpolate $1/M$ linearly in $D$ with the values
\begin{equation}\label{last:M19}
 \begin{array}{c|rrrrrrr}
 D&0.565&0.535&0.501&0.480&0.455&0.430&0.405\\ \midrule
 M&0.441&0.390&0.340&0.307&0.268&0.235&0.209
 \end{array}
\end{equation}
Put $x=|\beta_i|^2$. We give the data for $q_0\le q_i\le Q_*$. In
\eqref{last:right19}, $j$ is a lower bound for $M/b'$ and $l$ an upper bound
for $|Y(\beta_i)|/x$ up to $x=X$, excluding zero.
\begin{equation}\label{last:right19}
 \begin{array}{cc|cccc}
 D&u&\gamma\ge&j&X&l\\ \midrule
 >0.480&\ge0.34&4.23&0.87&0.234&0.112\\
 >0.480&[0.28,0.34]&4.60&0.79&0.250&0.112\\
 >0.480&\le0.28&5.04&0.60&0.300&0.090\\
 (0.455,0.480]&\ge0.28&4.54&0.74&0.263&0.112\\
 (0.405,0.455]&\ge0.28&4.92&0.66&0.280&0.100\\
 \le0.480&\le0.28&5.59&0.48&0.340&0.075
 \end{array}
\end{equation}
To bound $\gamma$, use \eqref{add24} with its exponent $x$ bounded below by
$(2e-d)(1-u)+u^2/2-\log(1+u)$. To bound $M/b'$, use $b'\le
D+0.02861-0.299u-u^2/2$, and differentiate on each interval of
\eqref{last:M19}. In rows 1, 2 and 4 of \eqref{last:right19} use
\eqref{smallcrit19} through $0.234$ and for the others the Schwarz--Pick
estimate used for \eqref{sum:innerdisk} through $0.1936$. On the remaining
interval compare at its two endpoints using \eqref{gain} with the lower
bound $g'$ in \eqref{last:right19} for $\gamma$ and $W=g'R$. This suffices
since the logarithm of
\begin{equation}\label{last:e318}
               E_{g'R}(-g'\log(x)/2)/x
\end{equation}
is convex in $\log x$ by concavity of $f$ in \eqref{stripinverse}. In
\eqref{last:e318} the argument of the sine is $-\pi\log(x)/(2R)$,
independent of $g'$. Thus replacing $\gamma$ by its lower bound $g'$
increases the upper bound.

Put $\Delta=Q_*-q_i\le |Y(\beta_i)|$. For $x\le X$,
\begin{equation}\label{last:e324}
 j(0.20x+x^2/2)\ge2.75(lx-0.007)
\end{equation}
by minimizing the difference in \eqref{last:e324} as a quadratic in $x$. For
$x\ge X$ use $j(-\log(1-X)-0.80X)>0.06875$. Since
$0.06875=2.75(0.032-0.007)$, both ranges give
\begin{equation}\label{last:e328}
             M\chi(T_i)/b'\ge2.75(\Delta-0.007)_+\ge q_i^{-2}-U
\end{equation}
by convexity and the endpoint at $Q_*=0.920$. At $q=q_0$, \eqref{last:e328}
holds with $T_i$ replaced by $L(2y/\gamma)$, since $y<3.01$ in
\eqref{stripinverse} and $\exp(-6.02/g')>X$ in all six rows of
\eqref{last:right19}.

\par\medskip
\noindent\textbf{Step 3: A continuous bound for $q_i>Q$.}\enspace
When $Q_*=Q<0.955$ we have
\begin{equation}\label{high19}
 \frac{M\chi(T_i)}{b'}\ge
             2.48\big(\min(q_i,1)-Q_*-0.007\big)_+ .
\end{equation}
Indeed for $\Delta=\min(q_i,1)-Q_*>0$ we still have $|Y(\beta_i)|\ge\Delta$
by \eqref{cut:B}. For $\Delta\le0.032$, \eqref{last:e324} gives the first
inequality of \eqref{last:e328} with the new $\Delta$, and $2.75>2.48$. For
$0.032\le\Delta\le0.080$ let $\exp(-f(y))=\Delta$ with $W_0=3.47$ as in
\eqref{stripinverse}. Then $\chi(L(2y/\gamma))$ is concave in $\Delta$. In
\eqref{curvature} for this substitution omit $3/(\exp f-1)$ on the left, and
use $a=0$ in the bound for $F''/F'$ in \eqref{sum:e3609}. Here $y>1.55$, so
$z>1.40$. The new left side is at least $1.68z$ by the bounds on $w$ and $H$
used in \eqref{last:e286} and \eqref{last:e292}, and the right side is at
most $1+0.680z$. At the two endpoints take $y<3.01,1.59$ respectively. In
all six rows of \eqref{last:right19} $j\chi(L(3.18/g'))>0.1811$ and the
other endpoint follows from $j\chi(L(6.02/g'))>0.06875$. Since
$0.1811>2.48(0.080-0.007)$ and $0.06875>2.48(0.032-0.007)$, concavity proves
\eqref{high19} on the entire interval.

For $0.833\le v\le1$ we have
\begin{equation}\label{last:tail19}
  \int_v^1 S(\sqrt y)\dd y\ge0.53(1-v)^2 .
\end{equation}
To prove \eqref{last:tail19} use $S\ge J_1/2$ and chords at
$y=0.8154,0.88,0.94,1$ with respective lower bounds $0.185,0.1275,0.067,0$
for $J_1/2$. At $y=0.94$ take $\xi<0.951$. Integrate the chords, comparing
also at $0.833$. Thus, in addition to the basic weights, the terms with
$q_i>Q_*-0.007$ contribute an excess at least
\begin{equation}\label{savings19}
      P_0=0.53\left[U(1-1/U)^2+
          1.24\frac{2+a}3(1-a)^2\right],\qquad a=(Q_*+0.007)^2 ,
\end{equation}
omitting the second term for $Q_*=0.955$. Indeed in \eqref{highsum}
integrate the increments of $Uy-1$ from $1/U$ to $1$, and of $1.24y(y-a)$
from $a$ to $1$, since $\sqrt y-\sqrt a\ge(y-a)/2$ on $[a,1]$. Integration
by parts and \eqref{last:tail19} give
\[
 \int_a^1 (2y-a)S(\sqrt y)\dd y
 \ge 0.53\left(a(1-a)^2+2\int_a^1(1-y)^2\dd y\right)
 =0.53\,\frac{2+a}{3}(1-a)^2 .
\]

Writing $C=(18/19)\exp(-D)$, the resulting upper bound $C(U+M)-P_0$
decreases with $Q_*$ below $0.955$, by differentiation using $C>0.538$.
Substitution into \eqref{savings19} gives the lower bounds for $P_0$ in
\eqref{last:e353}.
\begin{equation}\label{last:e353}
 \begin{array}{c|rrrrrrr}
 Q_*&0.920&0.925&0.930&0.935&0.940&0.950&0.955\\ \midrule
 P_0>&0.0299&0.0263&0.0229&0.0198&0.0169&0.0117&0.0060
 \end{array}
\end{equation}

\par\medskip
\noindent\textbf{Step 4: Four interior comparisons.}\enspace
For this step apply \eqref{add24} with the improved choices
\begin{equation}\label{last:rho19}
  \rho=0.37,\ 0.37,\ 0.37,\ 0.34,\ 0.31,\ 0.29,\qquad
  P'=0.092,\ 0.092,\ 0.092,\ 0.089,\ 0.085,\ 0.080
\end{equation}
in the six columns of \eqref{last:center19}. The tangent used in
\eqref{sum:e3692} gives $\lambda V\ge P'-0.211u$. The choices in
\eqref{last:rho19} satisfy the tests for $\rho,\lambda$ in \eqref{sum:e2439}
and the proof of \eqref{add24}. By \eqref{sum:e3696} we can retain
$0.12x(e-x)$ on $[0,e]$.

We use four different tangents in \eqref{tangL}. In the notation below $V_r$
is an upper bound for $2y$ at $r$ when $Q_*=0.920$.
\begin{equation}\label{last:radii19}
 \begin{array}{c|rrrr}
 r&0.75&0.70&0.65&0.60\\ \midrule
 a&0.84&0.86&0.88&0.90\\
 c'&0.337&0.314&0.288&0.259\\
 V_r&1.960&1.622&1.368&1.166\\
 A_r&1.12&1.00&0.93&0.87\\
 R_r&16/9&1.92&2.067&2.18
 \end{array}
\end{equation}
For each column of \eqref{last:radii19} we have $L(v)\ge a\log(1/v)+c'$ by
the proof of \eqref{tangL} with the respective splitting points
$0.36,0.30,0.26,0.22$. By the differentiation in \eqref{sum:e3723},
$a\log(V_r/(2y))\ge A_r(1.199-U)$ at $q=r$. In the derivative test use $y\le
V_r/2$ and $Q_*=0.955$ in the rational factor.

Use $d_0=\min(D,1.002-D)$, $b=2e-d$, $\sigma=a(1+\rho)$, and $b_1=\sigma$ in
the first two columns, $b_1=a$ in the others. Put
\begin{equation}\label{last:weights19}
\begin{aligned}
 l&=a\big(\log(g/V_r)+(1+\rho)b+P'-0.0072\big)+c'
             +A_r(1.199-U)+b_1(d-D),\\
 J_1&=\sigma+0.211a-0.12a(b+0.27),\qquad
 J_2=0.76\sigma-0.24a(1+b),\qquad k=(R_r-U)/M.
\end{aligned}
\end{equation}
Use \eqref{last:weights19} in \eqref{test20} with $a$ in place of $0.94$.
Take $(\mu,c)$ from \eqref{sum:e3762} and the six columns of $s,\nu,\theta$
at each radius from \eqref{sum:e3767}, changing only $\nu$ at $0.70$ to
$0.87$ in the first two columns and $\nu$ at $0.65$ to $0.85$ in the second.

To verify \eqref{test20}, check both endpoints in $U$ and $D$. Use $U=1.112$
and the respective upper bounds $1.200,1.187,1.174,1.149,1.125,1.113$. At
either endpoint in $D$ write $h=(d-d_-)(k(d_-)-k(d))/4$. With $E,A,H$ as in
\eqref{sum:e3744}, subtract $h$ from the left side in \eqref{test20} and add
$h$ to $Hd_0$ in columns 3--6 of \eqref{last:center19}. The resulting left
side exceeds both terms in the maximum, with $e$ for the outside factor in
the second. For example, take $r=0.75$, $d=0.535$, $D=0.501$, $U=1.187$.
Then $1.737<k<1.738$, $A=0.97312$, $1.642<l<1.646$, $h<0.002$. The left side
after subtraction exceeds $0.286$, while the two terms are below
$0.274,0.007$. The correction \eqref{sum:chord} justifies interpolation
between the endpoints. We may therefore take the weights
\begin{equation}\label{last:v19}
                 1,\quad 0.940,\quad 0.873,\quad 0.784
\end{equation}
in the order of \eqref{last:radii19}. Each entry in \eqref{last:v19} is at
most $r^2R_r$, as required by \eqref{wtest}.

\par\medskip
\noindent\textbf{Step 5: The initial weight.}\enspace
For $q_i\le r$ we use $(D+0.02861)\chi(T_i)\ge K b'$ as in
\eqref{sum:e3800}. We use the following constants.
\begin{equation}\label{last:e398}
 \begin{array}{c|ccc|ccc}
 &\multicolumn{3}{c|}{l}&\multicolumn{3}{c}{K}\\
 d\backslash r&0.50&0.55&0.60&0.50&0.55&0.60\\ \midrule
 0.565&2.336&2.200&2.061&1.47&1.31&1.14\\
 0.535&2.373&2.237&2.098&1.49&1.33&1.16\\
 \le0.501&2.414&2.278&2.139&1.55&1.39&1.22
 \end{array}
\end{equation}
For \eqref{last:e398}, use $V<0.86,1,1.166$ respectively. Use
$0.90(\log(g/V)+(1+\rho)b+P)+0.259$ with $\rho$ from \eqref{last:rho19}. For
columns 4--6 of \eqref{last:center19}, the hypothesis $D_0\le0.501$ allows
us to reuse the third row of \eqref{last:e398}. For $k=K/(D+0.02861)$ the
comparison becomes
\begin{equation}\label{last:e408}
 0.90l-0.493-K\ge
   \frac{((1.110+k)d_0+1.376-0.80k)_+^2}{2(1.953+k)} .
\end{equation}
Use $(D,d_0)=(0.565,0.467),(0.535,0.501),(0.501,0.501)$ respectively as
upper bounds in \eqref{last:e408}. By the interpolation argument for
\eqref{sum:e3821}, on the two intervals in $y=q_i^2$ with endpoints
$0.25,0.3025,0.36$ we can therefore use
\begin{equation}\label{last:e413}
       K(y)=K(0.50)-3.38(y-0.25),\qquad K(y)=K(0.55)-3.25(y-0.3025) .
\end{equation}
Use \eqref{last:e413} and take $\alpha=0.755,0.63,0.49$ in \eqref{lowbase}
on the successive intervals for $q_i$ ending at $0.50,0.55,0.60$. We obtain
the bounds in \eqref{last:initial19}. In columns 1--3 of
\eqref{last:initial19} use $U\ge1.16$ for $Q_*\le0.935$ and otherwise
decrease $v_0$ by $0.018$, using $U\ge1.112$. In columns 4--6 of
\eqref{last:initial19} use $U\ge1.112$ throughout.
\begin{equation}\label{last:initial19}
 \begin{array}{c|rrrrrr}
 d&0.565&0.535&0.501&0.480&0.455&0.430\\ \midrule
 \mu_0>&0.691&0.641&0.603&0.554&0.512&0.481\\
 w>&0.509&0.489&0.469&0.441&0.419&0.403\\
 v_0&0.734&0.718&0.706&0.670&0.645&0.633
 \end{array}
\end{equation}
In \eqref{last:initial19}, $\mu_0=M/(D+0.02861)$ and $w=\mu_0\exp(-D+0.23)$
increase between knots. For the check up to $0.50$ use $n=19$ in
\eqref{sum:e3827}. For $q_i>0.50$ bound the reciprocal in \eqref{sum:e3832}
by its tangents at $0.275,0.33$.

\par\medskip
\noindent\textbf{Step 6: Comparison of the sums.}\enspace
At $0.60,0.65,0.70,0.75$, respectively, we have
\begin{equation}\label{last:e429}
                S(r)>0.732,\ 0.692,\ 0.644,\ 0.589
\end{equation}
by \eqref{sum:e3851} with the four costs increased by
\begin{equation}\label{last:e433}
 2.22(1.39/19-1.44/20),\quad 2.42(1.39/19-1.44/20),\quad
 2.63(1.36/19-1.37/20),\quad 2.79(1.32/19-1.37/20).
\end{equation}
Combining \eqref{last:e429}, with the corrections \eqref{last:e433} already
included, and the weights \eqref{last:v19} shows that the lower sum in
\eqref{lowbase} exceeds $0.7139+0.1948v_0$. Upper bounds from $C(U+M)-P_0$
in \eqref{savings19} are
\begin{equation}\label{last:upper19}
 \begin{array}{c|rrrrrr}
 d&0.565&0.535&0.501&0.480&0.455&0.430\\ \midrule
 \text{upper bound}&0.855&0.852&0.848&0.838&0.828&0.831
 \end{array}
\end{equation}
by convexity in $D$ as in \eqref{sum:e2141}, using \eqref{last:e353} and
taking the least allowed $Q_*$ and $0.955$ in each column. For $Q_*\ge0.935$
the first three bounds can all be replaced by $0.845$. Substituting
\eqref{last:initial19} into $0.7139+0.1948v_0$ gives a value strictly larger
than the corresponding upper bound in \eqref{last:upper19}, even after the
adjustment for $Q_*\ge0.935$. Hence $D\le0.405$.

\subsection{The reduction to a small deficit for \texorpdfstring{$n=19$}{n=19}}\label{end19}

Use $D\le0.405$ from \sect{weighted19}. The column for $d=0.430$ in
\eqref{last:center19} gives $Q\ge0.955$. For $d\le0.405$ take $e=d$. As in
\eqref{sum:small20}, take $B_0=0.83$, $\Lambda=0.44$, $B=0.47$, $L=0$ in
\eqref{uprimea}, now with $H=1.39$. With only the correction $-\log(1-z)$
the following values give $Q\ge Q_*$ in the successive columns by
\eqref{critQ}.
\begin{equation}\label{last:small19}
 \begin{array}{c|rrrrrrrr}
 d&0.405&0.37&0.34&0.30&0.255&0.21&0.15&0.08\\ \midrule
 g&5.75&6.38&6.95&7.80&8.84&10.02&11.85&14.25\\
 \rho&0.20&0.19&0.17&0.15&0.115&0.09&0&0\\
 z&&0.096&0.092&0.084&0.075&0.064&0.046&0.021\\
 a_*&&0.396&0.425&0.468&0.517&0.574&0.653&0.765\\
 K&&0.300&0.276&0.246&0.217&0.191&0.162&0.135\\
 Q_*&0.955&0.963&0.971&0.980&0.987&0.993&0.997&0.999
 \end{array}
\end{equation}
In each column $j\ge2$ of \eqref{last:small19} take $Q_1$ equal to the value
of $Q_*$ in column $j-1$. In the last seven columns $\exp(-2y_*/g)>\tanh d$.
For the upper bound $B_0$ use the three ranges in the proof of
\eqref{sum:quadratic}, using $0.1995+2.565q_i^2$ in the middle interval.

\par\medskip
\noindent\textbf{Step 1: From $0.405$ to $0.21$.}\enspace
Use $W_0=4.70$ in \eqref{stripinverse}. By \eqref{cap2} with $d=0.405$,
$g=5.75$, $\nu=0.69$ and the first tangent of \eqref{tangL}, taking
$\omega=2\cdot0.94$, we have $19\max_{1\le i\le n-1}x_i\le1.25$. Indeed at $0.60,0.90$ use
$V<1.07,3.60$ respectively, giving $d_i>0.81,0.05$. Below $0.60$ use
\eqref{smallcap}, and above $0.90$ use \eqref{weight}.

Take the values of $k,s,\theta$ and the lower bounds for $M/(D+0.02861)$
from \eqref{sum:e3887}. Keep also $U=Q_*^{-2}$, $M=(0.65^{-2}-U)/k$, where
$k$ is linear between the tabulated values. Take $q_0=Q_*-0.0091$. The
argument for the right endpoint uses
\begin{equation}\label{last:e466}
           \frac{0.20M\exp(-9.4/\gamma)}{b'}>\frac{2\cdot0.0091}{q_0^3}.
\end{equation}
To verify \eqref{last:e466} in the first column of \eqref{last:small19}, for
$u\ge0.10$ use $b'\le D+0.02861-0.0395$, hence $M/b'>0.56$, and with
$u\le0.10$ use $\gamma>7$ by \eqref{entropyexp}. Elsewhere $b'\le D+0.02861$
and $\gamma\ge g$ suffice.

In \eqref{test20} at $r=0.65$ use $\nu=0.83$, $\mu=0.16$, $c=0.547$. This
time retain the correction \eqref{add24} with $\lambda=0.37$, $N=0.251$. In
the proof of \eqref{add24} the monotonicity after division by $\exp x$ holds
since $J+1>2e+0.41$. The five values of $P$ may be taken to be
\begin{equation}\label{last:e472}
                   0.089,\ 0.084,\ 0.079,\ 0.072,\ 0.061.
\end{equation}
With \eqref{last:e472}, in \eqref{test20} use $J_1=\sigma+0.236$,
$J_2=0.72\sigma$, $d_0=D$, $l=l_0+0.94(d-D)$ with
\begin{equation}\label{last:e476}
      l_0=2.178,\ 2.227,\ 2.263,\ 2.315,\ 2.365 .
\end{equation}
To verify \eqref{last:e476}, use $V(0.65)<1.225$ and
$l_0\le0.94(\log(g/1.225)+(1+\rho)d+P)+0.185$. Apply \eqref{sum:chord} to
$kD$ on both sides of \eqref{test20}. For instance, for $d=0.405$, $D=0.37$
the corrected left side exceeds $0.16$ and the right side is below $0.08$.

\par\medskip
\noindent\textbf{Step 2: Curvature and the sums.}\enspace
Here $1.496<B<1.497$, $H<1.80$, $v/z<0.521$, $v/y<0.348$ in
\eqref{curvature}. The two bounds obtained from \eqref{sum:e3609} and
\eqref{sum:e3614} are at most $1.54+0.51y$ and $2.09$ through $y=1.8$, and
$1.65+0.521y$ and $2.40$ throughout. On successive intervals ending at
$y=1.2,1.45,1.8$ take $\eta_1\ge1.36,1.55,1.75$ respectively, and
$w\ge0.46,0.33,0.20$. Thus $(1+w)\eta_1+(1-w)/\sqrt{1+y^2}$ suffices.
Through $y=2.35$ use $0.80y+0.59+z/1.80$ as a lower bound for $A$. In the
second half up to $3\pi/4$ use $w\ge-0.69x$ with $x=z-\pi/2$ and $1/(H\sin
z)\ge0.555+0.277x^2$. Thus
\begin{equation}\label{last:e483}
           A/z\ge2.05-0.650x+0.277x^2\ge1.98-0.373x .
\end{equation}
Compare the affine lower bound in \eqref{last:e483} with
$1.65/(1.57+x)+0.780$ at the endpoints. Beyond $3\pi/4$ use $1/(H\sin
z)>0.96$.

By \eqref{insert33} we may use the weights $0.672,0.78,0.89,1$ at
$0.50,0.55,0.60,0.65$ respectively. In the order of the four radii we have
$S(r)>0.790,0.770,0.750,0.720$, respectively, by \eqref{sum:e3918} with
$0.0658$ replacing $0.064$ since $1.25/19<0.0658$. At $0.50$ take $V<0.78$,
$l=2.59$ and $K=1.80$ in \eqref{sum:e3814} with the correction
\eqref{last:e472}. With $\mu_0>0.359$, $w>0.365$ the cubic comparison
\eqref{sum:e3827} with $\alpha=0.80$, $n=19$ gives $v_0=0.60$. Thus the
lower sum exceeds
\begin{equation}\label{last:e489}
        0.60\cdot0.934+0.072\cdot0.790+0.108\cdot0.770+0.11(0.750+0.720)>0.861 .
\end{equation}
The upper bound $(18/19)\exp(-D)(U+M)$ is less than $0.860$ at both
endpoints of each interval in \eqref{sum:e3887} with $Q_*$ from
\eqref{last:small19}. Convexity in $D$ gives the bound throughout each
interval, contradicting \eqref{last:e489}. Hence $D\le0.21$.

\par\medskip
\noindent\textbf{Step 3: From $D\le0.21$ to $D<0.022$.}\enspace
At $d=0.21,0.15,0.08$ use $h=Q_*-0.001$ and $W_0=8.20$. The proof of
\eqref{rad:logconv} applies since $w<0$ implies $y>4.10$. In \eqref{cap2}
take the first tangent of \eqref{tangL} with $\nu=0.77$ from
$0.45,0.43,0.40$, respectively, up to $0.70$. From $0.70$ to $h$ take
$\nu=0.54$ and $L(v)\ge 0.70\log(1/v)+0.435$ by the proof of \eqref{tangL}
with splitting point $0.68$. Take $\omega=2.20,2,2$ respectively before
multiplication by the slope of the tangent. The first is allowed since
\begin{equation}\label{last:e496}
 J(1-\exp(-0.42))+0.42\exp(-0.42)>10.02R(\exp(0.042)-1)
\end{equation}
in \eqref{sum:e1761}. Thus \eqref{last:e496} verifies the choice
$\omega=2.20$. We use $V(0.40)<0.54$, $V(0.43)<0.59$, $V(0.45)<0.62$ and
$V(0.70)<1.30$. The inequality $E_{8.20}(5.36)<0.001$ gives $V(h)<10.72$.
Below the starting points use $x_i\le0.084q_i$. We get
\begin{equation}\label{last:e500}
        19x_i\le\kappa\quad(q_i\le h),\qquad \kappa=0.892,0.86,0.80 ,
\end{equation}
respectively. At $h$, for example, the three lower bounds on $d_i$ exceed
$0.132,0.20,0.30$ respectively. For $q_i>h$ use $19x_i\le h^{-2}t_i$.
Together with \eqref{last:e500}, the counting argument in \eqref{sum:count}
gives
\begin{equation}\label{last:count19}
              1-\exp(-D)\le \frac{19(1-h^2)}{18(1-\kappa h^2)}.
\end{equation}
Starting with $D\le0.21$, take $Q_*$ from the last three columns of
\eqref{last:small19}. The pairs $(h,\kappa)$ in \eqref{last:count19} are
$(0.992,0.892)$, $(0.996,0.86)$ and $(0.998,0.80)$, in that order.
For $d=0.15,0.08,0.022$, respectively, the right-hand side of
\eqref{last:count19} is less than $0.13764,0.05739,0.02076$.
Each number is less than the corresponding $d-d^2/2\le1-e^{-d}$.
Thus $D<0.15$, then $D<0.08$, and finally $D<0.022$.
Using the last pair directly in \eqref{last:count19} and
\eqref{last:deficit} gives
\[
 E\le18(1-e^{-D})<18\cdot0.02076<2/5 .\qquad\square
\]

\section{\texorpdfstring{$n=18$}{n=18}}\label{manual:eighteen}

\noindent\textit{Proof of Proposition~\ref{intro:concentration}(i) for $n=18$.}
By \eqref{last:deficit} it suffices to prove $17(1-e^{-D})<2/5$. We first
bound $D$ and $D_0$ in \sect{cap18}. The new ingredient is \eqref{up18},
which relates the unweighted second moment of the critical points to the
second moment with weights $\lambda_i$. We prove \eqref{up18} in
\sect{recenter18} and use it to estimate the boundary derivative in
\sect{steps18}. The weighted comparison in \sect{weighted18} reduces the
problem to $D\le0.405$. We complete the proof in \sect{end18}.

\subsection{Integration and radial comparison for \texorpdfstring{$n=18$}{n=18}}\label{cap18}

Our first goal is to prove $x_i\le0.086$, the hypothesis needed for
\eqref{sum:lower20}.

\par\medskip
\noindent\textbf{Step 1: An initial bound.}\enspace
We have $18\max_{1\le i\le n-1}x_i<1.70$. For $Q=q_i\le0.770$ use the maximization in
Lemma~\ref{abscap} through $t=0.327$, since
$0.327(4-6\cdot0.327+3\cdot0.327^2)>0.770$. This gives $x_i<0.094$. Above
$0.770$ use \eqref{weight}.

To adjust \eqref{sum:upper20} to $n=18$, multiply the values of $\rho$ in
\eqref{sum:e2318} by $18/24$. Thus the five successive positive coefficients
can be bounded above by
\begin{equation}\label{last:cost18}
           1.568,\quad1.671,\quad1.723,\quad1.823,\quad1.896 .
\end{equation}
For $H\ge18\max_{1\le i\le n-1}x_i$ the cost in \eqref{last:cost18} after multiplication by
$18$ is at most
\begin{equation}\label{last:LH}
                     L_H=\min(0.710,0.1715H+0.441)
\end{equation}
by integrating $1/y$ over the five intervals used in \eqref{last:cost19}.
For the second bound use $H$ up to $x=0.75$ and $1/y$ thereafter.

For $x=\xi\le0.50$, combine the upper bounds for $\int QE$ used to prove
\eqref{jengain} and \eqref{anglebound}, with weights $0.90$ and $0.10$,
respectively. For \eqref{anglebound} include the refinement in
\sect{hand:feedback}. Combining the integrals before absorbing the error
leaves $C_2$ unchanged in \eqref{cut:joint} and multiplies both
$(1-\rho)C_1D_1XJ/e_h(0)$ and $\rho(1+c_3)$ by $0.90$. Thus the choices of
$\rho$ in \eqref{sum:e3402} remain admissible since $0.90\cdot0.095<0.086$.

For the intervals ending at $r=0.20,0.30,0.40$ use the constant lower bounds
$0.989,0.980,0.960$, respectively. Indeed bound $R_0/(1+\ell)$ by
$0.24x^2,0.24x^2,0.241x^2$ and the entire tail by
$0.28\cdot0.04/2,0.35\cdot0.05/2,0.43\cdot0.07/2$, respectively, as in
Sections~\ref{steps31} and~\ref{avgangle}. Retain the means from $r=0.40$
onwards through $x=0.50$, since the means in \eqref{sum:lower20} already
include the full tail.

For $0.50\le x\le2/3$ take $0.904$ times the chord of $J_1$ in $y$, with
endpoint values $0.838,0.670$, and subtract $2.79X_{\sqrt y}$ by
\eqref{hand:cutbound}. The mean before subtraction exceeds $0.6816$. Using
the chord in place of the means in \eqref{sum:lower20} costs less than
$0.031$ in the integral and the first three changes cost less than $0.001$.
The coefficients through $x=0.50$ in \eqref{sum:lower20}, together with the
coefficients up to $r=0.40$, give an integrated cost at most $0.752H$ before
the change of weights. Hence the cost through $2/3$ is at most
\begin{equation}\label{last:weightedcost}
       [0.90\cdot0.752+0.10(0.16\cdot3+0.222\cdot2.79)+0.204\cdot2.79]H<1.36H .
\end{equation}
The sum of lengths times square roots of rates from $y=0.16$ exceeds $0.69$,
using the rate $0.74$ on the new chord. There are at most $27$ pieces and
$0.69^2\cdot18/54>0.14$. Combining the gain with \eqref{last:LH} and
\eqref{last:weightedcost} gives
\begin{equation}\label{last:integral18}
       17e^{-D}>0.628\cdot18-1.36\cdot1.70-0.710+0.14>8.42.
\end{equation}

\par\medskip
\noindent\textbf{Step 2: The radial obstruction.}\enspace
If $x_i>0.086$, then $0.741<Q=q_i<0.804$ by \eqref{cut:capB} and
\eqref{weight}. Since $t_i\le1$, \eqref{last:integral18} gives
$\frac1{16}\sum_{1\le j\le 17,\, j\ne i}t_j>(8.42-1)/16>e^{-0.77}$. Starting at $0.741$, we
obtain
\begin{equation}\label{last:radial18}
 \begin{array}{c|cccc}
 Q_0&d_i<&P<&|G(0)|<&h\\ \midrule
 0.758&0.164&0.181&0.80&0.110\\
 0.767&0.118&0.132&0.72&0.160\\
 0.775&0.094&0.106&0.645&0.214\\
 0.784&0.073&0.084&0.566&0.274\\
 0.795&0.050&0.061&0.47&0.360\\
 0.804&0.023&0.034&0.30&0.460
 \end{array}
\end{equation}
For each row of \eqref{last:radial18} let $q$ be the lower endpoint and use
$d_i<-\log(1.548q^2)$,
$P\le[1-\exp(-(\sqrt{d_i}+\sqrt{0.77})^2)]^8$ and \eqref{doublezero} with
$N\le18$ and $k=2$. In \eqref{sum:radial} we have $1.48<A<1.70$,
$XV/A>1.63$, $(A+1-u)/(1+Q)<1.44$ and $W/A<0.68$. Hence we may replace $a$
by $A$. Use the completed square \eqref{last:square19} with $x_0=0.086$.
Substitution gives
\begin{equation}\label{last:floor18}
       2+h-m_0X_*^2-2Bx_0>0.004,\qquad
       h-m_0-B^2x_0^2/m_0>-0.01 .
\end{equation}
By \eqref{last:floor18}, the right side of \eqref{last:square19} exceeds
$0.004-0.01/4>0$ since $X>2$. This contradicts \eqref{sum:e641}, so $\max_{1\le i\le n-1}x_i\le0.086$.

\par\medskip
\noindent\textbf{Step 3: A second pass.}\enspace
We can now use \eqref{sum:lower20} and \eqref{sum:upper20} with $L_H$ given
by \eqref{last:LH}. The gain between jumps exceeds $0.13$ by
$0.65^2\cdot18/58>0.13$. Thus
\begin{equation}\label{u18}
           17e^{-D}>0.6608\cdot18-1.292H-L_H+0.13.
\end{equation}
Taking $H=1.548$ in \eqref{u18} shows that the mean of $t_j$ for $j\ne i$
exceeds $\exp(-0.656)$. Suppose $x_i>0.084$. Then $0.736<Q<0.814$ by the
maximization through $t=0.296$ and \eqref{weight}. Take $x_0=0.084$,
starting at $0.736$, and replace $1.548,0.77$ in the formulas for $d_i$ and
$P$ used in \eqref{last:radial18} by $1.512,0.656$.
\begin{equation}\label{last:radial18b}
 \begin{array}{c|cccc}
 Q_0&d_i<&P<&|G(0)|<&h\\ \midrule
 0.753&0.201&0.162&0.770&0.129\\
 0.763&0.155&0.120&0.688&0.184\\
 0.770&0.129&0.097&0.622&0.233\\
 0.777&0.111&0.082&0.565&0.274\\
 0.784&0.092&0.067&0.505&0.327\\
 0.792&0.075&0.054&0.444&0.384\\
 0.805&0.054&0.039&0.350&0.480\\
 0.814&0.022&0.018&0.170&0.600
 \end{array}
\end{equation}
For the rows of \eqref{last:radial18b} we have $1.45<A<1.72$, $XV/A>1.54$,
$(A+1-u)/(1+Q)<1.46$ and $W/A<0.69$. Both $2+h-m_0X_*^2-2Bx_0$ and
$h-m_0-B^2x_0^2/m_0$ in \eqref{last:square19} are positive in all eight
rows. Consequently $\max_{1\le i\le n-1}x_i\le0.084$ and \eqref{u18} gives $a_0>0.551$,
$D<0.596$.

\par\medskip
\noindent\textbf{Step 4: An entropy saving at the upper end.}\enspace
Use $f$ from \eqref{sum:entropy}. Since $f(t)\ge0.56t+0.161$,
\begin{equation}\label{last:tangent18}
 f(t_i)\ge18x_i\max(q_i^2,0.341)
\end{equation}
by minimizing as in \eqref{last:tangent19}, with $18,0.161$ in place of
$19,0.1623$. Thus through $x=0.50$ we may use the lower sum
$0.341+0.0409\cdot0.880$ before costs, removing from the last mean $0.900$
at most $0.0172$ in length with $g\le0.946$. Hence, using
\eqref{last:tangent18} and the remaining intervals of \eqref{sum:lower20}
and \eqref{sum:upper20}, we have the lower bound $0.6749$ before costs. The
cost through $x=2/3$ after multiplication by $18$ is at most $0.973H$. The
remaining sum of lengths times the square roots of the rates exceeds
$0.572$, with at most $26$ pieces, so we gain $0.113$.

In \eqref{sum:upper20} we can reduce the cost from $L_H$ in \eqref{last:LH}
to
\begin{equation}\label{last:LHprime}
           L'_H=\min(0.710,0.1715H+0.441,0.663)
\end{equation}
if $a_0\le0.60$. Indeed, if all $t_i\le0.93$ then $18 X_{\sqrt y}\le0.93/y$
and $0.710\cdot0.93<0.663$. Otherwise there is a $t_i>0.93$, necessarily
with $q_i^2>0.341$, so the contribution $f(t_i)-t_i$ has not yet been used.
It exceeds $(0.93\log(1.55)-0.33)/2>0.038$. The unused contribution
$f(t_i)-t_i$ therefore pays for the reduction from \eqref{last:LH} to
\eqref{last:LHprime} for $H\le1.512$, since $L_{1.512}<0.701$. We have
proved for $18\max_{1\le i\le n-1}x_i\le H\le1.512$, $a_0\le0.60$,
\begin{equation}\label{u18a}
        17e^{-D_0}>0.6749\cdot18-0.973H-L'_H+0.113 .
\end{equation}
For $a_0\le0.60$, substitute $H=1.512$ into \eqref{u18a} to get $D_0<0.519$.
For $a_0>0.60$ we have $D_0\le D=-\log a_0<0.519$ directly.

\subsection{Recentering after a change of weights}\label{recenter18}
The factor $e^{d_i}$ in \eqref{sum:moment} allows us to improve the bound
$u'\ge ue^{-D}$ in \eqref{uprime}. For every $n$ we claim
\begin{equation}\label{up18}
  u'=\frac{1}{n-1}\sum_{i\in I}|\beta_i|^2
       \ge u\exp(\arctanh u-D).
\end{equation}
Suppose $u>0$ and use the new probability weights
$\mu_i=\lambda_i|\beta_i|^2/u$. Choose $w\in\D$ so that
\begin{equation}\label{last:recenter}
 h_i=\frac{\beta_i-w}{1-\bar w\beta_i},\qquad \sum_{i\in I}\mu_i h_i=0,
\end{equation}
by the construction in \eqref{cut:centered}, omitting terms of weight zero.
The two identities $\sum_{i\in I}\lambda_i\beta_i=0$ and $\sum_{i\in I}\mu_i
h_i=0$ in \eqref{cut:centered} and \eqref{last:recenter} give
\begin{equation}\label{last:cancel}
 u=\sum_{i\in I}\lambda_i\beta_i(\bar\beta_i-\bar w)
   =\sum_{i\in I}\lambda_i\beta_i\bar h_i
       -w\sum_{i\in I}\lambda_i|\beta_i|^2\bar h_i
   =\sum_{i\in I}\lambda_i\beta_i\bar h_i .
\end{equation}
By \eqref{last:cancel} and Cauchy--Schwarz,
\[
 u^2=\left|\sum_{i\in I}\lambda_i\beta_i\bar h_i\right|^2
 \le\sum_{i\in I}\lambda_i|\beta_i|^2|h_i|^2
 =u\sum_{i\in I}\mu_i|h_i|^2.
\]
Thus $\sum_{i\in I}\mu_i|h_i|^2\ge u$. Rotate the new coordinates so that
the marked boundary point is fixed. The rotation preserves the moduli and
the zero mean in \eqref{last:recenter}. Since \eqref{dist} holds separately
for each index, Lemma~\ref{center} and \eqref{rad:entropy} apply to the
weights $\mu_i$ in the new coordinates. We obtain
\begin{equation}\label{last:mean18}
 \sum_{i\in I}\mu_i d_i\ge\arctanh\left(\sum_{i\in I}\mu_i|h_i|^2\right)\ge\arctanh u.
\end{equation}
The identity $\lambda_i=e^{D-d_i}/(n-1)$ now gives
\[
 u'=ue^{-D}\sum_{i\in I}\mu_i e^{d_i}
 \ge ue^{-D}\exp\left(\sum_{i\in I}\mu_i d_i\right)
 \ge u\exp(\arctanh u-D),
\]
where the two inequalities follow from Jensen's inequality and
\eqref{last:mean18}. This proves \eqref{up18}. For $u=0$ the right side of
\eqref{up18} vanishes.

\subsection{The boundary estimate for \texorpdfstring{$n=18$}{n=18}}\label{steps18}

Use $d=0.596$, $e=0.519$, $H=1.512$ by \eqref{u18} and \eqref{u18a}. Use
\eqref{sum:e2938} with $18,17,1.152$ in place of $22,21,1.140$ and keep
$b_2=0.44$. In particular in \eqref{entropyexp} we have $A>4.145$,
$1.119<J<1.122$. Take
\begin{equation}\label{last:first18}
  g=3.68,\quad W_0=3.02,\quad K=0.521,\qquad
  \rho=0.425,\quad\omega=2.58,\quad \lambda=0.45
\end{equation}
by the tests \eqref{sum:e1761} and \eqref{sum:e2439} for \eqref{entropyexp}
and \eqref{add24}.

\par\medskip
\noindent\textbf{Step 1: The cost at individual critical points.}\enspace
In \eqref{jmean} we can use $j=0$ and $C_1=2.86,1.94,1.74$ for
$1-Q\le0.40,0.20,0.14$, respectively, with $g=3.68$ from
\eqref{last:first18}.

First let $x=|\beta_i|^2\le0.23$. Use \eqref{retainprod} with $G<0.130$ and
$e^D/17<0.107$. The bracket is at least $0.771+0.107x$. Here
\begin{equation}\label{last:power18}
 L(r)\ge17\arctanh\left(0.354\,\frac{1-r^2}{1+r^2}\right)
              \ge3.82+1.90(1-r^2/0.23).
\end{equation}
At $r=t\sqrt x$ the product of $0.771+0.107x$ and the right side of
\eqref{last:power18} exceeds $3.03+1.37(1-t^2)$ by comparison at $x=0,0.23$.
Integrating along $z=t\beta_i$ and using \eqref{last:series} gives
\begin{equation}\label{last:small18}
                   |Y(\beta_i)|\le18xe^{-4.40}\cdot0.85<0.189x .
\end{equation}
Substituting \eqref{last:small18} into the formula for $c$ in
\eqref{eq:boundary-terms} proves \eqref{sum:individual} for $x\le0.23$.

For $x>0.23$ set $y=-3.68\log(x)/2<2.71$. We may take $e=E_{3.02}(y)$ as an
upper bound on $|Y(\beta_i)|$. On $[0,1]$ use $(3.02/\pi)\sin(\pi
y/3.02)\ge0.80y$, and $(\exp(2y/3.68)-1)e^{-y}\le2y\exp(-0.70y)/3.68$
through $1.50$. In the polynomial test \eqref{sum:e2976} take
\begin{equation}\label{last:UV}
        U=1+1.80y+1.30y^2+0.56y^3,\quad
        V=1+1.50y+0.805y^2+0.25y^3 .
\end{equation}
After substitution of \eqref{last:UV} the coefficients of $y^j$ with $j\ge4$
are all positive. In the first column the coefficients of $1,y,y^2,y^3$ are
also positive, while the other cubics are bounded below by
\begin{equation}\label{last:e657}
         1.24+0.72y-1.05y^2,\qquad
         1.28+0.78y-1.33y^2-0.45y^3
\end{equation}
respectively. Both lower bounds in \eqref{last:e657} are concave and
positive at $0$ and $1$. For $1\le y\le1.50$ use $e<0.175$ and
$2y\exp(-0.70y)/(1+0.635y)<0.61$.

Finally on $[1.50,2.71]$ we have $e<0.096$ and
\begin{equation}\label{last:strip18}
                  (\exp(2y/3.68)-1)e<0.167 .
\end{equation}
For \eqref{last:strip18} compare at the two endpoints by logarithmic
convexity. Indeed with $B=3.02/\pi$, $w=\sin(y/B)$, the second derivative of
the logarithm is at least
\begin{equation}\label{last:e668}
                  \frac{(B+B^{-1})w}{(1+B^2w^2)^{3/2}}-y^{-2}>0
\end{equation}
since the first term in \eqref{last:e668} takes its minimum on $[0.31,1]$ at
an endpoint. This proves \eqref{sum:individual} for $x>0.23$ with the
asserted values of $C_1$.

\par\medskip
\noindent\textbf{Step 2: A convex comparison for the center.}\enspace
We use \eqref{up18} to reduce the comparison for the center to a convex
inequality in $u$. Let $D\le d$, $D_0\le e\le d$, $b=2e-d\ge0$. Use $h=\tanh
R$ from \eqref{sum:e2938}. Take
\begin{equation}\label{last:param18}
 P\le (n-1)\arctanh(e^{-2e}h),\quad c_0\le (n-1)e^{-2e}h/3,
 \quad C_2\ge e^{-4e},
\end{equation}
with $P,c_0>0$. Let $J$ be an upper bound for the logarithmic loss in
\eqref{entropyexp}. Put
\begin{equation}\label{last:functions}
\begin{aligned}
 G_1(u)&=b(1-u)+u\arctanh u+\tfrac12\log(1-u^2),\\
 V(u)&=0.456\left(\frac{(1-u)^2}{(1+u)^2}-C_2\right),\qquad
 h_1(u)=u\exp(\arctanh u),\\
 L(u)&=(P+c_0 V(u))\exp G_1(u)
               +(1+u)(G_1(u)-\log(1+u)+V(u)-J).
\end{aligned}
\end{equation}
For $A,\Lambda$ satisfying \eqref{flex19}, the expression for $z$ in
\eqref{sum:center} gives
\begin{equation}\label{last:z18}
 e^d(1-z(d))=\left(1-\Lambda\frac{n-H}{n-1}\right)\exp d+\frac{\Lambda}{Q_1^2}.
\end{equation}
With \eqref{last:param18}, \eqref{last:functions} and \eqref{last:z18}, a
sufficient condition for $a\ge a_*$ is
\begin{equation}\label{cen18}
                L(u)\ge nRa_*(e^d(1-z(d))-A h_1(u)).
\end{equation}
By \eqref{cut:entropy} we have $x\ge G_1(u)-\log(1+u)$ in
\eqref{entropyexp}. In the proof of \eqref{add24} retain $(P+c_0 V)\exp
x+x+V-J$ as a lower bound for $\gamma R$. By \eqref{up18}, $e^Du'\ge
h_1(u)$. Since $\Lambda(n-H)\le n-1$, the right side of \eqref{last:z18}
increases with $d$. Substitution in \eqref{jmean}, using \eqref{sum:e3043},
gives
\begin{equation}\label{last:joint18}
 \frac M{n\sigma}\le\frac{e^d(1-z(d))-Ah_1(u)}{1+u},
                  \qquad \gamma R(1+u)\ge L(u) .
\end{equation}
The two inequalities in \eqref{last:joint18} imply the assertion under
\eqref{cen18}, since $a=\gamma\sigma/M$.

In the applications below, $u<1/2$, $b\le0.51$ and $P+c_0 V>4.05$. We have
\begin{equation}\label{last:convexity18}
                         L''>3,\qquad h_1''\ge2.
\end{equation}
To prove \eqref{last:convexity18}, note that $G_1'=\arctanh u-b$,
$G_1''\ge1$, $G_1\ge0$ and $V''\ge-3V'>0$. In the second derivative of
$(P+c_0V)e^{G_1}$, the sum $V''+2V'G_1'$ is nonnegative because
$2G_1'\le2\arctanh(1/2)<3$. Thus the first term in $L$ has second derivative
at least $4.05$. For the second term, $((1+u)V)''\ge0$ and
$(1+u)G_1''\ge1/(1+u)$ give the lower bound $2G_1'\ge-2b$. Hence
$L''\ge4.05-2b>3$. Differentiating $h_1(u)=u\exp(\arctanh u)$ twice gives
$h_1''\ge2$.

Let $F$ denote the left side of \eqref{cen18} minus the right side. By
\eqref{last:convexity18} we have $F''\ge3+2nRa_*A$. Integrating twice and
minimizing the resulting quadratic in $u-v$ gives, for $0\le v\le1/2$,
\begin{equation}\label{tacen18}
                 F(u)\ge F(v)-\frac{F'(v)^2}{2(3+2nRa_*A)} .
\end{equation}

\par\medskip
\noindent\textbf{Step 3: Successive comparisons.}\enspace
First $Q\ge0.60$. Indeed at $0.70,0.80,0.90,0.95$ we have
$S(r)>0.60,0.38,0.19,0.09$ respectively by \eqref{sum:lower20} and
\eqref{sum:upper20} with the costs in \eqref{last:cost18}. For $Q<0.60$ use
$y=1.43,0.90,0.65,0.55$ in \eqref{gain}, giving $T_i>0.61,0.94,1.20,1.35$
for $q_i>r$. Subtracting consecutive lower bounds for $S(r)$ gives
\[
 Z\av T>0.22\cdot0.49\cdot0.61+0.19\cdot0.64\cdot0.94
            +0.10\cdot0.81\cdot1.20+0.09\cdot0.95^2\cdot1.35>0.38,
\]
contradicting $Z\av T\le(17/18)\exp(-\bar d)(\bar d+\log\cosh\bar d)<0.37$
for $\bar d\le0.519$.

For $1-Q\le0.10$ we can take $C'=0.449$. Indeed, in \eqref{sum:e2976} with
\eqref{last:UV} take $C_1=1.65$ and $g=3.68$. The terms of order at most
three in the polynomial have sum at least $1.33+0.97y-1.11y^2-0.46y^3$, with
positive higher coefficients. Substituting $C_1=1.65$ also verifies the
bounds derived from \eqref{last:small18} and \eqref{last:strip18}.

The rows in \eqref{last:stage18} are used successively. Row I follows from
\eqref{u18} and \eqref{u18a}. In each of rows I--III the lower bound for $Q$
in \eqref{last:center18} improves the bounds for $D,D_0$ and $18\max_{1\le i\le n-1} x_i$.
We verify the transition to each new row in Step~4.
\begin{equation}\label{last:stage18}
 \begin{array}{c|ccc|cccc|cccc}
 &d&e&H&P&c_0&C_2&J&g&W_0&K&\omega\\ \midrule
 \mathrm I&0.596&0.519&1.512&4.145&1.355&0.126&1.122&3.68&3.02&0.521&2.58\\
 \mathrm {II}&0.588&0.514&1.46&4.190&1.36&0.129&1.110&3.75&3.078&0.511&2.55\\
 \mathrm {III}&0.582&0.510&1.42&4.224&1.375&0.131&1.102&3.80&3.119&0.504&2.54\\
 \mathrm {IV}&0.578&0.507&1.40&4.250&1.38&0.132&1.095&3.84&3.15&0.499&2.52
 \end{array}
\end{equation}
In \eqref{last:center18} start with $Q_1=0.60$ and in each row $j\ge2$ set
$Q_1$ equal to the value of $Q_*$ in row $j-1$. Rows 7 and 8 of
\eqref{last:center18} use row IV of \eqref{last:stage18} with only $d$
reduced. Take $v=0.34$ except in the first row.
\begin{equation}\label{last:center18}
 \begin{array}{c|cc|cc|cc|c}
 &A&\Lambda&a_*&Q_*&F(v)>&|F'(v)|<&\text{left in \eqref{critQ}}<\\ \midrule
 \mathrm I&0.222&0&0.170&0.83&0.040&1.40&0.166\\
 &0.472&0.70&0.218&0.87&0.19&1.35&0.128\\
 &0.520&0.75&0.243&0.888&0.18&0.70&0.1115\\
 \mathrm {II}&0.520&0.76&0.265&0.900&0.060&0.40&0.0995\\
 \mathrm {III}&0.545&0.75&0.277&0.910&0.040&0.30&0.089\\
 \mathrm {IV}&0.550&0.74&0.286&0.915&0.030&0.40&0.0848\\
 d=0.540&0.545&0.74&0.304&0.920&0.034&0.42&0.079\\
 d=0.507&0.545&0.73&0.321&0.925&0.027&0.45&0.074
 \end{array}
\end{equation}
In row 1 of \eqref{last:center18} take $v=0.47$, where $-1.40<F'(v)<0$, so
the tangent gives $F(u)>0.040-1.40(0.477-0.47)>0$ for $u<0.477$. In rows
2--8 use \eqref{tacen18}. For example in row IV at $d=0.578$ we have
$0.4844<h_1(0.34)<0.4846$, $1.97<h_1'(0.34)<1.98$, $e^d(1-z(d))<1.389$,
$L(0.34)>4.780$ and $-4.27<L'(0.34)<-4.24$.

For \eqref{flex19} use $C'=0.473$ when $Q_1\ge0.87$, reduced to $0.449$ when
$Q_1\ge0.90$. Below $0.45$ use $18x_i\le1.512q_i$. On $0.45^2\le
y=q_i^2\le0.503$ use $0.189+2.43y$ and thereafter $H$. Thus when
$Q_1\ge0.87$ it suffices to check
\begin{equation}\label{last:quadratic18}
 \max\left\{
   \Lambda\frac{(0.189+2.43Q_*^2)^2}{4\cdot2.43Q_*^2},
   \ \Lambda H(1-0.503/Q_*^2+C')-C'
 \right\}\le1-A ,
\end{equation}
since the quadratic with the added linear term increases through $0.503$. In
row 2 of \eqref{last:center18} $\Lambda H>1$, so use $C'=0.528$ in
\eqref{last:quadratic18}, or simply bound the additional term by
$0.528(0.70H-1)$.

Use \eqref{critQ} directly in rows 1--4 of \eqref{last:center18}. In rows
5--8 take $\Delta=0.036$ in \sect{nocrit}, with $(c,s_0)=(0.27,0.70)$ in
rows 5--7 and $(0.26,0.65)$ in row 8. For rows 5--7 check \eqref{conetest}
at $A=0.774,1.001$, $K=0.504$ by positivity of the three Bernstein
coefficients. In row 8 use $A=0.953,1.066$, $K=0.499$. For rows 5--8 of
\eqref{last:center18} the left side of the second inequality in
\eqref{shorttest} is less than $0.087,0.081,0.070,0.065$, respectively.
Lemma~\ref{innerpath} applies for all subsequent comparisons up to
$Q_*=0.955$ since $18(\tanh(0.519))^{17/2}<0.036$.

\par\medskip
\noindent\textbf{Step 4: The individual estimates for rows II--IV.}\enspace
Taking $Q_*=0.888$ and $W_0=3.02$ gives $18\max_{1\le i\le17}x_i\le1.46$. Use \eqref{cap2}
with $d=0.519$, $b=0.262$, $c=0.631$ and the tangents in \eqref{tangL},
replacing $\omega$ in the test by $a\omega$. The endpoint values are given
in \eqref{last:rowII}.
\begin{equation}\label{last:rowII}
 \begin{array}{c|c|cccc}
 a&\nu&q&V<&t>&d_i>\\ \midrule
 0.86&0.58&0.717,\ 0.80&2,\ 3.14&0.834,\ 0.445&0.293,\ 0.114\\
 0.75&0.50&0.80,\ 0.83&3.14,\ 4.40&0.528,\ 0.275&0.147,\ 0.045
 \end{array}
\end{equation}
The proof of \eqref{rad:logconv} applies for $W_0\le5.4$ directly by
$f\le2y$ and $H\le2$ there. Below $0.717$ use Lemma~\ref{abscap} through
$t=0.282$ and above $0.83$ use \eqref{weight}.

By \eqref{last:rowII} we can take $H=1.46$ in \eqref{u18} and \eqref{u18a},
which gives $D<0.588$, $D_0<0.514$.

Now in \eqref{cap2} take $d=0.514$ with $Q_*=0.90$, $W_0=3.078$. Keep
$b=0.262,c=0.631$ and replace $\omega$ by $a\omega$ as in
\eqref{last:rowII}. We obtain
\begin{equation}\label{last:rowIII}
 \begin{array}{c|c|cccc}
 a&\nu&q&V<&t>&d_i>\\ \midrule
 0.86&0.58&0.713,\ 0.80&1.86,\ 2.86&0.912,\ 0.542&0.329,\ 0.158\\
 0.75&0.50&0.80,\ 0.84&2.86,\ 4.10&0.612,\ 0.342&0.17,\ 0.072
 \end{array}
\end{equation}
Below $0.713$ take $t=0.279$ in Lemma~\ref{abscap}, and above $0.84$ use
\eqref{weight}. Together with \eqref{last:rowIII} this gives $H=1.42$. At
this value \eqref{u18a} applies also with $a_0\le0.61$, since
$(0.93\log(0.93/0.61)-0.32)/2>0.035$ and $L_H<0.685$. Hence $D<0.582$,
$D_0<0.510$.

Finally at $Q_*=0.910$, $W_0=3.119$ use \eqref{cap2} with $d=0.510$ and the
two tangents in \eqref{last:rowIII}.
\begin{equation}\label{last:rowIV}
 \begin{array}{c|c|cccc}
 a&\nu&q&V<&t>&d_i>\\ \midrule
 0.86&0.58&0.710,\ 0.75,\ 0.80&1.77,\ 2.08,\ 2.68&0.966,\ 0.827,\ 0.610&0.354,\ 0.290,\ 0.189\\
 0.75&0.50&0.80,\ 0.86&2.68,\ 4.80&0.671,\ 0.234&0.20,\ 0.026
 \end{array}
\end{equation}
Below $0.710$ use Lemma~\ref{abscap} through $t=0.276$, and above $0.86$ use
\eqref{weight}. Combining both exterior ranges with \eqref{last:rowIV} gives
\begin{equation}\label{last:cap18}
           18\max_{1\le i\le n-1}x_i\le1.40,\qquad 18X_{0.75}\le1.36.
\end{equation}
By \eqref{last:cap18} use $H=1.40$ in \eqref{u18}, adding
$0.04(2.79(0.585-0.75^2)+1.55(0.690-0.586))$. When $a_0\le0.61$, take the
upper endpoint saving with $0.915$ in place of $0.93$. The extra
contribution exceeds $(0.915\log(1.50)-0.305)/2>0.033$ when some
$t_i>0.915$, and otherwise the cost is at most $0.710\cdot0.915$. Thus we
may take $L'_H=0.651$ in \eqref{u18a}. We obtain
\begin{equation}\label{dnew18}
                        D<0.578,\qquad D_0<0.507.
\end{equation}

\par\medskip
\noindent\textbf{Step 5: The bounds when $D\le0.480$.}\enspace
Use $d=e$, $H=1.40$, $A=0.55$ and start from $Q_1=0.925$. Use
\eqref{tacen18} at $v=0.34$. The last three intervals are listed in
\eqref{last:small18data}.
\begin{equation}\label{last:small18data}
 \begin{array}{c|rrrr|rr|r|rr|rr}
 d&P&c_0&C_2&J&g&K&\Lambda&a_*&Q_*&F(v)>&|F'(v)|<\\ \midrule
 0.480&4.495&1.46&0.147&1.034&4.20&0.456&0.70&0.341&0.938&0.055&0.90\\
 0.455&4.736&1.53&0.163&0.977&4.57&0.419&0.68&0.362&0.947&0.133&1.44\\
 0.430&4.990&1.61&0.180&0.918&4.94&0.388&0.68&0.385&0.955&0.210&1.93
 \end{array}
\end{equation}
For \eqref{flex19} use $\Lambda H<1$ and the quadratic maximum in
\eqref{last:quadratic18}. Apply \eqref{tacen18}. In \sect{nocrit} use
$\Delta=0.050$, $c=0.23$ and $s_0=0.60,0.57,0.53$ respectively. For
\eqref{conetest} check the Bernstein coefficients at the endpoints of
\begin{equation}\label{last:e809}
                        [1.040,1.190],\quad [1.139,1.279],
                        \quad [1.255,1.390]
\end{equation}
respectively. With the enclosures in \eqref{last:e809}, the left side of the
second inequality in \eqref{shorttest} and the left side of \eqref{critQ}
are below $0.0619,0.0525,0.0445$, respectively.

\subsection{The distribution for \texorpdfstring{$n=18$}{n=18}}\label{weighted18}
Assume $0.405<D\le0.578$. Since $\bar d=2D_0-D$ and $D_0<0.507$ by
\eqref{dnew18}, we have $\bar d\le d_{\rm av}:=\min(D,1.014-D)$. We now
change the coefficient of $1-e^{-t}$ in \eqref{sum:chi} from $0.80$ to
$0.65$. Put
\begin{equation}\label{last:chi18}
 \chi(t)=t-0.65(1-e^{-t}),\quad B_i'=\chi(T_i)+\psi(d_i-D+0.32),\qquad
 b'=D+0.05714-d_c-0.65u+G .
\end{equation}
By \eqref{rad:weights} we have $\av\psi(d_i-D+0.32)\le D-\bar d+\psi(0.32)$.
Since $\psi(0.32)<0.05714$ and $\av\chi(T_i)=\bar d-d_c+G-0.65u$, summation
in \eqref{last:chi18} gives $\av B_i'\le b'$. Let $Q_*=\min(Q,0.955)$,
\begin{equation}\label{last:qzero18}
 U=(Q_*-0.011)^{-2},\qquad q_0=Q_*-0.052,\qquad W_0=3.15 .
\end{equation}
With $U$ and $q_0$ as in \eqref{last:qzero18}, interpolate $1/M$ linearly in
$D$ between the knots in \eqref{last:M18}.
\begin{equation}\label{last:M18}
 \begin{array}{c|rrrrrrr}
 D&0.578&0.540&0.507&0.480&0.455&0.430&0.405\\ \midrule
 M&0.440&0.381&0.334&0.301&0.281&0.260&0.237
 \end{array}
\end{equation}

\par\medskip
\noindent\textbf{Step 1: A quadratic term in the retained product.}\enspace
Under \eqref{dnew18} we have
\begin{equation}\label{smallcrit18}
          |Y(\beta_i)|<0.140x,\qquad 0<x=|\beta_i|^2\le0.26 .
\end{equation}
Apply \eqref{retainprod}, with $G\le\log\cosh(0.507)<0.124$ and
$e^D/17<0.105$. At $r=t\sqrt x$ the bracket is at least $1-0.105(2.124-x)$.
For $x\le0.20$ put $z=1-t^2$ and take $L(r)\ge4.18+1.80z$ by taking the
tangent at $r^2=0.20$ as in \eqref{last:tangent}. Thus $L$ times the bracket
is at least $3.24+1.39z$.

For $0.20\le x\le0.26$ use the tangent to $\arctanh$ at
$0.3625\cdot0.74/1.26$ and keep the quadratic term in expanding
$(1-r^2)/(1+r^2)$ at $r^2=0.26$. This gives
\begin{equation}\label{last:e841}
           L(r)\ge 3.67+2.11z+0.43z^2 .
\end{equation}
Multiplying \eqref{last:e841} by $1-0.105(2.124-x)$ gives a lower bound of
$2.92+1.68z+0.34z^2\ge2.796+2.088z$ by the tangent at $0.60$.

Use \eqref{last:series} with $a_j=1/((j+1)(j+2))$. For $x\le0.20$ take
$(l,h)=(3.24,1.39)$, and for $0.20\le x\le0.26$ take $(l,h)=(2.796,2.088)$.
In the two ranges use $(b,q)=(0.25,0.313),(0.352,0.476)$ for the
coefficients of $t,t^2$ in the upper bound for the reciprocal denominator in
\eqref{last:integral}. This gives
\begin{equation}\label{last:series18}
 \frac{|Y(\beta_i)|}{x}\le18e^{-l-h}
       \sum_{j=0}^{\infty}\frac{h^j}{j!}(a_{2j}+b a_{2j+1}+q a_{2j+2})<0.140.
\end{equation}
The two series in \eqref{last:series18} are below $0.780$ and $1.017$
respectively by taking terms through $j=5$ and bounding the rest by the term
at $6$ times $1/(1-h/7)$.

\par\medskip
\noindent\textbf{Step 2: The right endpoint.}\enspace
The pairs $(j,g')$ in \eqref{last:right18} give simultaneous lower bounds on
$M/b'$ and $\gamma$. In each column $\ell$ is an upper bound on
$|Y(\beta_i)|/|\beta_i|^2$ for $0<|\beta_i|^2\le0.26$.
\begin{equation}\label{last:right18}
 \begin{array}{c|rrrr}
 j&0.76&0.68&0.56&0.45\\
 g'&3.84&4.07&4.50&5.30\\
 \ell&0.140&0.140&0.130&0.100\\
 W'&3.15&3.32&3.55&3.72\\
 E_{W'}(-g'\log(0.26)/2)<&0.0454&0.040&0.031&0.026
 \end{array}
\end{equation}

To select a column of \eqref{last:right18}, first note that
\eqref{cut:centerbounds} and \eqref{last:chi18} imply
\begin{equation}\label{last:e867}
 b'\le D+0.05714-(0.65-d_{\rm av})u-u^2/2 .
\end{equation}
For $D>0.480$, in \eqref{last:e867} replace $0.65-d_{\rm av}$ by $0.143$,
and use the following thresholds in order for the first column.
\begin{equation}\label{last:thresholds}
  \begin{array}{c|ccc}
   D &(0.540,0.578]&(0.507,0.540]&(0.480,0.507]\\ \midrule
   u\ge &0.34&0.38&0.41
  \end{array}
\end{equation}
If $u$ is below the threshold in \eqref{last:thresholds}, take column 2 of
\eqref{last:right18} when $u\ge0.20$, $u\ge0.30$ or $u\ge0.32$ in the
respective columns of \eqref{last:thresholds}. For smaller $u$ take column 3
of \eqref{last:right18}. For $D\le0.480$ replace $0.65-d_{\rm av}$ by $0.17$
and take the second column for $u\ge0.36$, the third for $0.20\le u<0.36$
and the fourth otherwise. The bounds on $M/b'$ follow at the lower endpoints
in $D$, since at each indicated lower threshold for $u$ the product of $1/M$
with the right side of \eqref{last:e867} decreases in $D$, by
differentiation.

To check $g'$ for $D>0.480$, use \eqref{add24} with $e=0.507$, $g=3.84$,
$\rho=0.40$, $\lambda=0.44$ and
\begin{equation}\label{last:exponent18}
2e-D+d_c-G-\log(1+u)\ge (1.014-D)(1-u)+u^2/2-\log(1+u)
\end{equation}
since $G\le u\delta-u^2/2$ by \eqref{cut:centerbounds} and $\delta\le\bar
d\le 1.014-D$ by \eqref{dnew18}. The left side of \eqref{last:exponent18} is
the exponent in \eqref{sum:e1748}. For $D\le0.480$ take $e=d$ in
\eqref{last:small18data}, with $\rho=0.25$ and $\lambda=0.40$. Since
$2d-D\ge d$ and $\delta\le D\le d$, the right side of
\eqref{last:exponent18} remains a lower bound with $1.014-D$ replaced by
$d$. In both cases use the upper threshold for $u$.

Write $x=|\beta_i|^2$. To bound $\ell$ in columns 1 and 2 of
\eqref{last:right18}, use \eqref{smallcrit18}. For columns 3 and 4 use
$\exp(-g'R)/0.1936$ up to $0.1936$ by the Schwarz--Pick argument for
\eqref{sum:innerdisk}, and compare at $0.1936,0.26$ thereafter by
logarithmic convexity of \eqref{last:e318} with $W=g'R$.

We claim for $\Delta\le0.085$ with $\Delta\le|Y(\beta_i)|$ that
\begin{equation}\label{high18}
   M\chi(T_i)/b'\ge
   \begin{cases}
     2.91(\Delta-0.011)_+&(\Delta\le0.052),\\
     2.45(\Delta-0.011)&(0.052\le\Delta\le0.085).
   \end{cases}
\end{equation}
For $x\le0.26$ use $j(0.35x+x^2/2)\ge2.91(\ell x-0.011)$ by minimizing the
quadratic. For larger $x$ let $y_1=-g'\log(0.26)/2$. The last row of
\eqref{last:right18} gives the comparison up to $\Delta=E_{W'}(y_1)$ by
$j(-\log(0.74)-0.65\cdot0.26)$. For $\Delta>E_{W'}(y_1)$ put
$\Delta=E_{W'}(y)$. It suffices to check $j\chi(L(2y/g'))$ at the endpoints
and $0.052$. To justify the endpoint test, we prove concavity in $\Delta$ as
in the proof of \eqref{high19}. In \eqref{curvature} without the term
$3/(\exp f-1)$ the left side is
\begin{equation}\label{last:e894}
 y(1+w)+\frac{z(1-w)}{H\sin z},\qquad H<1.56 .
\end{equation}
The expression in \eqref{last:e894} is at least $y+z/1.56$ through $\pi/2$
in $z$, and at least $2z/1.56$ thereafter. The right side is at most
$v+1.07$, since $v<1.65$, $v/z<0.523$ and
\begin{equation}\label{last:e898}
 \sinh v-0.30(\cosh v-1)\ge v+v^3/6-0.189v^2\ge v/1.07.
\end{equation}
For the comparison of \eqref{last:e894} with the bound obtained from
\eqref{last:e898}, use $2y\ge-\log(0.085)$ in the first half. At
$0.052,0.085$ we have $y<2.24,1.60$, respectively, so the endpoint checks
follow by substitution.

By \eqref{high18}, $M\chi(T_i)/b'\ge q_i^{-2}-U$ for $q_0\le q_i\le Q_*$, by
convexity using the chord from $Q_*-0.011$ to $q_0$. At $q=q_0$ the
inequality $M\chi(T_i)/b'\ge q_i^{-2}-U$ holds with $T_i$ replaced by
$L(2y/\gamma)$ from \eqref{stripinverse}, using $W_0=3.15$ and $y<2.24$. For
$Q_*<0.955$ the second bound in \eqref{high18} with coefficient $2.45$
applies also to $\Delta=\min(q_i,1)-Q_*>0$.

\par\medskip
\noindent\textbf{Step 3: Curvature up to the right endpoint.}\enspace
In Lemma~\ref{interp} use $\chi(t)+\psi(b(t)_+)$ with $D-0.32$ replacing $d$
in $b(t)$. For $\nu\le0.90$, $\theta\le0.70$, the interpolating function is
concave in $q^{-2}$ up to $q_0$. Indeed, $1<B<1.003$, $H<1.417$, $z<2.24$,
$v/z<0.523$ and $v<1.17$. By the argument for \eqref{sum:e3609} we have
\begin{equation}\label{last:ratio18}
  F''/F'\le\max\left\{(1+a^2)/(0.35+0.65\exp(-v))-1,a\right\},
                   \quad a\le0.90(1-0.30\exp(-v)).
\end{equation}
For the first expression in \eqref{last:ratio18} the right side in
\eqref{curvature} is at most $v+1.07(1+a^2)$ by \eqref{last:e898}, hence
below $v+1.73$ through $\pi/2$ in $z$ and below $v+1.79$ throughout. For the
second expression in \eqref{last:ratio18} use $a<0.817$ and $v/(\exp
v-1)\le1-v/2+v^2/12$, giving less than $2.14$.

Through $z=1$ the left side in \eqref{curvature} exceeds $2.30$, by
$\eta_1\ge1.36$ in \sect{weighted22}, $w\ge0.38$ and $z/(H\sin z)\ge0.705$.
On $[1,\pi/2]$ use
\begin{equation}\label{last:e914}
          (1+w)(0.80z+0.59)+(1-w)0.705z
\end{equation}
as a lower bound, with $w\ge0.25$ in \eqref{last:e914} through $1.20$ and
$w\ge0$ thereafter. Beyond $\pi/2$ use $f<3.13$ and $w\ge-0.30$ through
$z=1.90$, $w\ge-0.50$ thereafter. Thus the left side divided by $z$ is at
least
$1.705+0.295w+3(1+w)/(\exp(3.13)-1)$, which suffices on both intervals. This
proves the concavity.

\par\medskip
\noindent\textbf{Step 4: A lower bound for the exponent.}\enspace
To obtain a lower bound for $\gamma$ that can be interpolated in $D$, put
\begin{equation}\label{last:X18}
 e=\min(D,0.507),\qquad H(u)=u\arctanh u+\tfrac12\log(1-u^2),
 \qquad X=d_{\rm av}(1-u)+H(u)-\log(1+u).
\end{equation}
Interpolate $\log g$ and $C_2$ linearly in $D$ between the knots in
\eqref{last:knots}.
\begin{equation}\label{last:knots}
 \begin{array}{c|rrrrrrr}
 D&0.578&0.540&0.507&0.480&0.455&0.430&0.405\\ \midrule
 g&3.84&3.84&3.84&4.20&4.57&4.94&5.34\\
 C_2&0.132&0.132&0.132&0.147&0.163&0.180&0.198
 \end{array}
\end{equation}
On the six successive intervals in \eqref{last:knots} take
\begin{equation}\label{last:lambda}
   \rho=0.40,0.40,0.33,0.30,0.27,0.24,\qquad
   \lambda=0.44,0.44,0.42,0.42,0.42,0.42 .
\end{equation}
With \eqref{last:X18} and \eqref{last:lambda}, \eqref{add24} gives
\begin{equation}\label{lg18}
 \log\gamma\ge\log g+(1+\rho)X+\lambda V(u)+(1+u)d_c ,
 \qquad V(u)=0.456\left(\frac{(1-u)^2}{(1+u)^2}-C_2\right).
\end{equation}
Indeed \eqref{cut:entropy} gives $G\le(d_{\rm av}-d_c)u-H(u)$ and $x\ge
X+(1+u)d_c$ in \eqref{entropyexp}, with $X\le e$ since $u\le\tanh d_{\rm
av}$. Also $C_2\ge\exp(-4e)$ by convexity. For the interpolation of $\log g$
it suffices to check concavity of
\begin{equation}\label{last:e945}
 \log f(e),\qquad f(e)=17\arctanh v-J,\quad v=h\exp(-2e),
 \quad J=\log(1.152(\exp(2e)-0.456\exp(-2e))).
\end{equation}
In \eqref{last:e945} put $Y=17v/(1-v^2)$. We have $v<0.302$, $Y<5.7$,
$J>0.85$, $f\le Y-0.85$, $-f'\ge2Y+2$, $f''\le4(1.21Y+0.45)$. Use
$(Y+1)^2>(Y-0.85)(1.21Y+0.45)$. Thus $ff''<(f')^2$ and $\log f$ is concave.
For the two tests in \eqref{sum:e2439} and the proof of \eqref{add24} use
$0.42$ in place of $0.34$ as the upper bound for the correction before
rounding. Take the smaller $e$ for $J$, $e\exp(-e)$ and $1-\exp(-e)$, the
larger $e$ for $17Ch/3$, $\exp(-e)$ in the second test and $\exp(\rho e)$,
and the larger of the two values of $g$ throughout.

\par\medskip
\noindent\textbf{Step 5: Comparison of the sums.}\enspace
Write $y=q_i^2$ and let $v(y)$ be equal to $0.774$ below $0.65^2$, linear
between consecutive knots in \eqref{last:weightknots} and equal to $1$ for
$y\ge0.80^2$.
\begin{equation}\label{last:weightknots}
  \begin{array}{c|rrrr}
   \sqrt y&0.65&0.70&0.75&0.80\\ \midrule
   v(y)&0.820&0.899&0.958&1
  \end{array}
\end{equation}
In each of the six intervals in $D$ write $Q_l$ for the lower bound for $Q$
at the upper endpoint from \eqref{last:center18} or \eqref{last:small18data}
and set $U_l=(Q_l-0.011)^{-2}$. Put
\begin{equation}\label{last:Mone}
             M_1=M+0.42(U_l-U).
\end{equation}
We will verify
\begin{equation}\label{weights18}
                    y\left(U+M_1 B_i'/b'\right)\ge v(y).
\end{equation}
For $q_i\ge q_0$ we have \eqref{weights18} by \eqref{high18}, since
$v(y)\le1$, $B_i'\ge\chi(T_i)$ and $M_1\ge M$ by \eqref{last:Mone}.

We first show how \eqref{weights18} leads to a contradiction. The constant
part of $v$ contributes at least $0.774(1-1.40/18)$ by \eqref{hand:base} and
\eqref{last:cap18}. The jump at $y=0.65^2$ contributes $0.046S(0.65)$. Each
linear segment contributes its slope times the integral of $S(\sqrt y)$ over
that segment. Hence
\begin{equation}\label{last:low18}
 \sum_{i=1}^{17} x_i v(q_i^2)>
     0.774(1-1.40/18)+0.046\cdot0.680+0.079\cdot0.645+
                    0.059\cdot0.589+0.042\cdot0.470>0.8504.
\end{equation}
For the first term in \eqref{last:low18}, the calculation for
\eqref{sum:e3851} with $1.40/18$ in place of $1.44/20$ gives
$S(0.65)>0.680$. For the other three terms we need lower bounds on the mean
of $S(\sqrt y)$. Put $y_x=r(x)^2$ as in \eqref{rad:change}. Subtract the
cost in each row of \eqref{last:means} from the corresponding lower bound
and take the weighted mean, with weights proportional to the interval
lengths. The resulting bounds are $0.645$, $0.589$ and $0.470$,
respectively.
\begin{equation}\label{last:means}
 \begin{array}{c|cc}
     &\text{mean at least}&\text{cost at most}\\ \midrule
 {[0.65^2,y_{0.54}]}&0.869&2.42\cdot1.40/18\\
 {[y_{0.54},0.70^2]}&0.8463&2.63\cdot1.40/18\\
 {[0.70^2,y_{0.60}]}&0.831&2.63\cdot1.40/18\\
 {[y_{0.60},0.75^2]}&0.799&2.79\cdot1.40/18\\
 {[0.75^2,y_{2/3}]}&0.776&2.79\cdot1.36/18\\
 {[y_{2/3},y_{0.70}]}&0.562&1.568\cdot1.36/18\\
 {[y_{0.70},0.80^2]}&0.395&0
 \end{array}
\end{equation}
In rows 1, 3 and 5 of \eqref{last:means} use the right endpoint bounds. On
the second and fourth use the rates $0.36,0.44$ respectively. For instance
the fourth mean exceeds $0.794+0.44(0.5857-0.75^2)/2$. In row 6 use
$S(0.80)>0.395$ as in \sect{steps18}, now subtracting only
$1.671\cdot1.36/18$.

For the upper end the proof of \eqref{last:tail19} gives $\int_v^1 S(\sqrt
y)\dd y\ge0.525(1-v)^2$ throughout $0.8154\le v\le1$, by comparison also at
$0.8154$. Take $a=(Q_*+0.011)^2$ and
\begin{equation}\label{last:excess}
 P_0=0.525\left(U(1-1/U)^2+1.225\frac{2+a}3(1-a)^2\right),
\end{equation}
omitting the last term when $Q_*=0.955$. Using \eqref{last:excess} and
\eqref{high18} in the argument for \eqref{savings19} gives
\begin{equation}\label{last:highsum18}
 \sum_{i=1}^{17} x_i v(q_i^2)\le C(U+M_1)-P_0,\qquad C=(17/18)\exp(-D).
\end{equation}
For $Q_*<0.955$ the right side of \eqref{last:highsum18} decreases as $Q_*$
increases, since $\dd P_0/\dd U<0.30<0.58C$. Thus it is enough to check
$Q_l$ and $0.955$ at each endpoint in $D$, using convexity in $D$ as in
\eqref{sum:e2141}. The following bounds suffice.
\begin{equation}\label{last:highdata}
 \begin{array}{c|rrrrrr}
 Q_*&0.915&0.920&0.925&0.938&0.947&0.955\\ \midrule
 U<&1.2237&1.2103&1.1971&1.1638&1.1415&1.1222\\
 P_0>&0.0338&0.0300&0.0264&0.0182&0.0134&0.0069
 \end{array}
\end{equation}
The entries of \eqref{last:highdata} give $C(U+M_1)-P_0<0.8497$ in every
case. This contradicts \eqref{last:low18}. It remains to prove
\eqref{weights18} for $q_i<q_0$.

\par\medskip
\noindent\textbf{Step 6: Four interior radii.}\enspace
In \eqref{stripinverse} use $V_r$ as an upper bound for $2y$ at $r$ when
$Q_*=0.915$. Let $U_0=(0.915-0.011)^{-2}$. Here are the data for the
comparison.
\begin{equation}\label{last:radii18}
 \begin{array}{c|rrrr}
 r&0.65&0.70&0.75&0.80\\ \midrule
 V_r&1.394&1.660&2.025&2.588\\
 a&0.84&0.82&0.80&0.75\\
 c&0.3375&0.3579&0.3759&0.4115\\
 A_r&0.88&0.94&1.07&1.25\\
 s&0.46&0.43&0.35&0.25\\
 \mu&0.28&0.32&0.38&0.45
 \end{array}
\end{equation}
With the constants in \eqref{last:radii18} we have
\begin{equation}\label{last:tangents}
        L(v)\ge a\log(1/v)+c,\qquad
             a\log(V_r/(2y))\ge A_r(U_0-U)
\end{equation}
at $q=r$. For the first inequality of \eqref{last:tangents} minimize
$v/2-v^2/24-(1-a)\log v$ up to $0.60$, using $v=3-\sqrt{9-12(1-a)}$. Beyond
$0.60$ the left side plus $a\log v$ increases. For the second, substitute
$0.011$ for $0.007$ in \eqref{sum:e3723}. Use $Q_*=0.955$ in the fraction
and $yf'(y)<1.16,1.31,1.45,1.57$ respectively. In fact $yf'(y)$ increases up
to $1.295$ since $-yf''/f'<1$ by \eqref{rad:fprime}, splitting at $z=1$.

Use $\nu=0.865$, $\theta=0.56$ at all four radii. Write
\begin{equation}\label{last:fourpar}
 \begin{aligned}
 t&=a\big(\log(g/V_r)+(1+\rho)X+\lambda V(u)\big)+c+A_r(U_0-U_l),\\
 E&=s\nu(1-\theta)-0.65,\qquad A=1+s\nu\theta+\mu E,
       \qquad J=s\nu\theta/(1-\theta),\\
 k&=(v(r^2)/r^2-U_l)/M,\qquad b_0=D+0.05714,\quad G_0=d_{\rm av}u-H(u).
 \end{aligned}
\end{equation}
By \eqref{lg18} and \eqref{last:fourpar} we have $L(2y/\gamma)\ge
t+a(1+u)d_c+A_r(U_l-U)$. Use the tangent to $\psi$ of slope $s$ and the
tangent bound $1-\exp(-T)\le\mu T+1-\mu+\mu\log\mu$. Put
\begin{equation}\label{last:fourF}
\begin{aligned}
 F(u)&=At+(1-\mu+\mu\log\mu)E-s(D-0.32)-C(s)\\
     &\hspace{15mm} -JG_0-k(b_0-0.65u+G_0),\qquad C(s)=(1+s)\log(1+s)-s,\\
 N&=Aa+k+J,\qquad N_0=Aa+k-s\nu/(1-\nu).
\end{aligned}
\end{equation}
With $F,N,N_0$ as in \eqref{last:fourF}, we need to show
\begin{equation}\label{four18}
                 F(u)+(N_0+Nu)d_c\ge0 .
\end{equation}
Indeed \eqref{four18} gives the comparison with $kb'$ at $U_l$ using $G\le
G_0-ud_c$. For the change in $U$ use
\begin{equation}\label{last:transfer}
 \frac{v(r^2)/r^2-U}{M_1}\le k+\frac{(1-0.42k)_+}M(U_l-U),
                 \qquad A A_r\ge b_0(1-0.42k)_+/M .
\end{equation}
For the second inequality of \eqref{last:transfer} use
$b_0/(1.68(v(r^2)/r^2-U_l))$ on the right, except in the first interval at
$0.80$, where $b_0/M<1.57$ and $k>0.77$.

Here are details on verifying \eqref{four18}. Set
\begin{equation}\label{last:chord}
  S=2.50Aa+k+J,\quad z=0.40,\quad
  h=1.48(d-d_-)(k(d_-)-k(d))/4
\end{equation}
on an interval $[d_-,d]$. With $S$ from \eqref{last:chord} we have $F''\ge
S$ on $[0,0.48]$, since
$X''=2/((1-u)(1+u)^2)\ge27/16$ and $V''\ge0.456\cdot2.37$.
At both endpoints in $D$ check
\begin{equation}\label{fourtest18}
 F(z)-h\ge\max\left\{
       \frac{F'(z)^2}{2S},
       \ z F'(z)-Sz^2/2+0.507(-N_0)_+\right\}.
\end{equation}
For example, at $r=0.75$, $d=D=0.507$, $Q_l=0.925$, we have
$1.515< k<1.516$, $0.976<t<0.979$, $F(z)>0.009$, $|F'(z)|<0.15$, $S>3.8$ and
$h<0.0017$.
To evaluate $F(z)$ and $F'(z)$ at the four radii, use \eqref{last:e1071}
with $z=0.40$.
\begin{equation}\label{last:e1071}
 0.082282<H(z)<0.082284,\qquad
 0.423648<H'(z)<0.423650,\qquad 0.336472<\log(1+z)<0.336473 .
\end{equation}

We explain why \eqref{fourtest18} implies \eqref{four18}. Fix an endpoint in
$D$. By \eqref{last:chord} and $F''\ge S$,
\[
 F(u)\ge F(z)+F'(z)(u-z)+\tfrac12 S(u-z)^2 .
\]
The minimum of the quadratic on the right is $F(z)-F'(z)^2/(2S)$. The first
term in the maximum in \eqref{fourtest18} therefore gives $F(u)\ge h$. This
suffices if $N_0+Nu\ge0$. If $N_0+Nu<0$, use $d_c\le0.507-u$. Adding
$(N_0+Nu)(0.507-u)$ to the quadratic gives a concave function because
$S<2N$. At $u=-N_0/N$ the added term vanishes. At $u=0$ the required bound
is precisely the second inequality in \eqref{fourtest18}.

Now hold $u,d_c$ fixed and interpolate in $D$. The only nonlinear term is
$-k(D+d_{\rm av}u)$ and its deviation from the chord is at most $h$ by
\eqref{last:chord}. The margin $h$ at the endpoints proves \eqref{four18}.
By \eqref{last:transfer} this proves \eqref{weights18} at the four radii. At
$q_0$ we used only $\chi$ in \eqref{high18}. The concavity proved using
\eqref{last:ratio18} now gives \eqref{weights18} between consecutive radii
and up to $q_0$, since $v(q^2)/q^2$ is affine in $q^{-2}$ on each interval.

\par\medskip
\noindent\textbf{Step 7: The weight below the jump.}\enspace
For $q=q_i\in[0.50,0.65]$ put $x=q^{-2}$, $x_0=0.65^{-2}$. The cap
\eqref{smallcap} extends down to $q=0.50$. Indeed one can start the
logarithmic derivative test at $0.16$ and take $t<0.161$ at $0.50$. Thus
\begin{equation}\label{last:Rx}
  d_i\ge\log R(x),\qquad R(x)=\frac{x^2}{0.18x+2.43}.
\end{equation}
Moreover in \eqref{stripinverse},
\begin{equation}\label{last:smallq}
  0.88\log\frac{1.125}{2y}\ge 0.88\cdot0.91\log(x/3)+0.75(U_0-U).
\end{equation}
To prove \eqref{last:smallq} use the convexity of $\log y$ in $\log q$ from
\eqref{rad:logconv}. At $q=0.50$ we have $2y<0.864$ for $Q_*=0.915$, and
$yf'(y)<0.80$ in the derivative test for \eqref{last:tangents}. Here the
rational factor increases from its value at $0.915$, which is greater than
$0.695$. At $0.65$ use \eqref{last:radii18}. At $q=0.50,0.65$ the values
$0.864,1.394$ respectively are less than $1.125(x/3)^{-0.91}$.

Use $L(v)\ge 0.88\log(1/v)+0.288$ by \eqref{last:radii19} and
$\chi(t)\ge0.87t-0.311$ by the tangent at $\log5$. Put
\begin{equation}\label{last:lowpar}
\begin{aligned}
 K(u)&=0.7656\big(\log(g/1.125)+(1+\rho)X+\lambda V(u)\big)
                   +0.6525(U_0-U_l)-0.06044,\\
 b(u)&=D+0.05714-(0.65-d_{\rm av})u-H(u),\qquad k(x)=(0.774x-U_l)/M,\\
 \tau&=0.7656\cdot0.91,\quad w=\exp(0.32-D),\qquad
 J(x)=wR(x)-1-\log(wR(x)).
\end{aligned}
\end{equation}
By \eqref{last:Rx} and \eqref{last:lowpar}, $wR(x)>1$ and $b'\le b(u)$. To
prove \eqref{weights18} it suffices to show
\begin{equation}\label{lo18}
           K(u)+\tau\log(x/3)+J(x)-k(x)b(u)\ge0 .
\end{equation}
For the transfer from $U_l$ to $U$ use $0.6525>0.6352/(1.68(0.774x_0-U_0))$
as in \eqref{last:transfer}.

Fix a knot in $D$ and use the value of $z$ in \eqref{last:Fknots}. The
calculation of $F''$ for \eqref{fourtest18} gives $K''\ge1.91$. Thus the
left side in \eqref{lo18} is at least
\begin{equation}\label{last:F}
 F(x)=K(z)+\tau\log(x/3)+J(x)-k(x)b(z)-
          \frac{(K'(z)-k(x)b'(z))^2}{2(1.91+k(x))},
\end{equation}
where $b'(z)$ in \eqref{last:F} is the derivative of the function $b(u)$ in
\eqref{last:lowpar}. We claim $F''\ge0.15$ on $[x_0,4]$. In fact, if
$\ell=(U_l-1.91M)/0.774$, we have
\begin{equation}\label{last:Fpp}
 F''=\frac{2w\cdot2.43^2}{(0.18x+2.43)^3}+\frac{2-\tau}{x^2}
       -\left(\frac{0.18}{0.18x+2.43}\right)^2
       -\frac{M(K'(z)+1.91b'(z))^2}{0.774(x-\ell)^3}.
\end{equation}
In \eqref{last:Fpp} the third term exceeds $-0.004$. The sum of the first
two less $0.154$, multiplied by $(x-\ell)^3$, increases. Indeed the
derivative divided by $3(x-\ell)^2$ is at least the first term times
$(13.5+\ell)/(13.5+x)$ minus $0.154$. At $x_0$ the first two terms add to
more than $0.622$ and the magnitude of the last is less than $0.467$. This
proves the claim.

To verify \eqref{lo18} we use the following bounds at the knots. At a shared
knot check both choices of $U_l,\rho,\lambda$ from the adjacent intervals.
\begin{equation}\label{last:Fknots}
 \begin{array}{c|rrrrrrr}
 D&0.578&0.540&0.507&0.480&0.455&0.430&0.405\\ \midrule
 z&0.28&0.25&0.24&0.20&0.16&0.13&0.10\\
 F(3)>&0.15&0.10&0.032&0.024&0.048&0.066&0.080\\
 |F'(3)|<&0.12&0.09&0.04&0.067&0.09&0.11&0.14
 \end{array}
\end{equation}
To check the derivative row of \eqref{last:Fknots} write
$L=(K'(z)-k(3)b'(z))/(1.91+k(3))$. Use
\begin{equation}\label{last:e1126}
 F'(3)=\tau/3+\frac{20}{33}\left(\frac{100w}{33}-1\right)
             -\frac{0.774}M\big(b(z)-Lb'(z)-L^2/2\big).
\end{equation}
For example, in \eqref{last:e1126} at $D=0.480$, $Q_l=0.938$ we have
$3.84<k(3)<3.86$, $1.250<K(z)<1.254$, $0.007<L<0.014$. At all knots we also
have $F(4)>0.11$. The tangent at $3$ with the quadratic term gives $F(x)\ge
F(3)-F'(3)^2/0.30$. At $0.480$ use $F'(3)<0$ and $F''\ge0.21$ on $[3,4]$,
giving the denominator $0.42$ in place of $0.30$. Indeed the derivative
comparison for \eqref{last:Fpp} with $0.214$ in place of $0.154$ applies
from $3$ onwards, and at $3$ the first two terms add to more than $0.49$
while the last has magnitude less than $0.21$.

The interpolation error in \eqref{lo18} is below $0.013$. Indeed the term
$-k(x)b(u)$ costs at most
$1.48(d-d_-)(k(4;d_-)-k(4;d))/4$, displaying the dependence on the two
endpoints. The cost from $J$ is at most $4.7(d-d_-)^2/8$ by its second
derivative in $D$. This proves \eqref{lo18}, reducing the bound at $4$ to
$0.097$.

Finally if $q<0.50$, freeze the estimate for $\chi$ at $0.50$. Take
$R(x)=x^{3/2}/1.566$ instead for $x\ge4$, since $x_i\le0.087q_i$ by
\eqref{xlin} and the maximization in \eqref{cut:capB} through $t=0.161$.
This increases the value of $J(4)$. On $[4,6]$ the new $J$ satisfies
\begin{equation}\label{last:e1136}
 J''\ge0.18,\qquad J'(4)-\frac{0.774}M(D+0.05714)>-0.14.
\end{equation}
For the bound on $J'(4)$ in \eqref{last:e1136} use $J'(4)=3(8w/1.566-1)/8$
at the knots, with interpolation error below $0.005$ by the interpolation
argument for \eqref{lo18}. Hence the additional loss is at most
$0.14^2/0.36$ and the difference increases beyond $6$ by convexity. Since
$0.14^2/0.36<0.097$, the lower bound at $x=4$ absorbs the entire loss. This
proves \eqref{weights18} for $q_i<0.50$ and completes the contradiction
between \eqref{last:low18} and \eqref{last:highsum18}.

\subsection{The reduction to a small deficit for \texorpdfstring{$n=18$}{n=18}}\label{end18}

We have $D\le0.405$ by \sect{weighted18}, so $Q\ge0.955$ by
\eqref{last:small18data}. We continue to take $H=1.40$ when estimating $Q$.
In the notation of \eqref{cen18} we can take
\begin{equation}\label{last:e1144}
           A=0.505,\qquad \Lambda=0.70 .
\end{equation}
For \eqref{last:e1144}, \eqref{flex19} follows from $\Lambda H<1$ and the
three bounds for $18x_i$ used to prove \eqref{last:quadratic18}, even with
$Q_*=1$. The upper bound $0.449$ for $C'$ continues to hold.

For $D\le d$ take $e=d$. Use \eqref{add24} with $\lambda=0.37$ and $\lambda
V\ge P-0.251u$ as in the proof of \eqref{last:e476}, except at $0.08$, where
we use only $\log(\gamma/g)\ge x$. In particular use $0.42$ in the second
test as in the proof of \eqref{lg18}. With $B=Ae^{-d}/(1-z(d))$ from
\eqref{last:z18} we have
\begin{equation}\label{centlog18}
 \log(18a/g)\ge (1+\rho)d+P-d-\log(1-z(d))-
  \frac{((1+\rho)d+\rho+0.251-B)_+^2}{4(0.5+0.86\rho+B+B^2/2)} .
\end{equation}
To derive \eqref{centlog18}, apply the argument for \eqref{uprimea} to the
bound for $M/(n\sigma)$ in \eqref{last:joint18}, using $h_1(u)\ge u+u^2$ and
$\log(1+u)\le u-0.36u^2$.

In \eqref{last:final18} we apply \eqref{centlog18} and \eqref{critQ} with
$Q_1=0.955$ in the first column. In column $j\ge2$ set $Q_1$ equal to the
value of $Q_*$ in column $j-1$. For the path at each step apply
Lemma~\ref{innerpath} since $18(\tanh d)^{17/2}<1-Q_*$.
\begin{equation}\label{last:final18}
 \begin{array}{c|rrrrrrrr}
 d&0.405&0.37&0.34&0.30&0.255&0.21&0.15&0.08\\ \midrule
 g&5.34&5.96&6.50&7.30&8.30&9.40&11.15&13.50\\
 \rho&0.22&0.19&0.17&0.15&0.115&0.09&0&0\\
 P&0.089&0.084&0.079&0.072&0.061&0.049&0.030&0\\
 a_*&0.398&0.436&0.470&0.516&0.568&0.621&0.685&0.772\\
 K&0.359&0.322&0.295&0.263&0.231&0.204&0.172&0.142\\
 Q_*&0.959&0.970&0.977&0.985&0.991&0.9955&0.998&0.9995
 \end{array}
\end{equation}

\par\medskip
\noindent\textbf{Step 1: From $0.405$ to $0.21$.}\enspace
For $0.21<D\le0.405$ use $W_0=4.38$. At $0.60,0.90$ take $V<1.05,3.60$
respectively in \eqref{cap2}, with the first tangent of \eqref{tangL},
$d=0.405$, $g=5.34$, $\nu=0.69$ and $\omega=2.35\cdot0.94$. The choice of
$\omega$ follows from the test \eqref{sum:e1761}. We obtain $d_i>0.82$ at
$0.60$ and $d_i>0.055$ at $0.90$. Use \eqref{smallcap} below $0.60$ and
\eqref{weight} above $0.90$. We get $18\max_{1\le i\le n-1}x_i\le1.24$.

Return to $\chi,B_i'$ and $b'$ in \eqref{sum:chi}. Use $U=Q_*^{-2}$ with
$Q_*$ from \eqref{last:final18} at the upper endpoint $d$ of each interval.
Take
\begin{equation}\label{last:e1173}
 q_0=Q_*-0.0126,\qquad M=(0.65^{-2}-U)/k,
\end{equation}
with $k$ linear in $D$ between the knots in \eqref{last:lastk}. Write $j$
for a lower bound on $M/(D+0.02861)$ as in \sect{weighted20}.
\begin{equation}\label{last:lastk}
 \begin{array}{c|rrrrrr}
 d&0.405&0.37&0.34&0.30&0.255&0.21\\ \midrule
 k&4.75&5.62&6.45&7.90&10.15&13.85\\
 l_0&2.126&2.174&2.210&2.264&2.317\\
 j&0.570&0.547&0.507&0.463&0.407
 \end{array}
\end{equation}

At the right endpoint and beyond we use
\begin{equation}\label{last:e1187}
             \frac{0.20M\exp(-8.76/\gamma)}{b'}>\frac{2\cdot0.0126}{q_0^3}
\end{equation}
by the argument for \eqref{last:e466}, with $q_0$ given by
\eqref{last:e1173}. To verify \eqref{last:e1187}, put
$a=(0.80-d)/(d+0.02861)$. The logarithm of the left side divided by
$0.20j\exp(-8.76/g)$ is at least
\begin{equation}\label{last:e1191}
         au+(8.76/g)\left(1-\exp(-(d-(1+d)u)_+)\right)
\end{equation}
by \eqref{sum:chi} and the bound on $x$ in \eqref{entropyexp}. Up to
$u=0.24$ use concavity of \eqref{last:e1191} on either side of $u=d/(1+d)$.
For $u>0.24$ replace $au$ by
$-\log(1-0.24a-0.24^2/(2(d+0.02861)))$ since $G\le du-u^2/2$.

At $0.65$ use \eqref{test20} with $s,\theta,\nu,\mu,c$ from
\eqref{sum:e3887} and the proof of \eqref{sum:e3905}, with the correction
\eqref{last:e472}. Namely use $\sigma=0.94(1+\rho)$, $J_1=\sigma+0.236$,
$J_2=0.72\sigma$, $l=l_0+0.94(d-D)$, $d_0=D$. Here $V(0.65)<1.21$ and
$l_0\le0.94(\log(g/1.21)+(1+\rho)d+P)+0.185$. Use \eqref{sum:chord} for $kD$
on both sides. For instance in the first interval at $D=0.37$ the corrected
left side is above $0.30$ and the right side is below $0.16$.

\par\medskip
\noindent\textbf{Step 2: Curvature and the sums.}\enspace
In \eqref{curvature} we have $1.394<B<1.395$, $H<1.717$, $v/z<0.523$,
$v/y<0.375$. Since $a\le0.83(1-0.23\exp(-v))$, the two bounds from
\eqref{sum:e3609} and \eqref{sum:e3614} are at most $1.54+0.55y$ and $2.10$
through $y=1.8$, and $1.65+0.562y$ and $2.40$ throughout. On successive
intervals ending at $y=1.2,1.45,1.8$ use $\eta_1\ge1.36,1.55,1.75$
respectively with $w\ge0.44,0.32,0.15$. Thus
$(1+w)\eta_1+(1-w)/\sqrt{1+y^2}$ suffices on the first two intervals. On the
third use $z/(H\sin z)\ge0.69$ since $z>1.039$. Through $y=2.19$ use
$0.80y+0.59+z/1.717$.

In the second half up to $3\pi/4$ use $w\ge-0.72x$ with $x=z-\pi/2$ and
$1/(H\sin z)\ge0.582+0.291x^2$. Thus
\begin{equation}\label{last:e1203}
           A/z\ge1.976-0.586x+0.291x^2\ge1.90-0.30x .
\end{equation}
Compare the right side of \eqref{last:e1203} with $1.65/(1.57+x)+0.785$ at
the endpoints. Thereafter $1/(H\sin z)>1$.

By \eqref{insert33} we may take the four weights $0.672,0.78,0.89,1$ at
$0.50,0.55,0.60,0.65$ respectively, since $0.94Aj>0.79$ throughout. In the
order of the four radii we have $S(r)>0.770,0.760,0.730,0.700$ respectively,
by \eqref{sum:lower20} with $X_r\le1.24/18$. At $0.50$ take $V<0.78$,
$l=2.53$ and $K=1.77$ in the initial comparison, using \eqref{last:e472}.
Indeed the right side in the test for $K$ with $\sigma=1.147$ and
$J_1=\sigma+0.236$ is below $0.007$. With $\mu_0>0.407$, $w>0.396$ the cubic
comparison \eqref{sum:e3827} with $\alpha=0.80$, $n=18$ gives $v_0=0.65$.
Thus the lower sum exceeds
\begin{equation}\label{last:e1209}
        0.65\cdot0.931+0.022\cdot0.770+0.108\cdot0.760+0.11(0.730+0.700)>0.861 .
\end{equation}
The upper bound $(17/18)\exp(-D)(U+M)$ is less than $0.859$ at both
endpoints of each interval in \eqref{last:lastk}, hence throughout by
convexity. This contradicts \eqref{last:e1209}, so $D\le0.21$.

\par\medskip
\noindent\textbf{Step 3: From $D\le0.21$ to $D<0.021$.}\enspace
At $d=0.21,0.15,0.08$ use $h=Q_*-0.0012$ and $W_0=7.71$. In \eqref{cap2}
start at $0.45,0.43,0.40$, respectively. Up to $0.70$ use the first tangent
of \eqref{tangL} with $\nu=0.77$. From $0.70$ to $h$ use
$L(v)\ge0.70\log(1/v)+0.435$ with $\nu=0.54$. Before multiplying by the
tangent slope take $\omega=2.20,2,2$ in order. Interpolation follows from
\eqref{rad:logconv}. Use $V<0.54,0.59,0.62,1.30,10.60$ at
$0.40,0.43,0.45,0.70,h$ respectively, since $E_{7.71}(5.30)<0.0012$. This
gives
\begin{equation}\label{last:e1216}
        18x_i\le\kappa\quad(q_i\le h),\qquad \kappa=0.91,0.86,0.81,
\end{equation}
respectively. For example at $h$ the three lower bounds on $d_i$ exceed
$0.11,0.18,0.28$. By \eqref{last:e1216} and \eqref{weight} the counting
argument in \eqref{sum:count} yields
\begin{equation}\label{last:count18}
              1-\exp(-D)\le \frac{18(1-h^2)}{17(1-\kappa h^2)}.
\end{equation}
Starting with $D\le0.21$, the last three columns of \eqref{last:final18}
give $h=0.9943,0.9968,0.9983$, respectively. Take $\kappa=0.91,0.86,0.81$
in the same order as $h$. The right-hand
side of \eqref{last:count18} is then less than
$0.11995,0.04651,0.01867$, respectively. For
$d=0.15,0.08,0.021$ each upper bound is less than the
corresponding $d-d^2/2\le1-e^{-d}$. Successive substitution gives
$D<0.15$, then $D<0.08$, and finally $D<0.021$. By
\eqref{last:count18} and \eqref{last:deficit},
\[
 E\le17(1-e^{-D})<17\cdot0.01867<2/5 .\qquad\square
\]

\section{Rigidity of the critical points}\label{sec:close}

\subsection{Proof of Proposition~\ref{bridge}}\label{proof:cubic}

We use the normalization of \sect{sec:notation}. The proof of
\eqref{deficit} does not require \eqref{bad}. Set $a_i=x_i|\zeta_i|^2/n$. By
\eqref{hand:base}, $0\le a_i\le1$ and
\[
 E=\sum_{i=1}^{n-1}(1-a_i).
\]
Suppose $E\le2/5$. Then every $a_i$ is positive, so all critical points lie
in $\Omega$. Since $\prod_{i=1}^{n-1}a_i\ge1-E$, we have
\[
 \sum_{i=1}^{n-1}(-\log a_i)\le L,\qquad L=-\log(1-E).
\]
Take $s=1$ in Corollary~\ref{energy}, put $b=\varphi(0)$,
and let $\beta_i=\varphi^{-1}(\zeta_i)$. The identity for $x_i$
in \eqref{cut:xcenter} follows from conformal invariance for
any such map. Since $\zeta_i=b(1-\beta_i)e^{F(\beta_i)}$,
the reproducing property of $K_{\beta_i}$ and \eqref{dir} give
\[
    \|K_{\beta_i}-F\|_{\mathcal D}^2
    =\|F\|_{\mathcal D}^2-\log(1-|\beta_i|^2)-2\Rea F(\beta_i)
    \le\log\frac{n}{x_i|\zeta_i|^2}=-\log a_i .
\]
For $i\ne j$ put
\begin{equation}\label{last:distance}
   T_{ij}=-\log(1-\rho(\beta_i,\beta_j)^2)
         =\|K_{\beta_i}-K_{\beta_j}\|_{\mathcal D}^2 .
\end{equation}
The triangle inequality in \eqref{last:distance} gives $T_{ij}\le 2(-\log
a_i-\log a_j)\le2L$. To control all pairs at once, expand the squares about
$F$.
\begin{equation}\label{last:pairs}
    \sum_{1\le i<j\le n-1}T_{ij}
    =(n-1)\sum_{i=1}^{n-1}\|K_{\beta_i}-F\|_{\mathcal D}^2
    -\left\|\sum_{i=1}^{n-1}(K_{\beta_i}-F)\right\|_{\mathcal D}^2
    \le(n-1)L .
\end{equation}
If $E=0$, then \eqref{last:pairs} forces all the $\beta_i$ to coincide.
Since $p(\zeta_*)=1$, the left side of \eqref{deficit} vanishes. We may
therefore assume $E>0$.

\par\medskip
\noindent\textbf{Step 1: Estimate the distances along a geodesic.}\enspace
Fix $\beta_i\ne\beta_j$. Parametrize the hyperbolic geodesic from $\beta_i$
to $\beta_j$ by $z(s)$, $0\le s\le1$, with constant speed $R$ in the metric
$|\dd z|/(1-|z|^2)$. Put
\begin{equation}\label{last:geodesic}
 t=\frac{T_{ij}}{2L},\qquad H=\frac{4-t}{3}L,\qquad
 X(s)=\frac1{n-3}\sum_{\substack{1\le k\le n-1\\k\notin\{i,j\}}}-\log(1-\rho(z(s),\beta_k)^2).
\end{equation}
By \eqref{last:distance} and \eqref{last:geodesic}, $0<t\le1$ and $\log\cosh
R=tL$, since $\rho(\beta_i,\beta_j)=\tanh R$. The sum $(n-3)(X(0)+X(1))$
contains exactly the terms of \eqref{last:pairs} with one index in $\{i,j\}$
and one outside. Hence
\begin{equation}\label{last:endpoints}
           X(0)+X(1)\le\frac{(n-1)L-T_{ij}}{n-3}\le H<\log 2 .
\end{equation}
For the second inequality in \eqref{last:endpoints} use
$1+2(1-t)/(n-3)\le(4-t)/3$. For the strict inequality use $L\le\log(5/3)$
and $(5/3)^4<8$.

A disk automorphism takes $\beta_i$ to $0$, $\beta_j$ to $\tanh R$ and
$z(s)$ to $\tanh(Rs)$. If $w$ is the image of $\beta_k$, its contribution to
the sum in \eqref{last:geodesic} is
\begin{equation}\label{last:logkernel}
  2\log|\cosh(Rs)-\bar w\sinh(Rs)|-\log(1-|w|^2).
\end{equation}
Differentiating \eqref{last:logkernel} twice gives
\[
 2R^2\Rea\left(1-
 \left(\frac{\tanh(Rs)-\bar w}{1-\bar w\tanh(Rs)}\right)^2\right)
 \ge 2R^2\bigl(1-\rho(z(s),\beta_k)^2\bigr).
\]
In particular $X$ is convex, so $X(s)\le H$ by \eqref{last:endpoints}.
Averaging the second derivatives and applying Jensen's inequality to
$x\mapsto e^{-x}$ gives
\[
 X''(s)\ge 2R^2e^{-X(s)}\ge R^2\ge 2tL,
\]
where the last inequality follows from $\log\cosh R\le R^2/2$. Convexity of
$X(s)-tLs^2$ now gives
\begin{equation}\label{last:geodesicchord}
        X(s)\le (1-s)X(0)+sX(1)-tLs(1-s).
\end{equation}
The correction $tLs(1-s)$ in \eqref{last:geodesicchord} is largest at
$s=1/2$ (Figure~\ref{fig:geodesic-chord}), where the weight $s(1-s)$
in \eqref{last:difference} also attains its maximum.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[sm diagram]
  \begin{scope}[x=1.9cm,y=1.9cm]
    \fill[smBlue!4] (0,0) circle[radius=1];
    \draw[sm curve] (0,0) circle[radius=1];
    \draw[sm guide] (1.25,0) ++(126.8699:0.75)
      arc[start angle=126.8699,end angle=233.1301,radius=0.75];
    \draw[sm cut] (1.25,0) ++(154:0.75)
      arc[start angle=154,end angle=206,radius=0.75];
    \coordinate (P) at ({1.25-0.75*cos(26)},{0.75*sin(26)});
    \coordinate (Q) at ({1.25-0.75*cos(26)},{-0.75*sin(26)});
    \node[sm dot] at (P) {} node[above left] at (P) {$\beta_j$};
    \node[sm dot] at (Q) {} node[below left] at (Q) {$\beta_i$};
    \node[sm dot,fill=smRust] at (0.5,0) {};
    \node[left=1pt,smRust] at (0.5,0) {$z(1/2)$};
    \node[smBlue] at (-0.54,0.17) {$\D$};
  \end{scope}
  \begin{scope}[shift={(4.23cm,-1.47cm)},x=7.5cm,y=4.8cm]
    \coordinate (P) at (0,0.4);
    \coordinate (Q) at (1,0.55);
    \draw[sm axis] (-0.06,0)--(1.105,0) node[right] {$s$};
    \draw[sm axis] (0,-0.025)--(0,0.70);
    \draw[sm guide] (Q)--(1,0) node[below] {$1$};
    \draw[sm guide] (0.5,0.325)--(0.5,0) node[below] {$1/2$};
    \node[below] at (0,0) {$0$};
    \fill[smSea!11] (Q)--(P) plot[domain=0:1,samples=41]
      (\x,{0.4+0.15*\x-0.60*\x*(1-\x)})--cycle;
    \draw[sm curve] (P)--(Q) node[midway,sloped,above=1.5pt]
      {$(1-s)X(0)+sX(1)$};
    \draw[sm cut] plot[domain=0:1,samples=41]
      (\x,{0.4+0.15*\x-0.60*\x*(1-\x)});
    \draw[smRust,<->,line width=0.65pt] (0.5,0.325)--(0.5,0.475)
       node[midway,right=1.5pt] {$tL/4$};
    \node[sm dot] at (P) {} node[left] at (P) {$X(0)$};
    \node[sm dot] at (Q) {} node[right] at (Q) {$X(1)$};
    \node[smSea,fill=white] at (0.5,0.143) {$(1-s)X(0)+sX(1)-tLs(1-s)$};
  \end{scope}
\end{tikzpicture}
\caption{A hyperbolic geodesic and the chord bound in
\eqref{last:geodesicchord}. The lower curve on the right represents the
quadratic upper bound for $X(s)$. Its vertical distance from the chord
is largest at the hyperbolic midpoint.}
\label{fig:geodesic-chord}
\end{figure}

\par\medskip
\noindent\textbf{Step 2: Integrate along the geodesic.}\enspace
Apply Lemma~\ref{productder} to $1-p\circ\varphi$. The two factors
corresponding to $i,j$ are $\tanh(Rs)\le Rs$ and $\tanh(R(1-s))\le R(1-s)$.
For the other $n-3$ factors, the arithmetic--geometric mean inequality gives
\[
    \left(\prod_{\substack{1\le k\le n-1\\k\notin\{i,j\}}}\rho(z(s),\beta_k)^2\right)^{1/(n-3)}
    \le 1-\frac1{n-3}\sum_{\substack{1\le k\le n-1\\k\notin\{i,j\}}}\bigl(1-\rho(z(s),\beta_k)^2\bigr)
    \le 1-e^{-X(s)} .
\]
Writing $X=X(s)$, we claim that
\begin{equation}\label{last:product}
 (1-\exp(-X))^{(n-3)/2}
       \le 0.71^{n-9}(1-\exp(-H))^3(X/H)^2 .
\end{equation}
Indeed, $1-e^{-X}\le1-e^{-H}<1/2<0.71^2$ by \eqref{last:endpoints}. For the
remaining three powers use $x/(e^x-1)\ge\log 2>2/3$ on $(0,H]$, so that
$(1-e^{-x})/x^{2/3}$ is increasing. Inserting \eqref{last:product} into the
derivative bound and using $|z'(s)|/(1-|z(s)|^2)=R$ gives
\begin{equation}\label{last:difference}
 |p(\zeta_i)-p(\zeta_j)|\le nR^3\cdot 0.71^{n-9}(1-\exp(-H))^3
               \int_0^1 s(1-s)(X(s)/H)^2\dd s .
\end{equation}

Set $b=tL/H=3t/(4-t)$. By \eqref{last:endpoints} we can increase the
endpoint values in \eqref{last:geodesicchord} until their sum is $H$. The
square of the resulting upper bound for $X(s)$ is convex in $X(0)$ with
$X(1)=H-X(0)$. Its weighted integral is therefore largest at $X(0)=0$ or
$H$. The substitution $s\mapsto1-s$ interchanges the two choices. Taking
$X(0)=H$ bounds the integral in \eqref{last:difference} by
\begin{equation}\label{last:integralbound}
          \int_0^1 s(1-s)^3(1-bs)^2\dd s
                       =\frac1{20}-\frac b{30}+\frac{b^2}{140} .
\end{equation}
\par\medskip
\noindent\textbf{Step 3: Obtain the cubic bound.}\enspace
We use
\begin{equation}\label{last:radius}
 R\le\sqrt t\log 3,\qquad 1-\exp(-H)\le (4-t)E/3.
\end{equation}
Since $\log\cosh R=tL\le\log(5/3)$, we have $R\le\log 3$.
For $R>0$ the derivative of $2\log\cosh R-R\tanh R$ is
$(\sinh R\cosh R-R)/\cosh^2 R>0$. Hence $(\log\cosh R)/R^2$
decreases, and comparison at $R=\log3$ gives
$R^2\le t(\log3)^2$. The case $R=0$ is immediate.
For the second bound in \eqref{last:radius}, concavity of
$1-e^{-x}$ gives $1-e^{-H}\le(H/L)(1-e^{-L})$ when
$H\ge L>0$. Now $H/L=(4-t)/3$ and $1-e^{-L}=E$.

For $0\le t\le1$ we have
\begin{equation}\label{last:cubic}
 t^{3/2}\left(\frac{4-t}3\right)^3
 \left(\frac1{20}-\frac b{30}+\frac{b^2}{140}\right)<\frac1{36}.
\end{equation}
To verify \eqref{last:cubic}, replace $\sqrt t$ by $(1+t)/2$, substitute
$b=3t/(4-t)$, and multiply by $7560$. With $y=1-t$ it suffices to check
\[
 180+102y-184y^2-180y^3+52y^4+30y^5
 \le 180+102y-184y^2<210.
\]
Substitution of \eqref{last:integralbound}, \eqref{last:radius} and
\eqref{last:cubic} into \eqref{last:difference} yields
\[
 |p(\zeta_i)-p(\zeta_j)|
 \le\frac{n\,0.71^{n-9}(\log3)^3}{36}E^3
 \le\frac{3E^3}{n}.
\]
Indeed $n^2\,0.71^{n-9}$ decreases for $n\ge9$ and $81(\log3)^3<108$. The
bound also holds when $\zeta_i=\zeta_j$. Taking $\zeta_j=\zeta_*$ and using
$p(\zeta_*)=1$ proves \eqref{deficit}.
\hfill$\square$

\subsection*{A quantitative consequence}
Assume $n\ge9$ and put $r=|\zeta_1|$ and $\eta=1-r^2/n^2$.
The bound $0\le E\le n\eta$ in \eqref{intro:linear} uses only
Proposition~\ref{intro:poisson}. Thus if $0\le\eta\le2/(5n)$, then
$E\le2/5$ and $3E^3/n\le0.48\eta$. Applying \eqref{deficit}
at $\zeta_1$ gives
\begin{equation}\label{last:stability}
 n\max_{1\le i\le n-1}|p(\zeta_i)/\zeta_i|
 \ge\frac{1-3E^3/n}{\sqrt{1-\eta}}
 \ge\frac{1-0.48\eta}{1-\eta/2}\ge 1+\eta/50 .
\end{equation}
To interpret \eqref{last:stability} before normalization, divide the
distance from $a$ to the nearest critical point by the radius of convergence
of the local inverse of $z\mapsto(p(a+z)-p(a))/p'(a)$ fixing zero. The
quotient is $r$.

\subsection{Proof of Proposition~\ref{intro:concentration}(ii) for \texorpdfstring{$n\ge20$}{n >= 20}}\label{proof:concentration}

We now assume \eqref{bad}. If $D=0$, then $t_i=1$ for every $i$ by
\eqref{sum:mass} and \eqref{weight}. All critical points lie in $\Omega$,
and \eqref{dist} gives $F=K_{\beta_i}$ for every $i$. The centering
condition in \eqref{rad:weights} forces the common value of the $\beta_i$ to
be zero. Thus the product in \eqref{intro:disk} is $|z|^{n-1}$, which
satisfies the claimed bound.

Suppose $D>0$. We first consider $n\ge52$. The fifth row of
\eqref{sum:final52} gives $D<0.06$ and $Q\ge0.999$. Taking $d=D$ in
\eqref{rad:powerpars} gives $\ell>0.86$ and $U_0<1.64$. We also have
\begin{equation}\label{last:vbound}
 v\le\frac{\sigma_0+\tau}{1+\tau\sigma_0},
 \qquad v/\sigma_0\le 1+(\sigma_0^{-1}-\sigma_0)D .
\end{equation}
Indeed, at fixed $C_0$ the right side of the identity in \eqref{rad:arct}
decreases with $u$, since $\arctanh x/x$ increases with $x$. Applying
\eqref{hand:ratio} gives the first inequality in \eqref{last:vbound}. The
second inequality in \eqref{last:vbound} follows from $\tau\le D$. Inserting
\eqref{last:vbound} into \eqref{hand:power} and using $\log(1+x)\le x$ gives
\begin{equation}\label{lastdegree}
                \gamma/n\ge 1-2.18D-2.39/n>0.812 .
\end{equation}

\subsection{A bound for the central value in terms of \texorpdfstring{$n$}{n}}
Put $\rho=D+1/n$. We claim that
\begin{equation}\label{near}
                         Q\ge 1-0.007\rho .
\end{equation}
Suppose $Q<Q_*=1-0.007\rho$. We apply the boundary comparison in
\sect{sec:steps}. Since $W>0.289n$ and $3e^{-0.289n}<0.001/n$ for $n\ge52$,
we may take $j=0.001/n$ and $C=2.01$ in \eqref{jmean}. First,
\eqref{lastdegree} and $a_0=e^{-D}\ge1-D$ give
\begin{equation}\label{last:aone}
 a\ge\frac{\gamma a_0}{n(1+0.001/n)}\ge 1-3.18D-2.40/n .
\end{equation}
For a second bound, set the coefficient of $\hat d-\delta$ in \eqref{abound}
equal to zero. We have $G\le Du$ by \eqref{cut:centerbounds} and $u'\ge
e^{-D}u$ by $t_i\le1$. Thus $G\le Au'$ for $D<0.06$, and \eqref{abound}
gives
\begin{equation}\label{last:atwo}
 a\ge(31.55/36)\exp(-2D-0.001/n)>0.776 .
\end{equation}
Since $y_*=\log(1/(0.007\rho))\le\log(n/0.007)<0.172n$, we have
$\exp(-2y_*/\gamma)>0.59>u$. Take $K=\pi/(2W)$ and put $v=Ky_*$. Combining
\eqref{last:aone} and \eqref{last:atwo} allows us to use $f_1(z)\le k\log z$
in \eqref{jtest} with
\begin{equation}\label{last:slope}
 a_*=\max(0.776,1-3.18D-2.40/n),\qquad k=\frac{1-a_*}{2a_*}\frac{\tan v}{v}.
\end{equation}
Since $v<0.936$, we have $\tan v/v<1.46$. Formula \eqref{last:slope} gives
$k<0.212$ and $k/\epsilon<262$, where $\epsilon=1-Q_*^2>0.01399\rho$. For
the ratio use $1-a_*\le3.18\rho$. The minimum of $1+\epsilon(z-1)-k\log z$
over $z>0$ occurs at $z=k/\epsilon$ and satisfies
\begin{equation}\label{last:positive}
 1-\epsilon+k(1-\log(k/\epsilon))
        >0.998-0.212(\log262-1)>0 .
\end{equation}
The strict positivity in \eqref{last:positive} verifies \eqref{jtest},
contradicting $Q<Q_*$. This proves \eqref{near}.

\subsection{A semicircle depending on \texorpdfstring{$n$}{n}}
To estimate $S(r)$ in \eqref{cut:semibound}, choose
\begin{equation}\label{last:semipar}
 B=2.70\sqrt n,\qquad r=2/(1+B),\qquad h=1-0.009\rho,\qquad U=1+0.0181\rho .
\end{equation}
If $q_i>h$, then $nx_i=t_i/q_i^2\le Ut_i$ since $h^{-2}\le U$ by
\eqref{last:semipar}. For $i\in I$ we claim
\begin{equation}\label{lastcap}
  r\le q_i\le h\quad\Longrightarrow\quad
  nx_i<0.83 .
\end{equation}
Let $q=q_i$. For $r\le q\le0.90$, apply \eqref{hand:small} with
$Q_*=0.9994$. Since $V(q)/q$ is increasing, we have $V(q)\le Cq$ with
$C=1.082,1.12,1.52,2.13$ on $[r,0.12],[0.12,0.15],[0.15,0.5],[0.5,0.75]$,
respectively. For $0.75\le q\le0.90$ use $V(q)\le2.9$.
With $T=\log(31.55n/(36V(q)))$, combine \eqref{hand:small}, \eqref{degree}
and \eqref{hand:simple} to get
\begin{equation}\label{last:radicand}
 \sqrt{d_i}\ge\sqrt{T-0.12+2d_c}-\sqrt {d_c}-(0.06-d_c)/\sqrt2
                  \ge\sqrt T-\sqrt{0.06}.
\end{equation}
The middle expression in \eqref{last:radicand} decreases on $0\le
d_c\le0.06$ since $T>2.55$. Evaluating it at $d_c=0.06$ and using
$nx_i=e^{-d_i}/q^2$ gives
\begin{equation}\label{last:rsmall}
 nx_i\le q^{-2}\exp(-(\sqrt T-\sqrt{0.06})^2) .
\end{equation}
On the first four intervals replace $V(q)$ by $Cq$ in \eqref{last:rsmall}.
The right side decreases with $q$ since its logarithmic derivative in $\log
q$ is $-1-\sqrt{0.06/T}$. At $q=r$ its derivative in $\log n$ after taking
logs is $v-1+(1+v)\sqrt{0.06/T}<0$, where $v=-\dd\log r/\dd\log n<1/2$. On
$[0.75,0.90]$ take $V(q)\le2.9$, leaving only $q^{-2}$ dependent on $q$ in
\eqref{last:rsmall}. Evaluating \eqref{last:rsmall} at the five left
endpoints with $n=52$ gives upper bounds strictly below
$0.83,0.76,0.78,0.28,0.29$, respectively.

For $0.90\le q_i\le h$ we have $|Y(\beta_i)|\ge0.002\rho\ge0.002/n$ by
\eqref{near} and \eqref{rad:squeeze}. Put $y=\log(500n)-1.85$. Then
$8.10<y<0.194n$ and $E_W(y)<0.002/n$ since $(W/\pi)\sin(\pi y/W)>0.40y$ and
$\arsinh(0.40y)>1.85$. Hence $T_i>L(2y/\gamma)>0.96$. By
\eqref{hand:simple}, $d_i>(\sqrt{0.96}-\sqrt{0.06})^2$. Thus
$nx_i<0.90^{-2}\exp(-0.54)<0.83$, completing the proof of \eqref{lastcap}.

The choice of $B$ in \eqref{last:semipar} gives $nt^2<0.412$ and $J<1.445$
in Lemma~\ref{hand:semicircle}. Combining \eqref{lastcap} with $nx_i\le
Ut_i$ for $q_i>h$ gives
\[
 nx_i\mathbf{1}_{\{q_i>r\}}\le 0.83+(U-0.83)t_i .
\]
The inequality holds also for $\zeta_i\notin\Omega$ since $x_i=0$. Sum over
$i$ and use \eqref{sum:mass} and $nX_r\le U$ in \eqref{cut:semibound} to
obtain
\begin{equation}\label{last:sumcut}
 n-0.412\le(n+0.445)U-(U-0.83)(n-1)(1-e^{-D}).
\end{equation}
Substituting \eqref{last:semipar} into \eqref{last:sumcut} and using
$1-e^{-D}\ge0.97D$ gives
\begin{equation}\label{last:nD}
 0.17(n-1)(1-e^{-D})\le 0.857+0.0183(nD+1),\qquad nD<6.2 .
\end{equation}
If $\zeta_i\notin\Omega$ or $q_i\le r$ for some $i$, then at most $n-2$
terms in $S(r)$ are nonzero. Since each is at most $U/n$,
\eqref{cut:semibound} and \eqref{last:nD} imply
\begin{equation}\label{last:excluded}
            n-0.412\le(n-0.555)U,\qquad
            0.143\le 0.0181(nD+1)<0.131 ,
\end{equation}
The contradiction in \eqref{last:excluded} shows that every $\zeta_i$
belongs to $\Omega$ and every $q_i$ exceeds $r$.

\subsubsection{The common disk estimate}
We can now use \eqref{hand:base} without a cut. Let $j$ maximize $x_j$. In
the sum $n\sum_{k=1}^{n-1}x_k+nx_j$, each of the $n$ terms is at most $U$
and the sum is at least $n$. Removing one occurrence of $nx_i$ gives, by
\eqref{last:nD},
\[
 nx_i\ge n-(n-1)U=1-0.0181(n-1)\rho>0.869 .
\]
Since $q_i>r$, inequality \eqref{lastcap} forces $q_i>h>0.999$. Hence
$t_i=nx_iq_i^2>0.867$, and \eqref{hand:simple} gives
\[
 T_i<\bigl(\sqrt{-\log 0.867}+\sqrt{0.06}\bigr)^2<0.40 .
\]
It follows that $|\beta_i|=\sqrt{1-e^{-T_i}}<0.58$.

For $20\le n\le34$, Sections~\ref{manual:thirties}--\ref{manual:lower} give
$D<0.06$, $\zeta_i\in\Omega$ and $|\beta_i|<0.60$ for every $i$. For $35\le
n\le51$ the two rows of \eqref{sum:final35} give $D<0.03$ by
\eqref{sum:count}, and the refinement with $Q_*=0.999$ in \sect{sec:steps}
gives $\zeta_i\in\Omega$ and $|\beta_i|<0.60$.

We may now treat all $n\ge20$ together. By \eqref{hand:ratio}, $u\le\tanh
D<0.06$ and $C_0>0.94$. For $s=|z|<1$, the base $(s^2+u)/(1+us^2)$ in
\eqref{hand:mass} increases with $u$ and is less than one. The exponent
$(n-1)C_0/(2(1-u))$ exceeds $0.47(n-1)$. Replacing $u$ in the base by $0.06$
and the exponent by $0.47(n-1)$ proves \eqref{intro:disk}.\hfill$\square$

\section{Proof of Lemma~\ref{variance}}\label{sec:var}
The proof in \sect{sec:close} completes the analytic argument for $n\ge18$.
We turn to $12\le n\le17$. The only computations needed for
Lemma~\ref{variance} are interval comparisons. We describe the inequalities,
give the error bounds and link each comparison to the program that checks
it.

Assume \eqref{bad} and suppose that at least two critical points are
distinct. If \eqref{intro:spread} fails, division by $|\zeta_1|^2$ gives
\begin{equation}\label{last:spread}
 2\left|\sum_{i=1}^{n-1}\frac1{\zeta_i}\right|^2
 \ge (n-1)\sum_{i=1}^{n-1}\frac1{|\zeta_i|^2}.
\end{equation}
In particular $W_1>0$. As in \sect{sec:segments}, replace $p(z)$ by $a
p(z/a)$ throughout the proof, so that
\[
 p'(z)=\prod_{j=1}^{n-1}(1-\alpha_j z),\qquad
 \frac1{n-1}\sum_{j=1}^{n-1}\alpha_j=1 .
\]
Since $v=(n-1)W_2/W_1^2-1$, inequality \eqref{last:spread} is equivalent to
$v\le1$. Distinct critical points give $v>0$. Applying Cauchy's inequality
to $\delta_i=-\sum_{1\le j\le n-1,\, j\ne i}\delta_j$ and to its real part yields
\begin{equation}\label{last:individual}
 |\delta_i|^2\le(n-2)v,\qquad |X_i|^2\le(n-2)v_x .
\end{equation}

We split the integral for $p(1/\alpha_i)$ at a real point $b$ independent of
$i$. The first segment gives a common lower bound for all the secants. For
$0<b\le1$, Lemma~\ref{lem:segments} gives
\begin{equation}\label{beta}
 n\Rea p(b)=T_0+\frac{v-2v_x}{n-2}T_2+
       \sum_{j=3}^{n-1}\frac{(-1)^j\Rea e_j}{\binom{n-1}{j}}T_j.
\end{equation}
Since $\sum_{i=1}^{n-1}\delta_i=0$, the arithmetic--geometric mean
inequality gives
\[
 \left|\prod_{i=1}^{n-1}(1+w\delta_i)\right|
 \le\left(\frac1{n-1}\sum_{i=1}^{n-1}|1+w\delta_i|^2\right)^{(n-1)/2}
 =(1+v|w|^2)^{(n-1)/2}.
\]
Cauchy's coefficient estimate is optimal here at $|w|^2=j/((n-1-j)v)$ for
$1\le j<n-1$. For $j=n-1$ let $|w|\to\infty$. We can also bound the
elementary symmetric mean of the $|\delta_i|$ by the corresponding power of
their quadratic mean. Taking the smaller bound gives
\begin{equation}\label{cauchy}
 |e_j|\le v^{j/2}\min\left\{\binom{n-1}{j},\sqrt{\frac{(n-1)^{n-1}}{j^j(n-1-j)^{n-1-j}}}\right\},
 \qquad 0^0=1 .
\end{equation}
Newton's identities also give $|e_3|\le((n-1)v)^{3/2}/3$ and
$|e_4|\le3((n-1)v)^2/8$.

\subsection{The choice of the endpoint}
Fix $0<L\le v\le V\le1$. Set $S=1+V$, $b=1/S$ and $k=(n-2)/2$. Let $0<F\le
n\Rea p(b)$. Write $y_i=|\alpha_i|^2$ and $C_i=|1-b\alpha_i|^2$. For a fixed
$i$ abbreviate $\alpha=\alpha_i$, $X=X_i$, $x=1+X$, $y=y_i$ and $C=C_i$. The
choice of $b$ eliminates the linear term in $t$ on the second segment
$z=b+t(1/\alpha-b)$. Indeed,
\begin{equation}\label{last:mean}
 \frac1{n-1}\sum_{j=1}^{n-1}|1-\alpha_j z|^2
 =1-2\Rea z+(1+v)|z|^2
 \le\frac{V}{S}+S|z-b|^2=\frac{V}{S}+\frac{SC}{y}t^2 .
\end{equation}
Keep the factor $1-\alpha z=(1-t)(1-b\alpha)$ in $p'(z)$ and apply the
quadratic mean bound to the other $n-2$ factors. Integrating along the
segment gives
\begin{equation}\label{endpoint}
 \sqrt y\,F\le 1+nC\int_0^1(1-t)
 \left[d+\frac{(n-1)SCt^2}{(n-2)y}-\frac{C(1-t)^2}{n-2}\right]^k\dd t,
 \qquad d=\frac{(n-1)V}{(n-2)S}.
\end{equation}
In \eqref{endpoint} the constant $1$ comes from $n|\alpha p(1/\alpha)|\le1$
in \eqref{bad}. The prefactor $nC$ comes from
$|\alpha|\,|1/\alpha-b|=|1-b\alpha|=\sqrt C$ and the factor kept in $p'$.

For $h,\eta\ge0$, call $i$ a candidate if
\begin{equation}\label{last:select}
 X_i\ge\eta+h(1+L-y_i).
\end{equation}
When $\eta=0$ a candidate exists, since the mean of $X_i$ is zero and the
mean of $y_i$ is $1+v\ge1+L$. Suppose $y_i\le H$ for every $i$. Put
$M=1+\eta+h(1+L)$ and define
\begin{equation}\label{last:candidate}
 r=\frac{2M}{1+\sqrt{1+4hM}},\quad
 y_\circ=\frac{2M-1+(n-2)V}{1+2h},\quad
 g(y)=\left(1-\frac{2(M-hy)}S+\frac{y}{S^2}\right)_+ ,
\end{equation}
where $u_+=\max(u,0)$. At a candidate, $\sqrt y\ge x\ge M-hy$, so $\sqrt
y\ge r\ge1$ and $C=1-2x/S+y/S^2\le g(y)$. By \eqref{last:individual},
$2x\ge1+y-(n-2)V$. The resulting affine upper bound for $C$ decreases with
$y$ and meets the affine part of $g$ at $y_\circ$ in \eqref{last:candidate}.
Thus $r^2>H$ rules out all candidates. Otherwise it suffices to check
\begin{equation}\label{last:range}
 r^2\le y\le\max\{r^2,\min(y_\circ,H)\}.
\end{equation}
Indeed, if $y$ exceeds the right endpoint of \eqref{last:range}, we can
reduce $y$ to that endpoint with $C$ fixed. The left side of
\eqref{endpoint} decreases, the right side increases, and the decreasing
affine bound ensures that $C\le g(y)$ still holds.

\begin{lem}\label{convex}
On a subinterval $[u,w]$ of the interval in \eqref{last:range} let $G$ be a
nondecreasing affine majorant of $g$. Take $0\le
c\le\min(G(u)/(n-2),2d/(k+1))$. There is no candidate with $y\in[u,w]$ if,
for $y=u,w$,
\begin{equation}\label{test}
 \sqrt y\, F>1+E(y),\quad
 E(y)=nG(y)\int_0^1(1-t)
 \left[d+\frac{(n-1)SG(y)t^2}{(n-2)y}-c(1-t)^2\right]^k\dd t .
\end{equation}
\end{lem}
\begin{proof}
Fix $y\in[u,w]$ and write $C=\lambda G(y)$ with $0\le\lambda\le1$. Set
$B=(n-1)SG(y)/((n-2)y)$. Replacing $C/(n-2)$ by $\lambda c$ in
\eqref{endpoint} increases the bracket to $Q=d+\lambda(Bt^2-c(1-t)^2)$.
Since $c\le2d/(k+1)$, we have $Q\ge0$. Moreover,
\[
 \frac{\dd}{\dd\lambda}\left(\lambda\int_0^1(1-t)Q^k\dd t\right)
 =\int_0^1(1-t)Q^{k-1}
 \bigl[d+(k+1)\lambda(Bt^2-c(1-t)^2)\bigr]\dd t .
\]
The function $Q^{k-1}$ increases in $t$, whereas $(1-t)^2$ decreases. Hence
the mean of $(1-t)^2$ with weight $(1-t)Q^{k-1}$ is at most its mean with
weight $1-t$, namely $1/2$. The derivative is nonnegative because
$d-(k+1)c/2\ge0$. Taking $\lambda=1$ gives the upper bound $1+E(y)$ in
\eqref{test}.

For fixed $t$, the function $z\mapsto z[d-c(1-t)^2+(n-1)St^2 z/(n-2)]^k$ is
convex for $z\ge0$. Its perspective, obtained by substituting $G(y)/y$ and
multiplying by $y$, is convex in $y$. Thus $E$ is convex, whereas $\sqrt y
F$ is concave. The strict inequality in \eqref{test} at $u$ and $w$
therefore holds throughout $[u,w]$, contradicting \eqref{endpoint}.
\end{proof}

Suppose $X_i\le B$ for all $i$ and Lemma~\ref{convex} excludes every
candidate for a given pair $(h,\eta)$. We can then improve the bound on
$v_x$ by
\begin{equation}\label{feedback}
 v_x\le\sqrt{(n-2)v_x}\,\eta+Bh(H-1-L).
\end{equation}
To prove \eqref{feedback}, multiply the strict reverse of
\eqref{last:select} by the nonnegative factor $B-X_i$ after moving $X_i$ to
the right. Since $y_i\le H$,
\[
 \begin{aligned}
 v_x+B\bigl(\eta+h(1+L-H)\bigr)
 &\le\frac1{n-1}\sum_{i=1}^{n-1}(B-X_i)
   \bigl(\eta+h(1+L-y_i)-X_i\bigr)\\
 &\le\bigl(B+\sqrt{(n-2)v_x}\bigr)\eta .
 \end{aligned}
\]
For the last inequality use \eqref{last:individual} and the fact that the
second factor is positive and has mean $\eta+h(L-v)\le\eta$. If $h=0$, the
failure of \eqref{last:select} also gives $X_i<\eta$. Finally,
$X_i\ge-(n-2)B$ since $\sum_{i=1}^{n-1}X_i=0$. Averaging
$(B-X_i)(X_i+(n-2)B)\ge0$ gives $v_x\le(n-2)B^2$.

\subsection{A bound on the reciprocals and a lower bound for the first integral}
We first reduce the range of $y$ in \eqref{last:range}. We then bound $\Rea
p(b)$ by keeping track of the arguments of the factors in $p'$.

\begin{lem}\label{cap}
Assume \eqref{bad} and $12\le n\le17$. If the normalized reciprocals
$\alpha_i$ of \sect{sec:segments} have $v\le1$, then $|\alpha_i|<(5n+22)/40$
for every $i$.
\end{lem}
\begin{proof}
Suppose $|\alpha_i|\ge(5n+22)/40$ for some $i$. Put $A=(n-1)/\alpha_i$ and
$\beta_j=\alpha_j/\alpha_i$ for $1\le j\le n-1$, $j\ne i$. The mean of the $\beta_j$ is
$\mu=(A-1)/(n-2)$. Since $\sum_{j=1}^{n-1}|\alpha_j|^2=(n-1)(1+v)$, we have
\begin{equation}\label{last:Tdisk}
 T=\sum_{\substack{1\le j\le n-1\\j\ne i}}|\beta_j-\mu|^2
 \le\frac{2|A|^2}{n-1}-1-(n-2)|\mu|^2 .
\end{equation}
On the disk $|A|\le40(n-1)/(5n+22)$ we have $\Rea\mu<1$, and
\eqref{last:Tdisk} excludes $\mu=0$. Set $L_t=1-t\mu$, $M=1-\mu$ and
\[
 H_t=(n-(n-1)t)\mu-1+M^n/L_t^{n-1}.
\]
Define the products
\[
 S_t=\prod_{\substack{1\le k\le n-1\\ k\ne i}}(1-t\beta_k),
 \qquad
 S_{j,t}=\prod_{\substack{1\le k\le n-1\\ k\notin\{i,j\}}}(1-t\beta_k).
\] The first identity in \eqref{last:identities} follows by differentiation
and the relation $\sum_{1\le j\le n-1,\,j\ne i}(\beta_j-\mu)=0$.
The second follows by direct integration.
\begin{equation}\label{last:identities}
    (S_t/L_t^{n-2})'=-tL_t^{-n}\sum_{\substack{1\le j\le n-1\\j\ne i}}(\beta_j-\mu)^2S_{j,t},
    \qquad n(n-1)\mu^2\int_t^1(1-u)L_u^{n-2}\dd u=L_t^{n-1}H_t .
\end{equation}
Integrate the first identity in \eqref{last:identities} from $0$ to $u$ and
substitute into $\alpha_i p(1/\alpha_i)=\int_0^1(1-u)S_u\dd u$. Interchange
the order of integration and use the second identity in
\eqref{last:identities}. Since $n|\alpha_i p(1/\alpha_i)|\le1$ by
\eqref{bad}, the quadratic mean bound for $|S_{j,t}|$ gives
\begin{equation}\label{last:disk}
 |H_0|-(n-1)|\mu|^2\le
 T\int_0^1\frac{t|H_t|}{|L_t|}
  \left(\frac{(n-2)|L_t|^2+Tt^2}{n-3}\right)^{(n-3)/2}\dd t .
\end{equation}
The \code{variance_disks}{disk calculation} checks the strict reverse of
\eqref{last:disk} on $|A|\le40(n-1)/(5n+22)$ wherever the right side of
\eqref{last:Tdisk} is nonnegative. The program covers the upper half of the
disk by unit squares and subdivides each undecided square into four equal
squares. To enclose $|H_t|$ on a square, the program adds and subtracts from
its central value the radius in $\mu$ times an upper bound for
$n-(n-1)t+|M/L_t|^{n-1}(1+(n-1)(1-t)/|L_t|)$, obtained by differentiation.
On each of $N$ equal intervals in $t$, linear interpolation of the upper
endpoint bounds for $|H_t|$ costs at most $\sup
n(n-1)|\mu|^2|M|^n/|L_t|^{n+1}$ divided by $8N^2$, by the second derivative
formula. For $|L_t|$ use the minimum of the quadratic $|1-t\mu|^2$ with the
largest real part and smallest imaginary part of $\mu$, then take the square
root. The factor raised to $(n-3)/2$ in \eqref{last:disk} is convex in $t$,
so its secant gives an upper bound. The resulting cubic is integrated
exactly before rounding up. The check starts with $N=12$ and increases $N$
on finer squares. Conjugation covers the lower half.
\end{proof}

We next derive a lower bound for the first integral that complements
\eqref{beta}. Let $v_x\le v_{x,*}$, $X_i\le B$, $|X_i|\le A$, $Y_i^2\le Z$
and $q_0=(L-v_{x,*})_+$. For $0\le t\le b$ put $z=t/(1-t)$, $e=zB$,
$\Phi=\prod_{i=1}^{n-1}(1-z\delta_i)$. When $e<1$ write
$J(e)=\int_0^1s/(1-es)\dd s$. Then
\begin{align}
 \log|\Phi|&\ge -(n-1)v_{x,*}z^2 J(e)+\frac{(n-1) q_0}{2Z}
       \log\left(1+\frac{z^2Z}{(1+zu)^2}\right), \label{amp}\\
 |\arg\Phi|&\le (n-1)\min\left\{Vz^2J(e),-\tfrac12\log(1-e)+
        \Gamma\left(\frac{z\sqrt Z}{1-e}\right)\right\},\label{phase}
\end{align}
where $u=\min(A,B(Z/q_0-1),\sqrt{v_{x,*}(Z/q_0-1)})$ if $q_0>0$ and the
positive term in \eqref{amp} is omitted otherwise. Here
$\Gamma(s)=\inf_{\lambda\in\R}\max_{0\le w\le s}|\arctan w-\lambda w|$.

For \eqref{amp}, take out the positive real factors $1-zX_i$ and use
$\log(1-zX_i)\ge-zX_i-z^2 X_i^2J(e)$. The logarithm of $1+z^2
Y_i^2/(1-zX_i)^2$ is concave in $Y_i^2$ and convex increasing in $X_i$. Use
the chord on $[0,Z]$, then Jensen's inequality with weights $Y_i^2$. For
$q_0>0$ the weighted mean of $X_i$ is at least $-u$, by $X_i\ge-A$,
$\frac1{n-1}\sum_{i=1}^{n-1}(B-X_i)Y_i^2\le BZ$ and Cauchy's inequality with
$\frac1{n-1}\sum_{i=1}^{n-1}(Y_i^2-q)^2\le q(Z-q)$,
$q=\frac1{n-1}\sum_{i=1}^{n-1}Y_i^2\ge q_0$. For $q_0=0$ we simply omit the
nonnegative contribution of the imaginary parts. This proves \eqref{amp}.

For \eqref{phase}, choose the continuous argument of each factor that
vanishes at $z=0$. The Taylor remainder for $\log(1-z\delta_i)$ after the
linear term is bounded by $z^2|\delta_i|^2J(e)$. Alternatively replace every
denominator in $\arctan(zY_i/(1-zX_i))$ by $1-e$. The derivative with
respect to the logarithm of the denominator has modulus at most $1/2$, and
$\sum_{i=1}^{n-1}\log(1-zX_i)\le0$. The linear terms $\lambda zY_i/(1-e)$ sum to zero.
The definition of $\Gamma$ bounds the error in each term, giving the second
alternative in \eqref{phase}.

\subsection{The range \texorpdfstring{$0.01\le v\le1$}{0.01 <= v <= 1}}
The \code{variance}{interval calculation} bisects $[0.01,1]$ in the variable
$v$. On each interval $[L,V]$ start with $v_{x,*}=V$ and use Lemma~\ref{cap}
and \eqref{last:individual} to set
\[
 \begin{aligned}
 H&=\min\left\{(n-1)S,\bigl(1+\sqrt{(n-2)V}\bigr)^2,
                    \left(\frac{5n+22}{40}\right)^2\right\},\\
 B&=\min\{\sqrt{(n-2)V},\sqrt H-1\}.
 \end{aligned}
\]
We take the larger of two lower bounds for $n\Rea p(b)$. For the first, use
\eqref{beta} and \eqref{cauchy}, with $v-2v_x\ge\max\{-V,L-2v_{x,*}\}$ in
the coefficient of $T_2$. For the second, apply \eqref{amp} and
\eqref{phase} with
\[
 A=\sqrt{(n-2)v_{x,*}},\qquad
 Z=\min\{(n-2)V,H-(1-A)_+^2\}.
\]
On each mesh interval $[t_-,t_+]$, use $t_+$ in \eqref{phase} to bound
$\cos(\arg\Phi)$ from below. If $e(t_+)\ge1$, use $-1$. For a positive lower
bound on the cosine, multiply it by the exponential of the right side of
\eqref{amp}, evaluated at $t_+$ in the negative term and at $t_-$ in the
positive term, and by
\[
 n\int_{t_-}^{t_+}(1-t)^{n-1}\dd t=(1-t_-)^n-(1-t_+)^n .
\]
For a nonpositive lower bound we need an upper bound on the modulus.
Multiply the cosine bound by $n(t_+-t_-)((1-t_-)^2+Vt_-^2)^{(n-1)/2}$, since
$(1-t)^2+Vt^2$ decreases up to $b$.

If \eqref{test} holds on every subinterval of \eqref{last:range} with
$\eta=0$, Lemma~\ref{convex} rules out every candidate. Since averaging
guarantees a candidate, the entire interval $[L,V]$ is excluded. If the test
succeeds only for $\eta>0$, update $B$ and $v_{x,*}$ using \eqref{feedback}
and repeat the test. The search proposes values of $h$ and $\eta$, and the
verifier checks each accepted pair. For each of $n=12,\ldots,17$, the
calculation excludes every subinterval of $[0.01,1]$.

\par\medskip
\noindent\textbf{Rounding and integration.}\enspace
The disk and interval calculations use integer arithmetic with fixed-point
scale $10^{14}$. The bracket in \eqref{test} has nonnegative coefficients
after expansion since $y\le (n-1)S$ and $c\le G(u)/(n-2)$. Integrate by
$\int_0^1(1-t)t^j\dd t=1/((j+1)(j+2))$, using Cauchy--Schwarz to bound a
half-integral power by the geometric mean of the integrals for the adjacent
integer powers. The code rounds $M$ down (weakening the candidate
condition), $d$ up before choosing $c$, and uses affine interpolation of
upper endpoint bounds for $g$. Square roots use integer square roots.

The upper bound for $J(e)$ is $\sum_{j=0}^{11}e^j/(j+2)+e^{12}/(14(1-e))$.
Lower bounds for $\log(1+x)$ and $\exp x$ use respectively seven terms of
$2\arctanh(x/(2+x))$ for $x\ge0$ and $(1+x/2^{22})_+^{2^{22}}$. For cosine
on $[0,3.141]$ the Taylor polynomial through degree 18 is a lower bound. All
successive term ratios except the first have modulus below one, so
subtracting 5000 units in the last place covers the nine rounded recursions.
Beyond this interval use $-1$.

For $\Gamma(s)$ on $[0,6]$, round $s$ up on a mesh of width $1/4096$ and use
a tangent slope $\lambda=1/(1+w^2)$ at a mesh point $0\le w\le s$. Concavity
gives the bound $\max(\arctan w-\lambda w,\lambda s-\arctan s)$. Trapezoidal
integration of $(1+x^2)^{-1}$ costs at most $4096^{-2}$ since the second
derivative is bounded by two, plus $9\cdot10^{-14}$ for rounding. For larger
$s$ take $\lambda=0$.

\subsection{The range \texorpdfstring{$0<v\le0.01$}{0 < v <= 0.01}}
The \code{constants}{rational comparisons} for this subsection use series
with explicit remainder bounds. For $0<v\le0.01$ put $L=V=v$. Then
\begin{equation}\label{fapprox}
n\Rea p(b)\ge 1+\frac{v-2v_x}{n-2}-\frac{v}{4(n-1)}.
\end{equation}
After division by $v/(n-1)$, the cubic and quartic errors in \eqref{beta}
are at most $2(n-1)\sqrt{(n-1)v}/((n-2)(n-3))\le0.09$ and
$9(n-1)^2v/((n-2)(n-3)(n-4))\le0.046$. Higher terms cost at most
$(n-1)v^{3/2}/(1-\sqrt v)<0.106$ and replacing $T_0,T_2$ by one costs less
than $0.001$ by $1-T_2\le(1+n+\binom n2)v^{n-2}$.

Since $0.09+0.046+0.106+0.001<1/4$, the total error is at most $v/(4(n-1))$,
as claimed in \eqref{fapprox}.
Use the right side of \eqref{fapprox} as $F$ and choose
\[
 (h,\eta)=
 \begin{cases}
 (0,\tfrac12\sqrt{v/(n-2)}) & \text{if }v_x\ge v/4,\\
 (1/(n-1),0) & \text{if }v_x<v/4.
 \end{cases}
\]
In the first case $v_x\le(n-2)(\max_{1\le i\le n-1} X_i)^2$ gives a candidate in
\eqref{last:select}, with $\sqrt y\ge1+\eta$. In the second case a candidate
exists by averaging, and the value of $r$ in \eqref{last:candidate}
satisfies $r-1=v/(n+r)$ and $r\le1.001$. In either case $y-1\ge v/n$. It
follows from \eqref{last:select} that $C=(y-1+v^2-2SX)/S^2\le3(y-1)$. By
\eqref{last:mean} the mean square along the second segment is largest at
$t=1$, where it equals
\begin{equation}\label{last:secondsegment}
  1+(S-2x)/y\le\min(1+2h+(S-2M)/y,(n-1)v/y)\le (n-1)v/y_\circ\le(n+1)/(n+98).
\end{equation}
The two functions of $y$ in \eqref{last:secondsegment} meet at $y_\circ$ and
$y_\circ\ge(1+(n-2)v)/(1+2/(n-1))$. As $\sqrt y<2$ and $((n-1)/(n-2))^k<2$,
the integral term including its prefactor in \eqref{endpoint} is less than
$0.04(\sqrt y-1)$, by $30n((n+1)/(n+98))^k<0.04$.

If $v_x<v/4$, then \eqref{fapprox} gives $F>1$, contradicting
\eqref{endpoint}. If $v_x\ge v/4$, then $F\ge1-1.37v/(n-1)$ and $1.37\sqrt
y\,v/((n-1)(\sqrt y-1))\le5.48\sqrt{v/(n-1)}<0.18$. Hence $\sqrt y
F\ge1+0.82(\sqrt y-1)$, again contradicting \eqref{endpoint}.

This completes the proof of Lemma~\ref{variance}.\hfill$\square$

\section{An improved estimate for the inverse branch}\label{sec:strong}
\noindent\textit{Proof of Proposition~\ref{intro:cover}.}
Let $12\le n\le17$ and assume \eqref{intro:spread}.
If all the integrals in \eqref{secants} had modulus at most
$1/n$, then \eqref{bad} would hold. We will bound the ordered
moduli of the critical points and show that the resulting
covering contains no admissible tuple.
Use the functions $A,C,g$ of \sect{sec:inverse}.

\begin{prop}\label{strongboundary}
Under the hypotheses of Proposition~\ref{boundary}, the inverse
fixing infinity extends to $\Rea w>g(a)$.
\end{prop}
\begin{proof}
If $L$ is an automorphism, its inverse is defined on $\HH$.
Otherwise use the normalization $a_*=1$ of Proposition~\ref{boundary}.
It suffices to prove $Q\le g(a)$. Put $v=(A-1)/A$ and use
$A_1,A_2,A_3$ as defined in \eqref{iv:A123}.

\par\medskip
\noindent\textbf{Step 1: Reduce the conclusion to a scalar inequality.}\enspace
Write $\langle u\rangle=\int_0^\infty u(y)\dd y/\sinh y$ and set
$L_1=(1-D\langle A_1\rangle)/\lambda$, $L_j=D^2\langle A_j\rangle$ for
$j=2,3$ and $L_4=D^2\langle A_1^2\rangle/2$. We use
\begin{equation}\label{arcscalar}
 L_1-\min(2L_2,L_2+L_3)+
 v\left(\frac{(1-\lambda)^2}{2(1-\lambda+2\lambda^2)}-L_4\right)_+\le1 .
\end{equation}
By \eqref{iv:moment-range}, $0\le\eta\le\delta\le v$.
The three functions in \eqref{iv:A123} are nonnegative, so
\eqref{iv:error-bound} gives $\Delta\ge\delta A_1$ and hence
$e^\Delta-1\ge\Delta+\delta^2 A_1^2/2$. Integrate the full bound
in \eqref{iv:error-bound}. The contribution of $A_2,A_3$ is
$\lambda^2((2\delta-\eta)L_2+\eta L_3)$, whose minimum on
$0\le\eta\le\delta$ occurs at an endpoint. Thus \eqref{length} gives
\[
 \log\frac DQ\ge
 \delta\lambda\bigl[1-\lambda\bigl(L_1-\min(2L_2,L_2+L_3)-\delta L_4\bigr)\bigr].
\]
Put $z=\delta\lambda(1-\lambda)$. Since $\delta\le v$, we have
$z\le\lambda(1-2\lambda)$. Applying \eqref{arcscalar} and using
$\delta\le v$ once more gives
\[
 \log\frac DQ\ge z+\frac{z^2}{2(1-\lambda+2\lambda^2)}
 \ge z+\frac{z^2}{2(1-z)}\ge-\log(1-z).
\]
The last inequality follows by bounding $1/j$ by $1/2$ for
$j\ge2$ in the logarithmic series. By \eqref{iv:vector} and
\eqref{iv:moments}, $Q\le D(1-z)=g(a)$.

\par\medskip
\noindent\textbf{Step 2: Verification of \eqref{arcscalar}.}\enspace
Put $t=\lambda y$ and let $r=2\tanh(t/2)/t$, $V=(1-r)/t^2$, with limiting
values at zero. Integrating the derivative of $-y/\sinh y$ gives $\langle
yH'(y)\rangle=1$. Hence the integrands for $L_1,\ldots,L_4$ against $y^2\dd
y/\sinh y$ are
\begin{equation}\label{last:integrands}
\begin{aligned}
 &tV H'(y)+r H'(t)/t,\qquad
 yV[(1-2\lambda)H'((1-\lambda)yr)+\lambda H'((1-\lambda)yr+t)],\\
 &r\sum_{j=1}^6\frac{13-2j}{72}[H''(t)-H''((1-j\lambda/6)y)],\qquad
 r^2[H'(y)-H'(t)]^2/2 .
\end{aligned}
\end{equation}
In \eqref{last:integrands} the functions $r,V,H'',H'(t)/t$ decrease, using
$V=\int_0^1(\tanh(tu/2)/t)^2\dd u$. Since $tV\le1$, the tail for $L_1$
beyond 18 is at most $4\int_{18}^\infty y^2e^{-y}\dd y<1/5000$. For
$L_2,L_3,L_4$ we need lower bounds in \eqref{arcscalar}, so the nonnegative
tails can be omitted.

The \code{schwarzian}{rational interval check} covers $[0,1/2]\times[0,18]$
by closed rectangles of widths $1/256$ and $1/128$. It rounds arguments out
to multiples of $1/1024$, integrates $y$ exactly and bounds $y/\sinh y$ at
the endpoints. All differences known to be nonnegative can be truncated
below at zero. Both $v$ and the rational coefficient in \eqref{arcscalar}
decrease with $\lambda$. Exponentials use the first 24 terms for
$\exp(1/1024)$ with twice the first omitted term for the tail, then directed
products in units of $10^{-70}$. Rational function bounds use units of
$10^{-14}$. The resulting upper bound for the left side of \eqref{arcscalar}
is $0.98411511$ ($0.97721175$ with both widths halved).
\end{proof}

At regular boundary points of a proper map $p:V\to J$ between simply
connected hyperbolic domains use half-plane coordinates taking the marked
points $\xi,p(\xi)$ to infinity. Normalize their real parts as $\mathcal
P_V(\cdot,\xi)$ and $|p'(\xi)|\mathcal P_J(\cdot,p(\xi))$. The leading
coefficient of the induced map is one by reflection. By
Proposition~\ref{strongboundary}, any path along which the marked inverse
fails, and along which the target real part decreases from infinity, has
terminal real part at most $g((\mathcal P_V(\zeta_i,\xi))_{\zeta_i\in V})$.
For $T_1$, the marked inverse along the real radius ends at $\zeta_*$ over
$1$. Proposition~\ref{strongboundary} and \eqref{iv:vector-bounds} therefore give
\begin{equation}\label{base}
 1\le g((x_i))\le\sum_{i=1}^{n-1} x_i+\max_{1\le i\le n-1}x_i .
\end{equation}

\section{Lower bounds from a circular arc}\label{sec:cut}

Inequality \eqref{base} counts every critical point in $\Omega$. To
determine how many critical values can lie near the origin, we cut the
target along $|w|=r$. Only critical points with $q_i>r$ can contribute to
the resulting lower bound.

\begin{prop}\label{rows}
Fix $0<r<1$ and $s>1/2$. Put $J=T_s\cap\{|w|>r\}$ and let $V$ be the
component of $p^{-1}(J)$ containing $f(J\cap\D)$. Let $\mathbf h$ have
entries $h_i=\mathcal P_{\Omega_s}(\zeta_i,0)/s$ for $\zeta_i\in V$,
counting multiplicities. For a vector $u\ge0$, let $T_W(u)$ be the sum of
its largest $W$ entries, using the corresponding fraction of the next entry
and padding by zeros.
For every row $(j,M,b_0,c_0)$ of the \datafile{cuts}{cut data} and the
\href{https://github.com/zhangteng2000/dual-smale-verification/tree/61409255b5f6fa54bc17a3ace5fb8fc478cb42c7/data}{additional
radius files}, at the specified $r,s$, we have
\begin{equation}\label{row}
 M r^2\max_{\zeta_i\in V}h_i\le1\quad\Longrightarrow\quad
 w\le\sum_{\zeta_i\in V} h_i+T_W(\mathbf h),\qquad w=10^{-7}b_0,\quad W=10^{-7}r^2c_0 .
\end{equation}
\end{prop}
Since $f(t)\to\zeta_*$ as $t\uparrow1$ and $1\in J$, the component $V$
contains $\zeta_*$ and lies in $\Omega_s$. Thus $\mathbf h$ is nonempty. The
index $j$ selects a test function, and the hypothesis in \eqref{row} is
automatic when $M=0$.

We prove \eqref{row} by estimating a weighted integral on the cut. In this
section we derive the upper bound $\sum_{\zeta_i\in V} h_i+T_W(\mathbf h)$. For the lower
bound $w$ we use iteration on moderately long arcs in \sect{sec:iteration}
and a two-point comparison near the obstruction in \sect{sec:two}. The
\code{verify_cuts}{row verifier} reconstructs the inequalities from the test
parameters.

\subsection{Boundary data}
Use $Z,Y,\alpha,a,b,h,k,l,d$ from \sect{common:cut}.
Set $E(x)=\mathcal P_{\Omega_s}(Y(x),0)/s$ and let $H(x)$ denote the limit
of $\mathcal P_{\Omega_s}(Y(x+iy),0)/s$ as $y\uparrow h$. Define
\begin{equation}\label{last:kernels}
\begin{aligned}
 e(x)&=\frac{2al\sin(lh)}{s^2(\cosh(lx)+\cos(lh))},&
 O(x)&=\frac{2a\sin b}{s^2(\cosh x+\cos b)},\\
 B(x)&=\frac{l\sin(lh)}{2\pi(\cosh(lx)-\cos(lh))},&
 Q(x)&=\frac{k\sin(kh)}{\cosh(kx)-\cos(kh)}.
\end{aligned}
\end{equation}
With the kernels in \eqref{last:kernels}, applying \eqref{strip:kernel} to
the translated strip of width
$\pi-\alpha+h$ gives
\begin{equation}\label{split}
 E=e+B*H,\qquad 0\le H\le O.
\end{equation}
Indeed, $\mathcal P_{\Omega_s}(z,0)\le\mathcal P_{T_s}(p(z),0)$ by pulling
back the target Green function and retaining the pole tending to $0$, where
$p'(0)=1$. Since $\mathcal P_{T_s}(Z,0)/s=(2\Rea(s/Z)-1)/s^2$, this gives
the bound on $H$ and decay at the two ends of the strip. At
$w=i(\alpha-\pi)$ the boundary pole has speed $|Z'|=s/(2a)$, which gives the
term $e$ in \eqref{split}. After removal of the pole, the boundary data are
zero on the lower line and $H$ on the upper line. The limits at the upper
line exist by properness and local inversion, allowing branch points.

Put $a_i(x)=\partial_y G_V(Y(x+i y),\zeta_i)|_{y=0+}$ for $\zeta_i\in V$.
Use $A,C,g$ of \sect{sec:inverse} pointwise on this vector. Then
\begin{equation}\label{poisson}
 Q\le g,\qquad \int_\R E a_i\le 2\pi h_i.
\end{equation}
To prove $Q(x)\le g(x)$ in \eqref{poisson}, follow the segment from $x$ to
$ih$. In the exponential coordinate the target Poisson derivative,
multiplied by $|Z'(x)|$, is proportional to $\sin u/(\cosh(|x|u/h)-\cos u)$
for $0<u\le kh$, with terminal value $Q(x)$. It decreases, by
differentiation using $\tan u\ge u$ for $u<\pi/2$ and $\cosh v-v\sinh
v\le1$. The inverse ends at $\zeta_*$ by the separation of the finite fibre
over $1$. Apply Proposition~\ref{strongboundary}, using
$|p'(Y(x))|\,|Y'(x)|=|Z'(x)|$.

For the integral inequality in \eqref{poisson}, retain only the arc
parametrized by $Y(x)$ in the Poisson representation of $\mathcal
P_{\Omega_s}(\cdot,0)/s$ on $V$. One can first use compact subarcs and pass
to the limit by positivity.

\subsection{A comparison of two Poisson integrals}
Let $\Phi$ and $q$ be the half-plane map and potential of \sect{common:cut}.
We use the bounds in \eqref{potential}.

For a piecewise continuous potential $\widetilde q$ between $k^2$ and $d^2$
let $Y_{\widetilde q}(x,t)$ solve $Y''=\widetilde qY/4$ in $x>t$ with
initial data $(0,1)$ at $t$, and extend symmetrically. The Wronskian gives
the same equation in the other variable. Put
\begin{equation}\label{last:Dkernel}
 D_{\widetilde q}(x,t)=\pi^{-1}\left(Y_{\widetilde q}(x,t)^{-2}-Y_{d^2}(x,t)^{-2}\right),\quad
 Y_{\lambda^2}(x,t)=\frac{2}{\lambda}\sinh\frac{\lambda|x-t|}{2}.
\end{equation}
The kernel $D_{\widetilde q}$ in \eqref{last:Dkernel} is nonnegative and
decreases with $\widetilde q$ by comparison. At continuity points the
diagonal limit is $(d^2-\widetilde q(x))/(12\pi)$. Direct differentiation
and the initial conditions give
$Y_q(x,t)=|\Phi(x)-\Phi(t)|/\sqrt{\Phi'(x)\Phi'(t)}$. Define
\begin{equation}\label{last:Rkernel}
 R(x)=\frac{\pi}{4h^2}\sech^2\frac{\pi x}{2h},\qquad
 \Gamma(x)=\frac1{4\pi}\log\left(1+\frac{\sin^2(lh)}{\sinh^2(lx/2)}\right).
\end{equation}
For the kernels in \eqref{last:Dkernel} and \eqref{last:Rkernel} we have
\begin{equation}\label{transfer}
 R*H\ge D_q E,\qquad E=e+\Gamma*(R*H).
\end{equation}
To prove the first inequality in \eqref{transfer}, extend $E$ harmonically
to $0<y<h$ with zero values on $y=h$. Subtract the extension from the
harmonic function defining $E$, whose upper boundary values are $H$. The
difference vanishes on $y=0$ and has upward derivative $R*H$ there. In the
$\Phi$ half-plane, retaining only the boundary values on the marked arc
gives a lower bound for the harmonic function. Subtract the zero-upper-data
extension from that lower bound and take the upward derivative at $y=0$. The
kernel of the difference is $D_q$ by the half-plane Poisson formulas
(see~\cite[p.~153, Theorem~7.17(b)]{ABR01}) in the coordinates
$\Phi(w)$ and $\exp(dw)$. Differentiation under the difference is legitimate
since
$\Psi'(t)/(\Psi(t)-\Psi(w))-1/(t-w)$ is regular near the diagonal and real
on the real axis for either coordinate $\Psi$. Away from the diagonal the
quotients by $y$ are dominated by constant multiples of the corresponding
integrable boundary kernels.

For the identity in \eqref{transfer}, the strip of width $\pi-b$ has Green
kernel $2\pi\Gamma$ between points on the cut. In the extension with upper
data $H$ and lower data zero, replace the part above the cut by the harmonic
extension of its trace on the cut with zero upper data. The density of its
negative Laplacian on the cut is $R*H$, giving the identity by Green
representation.

\subsection{Bounding the contribution of a single critical point}
Write $c=\cos(lh)$, which lies in $(0,1)$, and define for $z\ge1$
\begin{equation}\label{last:pairedkernels}
\begin{aligned}
 R_c(y,z)&=\left(1+\frac{(\cosh(ly)-1)(\cosh(ly)+1-2cz)_+}{(z-c)^2}\right)^{-1/2},\\
 L_c(u)&=2\int_0^\infty R_c(ht,\cosh(lu))\sech^2(\pi t/2)\dd t .
\end{aligned}
\end{equation}
Replace $c$ by $-c$ in \eqref{last:pairedkernels} to define $R_{-c}$ and
$L_{-c}$, and put $L_b=L_{-c}(0)$. Multiplication of the denominators gives
$\sqrt{B(u+y)B(u-y)}\ge B(u)R_c(y,\cosh(lu))$ and the analogous inequality
for $e$ with $-c$. Both factors $R_{\pm c}$ increase in $z$ and decrease for
$y\ge0$ by inspection. The positive harmonic function $G_V(Y(w),\zeta_i)$ on
$0<\Ima w<h$ vanishes on the bottom. In the coordinate $\exp(dw)$ the
half-plane representation
(see~\cite[p.~158, Theorem~7.26]{ABR01}) expresses $a_i$ as a
positive mixture of translates of $\sech^2(dx/2)$ and of
$\exp(\pm dx)$. In particular
\begin{equation}\label{pair}
 |(\log a_i)'|\le d,\qquad
 \sqrt{a_i(x+y)a_i(x-y)}\ge a_i(x)\sech^2(dy/2).
\end{equation}
Cauchy's inequality preserves the paired bounds under positive mixtures.
Pair the integrands at $x+y$ and $x-y$ in \eqref{poisson}, apply the
arithmetic--geometric mean inequality, and use \eqref{pair} and
\eqref{split}. Since $|(\log O)'|\le1$, we obtain
\begin{equation}\label{peak}
 E(x)a_i(x)\le 2\pi h_i/(h\beta(x))
 \quad\text{if}\quad
 (L_b-\beta)e(x)\ge O(x)\int_\R(\beta-L_c(u))_+B(u)e^{|u|}\dd u .
\end{equation}
Indeed, pairing gives
\[
 \frac{2\pi h_i}{ha_i(x)}\ge
 L_b e(x)+\int_\R L_c(u)B(u)H(x-u)\dd u .
\]
Subtract $\beta E(x)$ from the right side and use \eqref{split} and
$H(x-u)\le O(x)e^{|u|}$. The condition in \eqref{peak} makes the difference
nonnegative.

The \code{strip}{peak calculation} finds a positive admissible $\beta$ on
each cell. It uses right sums on $[0,4]$ with $1800$ intervals for $L_b$ and
$L_c(jh/24)$. The mass of $B(u)e^{|u|}$ on a pair of reflected cells is at
most $2(h/24)B(jh/24)\exp((j+1)h/24)$. Once the lower bound for $L_c(jh/24)$
reaches the lower bound used for $L_b$, monotonicity of $L_c$ allows us to
stop. The condition in \eqref{peak} then reduces to a piecewise linear
inequality in $\beta$.

\subsection{An upper bound using the largest entries}
For $0\le \vartheta\le1$ supported in a finite interval, we need
\begin{equation}\label{costineq}
 \frac1{2\pi}\int E(A+\vartheta C)\le\sum_{\zeta_i\in V} h_i+T_W(\mathbf h).
\end{equation}
In this subsection rescale $x=h\xi$ and write $b_i(\xi)=a_i(h\xi)$,
$B_0=\sum_{\zeta_i\in V} b_i$, $b_*=\max_{\zeta_i\in V} b_i$ and $\Omega_0(\xi)=1/\beta(h\xi)$. By
\eqref{poisson} and \eqref{peak},
\begin{equation}\label{last:densities}
 P_i(\xi)=\frac{hE(h\xi)b_i(\xi)}{2\pi h_i},\qquad
 \int_\R P_i(\xi)\dd\xi\le1,\qquad P_i\le\Omega_0 .
\end{equation}
At each $\xi$, let $i_*$ be the least index attaining $b_*$. The weights
$\theta_i=(b_i+\1_{i=i_*}b_*)/(B_0+b_*)$ sum to one and satisfy
$C(h\xi)=\sum_{\zeta_i\in V}\theta_i b_i$. Consequently,
\[
 \frac1{2\pi}\int_\R E(x)\vartheta(x)C(x)\dd x
 =\sum_{\zeta_i\in V} h_i\int_\R\vartheta(h\xi)\theta_i(\xi)P_i(\xi)\dd\xi .
\]
Every coefficient of $h_i$ lies in $[0,1]$ by \eqref{last:densities}. If the
coefficients sum to at most $W$, the right side is at most $T_W(\mathbf h)$,
since assigning the available weight to the largest entries maximizes the
sum. The term involving $A$ in \eqref{costineq} is at most $\sum_{\zeta_i\in V} h_i$ by
\eqref{poisson}. Thus $W=\int_\R\vartheta(h\xi)\Omega_0(\xi)\dd\xi$ is
admissible.

For some rows of \eqref{row} we can reduce $W$ by using a differential
inequality. Let $\lambda=\pi/2$, fix $\gamma\ge0$ and choose $g_0$ with
\begin{equation}\label{psi}
 P_i\le g_0-\frac{\gamma}{\lambda^2}b_i''/b_i .
\end{equation}
For any nonnegative continuous piecewise linear $\psi$ of compact support on
which \eqref{psi} holds, with $\psi^2\le \vartheta(h\xi) B_0/(B_0+b_*)$, we
can use
\begin{equation}\label{cost}
 W=\int_\R\big[\vartheta(h\xi)\Omega_0-(\Omega_0-g_0)\psi^2+
                      (\gamma/\lambda^2)(\psi')^2\big]\dd\xi .
\end{equation}
Split $\vartheta(h\xi)\theta_i$ into $\psi^2 b_i/B_0$ and a nonnegative
remainder. Apply \eqref{psi} to the first term and \eqref{last:densities} to
the remainder. Summing over $i$ gives \eqref{cost}, since integration by
parts gives
\[
 -\int_\R\psi^2\frac{B_0''}{B_0}
 =\int_\R(\psi')^2-\int_\R\left(\psi'-\psi\frac{B_0'}{B_0}\right)^2
 \le\int_\R(\psi')^2 .
\]
The height constraint is guaranteed by $\psi^2\le \vartheta(h\xi)/2$, or, if
$M>0$, by using in place of $1/2$ the larger of $1/2$ and
$1-2\pi\Omega_0/(hMr^2 e Q)$, by \eqref{peak} and \eqref{poisson}.

We describe the \code{quadrature}{enclosure of $g_0$}. By the representation
giving \eqref{pair}, $b_i(\xi+y)/b_i(\xi)$ is a probability mixture of
$K_\eta(y)=(\cosh(\lambda y)+\eta\sinh(\lambda y))^{-2}$ for
$-1\le\eta\le1$. At $y=0$ the second derivative of $K_\eta$ is
$\lambda^2(6\eta^2-2)$. By convexity of the reciprocal and $\int P_i\le1$,
it suffices to bound $E(x)/\int_{-4}^4 E(x+hy)K_\eta(y)\dd y$ above by
$g_0+\gamma(2-6\eta^2)$. Write $D_e,D_B(t)$ for this denominator with
$E(x+hy)$ replaced by $e(x+hy)$ and $hB(h(t+y))$, respectively. For a trial
$g_1$ put $w=g_1+\gamma(2-6\eta^2)>0$. By \eqref{split} one may take
$g_0=g_1+\delta$ if $\delta\ge0$ and
\begin{equation}\label{last:delta}
 \delta D_e\ge e(x)-wD_e+
     \int_\R O(x-ht)[hB(ht)-wD_B(t)]_+\dd t .
\end{equation}
To check \eqref{last:delta}, use mesh widths $1/64,1/256,1/32$ in
$\xi,\eta,y$, respectively. The two positive integrands in $y$ have second
logarithmic derivatives at least $-8$, since
$-\pi^2/2-(lh)^2/(1-\cos(lh))>-8$. Jensen's inequality thus permits midpoint
sums times $1-1/(3\cdot32^2)$ as lower bounds, taking the smaller lower
bound at the two $\eta$ endpoints and capping the lower kernel at 9. Here
$lh<1$. For movement in $\xi,t$ the logarithmic derivative bounds are $lh$
and $lh/\sin(lh)\le6/5$, and the bound for $t$ can be reduced to
$lh+2/(|t|-4)$ for $|t|>4$. The $t$ mesh has width $1/64$ up to 6 and can
coarsen thereafter, reducing midpoint bounds by the exponential of the
corresponding loss. Beyond $lh\,|t|=14$ the omitted mass is at most
$2O(0)\sin(lh)/(\pi(e^{14}-1))<10^{-6}O(0)$.

The \code{cost}{first family} uses $\gamma=0.11$ on $|\xi|\le3$ and the
\code{kernel_checks}{second family} uses $0.119$ on $|\xi|\le15$. Trials
$g_1$ run from $0.60$ to $0.72$ and $0.75$, respectively, in steps of
$0.01$. First maximize $\delta$ over the $\eta$ cells, then minimize
$g_1+\delta$. The code bounds both endpoint heights of $\psi$ on each cell
and integrates the piecewise quadratic expressions exactly with directed
bounds on the coefficients.

\section{A lower bound by iteration}\label{sec:iteration}

Take $\vartheta=\1_{I_0}$ in \eqref{costineq}, where $I_0\subset I$ are
intervals centered at zero. We seek a lower bound for the integral in
\eqref{costineq} in terms of the target alone. The unknown potential $q$
enters through $D_q$ in \eqref{transfer}. Increasing $q$ decreases $D_q$ but
forces a larger density in \eqref{potential}. We quantify the loss in $D_q$
and absorb it into the integral of the density.

\subsection{Comparison with a prescribed potential}
Choose a step function $k^2\le q_0\le d^2$ on $I$ and write $Y=Y_{q_0}$ in
this section. For $x$ strictly between $s_1,t$ set
\begin{equation}\label{last:green}
 G_{s_1t}(x)=\frac{Y(s_1,x)Y(x,t)}{Y(s_1,t)},\qquad
 K(s_1,x,t)=\frac{G_{s_1t}(x)}{2\pi Y(s_1,t)^2}
\end{equation}
and put both functions equal to zero elsewhere. The function $G_{s_1t}$ in
\eqref{last:green} is the diagonal Green function for $-\partial_x^2+q_0/4$
on the interval with Dirichlet boundary conditions. It decreases with the
potential by the maximum principle. For any $u\ge(q-q_0)_+$ set
$\rho_{s_1t}=\frac12\int G_{s_1t}u$, $\eta(v)=\int_0^1\exp(-zv)\dd z$. We
have
\begin{equation}\label{variation}
 D_q(s_1,t)\ge D_{q_0}(s_1,t)-
 \int K(s_1,x,t)u(x)\eta(\rho_{s_1t})\dd x.
\end{equation}
Indeed, variation of constants gives $\partial_\tau\log Y_{q_0+\tau
u}(s_1,t)=\frac14\int G_{s_1t}^{(\tau)}u$, where the superscript means that
the potential is $q_0+\tau u$. Since $G_{s_1t}^{(\tau)}\le G_{s_1t}$ and
$q\le q_0+u$, integration from $\tau=0$ to $\tau=1$ gives $Y_q^{-2}\ge
Y^{-2}\exp(-\rho_{s_1t})$ by comparison. Now use
$1-e^{-\rho}=\rho\eta(\rho)$ in \eqref{last:Dkernel} to obtain
\eqref{variation}.

Choose a nonnegative function $m$ bounded by $Q$ on $I_0$ and by $Q/2$ on
$I\setminus I_0$. Thus $L=A+\vartheta C-m\ge0$. Find a nonnegative function
$m_0$ supported in $I$ with
\begin{equation}\label{iterate}
 v=\Gamma*m_0,\qquad m_0\le m+D_{q_0}v\quad\text{on }I,
\end{equation}
where we restrict the integral operator to $I$. Suppose that
$u(x)\eta(\rho_{s_1t})\le c(x)L(x)\phi_x(TG_{s_1t}(x))$ for some $T>0$,
$c\ge0$ and nonincreasing $0\le\phi_x\le1$. If
\begin{equation}\label{optest}
 c(x)\int_I E(s_1)\int_I K(s_1,x,t)\phi_x(TG_{s_1t}(x))v(t)\dd t\dd s_1\le E(x)
\end{equation}
almost everywhere in $I$, then
\begin{equation}\label{iterbound}
 \int_I m_0 e\le\int_I m E+\int_I v(D_{q_0}-D_q)E\le\int_I E(A+\vartheta C).
\end{equation}
For the first inequality in \eqref{iterbound}, use the identity in
\eqref{transfer} and the symmetry of $\Gamma$ to write
\[
 \int_I m_0 e
 =\int_I m_0 E-\int_\R v(R*H)
 \le\int_I m_0 E-\int_I vD_q E .
\]
Apply \eqref{iterate} and the symmetry of $D_{q_0}$. For the second
inequality in \eqref{iterbound}, apply \eqref{variation}, integrate first in
$s_1,t$ and use \eqref{optest}. The error is at most $\int_I LE$, and
$m+L=A+\vartheta C$.

\subsection{Choosing the multiplier}
Subscripts $-,+$ indicate lower and upper enclosures. Take
\begin{equation}\label{last:truncate}
 T^2=d_+^2-k_-^2,\quad v_0=q_0-k_+^2,\quad
 X=\min\{T,(A^2+2\sum_{\zeta_i\in V} a_i^2)^{1/2}\},\qquad u=(X^2-v_0)_+ .
\end{equation}
By \eqref{potential}, the choice in \eqref{last:truncate} gives
$u\ge(q-q_0)_+$. We choose $v_0\ge m^2$ on $I_0$, $v_0\ge4m^2$ elsewhere. To
get $u\le cL$ on $I_0$ take $c=(T^2-v_0)/(T-m)$, since $X\le A+C$ and the
numerator comes from a convex quadratic. Outside $I_0$, let $U$ be the bound
on $a_*$ from \eqref{peak} with $E\ge e$ and $h_i\le1/(Mr^2)$, or take
$U=\infty$. Then $X^2\le A^2+2A\min(A,U)$. Let $t_0$ be the positive root of
$t^2+2t\min(t,U)=T^2$. By convexity on each piece we may use the larger of
\begin{equation}\label{last:slopes}
 (T^2-v_0)/(t_0-m),\qquad (3U^2-v_0)/(U-m),
\end{equation}
omitting the second expression unless $m<U<t_0$. The bound for $c$ in
\eqref{last:slopes} and the bound obtained by setting $U=\infty$ are both
valid, so we may use the smaller one. Since $\eta\le1$, we can now test
\eqref{optest} with $\phi_x=1$.

If \eqref{optest} fails with $\phi_x=1$, we retain the dependence on $X/T$.
For $X/T\le\lambda\le1$ we have $u\le P_\lambda cL$, with $P_\lambda=0$ if
$\lambda^2T^2\le v_0$. Otherwise, with $\mu=m/T$, one may take
\begin{equation}\label{secant}
 P_\lambda=
 \begin{cases}
 (\lambda+\mu)/(1+\mu),& x\in I_0,\\[2pt]
 \displaystyle\frac{\lambda^2-4\mu^2}{1-4\mu^2}
 \frac{\sqrt{3+\lambda^2}-\lambda-\sqrt3\mu}{\lambda-\sqrt3\mu},&x\notin I_0 .
 \end{cases}
\end{equation}
For the first line of \eqref{secant}, compare the slopes at $\lambda T$ and
$T$, decreasing $v_0$ to $m^2$ in their ratio. Outside $I_0$ write
$b_y(z)=\max(y/\sqrt3,\sqrt{y^2+z^2}-z)$, so $A/T\ge b_{X/T}(U/T)$.
Decreasing $v_0$ to $4m^2$ in the slope ratio gives the first factor in the
second line of \eqref{secant} times $(b_1(z)-\mu)/(b_\lambda(z)-\mu)$ at
$z=U/T$. The ratio $(b_1(z)-\mu)/(b_\lambda(z)-\mu)$ is largest at
$z=\lambda/\sqrt3$. Up to that point
$\partial_z\log(b_y-\mu)=-b_y/((b_y-\mu)\sqrt{y^2+z^2})$ increases with
$y\ge\lambda$. Thereafter the denominator is constant. The possible corner
$y=\sqrt3 z<\lambda$ also satisfies \eqref{secant} since the second
expression in \eqref{secant} increases with $\lambda$. Indeed, setting
$a=\mu/\lambda$ and using $\sqrt{3+\lambda^2}-\lambda\ge\lambda$, its
logarithmic derivative times $\lambda$ is at least $2/(1-4a^2)-3/(2(1-\sqrt3
a))\ge0$ by $(1-2\sqrt3 a)^2\ge0$.

To estimate $\eta(\rho_{s_1t})$, first use the Wronskian in
\eqref{last:green} to obtain $|G'_{s_1t}|\le1$. The norm defining $X$ in
\eqref{last:truncate} before truncation satisfies both bounds in
\eqref{pair}, by Cauchy's inequality. Thus the mean of $X(x\pm y)^2$ is at
least $X(x)^2\chi(dy)$ for $y\ge0$, with
$\chi(t)=\min(\sech^4(t/2),(1+e^{-2t})/2)$. The second term treats a
truncated endpoint. Pairing the two sides at $x$, with
$\omega=TG_{s_1t}(x)$, yields
\begin{equation}\label{spread}
 \rho_{s_1t}\ge\int_0^\omega(\omega-z)
 \left[\frac{X(x)^2}{T^2}\chi(dz/T)-
       \frac{v_0(x+z/T)+v_0(x-z/T)}{2T^2}\right]_+\dd z .
\end{equation}
Divide the range $[0,1]$ of $X/T$ into 32 equal intervals, use the left
endpoint in \eqref{spread} and the right endpoint in \eqref{secant}, and
maximize $P_\lambda\eta(\rho_{\rm lower})$ over them. Take the maximum as
$\phi_x(\omega)$ in \eqref{optest}.

\subsection{Finite verification of the integral test}
The \code{strip_checks}{first set of tests} and the
\code{extended_checks}{additional tests} take as input, in order, $r$, a
floor $\delta$, the number $N$ of coarse cells per unit length, the
subdivision factor, the right endpoint rounded down to the coarse grid, the
number of layers, the iteration count, $s$, a mode $b_2$ and the switch for
\eqref{spread}. The right endpoint of $I_0$ is $j/N$. On the fine grid take
$m$ from the lower endpoint of the range of $Q$ or $Q/2$ as appropriate, and
$q_0=\min(d_-^2,k_+^2+\max((1+\nu/1000)Q_+^2,\delta^2))$.
Here $\nu=0$ in mode 1 and $\nu=b_2$ in modes $b_2\ge2$. The program checks
$v_0\ge m^2$ on $I_0$ and $v_0\ge4m^2$ on $I\setminus I_0$. The coefficient
$c$ is bounded on each coarse cell using the smallest $v_0$, the largest $m$
and the upper bound for $U$, rounding up in units of $10^{-4}$.

\par\medskip
\noindent\textbf{Step 1: A lower sum for \eqref{iterate}.}\enspace
On any pair of fine cells evaluate $D$ at the extreme endpoints of their
union, replacing the potential on each cell by its maximum over that cell
and its two neighbors. The replacement gives a lower bound for $D_{q_0}$ in
\eqref{iterate}, because affine rescaling moves each point by at most one
cell and $D_{q_0}$ decreases with the potential. At a fixed relative profile
$q_1$ the kernel decreases with length $b_1$. Varying the potential to $d^2$
expresses it as
$\int_0^1\int_0^1 K^{(\tau)}(0,x,1)(d^2-q_1(x))\dd x\dd\tau$
with potential $b_1^2((1-\tau)q_1+\tau d^2)$ in $K^{(\tau)}$. Both factors
of this kernel decrease with $b_1$. For a cell of width $a_0$ and constant
potential $p_0$, propagation of the value and derivative uses
\begin{equation}\label{last:matrix}
 \begin{pmatrix}\cosh z&a_0\sinh z/z\\
 p_0a_0\sinh z/(4z)&\cosh z\end{pmatrix},\qquad z=a_0\sqrt{p_0}/2 .
\end{equation}
Start with the lower values of $m$ and iterate the right side of
\eqref{iterate} with lower sums. At each step take successive minima going
out from the center and reflect. The iteration increases by order
preservation, so any finite iterate is admissible. An even function
decreasing on $[0,\infty)$ can be written as a positive mixture of
indicators of centered intervals when it is nonnegative. Convolving two such
indicators gives an even function decreasing on $[0,\infty)$. Hence the
endpoints give bounds for $v$. For $\Gamma$ in \eqref{last:Rkernel} use
midpoint and trapezoidal sums by convexity on $(0,\infty)$, which follows by
differentiation. In the first cell $[0,a_0]$ bound $\sinh(lx/2)$ between
$lx/2$ and $(x/a_0)\sinh(la_0/2)$, extracting $-2\log(x/a_0)$ from the
logarithm and bounding the remaining occurrence of $(x/a_0)^2$ by 0 and 1.

\par\medskip
\noindent\textbf{Step 2: Upper sums for \eqref{optest}.}\enspace
Majorize $v$ on $I$ by a positive sum of indicators of centered intervals,
grouping the coarse cells as evenly as possible. For $s_1<x<b_1$ direct
differentiation gives
\begin{equation}\label{last:layers}
 \int_x^{b_1}K(s_1,x,t)\dd t=\frac{Y(x,b_1)^2}{4\pi Y(s_1,b_1)^2},
 \qquad K(s_1,x,t)|\dd t|=\frac{G_{s_1t}(x)\,|\dd G_{s_1t}(x)|}{2\pi Y(s_1,x)^2}.
\end{equation}
By \eqref{last:layers} the contribution of a layer is at most a difference
of two endpoint ratios with the potential decreased to coarse cell minima.
Bound each ratio by moving its arguments to cell ends using monotonicity of
$Y$ in the distance from a fixed endpoint. On the diagonal cell use
$1/(4\pi)$ per layer. As $t$ moves away from $x$, $G_{s_1t}(x)$ increases.
The layer bound can therefore be multiplied by $2a^{-2}\int_0^a
z\phi_x(z)\dd z$, where $a$ is a lower bound on $TG_{s_1t}(x)$ at the far
end. Extending the average down to zero increases it. Use 1 at zero. To
bound $G^{-1}$ add the two inward logarithmic derivatives at $x$, using
coarse cell maxima for the potential, the closer cell endpoint for $s_1$,
and the matrix in \eqref{last:matrix} up to the cell containing $x$. Within
that cell use $(Y'/Y)'\le p_0/4$ from either side.

For \eqref{secant} enclose $\mu$ on a mesh of width $0.001$ in the outer
region, using the left and right ends for the respective factors, stopping
at $\lambda/2$. Round $\omega$ down to multiples of $1/24$ up to 10. Use a
right sum in \eqref{spread} up to $\min(3,\omega)$ at this spacing with the
largest $v_0$ on the cells reached. Round the result down to multiples of
$1/2000$ up to 16. Round $\phi_x$ up to multiples of $10^{-6}$ and integrate
its step bound with weights $1,3,\ldots,2j-1$ up to node $j$.

\par\medskip
\noindent\textbf{Step 3: Eliminating the boundary data.}\enspace
Let $F$ denote the resulting nonnegative matrix acting on upper bounds for
$E$, including the mesh width but excluding $c$. By \eqref{split} it
suffices to check
\begin{equation}\label{last:matrixcheck}
 c F e+\int_\R[c F B(\cdot-t)-B(\cdot-t)]_+ O(t)\dd t<e .
\end{equation}
To verify \eqref{last:matrixcheck} use the coarse grid up to $|t|=1+\sup I$.
Beyond the grid use $B(1)$ and $\int_{|t|>a_0}O(t)\dd t\le8a\sin
b\,e^{-a_0}/s^2$. No symmetry assumption on $H$ is needed. The
\code{strip_extended}{extended calculation} also uses
\eqref{last:matrixcheck}.

For each row verified by iteration, \eqref{iterbound} gives $w$ after
division by $2\pi$. For $W$ use either the cellwise upper bound on $P_i$ in
\eqref{last:densities} or the integral in \eqref{cost}. When using
\eqref{cost}, increasing $M$ can reduce $W$ without changing the lower bound
$w$. Combining the bounds for $w$ and $W$ in \eqref{costineq} proves
\eqref{row} for the rows covered by iteration.

\section{A two-point estimate on the arc}\label{sec:two}

For the rows of \eqref{row} that require a two-point estimate, put
$\xi=x/h$, $\kappa=kh$, $\delta=lh$. Here $0<\kappa,\delta<1$. In this
section evaluate $E,e,H,O$ at $h\xi$ and multiply the densities
$Q,a_i,A,C,g$ by $h$ after this substitution. Denote the scaled kernels
$hB(h\xi),h^2R(h\xi),h^2D_q(h\xi,h\eta)$ by $B,R,D$. By \eqref{split},
\eqref{transfer} and \eqref{poisson}, $E=e+B*H$, $R*H\ge DE$, and
$\Delta=g-Q\ge0$. Notice that $Q\le2$. Put
\begin{equation}\label{last:sinc}
 K_\nu(z)=\frac{1}{\pi}\left(\frac{\nu}{2\sinh(\nu z/2)}\right)^2,\quad
 F(t)=1-\left(\frac{\sin(t/2)}{t/2}\right)^2\quad(0<t<2\pi)
\end{equation}
with $F(0)=0$ and $F(t)=1$ for $t\ge2\pi$.

\begin{lem}\label{two}
For $\xi<\eta$, $z=\eta-\xi$, $T=\int_\xi^\eta Q$, put
\begin{equation}\label{last:HCU}
 H_0=K_\kappa(z)-K_\pi(z),\quad C_0=K_\kappa(z)F(T),\quad
 U=K_\kappa(z)\sup_{T<v\le\pi z}\frac{F(v)-F(T)}{v-T}.
\end{equation}
Then $D(\xi,\eta)\ge (H_0-C_0)_+-U\int_\xi^\eta\Delta$.
\end{lem}
\begin{proof}
Write $Y$ for the scaled fundamental solution of the source equation, of
potential $h^2q(h\xi)$, and $Y_0$ for the one of potential $\kappa^2$. Thus
$D=1/(\pi Y^2)-K_\pi$. We first show
\begin{equation}\label{chords}
 1-(Y_0/Y)^2\le F\left(\min\left(\pi z,\int_\xi^\eta g\right)\right).
\end{equation}
For the bound by $F(\pi z)$ in \eqref{chords}, we need only consider $\pi
z<2\pi$, since $F(t)=1$ for $t\ge2\pi$ by \eqref{last:sinc}. Use
$Y\le2\sinh(\pi z/2)/\pi$, together with $\log(\sinh u/u)\le
u^2/6\le\log(u/\sin u)$ for $0\le u<\pi$. The inequalities follow by
differentiation from $\coth u-1/u\le u/3$ and $1/u-\cot u\ge u/3$.

For the second bound in \eqref{chords}, we may assume
$\int_\xi^\eta g<2\pi$. If $V$ contains no critical point, then
\eqref{potential} gives $Y=Y_0$. Otherwise put
$\theta_i=\frac12\int_\xi^\eta a_i$ and $b=g(\theta)$. By continuity,
positive homogeneity and \eqref{iv:subadditive}, applied to Riemann
sums, $b\le\frac12\int_\xi^\eta g<\pi$. We can choose $w_i>0$ with
$\sum_{\zeta_i\in V} w_i=1$ and $d_i\theta_i\le b$, where $d_i=1+1/w_i$.
Indeed, taking $t=\max_{\zeta_i\in V}\theta_i$, we have
$\sum_{\zeta_i\in V}\theta_i^2/(b-\theta_i)\le\sum_{\zeta_i\in V}\theta_i^2/(b-t)\le C(\theta)$ since
$C(\theta)(b-t)-\sum_{\zeta_i\in V}\theta_i^2=(C(\theta)-t)^2$. Hence
$\sum_{\zeta_i\in V}\theta_i/(b-\theta_i)\le1$. Take $w_i\ge\theta_i/(b-\theta_i)$ and
distribute the unused weight so that $\sum_{\zeta_i\in V} w_i=1$.

Holding the weights fixed, replace the right endpoint by $x\le\eta$ and put
$\theta_i(x)=\frac12\int_\xi^x a_i$. In disk coordinates sending the $i$th
critical point to zero the boundary argument has derivative $a_i$. The chord
formula for $Y$ in \sect{sec:cut} now reads
$Y=2\sin\theta_i(x)/\sqrt{a_i(\xi)a_i(x)}$. Replace $\sin\theta_i(x)$ by
$\sin(d_i\theta_i(x))/d_i$ to define $U_i$. Direct differentiation gives
$4U_i''/U_i=4Y''/Y-(d_i^2-1)a_i^2$. Hence $U_*=\prod_{\zeta_i\in V} U_i^{w_i}$ satisfies
\begin{equation}\label{last:wronskian}
 \frac{4U_*''}{U_*}\le\sum_{\zeta_i\in V} w_i\frac{4U_i''}{U_i}\le\kappa^2.
\end{equation}
The first inequality in \eqref{last:wronskian} follows by subtracting four
times the weighted variance of $U_i^\prime/U_i$. The second follows from
\eqref{potential} and $\sum_{\zeta_i\in V} a_i^2/w_i\ge A^2$. All factors are positive on
$(\xi,\eta]$ and have initial data $(0,1)$. By \eqref{last:wronskian},
$(Y_0'U_*-Y_0U_*')'\ge0$. The Wronskian vanishes at $\xi$, so
$Y_0/U_*$ is nondecreasing and has limit $1$ at $\xi$.
At $\eta$ each ratio $U_i/Y$ is at least $\sin b/b$, since
$\sin t/t$ decreases on $(0,\pi)$ and
$\theta_i\le d_i\theta_i\le b<\pi$. Thus $Y_0\ge U_*\ge Y\sin b/b$.
Together with $b\le\frac12\int_\xi^\eta g$, this proves the second
bound in \eqref{chords}. Since $Q\le2$ and
$\Delta=g-Q\ge0$, we have
\[
 T\le\min\left(\pi z,\int_\xi^\eta g\right)\le T+\int_\xi^\eta\Delta .
\]
The definition of $U$ in \eqref{last:HCU} now bounds the increase of
$K_\kappa F$ from $T$ to the argument of $F$ in \eqref{chords} by
$U\int_\xi^\eta\Delta$. Using $D\ge0$ proves the lemma.
\end{proof}

\subsection{Testing the integral inequality}
Choose even step functions $v\ge0$, $0\le \vartheta\le1$ supported on
$I=[-L,L]$. Set $\rho=(1+\vartheta)/2$ on $I$, $m=\rho Q$, $D_0=(H_0-C_0)_+$
and
\begin{equation}\label{last:J}
 J_1=\frac1{2\pi}\int_I\rho gE,\quad J_b=\frac1{2\pi}\int_I mE,\quad
 J_0=\frac1{2\pi}\left(\int_I E(m+D_0v)-\int_\R H(R*v)\right).
\end{equation}
Since $\rho g\le A+\vartheta C$, a lower bound for $J_1$ in \eqref{last:J}
suffices by \eqref{costineq}. Define
\begin{equation}\label{last:operator}
 T_vE(x)=\iint_{\xi<x<\eta,\ \xi,\eta\in I}
 U(\xi,\eta)\big[E(\xi)v(\eta)+E(\eta)v(\xi)\big]\dd\xi\dd\eta .
\end{equation}
On $[0,2\pi]$, $F(t)=2\int_0^1(1-u)(1-\cos(tu))\dd u$. Thus $|F'|\le1/3$,
$|F''|\le1/6$, $F'(t)\le t/6$. The secant slope defining $U$ in
\eqref{last:HCU} is at most $(\pi+2)z/12$. Since
$K_\kappa(z)\le1/(\pi z^2)$, we have $U=O(1/z)$ near the diagonal.
For $\xi<x<\eta$ we have $z=(x-\xi)+(\eta-x)$, and
$\int_0^1\int_0^1 (u+v)^{-1}\dd u\dd v=2\log2$.
Thus the singularity in \eqref{last:operator} is integrable.
Test $R*H\ge DE$ against $v$ and apply Lemma~\ref{two}.
Interchanging the nonnegative integrals in the term involving
$\Delta$ by Tonelli's theorem
(see~\cite[p.~164, Theorem~8.8(a)]{Rud87}) gives
\[
 2\pi(J_1-J_0)\ge\int_I\Delta(\rho E-T_v E).
\]
Since $\Delta\ge0$ and $\int_I\Delta\rho E=2\pi(J_1-J_b)$, any $\chi\ge1$
satisfying $T_vE\le\chi\rho E$ almost everywhere gives
$J_1-J_0\ge(1-\chi)(J_1-J_b)$. Taking the smallest such $\chi$ and using
$J_0\ge w_0$ gives
\begin{equation}\label{ratio}
 J_1\ge w_0/\chi+(1-1/\chi)J_b,\qquad
 \chi=\max(1,\mathop{\rm ess\,sup}_{I} T_vE/(\rho E)).
\end{equation}
To bound the right side of \eqref{ratio}, we express both $T_vE/(\rho E)$
and $J_b$ in terms of $H$ using \eqref{split}.

\subsection{Quadrature bounds}
The \datafile{steps}{step functions} give $\vartheta,v$ in units of
$10^{-3},10^{-6}$ on the positive half of a grid of width $1/N$, $24\le
N\le160$. We give the error estimates for the \code{kernel}{two-point
calculation}.

\par\medskip
\noindent\textbf{Step 1: Lower bounds for $J_0,J_b$.}\enspace
Let $E_1$ be $e$ or a translate of $B$. In the first line we average over an
interval of length $1/N$ and in the second over a square of side $1/N$. All
quantities on the right are evaluated at the midpoint.
\begin{equation}\label{last:averages}
\begin{aligned}
 \av(E_1m)&\ge(1-0.3/N^2)E_1m,\\
 \av(E_1D_0)&\ge E_1[(1-0.4/N^2)H_0-(1+3/N^2)C_0]_+ .
\end{aligned}
\end{equation}
Indeed the absolute first and second logarithmic derivatives of $Q,e,B$ are
at most $1.2,2.5$ by differentiating $1/(\cosh(\nu x)\pm\cos\nu)$, using
$\nu/\sin\nu<1.2$. To bound $H_0$ in \eqref{last:HCU}, integrate
\begin{equation}\label{last:derivative}
 -\partial_\nu K_\nu(z)=\frac{\nu}{2\pi}
 \left(\frac{u}{\sinh u}\right)^3\int_0^1 t^2\frac{\sinh(tu)}{tu}\dd t,
 \qquad u=\nu z/2 ,
\end{equation}
from $\kappa$ to $\pi$. The integral in $t$ in \eqref{last:derivative} is
log-convex as a positive mixture of exponentials. Since $(\log(\sinh
u/u))''\le1/3$, the second logarithmic derivative of $H_0$ is at least
$-\pi^2/4$, a bound preserved by positive mixtures. A lower bound $-b$ for a
second logarithmic derivative gives the factor $1-b/(24N^2)$ by Taylor's
formula and Jensen's inequality, in each variable.

For the subtracted term use the primitive $2\arctan(\tanh(\kappa
x/2)/\tan(\kappa/2))$ of $Q$. Subtracting the term with $j=0$ in the partial fraction
expansion of $\csc^2(T/2)$~\cite[formula~(4.22.4)]{NIS26} gives
\begin{equation}\label{last:cotangent}
 K_\kappa=\frac{Q(\xi)Q(\eta)}{4\pi\sin^2(T/2)},\qquad
 C_0=\frac{Q(\xi)Q(\eta)}{\pi}\sum_{j\in\mathbb Z\setminus\{0\}}(T-2\pi j)^{-2}.
\end{equation}
As $\int_\R Q=2\pi-2\kappa$, the gap $2\pi-T$ is at least $Q(\xi)/1.2$ and
$Q(\eta)/1.2$ by the logarithmic derivative bound. Each summand in the
series for $C_0$ in \eqref{last:cotangent}, including the prefactor, has
logarithmic derivatives bounded by $3.6$ and $2.5+4(1.2)^2$. After
multiplication by $E_1(\xi)$, the absolute second derivatives in $\xi,\eta$
are at most 36 and 22 times the term, respectively. The two midpoint factors
have product at most
$(1+36e^{2.4/N}/(24N^2))(1+22e^{1.8/N}/(24N^2))\le1+3/N^2$.
At the midpoint evaluate $C_0=(z^2K_\kappa)(T/z)^2 F(T)/T^2$ by continuity.
The function $F(T)/T^2$ decreases, as $t^2+t\sin t-4(1-\cos t)\ge0$ on
$[0,2\pi]$ by two differentiations.

After summation against $v$, denote the resulting lower coefficients of
$E_1$ by $m_i$ at the midpoints $x_i=-L+(i-1/2)/N$, $1\le i\le 2LN$, of the
mesh on $[-L,L]$, with the outer mesh width excluded. Thus
\begin{equation}\label{last:Jzero}
 2\pi J_0\ge N^{-1}\sum_{i=1}^{2LN} m_i e(x_i)
       +\int H(u)\left[N^{-1}\sum_{i=1}^{2LN} m_i B(x_i-u)-(R*v)(u)\right]\dd u .
\end{equation}
At spacing $d_0\le1/12$, the ratio of $B$ to its linear interpolant lies in
$[1-d_0^2,1+d_0^2]$ by $|B''|\le4B$ and the logarithmic derivative bound.
For $R*v$ the midpoint sum interpolated at spacing $1/N$ has upper factor
$1+2/N^2$, since $|R'|\le\pi R$, $|R''|\le\pi^2R$ and
$(1+\pi^2e^{\pi/(2N)}/(24N^2))(1+\pi^2e^{\pi/N}/(8N^2))\le1+2/N^2$.
Interpolate the bracket in \eqref{last:Jzero} at spacing $1/N$ up to
$|u|=L+7$. Keep just the negative nodal parts times the maximum of $O$ on
their supports. The total tail loss is at most $2\sup O\,e^{-7\pi}\int v$,
using $R(t)\le\pi e^{-\pi|t|}$. For $J_b$ use only the first inequality in
\eqref{last:averages}, retaining the positive coefficients of $H$.

\par\medskip
\noindent\textbf{Step 2: Upper bound across a point.}\enspace
To estimate \eqref{last:operator} at $x$, choose the nearest grid edge $x_0$
and shift the grid by $x-x_0$. Include one extra cell at each end and take
neighboring maxima of $v$ and the smaller adjacent $\rho$ at $x_0$. Then
$E(\xi)/E(x)\le e^{1.8/N}E(\xi_0)/E(x_0)$ for the original midpoint $\xi_0$.
For midpoints $j$ cells apart, move each out and in by $1/N$ to obtain upper
and lower bounds on $T$, using zero if the inner endpoints cross. The
composite trapezoidal rule has relative error at most $1/(3N^2)$ since
$|Q''|\le2.88Q$ by differentiation, and $2.88e^{1.2/N}/12<1/3$.

Round the lower bound for $T$ down to a multiple $t_0$ of $1/200$ and call
the upper bound $T_1$. Compute the maximum slope $S$ from $t_0$ to
subsequent grid points up to $\pi(j+1)/N$ rounded up, stopping at $6.29$.
Use the trigonometric expression for $F$ in \eqref{last:sinc} throughout the
table. Rounding the far endpoint up moves the slope by at most $1/2400$
because the average of $F'$ changes at rate at most $1/12$ in each endpoint.
Thus the slope in $U$ is bounded by $s_*=\min(1/3,S+(T_1-t_0+1/200)/12)$.
With $l_j=j\log j$, $l_0=0$, the integral of $U$ over the pair is bounded by
\begin{equation}\label{last:lgrid}
 \frac{l_{j+1}+l_{j-1}-2l_j}{N}
 \left.z^2K_\kappa(z)\right|_{z=(j-1)/N}
 \min\left(\frac{\pi+2}{12},\frac{s_* N}{j-1}\right).
\end{equation}
For $j=1$ omit the term $s_*N/(j-1)$ in the minimum in \eqref{last:lgrid}.
The factor $(l_{j+1}+l_{j-1}-2l_j)/N$ is the exact integral of $1/z$ over
the pair of cells. Since $z^2K_\kappa(z)$ decreases, its maximum occurs at
$(j-1)/N$, with the limiting value used at zero.

\par\medskip
\noindent\textbf{Step 3: Use the boundary values of $H$ to bound both terms in \eqref{ratio}.}\enspace
At spacing $d_0=\max(1,\lfloor N/16\rfloor)/N$ interpolate on $[-Y,Y]$, with
$Y$ the last grid point at or before $L+7$. Index the linear hat functions $\lambda_j$ by their nodes
$-Y+(j-1)d_0$, $1\le j\le 1+2Y/d_0$, and put $b_j=\int\lambda_j H\le
m_j^*=d_0\sup_{\operatorname{supp}\lambda_j} O$. In upper bounds add
$4O(Y)(B(Y-x_i)+B(Y+x_i))/h$ for the tails, since $O(Y+t)\le4O(Y)e^{-ht}$
for $t\ge0$. In lower bounds omit them. Applying the interpolation factors
for $B$ and $R*v$ gives
\begin{equation}\label{last:joint}
 \frac{T_v E(x)}{\rho(x)E(x)}
 \le\frac{F_0+\sum_{j=1}^{1+2Y/d_0} F_j b_j}{D_*+\sum_{j=1}^{1+2Y/d_0} D_j b_j},\qquad
 J_b\ge w_b+\sum_{j=1}^{1+2Y/d_0} c_j b_j,\qquad D_*>0 .
\end{equation}
If the ratio in \eqref{last:joint} reaches $a\ge1$, then
$d_*=aD_*-F_0\le\sum_{j=1}^{1+2Y/d_0} g_j b_j$ with $g_j=(F_j-aD_j)_+$. Exclude $a$ and all
larger values when $\sum_{j=1}^{1+2Y/d_0} g_j m_j^*<d_*$. Otherwise, for any $\lambda\ge0$,
\begin{equation}\label{last:dual}
 J_b\ge w_b+\lambda d_*-\sum_{j=1}^{1+2Y/d_0}(\lambda g_j-c_j)_+m_j^* .
\end{equation}
The calculation chooses $\lambda$ by sorting $c_j/g_j$ for positive $g_j$,
then verifies \eqref{last:dual} independently of the ordering. For $a$ in
steps of $1/128$ starting at 1, use the larger of $w_b$ and the right side
of \eqref{last:dual}, capped at $w_0$. Substitute $a+1/128$ for $\chi$ in
\eqref{ratio} when $\chi\in[a,a+1/128]$. Every row terminates before 8. If
the essential supremum is not attained, take a sequence of ratios tending to
it and pass to the limit. The \code{kernel_checks}{row checks} compare this
value with $w$ and check \eqref{cost} using $\psi^2\le \vartheta/2$.

\subsection{Arithmetic for the two integral estimates}
The \code{strip}{elementary enclosures} use integer scale $10^{22}$. Use
Machin's formula for $\pi$, bisection for $\arccos$, and alternating series
for trigonometric functions and $\arctan$. For $|x|\le1$ the tail of the
degree 23 exponential series is at most $25/(24\cdot24!)$. The even series
for $\cosh x$ and $\sinh x/x$ through $x^{24}$ have remainders bounded by
$25/(24\cdot24!)$. For $1\le y\le2$ use the odd series in $(y-1)/(y+1)$ for
$\log y$ through degree 47 with remainder at most
$2\cdot3^{-49}/(49(1-1/9))$. The angle table uses steps of $10^{-4}$ with
both rotation coefficients accurate to two integer units. Each rotation adds
at most eight units of Euclidean error including rounding, since the current
coordinates have modulus at most $10^{22}+10^6$ and exact rotation is
isometric. All comparisons use outward rounding. The integral sums in
\sect{sec:iteration} and this section use scales $10^7$ and $10^8$,
respectively. For matrix products of nonnegative integers the row sum times
the largest entry of the second factor is checked to be below $2^{62}$ for
signed 64-bit integers or $2^{52}$ for binary64. All partial sums are then
exact.

For the two-point comparison, \eqref{ratio} gives the required lower bound
$w$ and \eqref{cost} gives the upper bound $W$. For iteration the lower
bound comes from \eqref{iterbound}. Thus \eqref{costineq} proves \eqref{row}
in both cases, completing the proof of
Proposition~\ref{rows}.\hfill$\square$

\section{Ordered lower bounds for the critical radii}\label{sec:radii}

Return to the notation of \sect{sec:area}, with $R_1\le\cdots\le R_{n-1}$.
We first use one cut at a time to bound the ordered radii for $12\le
n\le17$. For $n=17$ we will combine several cuts in \sect{sec:sum} to
improve the bounds on $R_5$ and $R_6$.

We start at the largest radius. Since $p(\zeta_*)=1$, assumption \eqref{bad}
gives $R_{n-1}\ge1$. Suppose $R_{n-i}\ge b_i$ for $1\le i\le j$, where
$1=b_1\ge\cdots\ge b_j\ge r\ge0.18$. Assume that at most $j$ radii exceed
$r$. Every critical point in $V$ satisfies $R_i\ge q_i>r$, so its index
belongs to $\{n-j,\ldots,n-1\}$. Set $h_i=0$ outside $V$.

By \eqref{outside}, $nh_{n-i}\le R_{n-i}^{-2}\le b_i^{-2}$ for $1\le i\le
j$. Thus the hypothesis of \eqref{row} holds whenever $Mr^2\le nb_j^2$. If
$u_1\le\cdots\le u_j$ satisfy $nh_{n-i}\le u_i$, the definition of $T_W$ in
Proposition~\ref{rows} gives
\begin{equation}\label{ordered}
 nw\le \sum_{i=1}^j B_i u_i,\qquad
 B_i=1+\min(1,(W-j+i)_+).
\end{equation}
If \eqref{ordered} fails and $j<n-1$, at least $j+1$ radii exceed $r$. Hence
$R_{n-j-1}>r$, and we can append $b_{j+1}=r$. We process the rows in
decreasing order of $r$. The argument uses $q_i\le R_i$ at each index,
without assuming that the $q_i$ are ordered.

\subsection{Using both exterior coefficients}
Put $u=n/|a_s|$, $Z=\max(2,-2\Rea(B_s/a_s))$ in \eqref{outside}. For
$t=uR_{n-i}$, $D=1+t^2-Zt$, $L=2t/(1+t^2)$ it gives
\begin{equation}\label{last:exterior}
 -\log(nh_{n-i} R_{n-i}^2)\ge(1-t)^2+H(t,D),\qquad
 H(t,D)=\tfrac12D^2-\tfrac12(D-L)_+^2 .
\end{equation}
To prove \eqref{last:exterior}, write $y=t\exp(i\theta)$, take the real part
of the second coefficient after rotation by $-\theta$, and minimize
$v+(D-v/L)^2/2$ over $v=2t(1-\cos\theta)\ge0$. Raising $Z$ to 2 when
necessary only decreases the minimum since $D$ stays nonnegative during that
change.

For $0.9\le u\le1.5$ use
\begin{equation}\label{both}
 u_i=\frac{\exp(-(1-b_i u)^2)}{b_i^2}
 [1-\gamma_i\min(1/2,(1+b_i^2u^2-Zb_i u)^2)],
\end{equation}
where $\gamma_i$ equals $0.30,0.34,0.44$ for $b_i$ in
$[0.18,0.20),[0.20,0.34),[0.34,1]$, respectively. To deduce \eqref{both}
from \eqref{last:exterior}, first take $ub_i\le t\le2$. If $D\le L$,
concavity and $2(1-e^{-1/4})>0.44$ give the bracket with $D$ in place of its
endpoint value. If $1\le t\le2$ and $D>L$, use $L\ge0.8$. Otherwise
$H/D^2=x-x^2/2$ with $1>x=L/D\ge L/(1-t)^2$. This case is impossible for
$0.306\le t<1$. At $t\ge0.162,0.18$ the respective lower bounds for $H/D^2$
are $0.34,0.38$, giving the first two constants by concavity. The
\code{constants}{constant checks} verify the rational bounds on $H/D^2$.

For fixed $\gamma_i$ the expression
$t^{-2}\exp(-(1-t)^2)[1-\gamma_i\min(1/2,D^2)]$ decreases up to 2. On the
uncapped part use $-tDD'=-D(t^2-1+D)\le(1-t^2)^2/4$ and
$2(1+t^2-t)(1-\gamma_i/2)>\gamma_i(1-t^2)^2/2$, splitting at $3/2$. Beyond 2
the first two factors alone are bounded by $e^{-1}/4$, smaller than the full
expression at $3/2$. This proves \eqref{both} and the required order, since
$\gamma_i$ increases with $b_i$.

When $u\notin[0.9,1.5]$, omit the bracket in \eqref{both}. For $u<0.9$ use
$0.9$ and for $u>1.5$ replace $(1-b_i u)^2$ by $(1.5b_i-1)_+^2$.

\subsection{Elimination of the parameters}
For each interval $I=[j_0/40,(j_0+1)/40]$, $36\le j_0\le59$, let
$x_i=\max_{u\in I}(1-b_i u)^2$ and put
\begin{equation}\label{last:taylorradii}
 d_i=1-x_i/2+x_i^2/6-x_i^3/24,\quad
 C_i=\gamma_i(1-x_i+x_i^2/2-x_i^3/6).
\end{equation}
With the coefficients in \eqref{last:taylorradii}, Taylor's inequalities
applied to \eqref{both} give the following upper bound on the right side of
\eqref{ordered}.
\begin{multline}\label{last:quadbound}
\max_{u\in I}\sum_{i=1}^j B_i[(1-d_i)b_i^{-2}+2d_i u/b_i-d_i u^2]\\
 -
 \min\left\{
 \min_{\substack{t\in I^2\\v\in\R}}\sum_{i=1}^j B_i C_i(b_i^{-1}+b_it-v)^2,
 \ \sum_{\substack{1\le i\le j\\b_i\ge0.7}}B_i C_i(0.55-x_i/b_i)_+^2\right\},
\end{multline}
where $I^2=\{u^2:u\in I\}$. To check the minimum in \eqref{last:quadbound},
suppose first that $(Z-2)u\le0.55$. Then the absolute value inside the
square in \eqref{both} is at most $\max(0.838^2,0.55)<1/\sqrt2$. Take $v=Zu$
and $t=u^2$. If $(Z-2)u>0.55$, keep only the terms with $b_i\ge0.7$ and use
$0.55b_i<1/\sqrt2$. In the first minimum in \eqref{last:quadbound}, the
minimizing $v$ is the mean of $b_i^{-1}+b_it$ with weights $B_iC_i$.
Substitution leaves two one-variable quadratic optimization problems on
closed intervals.

The \code{radii}{ordered calculation} rounds $C_i$ down and keeps $\sum_{i=1}^j
B_iC_i$ exact. In computing the weighted variance in \eqref{last:quadbound},
it rounds the moments of orders $\pm2$ down and the moments of orders $\pm1$
up. The coefficient scale is $10^{12}$ and the fractional weight scale is
$10^{13}$. For $u<0.9$ and $u>1.5$ the fourth-order Taylor upper bound
suffices.

The \code{small_degrees}{checks for $12\le n\le16$} use the bounds obtained
from \eqref{ordered} together with $R_i\ge1/(4n)$ from \sect{sec:area}. For
$n=17$ we also use the counts in \sect{sec:sum}. Since $b_i$ bounds
$R_{n-i}$ here, the list $b_1,\ldots,b_{n-1}$ must be reversed before it is
used with $R_1,\ldots,R_{n-1}$ in \sect{sec:box}.

\section{Counting critical values above a given modulus}\label{sec:sum}

For $n=17$ we will show that at least twelve critical values have modulus
greater than $0.600$ and at least eleven have modulus greater than $0.680$,
counting multiplicities. All 102 choices of $(r,s)$ have $s\le1$. The
\code{verify_cuts}{verification of the 2163 rows} compares the first 40
groups with the \datafile{parameters}{parameters for iteration}, the next 26
with the \datafile{steps}{two-point tests}, and recomputes the remaining 36
by \sect{sec:iteration}.

We use only rows with $M\le n$. The component in Proposition~\ref{rows} lies
in $\Omega_s\subset\Omega$. Green function monotonicity at the common
boundary point gives $s h_i\le x_i$ there. Also $n h_i\le1/R_i^2<1/r^2$ by
\eqref{outside}. If $n x_i\le H_r$ for $q_i>r$, then $sT_W(\mathbf h)\le
(W/n)\min(s/r^2,H_r)$. Multiplying \eqref{row} by $s$ gives
\begin{equation}\label{cutbound}
 \sum_{\substack{1\le i\le n-1\\q_i>r}}x_i\ge w_r=\left[sw-\frac Wn\min(s/r^2,H_r)\right]_+ .
\end{equation}
Initially use $H_r=1/r^2$. The bounds of \sect{sec:power} will reduce $H_r$.

\subsection{Two sums with a common constraint}
Fix $0\le r_0<1$ and let $I=\{i:\zeta_i\in\Omega,\ q_i>r_0\}$. The index of
$\zeta_*$ belongs to $I$. Suppose $|I|\le m_0$. For each $r\ge r_0$ in the
data, take the largest lower bound $w_r$ in \eqref{cutbound}. Arrange the
distinct radii in decreasing order $r_1>\cdots>r_J$. Let $\Delta_j$ be the
increase in the running maximum of $w_{r_1},\ldots,w_{r_j}$, starting from
zero. For any nonnegative nondecreasing function $B$, summation by parts
gives
\begin{equation}\label{last:summation}
 \sum_{i\in I}x_iB(q_i)\ge\sum_{j=1}^J\Delta_jB(r_j).
\end{equation}
Indeed, the sum of the $x_i$ over $q_i>r_j$ is at least
$\sum_{\ell=1}^j\Delta_\ell$. Multiply by $B(r_j)-B(r_{j+1})$ for $j<J$ and
by $B(r_J)$ for $j=J$, then sum. Taking $B(q)=q^2$ gives $Z\ge
A=\sum_{j=1}^J\Delta_jr_j^2$. More generally, whenever $Z\ge A$ and $w_r>0$,
there is an $i\in I$ such that
\begin{equation}\label{one}
 q_i>r,\qquad d_i\le\log\left(1+\frac{m_0/n-A}{r^2 w_r}\right).
\end{equation}
Indeed, summing over $i\in I$ with $q_i>r$ gives $\sum_{i\in I,\, q_i>r} t_i\ge nr^2w_r$ and
$\sum_{i\in I,\, q_i>r}(1-t_i)\le m_0-nA$. Hence at least one ratio $(1-t_i)/t_i$ is at most
$(m_0-nA)/(nr^2w_r)$, by averaging with weights proportional to $t_i$.
Taking logarithms gives \eqref{one}. Replacing $m_0$ by $n-1$ gives a weaker
bound that is sometimes sufficient. Apply \eqref{reverse} up to four times
to bound $T_i$, then use \eqref{gain} to obtain $|Y(\beta_i)|\le e$. Since
$q_i>r$, \eqref{cut:B} gives $Q\ge B(r,e)$.

Let $H(q),U(q)$ be positive upper bounds for $n x_i,n x_iR_i^2$ at $q_i=q$.
For $\lambda\ge0$, $\mu\ge1/e$, put
\begin{equation}\label{last:envelopes}
 B_\lambda(r)=\inf_{q\ge r}(q^2+\lambda/H(q)),\qquad
 B_\mu^\circ(r)=\inf_{q\ge r}q^2(\log T(q)+\mu/T(q)),\quad T(q)=\min(\mu,U(q)).
\end{equation}
Both functions in \eqref{last:envelopes} are nonnegative and nondecreasing.
Applying \eqref{last:summation} to each gives
\begin{equation}\label{sums}
 Z\ge\sum_{j=1}^J\Delta_jB_\lambda(r_j)-\lambda m_0/n,\qquad
 -Z\bar d\ge\sum_{j=1}^J\Delta_jB_\mu^\circ(r_j)-\mu m_0/n .
\end{equation}
Indeed $(t_i+\lambda)/n\ge x_iB_\lambda(q_i)$. Likewise $(t_i\log
t_i+\mu)/n\ge x_i B_\mu^\circ(q_i)$, since $\log t+\mu/t$ decreases up to
$\mu$ and then increases, with minimum $1+\log\mu\ge0$. Here
$t_i=nx_iq_i^2\le nx_iR_i^2\le U(q_i)$, and $\sum_{i\in I}t_i\log
t_i=-nZ\bar d$ by \eqref{cut:weights}.

\subsection{The finite iteration}
We specify how \eqref{sums} is used in the \code{center}{center estimates}
and the \code{counts}{two restricted counts}. For $n_l\le n\le n_h$ take
$m_0=n-1-k$ for a fixed $k$. Use $n_l$ in \eqref{cutbound} and to test $M$,
and $n_h$ for the largest $m_0/n$. Start with $Z\ge A$, $\bar d\le
D=-\log(n_h A/(n_h-1-k))$, discarding an impossible case if $n_h A>n_h-1-k$.

\par\medskip
\noindent\textbf{Step 1: Subdivision in $d_c$.}\enspace
Subdivide $[0,D]$ equally and on each subinterval use the upper bounds
$h_0,G_h$ from \sect{sec:center} with $u_h=h_0$. With $a_*$ a lower bound
for $a$, use $C=\min(1,a_*\exp(d_{c,l}-G_h))$ in \eqref{power}. For
$b_2=0.10,0.12,\ldots,0.80$ let $j=\lfloor(n_l-1-k)/2\rfloor$ and
$U_0=(n_h-k)b_2J_j/(1-b_2^2)$. By \eqref{power}, an exponent $\gamma>0$ is
admissible if
\begin{equation}\label{last:exponent}
 \frac\gamma n\le\frac1R\left[-\frac{n_l-1-k}{2n_l}\log v
       -\max\left(\frac{\log U_0}{n_l},\frac{\log U_0}{n_h}\right)\right]
\end{equation}
since $J_j$ decreases with $j$. For each $b_2$, use \eqref{last:exponent} to
bound the admissible exponent. Select the largest certified exponent giving
$W\ge2$. To improve only \eqref{boundaryscale}, split $[0,h_0]$ for $u$ into
six equal intervals. Use the right endpoints as $u_h$ and repeat at the same
$b_2$. Keep the larger admissible exponent on each interval, multiply by
$1+u$ at the left endpoint and take the minimum over the intervals. The
original lower bounds for $\gamma,W$ remain available because the inner
circle is unchanged.

\par\medskip
\noindent\textbf{Step 2: Lower bounds for $Q$.}\enspace
Start with \eqref{one}. When $\gamma\ge3$, $Q\ge0.45$ and $W\ge w$, we use
the constants in \eqref{last:wtable} for \eqref{boundaryscale}.
\begin{equation}\label{last:wtable}
 \begin{array}{c|rrrrr}
 w&2&3&4&5&6\\ \hline
 C_0&1.51&1.17&1.06&1.03&1.01
 \end{array}
\end{equation}
Indeed on $l\le|\beta_i|^2\le z$ use $y=\min(w,-1.5\log z)$ and
$e=e^{-y}/(v_1+\sqrt{1+v_1^2})$, $v_1=y[1-1.645(y/w)^2]_+$.
Since $\sin t\ge t-t^3/6$, we have $E_W(y)\le e$ in \eqref{gain}. Inequality
\eqref{cut:B} and $Q\ge0.45$ give $q_i/Q\le(1+e)/(1-0.55e)$. On each of the
$10^4$ equal cells $[l,z]$ of $[0,1]$ the program verifies
$(1-l)((1+e)/(1-0.55e))^2<C_0$ for the corresponding column of
\eqref{last:wtable}.

Round the resulting $a_0$ down to multiples of $1/200$. If $a_0\ge0.10$ use
Lemma~\ref{locate} for an admissible pair $(w,y_*)$ from
\begin{equation}\label{last:pairsW}
 \begin{array}{c|rrrrrrrrrrrrrrrr}
 w&2&3&4&5&6&7&8&10&13&17&20&24&27&35&50&80\\
 y_*&1&2&3&3&4&4&5&6&7&9&11&13&15&16&16&16
 \end{array}
\end{equation}
For each pair in \eqref{last:pairsW}, test $\exp(-2y_*/\gamma)\ge h_0$. On
$[l,z]$ of width at most $1/128$ use $S_y\le(1/a_0-1)z/(2(1-1.234(z/w)^2))$
and $b_3\le\exp(-l)$. The denominator is checked positive and $L_y$
increases in both variables wherever positive. If no pair passes the test,
retain only the bound for $Q$ obtained from \eqref{one} and \eqref{cut:B}.

\par\medskip
\noindent\textbf{Step 3: Upper bounds for individual terms.}\enspace
Use \eqref{small} and \eqref{radial} for $y\le\min(16,\lfloor W\rfloor)$,
using $\sin t\ge t-t^3/6$ for $t\ge0$. In units of $1/4000$, the successive
endpoints are $0,400,2000,6000,16000,64000$ and the steps are
$10,10,20,50,200$. Double the steps for the restricted counts. Subtract one
unit after downward rounding the threshold in \eqref{small} to retain
strictness. Start at $(q,U)=(1,1)$ and keep decreasing thresholds. On each
interval $[l,b]$ take $U$ from the upper endpoint and $H=U/l^2$. Use
$U=1,H=1/q^2$ above one. The mesh merely selects inequalities, each valid up
to its threshold. Thus there is no interpolation in $q$.

\par\medskip
\noindent\textbf{Step 4: Updating the sums.}\enspace
Take $H_r=\sup_{q>r}H(q)$ in \eqref{cutbound}. In \eqref{sums} the
\code{center}{program} tests $\lambda$ and $\mu$ from \texttt{LAM} and
\texttt{MU}, respectively, dividing the stored entries by $1000$. The ranges
are $0\le\lambda\le40$ and $0.55\le\mu\le2$. Let $A'$ and $F$ be the largest
lower bounds obtained for $Z$ and $-Z\bar d$, respectively. Then
\begin{equation}\label{last:update}
 \bar d\le\frac{\max(0,-F)}{\max(A,A')}.
\end{equation}
Discard the interval if the right side of \eqref{last:update} is smaller
than $d_{c,l}$, or if $A'>m_0/n$ throughout the interval. Over the surviving
intervals take the minimum of $A'$ and the maximum of the right side of
\eqref{last:update}. Keep the larger lower bound for $Z$ and the smaller
upper bound for $\bar d$, also imposing $\bar d\le-\log a$. Each iteration
preserves the necessary inequalities, so the argument requires no
convergence assumption.

\subsection{Arithmetic and the restricted counts}
The \code{center}{directed calculations} use scale $10^9$ with integer
square roots and internal scale $X=10^{27}$ for logarithms and exponentials.
For logarithms, reduce to $1\le y\le2$ by at most 32 powers of two. Use the
odd series as in \sect{sec:two} through degree 61, with remainder at most
$2\cdot3^{-63}/(63(1-1/9))$. Errors in the argument and its square are at
most $1/X,3/X$. Horner recursion contracts by $1/9$, with intermediate sums
bounded by 2, giving rounding error less than $100/X$ per series.

For $\exp(-x)$ use $[0,10^{-9}]$ for $x\ge24$, otherwise the degree 18
alternating series at $x/64$ followed by six squarings. The initial tail is
at most $(3/8)^{19}/19!$. Recursion contracts by $3/8$ with rounding
allowance $3/X$ per step. Each squaring at most doubles the error and adds
$1/X$. The errors for the logarithm and exponential are each less than one
unit at the working scale. The program subtracts one unit from the floor for
the lower bound and adds three to that lower bound for the upper.

For $n=17$, the \code{counts}{two count tests} take $(k,r_0)=(5,0.600)$ and
$(6,0.680)$, with $m_0=16-k$. Each test uses $12$ intervals in $d_c$ and
allows at most $16$ iterations. The first test excludes $|I|\le11$ at
iteration six. The second excludes $|I|\le10$ at iteration three. Thus at
least $12$ of the $16$ critical values satisfy $q_i>0.600$, and at least
$11$ satisfy $q_i>0.680$. Since $R_i\ge q_i$ and $R_1\le\cdots\le R_{16}$,
we obtain
\begin{equation}\label{last:count17}
 R_5>0.600,\qquad R_6>0.680 .
\end{equation}
Combine \eqref{last:count17} with the lower bounds from \sect{sec:radii} by
taking the larger bound at each index and then the running maximum in
increasing order of $i$. The result verifies the \code{boxes}{radius table},
whose entries are stored in thousandths. At a zero entry we use only the
Koebe bound $R_i\ge1/(4n)$
(see~\cite[p.~18, Theorem~I.4.1]{GM05}).

\section{Elementary symmetric functions of a centered vector}\label{sec:sym}

For $12\le n\le17$ we keep at most three critical points as separate
variables. We subtract the mean from the remaining variables and bound the
elementary symmetric functions of the centered vector. Han and
Niles-Weed~\cite[Theorem~1.1]{HN26} give a dimension-independent bound after
normalization by the square root of the corresponding binomial coefficient.
In \sect{sec:box} we need explicit constants for the first few orders. We
begin with the coefficient estimate used in \eqref{cauchy}.

\begin{lem}\label{sym}
Let $z\in\C^d$, $\sum_{i=1}^d z_i=0$, $\sigma^2=\sum_{i=1}^d|z_i|^2$. The
elementary symmetric functions satisfy $|e_j(z)|\le H_j\sigma^j$ with
$H_0=1$, $H_1=0$ and, for $2\le j\le d$,
\begin{equation}\label{last:Hj}
 H_j=\min\left(\sqrt{\frac{d^{d-j}}{j^j(d-j)^{d-j}}},\binom dj d^{-j/2}\right),
 \qquad 0^0=1.
\end{equation}
One may also use $H_2=1/2$, $H_3=1/3$, $H_4=(d-2)/(8d)$, $H_5=0.072$ when
the index is at most $d$. For $d\ge7$ one may take
$H_3=(d-2)/(3\sqrt{d(d-1)})$. For $8\le d\le15$ \eqref{last:H56} gives
admissible values of $10^3 H_j$.
\begin{equation}\label{last:H56}
\begin{array}{c|rrrrrrrr}
 d&8&9&10&11&12&13&14&15\\\hline
 10^3H_5&42&46&49&52&54&56&58&60\\
 10^3H_6&11&13&14&15&16&17&18&18
\end{array}
\end{equation}
\end{lem}
\begin{proof}

\par\medskip
\noindent\textbf{Step 1: General bounds.}\enspace
If $\sigma=0$ the conclusion is immediate. Otherwise, by homogeneity take
$\sigma=1$. The quadratic mean bound $|\prod_{i=1}^d(1-z_i
t)|\le(1+|t|^2/d)^{d/2}$ and Cauchy's estimate with $|t|^2=jd/(d-j)$ give
the first bound in \eqref{last:Hj}, taking a limit at $j=d$. The second
follows by Maclaurin's inequalities for the moduli. Write $s_j=\sum_{i=1}^d
z_i^j$. Newton's identities give $2e_2=-s_2$, $3e_3=s_3$. Since
$\sum_{i=1}^d z_i=0$, we have
\[
 \prod_{i=1}^d(1-z_it)=\prod_{i=1}^d\bigl((1-z_it)\exp(z_it)\bigr).
\]
Each factor on the right has zero linear term and coefficients of modulus
$(j-1)|z_i|^j/j!$ for $j\ge2$. The fifth coefficient is bounded by
\[
 |e_5|\le\sum_{i=1}^d|z_i|^2
 \left(\frac{|z_i|}{6}-\frac{2|z_i|^3}{15}\right)
 \le\frac{\sqrt{5/12}}9<0.072 ,
\]
since $x/6-2x^3/15$ attains its maximum for $x\ge0$ at $x=\sqrt{5/12}$.

For $d\ge7$ let $a$ be a largest entry in modulus, $y=|a|^2\le(d-1)/d$. If
$y\le1/2$, $|s_3|\le1/\sqrt2$ suffices. Otherwise put $h=1/(d-1)$ and write
the other entries as $w_i-ha$, $1\le i\le d-1$. Then $\sum_{i=1}^{d-1} w_i=0$ and
$\sum_{i=1}^{d-1}|w_i|^2=T=1-(1+h)y$. Expanding gives
\begin{equation}\label{last:cube}
 |s_3|\le(1-3h-4h^2)y^{3/2}+3h\sqrt y+T^{3/2}.
\end{equation}
The right side of \eqref{last:cube} is convex on $[1/2,1/(1+h)]$ since
$(1-3h-4h^2)y\ge h$ there. At $y=1/(1+h)$ the right side of
\eqref{last:cube} equals $(d-2)/\sqrt{d(d-1)}$. At the left the value is
$(1+3h-4h^2+(1-h)^{3/2})/(2\sqrt2)$, increasing up to $h=1/6$, where it is
below $5/\sqrt{42}$.

\par\medskip
\noindent\textbf{Step 2: The bound for $e_4$.}\enspace
For $d\ge4$ work on the real space $V=\mathbf1^\perp$ with orthogonal
projection $\Pi =I-\mathbf1\mathbf1^{\mathsf T}/d$. Extend real maps complex
linearly. Write $[X,Y]$ for the bilinear coordinate pairing, and use the
Hermitian norm. Set $E_i=\Pi \mathbf e_i$ for the coordinate vectors
$\mathbf e_i$, $h=1-2/d$. On symmetric matrices in $V\otimes V$ put $DW=\Pi
(W_{ii})_i$. Then $D^*v=\Pi \diag(v)\Pi $ and $DD^*=hI$ by taking diagonals.
Thus $I-2D^*D/h$ is a reflection. For $W=zz^{\mathsf T}$ we have
\[
 8e_4=s_2^2-2s_4=h[W,(I-2D^*D/h)W].
\]
Since the reflection preserves the norm and $\|W\|=\|z\|^2=1$, Cauchy's
inequality gives $|e_4|\le h/8=(d-2)/(8d)$.

\par\medskip
\noindent\textbf{Step 3: Orthogonal subspaces of symmetric tensors of order three.}\enspace
To prove \eqref{last:H56} assume $8\le d\le15$. Write $\operatorname{Sym}$
for averaging over permutations of tensor indices and $z^{[j]}=(z_i^j)_i$.
We specify three linear maps on symmetric tensors of order three by giving
their values on pure powers $Z=z^{\otimes3}$.
\begin{equation}\label{last:maps}
 T_1Z=\Pi  z^{[3]},\quad T_2 Z=s_2z,\quad
 LZ=(\Pi  z^{[2]})z^{\mathsf T},\quad T=(T_1,T_2)^{\mathsf T}.
\end{equation}
Polarization extends the formulas in \eqref{last:maps} uniquely to linear
maps on the symmetric tensors. Put $U=\sum_{i=1}^d E_i^{\otimes3}$. Then
$[U,Z]=s_3$, $\tau=\|U\|^2=(d-1)h$, $TU=0$ and
\begin{equation}\label{last:gram}
 TT^*=G\otimes I_V,\qquad
 G=\begin{pmatrix}1-3/d+3/d^2&1-1/d\\1-1/d&(d+1)/3\end{pmatrix}.
\end{equation}
Indeed $T_1^*v=\sum_{i=1}^d v_i E_i^{\otimes3}$ and
$T_2^*v=\operatorname{Sym}(v\otimes \Pi )$. Contracting with $[E_i,E_j]=(\Pi
)_{ij}$ gives $G_{11}$ and $G_{12}$ in \eqref{last:gram}. In the last entry
the three possible positions of $v$ contribute $d-1,1,1$.

Decompose $V\otimes V$ orthogonally into $\R \Pi $, $D^*V$, the symmetric
matrices with zero diagonal and the skew matrices. Let $L_+,L_-$ be $L$
projected onto the last two spaces and put $f=1-4/d$. Then $L_+L_+^*=(f/3)I$
and $L_-L_-^*=I/3$. In fact $L^*W=\sum_{i=1}^d\operatorname{Sym}(E_i\otimes
E_i\otimes W^{\mathsf T}\mathbf e_i)$, so for a real matrix with zero
diagonal
\begin{equation}\label{last:adjoint}
 3\|L^*W\|^2=\sum_{1\le i,j\le d}(\Pi )_{ij}^2(WW^{\mathsf T})_{ij}
      +2\sum_{1\le i,j\le d}(\Pi )_{ij}W_{ij}W_{ji}
 =h\|W\|^2-2\operatorname{tr}(W^2)/d .
\end{equation}
Polarization of \eqref{last:adjoint} shows that the ranges of $L_+^*$ and
$L_-^*$ are orthogonal. Contracting $L$ with $U,T_1^*v,T_2^*v$ gives
$LU=h\Pi $, $LT_1^*v=hD^*v$ and $LT_2^*v=2D^*v/3$. Hence
\begin{equation}\label{last:orth}
 Q_0=U[U,\cdot]/\tau,\qquad Q_+=3L_+^*L_+/f,\qquad Q_-=3L_-^*L_-
\end{equation}
are mutually orthogonal projections whose ranges are perpendicular to the
range of $T^*$.

\par\medskip
\noindent\textbf{Step 4: The fifth and sixth coefficients.}\enspace
For real $a,k$ let $v=-5-a-k$ and define
\begin{equation}\label{last:M}
 MZ=a s_3\Pi +6\Pi \diag(z^{[3]})\Pi
        +v s_2 \Pi \diag(z)\Pi +k\operatorname{Sym}(LZ).
\end{equation}
By \eqref{last:M} and Newton's identities, $[W,MZ]=6s_5-5s_2s_3=30e_5$. Put
$x=6h+k$, $y=hv-k/d$. The orthogonal decomposition in \eqref{last:orth} and
the Gram matrix in \eqref{last:gram} give
\begin{equation}\label{last:Mnorm}
 \|M\|^2=\max\{h[(a+6/d)(d-1)+k]^2,\ (x,y)G(x,y)^{\mathsf T}/h,\ fk^2/3\}.
\end{equation}
Indeed $M^*\Pi =[(a+6/d)(d-1)+k]U$, $M^*D^*v_1=xT_1^*v_1+yT_2^*v_1$ by
$L^*D^*=T_1^*-T_2^*/d$, and the remaining symmetric summand uses $kL_+^*$.
Since $\|W\|=\|Z\|=1$, it follows that $30|e_5|\le\|M\|$.

Put $q_\pm=[Z,Q_\pm Z]$, $P_*=s_2(s_4-s_2^2/d)$ and
$D_*=s_6-2s_2s_4/d+s_2^3/d^2-s_3^2/d$. Taking the symmetric and skew parts
of $LZ$ and removing the first two projections in the symmetric part gives
\begin{equation}\label{last:projections}
 q_+=\frac3f\left(\frac{P_*+s_3^2}2-\frac{s_3^2}{d-1}-\frac{D_*}h\right),
 \qquad q_-=\tfrac32(P_*-s_3^2).
\end{equation}
Here $\operatorname{tr}LZ=s_3$ and $D\operatorname{Sym}(LZ)=T_1Z-T_2Z/d$.
For real $b,c,l$, substitute \eqref{last:projections} and determine
$u,s,w,t$ by matching the coefficients of $s_2^3,s_2s_4,s_3^2,s_6$ in
\begin{equation}\label{last:form}
\begin{aligned}
 -48e_6&=s_2^3-6s_2s_4-\tfrac83s_3^2+8s_6\\
 &=b s_2^3+cq_++lq_-+t s_3^2/\tau+u(s_6-s_3^2/d)+2s s_2s_4+w s_2^3 .
\end{aligned}
\end{equation}
The right side of \eqref{last:form} is the bilinear quadratic form on $Z$
associated with
\[
 bI+cQ_++lQ_-+tQ_0+T^*(J\otimes I)T,\qquad
 J=\begin{pmatrix}u&s\\s&w\end{pmatrix}.
\]
On the range of $T^*$, the operator has matrix $bI_2+G^{1/2}JG^{1/2}$ on
each copy of $\R^2$, by \eqref{last:gram}. Since $\det G=(d-2)(d-3)/(3d)>0$,
the matrix is similar to $bI_2+JG$. On the orthogonal complement the only
possible eigenvalues are $b,b+c,b+l,b+t$ by \eqref{last:orth}. The largest
absolute eigenvalue therefore bounds $48|e_6|$.

The \code{symmetric}{rational comparisons} supply $a,k,b,c,l$ as integer
multiples of $10^{-4}$ in each dimension. For $e_5$ the program compares the
three terms of \eqref{last:Mnorm} with $(30H_5)^2$. For $e_6$ it compares
$|b|,|b+c|,|b+l|,|b+t|$ with $48H_6$. For each choice of sign it verifies
that the trace and determinant are positive for $48H_6I_2\pm(bI_2+JG)$. It
follows that both eigenvalues of $bI_2+JG$ have modulus less than $48H_6$,
completing the verification of \eqref{last:H56}.
\end{proof}

\section{Simultaneous tests at several critical points}\label{sec:box}

We now apply Lemma~\ref{sym} from \sect{sec:sym} to the critical points that
we do not track individually. In the normalization of \sect{sec:area}, let
$\omega_i$ be as in \eqref{secants}. Throughout this section and
\sect{sec:cover} write
\begin{equation}\label{last:box}
 \rho=|\zeta_1|,\qquad U=\sum_{i=2}^{n-1}\omega_i,\qquad
 p_0(z)=\frac{p(\zeta_1z)}{\zeta_1}.
\end{equation}
By \eqref{last:box} and \eqref{bad},
\[
 p_0'(z)=\prod_{i=1}^{n-1}(1-\omega_i z),\qquad
 |\omega_i p_0(1/\omega_i)|\le1/n .
\]
Conjugating if necessary, assume $\Ima U\ge0$. Fix $1\le k\le3$. We cover
the possible values of $U,\omega_2,\ldots,\omega_k$ by closed squares. For
each square use a center and a radius satisfying $|U-U_0|\le r$ and
$|\omega_i-z_i|\le s_i$ for $2\le i\le k$. Set $z_1=1$, $s_1=0$. Choose
nonincreasing upper bounds $v_i$ for $|\omega_i|$ with $v_1=1$. The sum $S$
and mean $u$ of the remaining entries satisfy $|u-u_0|\le E$, where
\begin{equation}\label{last:boxmean}
 d=n-1-k,\quad S=U-\sum_{i=2}^k\omega_i,\quad u=S/d,\quad
 u_0=(U_0-\sum_{i=2}^k z_i)/d,\quad E=(r+\sum_{i=2}^k s_i)/d .
\end{equation}
Let $R$ be an upper bound for $\rho$. Write $b_j$ for the lower bound on
$R_j$ in the increasing list from \sect{sec:sum}. For $j>k$ we have
$|\omega_j|=\rho/(nR_j)\le y_j=\min(v_k,R/(nb_j))$, with $y_j=v_k$ when
$b_j=0$. If $L_0\le|S|$ and $L_1\le|1+U|$, every admissible tuple must
satisfy
\begin{equation}\label{screen}
 L_0\le\sum_{j=k+1}^{n-1}y_j,\quad 0\le V^2=\sum_{j=k+1}^{n-1}y_j^2-L_0^2/d,\quad
 2L_1^2\le (n-1)\left(\sum_{i=1}^k v_i^2+\sum_{j=k+1}^{n-1}y_j^2\right).
\end{equation}
The first inequality in \eqref{screen} is the triangle inequality. Centering
at $u$ in \eqref{last:boxmean} gives
\begin{equation}\label{last:variance}
 \sum_{j=k+1}^{n-1}|\omega_j-u|^2
 =\sum_{j=k+1}^{n-1}|\omega_j|^2-\frac{|S|^2}d\le V^2 .
\end{equation}
The last inequality in \eqref{screen} follows from \eqref{intro:spread},
since $\sum_{i=1}^{n-1}\omega_i=1+U$.

\subsection{Radial integration}
The path $f([0,1))$ starts at $0$ and tends to $\zeta_*$, whose modulus is
at least $\rho$. The path therefore crosses every circle of radius less than
$\rho$. Its image under $p$ has length one. Since the element of arc length
dominates the absolute change in radius, integrating the minimum of $|p'|$
on each circle gives
\begin{equation}\label{rad}
 \rho\int_0^1\min_{|e|=1}|p_0'(xe)|\dd x\le1,\qquad 1/4\le\rho\le n .
\end{equation}
Here the lower bound follows from the Koebe quarter theorem
(see~\cite[p.~18, Theorem~I.4.1]{GM05}) and the upper bound from
$|p_0'(xe)|\ge(1-x)^{n-1}$. The logarithmic series yields
\begin{equation}\label{lograd}
 \log|p_0'(xe)|\ge G(x,e)+\sum_{j=k+1}^{n-1}L(xy_j),\quad
 G=\sum_{i=1}^k\log|1-xe\omega_i|-x\Rea(eS),\quad L(t)=\log(1-t)+t.
\end{equation}
Let $H_i$ be lower bounds uniform in $e$ for the right side of
\eqref{lograd} at $x_i=1-(1-i/N)^2$ up to $x_i\le0.977$. For fixed $e$,
$|\partial_x^2G|\le k/(1-x)^2$ and $L$ is concave. Linear interpolation with
remainder, then Jensen's inequality, bounds the integral in \eqref{rad}
below by
\begin{equation}\label{radint}
 \sum_{\substack{0\le i<N\\x_{i+1}\le0.977}} \Delta_i\exp\left((H_i+H_{i+1})/2
       -k\Delta_i^2/(8(1-x_{i+1})^2)\right),\qquad \Delta_i=x_{i+1}-x_i .
\end{equation}
Sum only over complete intervals with $x_{i+1}\le0.977$. By \eqref{rad}, the
reciprocal of \eqref{radint} is an upper bound on $\rho$ whenever the sum is
positive. If the reciprocal is less than $R$, replace $R$ by it, update the
$y_j$ in \eqref{screen} and repeat.

For $k=1$ the minimum in \eqref{lograd} may be taken on the lower
semicircle. In fact, replacing $e$ by $\bar e$ for $\Ima e>0$ preserves
$|1-xe|$ and increases $\Rea(eU)$ because $\Ima U\ge0$. At $t=j/J$, $0\le
j\le J$, use $e=(1-t-i t)^2/((1-t)^2+t^2)$ and maximize $\Rea(eU)$ over the
square by linearity. Angular gaps are at most $4/J$, and
$|\partial_\theta^2G|\le x((1-x)^{-2}+|U|)$ for $e=\exp(i\theta)$. Deduct
$2x((1-x)^{-2}+|U|)/J^2$ from the node minimum, using an upper bound for
$|U|$.

For $k=2,3$ we avoid an angular grid. Project each center onto the closed
unit disk, which does not increase its distance to the true point. For
$0<q\le1$, $|v|\ge q$ we have
\begin{equation}\label{last:logbox}
 \log|v|\ge\Rea(v-1)-K(q)|v-1|^2,\qquad
 K(q)=\tfrac12+(1-q)/3+(1-q)^2/4+(1-q)^3/(5q).
\end{equation}
Indeed, for $t=|v|$, $\Rea(v-1)-\log t=(t^2-1)/2-\log t-|v-1|^2/2$. Divide
by $|v-1|^2$ and use $|v-1|\ge|t-1|$. The resulting bound is $\int_0^1
s/(1+s(t-1))\dd s$, decreasing in $t$, and expansion at $q$ gives $K(q)$.

Choose a unit $e_0$, set $X=xe_0$, $W=1+U_0$, and put $a_i=1-Xz_i$,
$q_i'=\min(1,(1-xv_i)/|a_i|)$, $L_i=x^2 K(q_i')/|a_i|^2$. Apply
\eqref{last:logbox} to $(1-xe\omega_i)/a_i$. Use $|e\omega_i-e_0 z_i|^2\le
b_i'|z_i|^2|e-e_0|^2+5s_i^2$, where $b_i'=1$ if $s_i=0$ and $5/4$ otherwise.
With sums over the retained factors put
\begin{equation}\label{last:direction}
\begin{aligned}
 C&=\sum_{i=1}^k b_i'L_i|z_i|^2,\qquad T=XW+\sum_{i=1}^k(1-a_i)^2/a_i,\\
 J_0&=\sum_{i=1}^k\left(\log|a_i|+\Rea(Xz_i)-x^2|z_i|s_i/|a_i|-5L_i s_i^2\right)-\Rea(XW)-xr .
\end{aligned}
\end{equation}
After substitution of \eqref{last:direction} into the bound for $G$ in
\eqref{lograd}, the angular term is
\[
 \Rea(T(1-e/e_0))-C|1-e/e_0|^2
 =\Rea T-2C-\Rea((T-2C)e/e_0).
\]
Its minimum over $|e|=1$ is $\Rea T-2C-|T-2C|$. The logarithmic series in
\eqref{lograd} gives a second lower bound, so
\begin{equation}\label{angle}
 G\ge\max\left(J_0+\Rea T-2C-|T-2C|,\ -x(|W|+r)+\sum_{i=1}^k L(xv_i)\right).
\end{equation}
Inequality \eqref{angle} holds for any $|e_0|=1$. The calculation first
takes the direction of $\bar W$, then that of the conjugate of $W+\sum_{i=1}^k
Xz_i^2/(1-Xz_i)$, using 1 for a very small vector.

\subsection{Cancellation between secants}
Let $e_j$ denote the elementary symmetric functions of $(\omega_i-u)_{k+1\le i\le n-1}$.
By \eqref{last:variance} and Lemma~\ref{sym}, $|e_j|\le W_j=H_jV^j$. Define
\begin{equation}\label{last:Jcoeff}
 J_j(\xi)=\int_0^1\prod_{\nu=1}^k(1-\omega_\nu t/\xi)
      (t/\xi)^j(1-ut/\xi)^{d-j}\dd t,\qquad \xi\ne0 .
\end{equation}
Expanding the $d$ factors with indices greater than $k$ about their mean
gives
\begin{equation}\label{last:secantexp}
 \xi p_0(1/\xi)=\sum_{j=0}^d(-1)^j e_jJ_j(\xi),\qquad e_0=1,\quad e_1=0 .
\end{equation}
The coefficients $e_j$ are independent of $\xi$. We can therefore combine
several secants before taking absolute values. In evaluating
\eqref{last:Jcoeff}, a shift from $u$ to $u+v$ replaces $J_j$ by
\begin{equation}\label{last:shift}
 \sum_{\ell=0}^{d-j}\binom{d-j}{\ell}(-v)^\ell J_{j+\ell}.
\end{equation}
We use \eqref{last:shift} only for the integrals. In \eqref{last:secantexp}
the $e_j$ always refer to the true mean $u$.

\par\medskip
\noindent\textbf{Case I: $k=1$.}\enspace
Write $J_j^0$ for the value of \eqref{last:Jcoeff} at $\xi=1$ and $u=u_0$.
By \eqref{last:shift} and $|u-u_0|\le E$,
\[
 |J_j(1)|\le T_j=\sum_{\ell=0}^{d-j}\binom{d-j}{\ell} E^\ell|J_{j+\ell}^0|,
 \qquad |J_0(1)-J_0^0|\le T_0-|J_0^0| .
\]
Using $W_0=1$ and $W_1=0$ in \eqref{last:secantexp}, we obtain the necessary
condition
\begin{equation}\label{last:single}
 2|J_0^0|-\sum_{j=0}^d W_jT_j\le1/n .
\end{equation}

\par\medskip
\noindent\textbf{Case II: $k=2$.}\enspace
For $i=1,2$ fix $\xi=z_i$, $q=|\xi|$, $s=s_i$, $l=q-s>0$, $D=s/(ql)$. Moving
the endpoint from $1/\omega_i$ to $1/\xi$ costs only a quadratic error. In
detail,
\begin{equation}\label{last:secantcost}
\begin{aligned}
 |\xi p_0(1/\xi)|&\le C_i=\frac q{nl}+
 \frac{s^2}{2lq}G_i^d\prod_{\substack{1\le \nu\le k\\\nu\ne i}}(|1-z_\nu/\xi|+s_\nu/l+|z_\nu|D),\\
 G_i^2&=\left[1-2\Rea(u_0/\xi)+2E/l+2|u_0|D+\sum_{j=k+1}^{n-1}y_j^2/(dl^2)\right]_+ .
\end{aligned}
\end{equation}
On the segment of length at most $D$, $|x|\le1/l$ and $|x-1/\xi|\le D$. The
$i$th factor vanishes at one end and has mean modulus at most $s/(2q)$. The
other retained factor is bounded by the triangle inequality and the rest by
their quadratic mean. Multiplying by $q$ and integrating along the segment
gives \eqref{last:secantcost}. In particular $C_1=1/n$, since $s_1=0$.

For each fixed $\xi=z_i$, let $J_j^0$ denote \eqref{last:Jcoeff} with
$\omega_2=z_2$ and $u=u_0$. Put
\begin{equation}\label{last:Mcoef}
 M_j=\int_0^1(1-t/\xi)(t/\xi)^{j+1}(1-u_0t/\xi)^{d-j}\dd t,\qquad
 T_j=(1-j/d)J_{j+1}^0,\quad T_d=0
\end{equation}
where the formula for $T_j$ is used only for $j<d$. Set
$\epsilon_2=\omega_2-z_2$. In \eqref{last:shift} take
$v=(U-U_0-\epsilon_2)/d$ and replace $J_{j+\ell}^0$ by
$J_{j+\ell}^0-\epsilon_2 M_{j+\ell}$. By \eqref{last:Mcoef} the linear part
is $-(U-U_0)T_j+\epsilon_2(T_j-M_j)$. Thus $|J_j(\xi)-J_j^0|\le D_j$, where
\begin{equation}\label{last:Dcoeff}
 D_j=r|T_j|+s_2|T_j-M_j|+
 \sum_{\ell=1}^{d-j}\binom{d-j}\ell E^\ell
   (s_2|M_{j+\ell}|+\1_{\{\ell\ge2\}}|J_{j+\ell}^0|).
\end{equation}
Write $J_{ij}^0$ and $D_{ij}$ for $J_j^0$ and $D_j$ at $\xi=z_i$. Multiply
\eqref{last:secantexp} at $\xi=z_i$ by $\lambda_i\in\C$ and sum over
$i=1,2$. By \eqref{last:secantcost} and \eqref{last:Dcoeff}, the triangle
inequality gives
\begin{equation}\label{bothsec}
 \left|\sum_{i=1}^2\lambda_i J_{i0}^0\right|
 \le\sum_{i=1}^2|\lambda_i|\left(C_i+\sum_{j=0}^d W_jD_{ij}\right)
   +\sum_{j=2}^d W_j\left|\sum_{i=1}^2\lambda_i J_{ij}^0\right|.
\end{equation}
Taking one weight zero in \eqref{bothsec} tests a single secant. We also
choose the weights so that $\lambda_1J_{10}^0$ and $\lambda_2J_{20}^0$ have
equal arguments, or so that $\lambda_1J_{12}^0+\lambda_2J_{22}^0$ is close
to zero. Exact cancellation is unnecessary because \eqref{bothsec} holds for
the computed weights.

\par\medskip
\noindent\textbf{Case III: $k=3$.}\enspace
We now use the actual endpoint with $\xi=\omega_i$. Let $A,B,C$ be centers
for $u/\xi$ and the other two retained ratios $\omega_\nu/\xi$, with error
radii $e,f,g$. For a numerator of center $X$ and radius $s'$ the quotient
has center $X/z_i$ and radius $(s'+|X/z_i|s_i)/l$ for $l=|z_i|-s_i>0$. Put
\begin{equation}\label{last:Zcoeff}
\begin{aligned}
 L_{jt}&=\int_0^1(1-x)x^{j+t}(1-Ax)^{d-j}\dd x,\qquad
 K_j=L_{j0}-(B+C)L_{j1}+BC L_{j2},\\
 R_j'&=f|L_{j1}-CL_{j2}|+g|L_{j1}-BL_{j2}|+fg|L_{j2}|,\\
 Z_j&=\sum_{\ell=0}^{d-j}\binom{d-j}\ell e^\ell(|K_{j+\ell}|+R'_{j+\ell}) .
\end{aligned}
\end{equation}
In \eqref{last:Zcoeff}, $R_j'$ bounds the error from the two retained
ratios, and the sum defining $Z_j$ accounts for the variation of $u/\xi$ by
\eqref{last:shift}. Thus $|\xi^jJ_j(\xi)|\le Z_j$ and $|J_0(\xi)-K_0|\le
Z_0-|K_0|$. Since $|\xi|\ge l$, \eqref{last:secantexp} gives the necessary
condition
\begin{equation}\label{three}
 2|K_0|-\sum_{j=0}^d H_j(V/l)^j Z_j\le1/n .
\end{equation}

\subsection{A secant selected from the remaining points}
For $k=2,3$ and $u\ne0$, set $\alpha_i=\omega_i/u$ for $1\le i\le k$,
$\beta_i=\omega_i/u$ for $k+1\le i\le n-1$, and $f(x)=up_0(x/u)$. Let $A,H$ be upper
bounds for the mean and maximum of $|\beta_i|^2$, respectively, and let
$h_1\le\cdots\le h_d$ bound the individual moduli after reordering. For
$0\le \tau\le1/2$ put
\begin{equation}\label{last:lambdabox}
 B=1/A,\quad \eta=\tau/A,\quad
 \lambda=\max\left(1-\tau,\max_{1\le j<d}
       \frac{d-\sum_{i=1}^j h_i-\eta\sum_{i=j+1}^d h_i^2}{d-j}\right).
\end{equation}
Since the $\beta_i$ have mean one, the average of
$\Rea\beta_i-\eta|\beta_i|^2$ is at least $1-\eta A=1-\tau$. If we omit the
first $j$ entries in increasing order of modulus, the sum of the remaining
real parts is at least $d-\sum_{i=1}^j h_i$. Bounding the remaining squared
moduli by $h_i^2$ gives the inner maximum in \eqref{last:lambdabox}. Hence
some $\beta$ satisfies $\Rea\beta\ge\lambda+\eta|\beta|^2$. The inequality
remains valid if we decrease $\lambda$ while keeping it positive. Set
$y=|\beta|^2$ and $\Delta=\sqrt{1-4\lambda\eta}$. Solving $\lambda+\eta
y\le\sqrt y$ and completing the square in $1/\beta$ gives
\begin{equation}\label{chosen}
 a=(2\lambda/(1+\Delta))^2\le y\le H,\qquad
 |1/\beta-1/(2\lambda)|\le\Delta/(2\lambda).
\end{equation}
Let $F$ be a positive lower bound for $n|f(B)|$. Choose
$P_i\ge|1-\alpha_iB|$, $Q_i\ge|1-\alpha_i/\beta|$ uniformly for
\eqref{chosen}. Write
\begin{equation}\label{last:selected}
\begin{aligned}
 M(t)&=\prod_{i=1}^k((1-t)P_i+tQ_i),\quad
 C(y)=[1-2B(\lambda+\eta y)+B^2y]_+,\quad D=\frac d{d-1}(1-B),\\
 I(y)&=\int_0^1(1-t)M(t)
       \left(D+\frac{dAC(y)}{(d-1)y}t^2\right)^{(d-1)/2}\dd t .
\end{aligned}
\end{equation}
With $C$ and $I$ as in \eqref{last:selected}, we can exclude the square if
\begin{equation}\label{twotests}
 F\sqrt y>1+nC(y)I(y)\quad\text{at both }y=a,H .
\end{equation}
To prove \eqref{twotests}, take $x_t=B+t(1/\beta-B)$. The mean square of all
$d$ remaining factors at $x_t$ is at most $1-2\Rea
x_t+A|x_t|^2=1-B+A|1-B\beta|^2t^2/y$. Keep the factor $(1-t)(1-B\beta)$
separate, use $|1-B\beta|^2\le C(y)$ and bound the other $d-1$ factors by
their quadratic mean. Convexity of the modulus handles the first $k$
factors. Integrating gives $F\sqrt y\le1+nC(y)I(y)$ at the chosen point by
\eqref{bad} and \eqref{secants}.

For fixed $t$, the function $s\mapsto s(D+bs)^{(d-1)/2}$ is increasing and
convex for $b,s\ge0$, so $C(y)(D+bC(y)/y)^{(d-1)/2}$ is convex in $y>0$ by
the perspective construction and the convexity of $C(y)$. Taking
$b=dAt^2/(d-1)$ and integrating in \eqref{last:selected} shows that
$1+nC(y)I(y)$ is convex. Since $F\sqrt y$ is concave, \eqref{twotests} gives
the strict inequality throughout $[a,H]$, contradicting the bound at the
chosen point.

\section{Completion of the proof of Proposition~\ref{intro:cover}}\label{sec:cover}

We complete the proof by excluding the squares for $U,\omega_2,\omega_3$
introduced in \sect{sec:box}. Each square represents all choices of the
remaining variables consistent with \eqref{screen}. The \code{boxes}{secant
estimates} can discard a square only when a necessary inequality fails
throughout it. If a test is unavailable, the \code{subdivision}{subdivision
procedure} retains the square for further testing.

\subsection{Evaluation of the integrals}
All coefficient integrals in \sect{sec:box} reduce to
\begin{equation}\label{mom}
 I_{ilb}(A)=\int_0^1(1-t)^bt^{i+l}(1-At)^{d-i}\dd t
 =\sum_{j=0}^{d-i}\binom{d-i}j
 \frac{(i+j+l)!(d-i-j+b)!}{(d+l+b+1)!}(1-A)^j ,
\end{equation}
by writing $1-At=1-t+(1-A)t$. With $L=\max(1,|1-A|)$ the absolute sum is at
most $L^{d-i}(i+l)!\,b!/(i+l+b+1)!$, by setting $1-A=1$ after extraction of
$L^{d-i}$.

For example, the integrals $J_i^0,M_i$ in \eqref{last:Jcoeff} and
\eqref{last:Mcoef} at $\xi=1$ are $I_{i01}-z_2 I_{i11}$ and $I_{i11}$ with
$A=u_0$. At $\xi=z_2$ they are $B^i(I_{i01}-B I_{i11})$ and
$B^{i+1}(I_{i10}-B I_{i20})$ with $B=1/z_2,A=u_0B$.

For \eqref{twotests} take $u_* = |u_0|-E$, $h_i=y_{n-i}/u_*$ and use the
bounds $A\ge\max(1,\sum_{i=1}^d h_i^2/d)$ and $H\ge\max(1,h_d^2)$, with the rounding
allowances in \sect{last:roundoff}. Only use this test if $u_*\ge0.155$ and
$A<2.5$. The centers $a_i=z_i/u_0$ for $\alpha_i$ have error bounds
$b_i'=(s_i+|a_i|E)/u_*$. Thus we may take
\begin{equation}\label{last:quotient}
 P_i=|1-a_i B|+b_i'B,\qquad
 Q_i=|1-a_i/(2\lambda)|+\Delta |a_i|/(2\lambda)+b_i'/\sqrt a .
\end{equation}
To compute a lower bound for $n|f(B)|$, expand $\prod_{i=1}^k(1-\alpha_i
x)$ with central coefficients $p_l$ and error bounds $e_l$, starting from 1.
At each multiplication replace $p_l$ by $p_l-a_i p_{l-1}$ and $e_l$ by
$e_l+(|a_i|+b_i')e_{l-1}+b_i'|p_{l-1}|$, with missing entries zero. Put
\begin{equation}\label{last:moments}
 L_{jl}=B^{j+l}I_{jl0}(B),\quad J_j=\sum_{l=0}^k p_l L_{jl},\quad
 D_j=\sum_{l=0}^k e_l L_{jl},\quad v=\sqrt{d(A-1)} .
\end{equation}
Since the $\beta_i$ have mean one and $\sum_{i=k+1}^{n-1}|\beta_i-1|^2\le v^2$,
Lemma~\ref{sym} bounds the centered coefficients by $H_jv^j$. Use
\eqref{last:moments} in the expansion \eqref{last:secantexp} after rescaling
by $u$. The constant term has modulus at least $|J_0|-D_0$, and each higher
integral has modulus at most $|J_j|+D_j$. Thus $n|f(B)|$ has the lower bound
\begin{equation}\label{firstpart}
 F=n B\left(2|J_0|-\sum_{j=0}^d H_j v^j(|J_j|+D_j)\right).
\end{equation}
Using \eqref{last:quotient} in \eqref{last:selected}, write
$M(t)=\sum_{j=0}^k m_jt^j(1-t)^{k-j}$ with $m_j\ge0$. For an integer
exponent $h\ge0$ the integral in \eqref{twotests}, with $(d-1)/2$ replaced
by $h$, equals
\begin{equation}\label{secondpart}
 \sum_{j=0}^k\sum_{r=0}^h m_j\binom hr D^{h-r}
 \left(\frac{dAC(y)}{(d-1)y}\right)^r
 \frac{(2r+j)!(k+1-j)!}{(2r+k+2)!}.
\end{equation}
For a half-integer exponent, Cauchy's inequality bounds the integral by the
geometric mean of the two adjacent values in \eqref{secondpart}. Convexity
in \eqref{twotests} was used for the actual integral, so separate upper
bounds at the two endpoints suffice.

The \code{coefficients}{coefficient checks} independently expand the beta
integrals by $\int_0^1 t^j(1-t)^h\dd t=\sum_{\nu=0}^h(-1)^\nu\binom
h\nu/(j+\nu+1)$. They verify $14\,362$ entries of the moment and binomial
matrices and the bounds on the symmetric functions. The code uses
\eqref{last:H56} for $8\le d\le15$, together with the sharper bounds on
$H_3,H_4$ from Lemma~\ref{sym}.

\subsection{Order of the subdivisions}\label{sec:subdivision-order}

\par\medskip
\noindent\textbf{Step 1: The sum $U$.}\enspace
Cover $[-T,T]\times[0,T]$ by closed squares of half-width 1. Take $T=16$ for
$12\le n\le16$ and $T=26$ for $n=17$, sufficient since $|U|\le n-2$.
Starting with $R=n$, at every depth use \eqref{screen} and
\eqref{last:single}. From depth 3 on use \eqref{radint} with $N=J=36$, eight
times at depths 3 and 4 and four times thereafter. Each surviving square
gives four children inheriting its $R$. Stop at depth 5.

\par\medskip
\noindent\textbf{Step 2: A second critical point.}\enspace
For each surviving square for $U$, subdivide the square for $\omega_2$ by
quartering $[-1,1]^2$ down to depth 5, testing \eqref{screen} and
\eqref{bothsec} after every split. Use the second secant only when $l>0.32$.
Apply \eqref{twotests} for $\tau=0,0.2,0.4$, then use \eqref{angle} and
\eqref{radint} six times with $N=32$. Repeat \eqref{bothsec} and then
\eqref{twotests} for $\tau=j/20$, $0\le j\le10$. The test in
\eqref{twotests} may be skipped if $F\le0.245$.

\par\medskip
\noindent\textbf{Step 3: A third critical point.}\enspace
For $\omega_3$, quarter $[-1,1]^2$ down to depth 5, testing \eqref{screen}
and \eqref{three}. Use each available ratio with $l>0.32$ and center
$|A|\le1.65$. In up to six rounds apply \eqref{twotests} with $\tau=j/20$,
$0\le j\le10$, then update $R$ five times using \eqref{angle} and
\eqref{radint}, with $N=32$ in the first round and $N=40$ thereafter. Repeat
\eqref{three} and \eqref{twotests}. Split $\omega_3,\omega_2$ successively
in the first round, and $U,\omega_3,\omega_2$ in subsequent rounds,
repeating \eqref{screen} and \eqref{three} after each split. If a round
reaches its size limit, subdivision stops for that round and all surviving
squares are retained. The calculation succeeds only if no square survives
the final round.

\subsection{Roundoff in the covering}\label{last:roundoff}
We use IEEE binary64 arithmetic with rounding to nearest and
allow fused multiply-add operations. Put $\epsilon=2^{-53}$.
For real arithmetic and square roots we use a relative error bound
$\epsilon$ in the normal range and an additional absolute error
$10^{-300}$ per operation to allow for underflow. In estimating a
sum we bound the errors by absolute values. For $j\epsilon<1$,
expanding the product and using the geometric series gives
\[
 \left|\prod_{\ell=1}^j(1+\delta_\ell)-1\right|
 \le(1+\epsilon)^j-1\le\frac{j\epsilon}{1-j\epsilon}
 \qquad (|\delta_\ell|\le\epsilon).
\]
For background on rounding errors in inner products, see
Jeannerod and Rump~\cite{JR13}.

The routine \texttt{ab} in \texttt{boxes.py} computes
$\sqrt{x^2+y^2}$ for $x+iy$. The squares are nonnegative, so in
the normal range their computed sum lies between
$(1-\epsilon)^2(x^2+y^2)$ and $(1+\epsilon)^2(x^2+y^2)$.
Taking the square root and rounding once more gives a relative
error below $10\epsilon$. If a square or the sum underflows,
the extra error in the modulus is at most $3\cdot10^{-150}$
by $|\sqrt{s}-\sqrt{t}|\le\sqrt{|s-t|}$ for $s,t\ge0$.
For a complex product, each real component has error bounded
in the normal range by $2\epsilon/(1-2\epsilon)$ times the sum
of the moduli of its two terms. Cauchy's inequality bounds
each sum by the product of the two complex moduli. Thus
$6\epsilon$ times that product suffices for the complex error.

\par\medskip
\noindent\textbf{Step 1: Positions and radial integration.}\enspace
The coordinates are dyadic and the additions forming the centers are exact.
A square of half-width $a$ uses radius $1.415a$, enlarged by $10^{-10}$ in
the joint tests. The bounds $1/(nb_j)$ are increased by $10^{-11}$, with
$1000/n$ for a zero entry, sufficient by $\rho\ge1/4$. Sums and second
moments in \eqref{screen} have absolute errors below $10^{-11}$, since the
moduli involved are at most 40 for the sum coordinate and 1 for at most 25
individual entries. Use $10^{-9}$ slack in the sum and variance tests and
add at least $10^{-10}$ before the square root in $V$. Order comparisons use
the enlarged radii.

In \eqref{radint} all logarithm inputs are at least $0.023^{25}$. Reduce to
$1/2\le u<1$ by powers of two, with exponent of modulus at most 140. With
$w=(u-1)/(u+1)$ use $2\sum_{j=0}^{15}w^{2j+1}/(2j+1)$, with tail at most
$2\cdot3^{-33}/(33(1-1/9))$. The stored $\log 2$ is $0.6931471805599453$,
accurate to $10^{-16}$ by this series. The absolute error including Horner
evaluation and rescaling is below $10^{-12}$.

For the exponential discard arguments below $-32$ and cap positive arguments
at zero. Divide by 128, use the degree 11 Taylor lower bound and square
seven times. The intermediate polynomial values are bounded by 2, and the
final rounding error is below $10^{-11}$.

Products of at most 25 factors $1-xy_j\ge0.023$ have relative arithmetic
error below $10^{-12}$. Angular and radial nodes have absolute errors below
$2\cdot10^{-14}$ by their rational formulas. The resulting squared modulus
for the first factor has error below $4\cdot10^{-13}$ and is at least
$0.023^2$ before rounding, so its logarithm costs less than $10^{-9}$. The
linear and interpolation terms cost less than another $10^{-9}$. Subtract
$10^{-7}$ from the integral with an angular grid.

For \eqref{angle} the variable half-widths are at most $1/32$. Use the exact
normalization of the computed reference vector as the comparison direction.
The errors in normalization and projection onto the disk are at most
$8\epsilon$ each by the two squares, square root and division. The errors in
$r_i=|a_i|$ and $1-xv_i$ are each below $2\cdot10^{-14}$. Both are at least
$0.023$, $q_i'r_i\ge0.023$, and the relative error in $q_i'$ is below
$2\cdot10^{-12}$. From
$K(q)=1/(5q)+29/60-7q/30+q^2/20$ we have $1/(5q)\le K(q)\le2/q$ and
$q|K'(q)|/K(q)<3$. Using the nonnegative expression for $K$ in
\eqref{last:logbox} costs at most $50\epsilon$ relative error for fixed $q$.
Thus $L_i\le2/0.023^2$, and the nonzero nodes $x\ge0.049$ give relative
error below $2\cdot10^{-11}$, or absolute error below $8\cdot10^{-8}$. The
coefficient of the error in $L_i$ in the bound for \eqref{angle} is at most
$4\cdot1.25+5(0.045)^2$ per term. The three terms cost less than
$1.21\cdot10^{-6}$ combined, and the remaining operations, with $|W|\le40$,
$1/|a_i|\le1/0.023$, cost less than $10^{-7}$. After capping the exponential
at $1$, the map $x\mapsto\min(e^x,1)$ is $1$-Lipschitz. Thus the integral
error is at most the sum of the error bounds for the exponent. Subtract
$10^{-5}$ from the integral computed with \eqref{angle}. For both methods of
evaluating \eqref{radint}, add $10^{-9}$ to the reciprocal. A denominator
floor of $0.01$ cannot improve $R\le27$ when active.

\par\medskip
\noindent\textbf{Step 2: The retained secants.}\enspace
The respective allowances per coefficient of order $i$ for one, two and
three retained factors are
\begin{equation}\label{last:allow}
 10^{-10}+2\cdot10^{-11} L^d,\qquad
 10^{-10}+5\cdot10^{-11} L^{d-i}|B|^i,\qquad
 10^{-9}+2\cdot10^{-10} L^{d-i}.
\end{equation}
Here $L$ is as in \eqref{mom} and $B=1$ for the first of two secants. After
extracting the powers in \eqref{last:allow}, the absolute sums for one
factor are at most 1. For two factors the two integrals have bounds $1+3.13$
and $3.13(1+3.13)$ by the checked reciprocal bound. For three factors
$|B|,|C|<3.15$ in \eqref{last:Zcoeff}, and the quotient errors $f,g$ are at
most 10, since $(0.708+3.15\cdot0.708)/0.32<10$. Including $R_i'$ the
absolute sum is less than 40 by the factors $1/6,1/12$ for $l=1,2$ in
\eqref{mom} with $b=1$.

The centers obey $|A|\le2$. A real division for the mean, a reciprocal by
the squared modulus and a complex product give errors below $50\epsilon L$
in $1-A$ and $12\epsilon|B|$ in the reciprocal. In the powers bound
differences by telescoping with $L$, avoiding division by $|1-A|$. At most
26 multiplications, a dot product of at most 26 terms, two further products
and three additions cost at most $1800\epsilon$ times the absolute sums used
in \eqref{last:allow}, since $26(50+6)+180<1700$. Allow another
$800\epsilon$ for positive sums and products, including at most four sums of
length 26, three powers of order at most 26 and 80 elementary operations
along a term. Values of $H_j$ that are not represented exactly are increased
by $10^{-11}$ or more. Thus the relevant factors $2600\epsilon\cdot13$ and
$2600\epsilon\cdot40$ are below $4\cdot10^{-12}$ and $1.2\cdot10^{-11}$.
Possible underflow contributions even after multiplying by the powers and
weights are below $10^{-100}$.

In \eqref{bothsec} apply the middle allowance in \eqref{last:allow} to each
of $|J_j^0|$ and $|M_j|$, and ten times that allowance to the linear error
in \eqref{last:Dcoeff}. Here $r+s_2<0.76$ and the allowance grows by at most
3.13 from $i$ to $i+1$, covering the linear combinations as well. Regard the
computed weights as exact. For $G_i^2$ in \eqref{last:secantcost} add
$10^{-9}$, since $l>0.32$ and $|u_0/\xi|<1.99$ bound the arithmetic errors
by $10^{-11}$. The end correction uses the enlarged radius and reduced $l$
and a further $5\cdot10^{-7}$. The tests in \eqref{last:single} and
\eqref{three} subtract $10^{-8}$ and $10^{-7}$ respectively. In expressions
of the form $2|J_0|-\sum_{i=0}^d W_i T_i$ one copy of $|J_0|$ is already in $T_0$,
so only the net coefficient one needs an allowance.

\par\medskip
\noindent\textbf{Step 3: The selected secant.}\enspace
In \eqref{chosen} increase $A,H$ by $10^{-6},10^{-9}$ respectively and
regard the results as exact parameters. For the individual terms in
\eqref{last:lambdabox}, independently increase $h_i$ by $10^{-9}$ and use an
allowance of $10^{-8}$ for $b_i'$ in the coefficient bounds. Since
$u_*\ge0.155$, $d\le15$, $H<42$, $h_i<6.46$, the input errors are below
$10^{-10}$. The individual candidates in the inner maximum for $\lambda$ use
at most 24 terms, squared sum at most $24\cdot6.46^2$ and denominator at
least one. Their absolute errors are below $10^{-10}$. Subtract $10^{-7}$
from the computed maximum and cap the result at $\sqrt H$. If the computed
discriminant $1-4\eta\lambda$ is below $10^{-6}$ revert to $1-\tau$. Use the
exact rational $\tau$ and, when reverting to $1-\tau$, exact $1-\tau$ with
representation error at most $2\epsilon$. The discriminant then exceeds
$0.99\cdot10^{-6}$ since it is at least $1-1/A$. With a reduced candidate
take its stored value for $\lambda$.

For \eqref{firstpart}, $|a_i|+b_i'<11.5$ is checked. In \eqref{mom} use
$L=1$, bounding the absolute error of $1-B$ by $3\epsilon$. The product
coefficients and their errors have absolute sum at most $12.5^3$. Three
multiplication stages and a dot product of length at most 25 cost at most
$2000\epsilon\cdot12.5^3<5\cdot10^{-10}$. Add $10^{-8}$ to each upper
modulus before weighting. The difference $A-1$ is exact for $A\le2$, and
otherwise has relative error at most $2\epsilon$. Subtract $10^{-6}$ from
$F$.

At $y=a,H$ in \eqref{twotests} we have $\Delta>0.00099$,
$0.5\le\lambda<6.46$ and $0.25\le a\le H<42$. The absolute error in $\Delta$
is below $10^{-12}$ by $4\eta\lambda\le1$, and the relative error in $a$
below $3\cdot10^{-12}$. Increase $C,D,dAC/((d-1)y),P_i,Q_i$ by $10^{-9}$
each. Indeed $0\le B^2-2B\eta\le1$ bounds the error in $C$ by
$1.4\cdot10^{-10}$. The bounds $P_i\le12.5$, $Q_i\le1+11.5/\sqrt a\le24$ and
the relative error below $1.6\cdot10^{-12}$ in $1/\sqrt a$ give errors below
$10^{-10}$ in the two factors. Using the enlarged $C$ in $dAC/((d-1)y)$
gives a value at most 17, since $C/y\le1/y+B^2$ before enlargement. The
additional rounding error in $dAC/((d-1)y)$ is below $10^{-10}$.

All terms in \eqref{secondpart} are nonnegative. The outer $C$ has at least
$8\cdot10^{-10}$ of unused allowance, more than $1.8\cdot10^{-11}$ in
relative terms when $0<C\le43$. With at most three factors, powers of order
at most 12 and dot products of length at most 13, $1000\epsilon$ covers
relative roundoff including the geometric mean and final operations. The
calculation adds $10^{-10}$ to the integrals. Thus for the exact right side
$R'$ of \eqref{twotests} the computed right side is at least
$(1+10^{-11})R'-2\cdot10^{-11}$. If the test were false, the computed left
side would be at most $(1+3\cdot10^{-12})R'$. The computed left side could
then exceed the computed right side by at most
$2\cdot10^{-11}-7\cdot10^{-12}R'$, well below the required margin $10^{-6}$.

\subsection{Coverage}
The \code{subdivision}{covering calculation} partitions the surviving
squares for $U$ into consecutive batches before subdividing in $\omega_2$.
The columns of \eqref{last:counts} give the number of squares for $U$, the
batch width, the number of batches and the number of squares remaining after
all tests.
\begin{equation}\label{last:counts}
\begin{array}{r|rrrr}\toprule
 n&\text{Squares for }U&\text{Batch width}&\text{Batches}&\text{Survivors}\\\midrule
12&2534&80&32&0\\
13&3723&80&47&0\\
14&6126&80&77&0\\
15&9219&72&129&0\\
16&15393&72&214&0\\
17&12155&46&265&0\\\midrule
\text{Total}&49150&&764&0\\\bottomrule
\end{array}
\end{equation}
Figure~\ref{fig:U-squares} shows the union of the squares passed from
Step~1 to Step~2 in \sect{sec:subdivision-order}. At depth~5 each square
has side $1/16$, so the area of each union is the corresponding count
in \eqref{last:counts} divided by $256$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[sm diagram]
  \tikzset{sm panel/.style={x=0.022cm,y=0.022cm,font=\footnotesize},
           sm grid/.style={smPale!75,line width=0.28pt},
           sm region/.style={draw=smSea!86!smInk,fill=smSea!28,
                             even odd rule,line width=0.52pt}}
  \newcommand{\smAxes}[2]{%
    \fill[smBlue!2] (-112,0) rectangle (80,144);
    \foreach \x in {-96,-64,-32,32,64}
       \draw[sm grid] (\x,0)--(\x,144);
    \foreach \y in {32,64,96,128}
       \draw[sm grid] (-112,\y)--(80,\y);
    \node[smInk,font=\small] at (-16,164) {$n=#1$\quad{\footnotesize(#2 squares)}};
    \foreach \x/\v in {-96/-6,-64/-4,-32/-2,0/0,32/2,64/4}
       \node[below=1pt] at (\x,0) {$\v$};
    \foreach \y/\v in {32/2,64/4,96/6,128/8}
       \node[left=1pt] at (-112,\y) {$\v$};}
  \newcommand{\smFrame}{%
    \draw[smInk!55,thin] (-112,0) rectangle (80,144);
    \draw[smInk!65,densely dashed,thin] (0,0)--(0,144);}
  \begin{scope}[shift={(0.0cm,0.0cm)},sm panel]
    \smAxes{12}{2\,534}
    \path[sm region]
        (-26,89)-|(-25,84)-|(-24,81)-|(-23,78)-|(-22,76)-|(-21,74)-|(-20,72)-|(-19,70)
        -|(-18,69)-|(-17,67)-|(-16,66)-|(-15,65)-|(-14,64)-|(-13,63)-|(-12,61)-|(-10,60)
        -|(-9,59)-|(-8,58)-|(-7,57)-|(-5,56)-|(-3,55)-|(-1,54)-|(2,53)-|(5,52)
        -|(10,51)-|(14,52)-|(20,53)-|(23,54)-|(26,55)-|(28,56)-|(30,57)-|(32,58)
        -|(33,59)-|(35,60)-|(36,61)-|(37,62)-|(38,63)-|(39,64)-|(41,65)-|(42,66)
        -|(43,67)-|(44,68)-|(45,70)-|(46,71)-|(47,72)-|(48,73)-|(49,75)-|(50,77)
        -|(49,78)-|(48,79)-|(46,80)-|(45,81)-|(43,82)-|(42,83)-|(40,84)-|(39,85)
        -|(37,86)-|(36,87)-|(34,88)-|(32,89)-|(30,90)-|(28,91)-|(26,92)-|(23,93)
        -|(20,94)-|(18,95)-|(15,96)-|(11,97)-|(7,98)-|(3,99)-|(-4,100)-|(-26,89)--cycle;
    \smFrame
  \end{scope}
  \begin{scope}[shift={(5.25cm,0.0cm)},sm panel]
    \smAxes{13}{3\,723}
    \path[sm region]
        (-37,93)-|(-36,87)-|(-35,83)-|(-34,80)-|(-33,78)-|(-32,75)-|(-31,73)-|(-30,71)
        -|(-29,70)-|(-28,68)-|(-27,67)-|(-26,65)-|(-25,64)-|(-24,63)-|(-23,62)-|(-22,61)
        -|(-21,60)-|(-20,59)-|(-19,58)-|(-18,57)-|(-16,56)-|(-15,55)-|(-13,54)-|(-11,53)
        -|(-9,52)-|(-6,51)-|(-3,50)-|(14,51)-|(18,52)-|(20,53)-|(23,54)-|(25,55)
        -|(27,56)-|(28,57)-|(30,58)-|(31,59)-|(33,60)-|(34,61)-|(35,62)-|(36,63)
        -|(37,64)-|(39,65)-|(40,66)-|(41,67)-|(42,68)-|(43,70)-|(44,71)-|(45,72)
        -|(46,73)-|(47,74)-|(48,76)-|(49,77)-|(50,79)-|(51,80)-|(52,82)-|(53,84)
        -|(52,85)-|(51,86)-|(49,87)-|(48,88)-|(46,89)-|(45,90)-|(43,91)-|(42,92)
        -|(40,93)-|(38,94)-|(36,95)-|(34,96)-|(32,97)-|(30,98)-|(28,99)-|(25,100)
        -|(23,101)-|(20,102)-|(17,103)-|(13,104)-|(10,105)-|(5,106)-|(-1,107)-|(-13,108)
        -|(-19,107)-|(-32,106)-|(-37,93)--cycle;
    \smFrame
  \end{scope}
  \begin{scope}[shift={(10.5cm,0.0cm)},sm panel]
    \smAxes{14}{6\,126}
    \path[sm region]
        (-54,106)-|(-53,96)-|(-52,91)-|(-51,87)-|(-50,83)-|(-49,81)-|(-48,78)-|(-47,76)
        -|(-46,74)-|(-45,72)-|(-44,70)-|(-43,68)-|(-42,67)-|(-41,65)-|(-40,64)-|(-39,63)
        -|(-38,61)-|(-37,60)-|(-36,59)-|(-35,58)-|(-34,57)-|(-33,56)-|(-32,55)-|(-30,54)
        -|(-29,53)-|(-28,52)-|(-26,51)-|(-24,50)-|(-22,49)-|(-20,48)-|(-17,47)-|(-14,46)
        -|(-9,45)-|(8,46)-|(12,47)-|(16,48)-|(18,49)-|(21,50)-|(23,51)-|(25,52)
        -|(27,53)-|(28,54)-|(30,55)-|(31,56)-|(33,57)-|(34,58)-|(35,59)-|(36,60)
        -|(38,61)-|(39,62)-|(40,63)-|(41,64)-|(42,65)-|(43,66)-|(44,67)-|(45,68)
        -|(46,69)-|(47,70)-|(48,71)-|(49,73)-|(50,74)-|(51,75)-|(52,76)-|(53,78)
        -|(54,79)-|(55,81)-|(56,82)-|(57,84)-|(58,85)-|(59,87)-|(60,88)-|(61,90)
        -|(62,91)-|(60,92)-|(59,93)-|(58,94)-|(56,95)-|(55,96)-|(54,97)-|(52,98)
        -|(51,99)-|(49,100)-|(47,101)-|(46,102)-|(44,103)-|(42,104)-|(40,105)-|(38,106)
        -|(36,107)-|(34,108)-|(32,109)-|(29,110)-|(26,111)-|(24,112)-|(21,113)-|(17,114)
        -|(13,115)-|(9,116)-|(3,117)-|(-4,118)-|(-30,117)-|(-37,116)-|(-42,115)-|(-46,114)
        -|(-51,113)-|(-53,112)-|(-54,106)--cycle;
    \smFrame
  \end{scope}
  \begin{scope}[shift={(0.0cm,-4.68cm)},sm panel]
    \smAxes{15}{9\,219}
    \path[sm region]
        (-74,83)-|(-73,81)-|(-72,79)-|(-71,78)-|(-70,76)-|(-69,74)-|(-68,72)-|(-67,71)
        -|(-66,69)-|(-65,68)-|(-64,66)-|(-63,65)-|(-62,64)-|(-61,62)-|(-60,61)-|(-59,60)
        -|(-58,59)-|(-57,58)-|(-56,57)-|(-55,56)-|(-54,55)-|(-53,54)-|(-52,53)-|(-51,52)
        -|(-50,51)-|(-49,50)-|(-48,49)-|(-46,48)-|(-45,47)-|(-43,46)-|(-42,45)-|(-40,44)
        -|(-38,43)-|(-36,42)-|(-33,41)-|(-29,40)-|(-24,39)-|(1,40)-|(8,41)-|(12,42)
        -|(16,43)-|(18,44)-|(21,45)-|(23,46)-|(25,47)-|(27,48)-|(29,49)-|(30,50)
        -|(32,51)-|(33,52)-|(35,53)-|(36,54)-|(38,55)-|(39,56)-|(40,57)-|(42,58)
        -|(43,59)-|(44,60)-|(45,61)-|(47,62)-|(48,63)-|(49,64)-|(50,65)-|(51,66)
        -|(52,67)-|(53,68)-|(54,69)-|(55,70)-|(56,71)-|(57,73)-|(58,76)-|(59,80)
        -|(60,83)-|(61,88)-|(62,92)-|(63,98)-|(64,99)-|(62,100)-|(61,101)-|(60,102)
        -|(58,103)-|(57,104)-|(55,105)-|(54,106)-|(52,107)-|(51,108)-|(49,109)-|(47,110)
        -|(45,111)-|(43,112)-|(41,113)-|(39,114)-|(37,115)-|(35,116)-|(33,117)-|(30,118)
        -|(27,119)-|(25,120)-|(21,121)-|(18,122)-|(14,123)-|(9,124)-|(3,125)-|(-4,126)
        -|(-29,125)-|(-36,124)-|(-42,123)-|(-47,122)-|(-51,121)-|(-54,120)-|(-57,119)-|(-60,118)
        -|(-63,117)-|(-66,116)-|(-67,114)-|(-68,111)-|(-69,107)-|(-70,104)-|(-71,100)-|(-72,95)
        -|(-73,88)-|(-74,83)--cycle;
    \smFrame
  \end{scope}
  \begin{scope}[shift={(5.25cm,-4.68cm)},sm panel]
    \smAxes{16}{15\,393}
    \path[sm region]
        (-89,54)-|(-88,23)-|(-87,0)-|(-55,3)-|(-54,5)-|(-53,7)-|(-52,8)-|(-51,9)
        -|(-50,10)-|(-49,11)-|(-48,12)-|(-46,13)-|(-45,14)-|(-43,15)-|(-42,16)-|(-40,17)
        -|(-38,18)-|(-37,19)-|(-35,20)-|(-33,21)-|(-31,22)-|(-28,23)-|(-26,24)-|(-23,25)
        -|(-20,26)-|(-16,27)-|(-10,28)-|(-5,27)-|(2,26)-|(21,27)-|(26,28)-|(31,29)
        -|(35,30)-|(38,31)-|(41,32)-|(42,33)-|(43,36)-|(44,39)-|(45,42)-|(46,44)
        -|(47,47)-|(48,50)-|(49,52)-|(50,55)-|(51,58)-|(52,60)-|(53,63)-|(54,66)
        -|(55,68)-|(56,71)-|(57,74)-|(58,77)-|(59,81)-|(60,84)-|(61,88)-|(62,92)
        -|(63,97)-|(64,102)-|(65,107)-|(64,108)-|(63,109)-|(61,110)-|(60,111)-|(58,112)
        -|(57,113)-|(55,114)-|(54,115)-|(52,116)-|(50,117)-|(48,118)-|(46,119)-|(44,120)
        -|(42,121)-|(40,122)-|(38,123)-|(35,124)-|(32,125)-|(30,126)-|(27,127)-|(24,128)
        -|(20,129)-|(16,130)-|(12,131)-|(7,132)-|(0,133)-|(-33,132)-|(-40,131)-|(-45,130)
        -|(-49,129)-|(-53,128)-|(-57,127)-|(-60,126)-|(-63,125)-|(-65,124)-|(-68,123)-|(-71,122)
        -|(-73,121)-|(-75,120)-|(-77,119)-|(-79,118)-|(-81,117)-|(-82,113)-|(-83,109)-|(-84,104)
        -|(-85,100)-|(-86,93)-|(-87,85)-|(-88,63)-|(-89,54)--cycle;
    \smFrame
  \end{scope}
  \begin{scope}[shift={(10.5cm,-4.68cm)},sm panel]
    \smAxes{17}{12\,155}
    \path[sm region]
        (-97,113)-|(-96,110)-|(-95,106)-|(-94,103)-|(-93,100)-|(-92,97)-|(-91,94)-|(-90,92)
        -|(-89,89)-|(-88,86)-|(-87,84)-|(-86,81)-|(-85,79)-|(-84,77)-|(-83,75)-|(-82,73)
        -|(-81,72)-|(-80,70)-|(-79,68)-|(-78,67)-|(-77,65)-|(-76,63)-|(-75,62)-|(-74,60)
        -|(-73,59)-|(-72,58)-|(-71,56)-|(-70,55)-|(-69,54)-|(-68,53)-|(-67,52)-|(-66,50)
        -|(-65,49)-|(-64,48)-|(-63,47)-|(-62,46)-|(-61,45)-|(-59,44)-|(-58,43)-|(-57,42)
        -|(-55,41)-|(-54,40)-|(-52,39)-|(-50,38)-|(-48,37)-|(-46,36)-|(-42,35)-|(-24,36)
        -|(-19,37)-|(-15,38)-|(-11,39)-|(-8,40)-|(-4,41)-|(-2,42)-|(1,43)-|(4,44)
        -|(6,45)-|(8,46)-|(10,47)-|(12,48)-|(14,49)-|(15,50)-|(17,51)-|(18,52)
        -|(20,53)-|(21,54)-|(23,55)-|(24,56)-|(25,57)-|(26,58)-|(28,59)-|(29,60)
        -|(30,61)-|(31,62)-|(32,63)-|(33,64)-|(34,65)-|(35,66)-|(36,67)-|(37,68)
        -|(38,69)-|(39,70)-|(40,71)-|(41,73)-|(42,74)-|(43,75)-|(44,76)-|(45,78)
        -|(46,79)-|(47,80)-|(48,82)-|(49,83)-|(50,85)-|(51,87)-|(52,88)-|(53,90)
        -|(54,92)-|(55,93)-|(56,95)-|(57,97)-|(58,99)-|(59,101)-|(60,103)-|(61,105)
        -|(62,107)-|(63,109)-|(64,111)-|(65,113)-|(66,114)-|(67,115)-|(65,116)-|(64,117)
        -|(62,118)-|(60,119)-|(59,120)-|(57,121)-|(56,122)-|(54,123)-|(52,124)-|(50,125)
        -|(47,126)-|(46,127)-|(43,128)-|(41,129)-|(39,130)-|(36,131)-|(33,132)-|(31,133)
        -|(28,134)-|(24,135)-|(20,136)-|(16,137)-|(12,138)-|(5,139)-|(-2,140)-|(-32,139)
        -|(-38,138)-|(-45,137)-|(-50,136)-|(-54,135)-|(-58,134)-|(-61,133)-|(-64,132)-|(-67,131)
        -|(-70,130)-|(-72,129)-|(-75,128)-|(-77,127)-|(-79,126)-|(-81,125)-|(-83,124)-|(-85,123)
        -|(-87,122)-|(-89,121)-|(-90,120)-|(-92,119)-|(-93,118)-|(-95,117)-|(-97,113)--cycle;
    \smFrame
  \end{scope}
\end{tikzpicture}
\caption{Squares for $U$ remaining after Step~1 in \sect{sec:subdivision-order}, with $\Rea U$ on the
horizontal axis and $\Ima U$ on the vertical axis. All six panels use
the same scale. The counts correspond to the first numerical column in
\eqref{last:counts}. No tuple survives all the tests.}
\label{fig:U-squares}
\end{figure}

For each $n$, the program checks that the index ranges of the batches are
consecutive and disjoint and that the last batch ends at the total number of
squares for $U$. If a tuple satisfied both \eqref{bad} and
\eqref{intro:spread}, it would satisfy \eqref{screen}. At every subdivision
at least one closed subsquare would contain the tuple. Since the program
discards a square only after proving that a necessary condition fails
throughout the square, a square containing the tuple would survive every
stage. The last column of \eqref{last:counts} is zero for each
$n=12,\ldots,17$, a contradiction. This proves
Proposition~\ref{intro:cover}.\hfill$\square$

\subsection{Reproducing the six cases}
We use revision \texttt{61409255b5f6} of the \repository.
The
\href{https://github.com/zhangteng2000/dual-smale-verification/blob/61409255b5f6fa54bc17a3ace5fb8fc478cb42c7/verify.py}{driver}
compares the source files, the 22 input files and the requirements file with
the
\href{https://github.com/zhangteng2000/dual-smale-verification/blob/61409255b5f6fa54bc17a3ace5fb8fc478cb42c7/SHA256.json}{SHA-256
manifest}.
Use 64-bit CPython 3.12 with assertions enabled, NumPy 2.3.5 and
binary64 arithmetic rounded to nearest. In an unmodified checkout
with LF line endings run
\begin{center}
\begin{tabular}{l}
\texttt{python -m pip install -r requirements.txt}\\
\texttt{python -B verify.py}
\end{tabular}
\end{center}
The nine stages are \texttt{constants}, \texttt{coefficients},
\texttt{arc}, \texttt{variance}, \texttt{cuts}, \texttt{tensor},
\texttt{radii}, \texttt{counts} and \texttt{bridge}. The common cut
tests do not depend on $n$. The covering is used only for $12\le n\le17$. In
particular the dimension $d=n-1-k$ of a
centered vector, for $1\le k\le3$, ranges from eight to fifteen.
The option \texttt{-{}-check-files} alone stops before any mathematical
comparison. Specifying stage names checks only the indicated steps.

\end{document}